%% file: main.tex
\documentclass[12pt,oneside,openany]{book}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\DeclareFontFamily{U}{rsfs}{\skewchar\font127 }
\DeclareFontShape{U}{rsfs}{m}{n}{<-6.5>rsfs5<6.5-7.5>rsfs7<7.5->rsfs10}{}
\usepackage{booktabs,array}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{imakeidx}%
\usepackage{environ}
\PassOptionsToPackage{hypertexnames=false}{hyperref}
\input{shared/trilogy-style}\usepackage{xurl}%
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\usepackage{aliascnt}
\hypersetup{pdftitle={Dynamics of the spherical Sherrington--Kirkpatrick model},pdfauthor={P. M. Aronow and Patrick Lopatto}}

\numberwithin{equation}{chapter}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[chapter]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newaliascnt{example}{theorem}

\aliascntresetthe{example}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\makeatletter
\@addtoreset{proposition}{chapter}\@addtoreset{lemma}{chapter}\@addtoreset{corollary}{chapter}
\@addtoreset{definition}{chapter}\@addtoreset{example}{chapter}\@addtoreset{remark}{chapter}
\makeatother
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{example}{Example}{Examples}
\crefname{remark}{Remark}{Remarks}
\crefname{chapter}{Section}{Sections}
\crefname{part}{Part}{Parts}
\crefname{section}{Section}{Sections}
\crefname{subsection}{Section}{Sections}
\crefname{table}{Table}{Tables}
\crefname{equation}{}{}
\crefformat{equation}{(#2#1#3)}
\Crefformat{equation}{(#2#1#3)}
\crefrangeformat{equation}{(#3#1#4)--(#5#2#6)}
\Crefrangeformat{equation}{(#3#1#4)--(#5#2#6)}
\crefmultiformat{equation}{(#2#1#3)}{ and~(#2#1#3)}{, (#2#1#3)}{, and~(#2#1#3)}
\Crefmultiformat{equation}{(#2#1#3)}{ and~(#2#1#3)}{, (#2#1#3)}{, and~(#2#1#3)}

\makeatletter
\newcommand{\npp@noteblock}[2]{%
  \ifx\relax#1\relax\else{\centering\trilogy@spacedsc{#1}\par}\vspace{6pt}\fi
  {\centering
   \begin{minipage}{0.84\textwidth}\small\normalfont\setlength{\parindent}{1.5em}%
     \noindent\ignorespaces#2\end{minipage}\par}}
\NewEnviron{authorsnote}{%
  \clearpage\thispagestyle{empty}%
  \vspace*{\stretch{2}}%
  \npp@noteblock{Authors' note}{\BODY}%
  \vspace*{\stretch{3}}%
  \clearpage}
\NewEnviron{abstractpage}{%
  \clearpage\thispagestyle{empty}%
  \vspace*{\stretch{2}}%
  \npp@noteblock{Abstract}{\BODY}%
  \vspace*{\stretch{3}}%
  \clearpage}
\newcommand{\npptitlepage}[2]{%
  \hypersetup{pageanchor=false}%
  \begin{titlepage}
  \centering\normalfont
  \vspace*{1.7in}
  {\large\strut\par}
  \vspace{1.05in}
  {\fontsize{28}{35}\selectfont #1\par}
  \vspace{1.1in}
  {\Large\def\\{\par\vspace{10pt}}#2\par}
  \vfill
  \end{titlepage}%
  \hypersetup{pageanchor=true}}
\makeatother

\input{macros}
\allowdisplaybreaks[2]

\patchcmd{\thebibliography}{\clubpenalty4000}{\clubpenalty10000}{}{}
\hypersetup{pdftitle={Dynamics of the spherical Sherrington--Kirkpatrick model, Part I: Foundations and tools}}
\input{cross-part-labels}
\begin{document}
\frontmatter
\npptitlepage{Dynamics of the spherical\\ Sherrington--Kirkpatrick\\ model\par\vspace{18pt}{\Large Part I: Foundations and tools}}{P.\ M.\ Aronow\\ Patrick Lopatto}
\begin{authorsnote}
With the exception of this note and small edits to the abstract, the entire
document is machine-written. We have taken care to supervise this writing to
ensure that the proofs meet a minimum standard of readability and that
previous literature is appropriately cited. However, the resulting document
remains lacking in exposition and overall coherence. We are nonetheless
releasing this manuscript on Hexagon to disseminate the result as quickly as
possible, because we believe it may be of interest to the mathematics and
physics communities. We welcome suggestions concerning mathematical
corrections, omitted citations, and attribution of ideas.

For publication, the manuscript is divided into two volumes:
\emph{Part I: Foundations and tools} (Sections~1--12) and
\emph{Part II: Mixing profiles and critical dynamics} (Sections~13--21).
Section, theorem, equation, and citation numbers are shared across the
volumes, and each volume includes the complete bibliography.

P.L.\ was partially supported by NSF grant DMS-2450004.
\end{authorsnote}
\begin{abstractpage}
\input{abstract}
\end{abstractpage}
\tableofcontents
\mainmatter

\input{sections/01-intro}
\input{sections/02-overview}

\part{Preliminaries}\label{part:prelim}
\input{sections/03-model}
\input{sections/04-spectral}

\part{Tools}\label{part:tools}
\input{sections/05-conditioning}
\input{sections/06-likelihood}
\input{sections/07-heat}
\input{sections/08-inequalities}
\input{sections/09-comparison}
\input{sections/10-process}
\input{sections/11-scores}
\input{sections/12-density}

\backmatter
\setlength{\bibsep}{3pt plus 1pt minus 1pt}

\input{references}
\end{document}

%% file: shared/trilogy-style.tex
\makeatletter

\usepackage{lmodern}
\usepackage[sc]{mathpazo}
\usepackage{bm}
\usepackage{microtype}
\microtypesetup{stretch=15,shrink=15}

\usepackage{geometry}
\allowdisplaybreaks[2]

\usepackage{enumitem}
\setlist{topsep=4pt plus 2pt minus 1pt,itemsep=2pt plus 1pt,parsep=0pt}
\setlist[itemize]{leftmargin=1.5em}
\setlist[enumerate]{leftmargin=2em}

\usepackage[newparttoc]{titlesec}
\usepackage{titletoc,fancyhdr}

\newcommand{\trilogy@spacedsc}[1]{{\scshape\textls[90]{\MakeLowercase{#1}}}}
\newcommand{\trilogy@headpar}{\rightskip=0pt plus 0.5\hsize\relax
  \parfillskip=0pt plus 0.5\hsize\relax\hyphenpenalty=10000\relax\exhyphenpenalty=10000\relax}

\titleformat{\part}[display]
  {\normalfont\centering}
  {\large\trilogy@spacedsc{\partname\ \thepart}}
  {22pt}
  {\fontsize{22}{28}\selectfont}
\assignpagestyle{\part}{empty}

\titleformat{\chapter}[display]
  {\normalfont\trilogy@headpar}
  {\trilogy@spacedsc{\chaptertitlename\ \thechapter}}
  {12pt}
  {\fontsize{20}{25}\selectfont}
\titleformat{name=\chapter,numberless}[display]
  {\normalfont\trilogy@headpar}
  {}
  {0pt}
  {\fontsize{20}{25}\selectfont\trilogy@starmark}
\titlespacing*{\chapter}{0pt}{12pt}{30pt}
\newcommand{\trilogy@starmark}[1]{#1\markboth{#1}{#1}}

\titleformat{\section}
  {\normalfont\fontsize{13.5}{17}\selectfont\bfseries\trilogy@headpar}{\thesection}{0.75em}{}
\titlespacing*{\section}{0pt}{22pt plus 4pt minus 2pt}{9pt plus 2pt}
\titleformat{\subsection}
  {\normalfont\normalsize\bfseries\trilogy@headpar}{\thesubsection}{0.75em}{}
\titlespacing*{\subsection}{0pt}{15pt plus 3pt minus 2pt}{6pt plus 1pt}
\titleformat{\paragraph}[runin]
  {\normalfont\normalsize\bfseries}{}{0pt}{}
\titlespacing*{\paragraph}{0pt}{9pt plus 2pt minus 1pt}{0.6em}

\newcommand{\shorthead}[2]{\expandafter\def\csname trilogy@sh@\detokenize{#1}\endcsname{#2}}
\newcommand{\trilogy@lookup}[1]{%
  \ifcsname trilogy@sh@\detokenize{#1}\endcsname
    \expandafter\let\expandafter\trilogy@headtext\csname trilogy@sh@\detokenize{#1}\endcsname
  \else
    \def\trilogy@headtext{#1}%
  \fi}
\newcommand{\trilogy@headfont}{\normalfont\small\itshape}
\DeclareRobustCommand{\trilogy@hd}[2]{%
  \ifx\relax#1\relax\else{\upshape#1}\hspace{0.8em}\fi#2}
\newsavebox{\trilogy@chapbox}
\newsavebox{\trilogy@secbox}
\newsavebox{\trilogy@cachedchapbox}
\newsavebox{\trilogy@cachedsecbox}
\newif\iftrilogy@headtoolong
\newif\iftrilogy@cachedheadtoolong
\let\trilogy@cachedheadkey\relax
\newcommand{\trilogy@computeheads}{%
  \trilogy@headtoolongfalse
  \sbox\trilogy@chapbox{\trilogy@headfont\nouppercase{\leftmark}}%
  \sbox\trilogy@secbox{}%
  \protected@edef\trilogy@l{\leftmark}%
  \protected@edef\trilogy@r{\rightmark}%
  \ifx\trilogy@r\@empty\else\ifx\trilogy@r\trilogy@l\else
    \sbox\trilogy@secbox{\trilogy@headfont\nouppercase{\rightmark}}%
  \fi\fi
  \dimen@=\wd\trilogy@chapbox\advance\dimen@ 4em\relax
  \ifdim\dimen@>\headwidth
    \sbox\trilogy@chapbox{\trilogy@headfont\@chapapp\ \thechapter}%
    \trilogy@headtoolongtrue
  \fi
  \dimen@=\wd\trilogy@chapbox\advance\dimen@\wd\trilogy@secbox\advance\dimen@ 8em\relax
  \ifdim\dimen@>\headwidth
    \sbox\trilogy@secbox{\trilogy@headfont
      \expandafter\let\csname trilogy@hd \endcsname\trilogy@hdnum\nouppercase{\rightmark}}%
  \fi}
\newcommand{\trilogy@heads}[1]{%
  \protected@edef\trilogy@headkey{%
    {\leftmark}{\rightmark}{\the\headwidth}%
    {\fontname\font}{\the\dimexpr1em\relax}{\thechapter}{\@chapapp}}%
  \ifx\trilogy@headkey\trilogy@cachedheadkey\else
    \trilogy@computeheads
    \global\setbox\trilogy@cachedchapbox=\copy\trilogy@chapbox
    \global\setbox\trilogy@cachedsecbox=\copy\trilogy@secbox
    \global\let\trilogy@cachedheadkey\trilogy@headkey
    \iftrilogy@headtoolong
      \global\trilogy@cachedheadtoolongtrue
    \else
      \global\trilogy@cachedheadtoolongfalse
    \fi
  \fi
  \setbox\trilogy@chapbox=\copy\trilogy@cachedchapbox
  \setbox\trilogy@secbox=\copy\trilogy@cachedsecbox
  \iftrilogy@cachedheadtoolong
    \ifx\relax#1\relax\else\PackageWarningNoLine{trilogy-style}{Running head too long on
      page \thepage; give the chapter a \string\shorthead}\fi
  \fi}
\newcommand{\trilogy@hdnum}[2]{\ifx\relax#1\relax\else\S\,{\upshape#1}\fi}

\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\normalfont\small\thepage}%
  }
\renewcommand{\chaptermark}[1]{\trilogy@lookup{#1}%
  \markboth{\trilogy@hd{\ifnum\c@secnumdepth>\m@ne\if@mainmatter\thechapter\fi\fi}{\trilogy@headtext}}{}}
\renewcommand{\sectionmark}[1]{\trilogy@lookup{#1}%
  \markright{\trilogy@hd{\ifnum\c@secnumdepth>\z@\thesection\fi}{\trilogy@headtext}}}

\contentsmargin{2.2em}
\titlecontents{part}[0pt]
  {\addvspace{16pt plus 2pt}\normalfont}
  {\trilogy@spacedsc{\partname\ \thecontentslabel}\hspace{1em}}
  {}
  {\hfill\contentspage}
  [\addvspace{4pt}]
\titlecontents{chapter}[2.2em]
  {\addvspace{7pt plus 1pt}\normalfont}
  {\contentslabel{2.2em}}
  {\hspace*{-2.2em}}
  {\hfill\contentspage}
\titlecontents{section}[4.8em]
  {\normalfont\small}
  {\contentslabel{2.6em}}
  {\hspace*{-2.6em}}
  {\titlerule*[0.9em]{.}\contentspage}

\indexsetup{othercode={\small\raggedcolumns\maxbalancingoverflow=\z@}}
\@ifpackageloaded{natbib}{%
}{}

\newlength{\trilogyenvskip}
\newtheoremstyle{plain}{\trilogyenvskip}{\trilogyenvskip}
  {\itshape}{}{\bfseries}{.}{0.5em}{}
\newtheoremstyle{definition}{\trilogyenvskip}{\trilogyenvskip}
  {\normalfont}{}{\bfseries}{.}{0.5em}{}
\newtheoremstyle{remark}{\trilogyenvskip}{\trilogyenvskip}
  {\normalfont}{}{\itshape}{.}{0.5em}{}

\newcommand{\trilogynote}[2]{\par\addvspace{5pt plus 1pt}\noindent{\itshape #1}\enspace #2\par}

\newcommand{\usedin}[1]{\trilogynote{Used in:}{#1}}

\usepackage[font=small,labelsep=period,skip=8pt]{caption}

\usepackage{etoolbox}
\patchcmd{\@footnotetext}{\footnotesize}{\small}{}{}

\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={},pdfpagemode=UseNone,pdfdisplaydoctitle=true,
  pdfstartview={FitH \hypercalcbp{\paperheight}}}

\makeatother

%% file: macros.tex
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\osc}{osc}
\DeclareMathOperator{\Ent}{Ent}
\DeclareMathOperator{\Law}{Law}
\DeclareMathOperator{\KL}{KL}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Lip}{Lip}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cE}{\mathcal E}
\newcommand{\cI}{\mathcal I}
\newcommand{\cN}{\mathcal N}
\newcommand{\cV}{\mathcal V}
\newcommand{\Sph}{S_N}
\newcommand{\T}{\mathsf T}
\newcommand{\ip}[2]{\langle#1,#2\rangle}

\makeatletter
\newcommand{\aliaslabel}[2]{\AtEndDocument{\if@filesw
\immediate\write\@auxout{\unexpanded{\global\expandafter\let\csname r@#1\expandafter\endcsname\csname r@#2\endcsname}}%
\immediate\write\@auxout{\unexpanded{\global\expandafter\let\csname r@#1@cref\expandafter\endcsname\csname r@#2@cref\endcsname}}%
\fi}}
\makeatother

%% file: abstract.tex
We study the Langevin dynamics of the spherical Sherrington--Kirkpatrick model, the diffusion on the sphere of radius $\sqrt N$ in $\mathbb R^N$ that is reversible with respect to the Gibbs measure with density proportional to $\exp(\beta x^{\mathsf T}Wx/\sqrt2)$, where $W$ is an $N\times N$ matrix from the Gaussian orthogonal ensemble. The dynamics is started from the uniform distribution on the sphere, independently of $W$. We determine the asymptotic quenched total-variation distance to equilibrium as a function of time in the fixed-temperature, mesoscopic, critical-window, and infinite-temperature crossover regimes described below, with convergence in probability or in distribution with respect to $W$. Let $\beta_c=1/\sqrt2$ be the critical inverse temperature. For $\beta<\beta_c$ there is cutoff with a Gaussian profile at fixed $\beta\in(0,\beta_c)$, along every mesoscopic approach of $\beta$ to $\beta_c$ from below, and in the infinite-temperature crossover when $N\beta_N^2\to\infty$; when $N\beta_N^2$ stays bounded, the distance relaxes over bounded times and there is no cutoff. At fixed $\beta\in(0,\beta_c)$ the mixing time is $(\log N-(3/2)\log\log N+O(1))/(4(1-\sqrt2\beta)^2)$, and the correction $-(3/2)\log\log N$ comes from the edge of the spectrum of $W$. For $\beta>\beta_c$, at fixed $\beta$ and along every mesoscopic approach to $\beta_c$ from above, there is cutoff at a time set by the gap between the two largest eigenvalues of $W$, of order $N^{2/3}\log N$ at fixed $\beta$. The profile is the total-variation distance between a standard Gaussian variable and its sum with an independent Cauchy variable; the Cauchy variable is the ratio of the first two eigencoordinates at an early stage of the evolution. In the critical window $\sqrt2\beta=1+\sigma N^{-1/3}$, the distance at time $N^{2/3}s$ converges in distribution to a random profile determined by the Airy point process, and there is no cutoff. As $\sigma\to\pm\infty$, this profile, suitably recentered and rescaled, converges to the profiles of the two mesoscopic regimes.

%% file: sections/01-intro.tex
\chapter{Introduction}\label{sec:intro}

The spherical Sherrington--Kirkpatrick model is the simplest mean-field spin glass. Its configurations are points $x$ of the sphere $S_N=\{x\in\R^N:|x|^2=N\}$, and its energy is a quadratic form in $x$ whose coefficients form a random symmetric matrix, so that its equilibrium can be analyzed exactly through the spectrum of that matrix. The Langevin diffusion on $S_N$ that is reversible with respect to the Gibbs measure has been studied in physics for more than forty years, mostly through the evolution of observables such as the energy and two-time correlation functions in the limit of infinite system size.

The goal of this paper is to describe how the law of this diffusion approaches equilibrium when the dimension $N$ is large and the disorder is fixed. We start the dynamics from the uniform distribution on $S_N$, independently of the disorder, and measure its distance to the Gibbs measure in total variation. We determine the asymptotic behavior of this distance as a function of time at fixed temperatures above and below the critical one, in the crossover to infinite temperature, along every mesoscopic approach to the critical temperature from either side, and in the critical window. In the regimes treated here outside the critical window we find cutoff, except in the part of the crossover to infinite temperature where $N\beta^2$ stays bounded; there the distance relaxes over bounded times. In each case we identify the center and the window of the transition and its limiting shape, which we call the mixing profile. In the critical window the mixing profile is random and determined by the edge of the spectrum of the disorder, and there is no cutoff. We also show that the critical mixing profiles match those of the two mesoscopic regimes far from the critical temperature.

\section{The model and its Langevin dynamics}\label{sec:intro-background}

\paragraph{Spherical models.}
Berlin and Kac introduced the spherical model of a ferromagnet in \cite{BerlinKac1952}, in which the Ising spins of a lattice model are replaced by real variables subject to a single constraint on the sum of their squares. Lewis and Wannier considered the mean spherical model, in which this constraint holds only in expectation \cite[(1)--(2), p.~683]{LewisWannier1952}, and Stanley identified the spherical model with the limit of classical vector spin models as the number of spin components tends to infinity \cite{Stanley1968}. Sherrington and Kirkpatrick introduced the mean-field Ising spin glass with independent Gaussian couplings \cite{SherringtonKirkpatrick1975}. Kosterlitz, Thouless, and Jones introduced its spherical version, whose couplings form a random symmetric matrix, and solved its thermodynamics through the spectrum of that matrix \cite{KosterlitzThoulessJones1976}.

We use the following normalization. Let $W_N$ be an $N\times N$ matrix from the Gaussian orthogonal ensemble (GOE), that is, a real symmetric matrix whose entries on and above the diagonal are independent with $W_{ij}\sim\cN(0,(1+\ind_{\{i=j\}})/N)$ for $i\le j$. Let $\lambda_1\ge\lambda_2\ge\dots\ge\lambda_N$ be its eigenvalues, and let $\nu_N$ be the uniform probability measure on $S_N$. For an inverse temperature $\beta\ge0$ we define the Hamiltonian and the Gibbs measure by
\begin{equation}\label{eq:intro-gibbs}
H_N(x)=\frac{x^\T W_Nx}{\sqrt2},\qquad
\pi_{N,c}(dx)=\frac1{Z_{N,c}}e^{\beta H_N(x)}\,\nu_N(dx)=\frac1{Z_{N,c}}e^{(c/2)x^\T W_Nx}\,\nu_N(dx),
\end{equation}
where $Z_{N,c}$ is the normalizing constant and $c=\sqrt2\,\beta$. Throughout the paper we parameterize the temperature by the rescaled inverse temperature $c$, so that increasing $c$ lowers the temperature. The critical value is $c=1$, that is, $\beta_c=1/\sqrt2$. Since its density with respect to $\nu_N$ is the exponential of a quadratic form, $\pi_{N,c}$ is a Bingham distribution \cite{Bingham1974}. Because $-W_N$ has the same law as $W_N$, negative inverse temperatures lead to the same results with the roles of the top and the bottom of the spectrum exchanged, and it suffices to consider $\beta\ge0$.

We work in an orthonormal eigenbasis of $W_N$ and write $x_1,\dots,x_N$ for the coordinates in this basis, the eigencoordinates. The Gibbs measure has the following Gaussian representation. Let $z>c\lambda_1$ be the unique solution of
\begin{equation}\label{eq:intro-multiplier}
\frac1N\sum_{i=1}^N\frac1{z-c\lambda_i}=1,
\end{equation}
and set $p_i=z-c\lambda_i$ and $q_i=1/p_i$. Since $-\sum_ip_ix_i^2/2=-zN/2+(c/2)\sum_i\lambda_ix_i^2$ on $S_N$, the density of a centered Gaussian vector with independent coordinates of variances $q_1,\dots,q_N$ is proportional to the Gibbs density on $S_N$. The gradient of $|x|^2$ has constant length on $S_N$, and it follows that $\pi_{N,c}$ is the law of this Gaussian vector conditioned on $|x|^2=N$, where the choice of $z$ in \eqref{eq:intro-multiplier} makes the expected squared norm of the unconditioned vector equal to $N$. The numbers $z$, $p_i$, and $q_i$ are the Lagrange multiplier, the precisions, and the variances of \cref{def:model-multiplier}. Equation \eqref{eq:intro-multiplier} is the saddle-point equation in the solution of Kosterlitz, Thouless, and Jones \cite{KosterlitzThoulessJones1976}; see \cite[Lemma~1.3]{BaikLee2016} for a modern account of their contour-integral formula for $Z_{N,c}$. The representation of Bingham distributions by conditioned Gaussian vectors is classical in directional statistics \cite{KumeWood2005}, and for spherical models it appears in \cite[Proposition~2.7]{AruKorzhenkova2024} and, in the critical regime of the present model, in \cite[Section~1.2]{DuHuang2026}.

As $N\to\infty$, the empirical spectral measure of $W_N$ converges to the semicircle law $\rho_{\mathrm{sc}}(\lambda)\,d\lambda=(2\pi)^{-1}\sqrt{4-\lambda^2}\,d\lambda$ on $[-2,2]$ \cite{Wigner1955,Wigner1958}; for convergence in probability in the present normalization, see \cite[Theorem~2.1.1, p.~7]{AndersonGuionnetZeitouni2010}. Also, $\lambda_1$ converges to $2$ by the edge estimates recalled in \cref{sp-goe-rigidity}. For $c<1$ we have $z\to1+c^2$ and the smallest precision $d=p_1=z-c\lambda_1$ converges to $(1-c)^2$, so that all variances $q_i$ remain bounded. For $c>1$ we have $d\to0$, and the first eigencoordinate carries a macroscopic fraction of the squared norm under $\pi_{N,c}$, in the sense that $x_1^2/N\to1-1/c$ in probability. This is the condensation of the spherical model onto the top eigenvector \cite{KosterlitzThoulessJones1976}, \cite[Section~III]{CugliandoloDean1995}. At low temperature the Gibbs measure is therefore concentrated on two antipodal regions in which $x_1$ is close to $\sqrt{(1-1/c)N}$ or to $-\sqrt{(1-1/c)N}$. The free energy has a phase transition at $c=1$ \cite{KosterlitzThoulessJones1976}; we refer to \cite{CrisantiSommers1992} for the replica analysis of general spherical $p$-spin models and to \cite{Talagrand2006} for a proof of the free-energy formula for spherical models with even interactions, which include the present one.

\paragraph{Langevin dynamics.}
The Langevin dynamics of the model is the diffusion on $S_N$ with generator
\begin{equation}\label{eq:intro-generator}
L=\Delta_{S_N}+\beta\,\nabla_{S_N}H_N\cdot\nabla_{S_N},
\end{equation}
where $\Delta_{S_N}$ and $\nabla_{S_N}$ are the Laplace--Beltrami operator and the gradient on $S_N$. Its noise coefficient is $\sqrt2$, and it is reversible with respect to $\pi_{N,c}$. We write $(P_t)_{t\ge0}$ for its semigroup, so that $\nu_NP_t$ is the law at time $t$ of the diffusion started from the uniform distribution. In the eigenbasis the drift is linear apart from the term that keeps the process on the sphere. However, the noise is projected onto the tangent space of $S_N$, and for finite $N$ the eigencoordinates are coupled and are not independent Ornstein--Uhlenbeck processes.

This dynamics has a long history in physics. Shukla and Singh studied relaxation in the spherical spin-glass model \cite{ShuklaSingh1981}. Ciuchi and de Pasquale studied nonlinear relaxation and ergodicity breaking in random anisotropy spin glasses with many spin components \cite{CiuchiDePasquale1988}. Cugliandolo and Dean solved the dynamics completely in the thermodynamic limit, for quenches from high temperature and for more general temperature protocols \cite{CugliandoloDean1995}. They diagonalized the coupling matrix and reduced the spherical constraint to a scalar Volterra equation for a time-dependent Lagrange multiplier \cite[(II.2)--(II.7)]{CugliandoloDean1995}, and from its solution they computed correlation and response functions and showed that the dynamics ages at low temperature. Zippold, K\"uhn, and Horner refined the time scales that separate stationary relaxation from aging and compared the model with spherical ferromagnets \cite[Sections~III--IV]{ZippoldKuhnHorner2000}. Cugliandolo and Kurchan developed a microscopic aging analysis for spherical $p>2$ spin glasses after taking the thermodynamic limit \cite[Introduction]{CugliandoloKurchan1993}, and the quadratic model behaves like a coarsening system \cite[Section~IV.C]{CugliandoloKurchanPeliti1997}. Caltagirone, Parisi, and Rizzo computed the off-equilibrium correlations at the critical temperature \cite[Section~III]{CaltagironeParisiRizzo2013}. On the mathematical side, Ben Arous, Dembo, and Guionnet proved aging for the Langevin dynamics of the spherical Sherrington--Kirkpatrick model with a soft spherical constraint \cite{BenArousDemboGuionnet2001}. The same authors derived rigorously the Cugliandolo--Kurchan equations for the correlation and response functions of spherical spin glasses with a soft spherical constraint \cite[Theorem~1.2]{BenArousDemboGuionnet2006}. Dembo, Guionnet, and Mazza obtained the limit of these equations under the hard spherical constraint \cite[Proposition~1.1]{DemboGuionnetMazza2007}, and proved that at sufficiently high temperature the solutions converge to a stationary pair that satisfies the fluctuation-dissipation relation and decays exponentially \cite[Theorem~1.3]{DemboGuionnetMazza2007}. These analyses take the thermodynamic limit first and then study the resulting correlation and response functions, including their long-time behavior.

Finite-size effects enter through the edge of the spectrum. Rodgers and Moore identified the first-gap barrier between the two antipodal low-temperature regions \cite[Section~2, (25)--(26)]{RodgersMoore1989}; see also \cite[Section~4]{FyodorovPerretSchehr2015}. Fyodorov, Perret, and Schehr showed that at zero temperature the relaxation crosses over at times of order $N^{2/3}$ from the algebraic decay of the thermodynamic limit to an exponential decay governed by the random gap $\lambda_1-\lambda_2$, in a regime where observables are no longer self-averaging \cite[Section~3.1]{FyodorovPerretSchehr2015}. Barbier, de Freitas Pimenta, Cugliandolo, and Stariolo studied these finite-size effects further, including the escape from initial conditions concentrated near saddle points \cite{BarbierDeFreitasPimentaCugliandoloStariolo2021}. For gradient descent on the sphere started from the uniform distribution, which is the dynamics at zero temperature, Yu showed that the time needed to reach a fixed overlap with an extreme eigenvector lies between orders $N^{2/3}$ and $N^{2/3}\log N$ with probability at least $1-\delta$, for each fixed $\delta>0$ \cite[Section~3, Theorem~3.3]{Yu2024}. That result concerns a hitting time, while our results concern the law of the diffusion at positive temperature in total variation. In an approximation that neglects finite-size fluctuations of the spectral density, Cugliandolo, Dean, and Yoshino found a relaxation time of order $N(\beta-\beta_c)$ for the linear susceptibility at low temperature \cite[Sections~1.1 and~4.3]{CugliandoloDeanYoshino2007}.

\paragraph{The question.}
In this paper we study the law of the diffusion itself at finite $N$. We start the diffusion from $\nu_N$, independently of $W_N$, and measure its distance to equilibrium by
\begin{equation}\label{eq:intro-distance}
D_N(t)=\|\nu_NP_t-\pi_{N,c}\|_{\TV},\qquad\text{where }\|\mu-\eta\|_{\TV}=\sup_A|\mu(A)-\eta(A)|
\end{equation}
and the supremum is over Borel sets $A\subset S_N$. We ask how $D_N(t)$ behaves as a function of $t$ when $N$ is large, and how the answer depends on the temperature.

We comment on three features of this formulation. First, total variation controls the law of the entire configuration, so that once $D_N(t)$ is small the law of every measurable observable is close to its equilibrium law, including observables that depend on all $N$ coordinates; it is also the standard distance in the theory of mixing times \cite{LevinPeres2017}. Second, the uniform distribution is the Gibbs measure at $\beta=0$, and the dynamics started from $\nu_N$ describes a quench from infinite temperature. In the eigenbasis a uniform point has coordinates $\sqrt N\,g_i/|g|$, where $g_1,\dots,g_N$ are independent standard Gaussian variables. Several of the computations cited above instead model the quench by giving every eigenmode the same deterministic initial amplitude \cite[(III.1)]{CugliandoloDean1995}, \cite[(6)]{FyodorovPerretSchehr2015}, \cite[(12)]{BarbierDeFreitasPimentaCugliandoloStariolo2021}. For a fixed matrix this is a different initial condition, and \cref{sec:intro-discussion} explains why the difference matters at low temperature. Third, the law $\nu_NP_t$ is averaged over the initial point and the Brownian motion but not over the disorder, so that $D_N(t)$ is a random variable that depends on $W_N$ only, and our results are statements in probability or in distribution with respect to $W_N$.

\section{Cutoff and limit profiles}\label{sec:intro-cutoff}

Diaconis and Shahshahani \cite{DiaconisShahshahani1981} and Aldous \cite{Aldous1983} found the cutoff phenomenon in their analysis of card shuffling and random walks on groups, and Aldous and Diaconis named it \cite{AldousDiaconis1986}; we refer to \cite{Diaconis1996} and \cite[Chapter~18]{LevinPeres2017} for surveys. Given a sequence of Markov processes, let $t_N(\varepsilon)$ be the first time at which the distance to equilibrium is at most $\varepsilon$. Ratios of mixing times are set to $1$ when their denominator is zero. In the deterministic setting, there is cutoff if $t_N(1-\varepsilon)>0$ for all sufficiently large $N$ and $t_N(\varepsilon)/t_N(1-\varepsilon)\to1$ for every $\varepsilon\in(0,1/2)$, which means that the distance drops from close to one to close to zero over a window of time that is much shorter than the mixing time. A finer question asks for a limit profile, which consists of a center $T_N$, a window $w_N$ with $w_N/T_N\to0$, and a function $P$ such that the distance at time $T_N+w_Nu$ converges to $P(u)$ for every $u\in\R$.

Limit profiles are known for few processes. Diaconis, Graham, and Morrison studied the random walk on the hypercube $\{0,1\}^n$ that at each step stays put or flips one of the $n$ coordinates, each with probability $1/(n+1)$. They proved in \cite[Theorem~1]{DiaconisGrahamMorrison1990} that its distance to the uniform distribution at time $(n\log n)/4+un$ converges to
\begin{equation}\label{eq:intro-Psi}
\Psi(u)=2\Phi\bigl(e^{-2u}/2\bigr)-1,
\end{equation}
where $\Phi$ is the standard normal distribution function. The function $\Psi(u)$ is the total-variation distance between $\cN(e^{-2u},1)$ and $\cN(0,1)$, and it is also the profile in our results at high temperature. Bayer and Diaconis found the profile of the riffle shuffle \cite[Theorem~4]{BayerDiaconis1992}, and Lacoin found that of the simple exclusion process on the circle \cite[Theorem~2.1]{Lacoin2016}. Teyssier showed that the profile of random transpositions is a total-variation distance between two Poisson laws \cite[Theorem~1.1]{Teyssier2020}, and Nestoridi and Olesker-Taylor developed a general method for the profiles of reversible Markov chains \cite{NestoridiOleskerTaylor2022}.

Cutoff is also known for many diffusions. Saloff-Coste \cite[Theorems~2.1 and~4.2]{SaloffCoste1994} and M\'eliot \cite[Theorem~6]{Meliot2014} studied Brownian motion on spheres and other compact symmetric spaces, and Lachaud proved cutoff for samples of independent Ornstein--Uhlenbeck processes \cite[Propositions~1--2]{Lachaud2005}. Boursier, Chafa\"i, and Labb\'e proved it for the Dyson Ornstein--Uhlenbeck process \cite{BoursierChafaiLabbe2023} and computed exact profiles for Ornstein--Uhlenbeck processes \cite[Lemma~3.4]{BoursierChafaiLabbe2023}. Barrera and Jara \cite{BarreraJara2016,BarreraJara2020} studied total-variation cutoff for small Gaussian perturbations of attracting dynamical systems, where the profile is obtained through a Gaussian approximation \cite[Theorem~2.2]{BarreraJara2020}. For small L\'evy perturbations, Barrera, H\"ogele, and Pardo treated Ornstein--Uhlenbeck systems in Wasserstein distance \cite[Section~3]{BarreraHogelePardo2021a} and nonlinear Langevin systems with layered stable noise in total variation \cite[Section~1]{BarreraHogelePardo2021b}. Chen and Saloff-Coste gave cutoff criteria for maximum $L^p$ distances with $1<p<\infty$ \cite[Theorem~4.2]{ChenSaloffCoste2008}. Salez treated nonnegatively curved Markov chains \cite[Theorem~1]{Salez2024} and obtained a total-variation criterion of product-condition type for nonnegatively curved diffusions started from deterministic points \cite[Theorem~1 and Corollary~1]{Salez2026}. Chafa\"i and Fathi proved cutoff under a rigidity condition relating curvature and spectral gap \cite[Corollaries~1.3--1.4]{ChafaiFathi2025}, and Pedrotti and Salez bounded the total-variation window through Poincar\'e constants of the evolving laws, which allows arbitrary initial distributions \cite[Theorem~1]{PedrottiSalez2026}. These criteria do not determine the profiles studied here.

Mixing across a phase transition is best understood for the Curie--Weiss model. Levin, Luczak, and Peres proved that the Glauber dynamics of the mean-field Ising model has cutoff at high temperature and mixes in a time of order $n^{3/2}$ at the critical temperature, while at low temperature it mixes exponentially slowly and a dynamics restricted to configurations of nonnegative magnetization mixes rapidly \cite[Theorems~1--3 and Section~5]{LevinLuczakPeres2010}. Ding, Lubetzky, and Peres determined the mixing time through the critical window and along both mesoscopic approaches to it, which are governed by the parameter $n\delta^2$ where $\delta$ is the distance to the critical temperature \cite[Theorems~1--3]{DingLubetzkyPeres2009a}. In \cite[Theorem~1]{DingLubetzkyPeres2009b} they showed that at low temperature a censored dynamics, which removes the bottleneck created by the sign of the magnetization, has cutoff. Cuff, Ding, Louidor, Lubetzky, Peres, and Sly analyzed the mean-field Potts model, whose dynamical transition differs from its equilibrium transition \cite{CuffDingLouidorLubetzkyPeresSly2012}. In this paper we obtain a picture of the same kind for a disordered model, with two differences: the mesoscopic parameter is $N\delta^3$ instead of $n\delta^2$, and in the critical window the profile is random, since it depends on the edge of the spectrum of $W_N$.

The mixing time also depends on the initial distribution. Lubetzky and Sly showed that the one-dimensional stochastic Ising model started from the uniform distribution mixes in half the time needed from almost every fixed initial configuration \cite[Theorem~2]{LubetzkySly2016}; see also \cite{Hermon2015} for cutoff from given initial distributions. The quantity $D_N(t)$ concerns the law obtained by averaging over the initial point, which can be much closer to equilibrium than the law started from a typical fixed point. Our results therefore do not describe worst-case mixing (see \cref{sec:intro-discussion}).

\section{Main results}\label{sec:intro-results}

\subsection*{Definitions}

Throughout, $W_N$ is a GOE matrix and the initial distribution is $\nu_N$, independent of $W_N$. The rescaled inverse temperature may depend on $N$, in which case we write $c_N$ and evaluate $D_N$, $\pi_{N,c_N}$, and the quantities below at $c=c_N$; the temperature sequences need not be monotone. Convergence in probability and in distribution refers to the randomness of $W_N$, and $X_N=o_{\PP}(1)$ means that $X_N\to0$ in probability. By the contraction property of Markov semigroups, $D_N(t)$ is nonincreasing in $t$. The mixing time at accuracy $\varepsilon\in(0,1)$ is
\begin{equation*}
t_N(\varepsilon)=\inf\{t\ge0:D_N(t)\le\varepsilon\}.
\end{equation*}
We say that $D_N$ has cutoff profile $P$ with center $T_N$ and window $w_N$, which may be random, if $w_N/T_N\to0$ in probability and
\begin{equation*}
\sup_{u\in K}\bigl|D_N(T_N+w_Nu)-P(u)\bigr|\to0
\end{equation*}
in probability for every compact set $K\subset\R$ (\cref{def:model-profiles}). In this random setting, cutoff also requires $\PP(t_N(1-\varepsilon)>0)\to1$ for every $\varepsilon\in(0,1/2)$. In every supremum of this kind we restrict to offsets $u$ for which the evaluation time $T_N+w_Nu$ is nonnegative, as in \cref{def:model-cutoff}; equivalently, we set $D_N(t)=D_N(0)$ for $t<0$. Since $w_N/T_N\to0$ in probability, either convention changes nothing in the limit. If $P$ is continuous and decreases strictly from $1$ to $0$, then \cref{hp-monotone-profile-transfer} implies that $(t_N(\varepsilon)-T_N)/w_N\to P^{-1}(\varepsilon)$ in probability for every $\varepsilon\in(0,1)$, and in particular that there is cutoff. More generally, a mixing profile is a limit of the functions $u\mapsto D_N(T_N+w_Nu)$, or of $s\mapsto D_N(b_Ns)$ for a time scale $b_N$. The critical mixing profiles below are random, and they are not cutoff profiles.

Besides the function $\Psi$ in \eqref{eq:intro-Psi}, we need the profiles
\begin{equation}\label{eq:intro-V}
\begin{aligned}
\cV(u)&=\bigl\|\Law(G+e^{-2u}C)-\Law(G)\bigr\|_{\TV},\\
\cV_\theta(u)&=\bigl\|\Law(G+\sqrt{2\theta}\,e^{-2u}C)-\Law(G)\bigr\|_{\TV},
\end{aligned}
\end{equation}
where $G$ is a standard Gaussian variable, $C$ is an independent standard Cauchy variable, and $\theta>0$. The law of $G+aC$ is the convolution of a Gaussian and a Cauchy law, and its density is a Voigt profile \cite{Voigt1912}, \cite[Section~7.19]{OlverLozierBoisvertClark2010}. Both $\Psi$ and $\cV$ are continuous and decrease strictly from $1$ at $-\infty$ to $0$ at $+\infty$ (\cref{cq-jp-strict-profile-monotonicity-and-exact-accuracy-offsets}), and $\cV_\theta(u)=\cV(u-\log(2\theta)/4)$. Solving $\Psi(u)=\varepsilon$, we find $\Psi^{-1}(\varepsilon)=-\log\bigl(2\Phi^{-1}((1+\varepsilon)/2)\bigr)/2$.

At low temperature we use the scaled eigenvalue gaps $a_i$ and the top fraction $\theta_N$ of \cref{sec:model-equilibrium}, given by
\begin{equation}\label{eq:intro-gaps}
a_i=\frac c2(\lambda_1-\lambda_i),\qquad
\theta_N=1-\frac1N\sum_{i=2}^N\frac1{2a_i}.
\end{equation}
Since $c\lambda_1|x|^2/2$ is constant on $S_N$, we have $\pi_{N,c}(dx)\propto\exp(-\sum_{i\ge2}a_ix_i^2)\,\nu_N(dx)$. A centered Gaussian vector $(x_2,\dots,x_N)$ with variances $(2a_i)^{-1}$ has expected squared norm $(1-\theta_N)N$, which is why $\theta_N$ approximates the squared projection $x_1^2/N$ of $x/\sqrt N$ onto the top eigenvector under $\pi_{N,c}$. For fixed $c>1$ we have $\theta_N\to1-1/c$ in probability, and for $c_N=1+\epsilon_N$ with $\epsilon_N\to0$ and $N\epsilon_N^3\to\infty$ we have $\theta_N/\epsilon_N\to1$ in probability (\cref{sec:spectral}). The convergence \eqref{eq:intro-airy} of the top eigenvalues of $W_N$ to the Airy point process, stated below, implies that $N^{2/3}a_2$ converges in distribution to a positive random variable.

At high temperature we use a deterministic evolution of variances, defined for a fixed matrix $W_N$ and $c\ge0$. Let $v_1(t),\dots,v_N(t)$ solve
\begin{equation}\label{eq:intro-covariance}
v_i'(t)=2+2\bigl(c\lambda_i-z(t)\bigr)v_i(t),\qquad v_i(0)=1,\qquad
z(t)=1+\frac1N\sum_{j=1}^Nc\lambda_jv_j(t).
\end{equation}
These are the variances at time $t$ of the linear system $dx_i=(c\lambda_i-z(t))x_i\,dt+\sqrt2\,dB_i$ with independent standard Gaussian initial values, in which the spherical constraint holds only in expectation because the choice of $z(t)$ keeps $\sum_iv_i(t)=N$. Cugliandolo and Dean solved this system in the thermodynamic limit through the scalar Volterra equation mentioned above \cite[(II.4)--(II.7)]{CugliandoloDean1995}. As $t\to\infty$, $z(t)$ converges to the Lagrange multiplier $z$ and $v_i(t)$ converges to $q_i$. The Gaussian law with variances $v_i(t)$ conditioned on $S_N$ is the Bingham comparison law $\mu_t$ at time $t$, defined in \cref{def:heat-covariance}. Its distance to $\pi_{N,c}$ is governed by the relative errors and by the information of $v(t)$ relative to $q$ (\cref{def:model-information}),
\begin{equation}\label{eq:intro-information}
e_i(t)=\frac{v_i(t)}{q_i}-1,\qquad \cI_N(t)=\frac12\sum_{i=1}^Ne_i(t)^2.
\end{equation}

\subsection*{Away from the critical window}

Our first result gives the profiles in the regimes treated here outside the critical window. Each of its five cases has its own section, and \cref{tab:intro-regimes} below summarizes the results.

\begin{theorem}[Cutoff profiles away from the critical window]\label{thm:intro-main}
Suppose that the rescaled inverse temperatures $c_N$ satisfy one of the conditions \textup{(1)}--\textup{(5)} below, and let $P$, $T_N$, and $w_N$ be the profile, the center, and the window given there. Then $w_N/T_N\to0$ in probability, and for every compact set $K\subset\R$ and every $\varepsilon\in(0,1)$,
\begin{equation}\label{eq:intro-main}
\sup_{u\in K}\bigl|D_N(T_N+w_Nu)-P(u)\bigr|\to0,\qquad
\frac{t_N(\varepsilon)-T_N}{w_N}\to P^{-1}(\varepsilon)
\end{equation}
in probability. In particular, there is cutoff.
\begin{enumerate}
\item[\textup{(1)}] \emph{Infinite-temperature crossover.} Let $c_N\to0$ and $J_N=Nc_N^2\to\infty$. Then $P=\Psi$, $w_N=1$, and $T_N=\tau_N$, where $\tau_N=\inf\{t\ge0:\cI_N(t)\le1\}$ if $\cI_N(0)>1$ and $\tau_N=1$ otherwise; with probability tending to one, $\cI_N(0)>1$ and $\tau_N$ is the only solution of $\cI_N(t)=1$ in $[0,\infty)$. Here $\cI_N$ is the information \eqref{eq:intro-information} at $c=c_N$. Further, let $h_N=(c_N/4)\log J_N$ and
\begin{equation*}
\mathcal B(h)=\frac12\int_{-2}^2e^{4h\lambda}\rho_{\mathrm{sc}}(\lambda)\,d\lambda=\frac{I_1(8h)}{8h},
\end{equation*}
where $I_1$ is the modified Bessel function of the first kind, and the quotient at $h=0$ is defined by continuous extension, with $\mathcal B(0)=1/2$. If $(h_N)$ is bounded, then $\tau_N=\bigl(\log J_N+\log\mathcal B(h_N)\bigr)/4+o_{\PP}(1)$. If $h_N\to\infty$, then $\tau_N-T_N'\to0$ in probability, where $T_N'$ is the center in \textup{(2)} evaluated at $c=c_N$, and \eqref{eq:intro-main} also holds with $T_N=T_N'$ and $w_N=(1-c_N)^{-2}$.
\item[\textup{(2)}] \emph{Fixed high temperature.} Let $c_N=c\in(0,1)$. Then $P=\Psi$, $w_N=1/g$ with $g=(1-c)^2$, and
\begin{equation*}
T_N=\frac{\log N-\frac32\log\log N+\log A_c}{4g},\qquad
A_c=\frac{\sqrt c\,(1-c)^3}{4\sqrt\pi\,(1+c)^2}.
\end{equation*}
\item[\textup{(3)}] \emph{Approach to the critical temperature from above.} Let $c_N=1-\delta_N$, where $\delta_N\to0$ and $M_N=N\delta_N^3\to\infty$. Then $P=\Psi$, $w_N=\delta_N^{-2}$, and
\begin{equation*}
T_N=\frac{\log M_N-\frac32\log\log M_N+\log B_{c_N}}{4\delta_N^2},\qquad
B_c=\frac{\sqrt c}{4\sqrt\pi\,(1+c)^2}.
\end{equation*}
\item[\textup{(4)}] \emph{Approach to the critical temperature from below.} Let $c_N=1+\epsilon_N$, where $\epsilon_N>0$, $\epsilon_N\to0$, and $N\epsilon_N^3\to\infty$. Then $P=\cV$, $w_N=a_2^{-1}$, and
\begin{equation*}
T_N=\begin{cases}
\dfrac{\log(2\theta_NNa_2)}{4a_2},&\theta_N>0\text{ and }2\theta_NNa_2>1,\\[4pt]
1,&\text{otherwise}.
\end{cases}
\end{equation*}
\item[\textup{(5)}] \emph{Fixed low temperature.} Let $c_N=c>1$. Then $P$, $w_N$, and $T_N$ are as in \textup{(4)}. Equivalently, with $\theta=1-1/c$, \eqref{eq:intro-main} holds with $\cV_\theta$ in place of $P$ and with $T_N''$ in place of $T_N$, where $T_N''=\log(Na_2)/(4a_2)$ if $Na_2>1$ and $T_N''=1$ otherwise. Further, $a_2t_N(\varepsilon)/\log N\to1/12$ in probability.
\end{enumerate}
For finitely many fixed temperatures in \textup{(2)} and \textup{(5)}, the conclusions hold simultaneously for the same matrices $W_N$.
\end{theorem}

The centers $\tau_N$ in case (1) and $T_N$, $T_N''$ in cases (4) and (5) are random. In case (1), $\tau_N$ is the first time at which $\cI_N(t)\le1$ on the event $\{\cI_N(0)>1\}$, and $\tau_N=1$ elsewhere (see \eqref{eq:inf-first-crossing}). On $\{\cI_N(0)>1\}$, we have $\cI_N(\tau_N)=1$, and this solution is unique with probability tending to one. In cases (4) and (5), the events on which the centers are set equal to $1$ have probability tending to zero, so that $T_N=\log(2\theta_NNa_2)/(4a_2)$ and $T_N''=\log(Na_2)/(4a_2)$ with probability tending to one. We prove case (1) in \cref{sec:infinite} (\cref{wf-goe-classification,wf-explicit-clocks}), case (2) in \cref{sec:hot-fixed} (\cref{hp-fixed-profile}), and case (3) in \cref{sec:hot-meso} (\cref{mgf-all-mesoscopic-profile}). Case (4) is proved in \cref{sec:cold-meso} (\cref{ccf-thm:full-profile,thm:coldm-goe,ccf-cor:accuracy-cutoff}), and case (5) in \cref{sec:cold-fixed} (\cref{cq-full-profile}).

When $Nc_N^2$ stays bounded, the uniform distribution and the Gibbs measure are not asymptotically singular, and the distance relaxes over a bounded time.

\begin{theorem}[Bounded-time relaxation near infinite temperature]\label{thm:intro-bounded}
Suppose that $c_N\to0$ and $\sqrt N\,c_N\to a\in[0,\infty)$. Then
\begin{equation*}
\sup_{t\ge0}\Bigl|D_N(t)-\Bigl(2\Phi\Bigl(\frac{ae^{-2t}}{2\sqrt2}\Bigr)-1\Bigr)\Bigr|\to0
\end{equation*}
in probability, and for every $\varepsilon\in(0,1)$,
\begin{equation*}
t_N(\varepsilon)\to\max\Bigl\{\frac12\log\frac{a}{2\sqrt2\,\Phi^{-1}((1+\varepsilon)/2)},\,0\Bigr\}
\end{equation*}
in probability, where the limit is zero if $a=0$. If $c_N=0$, then $\nu_N=\pi_{N,0}$ and $D_N(t)=0$ for all $t\ge0$.
\end{theorem}

\Cref{thm:intro-bounded} is part of \cref{wf-goe-classification}. Its limit is $2\Phi(\sqrt{I(t)}/2)-1$ with $I(t)=a^2e^{-4t}/2$, and $I(t)$ is the limit of the information $\cI_N(t)$ in \eqref{eq:intro-information}, because the initial information satisfies $\cI_N(0)=(Nc_N^2/2)(1+o_{\PP}(1))$ and decays at rate $4+O(c_N)$ (\cref{sec:infinite}). There is no cutoff in this regime.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}llll@{}}
\toprule
Rescaled inverse temperature & Center $T_N$ (leading order) & Window $w_N$ & Profile\\
\midrule
$c_N\to0$, $Nc_N^2\to a^2<\infty$ & \multicolumn{2}{l}{bounded relaxation time, no cutoff} & \cref{thm:intro-bounded}\\
$c_N\to0$, $Nc_N^2\to\infty$ & $\log(Nc_N^2)/4$ & $1$ & $\Psi$\\
$c\in(0,1)$ fixed & $\log N/(4(1-c)^2)$ & $(1-c)^{-2}$ & $\Psi$\\
$c_N=1-\delta_N$, $N\delta_N^3\to\infty$ & $\log(N\delta_N^3)/(4\delta_N^2)$ & $\delta_N^{-2}$ & $\Psi$\\
$c_N=1+\sigma N^{-1/3}$ & order $N^{2/3}$, no cutoff & --- & $F_\sigma$ (random)\\
$c_N=1+\epsilon_N$, $N\epsilon_N^3\to\infty$ & $\log(N\epsilon_N^3)/(12a_2)$ & $a_2^{-1}$ & $\cV$\\
$c>1$ fixed & $\log N/(12a_2)$ & $a_2^{-1}$ & $\cV$\\
\bottomrule
\end{tabular}
\caption{The regimes of \cref{thm:intro-main,thm:intro-bounded,thm:intro-critical}, from high to low temperature. The centers are given to leading order; the exact centers are in \cref{thm:intro-main}. At low temperature $a_2=c(\lambda_1-\lambda_2)/2$ is of order $N^{-2/3}$, and the center and the window are random at leading order, since $N^{2/3}a_2$ has a nondegenerate limit in distribution.}
\label{tab:intro-regimes}
\end{table}

\subsection*{The critical window}

In the critical window $c_N=1+\sigma N^{-1/3}$ we express our results through the Airy point process. Let $\chi_1<\chi_2<\cdots$ be the reflected GOE Airy point process, given by the eigenvalues of the stochastic Airy operator $-d^2/dx^2+x+2b'(x)$ on $L^2(0,\infty)$ with Dirichlet boundary condition at $0$, where $b'$ is white noise \cite[Section~2 and Theorem~1.1]{RamirezRiderVirag2011}. This is one random sequence, and for every fixed $k$ we have
\begin{equation}\label{eq:intro-airy}
\bigl(N^{2/3}(2-\lambda_i)\bigr)_{i=1}^k\Longrightarrow(\chi_i)_{i=1}^k
\end{equation}
in distribution \cite[Theorem~1.1]{RamirezRiderVirag2011}. The points $\chi_i$ are almost surely distinct and tend to infinity \cite[Proposition~3.5]{RamirezRiderVirag2011}. We write $\mathrm{TW}_1$ for the law of $-\chi_1$. By \eqref{eq:intro-airy} with $k=1$, $N^{2/3}(\lambda_1-2)$ converges in distribution to $\mathrm{TW}_1$, the GOE Tracy--Widom distribution \cite[Section~I and (53) in Section~VII]{TracyWidom1996}. We set $\Delta_i=\chi_i-\chi_1$ for $i\ge2$. Landon and Sosoe proved that the limit
\begin{equation*}
\Xi=\lim_{k\to\infty}\Bigl(\sum_{i=2}^k\frac1{\Delta_i}-\frac2\pi\Bigl(\frac{3\pi k}2\Bigr)^{1/3}\Bigr)
\end{equation*}
exists almost surely and that $N^{1/3}\bigl(N^{-1}\sum_{i\ge2}(\lambda_1-\lambda_i)^{-1}-1\bigr)$ converges in distribution to $\Xi$ \cite[Theorem~6.1]{LandonSosoe2022}. This is the regularized inverse-gap statistic of \cref{sp-raw-gap-resolvent}. Du and Huang showed that the function
\begin{equation}\label{eq:intro-saddle}
\mathscr S(x)=\Xi+\frac1x+\sum_{i\ge2}\Bigl(\frac1{x+\Delta_i}-\frac1{\Delta_i}\Bigr),\qquad x>0,
\end{equation}
is almost surely strictly decreasing, with limits $+\infty$ at $0$ and $-\infty$ at $+\infty$ \cite[Proposition~1.4]{DuHuang2026}. For every $\sigma\in\R$ we let $\varrho_\sigma>0$ be the unique solution of $\mathscr S(\varrho_\sigma)=\sigma$, and we set
\begin{equation*}
R_1^\sigma=\frac{\varrho_\sigma}2,\qquad R_i^\sigma=\frac{\Delta_i+\varrho_\sigma}2\quad(i\ge2).
\end{equation*}
These numbers are the limiting scaled half-precisions. If $c_N=1+\sigma N^{-1/3}$, then the equation \eqref{eq:intro-multiplier} for the Lagrange multiplier becomes $\mathscr S(\varrho_\sigma)=\sigma$ in the limit, and $N^{2/3}p_i/2$ converges in distribution to $R_i^\sigma$, jointly for finitely many $i$ (\cref{cg-canonical-weyl}).

We let $\rho_\sigma$ be the law of a sequence $(\xi_i)_{i\ge1}$ of independent centered Gaussian variables with variances $(2R_i^\sigma)^{-1}$, conditioned on
\begin{equation*}
\sum_{i\ge1}\Bigl(\xi_i^2-\frac1{2R_i^\sigma}\Bigr)=0.
\end{equation*}
The series converges almost surely because $\sum_i(R_i^\sigma)^{-2}<\infty$, and since the event that it vanishes has probability zero, we define $\rho_\sigma$ through densities (\cref{sec:conditioning,sec:crit-process}). Note that $\rho_\sigma$ describes Gibbs measures in the critical window, in the sense that the first $k$ eigencoordinates under $\pi_{N,c_N}$, multiplied by $N^{-1/3}$, converge to the corresponding marginal of $\rho_\sigma$ (see \cref{cd-pin} for a precise statement). Du and Huang introduced this conditioned Gaussian sequence and the root $\varrho_0$ at the critical temperature $\sigma=0$, in their study of the overlap distribution \cite[Sections~1.2 and~2.2]{DuHuang2026}.

We define the critical mixing profile $F_\sigma$ in \cref{sec:crit-profile} through the limit of the dynamics constructed in \cref{sec:crit-process}, as follows. Let $c_N=1+\sigma N^{-1/3}$, and let $X(t)$ be the diffusion started from $\nu_N$. We show that $N^{-1/3}X_i(N^{2/3}s)$ converges in distribution to $U_i(s)/\sqrt{Z(s)}$, jointly for finitely many $i$, where the processes $U_i$ solve
\begin{equation}\label{eq:intro-critical-process}
dU_i(s)=-2R_i^\sigma U_i(s)\,ds+\sqrt{2Z(s)}\,dB_i(s),\qquad U_i(0)=0,
\end{equation}
for independent Brownian motions $B_1,B_2,\dots$ and $Z$ is a positive process that solves a stochastic Volterra equation driven by the same Brownian motions. We show that $Z$ is the limit of the rescaled squared norm of the unnormalized process of \cref{sec:intro-ideas}. It tends to infinity as $s\downarrow0$, and this singular behavior at time zero is how the uniform initial distribution enters the limit. Conditionally on the Airy point process, we define
\begin{equation}\label{eq:intro-F}
F_\sigma(s)=\bigl\|\Law\bigl((U_i(s)/\sqrt{Z(s)})_{i\ge1}\bigr)-\rho_\sigma\bigr\|_{\TV},\qquad s>0.
\end{equation}
Note that $F_\sigma$ is a random function that is determined by the Airy point process.

\begin{theorem}[The critical window]\label{thm:intro-critical}
Fix $\sigma_1,\dots,\sigma_m\in\R$ and let $c_{N,j}=1+\sigma_jN^{-1/3}$. Let $D_N^{(j)}$ and $t_N^{(j)}$ be the distance and the mixing time at $c=c_{N,j}$, for the same matrix $W_N$. Then
\begin{equation*}
\Bigl(s\mapsto D_N^{(j)}(N^{2/3}s),\ \varepsilon\mapsto N^{-2/3}t_N^{(j)}(\varepsilon)\Bigr)_{j=1}^m
\Longrightarrow
\Bigl(F_{\sigma_j},\,F_{\sigma_j}^{-1}\Bigr)_{j=1}^m
\end{equation*}
in distribution, where all limits are defined from the same Airy point process. The topologies are those of uniform convergence on compact subsets of $(0,\infty)$ and of $(0,1)$, respectively. Almost surely, for each $j$, the function $F_{\sigma_j}$ is continuous and strictly decreasing on $(0,\infty)$, $F_{\sigma_j}(0+)=1$, and $F_{\sigma_j}(s)\to0$ as $s\to\infty$. Moreover, there exist $c_1,C_1>0$, depending on the Airy point process and on $\sigma_j$, such that $F_{\sigma_j}(s)\ge c_1e^{-C_1s}$ for all $s>0$. For every $\varepsilon\in(0,1/2)$ and every $j$, with the finite-$N$ quotient defined to be $1$ on the event $\{t_N^{(j)}(1-\varepsilon)=0\}$,
\begin{equation*}
\frac{t_N^{(j)}(\varepsilon)}{t_N^{(j)}(1-\varepsilon)}\Longrightarrow\frac{F_{\sigma_j}^{-1}(\varepsilon)}{F_{\sigma_j}^{-1}(1-\varepsilon)},
\end{equation*}
and the limit is almost surely greater than one. Finally, for every $K>0$ and $\eta>0$ there exist $C>0$ and events $\mathcal A_N$ with $\liminf_{N\to\infty}\PP(\mathcal A_N)\ge1-\eta$ with the following property. On $\mathcal A_N$, for every $\sigma\in[-K,K]$ and every $\varepsilon\in(0,1/2)$, the mixing time $t_N(\varepsilon)$ at $c=1+\sigma N^{-1/3}$ satisfies
\begin{equation*}
C^{-1}N^{2/3}\log(1/\varepsilon)\le t_N(\varepsilon)\le CN^{2/3}\log(1/\varepsilon).
\end{equation*}
\end{theorem}

In particular, \cref{thm:intro-critical} implies that there is no cutoff in the critical window, since $t_N(\varepsilon)/t_N(1-\varepsilon)$ converges in distribution to a limit that is almost surely greater than one. The convergence is stated in distribution: the theorem is formulated through the GOE edge limit without specifying a joint coupling across matrix sizes with the limiting Airy point process. We prove \cref{thm:intro-critical} in \cref{sec:crit-process,sec:crit-profile}. We prove convergence for deterministic spectra satisfying the hypotheses of \cref{sec:spectral} in \cref{cd-profile} and deduce the statement for the GOE in \cref{cd-goe-profile}. We prove the lower bound on $F_\sigma$ in \cref{critical-finite-time-positivity} and the bounds on $t_N(\varepsilon)$ in \cref{cl3-density-clock}. These bounds allow accuracies that depend on $N$, and for instance they show that the mixing time at accuracy $e^{-bN}$ is of order $N^{5/3}$.

Our last main result describes critical mixing profiles far from the center of the window, where they converge to the profiles of the mesoscopic regimes on the same side of the critical temperature.

\begin{theorem}[Matching with the mesoscopic regimes]\label{thm:intro-outer}
Almost surely, for every compact set $K\subset\R$, as $S\to\infty$,
\begin{equation*}
\sup_{u\in K}\Bigl|F_{-S}\Bigl(\tau_S^{\mathrm h}+\frac u{S^2}\Bigr)-\Psi(u)\Bigr|\to0,\qquad
\tau_S^{\mathrm h}=\frac{\log S^3-\frac32\log\log S^3-\log(16\sqrt\pi)}{4S^2},
\end{equation*}
and
\begin{equation*}
\sup_{u\in K}\Bigl|F_{S}\Bigl(\tau_S^{\mathrm c}+\frac{2u}{\Delta_2}\Bigr)-\cV(u)\Bigr|\to0,\qquad
\tau_S^{\mathrm c}=\frac{\log((S-\Xi)\Delta_2)}{2\Delta_2}.
\end{equation*}
Further, $S^2\bigl(F_{-S}^{-1}(\varepsilon)-\tau_S^{\mathrm h}\bigr)\to\Psi^{-1}(\varepsilon)$ and $(\Delta_2/2)\bigl(F_S^{-1}(\varepsilon)-\tau_S^{\mathrm c}\bigr)\to\cV^{-1}(\varepsilon)$, locally uniformly in $\varepsilon\in(0,1)$.
\end{theorem}

We prove \cref{thm:intro-outer} in \cref{sec:outer-hot} (\cref{oc-full-hot}) and \cref{sec:outer-cold} (\cref{cot-transfer}). The proof approximates each critical profile by finite-dimensional diffusions, taking $N\to\infty$ at fixed $\sigma=\mp S$ before letting $S\to\infty$.

\section{Discussion}\label{sec:intro-discussion}

\paragraph{Three mechanisms.}
The three profiles $\Psi$, $\cV$, and $F_\sigma$ come from three different mechanisms.

At high temperature the law of the diffusion at time $t$ is close in total variation to the Bingham comparison law, a Gaussian law with variances $v_i(t)$ conditioned on $S_N$, while $\pi_{N,c}$ is a Gaussian law with variances $q_i$ conditioned on $S_N$. The log-likelihood ratio of the Bingham comparison law with respect to $\pi_{N,c}$ is $\sum_ie_ix_i^2/(2v_i)$ up to an additive constant, and when the relative errors $e_i$ are small and many coordinates contribute, it is approximately Gaussian under $\pi_{N,c}$ with variance $\cI_N$ and mean $-\cI_N/2$. This is Le Cam's Gaussian experiment \cite{LeCam1960}, \cite[Chapters~6--7]{vanDerVaart1998}, in which the total-variation distance is $2\Phi(\sqrt{\cI_N}/2)-1$. The information decays over time, and for large $t$ its decay is governed by the edge of the spectrum. Indeed, each relative error $e_i(t)$ decays roughly like $e^{-2p_it}$, precisions near the edge satisfy $p_i-d=c(\lambda_1-\lambda_i)$, and the semicircle density vanishes like a square root at the edge. A Laplace-type computation then suggests that
\begin{equation*}
\cI_N(t)\approx A_c\,N\,(4gt)^{-3/2}e^{-4gt}
\end{equation*}
at fixed $c\in(0,1)$, with $A_c$ and $g$ as in \cref{thm:intro-main}. The center $T_N$ in case (2) agrees, up to $o(g^{-1})$, with the time at which the right side equals one, so that $\cI_N(T_N+u/g)\to e^{-4u}$ and the profile is $2\Phi(e^{-2u}/2)-1=\Psi(u)$. In particular, the correction $-(3/2)\log\log N$ comes from the factor $t^{-3/2}$, which reflects the square-root vanishing of the semicircle density. Factors $t^{-3/2}$ of this kind, which come from Laplace transforms of the spectral measure near the edge, appear in the physics literature on this model \cite[Appendix~A]{CugliandoloDean1995}, \cite[(14), (17)--(18)]{ZippoldKuhnHorner2000}, \cite[(27)--(28)]{FyodorovPerretSchehr2015}.

At low temperature the mechanism is different. We describe it through the unnormalized process of \cref{sec:intro-ideas}, whose coordinates solve linear equations in which the first coordinate has no drift and coordinate $i$ has drift $-2a_iY_i$. During an initial period the first two coordinates acquire values that, after a common normalization, are asymptotically independent standard Gaussian variables $H_1$ and $H_2$; these values are built from the initial coordinates and the early noise. Afterwards the first eigencoordinate of the diffusion grows until it carries a fraction $\theta_N$ of the squared norm, while the ratio of the second eigencoordinate to the first decays at rate $2a_2$. At time $T_N+u/a_2$ the second eigencoordinate, divided by its equilibrium standard deviation $(2a_2)^{-1/2}$, is approximately $G+e^{-2u}H_2/|H_1|$, where $G$ is a fresh standard Gaussian variable independent of $(H_1,H_2)$. Since $H_2/|H_1|$ has a standard Cauchy law, this leads to the profile $\cV$. The center $T_N$ solves $\sqrt{2\theta_NNa_2}\,e^{-2a_2T_N}=1$, where $\sqrt{\theta_NN}$ is the size of the first eigencoordinate, and all other eigencoordinates relax faster and do not contribute. The appearance of the Cauchy law depends on the initial distribution, since we need $H_1$ and $H_2$ to be asymptotically independent centered Gaussian variables with the same variance. A ratio of two such variables is a classical construction of the Cauchy law \cite{Marsaglia1965}, and what is specific to this model is that the ratio survives in the total-variation limit, independently of late Gaussian noise.

In the critical window the relevant precisions are of order $N^{-2/3}$ and the time scale is $N^{2/3}$. On this scale eigencoordinates are of order $N^{1/3}$ and initial values of individual coordinates are negligible, while the limit \eqref{eq:intro-critical-process} retains infinitely many random rates $R_i^\sigma$. The profile $F_\sigma$ is determined by these random rates.

\paragraph{Matching across regimes.}
The constants in \cref{thm:intro-main} are consistent with each other. Since $A_c=(1-c)^3B_c$, the center in case (2) equals
\begin{equation*}
\frac{\log\bigl(N(1-c)^3\bigr)-\frac32\log\log N+\log B_c}{4(1-c)^2}.
\end{equation*}
This has the form of the center in case (3) with $\delta=1-c$, except that $\log\log N$ replaces $\log\log M_N$. If we replace $c$ by $c_N=1-\delta_N$ then the difference between the two centers is $-(3/8)\delta_N^{-2}\log(\log N/\log M_N)$, which is of the order of the window $\delta_N^{-2}$ or larger unless $\log M_N/\log N\to1$. For instance, it equals $(3/8)\delta_N^{-2}\log(1-3\alpha)$ for $\delta_N=N^{-\alpha}$ with $0<\alpha<1/3$. Thus the formula for fixed temperature does not extend to temperatures approaching the critical one, and the logarithmic correction must be computed with $M_N$. Case (1) connects to case (2) in a similar way. When $h_N\to\infty$ the center $\tau_N$ is given by the formula of case (2) with $c=c_N$, and when $h_N$ is bounded the function $\mathcal B$ describes the transition from relaxation governed by the bulk of the spectrum to relaxation governed by its edge. Below the critical temperature, cases (4) and (5) have the same formula.

\Cref{thm:intro-outer} matches the critical profiles with cases (3) and (4). If we set $\delta_N=SN^{-1/3}$ in case (3), then $M_N=S^3$ and $B_{c_N}\to1/(16\sqrt\pi)$, so that the center and the window of case (3), divided by $N^{2/3}$, converge to $\tau_S^{\mathrm h}$ and $S^{-2}$. If we set $\epsilon_N=SN^{-1/3}$ formally in case (4), then under a coupling realizing the convergence of the edge spectral data we have $N^{1/3}\theta_N\to S-\Xi$ and $N^{2/3}a_2\to\Delta_2/2$. On the event $\{(S-\Xi)\Delta_2>1\}$, the center and the window divided by $N^{2/3}$ then converge to $\tau_S^{\mathrm c}$ and $2/\Delta_2$. This event holds almost surely for all sufficiently large $S$. These substitutions are only formal, since $N\delta_N^3$ and $N\epsilon_N^3$ stay bounded. In case (4) itself we have $\epsilon_NN^{1/3}\to\infty$ and $\theta_N/\epsilon_N\to1$, and the statistic $\Xi$ appears only in the iterated limit, through $\tau_S^{\mathrm c}$. The mesoscopic theorems do not imply \cref{thm:intro-outer}, which concerns the order of limits in which $N\to\infty$ first, and its proof uses estimates that are uniform in the effective parameters $N\delta_N^3$ and $\theta_NNa_2$ before the limit is taken.

\paragraph{Time scales and the width of the critical window.}
The mixing time increases from order $\log N$ at fixed high temperature to order $\delta_N^{-2}\log(N\delta_N^3)$ in the approach from above and to order $N^{2/3}$ in the critical window, and it is of order $N^{2/3}\log(N\epsilon_N^3)$ in the approach from below and of order $N^{2/3}\log N$ at fixed low temperature. The window grows from order one to order $N^{2/3}$ and remains of order $N^{2/3}$ below the critical temperature, where the center and the window are random at leading order. For instance, in case (5), \eqref{eq:intro-airy} and $a_2t_N(\varepsilon)/\log N\to1/12$ imply that $t_N(\varepsilon)/(N^{2/3}\log N)$ converges in distribution to $1/(6c\Delta_2)$.

The critical window has width $N^{-1/3}$ in $c$ for the following reason. At high temperature the smallest precision is $d\approx(1-c)^2$, and the number of precisions in $[d,2d]$ is of order $N(1-c)^3$, since this is the number of eigenvalues within distance $(1-c)^2$ of the edge. When $M_N=N\delta_N^3\to\infty$, many coordinates contribute comparably to $\cI_N$ and their sum produces the Gaussian profile. When $N\delta_N^3$ is bounded, the relevant precisions are comparable to the spacing $N^{-2/3}$ of the top eigenvalues, and the limit retains their randomness. Below the critical temperature the corresponding parameter is $\theta_NNa_2$, which is of order $(N\epsilon_N^3)^{1/3}$. The fluctuations of the free energy cross over on the wider scale $c=1+bN^{-1/3}\sqrt{\log N}$, as predicted by Baik and Lee (see \cite[Section~1.2]{JohnstoneKlochkovOnatskiPavlyshyn2024}). Landon proved the critical Gaussian limit, tightness in the crossover, and the Gaussian and Tracy--Widom outer limits \cite[Theorems~1.1--1.2]{Landon2022}. Johnstone, Klochkov, Onatski, and Pavlyshyn determined the full crossover law \cite[Theorem~1.1, (1.7)]{JohnstoneKlochkovOnatskiPavlyshyn2024}. Under their centering and normalization its GOE form is $Z+\sqrt{3/2}\,b_+\mathrm{TW}_1$, where $b_+=\max\{b,0\}$ and $Z$ is an independent standard Gaussian variable, so that the Gaussian fluctuations from the bulk of the spectrum and the Tracy--Widom fluctuations from the edge are of the same order there. The dynamical window is determined by the edge alone, and the logarithm does not appear. A temperature scale $N^{-1/3}$ also appears in the static analysis of Wang and Tang, which is based on a maximum-likelihood approximation of the spectrum \cite[Section~4.1.1]{WangTang2024}.

\paragraph{Symmetry of the initial condition.}
The generator \eqref{eq:intro-generator}, the Gibbs measure, and $\nu_N$ are all invariant under each reflection $x_i\mapsto-x_i$ of an eigencoordinate, and therefore so is $\nu_NP_t$. This symmetry is important at low temperature. There the potential $\sum_{i\ge2}a_ix_i^2$ vanishes at $\pm\sqrt N$ times the top eigenvector and is at least $Na_2$ on the equator $\{x_1=0\}$, where $Na_2$ is of order $N^{1/3}$. This is the antipodal barrier mechanism of Rodgers and Moore \cite[Section~2, (25)--(26)]{RodgersMoore1989}, discussed further in \cite[Section~4]{FyodorovPerretSchehr2015}. The sign of $x_1$ changes only when the process crosses the equator. Since $\nu_NP_t$ is symmetric under $x_1\mapsto-x_1$, that sign does not affect $D_N(t)$, and the distance is the same as for the process folded onto the hemisphere $\{x_1\ge0\}$. From a starting point in one hemisphere the law at time $t$ need not be symmetric, and \cref{thm:intro-main} concerns only the uniform initial law. Gheissari, Grant, and Yu compare symmetric and worst-case initial conditions for spiked matrix models \cite[Theorem~1.2]{GheissariGrantYu2026}, as we discuss in \cref{sec:intro-related}. For the Curie--Weiss model the censored dynamics of \cite{DingLubetzkyPeres2009b} removes the analogous bottleneck by changing the dynamics.

\paragraph{Which temperature sequences are covered.}
\Cref{thm:intro-main,thm:intro-bounded,thm:intro-critical} cover fixed values $c\in[0,1)\cup(1,\infty)$, every sequence $c_N\to0$ along which $Nc_N^2$ converges in $[0,\infty]$, every sequence $c_N\to1$ that stays on one side of $1$ and satisfies $N^{1/3}|c_N-1|\to\infty$, and $c_N=1+\sigma N^{-1/3}$ with $\sigma$ fixed. Several cases are not covered. First, for fixed $c\notin\{0,1\}$ we state the results at the fixed temperature $c$ and not along sequences $c_N\to c$. The proofs suggest that the results extend to such sequences with centers evaluated at $c_N$, but a center evaluated at the limit $c$ instead is shifted by an amount that does not vanish unless $(c_N-c)\log N\to0$. Similarly, in the critical window we do not treat $c_N=1+\sigma_NN^{-1/3}$ with $\sigma_N\to\sigma$. Second, we do not cover the case $c_N\to\infty$, in which the temperature tends to zero, since our proofs at low temperature use a bounded range of the scaled eigenvalue gaps $a_i$ and a limiting top fraction in $(0,1)$ or tending to zero. Third, a sequence that oscillates between regimes is analyzed along subsequences. It need not have a single limiting profile, although subsequences with the same limiting shape can be combined using their respective centers and windows.

\section{Related work}\label{sec:intro-related}

\paragraph{Equilibrium.}
The equilibrium theory of the model is well developed. Baik and Lee proved that the free energy has Gaussian fluctuations of order $N^{-1}$ at high temperature and Tracy--Widom fluctuations of order $N^{-2/3}$ at low temperature \cite[Theorems~1.1--1.2]{BaikLee2016}; see \cite{BaikLee2017,BaikLee2020,BaikLeeWu2018} for related models with a ferromagnetic interaction or a bipartite structure. At the critical temperature, Landon proved a central limit theorem for the free energy on the scale $N^{-1}\sqrt{\log N}$ \cite[Theorem~1.1]{Landon2022}, and Johnstone, Klochkov, Onatski, and Pavlyshyn identified its limit law throughout the transition window \cite[Theorem~1.1, (1.7)]{JohnstoneKlochkovOnatskiPavlyshyn2024}. Nguyen and Sosoe proved a central limit theorem for the overlap of two replicas near the critical temperature on the high-temperature side \cite[Theorem~1 and Section~5]{NguyenSosoe2019}. Landon and Sosoe identified the fluctuations of the moments of the overlap at low temperature and in the process constructed the statistic $\Xi$ \cite[Theorems~2.1--2.3 and~6.1]{LandonSosoe2022}. Du and Huang determined the limiting overlap distribution at the critical temperature \cite[Theorem~1.1]{DuHuang2026}, and our description of the Gibbs measure in the critical window follows theirs. Results with an external field are in \cite{BaikCollinsWoodfinLeDoussalWu2021,CollinsWoodfin2021,LandonSosoe2025}, variational descriptions of spherical models of Thouless--Anderson--Palmer type are in \cite{BeliusKistler2019,Subag2024}. Chen extended the spherical free-energy formula to general mixtures, including odd interactions \cite{Chen2013}, while Panchenko and Talagrand studied multiple spherical systems with constrained overlaps \cite[Theorem~1 and Section~3]{PanchenkoTalagrand2007}. The relation between exact and mean spherical constraints was studied by Kac and Thompson \cite{KacThompson1977}, Crisanti, Sarracino, and Zannetti \cite{CrisantiSarracinoZannetti2019}, and Aru and Korzhenkova \cite{AruKorzhenkova2024}, and Lukkarinen studied condensation in spherical models \cite{Lukkarinen2020}. Genovese and Tantari studied the Legendre duality between spherical and Gaussian spin-glass ensembles \cite{GenoveseTantari2015}. These works concern the Gibbs measure, which in our setting is the end point of the dynamics.

\paragraph{Spherical spin glass dynamics and sampling.}
Gheissari and Jagannath proved that the spectral gap of the Langevin dynamics of spherical $p$-spin glasses with $p\ge3$ is of order one at sufficiently high temperature and exponentially small at sufficiently low temperature \cite[Theorem~1]{GheissariJagannath2019}; the quadratic case is excluded \cite[Remark~5]{GheissariJagannath2019}. Ben Arous and Jagannath related spectral gaps to the free-energy landscape \cite{BenArousJagannath2018} and distinguished shattering from metastability \cite[Theorems~2.5--2.6]{BenArousJagannath2024}, and Ben Arous, Gheissari, and Jagannath bounded the evolution of observables along spherical dynamics \cite{BenArousGheissariJagannath2020a}. Huang, Mohanty, Rajaraman, and Wu proved that simulated annealing based on Langevin dynamics samples from spherical spin glasses at high temperature in polynomial time, with small error in total variation \cite[Theorem~7.2]{HuangMohantyRajaramanWu2025}. In \cite[Section~1.5]{HuangMohantyRajaramanWu2025} they discuss the different question of sampling with Langevin dynamics at a fixed temperature from a uniform start. Huang, Montanari, and Pham obtained sampling in total variation for spherical spin glasses by algorithmic stochastic localization \cite{HuangMontanariPham2024}, an algorithm that differs from Langevin dynamics; see also \cite{ElAlaouiMontanariSellke2022}. For models with discrete spins, functional inequalities and rapid mixing at high temperature were established in \cite{BauerschmidtBodineau2019,EldanKoehlerZeitouni2022,AnariLiuOveisGharan2020}. Ge, Lee, Lu, and Risteski gave an exact rejection sampler for Bingham distributions with expected runtime polynomial in the dimension and the spectral range, assuming an oracle for solving a univariate polynomial equation \cite[Theorem~1.1]{GeLeeLuRisteski2021}; it does not concern the Langevin dynamics. Other dynamics on the sphere have been analyzed as well; for instance, Kac's walk mixes in order $n\log n$ steps \cite{PillaiSmith2017} and has cutoff in total variation from a coordinate vector \cite[Theorem~1.1]{JainMizgerd2026}.

The closest work is that of Gheissari, Grant, and Yu \cite{GheissariGrantYu2026}, who study the Langevin dynamics on the sphere for spiked matrix models, in which a rank-one perturbation is added to a GOE matrix. For a sufficiently large fixed spike, they prove that at low temperature the worst-case mixing time is exponential, while the dynamics mixes in logarithmic time from initial distributions that are invariant under the reflection of the top eigencoordinate, such as the uniform distribution \cite[Theorems~1.2--1.3]{GheissariGrantYu2026}. They also prove cutoff in a high-temperature regime \cite[Corollary~6.3]{GheissariGrantYu2026}. Their results do not cover the model without a spike, in which the gap between the two largest eigenvalues is of order $N^{-2/3}$ instead of order one. They also do not identify a profile at low temperature, and the question of cutoff from symmetric initializations at low temperature is left open there \cite[discussion following Theorem~1.2, p.~4]{GheissariGrantYu2026}. Compared to their results, \cref{thm:intro-main}(4)--(5) concern the model without a spike and identify the profile, and \cref{thm:intro-critical,thm:intro-outer} have no counterpart in \cite{GheissariGrantYu2026}.

The physics works discussed in \cref{sec:intro-background} compute observables in the thermodynamic limit or at zero temperature, and several of them use a deterministic initial amplitude in each eigenmode. Our results concern the total-variation distance of the full law at positive temperature, from the uniform distribution and for fixed disorder. They are consistent with the physical picture, in which the relaxation rate $(1-c)^2$ at high temperature corresponds to the classical saddle point, and in which the role of the edge of the spectrum and of the gap $\lambda_1-\lambda_2$ at low temperature was identified in \cite{FyodorovPerretSchehr2015,BarbierDeFreitasPimentaCugliandoloStariolo2021}. We also note that the isolated (Hamiltonian) dynamics of the same model has additional conserved quantities that prevent relaxation to the Gibbs measure \cite{CugliandoloLozanoNessiPiccoTartaglia2018}.

\paragraph{Tools.}
We use several classical tools and credit them where they are used. These include the representation of uniform and Bingham laws by conditioned Gaussian vectors \cite{Bingham1974,KumeWood2005}, with the Gaussian approximation of spherical coordinates going back to Borel \cite[Section~6]{DiaconisFreedman1987}. They also include Le Cam's theory of Gaussian likelihood ratios \cite{LeCam1960,vanDerVaart1998}, Stein's method for normal approximation \cite{Stein1972}, the scalar equation of Cugliandolo and Dean for the Lagrange multiplier \cite{CugliandoloDean1995}, the Bakry--\'Emery calculus and logarithmic Sobolev inequalities \cite{BakryEmery1985,Gross1975,BakryGentilLedoux2014}, and stochastic calculus \cite{RevuzYor1999}.

\section{Ideas of the proofs}\label{sec:intro-ideas}

We describe the main ideas briefly here and refer to \cref{sec:overview} for a detailed overview. The proofs use one exact representation of the dynamics throughout. Let $g=(g_1,\dots,g_N)$ be a standard Gaussian vector, independent of independent Brownian motions $B_1,\dots,B_N$, and let $Y$ solve
\begin{equation}\label{eq:intro-unnormalized}
dY_i=-p_iY_i\,dt+\sqrt{2/N}\,|Y|\,dB_i,\qquad Y(0)=g.
\end{equation}
Then $\sqrt N\,Y/|Y|$ is the Langevin diffusion with generator \eqref{eq:intro-generator} started from $\nu_N$ (\cref{sec:process}). Shifting the precisions $p_i$ by a common constant, for instance replacing them by $2a_i$, does not change $\sqrt NY/|Y|$. The process $Y$ is the unnormalized process of \cref{sec:process}, with quadratic potential coefficients $p_i/2$. Its coordinates solve linear equations that are coupled only through the factor $|Y|$ in the noise.

At high temperature we compare $\nu_NP_t$ with the Bingham comparison law. We bound the total-variation distance between them by integrating the error that the comparison law makes in the forward equation of the diffusion (\cref{sec:comparison}), which requires functional inequalities on the sphere (\cref{sec:inequalities}) and moment bounds for the unnormalized process (\cref{sec:process}). The distance between the comparison law and $\pi_{N,c}$ is a distance between two Gaussian laws conditioned on the same sphere. We show that it equals $2\Phi(\sqrt{\cI_N}/2)-1$ up to an error that we control quantitatively (\cref{sec:conditioning,sec:likelihood}). We compute the information from the covariance evolution and the edge of the spectrum (\cref{sec:heat}). At low temperature we follow the mechanism described in \cref{sec:intro-discussion}. We analyze the first coordinates of the unnormalized process directly and control the remaining coordinates through conditional relative entropy and logarithmic Sobolev inequalities, and smoothing estimates then upgrade weak convergence of the first coordinates to convergence in total variation (\cref{sec:scores,sec:density}). In the critical window we construct the limit process \eqref{eq:intro-critical-process} and the limiting Gibbs law (\cref{cd-functional,cd-pin}). We also prove that at every time of order $N^{2/3}$ the law of the diffusion has a density with respect to the Gibbs measure that is bounded in $L^2$ uniformly in $N$ (\cref{cl3-actual-source-density}). With the smoothing of the finite-dimensional semigroup and a Poincar\'e inequality for the conditional law of the remaining coordinates, this bound controls the remaining coordinates at every fixed time (\cref{cd-averaged-tail}). Integration by parts under the Gibbs measure gives a uniform translation bound for the first-coordinate laws. Mollification upgrades their weak convergence to convergence in total variation at each fixed positive time (\cref{cd-head-current}). Combining this with the bound on the remaining coordinates gives pointwise convergence of the whole total-variation distance (\cref{cd-pointwise-profile}). Semigroup smoothing and weak convergence give continuity of the limiting profile; monotonicity then upgrades pointwise convergence to locally uniform convergence, and finite-dimensional spectral correlation bounds give strict decrease (\cref{cd-profile}). We prove the outer limits in \cref{thm:intro-outer} by applying finite-dimensional estimates that are uniform in the effective parameters $N\delta_N^3$ and $\theta_NNa_2$ to finite approximations of the Airy point process (\cref{sec:outer-hot,sec:outer-cold}).

Two principles apply throughout the paper. First, the object of study is always the law of the original diffusion on $S_N$ started from $\nu_N$. We use Gaussian and Bingham laws through explicit total-variation comparisons with the finite-dimensional diffusion. In the critical window, the countable limiting laws define the limiting distance, whose convergence follows from finite-coordinate convergence in total variation, estimates for the remaining coordinates, and continuity of the limiting profile. Second, random-matrix inputs enter only through deterministic hypotheses on the spectrum, which hold with probability at least $1-\eta$ for every fixed $\eta>0$ with constants depending on $\eta$. The dynamical estimates are deterministic statements about a matrix that satisfies these hypotheses. We state the published random-matrix results that we use, in our normalization, in \cref{sec:spectral}.

\section{Organization of the paper}\label{sec:intro-organization}

For publication, the manuscript is divided into two volumes. The first,
\emph{Part I: Foundations and tools}, contains Sections~1--12: the main
statements, an overview of the proofs, the preliminaries, and the general
tools. The second, \emph{Part II: Mixing profiles and critical dynamics},
contains Sections~13--21: the proofs in the temperature regimes, the
construction and analysis of the critical dynamics, and the outer limits
of the critical profiles.

\Cref{sec:overview} gives an overview of the proofs. \Cref{part:prelim} contains the preliminaries: in \cref{sec:model} we define the model, fix conventions, and collect the properties of the profiles, and in \cref{sec:spectral} we state the random-matrix inputs and analyze the Lagrange multiplier. \Cref{part:tools} develops the tools, each in the generality needed later, namely Gaussian laws conditioned on a sphere (\cref{sec:conditioning}), their likelihood ratios (\cref{sec:likelihood}), the covariance evolution and its heat estimates (\cref{sec:heat}), functional inequalities on the sphere (\cref{sec:inequalities}), the comparison with Bingham laws (\cref{sec:comparison}), the unnormalized process (\cref{sec:process}), score bounds and conditional relative entropy (\cref{sec:scores}), and density bounds (\cref{sec:density}). \Cref{part:hot} proves \cref{thm:intro-main}(1)--(3) and \cref{thm:intro-bounded} (\cref{sec:hot-fixed,sec:hot-meso,sec:infinite}), and \cref{part:cold} proves \cref{thm:intro-main}(4)--(5) (\cref{sec:cold-fixed,sec:cold-meso}). \Cref{part:critical} constructs the critical limit process and proves \cref{thm:intro-critical,thm:intro-outer} (\cref{sec:crit-process,sec:crit-profile,sec:outer-hot,sec:outer-cold}).

%% file: sections/02-overview.tex
\chapter{Overview of the proofs}\label{sec:overview}

In this section, we outline the proofs of \cref{thm:intro-main,thm:intro-bounded,thm:intro-critical,thm:intro-outer}; the section also serves as a map of the paper. For each regime, we explain where the mixing profile comes from, what the main obstacle is, and which results overcome it, with references to the precise statements in the later sections. Some computations in this overview are heuristic; precise statements and proofs appear in the sections cited.

\Cref{sec:ov-reductions} collects the reductions that are used in every regime. \Cref{sec:ov-hot} treats the temperatures above the critical one, \cref{sec:ov-cold} the temperatures below it, and \cref{sec:ov-critical} the critical window. \Cref{sec:ov-outer} explains how the critical mixing profiles are matched with the cutoff profiles of the mesoscopic regimes. \Cref{sec:ov-dependencies} records which sections each proof uses.

\section{Common reductions}\label{sec:ov-reductions}

\paragraph{Eigencoordinates and shifts.}
Since $\nu_N$ is invariant under orthogonal transformations, we may work in an orthonormal eigenbasis of $W_N$, and $D_N(t)$ depends on $W_N$ only through its eigenvalues (\cref{sec:model-model}). Most of our dynamical estimates concern a general real symmetric matrix $A$ with eigenvalues $\alpha_1\ge\dots\ge\alpha_N$, the generator $L_A$, and the Gibbs measure $\pi_A\propto e^{x^\T Ax/2}\nu_N$; the model is the case $A=cW_N$. Because $|x|^2=N$ on $S_N$, adding a multiple of the identity to $A$ changes neither $L_A$ nor $\pi_A$ (see \eqref{eq:model-shift}). We use this freedom in two ways. At high temperature and in the critical window, we write the potential through the precisions $p_i=z-\alpha_i$ of \cref{def:model-multiplier}, which are positive and satisfy $\sum_ip_i^{-1}=N$, so that $\pi_A$ is proportional to $e^{-\sum_ip_ix_i^2/2}\nu_N$. At low temperature, we use the scaled eigenvalue gaps $a_i=c(\lambda_1-\lambda_i)/2$ of \eqref{eq:model-raw}, for which $\pi_{N,c}\propto e^{-F}\nu_N$ with $F=\sum_{i\ge2}a_ix_i^2$, and the first eigencoordinate carries no potential. Finally, we note that $L_A$, $\pi_A$, and $\nu_N$ are invariant under each reflection $x_i\mapsto-x_i$, and so is $\nu_NP^A_t$ (\cref{lem:model-symmetry}).

\paragraph{Gibbs measures as conditioned Gaussian laws.}
For positive numbers $v_1,\dots,v_N$ with $\sum_iv_i=N$, let $\mu_v$ be the law of a centered Gaussian vector with independent coordinates of variances $v_i$, conditioned on $|x|^2=N$ (\cref{def:cond-finite}). By \cref{prop:cond-bingham}, the Bingham law proportional to $\exp\{\frac12\sum_ib_ix_i^2\}\,\nu_N$ with $b_i=z-v_i^{-1}$ is $\mu_v$, for every $z\in\R$. In particular, we have $\nu_N=\mu_v$ with all $v_i=1$, and $\pi_A=\mu_q$ with $q_i=1/p_i$; this representation of Bingham laws is classical \cite{Bingham1974,KumeWood2005}. Under $\mu_v$, the coordinates behave like independent Gaussian variables when no coordinate carries a macroscopic share of the variance of the radial constraint, and in \cref{sec:conditioning} we measure this through
\begin{equation}\label{eq:ov-eta}
\eta_v=\frac{\max_iv_i}{\big(2\sum_jv_j^2\big)^{1/2}} .
\end{equation}
The main results of that section are a quantitative local limit theorem for the density of $\sum_iv_i(g_i^2-1)$, where the $g_i$ are independent standard Gaussian variables (\cref{gp-local-limit}); an exact formula for the density of a set of coordinates with respect to independent Gaussian variables (\cref{gp-head-density}), and a bound on this density when the set carries a small fraction of the variance (\cref{gp-growing-head}); moment bounds (\cref{gp-moments}); an exact formula for quadratic exponential moments (\cref{gp-real-tilt}); and moment bounds for quadratic statistics (\cref{gp-quadratic-lp}). For the model, $\eta_q$ is of order $N^{-1/2}$ at a fixed temperature $c<1$, and it is asymptotic to $M_N^{-1/2}$ along $c_N=1-\delta_N$ (\cref{sp-canonical-saddle}). In the critical window and at low temperature, the first eigencoordinates carry a share of the radial variance that does not vanish, and $\eta_q$ does not tend to zero. For the critical window, we also treat in \cref{sec:conditioning} countable variance sequences, for which the radial constraint must be renormalized (\cref{def:cond-countable,prop:cond-continuity}).

\paragraph{The unnormalized process.}
All our dynamical estimates use one exact representation of the diffusion. For quadratic potential coefficients $\rho_1,\dots,\rho_N\in\R$, let $Y$ solve
\begin{equation}\label{eq:ov-unnormalized}
dY_i=-2\rho_iY_i\,dt+\sqrt{2/N}\,|Y|\,dB_i,\qquad Y(0)=g,
\end{equation}
where $g$ is a standard Gaussian vector independent of the Brownian motions $B_1,\dots,B_N$. We show in \cref{lem:proc-normalization} that $Y$ never vanishes and that $X=\sqrt N\,Y/|Y|$ is the Langevin diffusion with potential $\sum_i\rho_ix_i^2$ started from $\nu_N$, with the same time parameter. If we replace every $\rho_i$ by $\rho_i+\tau$, then $Y(t)$ is multiplied by $e^{-2\tau t}$ and $X$ does not change. We take $\rho_i=p_i/2$ at high temperature and in the critical window, which gives \eqref{eq:intro-unnormalized}, and $\rho_i=a_i$ at low temperature, in which case $Y_1$ is a martingale, since $\E|Y(0)|^2<\infty$ (\cref{rem:proc-choices}).

The coordinates of $Y$ have linear drifts. By \eqref{eq:proc-squares}, the second moments $\E Y_i(t)^2$ solve the linear system with matrix $-4\diag(\rho)+(2/N)\ind\ind^\T$, and for $\rho_i=p_i/2$ we find that
\begin{equation}\label{eq:ov-heat}
\E Y_i(t)^2=h_i(t),\qquad h(t)=e^{tH}\ind,\qquad H=-2\diag(p)+\frac2N\,\ind\ind^\T,
\end{equation}
where $H$ is the heat matrix studied in \cref{sec:heat}. The only nonlinear feature of \eqref{eq:ov-unnormalized} is the random factor $|Y|$ in the noise. In \cref{sec:process}, we bound $|Y(t)|^2$ from above and from below by solutions of the linear system, in moments, in inverse moments, and along whole paths. We also write $Y=\Phi X_0$ there, where $\Phi$ is a matrix-valued process independent of the initial point $X_0$ (\cref{lem:proc-normalization}), and this is how the initial distribution enters the proofs at low temperature.

\paragraph{Deterministic hypotheses.}
As explained in \cref{sec:intro-ideas}, the random-matrix results of \cref{sec:spectral} enter only through deterministic hypotheses on the spectrum. These hold on events of probability at least $1-\eta$, for every fixed $\eta>0$ and with constants depending on $\eta$ (\cref{sec:model-quantifiers}), and \cref{lem:model-localization} removes the localization at the end of each proof. We list the hypotheses of each regime in \cref{tab:ov-hypotheses}. When a proof uses indexed bounds on the GOE edge gaps, \cref{sp-fixed-confidence-geometry} provides $\lambda_1-\lambda_i\asymp((i-1)/N)^{2/3}$ at every fixed confidence. The deterministic infinite-temperature comparison requires only the norm bound in \cref{wf-deterministic-theorem}.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.2\textwidth}>{\raggedright\arraybackslash}p{0.5\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}@{}}
\toprule
Regime & Deterministic hypotheses & For the GOE\\
\midrule
$c_N\to0$ & $A=cG$ with $\|G\|\le M$ and $c\le c_0(M)$ (\cref{wf-deterministic-theorem}) & \cref{lem:inf-goe-elementary}; for the explicit centers, also \cref{sp-goe-rigidity}\\
$c\in(0,1)$ fixed & $\|A\|\le\Lambda$ and $Nd^2\ge C_{\mathrm w}(\Lambda)$ (\cref{ht-bingham-bridge}); eigenvalues within $o((\log N)^{-7/4})$ of the semicircle quantiles, uniformly (\cref{lem:hotf-transfer}) & \cref{sp-goe-rigidity,sp-canonical-saddle}\\
$c_N=1-\delta_N$ & $d\le d_0$, $K^{-1}((i-1)/N)^{2/3}\le p_i-d\le K((i-1)/N)^{2/3}$, and $Nd^{3/2}\ge M_0$; see \eqref{eq:hotm-geometry} & \cref{sp-fixed-confidence-geometry,sp-canonical-saddle}\\
$c_N=1+\sigma N^{-1/3}$ & $\sum_i(2r_i)^{-1}=N$, $c_0(i/N)^{2/3}\le r_i\le C_0(i/N)^{2/3}$, and $r_2-r_1\ge\delta N^{-2/3}$ (\cref{def:spec-critical-conditions}) & \cref{cg-canonical-weyl}\\
$c_N=1+\epsilon_N$ & $c_*(i-1)^{2/3}N^{-2/3}\le a_i\le C_*(i-1)^{2/3}N^{-2/3}$ and $a_3\ge(1+\varepsilon_*)a_2$ (\cref{def:coldm-admissible}); $\theta_N>0$, $\theta_N\to0$, and $m_N=\theta_NNa_2\to\infty$ (\cref{ccf-thm:full-profile}) & \cref{sp-condensed-geometry}\\
$c>1$ fixed & $\theta_N\ge\theta_*$, $a_N\le B$, $a_j\ge c_*(j-1)^{2/3}N^{-2/3}$, and $a_2\le C_*N^{-2/3}$ (\cref{def:coldf-hypotheses}); $\theta_N\to\theta\in(0,1)$ and $1+\varpi\le a_3/a_2\le D_3$ for fixed $\varpi>0$, $D_3<\infty$ (\cref{thm:coldf-deterministic}) & \cref{lem:coldf-inverse-gap-lln,lem:coldf-goe}\\
\bottomrule
\end{tabular}
\caption{The deterministic hypotheses on the spectrum in each regime, and the results that verify them for the GOE on events of probability close to one. Here $d=p_1$ is the smallest precision and $r_i=p_i/2$ are the half-precisions.}
\label{tab:ov-hypotheses}
\end{table}

\paragraph{From pointwise limits to profiles.}
The distance $D_N$ is nonincreasing by the contraction property of Markov semigroups (\cref{lem:model-tv}). Recall from \cref{cot-profile} that the profiles $\Psi$, $\cV$, and $\cV_\theta$ are continuous and decrease strictly from $1$ to $0$. Suppose that $T_N/w_N\to\infty$ and that $D_N(T_N+w_Nu)\to P(u)$ in probability for each fixed $u$, where only nonnegative times $T_N+w_Nu$ are considered, as in \cref{def:model-cutoff}. Then \cref{hp-monotone-profile-transfer} implies that the convergence is locally uniform in $u$, and that $(t_N(\eps)-T_N)/w_N\to P^{-1}(\eps)$ for every $\eps\in(0,1)$. Outside the critical window, it therefore suffices to prove convergence at each fixed offset $u$. We also use repeatedly that the total variation distance between two laws is at least the distance between the laws of any function of the configuration, for instance of finitely many eigencoordinates; this gives lower bounds on $D_N$.

\section{High temperature}\label{sec:ov-hot}

We first describe, for a fixed matrix $A$, the comparison on which cases (1)--(3) of \cref{thm:intro-main} and \cref{thm:intro-bounded} rest. We then explain how each regime evaluates it.

\subsection{The Bingham comparison law}\label{sec:ov-hot-comparison}

Let $A$ have precisions $p_i$, let $H$ and $h(t)$ be as in \eqref{eq:ov-heat}, and let $\bar h(t)=N^{-1}\sum_ih_i(t)$. We define the covariance evolution of $A$ by
\begin{equation}\label{eq:ov-covariance}
v_i(t)=\frac{h_i(t)}{\bar h(t)},\qquad\text{so that}\qquad \sum_{i=1}^Nv_i(t)=N,\qquad v_i(0)=1,\qquad \lim_{t\to\infty}v_i(t)=q_i .
\end{equation}
These are the variances of the linear system \eqref{eq:intro-covariance}, in which the spherical constraint holds only in expectation (\cref{sec:heat-covariance}), and the Bingham comparison law at time $t$ is $\mu_t=\mu_{v(t)}$ (\cref{def:heat-covariance}). We have $\mu_0=\nu_N$, and $\mu_t\to\pi_A$ as $t\to\infty$ (\cref{ht-covariance-system}). The mean $\bar h$ solves the renewal equation $\bar h=k+2k*\bar h$ with $k(t)=N^{-1}\sum_ie^{-2p_it}$ (\cref{lem:heat-algebra}); this is the finite-dimensional counterpart of the scalar Volterra equation of Cugliandolo and Dean \cite[(II.4)--(II.7)]{CugliandoloDean1995}.

By the triangle inequality, we have
\begin{equation}\label{eq:ov-triangle}
\Big|D_N(t)-\|\mu_t-\pi_A\|_{\TV}\Big|\le\|\nu_NP^A_t-\mu_t\|_{\TV}.
\end{equation}
The proof at high temperature consists of two independent estimates: the right side of \eqref{eq:ov-triangle} is small at the relevant times, and $\|\mu_t-\pi_A\|_{\TV}$ converges to the profile. In general, $\mu_t$ need not coincide with the time-$t$ law, and $v_i(t)$ need not equal the second moment of $x_i$ under $\mu_t$ or under $\nu_NP^A_t$ (\cref{rem:heat-not-moments}). We compare the two laws only through the forward equation of the diffusion.

\subsection{Likelihood ratios on a common sphere}\label{sec:ov-hot-lan}

Both $\mu_t$ and $\pi_A$ are Gaussian laws conditioned on $S_N$, with variances $v_i(t)$ and $q_i$ of equal sum. We write $v_i(t)=q_i(1+e_i(t))$, so that $e_i(t)$ are the relative errors and $\cI_N(t)=\cI(q,v(t))=\frac12\sum_ie_i(t)^2$ is the information of \cref{def:model-information}. Since the two Gaussian densities differ by the exponential of a quadratic form, we have on $S_N$
\begin{equation}\label{eq:ov-loglik}
\ell=\log\frac{d\mu_t}{d\pi_A}=\frac12\sum_{i=1}^N\frac{e_i(t)}{1+e_i(t)}\,Z_i^2+\text{const},\qquad Z_i=\frac{x_i}{\sqrt{q_i}} .
\end{equation}
We now explain heuristically why $\ell$ is approximately Gaussian under $\pi_A$. When $\eta_q$ is small, the variables $Z_i$ behave under $\pi_A=\mu_q$ like independent standard Gaussian variables, subject to the constraint $\sum_iq_i(Z_i^2-1)=0$. When the relative errors are small, $\ell$ is close to $\frac12\sum_ie_i(Z_i^2-1)$ up to a constant. For independent standard Gaussian variables, this sum has variance $\frac12\sum_ie_i^2=\cI_N$, and its covariance with the constraint is $\sum_iq_ie_i=\sum_i(v_i-q_i)=0$, so that conditioning on the constraint does not change its variance to leading order. As $\int e^\ell\,d\pi_A=1$, the mean of $\ell$ is then close to $-\cI_N/2$. In Le Cam's Gaussian experiment \cite{LeCam1960}, \cite[Chapters~6--7]{vanDerVaart1998}, if $\ell$ has law $\cN(-I/2,I)$ under $\pi_A$, then it has law $\cN(I/2,I)$ under $\mu_t$. In that case, we find that
\begin{equation}\label{eq:ov-lan}
\|\mu_t-\pi_A\|_{\TV}=\mu_t(\ell>0)-\pi_A(\ell>0)=2\Phi\big(\sqrt I/2\big)-1=\mathcal G(I),
\end{equation}
where $\mathcal G$ is the function of \eqref{eq:hotf-gaussian-tv}.

We make this quantitative in \cref{gp-pinned-lan-quantitative-third}. Let $v$ and $\tilde v$ be variance sequences with equal sums, write $\tilde v_i=v_i(1+e_i)$, let $I=\cI(v,\tilde v)=\frac12\sum_ie_i^2$ be the information of $\tilde v$ relative to $v$, and let $\ell=\log(d\mu_{\tilde v}/d\mu_v)$. Suppose that $\max_i|e_i|\le1/4$, that $\eta_v$ is smaller than a universal constant, and that $I\le B$. Then the Wasserstein distance between the law of $\ell$ under $\mu_v$ and $\cN(-I/2,I)$ is at most $C_B(\eta_v+\max_i|e_i|)$, and so is the difference between $\|\mu_{\tilde v}-\mu_v\|_{\TV}$ and $\mathcal G(I)$. The proof combines an exact integration by parts formula for quadratic statistics under $\mu_v$, which accounts for the constraint (\cref{gp-pin-tangent-ibp-fourth}), a bound on inverse moments (\cref{gp-pin-radial-inverse-fourth}), and Stein's method \cite{Stein1972} (\cref{gp-scalar-stein-tests-fourth,gp-conditional-normal-third}). We deduce the corresponding limit statements in \cref{gp-pinned-lan}; in particular, the distance tends to one when the information diverges.

We conclude that the high-temperature profile reduces to the following problem: find a center $T_N$ and a window $w_N$ such that, at the times $t=T_N+w_Nu$, we have $\cI_N(t)\to e^{-4u}$, $\max_i|e_i(t)|\to0$, and $\eta_q\to0$. Then $\|\mu_t-\pi_A\|_{\TV}$ tends to $\mathcal G(e^{-4u})=\Psi(u)$, which explains why the same profile $\Psi$ appears in cases (1)--(3).

\subsection{The information at a fixed temperature}\label{sec:ov-hot-fixed}

The information is determined by the mean of the heat vector (\cref{mc-exact-info}):
\begin{equation}\label{eq:ov-info-formula}
\cI_N(t)=\frac{N\,\bar h''(2t)}{8\,\bar h(t)^2},\qquad \bar h(t)=\vartheta+\int e^{-\lambda t}\,\rho(d\lambda),
\end{equation}
where $\vartheta=N/\sum_iq_i^2$, and $\rho$ is a positive measure on $[2d,2s]$: together with the atom $\vartheta$ at zero, it forms the spectral measure of $-H$ at the unit vector $N^{-1/2}\ind$ (\cref{lem:heat-algebra}). In particular, $\cI_N(t)$ decays at least like $e^{-4dt}$, and at large times its behavior is governed by the precisions near the smallest one, that is, by the eigenvalues near $\lambda_1$.

At a fixed temperature $c\in(0,1)$, we compute $\cI_N(t)$ in \cref{sec:hot-fixed} by comparison with the same evolution for the semicircle law, which we solve exactly by Laplace transforms (\cref{prop:hotf-exact}), using the same scalar-resolvent method as \cite[Appendix~A]{CugliandoloDean1995}, whose appendix treats physical temperatures $T<T_c$. By \cref{prop:hotf-edge}, its relative errors satisfy $\eta_t(\lambda)\approx-c(1+c)^{-1}e^{-2p(\lambda)t}$ for $\lambda$ within distance $O(1/t)$ of the edge, where $p(\lambda)=1+c^2-c\lambda=g+c(2-\lambda)$ and $g=(1-c)^2$. Using that $\rho_{\mathrm{sc}}(2-y)\approx\pi^{-1}\sqrt y$ for small $y$, we find heuristically that
\begin{equation}\label{eq:ov-info-fixed}
\cI_N(t)\approx\frac N2\int\eta_t(\lambda)^2\rho_{\mathrm{sc}}(\lambda)\,d\lambda
\approx\frac N2\Big(\frac c{1+c}\Big)^2e^{-4gt}\int_0^\infty e^{-4cty}\,\frac{\sqrt y}\pi\,dy
=\frac N2\,K_c\,t^{-3/2}e^{-4gt},
\end{equation}
with $K_c=\sqrt c/(16\sqrt\pi(1+c)^2)$ as in \eqref{eq:hotf-constants}. As $A_c=4K_cg^{3/2}$, this is the asymptotic stated in \cref{sec:intro-discussion}, and it tends to $e^{-4u}$ at the times $T_N+u/g$. For the continuum evolution, the last asymptotic in \eqref{eq:ov-info-fixed} holds uniformly for $c\in(0,c_1]$ as $ct\to\infty$, by \cref{prop:hotf-edge}. In \cref{lem:hotf-transfer}, we compare the finite and continuum evolutions. Let $E$ be the supremum distance on $(0,1)$ between the step function of the eigenvalues and the quantile function of the semicircle law. If $E$ is small and $cEt\le1/4$, the relative errors of the two evolutions differ in $L^2(0,1)$ by at most $CcE(1+t)e^{-2gt}$, where $C$ depends only on $c_1$, and we bound the largest relative error by a separate argument. At the times $T_N+u/g$, the factor $\sqrt N\,e^{-2gt}$ is of order $(\log N)^{3/4}$, and the resulting error in $\sqrt{2\cI_N}$ is $O(E(\log N)^{7/4})$. To prove the bound in $L^2(0,1)$, we write both evolutions through operators with a gap on the orthogonal complement of their stationary vectors (\cref{lem:hotf-energy}), rotate one stationary vector onto the other, compare the two evolutions on the common complement by variation of constants, and then normalize (\cref{lem:hotf-transient}). Because of the factor $e^{-2gt}$, we need the rigidity estimate of \cref{sp-goe-rigidity} only in a weak form. It suffices that $E(\log N)^{7/4}\to0$. For each fixed confidence $1-\eta$, \cref{lem:hotf-grid} gives $E\le(C_\eta+7)N^{-5/12}$ on events of probability at least $1-\eta$ for all sufficiently large $N$; we let $\eta\downarrow0$ after the deterministic estimates. The other conditions of the reduction above hold because $\eta_q$ is of order $N^{-1/2}$ and $\max_i|e_i(t)|\to0$. Combining these estimates with \cref{lem:hotf-lan-uniform}, a uniform form of \cref{gp-pinned-lan}, we find that $\|\mu_t-\pi_{N,c}\|_{\TV}\to\Psi(u)$ at $t=T_N+u/g$. Finally, \cref{ht-bingham-bridge}, which we describe next, implies that the right side of \eqref{eq:ov-triangle} is at most $Ce^{-gt/4}$ on events of probability tending to one, and \cref{hp-fixed-profile} follows.

\subsection{Comparison through the forward equation}\label{sec:ov-hot-defect}

The density of $\mu_t$ does not solve the forward (Fokker--Planck) equation of $L_A$, but it solves it up to an explicit error. In \cref{def:comp-defect}, we define the forward-equation defect $R_t$ by $\partial_t\mu_t=L_A^*\mu_t+R_t\mu_t$, and in \cref{ht-forward-defect} we compute it:
\begin{equation}\label{eq:ov-defect}
\begin{gathered}
R_t=-\frac{Q_B(t)Q_C(t)-\mu_t\big(Q_B(t)Q_C(t)\big)}N,\\
Q_B(t)=x^\T B_tx-N\big(z(t)-1\big),\qquad Q_C(t)=x^\T(A-B_t)x .
\end{gathered}
\end{equation}
Here $\mu_t\propto e^{x^\T B_tx/2}\nu_N$ with $B_t=\diag(z(t)-v_i(t)^{-1})$. Testing against the backward evolution of a bounded function $f$, we have the Duhamel identity
\[
\mu_t(f)-\nu_NP^A_t(f)=\int_0^t\mu_u\big(R_u\,P^A_{t-u}f\big)\,du
\]
of \cref{pc-centered-defect-transfer}. In that theorem, we turn the identity into bounds on $\|\nu_NP^A_t-\mu_t\|_{\TV}$ of three forms. In the first, we measure the defect in $L^2(\mu_u)$. The second also requires a Poincar\'e inequality for $\mu_u$ and a bound on $\mu_u\Gamma(P^A_{t-u}f)$. In the third, we write the defect as a divergence, $\mu_u(R_ug)=\mu_u\langle j_u,\nabla_{S_N}g\rangle$, and only the size $\mu_u|j_u|^2$ of the vector field $j_u$ enters.

Two facts make the defect small at late times. First, the coefficients of $Q_C(t)$ decay at rate $2d$: if $\|A\|\le M$, then $\|A-B_t\|\le C_Md^{-1}e^{-2dt}$ by \cref{ht-covariance-system}. Second, the gradient of $P^A_\tau f$ decays. With the weight $\varphi(x)=N^{-1}\sum_iq_ix_i^2$, which is built from the equilibrium variances, we derive from the weighted Bochner identity of \cref{sgl-weighted-square} that
\begin{equation}\label{eq:ov-weighted-gradient}
\varphi\,\Gamma(P^A_tf)\le e^{-2r_0t}P^A_t\big(\varphi\,\Gamma(f)\big),\qquad r_0=d-\frac{\kappa+\kappa^{-1}}N,\quad\kappa=\frac sd
\end{equation}
(\cref{sgl-semigroup-gradient}). This is an instance of the Bakry--\'Emery calculus \cite{BakryEmery1985,BakryGentilLedoux2014}. When $Nd^2$ is large, the rate $r=r_0-1/N$ is at least $d/2$, and by the second form, if $\|A\|\le\Lambda$, then $\|\nu_NP^A_t-\mu_t\|_{\TV}\le C_\Lambda d^{-2}e^{-rt}$ (\cref{ht-bingham-bridge}). At a fixed temperature $c<1$, we have $d_N\to(1-c)^2$, and this bound suffices. For a matrix within $\epsilon$ of a multiple of the identity, the distance is at most $C_1\epsilon^2\min(t,1)$ and at most $C_1\epsilon^2e^{-rt}$, uniformly in time (\cref{ht-small-field-direct-comparison}); we use these bounds at infinite temperature.

\subsection{The approach from above}\label{sec:ov-hot-meso}

Along $c_N=1-\delta_N$ with $M_N=N\delta_N^3\to\infty$, the smallest precision satisfies $d_N/\delta_N^2\to1$ (\cref{sp-canonical-saddle}). The product $Nd_N^2\approx M_N\delta_N$ may tend to zero, and the times $T_N+u\delta_N^{-2}$ are of order $\delta_N^{-2}\log M_N$. There are two new difficulties, one for each side of \eqref{eq:ov-triangle}.

\paragraph{The information at a smaller scale.}
Let $t=t_N>0$ be deterministic with $\delta_N^2t_N\to\infty$ and $\delta_N^2t_N=o(M_N^{2/3})$, as in \eqref{mc-time-hypotheses}. At such times, the relative error $e_i(t)$ is small unless $p_i-d_N$ is at most of order $1/t$, which is much smaller than $\delta_N^2$. The number of such indices is of order $Nt^{-3/2}$, and on this scale the information is governed by eigenvalues within distance $O(1/t_N)$ of the edge. In \cref{sec:hot-meso}, we therefore work with the measure $\rho=\rho_N$ of \eqref{eq:ov-info-formula} directly. We rescale it at the scale $1/t$, as in \eqref{mc-nu-definition}, and the rescaled measure converges vaguely in probability to $\pi^{-1}\sqrt y\,dy$, the image of the semicircle density near the edge (\cref{mc-measure-theorem}). The difficulty is that $\rho_N$ is not a simple function of the eigenvalue counts. However, its real resolvent is an explicit rational function of the precisions (\cref{lem:heat-algebra}). We find the limits of these resolvents at real arguments from the edge counts at a varying scale (\cref{sp-mesoscopic-counts,mc-raw-edge-measure}), together with the asymptotics of the Lagrange multiplier (\cref{sp-canonical-saddle}) and of the inverse gaps (\cref{sp-raw-gap-resolvent}). In \cref{pr-real-measure-transfer}, we prove that convergence of the real squared resolvents of positive measures implies their convergence against a large class of test functions; the proof uses the compact-interval moment method (see \cite[Chapter~III]{Widder1941}), a finite-difference calculation to recover the moments, and approximation by Bernstein polynomials \cite[pp.~1--2]{Bernstein1912}. The result is \cref{mc-information}:
\begin{equation}\label{eq:ov-info-meso}
\cI_N(t)=\frac{Nd_N^{3/2}}{128\sqrt\pi}\,w^{-3/2}e^{-4w}\big(1+o_{\PP}(1)\big),\qquad w=d_Nt .
\end{equation}
This is the right side of \eqref{eq:ov-info-fixed} with $c=1$ and $g$ replaced by $d_N$. If we set the right side of \eqref{eq:ov-info-meso} equal to $e^{-4u}$ and solve for $t$, we recover the center $T_N$ of case (3), with its correction $-\frac32\log\log M_N$, up to an error that is small compared with the window $\delta_N^{-2}$. To replace $d_N$ by $\delta_N^2$ in the center, we need that $\log(2+M_N)\lvert d_N/\delta_N^2-1\rvert\to0$ in probability, which follows from \cref{sp-canonical-saddle}. As $\eta_q=O_{\PP}(M_N^{-1/2})$, \cref{gp-pinned-lan-quantitative-third} applies, and $\|\mu_t-\pi_{N,c_N}\|_{\TV}$ converges to $\Psi(u)$ at the times $T_N+u/\delta_N^2$ (\cref{mc-proxy-profile}).

\paragraph{The comparison with no condition on $Nd^2$.}
The bound $C_\Lambda d^{-2}e^{-rt}$ of \cref{ht-bingham-bridge} requires $Nd^2$ to be large, and at the times $T_N+u\delta_N^{-2}$ it is about $\delta_N^{-4}M_N^{-1/4}$, which need not be small. The obstruction is the rate $r_0$ in \eqref{eq:ov-weighted-gradient}, which is positive only when $Nd^2$ is large. To overcome this, we prove in \cref{mgf-global-bridge} that for precisions that satisfy \eqref{eq:hotm-geometry} with $M=Nd^{3/2}\ge M_0$,
\begin{equation}\label{eq:ov-global-bridge}
\|\nu_NP^A_t-\mu_t\|_{\TV}\le C\,e^{-(d-2/N)t},\qquad 0\le t\le C_Td^{-1}\log M,
\end{equation}
where $C$ and $M_0$ depend only on the constants in \eqref{eq:hotm-geometry} and on $C_T$. At these times, the right side is $M^{-1/4}(\log M)^{O(1)}$, which tends to zero however slowly $M$ grows. The proof has three ingredients.

The first is the third form of \cref{pc-centered-defect-transfer}. We solve the Poisson equation $-L_{B_u}\psi_u=R_u$ for the generator whose Gibbs measure is $\mu_u$ and take $j_u=\nabla_{S_N}\psi_u$ (\cref{lem:comp-poisson,cor:comp-poisson-flux}). In \cref{rp-general-flux}, we bound the energy $\mu_u\Gamma(\psi_u)$ by $C/M$ times explicit sums of the coefficients of $Q_C(u)$, under conditions on the variances at a scale $\delta$ (\cref{def:comp-variance-conditions}). The proof uses the lower bound on the spectral gap of \cref{ht-many-soft-sharp-gaps}, which is sharp when many precisions are comparable to the smallest one. Along the covariance evolution, we find that the energy is at most $C(1+u)^{-1}$ for $u\le d^{-1}$ and at most $Cd(1+ds)^2e^{-4ds}$ at $u=d^{-1}+s$ (\cref{mgf-exact-flow-envelopes}).

The second ingredient is a bound on the gradient of $P^A_\tau f$ under $\mu_u$ with the rate $d-2/N$ in place of $r_0$. To obtain it, we keep the variable term of the weighted Bochner identity, which leads to the Feynman--Kac bound of \cref{hfk-pointwise-fk}:
\begin{equation}\label{eq:ov-fk}
\varphi(x)\,\Gamma(P^A_tf)(x)\le e^{-2(d-2/N)t}\,\E_x\Big[\exp\Big(2\int_0^t\Gamma(\log\varphi)(X_s)\,ds\Big)\varphi(X_t)\,\Gamma(f)(X_t)\Big].
\end{equation}
By \cref{sgl-weighted-square}, the function $\Gamma(\log\varphi)$ is at most $(\kappa+\kappa^{-1}-2)/N$, which is not small compared with $d$ when $Nd^2$ is small. However, its time integral along the path is small: by \cref{iw-chemical-occupation}, its exponential moments are at most $1+C\lambda\sqrt{\log M/M}$, for every initial law. Together with a reverse variance argument along the path, this implies the bound of \cref{lem:hotm-gradient} on $\mu_u\Gamma(P^A_\tau f)$ for $0\le f\le1$.

The third ingredient consists of the path estimates for the unnormalized process behind the second one. Under the initial law $\mu_u$ weighted by $1/\varphi$, we need moments of $\sup_t\varphi(X_t)$ along the whole time interval, and exponential moments of the occupation integral above (\cref{mgf-weighted-source-transfer}). We derive them from inverse moments of $|Y(t)|^2$ relative to $N\bar h(u+t)$, at fixed times (\cref{iw-backward-inverse}) and along the whole interval (\cref{hmr-main}), and from a comparison of the initial state with all future solutions of the linear system at once (\cref{iw-early-pin-simultaneous-centers}). The inverse bounds use \cref{pr-positive-martingale}, which requires the conditional relative variances to be bounded uniformly by a small constant; how small depends on the order of the inverse moment or on the exponential parameter. Its occupation bound additionally uses a deterministic bound on the quadratic variation of the logarithm. Inserting the first two ingredients into the Duhamel integral, we obtain \eqref{eq:ov-global-bridge}. The estimate holds for every $N$ and every matrix with $M\ge M_0$, with the same constants. We use it again in \cref{sec:outer-hot}, with $M$ fixed while $N\to\infty$.

\subsection{The infinite-temperature crossover}\label{sec:ov-hot-infinite}

When $A=cG$ with $\|G\|\le M$ and $c$ small, the distance is asymptotically determined by the information alone, uniformly over all times (\cref{wf-deterministic-theorem}). Indeed, \cref{ht-small-field-direct-comparison} implies that $\|\nu_NP^A_t-\mu_t\|_{\TV}\le Cc^2\min(t,1)$ for all $t$. The relative errors satisfy $\max_i|e_i(t)|\le Cce^{-t}$, and if $\cI_N(0)>0$, then the logarithmic derivative of $\cI_N(t)$ lies in $[-4-Cc,-4+Cc]$. Using \cref{lem:hotf-lan-uniform}, we find that $\sup_{t\ge0}|D_N(t)-\mathcal G(\cI_N(t))|\to0$ as $c\to0$ and $N\to\infty$. If $\cI_N(0)\to\infty$, it follows that there is cutoff with a window of order one, at the time $\tau_N$ defined by $\cI_N(\tau_N)=1$.

For the GOE, we have $\cI_N(0)=(J_N/2)(1+o_{\PP}(1))$ with $J_N=Nc_N^2$ (\cref{wf-goe-classification}). Here $e_i(0)=p_i-1$ is close to $-c(\lambda_i-N^{-1}\sum_j\lambda_j)$, and the centered second moment $N^{-1}\Tr(W_N^2)-(N^{-1}\Tr W_N)^2$ tends to $1$ in probability. The proof of the classification uses only the norm of $W_N$ and the traces of $W_N$ and $W_N^2$, and not the rigidity estimate (\cref{lem:inf-goe-elementary}). If $\sqrt Nc_N\to a$, the information is asymptotic to $a^2e^{-4t}/2$, and $\mathcal G(a^2e^{-4t}/2)$ is the limit in \cref{thm:intro-bounded}. If $J_N\to\infty$, there is cutoff at the first time $\tau_N$ at which $\cI_N\le1$. With probability tending to one, $\cI_N(0)>1$ and $\tau_N$ is the only solution of $\cI_N(t)=1$.

In \cref{wf-explicit-clocks}, we determine $\tau_N$ up to $o(1)$. Here we need the rigidity estimate, through the approximation of the eigenvalues by the semicircle quantiles in \cref{lem:hotf-grid}. On the time scale $\tau_N\approx\frac14\log J_N$, the product $c_N\tau_N$ is close to $h_N=(c_N/4)\log J_N$. When $h_N$ is bounded, the rescaled relative errors $c^{-1}e^{2t}e(t)$ are close to $-e^{2ct\mathcal T}\lambda$, where $\mathcal T$ is the multiplication by the eigenvalues compressed to vectors of mean zero, and $\lambda$ is the vector of eigenvalues of $G$, which we may take to have mean zero (\cref{lem:inf-compressed}). For the semicircle law, we compute this operator with Chebyshev polynomials (\cref{lem:inf-chebyshev}), which gives $\cI_N(t)\approx J_Ne^{-4t}\mathcal B(c_Nt)$ with $\mathcal B(h)=I_1(8h)/(8h)$ (\cref{lem:inf-bulk}). Solving $\cI_N(\tau_N)=1$, we have $\tau_N=\frac14[\log J_N+\log\mathcal B(h_N)]+o_{\PP}(1)$. When $h_N\to\infty$, the relative errors concentrate near the edge of the spectrum. The computation of \cref{sec:hot-fixed} holds uniformly for $c\in(0,c_1]$, and it yields the center of case (2) evaluated at $c=c_N$.

\section{Low temperature}\label{sec:ov-cold}

\Cref{sec:cold-fixed,sec:cold-meso} prove cases (5) and (4) of \cref{thm:intro-main}, at fixed $c>1$ and along $c_N=1+\epsilon_N$. We use the scaled eigenvalue gaps $a_i$ and the top fraction $\theta_N$ of \cref{sec:model-equilibrium}, with $R_N=Na_2$ and $m_N=\theta_NR_N$. At fixed $c>1$, $a_2$ is of order $N^{-2/3}$ and $R_N$ of order $N^{1/3}$. Along $c_N=1+\epsilon_N$, we have $\theta_N/\epsilon_N\to1$, and $m_N$ is of order $(N\epsilon_N^3)^{1/3}$ (\cref{sp-condensed-geometry,lem:coldm-indexed}). Throughout, the dynamics is represented by the unnormalized process \eqref{eq:ov-unnormalized} with $\rho_i=a_i$, whose first coordinate $Y_1$ is a martingale while $Y_i$ is pulled toward zero at rate $2a_i$ for $i\ge2$. At a fixed temperature, we take as its initial value a point $X_0$ with law $\nu_N$, which also starts the diffusion from $\nu_N$ (\cref{lem:proc-normalization}).

\subsection{The mechanism}\label{sec:ov-cold-mechanism}

We describe the mechanism at a fixed temperature, with $\theta_N\to\theta\in(0,1)$, following the outline in \cref{sec:coldf-outline}. It has three steps.

\paragraph{Gaussian approximation at time $t_{\mathrm p}$.}
At the time $t_{\mathrm p}=(\log N)/100$, the pair $(Y_1(t_{\mathrm p}),Y_2(t_{\mathrm p}))$ is close in total variation to $\theta^{-1/2}(H_1,H_2)$, where $H_1,H_2$ are independent standard Gaussian variables (\cref{prop:coldf-initial-coordinates}). These variables are built from the initial point and from the noise up to time $t_{\mathrm p}$. To see why, we write $Y(t)=\Phi(t)X_0$ as in \cref{lem:proc-normalization}, with $\Phi$ independent of $X_0$. Conditionally on $\Phi$, finitely many coordinates of $Y(t_{\mathrm p})$ are linear functions of a uniform point of $S_N$. By the rotation invariance of $\nu_N$, they are close to a centered Gaussian vector whose covariance is the corresponding block of $\Phi\Phi^\T$; this is the classical Gaussian approximation of the coordinates of a uniform point \cite[(1)]{DiaconisFreedman1987}. The block concentrates around $\theta^{-1}$ times the identity. Its diagonal entries have means $h_i(t_{\mathrm p})=\E Y_i(t_{\mathrm p})^2$, which are close to $\theta_N^{-1}$. Indeed, the mean of $|Y|^2$ solves a renewal equation whose kernel $(2/N)\sum_{i\ge2}e^{-4a_it}$ is a defective probability density with total mass $1-\theta_N$, the mean square of $Y_1$ satisfies $\lvert h_1(t)-\theta_N^{-1}\rvert\le C[(1+t)^{-1/2}+t/N]$ for $1\le t\le N$, so that $h_1(t_{\mathrm p})=\theta_N^{-1}+o(1)$, and $h_i(t_{\mathrm p})$ is close to $h_1(t_{\mathrm p})$ for each fixed $i$, since $a_it_{\mathrm p}\to0$ (\cref{lem:coldf-renewal}).

\paragraph{Growth of the top coordinate.}
After $t_{\mathrm p}$, the martingale $Y_1$ barely moves, by the second part of \cref{prop:coldf-initial-coordinates}, while $|Y(t)|^2$ relaxes to $Y_1(t_{\mathrm p})^2/\theta_N$ (\cref{prop:coldf-normalization}). In particular, at the times $t_u=\log R_N/(4a_2)+u/a_2$ we have $X_1(t_u)^2/N\to\theta$: the first eigencoordinate grows from order one to $\sqrt{\theta N}$.

\paragraph{The ratio of the first two coordinates.}
By Duhamel's formula, we have for $t\ge t_{\mathrm p}$
\[
Y_2(t)=e^{-2a_2(t-t_{\mathrm p})}Y_2(t_{\mathrm p})+\sqrt{2/N}\int_{t_{\mathrm p}}^te^{-2a_2(t-s)}\,|Y(s)|\,dB_2(s).
\]
We now argue heuristically. During the last part of $[t_{\mathrm p},t_u]$, of length of order $a_2^{-1}$, we may replace $|Y(s)|$ by $|Y_1(t_{\mathrm p})|/\sqrt{\theta_N}$. Conditionally on $(Y_1(t_{\mathrm p}),Y_2(t_{\mathrm p}))$, the stochastic integral is approximately centered Gaussian with variance $Y_1(t_{\mathrm p})^2/(2\theta_NNa_2)$. After division by $|Y_1(t_{\mathrm p})|$, its Gaussian approximation is independent of this early pair. Recall that $X_2=\sqrt NY_2/|Y|$, and note that $a_2t_{\mathrm p}\to0$ and $\sqrt{2a_2N\theta_N}\,e^{-2a_2t_u}=\sqrt{2\theta_N}\,e^{-2u}$, since $Na_2=R_N$. We find that
\begin{equation}\label{eq:ov-ratio}
\sqrt{2a_2}\,X_2(t_u)\approx\sqrt{2\theta_N}\,e^{-2u}\,\frac{Y_2(t_{\mathrm p})}{|Y_1(t_{\mathrm p})|}+G,
\end{equation}
where $G$ is a standard Gaussian variable independent of $(Y_1(t_{\mathrm p}),Y_2(t_{\mathrm p}))$. By the first step, the ratio is close in law to $H_2/|H_1|$, which has the standard Cauchy law \cite{Marsaglia1965}. Under $\pi_{N,c}$, the variable $\sqrt{2a_2}\,x_2$ is approximately standard Gaussian. As $\cV_\theta(u)$ is the total variation distance between the laws of $G+\sqrt{2\theta}e^{-2u}C$ and $G$, this identifies the profile, provided that the other coordinates do not contribute.

More precisely, for every fixed $k$, the vector $(\sqrt{2a_j}X_j(t_u))_{j=2}^k$ converges in distribution to $(G_2+\sqrt{2\theta}e^{-2u}C,G_3,\dots,G_k)$ by \cref{thm:coldf-finite-coordinates}, under the hypothesis $\mathrm H_k(\varpi,D_k)$ of \cref{def:coldf-hypotheses} when $k\ge3$. In particular, $a_3\ge(1+\varpi)a_2$ for a constant $\varpi>0$. The coordinates $j\ge3$ forget their values at time $t_{\mathrm p}$, since this separation of the gaps makes their inherited part negligible. As the total variation distance decreases under projections, we conclude that $\liminf_ND_N(t_u)\ge\cV_\theta(u)$.

\subsection{The upper bound}\label{sec:ov-cold-upper}

The main difficulty is the upper bound, since $D_N$ involves all $N$ coordinates and weak convergence of finitely many of them does not control it. We first reduce to a hemisphere: by \cref{lem:model-symmetry}, $D_N(t)$ equals the distance between the laws folded onto $\{x_1>0\}$. There we use the graph coordinates $y=(x_2,\dots,x_N)$, with $x_1=(N-|y|^2)^{1/2}$. By \cref{mesocold-prop:stationary-graph}, the Gibbs measure in these coordinates is close to the Gaussian product law $G=\bigotimes_{j\ge2}\cN(0,(2a_j)^{-1})$, with an error at most $C/m_N+Ce^{-c_0m_N}$ that includes the factor $(1-|y|^2/N)^{-1/2}$ of the parametrization. The bound is uniform in $\theta_N$, which we need in \cref{sec:cold-meso}. We then split $y$ into its first coordinates $y_{\mathrm z}$ (the retained coordinates $x_2,\dots,x_{J_N}$ at a fixed temperature, described below, and $x_2,\dots,x_J$ in the approach from below) and the remaining coordinates $y_{\mathrm v}$. By \cref{ccf-lem:finite-product-closure}, we have
\begin{equation}\label{eq:ov-closure}
\Big|\|\rho-\pi\|_{\TV}-\|\mu-G_{\mathrm z}\|_{\TV}\Big|\le2(1-Z)+\sqrt{H_{\mathrm v}/2}+\|\rho_{\mathrm z}-\mu\|_{\TV}+\|\pi-G\|_{\TV}.
\end{equation}
Here $\rho$ is the time-$t$ law, and $\sigma\le\rho$ is the endpoint subprobability measure weighted by a path weight with values in $[0,1]$ and by a cutoff function, with mass $Z>0$. The measure $\sigma/Z$ is a normalized cutoff-weighted law in the sense of \cref{sec:scores}, with normalizing mass $Z$. Further, $H_{\mathrm v}$ is the relative entropy of $\sigma/Z$ with respect to the product of its marginal on $y_{\mathrm z}$ and $G_{\mathrm v}$, and $\mu$ is the limiting law of $y_{\mathrm z}$. We now explain how we bound the four terms on the right side.

\paragraph{Weighting at the entrance into a cap.}
At a fixed temperature, we weight the path law by a smooth function of the position at the time $T_{\mathrm e}=\chi_N/a_2$, with $\chi_N\to\infty$ slowly. This function takes values in $[0,1]$, equals one on a cap $\{x_1^2\ge\sigma N\}$, and vanishes outside a larger cap. By \cref{prop:coldf-entrance}, the mean of the weight is at least $1-\eps$ for large $N$, where $\eps>0$ is small and fixed. By \cref{prop:coldf-residence}, the path then stays in a slightly larger cap up to times of order $\log R_N/a_2$, outside an event whose probability is exponentially small in $R_N/\log R_N$. We also multiply the endpoint measure by a cutoff function that depends only on $x_1^2$, equals one on $\{x_1^2\ge rN\}$, and vanishes on $\{x_1^2\le rN/2\}$, for a fixed $r>0$. We bound the derivatives of the cutoff and the mass of the region outside which it equals one (\cref{lem:coldf-collar,lem:coldf-cutoff}).

\paragraph{The conditional relative entropy of the remaining coordinates.}
In \cref{sec:scores}, we compute the time derivative of the conditional relative entropy of the remaining coordinates given the first ones exactly (\cref{prop:score-entropy-identity}) and prove a logarithmic Sobolev inequality for this conditional relative entropy (\cref{prop:score-conditional-lsi}). It follows from the Gaussian logarithmic Sobolev inequality \cite{Gross1975} after a comparison of the metric of the remaining coordinates (\cref{lem:score-schur}). The entropy therefore decays at a rate close to $4b$, where $b$ is the smallest of the gaps $a_j$ of the remaining coordinates, up to errors from the cutoff function. At a fixed temperature, the upper bound on the density of the weighted law gives an initial value of order $N$ at the time $T_{\mathrm e}+a_2^{-1}$ (\cref{lem:coldf-initial-entropy}). Heuristically, if only $x_2$ is retained, decay at rate $4a_3$ during a time close to $\log R_N/(4a_2)$ multiplies the entropy by about $R_N^{-a_3/a_2}$. Since $N$ is of order $R_N^3$, this does not beat the initial value unless $a_3>3a_2$. To overcome this, we retain all coordinates with $a_j\le16a_2/r$, and their number is bounded (\cref{lem:coldf-bounded-head}). On the support of the cutoff function, the metric of the sphere in graph coordinates is at least $r/2$ times the Euclidean metric. The Gaussian logarithmic Sobolev inequality for the remaining coordinates then bounds the entropy by $(32a_2)^{-1}$ times its dissipation (\cref{lem:coldf-coarse-lsi}). After the error terms are absorbed, the entropy decays at rate $16a_2$, which multiplies it by about $R_N^{-4}$ during this time. This beats the initial value, and the entropy tends to zero at the times $t_u$ (\cref{prop:coldf-conditional-entropy}).

\paragraph{The first coordinates in total variation.}
We upgrade weak convergence to convergence in total variation by Gaussian smoothing (\cref{csh-thm:weak-to-tv}). For this, we need that the limit $\mu$ has finite Fisher information, and that the laws $\rho_{\mathrm z}$ are close in total variation to laws with bounded Fisher information. The limit is a Gaussian convolution, whose Fisher information is at most the dimension; no moment of the Cauchy law is needed (\cref{csh-lem:convolution-fisher}). For the time-$t$ law, we bound the score with a Bismut-type formula over the final time interval of length $a_2^{-1}$ (\cref{csr-thm:reset,csr-cor:cold-scale}). This formula controls the derivative, along a rotation in the plane of two eigencoordinates, of the logarithm of the density of an endpoint law weighted by a functional of the path. The bound uses only the final interval of the original uniformly initialized diffusion, with no score bound before that interval; its left-endpoint law may be evolved and prefix-weighted. Such formulas go back to Bismut \cite{Bismut1984} and to Elworthy and Li \cite[Theorems~2.1 and~3.1]{ElworthyLi1994}. With the Fisher information of the coordinates in the graph chart (\cref{csh-lem:graph-fisher}), this leads to \cref{csh-cor:cold-head}, which we use in the approach from below. At a fixed temperature, we apply the formula over final intervals of length $a_j^{-1}\le a_2^{-1}$, bound the Fisher information of finitely many coordinates directly in the graph chart, and apply \cref{csh-thm:weak-to-tv}. This gives \cref{prop:coldf-finite-head-tv}, and \cref{cq-hc-head-smoothing} is its case of the second coordinate.

\paragraph{The Gibbs measure.}
The last term in \eqref{eq:ov-closure} is small by \cref{mesocold-prop:stationary-graph}. The parameters of the proof are chosen in the order of \cref{tab:coldf-parameters}. Since $J_N$ is bounded, \cref{sec:coldf-assembly} combines the estimates along subsequences on which $J_N$ is constant.

\subsection{The approach from below}\label{sec:ov-cold-meso}

Along $c_N=1+\epsilon_N$, the top fraction $\theta=\theta_N$ tends to zero, and $m=\theta Na_2$ may tend to infinity arbitrarily slowly. The main difficulty compared with a fixed temperature is uniformity: the time scales $\theta^{-2}$ and $a_2^{-1}$ and the size $\theta^{-1/2}$ of the first unnormalized coordinate all depend on $\theta$, and every error must be bounded by a negative power of $m$. As we describe in \cref{sec:coldm-outline}, the mean $\E|Y(t)|^2$ decreases like $N(1+t)^{-1/2}$ up to the time $\theta^{-2}$ and like $N\theta^{-2}t^{-3/2}$ afterwards, until a time of order $a_2^{-1}$; after that time, it is of order $\theta^{-2}$, with its radial part determined by the first coordinate through $\lvert Y(t)\rvert^2\approx Y_1(t)^2/\theta$. In \cref{lem:coldm-renewal,cpm-prop:all-moments}, we prove renewal estimates and moment bounds of all fixed orders with constants that do not depend on $\theta$. Let $\tau=m^{\mathfrak a}\theta^{-2}$ with $\mathfrak a=1/10$, let $H_i=\sqrt\theta\,Y_i(\tau)$, and let $t_m(u)=\log(2m)/(4a_2)+u/a_2$. Then the following hold.
\begin{itemize}
\item The vector $(H_1,\dots,H_J)$ is close to a standard Gaussian vector (\cref{cpm-lem:finite-seed}).
\item The process $\theta^2|Y(t)|^2$ stays close to $H_1^2$ along a time interval of length of order $a_2^{-1}\log m$ that contains the times $t_m(u)$ for $u$ in a compact set, with an error bounded by a negative power of $m$ in every fixed $L^p$ norm (\cref{cpm-thm:radial-path}).
\item Let $E=\{\ell_-\le\lvert H_1\rvert\le\ell_+,\ \lvert H_i\rvert\le\ell_+\ (2\le i\le J)\}$. On $E$, outside an event of probability at most $Cm^{-B_0}$ for every fixed $B_0>0$, the path does not leave the domain where $X_1^2/(\theta N)\in[1/4,4]$ during the time interval of the previous item (\cref{cpm-cor:actual-residence}). The losses from killing the path on leaving this domain and from the cutoff function are controlled by \cref{cpm-cor:killed-collars}. We choose the bounds $\ell_-,\ell_+$ so that $\PP(E)$ is arbitrarily close to one and condition the path law on $E$.
\end{itemize}
At the times $t_m(u)$, the analog of \eqref{eq:ov-ratio} is $\sqrt{2a_2}X_2\approx e^{-2u}H_2/|H_1|+G_2$, which gives the profile $\cV$ and the lower bound (\cref{mesocold-thm:weak-profile}).

For the upper bound, the initial value of the conditional relative entropy comes from a different argument. \Cref{mc-renyi-thm} rests on the density bounds of \cref{sec:density}, which we describe in \cref{sec:ov-critical-density}: at times $t\ge\theta^{-2}$, every moment of the density of the time-$t$ law with respect to the Gibbs measure is at most $e^{O(N\theta^3)}=e^{O(m^3)}$. The initial conditional relative entropy is then of order $m^3$. Heuristically, decay at rate $4a_3$ over an interval of length $(1/4-1/100)a_2^{-1}\log m$ would multiply the entropy by $m^{-(24/25)(a_3/a_2)}$. If $a_3/a_2$ is close to one, this does not beat the initial factor $m^3$. To overcome this, we keep the first $J$ coordinates, with $J$ so large that $b=a_{J+1}\ge6a_2$. Then the conditional relative entropy of the remaining coordinates decays at a rate at least $4\cdot\frac78\cdot b$, up to errors of order $m^{-1}$ (\cref{cce-thm:consumer}). Over the interval from $\mathfrak b\,a_2^{-1}\log(em)$ to $t_m(u)$, of length about $(\frac14-\frac1{100})a_2^{-1}\log m$, the entropy is multiplied by at most $m^{-5}$, which beats $m^3$ (\cref{cce-cor:quantitative}). We choose the parameters in the order of \cref{tab:coldm-parameters}.

Finally, the convergence is uniform over all admissible gap vectors in $\mathcal A_N$ (\cref{def:coldm-admissible}) with $\theta\le1/M$ and $m\ge M$, in the iterated limit $\lim_{M\to\infty}\limsup_{N\to\infty}$ (\cref{ccf-cor:uniform-envelope}). We deduce it from the statement along sequences by a diagonal argument (\cref{lem:coldm-transfer}), and this is the form that we use in \cref{sec:outer-cold}.

\section{The critical window}\label{sec:ov-critical}

In the critical window $c_N=1+\sigma N^{-1/3}$, the half-precisions $r_i=p_i/2$ are of order $(i/N)^{2/3}$ for every $i$, including $i=1$ (\cref{cg-canonical-weyl}). For every fixed $i$, the inverse drift rate $(2r_i)^{-1}$ is of order $N^{2/3}$, and the limiting dynamics retains the individual scaled rates. To prove \cref{thm:intro-critical}, we construct a countable limit of the dynamics in \cref{sec:crit-process}, and in \cref{sec:crit-profile} we show that the distance converges to the distance between the normalized limit and the limiting Gibbs law. We write $b=N^{2/3}$.

\subsection{The critical limit process}\label{sec:ov-critical-process}

Let $R_{i,N}=br_{i,N}$ be the scaled half-precisions. We rescale the unnormalized process \eqref{eq:ov-unnormalized} with $\rho_i=r_{i,N}$ by
\begin{equation}\label{eq:ov-critical-scaling}
U_{i,N}(s)=N^{-1/6}Y_i(bs),\qquad Z_N(s)=b^{-1}|Y(bs)|^2,\qquad N^{-1/3}X_i(bs)=\frac{U_{i,N}(s)}{\sqrt{Z_N(s)}},
\end{equation}
so that $dU_{i,N}=-2R_{i,N}U_{i,N}\,ds+\sqrt{2Z_N}\,dB_i^{(N)}$ for independent Brownian motions $B_i^{(N)}$; see \eqref{eq:cproc-scaling}. Each coordinate starts at $U_{i,N}(0)=N^{-1/6}g_i$, which tends to zero. The rescaled squared norm $Z_N=N^{-1/3}\sum_iU_{i,N}^2$ is a sum over all coordinates, and the corresponding series for the limiting coordinates diverges. We describe the limit of $Z_N$ instead through its mean and its fluctuation. Let $\psi_N(s)=\E Z_N(s)=N^{1/3}\bar h(bs)$. Then $\psi_N$ converges to the mean function $\psi_R$ (\cref{cd-mean}), which is determined by its Laplace transform for $p>0$:
\[
\int_0^\infty e^{-ps}\psi_R(s)\,ds=\frac1{2\Lambda_R(p)},\qquad \Lambda_R(p)=\frac12\sum_{i\ge1}\Big(\frac1{R_i}-\frac1{R_i+p/4}\Big).
\]
The mean function solves a Volterra equation that is the rescaled limit of the renewal equation for $\bar h$ (\cref{sec:ov-hot-comparison}), and in this sense it is the rescaled limit of the scalar equation of Cugliandolo and Dean. Note that $\sqrt s\,\psi_R(s)\to\psi_*\in(0,\infty)$ as $s\downarrow0$. The fluctuation $Z_N-\psi_N$ converges as well, and the limit $(U,Z)$ solves the countable system \eqref{cd-limiting-system}:
\[
\begin{gathered}
U_i(s)=\sqrt2\int_0^se^{-2R_i(s-v)}\sqrt{Z(v)}\,dB_i(v)\quad(i\ge1),\qquad Z=\psi_R+V,\\
V(s)=\sqrt8\sum_{i\ge1}\int_0^sk_i(s-v)\sqrt{Z(v)}\,U_i(v)\,dB_i(v),
\end{gathered}
\]
with the explicit kernels $k_i$ of \eqref{cd-H-limit}. This is the critical limit process of \cref{cd-functional}. We show there that its law is unique and that finitely many rescaled eigencoordinates converge to the coordinates $\xi_i=U_i/\sqrt Z$ of the normalized critical limit process; see \eqref{cd-angular-functional}. Uniqueness comes from a Picard iteration for a system in which the noise amplitude $\sqrt{2Z}$ and a weighted norm of the coordinates are truncated (\cref{cd-clipped-picard}), and the moment bounds that we need for tightness come from \cref{cd-heat-profiles,cd-lift-moments}. A stochastic integral is not a continuous function of its integrand and its driving path. We identify the stochastic integrals of a limit point through the joint laws of the rescaled processes, by approximating them with Riemann sums (\cref{lem:cproc-joint-law-identification}).

The start is singular, and this is how the uniform initial distribution enters the limit. Every coordinate starts at zero, while $Z(s)\sim\psi_*s^{-1/2}$ and the weighted norm $\sum_iU_i(s)^2/R_i$ tends to $2$ as $s\downarrow0$ (\cref{rem:cproc-entrance}). In finite dimension, this weighted norm is a martingale whose initial value $N^{-1/3}\sum_ig_i^2/R_{i,N}$ is spread over all coordinates, as it is for a uniform point of $S_N$.

The rescaled Gibbs measures converge as well. By \cref{cd-pin}, the first coordinates of $N^{-1/3}x$ under $\pi_{N,c_N}$ converge in total variation to those of $\rho_R$, the Gaussian sequence with variances $(2R_i)^{-1}$ conditioned on the renormalized radial constraint of \cref{def:cond-countable}. At the critical temperature, this law is due to Du and Huang \cite[Section~2.2]{DuHuang2026}. The proof of \cref{cd-profile} compares the normalized critical entrance process with this limiting Gibbs law.

\subsection{Density bounds}\label{sec:ov-critical-density}

The second ingredient of the critical window, which we also use along $c_N=1+\epsilon_N$, bounds the density of the time-$t$ law with respect to the Gibbs measure in every space $L^p$, at times when the distance is still close to one. By \cref{thm:dens-main}, under the hypotheses of \cref{def:dens-hyp} on a time interval $[0,S]$, we have for every fixed $p>1$
\begin{equation}\label{eq:ov-density}
\log\int_{S_N}\Big(\frac{d(\nu_NP^r_t)}{d\pi_r}\Big)^p\,d\pi_r\le C_pN(1+t)^{-3/2},\qquad 0\le t\le S .
\end{equation}
Heuristically, the right side counts the coordinates that have not equilibrated at time $t$, namely those with $r_it\lesssim1$, and each of them contributes a bounded amount. In the critical window, the hypotheses hold on $[0,KN^{2/3}]$, and the right side is bounded at times of order $N^{2/3}$ (\cref{cl3-actual-source-density}). With the Poincar\'e constant of order $N^{2/3}$ of \cref{cg-critical-lsi}, we deduce from the $L^2$ bound at time $b$ that $D_N(b+u)\le Ce^{-u/(K_{\mathrm P}b)}$, where $K_{\mathrm P}b$ is an upper bound on the Poincar\'e constant (see \eqref{eq:cprof-l2-upper}). This bound gives the behavior of the critical profile at infinity (\cref{cg-source-l2-decay}).

In the proof, we differentiate the R\'enyi divergence of the time-$t$ law with respect to a moving reference measure, the Bingham comparison law $\mu_{\gamma t}$ at an earlier time $\gamma t$ (\cref{lem:dens-derivative}). R\'enyi divergences were introduced in \cite{Renyi1961}, and Vempala and Wibisono computed their derivative along the Langevin dynamics when the reference measure is stationary \cite[Lemmas~5 and~6]{VempalaWibisono2019}; here the reference measure moves. A logarithmic Sobolev inequality for $\mu_{\gamma t}$ with constant of order $1+t$ (\cref{cg-critical-lsi}) bounds the dissipation from below. The error terms are quadratic forms in the coordinates with small coefficients, because a term common to all coordinates cancels exactly (\cref{lem:dens-coefficients}). We compute their exponential moments under $\mu_{\gamma t}$ exactly from \cref{gp-real-tilt} (\cref{lem:dens-tilt}). A scalar differential inequality closes the argument (\cref{cg-renyi-differential-inequality}).

The logarithmic Sobolev inequalities come from \cref{sec:inequalities}. Extending functions on the sphere to Gaussian space, we find logarithmic Sobolev inequalities with an additive error term (\cref{cg-canonical-tube-entropy}). Combined with Rothaus's lemma \cite{Rothaus1985} and a Poincar\'e inequality, they imply a logarithmic Sobolev inequality as soon as three variances are comparable to the largest one (\cref{cg-three-soft-lsi}). The Poincar\'e inequalities are proved separately when many precisions are comparable to the smallest one (\cref{cg-many-soft-pi}), and when only a few precisions are close to the smallest one, which is the case of the Gibbs measure in the critical window (\cref{cg-folded-pi,cg-full-sphere-bridge}).

\subsection{Convergence of the distance}\label{sec:ov-critical-profile}

Let $\mu^\infty_s$ be the law of $\xi(s)$ on $\R^{\N}$, and let $F_R(s)=\|\mu^\infty_s-\rho_R\|_{\TV}$. Let $(r_{\cdot,N})$ be a deterministic sequence of half-precisions that satisfies the critical spectral conditions and converges to $R$. We prove in \cref{cd-profile} that $D_N(bs)\to F_R(s)$ uniformly on compact subsets of $(0,\infty)$, and that $F_R$ is continuous and strictly decreasing, with $F_R(0+)=1$ and $F_R(\infty)=0$. The obstacle is again that $D_N$ involves all coordinates: the weak convergence of finitely many coordinates of \cref{cd-functional} controls neither the remaining coordinates nor the total variation distance of the first ones. We first prove convergence at every fixed positive time (\cref{cd-pointwise-profile}), in two steps.

\paragraph{The remaining coordinates.}
By \cref{cd-averaged-tail}, for every $s_0>0$ we have $0\le D_N(bs)-D_N^{\le J}(bs)\le CJ^{-1/3}$ for all $s\ge s_0$, where $D_N^{\le J}$ is the distance between the laws of the first $J$ coordinates and $C$ depends on $s_0$. The argument is as follows. The density of the time-$t$ law with respect to the Gibbs measure is bounded in $L^2$ at $t=s_0b/2$ (\cref{cl3-actual-source-density}). The smoothing of the finite-dimensional semigroup then bounds its energy at every time $bs$ with $s\ge s_0$ (\cref{cd-finite-smoothing}). Next, the conditional law of the remaining coordinates given the first $J$ satisfies a logarithmic Sobolev inequality with constant $Cb/(\gamma J^{2/3})$, uniformly over all conditioning values (\cref{cd-tail-lsi}); we deduce it from \cref{cg-many-soft-pi,cg-three-soft-lsi} on spheres of arbitrary radius (\cref{lem:cprof-radius}). The resulting Poincar\'e inequality bounds the conditional variance of the density by a multiple of $J^{-2/3}$ times its energy, and we obtain the bound $J^{-1/3}$ by comparing the $L^1$ and $L^2$ norms. Here $J$ is fixed before $N\to\infty$.

\paragraph{The first coordinates.}
For fixed $J$ and $s>0$, the total variation error between the first $J$ rescaled coordinates under $\nu_NP_{bs}$ and their limiting law tends to zero (\cref{cd-head-current}). Weak convergence holds by \cref{cd-functional}. To upgrade it, we integrate by parts under the Gibbs measure along vector fields that move the first $J$ coordinates and compensate in the remaining ones. The divergences of these fields are bounded in $L^2(\pi_N)$ through inverse moments of a block of coordinates, which follow from the Gaussian domination of the Gibbs measure (\cref{cd-pin,cd-stationary-fields}). Together with the density and energy bounds above, this gives a bound on translations of the first-coordinate law that is uniform in $N$ and in $s\ge s_0>0$. Mollification and weak convergence then give convergence in total variation at each fixed $s$. Since total variation on $\R^{\N}$ is the limit of the distances between the first $J$ coordinates (\cref{lem:cprof-product-tv}), we combine this convergence with the bound on the remaining coordinates, let $N\to\infty$, and then let $J\to\infty$. This proves $D_N(bs)\to F_R(s)$ for every $s>0$ (\cref{cd-pointwise-profile}).

\paragraph{Continuity, positivity, and strict decrease.}
We prove these properties of $F_R$ with estimates for the finite-dimensional semigroups that are uniform in $N$, and we do not need a semigroup for the limiting process. By the spectral theorem, $\|(P_{bh}-I)P_{bt}u\|_{L^2(\pi_N)}\le h\|u\|_{L^2(\pi_N)}/(et)$ for $t>0$ and $h\ge0$ (\cref{cd-finite-smoothing}). We apply this bound to the density at time $s_0b/2$, and we find that $\|\nu_NP_{bt}-\nu_NP_{bs}\|_{\TV}\le L|t-s|$ for $s,t\ge s_0$, where $L$ does not depend on $N$. This bound passes to the limit through the weak convergence of the first $J$ coordinates and \cref{lem:cprof-product-tv}, and $F_R$ is locally Lipschitz (\cref{lem:cprof-limit-continuity}). The exponential lower bound on $D_N$ of \cref{sec:ov-critical-goe} passes to $F_R$ by the convergence at every fixed time, and $F_R$ is positive. For strict decrease, suppose that $F_R(s_1)=F_R(s_2)$ for some $s_1<s_2$, and write $f-1=g_+-g_-$, where $f$ is the density of the law at time $bs_1$ and $g_\pm\ge0$. Then the correlations $\langle g_+,P_{bt}g_-\rangle_{L^2(\pi_N)}$ tend to zero for $t\in[s_2-s_1,2(s_2-s_1)]$, while the constant terms of their spectral expansions tend to $F_R(s_1)^2>0$ (\cref{cd-finite-correlation}). On the time scale $b$, the spectral gap of \cref{cg-critical-lsi} is bounded below uniformly in $N$, and the sums of the absolute values of the other spectral coefficients are bounded. An argument with Chebyshev polynomials then forces $F_R(s_1)=0$, which contradicts positivity (\cref{cd-vanishing-correlations}). Since $D_N(bs)$ is nonincreasing in $s$ and converges at every $s$ to the continuous function $F_R$, a finite grid of times gives the uniform convergence on compact sets (\cref{cd-profile}). We record the order in which the parameters are chosen in \cref{tab:cprof-order}.

\subsection{Lower bounds and the GOE}\label{sec:ov-critical-goe}

The lower bounds on the critical time scale do not use the profile. A finite-dimensional estimate at a short critical time shows that $D_N(s_*b)\ge3/4$ (\cref{cg-entrance-lower}). For a reversible semigroup, a lower bound at time $2\ell$ and a bound on the $L^4$ norm of the density at time $\ell$ imply an exponential lower bound at all times (\cref{cl3-density-two-time-lower}). With \cref{cl3-actual-source-density}, we find that $D_N(t)\ge c_1e^{-C_1t/b}$ for all $t\ge0$. Together with the upper bound \eqref{eq:cprof-l2-upper}, this gives $c_2b\log(1/\eps)\le t_N(\eps)\le C_2b\log(1/\eps)$ for every $\eps\in(0,1/2)$, including accuracies that depend on $N$ (\cref{cl3-density-clock}). Combining the lower bound with the pointwise convergence \eqref{eq:cprof-pointwise} proved in \cref{cd-profile}, we have $F_R(s)\ge c_1e^{-C_1s}$ (\cref{critical-finite-time-positivity}).

For the GOE, the half-precisions satisfy the critical spectral conditions on events of probability at least $1-\eta$, uniformly for $\sigma$ in compact sets, and the spectral data converge jointly in distribution to their limits, which are functions of the reflected GOE Airy point process $(\chi_i)$, the limit of $N^{2/3}(2-\lambda_i)$, for finitely many values of $\sigma$ at once (\cref{cg-canonical-weyl}). The finite and limiting profiles and mixing times are Borel functions of the spectral data (\cref{lem:cprof-finite,lem:cprof-measurable}). The maps from the spectral data to the finite profiles depend on $N$. We control them only along convergent sequences of spectral data that satisfy the critical spectral conditions with fixed constants (\cref{cd-profile,cd-quantiles}). A localized form of the continuous mapping theorem (\cref{lem:cprof-varying-map}), applied on the events where these conditions hold, then gives \cref{cd-goe-profile}, jointly with the spectral data and for finitely many temperatures at once. The limit is a function of the Airy point process arising from the distributional edge limit, and the critical mixing profile is random. Since $F_\sigma^{-1}(\eps)/F_\sigma^{-1}(1-\eps)>1$ almost surely, there is no cutoff.

\section{The critical mixing profile far from the critical temperature}\label{sec:ov-outer}

\Cref{thm:intro-outer} concerns the iterated limit in which $N\to\infty$ first, at fixed $\sigma=\mp S$, and then $S\to\infty$. The mesoscopic theorems give no information here, since they assume $N\delta_N^3\to\infty$ or $m_N\to\infty$, and the critical theorem holds at fixed $\sigma$. The link between the regimes is that several estimates of \cref{part:tools,part:hot,part:cold} hold at every finite $N$, with constants that depend only on the spacing of the precisions, and not on $N$ or on the size of the effective parameter, once this parameter exceeds a fixed threshold. We use them for finite sequences that approximate the limiting rates of the critical window: we let $N\to\infty$ with the effective parameter fixed, and only afterwards let it tend to infinity.

\paragraph{Finite approximations.}
Fix a realization of the Airy point process outside a null set. For $\xi>0$ and all sufficiently large $N$ depending on $\xi$, we construct in \cref{oc-approximants} the precisions
\[
p_{i,N}=N^{-2/3}(\Delta_i+\xi)\quad(i\le N/2),\qquad p_{i,N}=\gamma_NN^{-2/3}(\Delta_i+\xi)\quad(i>N/2),
\]
with $\gamma_N\in(1,3]$ chosen such that $\sum_ip_{i,N}^{-1}=N$. The smallest precision is $\xi N^{-2/3}$, so that $M=Np_{1,N}^{3/2}=\xi^{3/2}$ does not depend on $N$, and the spacing constants do not depend on $N$ or $\xi$. The half-precisions $p_{i,N}/2$ satisfy the critical spectral conditions of \cref{def:spec-critical-conditions} and converge to $R=R^{\mathscr S(\xi)}$, and by \cref{cd-profile} their distances converge to $F_{\mathscr S(\xi)}$.

\paragraph{Far above the critical temperature.}
In \cref{sec:outer-hot}, we take $\xi=\alpha^2$ with $\alpha$ large. For these approximations, we bound the three errors of \cref{sec:ov-hot} at finite $N$, with constants that do not depend on $N$ or $\alpha$. At the time $t=w/d_N$, the comparison error is at most $Ce^{-w}$ by \eqref{eq:ov-global-bridge}, and the relative errors are at most $Cwe^{-2w}$ by \cref{hi3-information-envelopes}. Further, $\eta_q$ is of order $\alpha^{-3/2}$, so that \cref{gp-pinned-lan-quantitative-third} applies. The information converges as $N\to\infty$: by \eqref{eq:ov-info-formula} and \cref{cd-mean}, we have $\cI_N(N^{2/3}s)\to\psi''(2s)/(8\psi(s)^2)$, where $\psi$ is the mean function of the limit (\cref{oc-information-limit}). As $\alpha\to\infty$, the transient part of $\psi$ is the Laplace transform of a positive measure with an explicit real resolvent, whose asymptotics follow from \cref{pr-real-measure-transfer} (\cref{oc-derivative-heat}). At the times $(w^*_\alpha+u)/\alpha^2$ with $w^*_\alpha=\frac14(\log\alpha^3-\frac32\log\log\alpha^3-\log(16\sqrt\pi))$, the limiting information tends to $e^{-4u}$. We let $N\to\infty$ at fixed $\alpha$, then $\alpha\to\infty$, and finally pass from $\alpha$ to $S$ through $\alpha^2=\varrho_{-S}$. This proves \cref{oc-full-hot}; the order of the choices is in \cref{t:outh-choices}.

\paragraph{Far below the critical temperature.}
In \cref{sec:outer-cold}, we take $\xi=\varrho_S$, which tends to zero as $S\to\infty$. By \cref{cot-deficit}, the scaled gaps $a_{i,N}=(p_{i,N}-p_{1,N})/2$ are admissible in the sense of \cref{def:coldm-admissible}, with constants that do not depend on $S$, while $N^{2/3}a_{2,N}=\Delta_2/2$, $N^{1/3}\theta_N\to S-\Xi$, and $m_N\to(S-\Xi)\Delta_2/2$. At fixed $S$, the parameter $m_N$ has a finite limit, and \cref{ccf-thm:full-profile} does not apply, but the uniform statement \cref{ccf-cor:uniform-envelope} does. For every sufficiently large $L$ and all $S$ with $(S-\Xi)\Delta_2/2>L$, it implies that the error at fixed $S$ is at most $E_I(L)$ in the limit $N\to\infty$, where $E_I(L)\to0$ as $L\to\infty$. The critical theorem identifies the limit of the distance at the corresponding times with $F_S(\tau^{\mathrm c}_S+2u/\Delta_2)$. Letting $S\to\infty$ and then $L\to\infty$ proves \cref{cot-transfer}.

\section{Dependencies}\label{sec:ov-dependencies}

In \cref{tab:ov-dependencies}, we list for each section its main results and the earlier sections whose results it uses. Every section uses the conventions of \cref{sec:model}, which we do not list.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.5\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}@{}}
\toprule
Section & Main results & Uses Sections\\
\midrule
\ref{sec:spectral} & random-matrix inputs; the Lagrange multiplier & ---\\
\ref{sec:conditioning} & Gaussian laws conditioned on a sphere & ---\\
\ref{sec:likelihood} & \cref{gp-pinned-lan-quantitative-third,gp-pinned-lan} & \ref{sec:conditioning}\\
\ref{sec:heat} & covariance evolution; \cref{mc-exact-info,hi3-information-envelopes,cd-heat-profiles} & \ref{sec:conditioning}\\
\ref{sec:inequalities} & \cref{sgl-semigroup-gradient,ht-many-soft-sharp-gaps,cg-critical-lsi} & \ref{sec:spectral}, \ref{sec:conditioning}, \ref{sec:heat}\\
\ref{sec:comparison} & \cref{pc-centered-defect-transfer,ht-bingham-bridge,rp-general-flux} & \ref{sec:conditioning}, \ref{sec:heat}, \ref{sec:inequalities}\\
\ref{sec:process} & \cref{lem:proc-normalization,iw-chemical-occupation,hmr-main,cd-lift-moments} & \ref{sec:conditioning}, \ref{sec:heat}, \ref{sec:inequalities}\\
\ref{sec:scores} & \cref{csr-thm:reset,csh-thm:weak-to-tv,cce-thm:consumer} & ---\\
\ref{sec:density} & \cref{thm:dens-main,cl3-actual-source-density} & \ref{sec:conditioning}, \ref{sec:heat}, \ref{sec:inequalities}\\
\midrule
\ref{sec:hot-fixed} & \cref{thm:intro-main}(2) & \ref{sec:spectral}, \ref{sec:likelihood}, \ref{sec:heat}, \ref{sec:comparison}\\
\ref{sec:hot-meso} & \cref{thm:intro-main}(3) & \ref{sec:spectral}--\ref{sec:heat}, \ref{sec:comparison}, \ref{sec:process}\\
\ref{sec:infinite} & \cref{thm:intro-main}(1), \cref{thm:intro-bounded} & \ref{sec:spectral}, \ref{sec:heat}, \ref{sec:comparison}, \ref{sec:hot-fixed}\\
\midrule
\ref{sec:cold-fixed} & \cref{thm:intro-main}(5) & \ref{sec:spectral}, \ref{sec:process}, \ref{sec:scores}\\
\ref{sec:cold-meso} & \cref{thm:intro-main}(4) & \ref{sec:spectral}, \ref{sec:inequalities}, \ref{sec:process}--\ref{sec:density}, \ref{sec:cold-fixed}\\
\midrule
\ref{sec:crit-process} & the critical limit process; \cref{cd-pin} & \ref{sec:spectral}, \ref{sec:conditioning}, \ref{sec:heat}, \ref{sec:process}\\
\ref{sec:crit-profile} & \cref{thm:intro-critical} & \ref{sec:spectral}, \ref{sec:conditioning}, \ref{sec:heat}, \ref{sec:inequalities}, \ref{sec:process}, \ref{sec:density}, \ref{sec:crit-process}\\
\ref{sec:outer-hot} & \cref{thm:intro-outer}, first part & \ref{sec:spectral}, \ref{sec:likelihood}, \ref{sec:heat}, \ref{sec:hot-meso}, \ref{sec:crit-process}, \ref{sec:crit-profile}\\
\ref{sec:outer-cold} & \cref{thm:intro-outer}, second part & \ref{sec:spectral}, \ref{sec:conditioning}, \ref{sec:cold-meso}, \ref{sec:crit-profile}, \ref{sec:outer-hot}\\
\bottomrule
\end{tabular}
\caption{Main results of each section and the earlier sections that it uses, besides \cref{sec:model}. Sections~\ref{sec:conditioning}--\ref{sec:density} form \cref{part:tools}.}
\label{tab:ov-dependencies}
\end{table}

%% file: sections/03-model.tex
\chapter{The model, conventions, and the limiting profiles}\label{sec:model}\label{sec-model}
\aliaslabel{ht-general-matrix-model}{eq:model-general}
\aliaslabel{ht-canonical-equation}{eq:model-multiplier}

This section fixes the model and the conventions used throughout the paper.
In \Cref{sec:model-model}, we define the spherical Langevin dynamics and its Gibbs measure, and record three exact reductions: diagonalization of the disorder, invariance under adding a multiple of the identity to the quadratic form, and invariance under reflections of eigencoordinates (\Cref{lem:model-symmetry}). We also name the symmetry sectors of $L^2$ (\Cref{def:model-sectors}).
\Cref{sec:model-equilibrium} introduces the Lagrange multiplier and the precisions of the Gaussian representation of the Gibbs measure, the information of one variance sequence relative to another (\Cref{def:model-information}), and the parameters attached to each temperature regime.
\Cref{sec:model-distances} defines the total variation distance, the mixing times, and what we mean by a mixing profile, by a cutoff profile, and by cutoff (\Cref{def:model-profiles}), and recalls standard facts about total variation and relative entropy (\Cref{lem:model-tv}).
\Cref{sec:model-quantifiers} states once how probabilities over the disorder and the constants in our estimates are quantified.
In \Cref{sec:model-profiles}, we prove the properties of the three cutoff profiles $\Psi$, $\cV$, and $\cV_\theta$ (\Cref{cot-profile}), and show that pointwise convergence of a nonincreasing distance to a profile implies locally uniform convergence and convergence of the mixing times (\Cref{hp-monotone-profile-transfer}).

The section uses no earlier results. Its definitions are used everywhere. \Cref{cot-profile,hp-monotone-profile-transfer} are used in each section that identifies a profile, namely \Cref{sec:hot-fixed,sec:hot-meso,sec:infinite,sec:cold-fixed,sec:cold-meso,sec:outer-hot,sec:outer-cold}.

\section{The model}\label{sec:model-model}

\paragraph{Disorder.}
Fix $N\ge2$. Let $W_N=(W_{ij})_{i,j=1}^N$ be a matrix from the Gaussian orthogonal ensemble (GOE): a real symmetric random matrix whose entries $W_{ij}$, $1\le i\le j\le N$, are independent centered Gaussian random variables with $\E W_{ij}^2=1/N$ for $i<j$ and $\E W_{ii}^2=2/N$. We denote its eigenvalues by $\lambda_1\ge\lambda_2\ge\cdots\ge\lambda_N$. We write $\lambda_{i,N}$ when the dependence on $N$ matters. Almost surely the eigenvalues are distinct. Indeed, the discriminant of the characteristic polynomial of a symmetric matrix is a polynomial in its entries which does not vanish at a diagonal matrix with distinct diagonal entries. Its zero set has Lebesgue measure zero, while the law of $W_N$ has a density with respect to Lebesgue measure on the space of real symmetric matrices. We write
\[
\rho_{\mathrm{sc}}(x)=\frac{\sqrt{\max\{4-x^2,0\}}}{2\pi}
\]
for the semicircle density.

\paragraph{The dynamics.}
Let $S_N=\{x\in\R^N:|x|^2=N\}$, where $|\cdot|$ is the Euclidean norm, and let $\nu_N$ be the uniform probability measure on $S_N$. We write $\nabla_{S_N}$ and $\Delta_{S_N}$ for the gradient and the Laplace--Beltrami operator of $S_N$ with the metric induced from $\R^N$, and $\ip{\cdot}{\cdot}$ for the Euclidean inner product. For an inverse temperature $\beta\ge0$, we set $c=\sqrt2\,\beta$ and
\begin{equation}\label{model-original}
H_N(x)=\frac{x^\T W_Nx}{\sqrt2},\qquad
L=\Delta_{S_N}+\beta\nabla_{S_N}H_N\cdot\nabla_{S_N},\qquad
\pi_{N,c}(dx)=\frac{e^{\beta H_N(x)}\,\nu_N(dx)}{\int_{S_N}e^{\beta H_N}\,d\nu_N}.
\end{equation}
The inverse temperature multiplies $H_N$ and is not part of it: the Gibbs weight is $e^{+\beta H_N}$, so the physical energy is $-H_N$.
Note that $\beta H_N(x)=(c/2)\,x^\T W_Nx$. We call $c=\sqrt2\,\beta$ the rescaled inverse temperature, and use it in place of $\beta$ throughout. Increasing $c$ lowers the temperature. The critical value is $c=1$, that is, $\beta_c=1/\sqrt2$, and high and low temperature mean $c<1$ and $c>1$, respectively. The measure $\pi_{N,c}$ is the Gibbs measure of the quadratic spherical spin glass (the $2$-spin spherical Sherrington--Kirkpatrick model) introduced by Kosterlitz, Thouless, and Jones \cite{KosterlitzThoulessJones1976}. As a probability measure on a sphere with density proportional to the exponential of a quadratic form, it is a Bingham distribution \cite{Bingham1974}. We write $P_t=e^{tL}$ for the Markov semigroup generated by $L$, and, for a probability measure $\mu$ on $S_N$, we write $\mu P_t$ for the law at time $t$ of the diffusion with initial law $\mu$. We call $\mu P_t$ the time-$t$ law.

\paragraph{Normalization.}
The GOE variances $1/N$ off the diagonal and $2/N$ on the diagonal agree with those of the completion matrix for the Sherrington--Kirkpatrick model. In the convention of the Sherrington--Kirkpatrick literature in which the Gibbs weight is $e^{(\beta/2)x^\T Wx}$, our weight $e^{(c/2)x^\T W_Nx}$ has the same form. Thus $c$ plays the role of the SK inverse temperature, and $c=1$ corresponds to $\beta_c^{\mathrm{SK}}=1$. Here the reference measure $\nu_N$ is the uniform probability measure on $S_N$, rather than counting measure on the spin space.

In ambient coordinates, the diffusion generated by $L$ is the solution of
\begin{equation}\label{eq:model-sde}
dX_t=\sqrt2\,\Pi(X_t)\,dB_t+\Big(c\,\Pi(X_t)W_NX_t-\frac{N-1}{N}\,X_t\Big)\,dt,
\qquad \Pi(x)=I-\frac{xx^\T}{N},
\end{equation}
where $X_0\in S_N$ and $B$ is a standard Brownian motion in $\R^N$, independent of $(W_N,X_0)$. For the model, $X_0$ has law $\nu_N$ independently of $W_N$. The noise coefficient is $\sqrt2$, so that the generator contains $\Delta_{S_N}$ and not $\Delta_{S_N}/2$. The coefficients of \eqref{eq:model-sde} are polynomial, hence locally Lipschitz. To see that the solution stays on $S_N$, let $U_t=1-|X_t|^2/N$. Since $x^\T\Pi(x)=(1-|x|^2/N)\,x^\T$ and $\Tr(\Pi(x)\Pi(x)^\T)=N-2|x|^2/N+|x|^4/N^2$, Itô's formula gives
\[
dU_t=-\frac{2U_t}N\Big(\sqrt2\,X_t^\T dB_t+\big(c\,X_t^\T W_NX_t+N-1+U_t\big)\,dt\Big),
\]
up to the exit time of $X$ from any ball. This is a linear equation for $U$ with locally bounded adapted coefficients, and its unique solution with $U_0=0$ is $U\equiv0$. Hence $|X_t|^2=N$ for all $t\ge0$, and in particular the solution exists for all times. For a function $f$ that is smooth near $S_N$, the identities $\beta\nabla_{S_N}H_N(x)=c\,\Pi(x)W_Nx$ and $\Delta_{S_N}f(x)=\Tr(\Pi(x)\nabla^2f(x))-(N-1)N^{-1}\ip{x}{\nabla f(x)}$ for $x\in S_N$ show that the generator of \eqref{eq:model-sde} is $L$.

\paragraph{General quadratic potentials.}
Many tools in this paper hold for an arbitrary deterministic real symmetric matrix $A$ with eigenvalues $\alpha_1\ge\cdots\ge\alpha_N$. For such $A$, we write
\begin{equation}\label{eq:model-general}
L_A=\Delta_{S_N}+\nabla_{S_N}\Big(\frac12x^\T Ax\Big)\cdot\nabla_{S_N},\qquad
P_t^A=e^{tL_A},\qquad
\pi_A(dx)\propto e^{x^\T Ax/2}\,\nu_N(dx).
\end{equation}
The model \eqref{model-original} is the case $A=cW_N$, for which $\alpha_i=c\lambda_i$. Let $V(x)=x^\T Ax/2$. Then $L_Af=e^{-V}\operatorname{div}_{S_N}(e^{V}\nabla_{S_N}f)$, and the divergence theorem on the closed manifold $S_N$ gives, for smooth $f,g$,
\begin{equation}\label{eq:model-dirichlet}
-\int_{S_N}f\,L_Ag\,d\pi_A=\int_{S_N}\ip{\nabla_{S_N}f}{\nabla_{S_N}g}\,d\pi_A .
\end{equation}
In particular, $L_A$ is symmetric and nonpositive on $L^2(\pi_A)$, and $\pi_A$ is reversible and invariant for $P^A_t$. The Dirichlet form of $L_A$ is $f\mapsto\int|\nabla_{S_N}f|^2\,d\pi_A$, built from the tangential gradient. All Poincaré and logarithmic Sobolev inequalities in this paper refer to this Dirichlet form. For a probability measure $\pi$ on $S_N$ and a nonnegative measurable function $g$ with $\pi(g)<\infty$, let $\Ent_\pi(g)=\pi(g\log g)-\pi(g)\log\pi(g)\in[0,\infty]$, with $0\log0=0$. We say that $\pi$ satisfies a Poincaré inequality with constant $C_{\mathrm P}$, and a logarithmic Sobolev inequality with constant $C_{\mathrm{LS}}$, if for all smooth $f$,
\begin{equation}\label{eq:model-fi}
\Var_\pi(f)\le C_{\mathrm P}\,\pi\big(|\nabla_{S_N}f|^2\big),\qquad
\Ent_\pi(f^2)\le C_{\mathrm{LS}}\,\pi\big(|\nabla_{S_N}f|^2\big).
\end{equation}
The spectral gap of $L_A$ is
\[
\lambda_{\mathrm{gap}}(L_A)=\inf\Big\{\frac{\pi_A(|\nabla_{S_N}f|^2)}{\Var_{\pi_A}(f)}:f\text{ smooth and nonconstant}\Big\},
\]
the smallest nonzero eigenvalue of $-L_A$, by compact weighted elliptic spectral theory \cite[Section~2, p.~30]{Setti1998}. The optimal constant in the Poincaré inequality is $1/\lambda_{\mathrm{gap}}(L_A)$. Restricting the infimum to the symmetry sectors of \Cref{def:model-sectors} below, we obtain the spectral gaps of these sectors.

\paragraph{Eigencoordinates.}
Conditional on $W_N$, fix an orthonormal basis $u_1,\dots,u_N$ of eigenvectors of $W_N$, chosen measurably, with $W_Nu_i=\lambda_iu_i$, and set $x_i=\ip{x}{u_i}$. The map $x\mapsto(x_1,\dots,x_N)$ is an orthogonal transformation of $\R^N$. It maps $S_N$ to itself, preserves $\nu_N$, and commutes with $\nabla_{S_N}$ and $\Delta_{S_N}$. In these coordinates,
\begin{equation}\label{eq:model-eigen}
\beta H_N(x)=\frac c2\sum_{i=1}^N\lambda_ix_i^2 .
\end{equation}
The distance between the time-$t$ law and the Gibbs measure does not depend on the choice of eigenbasis, because $\nu_N$ is invariant under rotations and the initial point is independent of $W_N$. When we study the dynamics for a fixed realization of $W_N$, we may therefore assume that $W_N=\diag(\lambda_1,\dots,\lambda_N)$. We call $x_1,\dots,x_N$ the eigencoordinates. No property of the eigenvectors of $W_N$ is used.

\paragraph{Adding a multiple of the identity.}
For every $\tau\in\R$ and $x\in S_N$, we have $x^\T(A+\tau I)x/2=x^\T Ax/2+\tau N/2$. Since the added term is constant on $S_N$, we obtain
\begin{equation}\label{eq:model-shift}
L_{A+\tau I}=L_A,\qquad \pi_{A+\tau I}=\pi_A,\qquad P_t^{A+\tau I}=P_t^A .
\end{equation}
Two choices of $\tau$ are used for the model. Taking $A=cW_N$ and $\tau=-c\lambda_1$, we find the form used at low temperature:
\begin{equation}\label{eq:model-raw}
\begin{gathered}
L=\Delta_{S_N}-\nabla_{S_N}F\cdot\nabla_{S_N},\qquad
\pi_{N,c}(dx)\propto e^{-F(x)}\nu_N(dx),\\
F(x)=\sum_{i=2}^Na_ix_i^2,\qquad
a_i=\frac c2(\lambda_1-\lambda_i).
\end{gathered}
\end{equation}
Here $a_1=0\le a_2\le\cdots\le a_N$, and we call the $a_i$ the scaled eigenvalue gaps. Similarly, for any $z>c\lambda_1$, the choice $\tau=-z$ yields
\begin{equation}\label{eq:model-precision-form}
\begin{gathered}
L=\Delta_{S_N}-\nabla_{S_N}\Big(\sum_{i=1}^N r_ix_i^2\Big)\cdot\nabla_{S_N},\qquad
\pi_{N,c}(dx)\propto \exp\Big(-\sum_{i=1}^N r_ix_i^2\Big)\nu_N(dx),\\
r_i=\frac{z-c\lambda_i}{2}>0 .
\end{gathered}
\end{equation}
The particular choice of $z$ that is used for the model is made in \Cref{sec:model-equilibrium}.

\paragraph{Reflections.}
For $1\le j\le N$, let $R_j$ be the reflection of the $j$th eigencoordinate, $R_j(x)=(x_1,\dots,-x_j,\dots,x_N)$, and let $\mathcal G$ be the group generated by $R_1,\dots,R_N$. It contains the antipodal map $x\mapsto-x$. For $J\subset\{1,\dots,N\}$, let $Q_J$ be the map that replaces $x_j$ by $|x_j|$ for all $j\in J$.

\begin{lemma}[Reflections of eigencoordinates]\label{lem:model-symmetry}
Let $A=\diag(\alpha_1,\dots,\alpha_N)$.
\begin{enumerate}
\item For every $g\in\mathcal G$, every bounded measurable $f$ on $S_N$, and every $t\ge0$, we have $P_t^A(f\circ g)=(P_t^Af)\circ g$. The measures $\nu_N$ and $\pi_A$ are invariant under $\mathcal G$, and so is $\nu_NP_t^A$ for every $t\ge0$.
\item Let $\mathcal H$ be a subgroup of $\mathcal G$, and let $\mu,\mu'$ be $\mathcal H$-invariant probability measures on $S_N$. Then
\[
\|\mu-\mu'\|_{\TV}=\sup\big\{|\mu(B)-\mu'(B)|:B\subset S_N\text{ Borel and }\mathcal H\text{-invariant}\big\}.
\]
In particular, if $\mathcal H$ is generated by $(R_j)_{j\in J}$, then $\|Q_{J\#}\mu-Q_{J\#}\mu'\|_{\TV}=\|\mu-\mu'\|_{\TV}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Each $g\in\mathcal G$ is a diagonal orthogonal matrix. It commutes with $A$, it satisfies $g\,\Pi(x)=\Pi(gx)\,g$, and $gB$ is a standard Brownian motion. If $X$ solves \eqref{eq:model-sde} with $c\,W_N$ replaced by $A$ and $X_0=x$, then multiplying the equation by $g$ shows that $gX$ solves the same equation with Brownian motion $gB$ and initial point $gx$. By uniqueness in law, we have $P_t^A(f\circ g)(x)=\E f(gX_t)=(P_t^Af)(gx)$. The measures $\nu_N$ and $\pi_A$ are invariant because $g$ is an isometry of $S_N$ and $x^\T Ax=(gx)^\T A(gx)$. For every bounded measurable $f$, we then have
\[
(\nu_NP^A_t)(f\circ g)=\nu_N\big((P^A_tf)\circ g\big)=\nu_N(P^A_tf)=(\nu_NP_t^A)(f),
\]
which proves the first part.

For the second part, the inequality $\ge$ is immediate. Let $\sigma=\mu-\mu'$, and let $P\subset S_N$ be a positive set of a Hahn decomposition of $\sigma$, so that $\sigma(P)=\|\mu-\mu'\|_{\TV}$ and $\sigma(D)\ge0$ for all Borel sets $D\subset P$. Each set $hP$, $h\in\mathcal H$, is also a positive set, because $\sigma$ is $\mathcal H$-invariant. The set $B=\bigcup_{h\in\mathcal H}hP$ is $\mathcal H$-invariant, and it is a positive set because every Borel subset of $B$ is a finite disjoint union of Borel subsets of the sets $hP$. We have $\sigma(B)=\sigma(P)+\sigma(B\setminus P)\ge\sigma(P)$ because $P\subset B$, and the equality follows. If $\mathcal H$ is generated by $(R_j)_{j\in J}$, every $\mathcal H$-invariant Borel set $B$ satisfies $B=Q_J^{-1}(B')$ with $B'=\{x\in B:x_j\ge0\text{ for }j\in J\}$. For such $B$, we have $|\mu(B)-\mu'(B)|=|Q_{J\#}\mu(B')-Q_{J\#}\mu'(B')|\le\|Q_{J\#}\mu-Q_{J\#}\mu'\|_{\TV}$. The reverse inequality holds because $Q_{J\#}\mu(B'')-Q_{J\#}\mu'(B'')=\mu(Q_J^{-1}B'')-\mu'(Q_J^{-1}B'')$ for all Borel sets $B''$.
\end{proof}

It follows from the first part of \Cref{lem:model-symmetry} that the density of $\nu_NP_t$ with respect to $\pi_{N,c}$ is invariant under every reflection of an eigencoordinate. It is therefore orthogonal in $L^2(\pi_{N,c})$ to every function that is odd in some eigencoordinate, and such eigenfunctions of $L$ do not affect the distance of the time-$t$ law from equilibrium. An analogous observation for symmetric initial laws, in a spherical quadratic model with a large spike, was made by Gheissari, Grant, and Yu \cite[Definition~1.1 and Theorem~1.2(2)]{GheissariGrantYu2026}.

We use three classes of symmetric functions, whose spectral gaps can differ.

\begin{definition}[Symmetry sectors]\label{def:model-sectors}
Let $A=\diag(\alpha_1,\dots,\alpha_N)$, and let $\mu$ be either $\nu_N$ or $\pi_A$. The \emph{coordinate-even sector}, the \emph{antipodal-even sector}, and the \emph{sector even in $x_1$} are the closed subspaces of $L^2(\mu)$ that consist of the functions $f$ with $f\circ R_j=f$ for all $j$, with $f(-x)=f(x)$, and with $f\circ R_1=f$, respectively. The spectral gap of $L_A$ in one of these sectors is the infimum in the definition of $\lambda_{\mathrm{gap}}(L_A)$, restricted to nonconstant smooth functions in that sector; both the variance and the Dirichlet energy are taken under $\pi_A$. We speak of the coordinate-even and the antipodal-even spectral gaps, and of the spectral gap of the sector even in $x_1$.
\end{definition}

The measures $\nu_N$ and $\pi_A$ have equivalent $L^2$ norms, since $d\pi_A/d\nu_N$ is continuous and strictly positive on the compact sphere, so these sectors have the same functions and null-set convention for either choice of $\mu$. The coordinate-even sector is contained in the other two. By the first part of \Cref{lem:model-symmetry}, the semigroup $P^A_t$ maps each sector into itself. A function in the sector even in $x_1$ is determined by its restriction to the hemisphere $\{x_1\ge0\}$, and its variance and Dirichlet energy under $\pi_A$ equal those of this restriction under $\pi_A(\cdot\mid x_1\ge0)$, with the Dirichlet form of the hemisphere that imposes no boundary condition at the equator $\{x_1=0\}$ (see the proof of \Cref{lem:ineq-reflection}). In this sense, the sector even in $x_1$ describes the dynamics folded onto the hemisphere. Similarly, the coordinate-even sector describes the dynamics folded onto the orthant $\{x_i\ge0\text{ for all }i\}$.

\section{Equilibrium parameters and temperature regimes}\label{sec:model-equilibrium}

\begin{definition}[Lagrange multiplier and precisions]\label{def:model-multiplier}
Let $A$ be a real symmetric matrix with eigenvalues $\alpha_1\ge\cdots\ge\alpha_N$. The function $z\mapsto N^{-1}\sum_{i}(z-\alpha_i)^{-1}$ is continuous and strictly decreasing on $(\alpha_1,\infty)$, and it tends to $+\infty$ as $z\downarrow\alpha_1$ and to $0$ as $z\to\infty$. By the intermediate value theorem, there exists a unique $z>\alpha_1$ such that
\begin{equation}\label{eq:model-multiplier}
\frac1N\sum_{i=1}^N\frac1{z-\alpha_i}=1 .
\end{equation}
We call $z$ the Lagrange multiplier of $A$. We define the precisions $p_i$, the variances $q_i$, the matrix $Q$, the smallest precision $d$, the largest precision $s$, the ratio $\kappa$, and the half-precisions $r_i$ by
\begin{equation}\label{ht-canonical-quantities}
p_i=z-\alpha_i>0,\quad q_i=\frac1{p_i},\quad Q=(zI-A)^{-1},\quad d=p_1,\quad s=p_N,\quad \kappa=\frac sd,\quad r_i=\frac{p_i}2 .
\end{equation}
By \eqref{eq:model-multiplier}, $\sum_iq_i=\Tr Q=N$. We call this identity the Gaussian covariance trace constraint, or briefly the trace condition.
\end{definition}

For the model, $A=cW_N$ and $c\ge0$, we write $z_N=z_N(c)$ and $d_N$, $s_N$ for the corresponding quantities, so that
\begin{equation}\label{sp-canonical-definition}
\begin{gathered}
\frac1N\sum_{i=1}^N\frac1{z_N-c\lambda_i}=1,\qquad
p_i=z_N-c\lambda_i,\qquad
q_i=\frac1{z_N-c\lambda_i},\\
d_N=z_N-c\lambda_1,\qquad s_N=z_N-c\lambda_N .
\end{gathered}
\end{equation}
At $c=0$, we have $z_N=p_i=q_i=d_N=s_N=1$. With $z=z_N$ in \eqref{eq:model-precision-form}, the half-precisions $r_i=p_i/2$ are the coefficients of the quadratic potential. These names are used throughout the paper: the $a_i$ are the scaled eigenvalue gaps, the $r_i=p_i/2$ are the half-precisions, and in the critical window the limits of $N^{2/3}r_i$ are the limiting scaled half-precisions $R_i$ of \Cref{sec:spec-critical}. The unnormalized process of \Cref{sec:process} is built from a potential $\sum_i\rho_ix_i^2$, where the quadratic potential coefficients $\rho_i$ are either $r_i$ or $a_i$. Its coordinate $Y_i$ then has drift rate $2\rho_i$, that is, $2r_i=p_i$ or $2a_i$.

\begin{remark}[Gaussian representation]\label{rem:model-gaussian}
The names in \Cref{def:model-multiplier} come from the following representation. For any $z'>\alpha_1$, let $Y$ be a centered Gaussian vector whose coordinates in an eigenbasis of $A$ are independent with variances $(z'-\alpha_i)^{-1}$. Its density is proportional to $\exp(-z'|y|^2/2+y^\T Ay/2)$. Here conditioning on $|Y|^2=N$ means the weakly continuous version given by the coarea formula: its density with respect to the surface measure of $S_N$ is proportional to the density of $Y$ restricted to $S_N$, since the coarea factor $|\nabla|y|^2|^{-1}=(2\sqrt N)^{-1}$ is constant there. The term $-z'|y|^2/2$ is also constant on $S_N$, and this conditional law is $\pi_A$; see also \Cref{sec:conditioning}. The choice $z'=z$ in \eqref{eq:model-multiplier} makes the unconditioned mean squared norm $\E|Y|^2=\sum_iq_i$ equal to $N$, and $z$ plays the role of a Lagrange multiplier for this constraint. This is the device used by Kosterlitz, Thouless, and Jones \cite{KosterlitzThoulessJones1976} to solve the statics of the model. At the critical temperature $c=1$, this representation is used by Du and Huang \cite[Section~1.2, (1.7)--(1.8)]{DuHuang2026}.
Two cautions apply. The coordinates of a sample from $\pi_A$ are not independent, and in general their variances are not exactly $q_i$. Also, conditioning $Y$ on $|Y|^2=N$ is different from normalizing it radially: the law of $\sqrt N\,Y/|Y|$ has density proportional to $(\sum_ix_i^2/q_i)^{-N/2}$ with respect to $\nu_N$, which is not $\pi_A$ unless all $q_i$ are equal. In the isotropic case both constructions produce $\nu_N$. In particular, if $g$ is a standard Gaussian vector in $\R^N$, then $\sqrt N\,g/|g|$ has law $\nu_N$.
\end{remark}

The distance between two Gaussian laws conditioned on $S_N$ is governed by the following quantity, which we use for the high-temperature profiles.

\begin{definition}[Information]\label{def:model-information}
Let $q=(q_i)_{i=1}^n$ and $v=(v_i)_{i=1}^n$ be sequences of positive numbers with $\sum_iq_i=\sum_iv_i$, that is, the diagonals of two diagonal covariance matrices with the same trace. We call
\begin{equation}\label{eq:model-information}
\cI(q,v)=\frac12\sum_{i=1}^n\Big(\frac{v_i}{q_i}-1\Big)^2
\end{equation}
the \emph{information of $v$ relative to $q$}. For a real symmetric matrix $A$ with variances $q_i$ as in \Cref{def:model-multiplier}, and for $t\ge0$, we set $\cI_N(t)=\cI(q,v(t))$, where $v(t)$ is the covariance evolution of $A$, defined in \Cref{def:heat-covariance}. For the model, $A=cW_N$.
\end{definition}

In terms of the relative errors $e_i=v_i/q_i-1$, we have $\cI(q,v)=\frac12\sum_ie_i^2$. The information is not symmetric in $q$ and $v$, and it is not a Fisher information; in this paper, Fisher information and relative Fisher information always refer to integrated squared logarithmic derivatives of densities (\Cref{sec:scores}). The name comes from Le Cam's theory: when the relative errors are small and no coordinate carries a macroscopic share of the variance, the log-likelihood ratio between the conditioned Gaussian laws with variances $v$ and $q$ is approximately Gaussian with variance $\cI(q,v)$ (\Cref{sec:likelihood}), as in a Gaussian shift experiment with information $\cI(q,v)$ (\Cref{rem:model-profiles}).

\paragraph{Temperature regimes.}
The main results concern the following regimes and parameters. Temperature sequences need not be monotone.
\begin{itemize}
\item \emph{Infinite-temperature crossover:} $c_N\to0$, with $J_N=Nc_N^2$.
\item \emph{Fixed high temperature:} $0<c<1$ fixed. The smallest precision satisfies $d_N\to(1-c)^2$ (\Cref{sp-canonical-saddle}).
\item \emph{Approach to the critical temperature from above:} $c_N=1-\delta_N$ with $\delta_N\in(0,1)$, $\delta_N\to0$, and $M_N=N\delta_N^3\to\infty$. We write $\ell_N=\log(2+M_N)$.
\item \emph{Critical window:} $c_N=1+\sigma N^{-1/3}$ with $\sigma\in\R$ fixed, and times $t=N^{2/3}s$ with $s>0$ fixed. The half-precisions $r_i=p_i/2$ are used, and the random limiting objects are defined in \Cref{sec:spec-critical}.
\item \emph{Approach to the critical temperature from below:} $c_N=1+\epsilon_N$ with $\epsilon_N>0$, $\epsilon_N\to0$, and $N\epsilon_N^3\to\infty$.
\item \emph{Fixed low temperature:} $c>1$ fixed.
\end{itemize}
In the two low-temperature regimes we use the form \eqref{eq:model-raw} and the parameters
\begin{equation}\label{eq:model-cold-parameters}
\theta_N=1-\frac1N\sum_{i=2}^N\frac1{2a_i},\qquad
R_N=Na_2,\qquad
m_N=\theta_NR_N .
\end{equation}
The quantity $N(1-\theta_N)$ is the mean squared norm of a centered Gaussian vector $(Z_i)_{i\ge2}$ with independent coordinates of variances $(2a_i)^{-1}$, and $N\theta_N$ is the deficit of this mean with respect to $N$. We call $\theta_N$ the top fraction. It is a Gaussian variance deficit, defined through an unconditioned Gaussian mean. For general positive $a_2,\dots,a_N$, it satisfies $\theta_N<1$ but may be negative, and at finite $N$ it need not equal $\pi_{N,c}(x_1^2)/N$. Only asymptotically does it describe the squared projection $x_1^2/N$ of $x/\sqrt N$ onto the top eigenvector under the Gibbs measure: in either low-temperature regime, \Cref{cor:coldf-top-fraction} shows that for every fixed $\gamma>0$,
\[
\pi_{N,c_N}\Big(\Big|\frac{x_1^2}{N\theta_N}-1\Big|>\gamma\Big)\longrightarrow0\quad\text{in probability},
\]
where the left side is set to $0$ on the event $\{\theta_N\le0\}$, whose probability tends to zero. At fixed $c>1$, we have $\theta_N\to\theta=1-1/c>0$ in probability, while along the approach from below $\theta_N/\epsilon_N\to1$, so that $\theta_N\to0$ (\Cref{sp-condensed-geometry}). On the events of that lemma, $R_N\asymp N^{1/3}$, and therefore $m_N^3\asymp N\theta_N^3$; along an approach from below, $N\theta_N^3$ plays the role of $M_N$. In the low-temperature estimates, we abbreviate $m_N=\theta_NR_N$ by $m$.

\section{Distances, mixing times, and profiles}\label{sec:model-distances}

For probability measures $\mu,\eta$ on a measurable space, the total variation distance is
\[
\|\mu-\eta\|_{\TV}=\sup_B|\mu(B)-\eta(B)|,
\]
the supremum over measurable sets. If $\mu\ll\eta$, the relative entropy is $\KL(\mu\Vert\eta)=\int\log(d\mu/d\eta)\,d\mu\in[0,\infty]$; otherwise $\KL(\mu\Vert\eta)=\infty$. For the model, we set
\begin{equation}\label{model-distance}
D_N(t)=\|\nu_NP_t-\pi_{N,c}\|_{\TV},\qquad
t_N(\eps)=\inf\{t\ge0:D_N(t)\le\eps\}\quad(0<\eps<1).
\end{equation}
We call $t_N(\eps)$ the mixing time at accuracy $\eps$. Ratios of mixing times are set to $1$ when their denominator is zero. Here the initial point has law $\nu_N$ and is independent of $W_N$, and both the initial point and the Brownian motion are integrated out, so that $D_N(t)$ and $t_N(\eps)$ are random only through $W_N$. When several temperatures are considered at once, they share the same matrix $W_N$. We never couple the diffusions at different temperatures.

The initial point is integrated out before the distance is taken: $D_N(t)$ is the distance of the averaged law $\nu_NP_t$ from equilibrium. A formulation in which an initial point is sampled once from the Gibbs measure and held fixed would instead concern the Gibbs mass of initial points $x$ for which $\|\delta_xP_t-\pi_{N,c}\|_{\TV}$ exceeds a threshold. Our results do not address that question; see \hyperref[sec:intro-discussion]{the discussion in the introduction}.

We collect standard facts about these distances.

\begin{lemma}\label{lem:model-tv}
Let $\mu,\eta$ be probability measures on a measurable space $E$.
\begin{enumerate}
\item If $\mu$ and $\eta$ have densities $f,g$ with respect to a $\sigma$-finite measure $\lambda$, then $\|\mu-\eta\|_{\TV}=\int(f-g)_+\,d\lambda$, which is half of $\int|f-g|\,d\lambda$. Moreover $\|\mu-\eta\|_{\TV}=\sup\{|\mu(\varphi)-\eta(\varphi)|:0\le\varphi\le1\}$.
\item If $K$ is a Markov kernel from $E$ to another measurable space, then $\|\mu K-\eta K\|_{\TV}\le\|\mu-\eta\|_{\TV}$ and $\KL(\mu K\Vert\eta K)\le \KL(\mu\Vert\eta)$. In particular, both inequalities hold for the push-forwards under a measurable map.
\item For the model, $t\mapsto D_N(t)$ is nonincreasing.
\item \textup{(Pinsker's inequality)} $\|\mu-\eta\|_{\TV}\le\sqrt{\KL(\mu\Vert\eta)/2}$.
\item If $\mu=\mu_1\otimes\mu_2$ and $\eta=\eta_1\otimes\eta_2$, then $\|\mu-\eta\|_{\TV}\le\|\mu_1-\eta_1\|_{\TV}+\|\mu_2-\eta_2\|_{\TV}$.
\item For $m\in\R$, $\|\cN(m,1)-\cN(0,1)\|_{\TV}=2\Phi(|m|/2)-1$, where $\Phi$ is the standard normal distribution function.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first part, let $B=\{f>g\}$. For every measurable $B'$, we have $\mu(B')-\eta(B')\le\int_{B'\cap B}(f-g)\,d\lambda\le\mu(B)-\eta(B)$, and similarly $\eta(B')-\mu(B')\le\eta(B^c)-\mu(B^c)=\mu(B)-\eta(B)$. We conclude that $\|\mu-\eta\|_{\TV}=\int(f-g)_+\,d\lambda$, which is half of $\int|f-g|\,d\lambda$ because $\int(f-g)\,d\lambda=0$. The same argument bounds $\int\varphi(f-g)\,d\lambda$ for $0\le\varphi\le1$, which proves the last claim.
For the second part, observe that for $0\le\varphi\le1$, the function $K\varphi$ also takes values in $[0,1]$, and $(\mu K)(\varphi)-(\eta K)(\varphi)=\mu(K\varphi)-\eta(K\varphi)$. The claim follows from the last statement of the first part, applied to $\mu,\eta$ and $\lambda=\mu+\eta$. The inequality for relative entropy is the data processing inequality \cite[Theorem~9]{vanErvenHarremoes2014}, with order one.
The third part follows from the second. Indeed, $\pi_{N,c}P_s=\pi_{N,c}$, and the second part implies that $D_N(t+s)=\|(\nu_NP_t)P_s-\pi_{N,c}P_s\|_{\TV}\le D_N(t)$.
The fourth part is Pinsker's inequality \cite[Theorem~31]{vanErvenHarremoes2014}, whose variational distance is twice ours.
For the fifth part, by the triangle inequality, we have $\|\mu-\eta\|_{\TV}\le\|\mu_1\otimes\mu_2-\eta_1\otimes\mu_2\|_{\TV}+\|\eta_1\otimes\mu_2-\eta_1\otimes\eta_2\|_{\TV}$, and the second part, applied to the kernels $x\mapsto\delta_x\otimes\mu_2$ and $y\mapsto\eta_1\otimes\delta_y$, bounds each term.
For the sixth part, we may take $m>0$. The densities of $\cN(m,1)$ and $\cN(0,1)$ cross only at $m/2$. By the first part, the distance is then $\Phi(m/2)-\Phi(-m/2)=2\Phi(m/2)-1$.
\end{proof}

We now define what we mean by a mixing profile, by a cutoff profile, and by cutoff. The centers, windows, and time scales below depend on the realized spectrum, and they are random variables.

\begin{definition}[Mixing profiles, cutoff profiles, and cutoff]\label{def:model-cutoff}\label{def:model-profiles}
A \emph{mixing profile} of $D_N$ is a limit of the functions $u\mapsto D_N(T_N+w_Nu)$, for some centers $T_N\ge0$ and windows $w_N>0$, or of the functions $s\mapsto D_N(b_Ns)$, for some time scale $b_N>0$, in probability or in distribution, uniformly on compact subsets of the domain of the limit. A mixing profile may be random.

Let $P:\R\to(0,1)$ be continuous and strictly decreasing, with $P(u)\to1$ as $u\to-\infty$ and $P(u)\to0$ as $u\to\infty$. Let $T_N,w_N>0$ be random variables. We say that $D_N$ has \emph{cutoff profile $P$ with center $T_N$ and window $w_N$} if $w_N/T_N\to0$ in probability and, for every compact $K\subset\R$,
\[
\sup_{u\in K}\big|D_N(T_N+w_Nu)-P(u)\big|\longrightarrow0\quad\text{in probability},
\]
where the supremum is restricted to $u$ with $T_N+w_Nu\ge0$. We say that there is \emph{cutoff} if, for every $\eps\in(0,1/2)$, we have $t_N(1-\eps)>0$ with probability tending to one and $t_N(\eps)/t_N(1-\eps)\to1$ in probability.
\end{definition}

A cutoff profile is a mixing profile. The critical mixing profiles $F_\sigma$ of \Cref{sec:crit-profile} are limits in distribution of $s\mapsto D_N(N^{2/3}s)$, uniformly on compact subsets of $(0,\infty)$. They are random, and they are not cutoff profiles. This definition of cutoff refers to the fixed initial law $\nu_N$ and not to the worst initial point. For background on cutoff and profiles, see \cite[Chapter~18]{LevinPeres2017} and \cite{Diaconis1996}.
A cutoff profile implies cutoff by \Cref{cor:model-profile-cutoff} below.

\section{Disorder quantifiers and constants}\label{sec:model-quantifiers}

Our estimates for the dynamics are deterministic statements about a fixed matrix whose spectrum satisfies explicit hypotheses. The random matrix enters only through the probability that these hypotheses hold. We use the following convention throughout.

\paragraph{Eventual statements.}
A statement holds \emph{for all sufficiently large $N$}, or \emph{eventually}, if there exists $N_0$ such that it holds for all $N\ge N_0$. The threshold $N_0$ may depend on $c$ (or on the sequence $(c_N)$), on the confidence $\eta$, and on the fixed parameters named in the statement, including fixed time anchors. It never depends on $W_N$, on the initial point, or on a varying time over which uniformity is claimed.

\paragraph{Fixed-confidence events.}
A statement holds \emph{at every fixed confidence} if, for every $\eta\in(0,1)$, there exist constants depending only on $\eta$ and on the fixed parameters of the statement, and events $\mathcal G_N^\eta$ with $\liminf_{N\to\infty}\PP(\mathcal G_N^\eta)\ge1-\eta$, such that the statement holds on $\mathcal G_N^\eta$ with these constants for all sufficiently large $N$. The constants are chosen before $N\to\infty$, and the confidence $\eta$ is sent to zero last. Such estimates say nothing about exponentially small failure probabilities, and the events $\mathcal G_N^\eta$ are not a single family of events of probability tending to one with fixed constants.

\paragraph{Probability modes.}
Unless said otherwise, ``in probability'' refers to the law of $W_N$, and so do $X_N=O_{\PP}(a_N)$ (that is, $(X_N/a_N)$ is tight) and $X_N=o_{\PP}(a_N)$ (that is, $X_N/a_N\to0$ in probability). Probabilities over the initial point and the noise are written explicitly when they occur. For fixed $W_N$, they are deterministic quantities. Convergence in distribution, written $\Rightarrow$, is used only where a random limit appears, as in the critical window. ``With probability tending to one'' means with probability over $W_N$ tending to one as $N\to\infty$.

\paragraph{Power exponents.}
For a positive sequence $(a_N)$ and $r\in\R$, we write $a_N=N^{r+o(1)}$ if, for every fixed $\eta>0$, we have $N^{r-\eta}\le a_N\le N^{r+\eta}$ for all sufficiently large $N$, with a threshold that may depend on $\eta$. For nonnegative random variables $U_N$, we write $U_N=N^{r+o_{\PP}(1)}$ if $\PP\{N^{r-\eta}\le U_N\le N^{r+\eta}\}\to1$ for every fixed $\eta>0$.

\paragraph{Comparisons.}
We write $X\lesssim Y$ if $X\le CY$ for a positive constant $C$, and $X\asymp Y$ if $X\lesssim Y\lesssim X$, with constants as below. Subscripts indicate extra dependence, as in $\asymp_K$.

The next lemma records how a fixed-confidence statement is converted into convergence in probability. It is used in every application to the GOE without further comment.

\begin{lemma}[Convergence in probability from fixed-confidence estimates]\label{lem:model-localization}
Let $X_N$ be real random variables. Suppose that for every $\eta\in(0,1)$ there exist events $\mathcal G_N^\eta$ with $\liminf_N\PP(\mathcal G^\eta_N)\ge1-\eta$ such that $\PP(\mathcal G_N^\eta\cap\{|X_N|>\eps\})\to0$ for every $\eps>0$. Then $X_N\to0$ in probability. If instead, for every $\eta$, there exists a constant $C_\eta$ with $|X_N|\le C_\eta$ on $\mathcal G^\eta_N$ for all large $N$, then $X_N=O_{\PP}(1)$.
\end{lemma}

\begin{proof}
For every $\eps>0$ and $\eta\in(0,1)$, we have $\limsup_N\PP(|X_N|>\eps)\le\limsup_N\PP(\mathcal G_N^\eta\cap\{|X_N|>\eps\})+\limsup_N\PP((\mathcal G_N^\eta)^c)\le\eta$. Let $\eta\to0$. The second claim is proved in the same way.
\end{proof}

\paragraph{Constants.}
We write $C,C',C_0,c_0,c_*,\dots$ for positive constants whose dependence is stated each time. Their values may change from line to line. The letter $c$ alone is reserved for the rescaled inverse temperature $c=\sqrt2\,\beta$. Unless stated otherwise, constants do not depend on $N$ or on $W_N$; any dependence on the realized spectrum or on the Airy point process, as in \hyperref[thm:intro-critical]{the critical-window theorem}, is stated explicitly.

\section{The limiting profiles}\label{sec:model-profiles}

Let $\Phi$ and $\phi$ be the standard normal distribution function and density. Throughout, $G$, $G'$ denote standard Gaussian random variables and $C$ a standard Cauchy random variable, all independent. We define
\begin{equation}\label{hp-universal-profile}
\Psi(u)=2\Phi\Big(\frac{e^{-2u}}2\Big)-1,\qquad
u_\eps=-\frac12\log\Big[2\,\Phi^{-1}\Big(\frac{1+\eps}2\Big)\Big]\quad(0<\eps<1),
\end{equation}
and, for $u\in\R$ and $\theta>0$,
\begin{equation}\label{eq:model-cauchy-profiles}
\begin{aligned}
\cV(u)&=\big\|\Law(G+e^{-2u}C)-\Law(G)\big\|_{\TV},\\
\cV_\theta(u)&=\big\|\Law(G+\sqrt{2\theta}\,e^{-2u}C)-\Law(G)\big\|_{\TV},
\end{aligned}
\end{equation}
where $\Law(\cdot)$ denotes the law of a random variable. For $h>0$, let $K_h$ be the Ornstein--Uhlenbeck transition kernel
\begin{equation}\label{eq:model-ou-kernel}
K_h(x,\cdot)=\Law\big(e^{-2h}x+\sqrt{1-e^{-4h}}\,G'\big),
\end{equation}
which is the transition kernel at time $h$ of $dZ_h=-2Z_h\,dh+2\,dB_h$. Its density $y\mapsto(1-e^{-4h})^{-1/2}\phi\big((y-e^{-2h}x)(1-e^{-4h})^{-1/2}\big)$ is strictly positive, and $\cN(0,1)K_h=\cN(0,1)$.

\begin{lemma}[Properties of the limiting profiles]\label{cot-profile}\label{cq-jp-strict-profile-monotonicity-and-exact-accuracy-offsets}\label{lem:model-profiles}
\begin{enumerate}
\item We have $\Psi(u)=\|\cN(e^{-2u},1)-\cN(0,1)\|_{\TV}$. The function $\Psi$ is continuous and strictly decreasing on $\R$, with $\Psi(u)\to1$ as $u\to-\infty$ and $\Psi(u)\to0$ as $u\to\infty$, and $\Psi^{-1}(\eps)=u_\eps$ for $0<\eps<1$.
\item The function $\cV$ is continuous and strictly decreasing on $\R$, with $\cV(u)\to1$ as $u\to-\infty$ and $\cV(u)\to0$ as $u\to\infty$. Every $\eps\in(0,1)$ has a unique preimage $\cV^{-1}(\eps)$, which depends continuously on $\eps$. Moreover, for $z>0$ and $h>0$, we have $\Law(G+zC)K_h=\Law(G+e^{-2h}zC)$.
\item For every $\theta>0$ and $u\in\R$, we have $\cV_\theta(u)=\cV\big(u-\log(2\theta)/4\big)$. In particular, $\cV_\theta$ has the properties of the second part, and $\cV_\theta^{-1}(\eps)=\cV^{-1}(\eps)+\log(2\theta)/4$.
\end{enumerate}
\end{lemma}

\begin{proof}
The first part follows from the last part of \Cref{lem:model-tv} with $m=e^{-2u}$, since $m\mapsto2\Phi(m/2)-1$ is continuous and strictly increasing from $0$ to $1$ on $[0,\infty)$ and $u\mapsto e^{-2u}$ is a decreasing bijection of $\R$ onto $(0,\infty)$. Solving $2\Phi(e^{-2u}/2)-1=\eps$ for $u$ yields $u=u_\eps$.

For the second part, write $\mathsf T(z)=\|\Law(G+zC)-\Law(G)\|_{\TV}$ for $z\ge0$, so that $\cV(u)=\mathsf T(e^{-2u})$. The law of $G+zC$ has the density $f_z(y)=\E\,\phi(y-zC)$, which is continuous and strictly positive. If $z_n\to z\ge0$, then $f_{z_n}(y)\to f_z(y)$ for all $y$ by bounded convergence, with $f_0=\phi$, and Scheffé's lemma \cite[pp.~435--437]{Scheffe1947} implies that $f_{z_n}\to f_z$ in $L^1$; equivalently, apply dominated convergence to $\min\{f_{z_n},f_z\}$ and use that both densities integrate to one. By the first part of \Cref{lem:model-tv}, $\mathsf T$ is continuous on $[0,\infty)$ and $\mathsf T(0)=0$. This proves that $\cV$ is continuous and that $\cV(u)\to0$ as $u\to\infty$. For the other limit, fix $\ell>0$ and the interval $I=[-\ell,\ell]$. Conditioning on $G$ and using that the density of $zC$ is bounded by $1/(\pi z)$, we obtain $\PP(G+zC\in I)\le2\ell/(\pi z)$. Then
\[
\mathsf T(z)\ge\PP(G\in I)-\PP(G+zC\in I)\ge1-\PP(|G|>\ell)-\frac{2\ell}{\pi z}.
\]
Letting $z\to\infty$ and then $\ell\to\infty$, we obtain $\mathsf T(z)\to1$, that is, $\cV(u)\to1$ as $u\to-\infty$.

To prove strict monotonicity, we first note that $e^{-2h}G+\sqrt{1-e^{-4h}}\,G'$ is a standard Gaussian independent of $C$. Then
\[
\Law(G+zC)K_h=\Law\big(e^{-2h}G+\sqrt{1-e^{-4h}}\,G'+e^{-2h}zC\big)=\Law(G+e^{-2h}zC),
\]
and $\Law(G)K_h=\Law(G)$. Fix $z>0$ and $h>0$, and let $\sigma=\Law(G+zC)-\Law(G)$. We have $\sigma\ne0$, because the characteristic function of $G+zC$ is $e^{-\xi^2/2-z|\xi|}$. Let $\sigma=\sigma^+-\sigma^-$ be its Jordan decomposition. Since $\sigma(\R)=0$, both $\sigma^+$ and $\sigma^-$ are nonzero, with total mass $\mathsf T(z)$. The measures $\sigma^\pm K_h$ have densities $a^\pm(y)=\int k_h(x,y)\,\sigma^\pm(dx)$, where $k_h$ is the strictly positive density of $K_h(x,\cdot)$. In particular, $a^+(y)>0$ and $a^-(y)>0$ for all $y$. By the first part of \Cref{lem:model-tv},
\[
\mathsf T(e^{-2h}z)=\|\sigma K_h\|_{\TV}=\frac12\int|a^+-a^-|\,dy
=\frac12\int(a^++a^-)\,dy-\int\min(a^+,a^-)\,dy<\mathsf T(z).
\]
In the last step, we used $\int(a^++a^-)\,dy=2\,\mathsf T(z)$ and $\int\min(a^+,a^-)\,dy>0$. We conclude that $\mathsf T$ is strictly increasing on $(0,\infty)$, and that $\cV$ is strictly decreasing. A continuous strictly decreasing bijection of $\R$ onto $(0,1)$ has a continuous inverse, which proves the second part.

For the third part, note that $\sqrt{2\theta}\,e^{-2u}=\exp\big(-2(u-\log(2\theta)/4)\big)$, so that $\cV_\theta(u)=\cV(u-\log(2\theta)/4)$. The remaining claims follow from the second part.
\end{proof}

\begin{remark}[The Gaussian and Gaussian--Cauchy profiles]\label{rem:model-profiles}
The function $\Psi(u)=2\Phi(\sqrt I/2)-1$ with $I=e^{-4u}$ is the total variation distance in a Gaussian shift experiment with information $I$, the limit experiment in Le Cam's theory of local asymptotic normality \cite[Chapters~6--7]{vanDerVaart1998}. As a cutoff profile, $\Psi$ appears in the work of Diaconis, Graham, and Morrison on the random walk on the hypercube \cite[Theorem~1]{DiaconisGrahamMorrison1990}: at time $(n\log n)/4+un$ the distance tends to $\operatorname{erf}(e^{-2u}/\sqrt8)=\Psi(u)$. Gaussian profiles of this kind also arise for Ornstein--Uhlenbeck processes \cite[Lemma~3.4]{BoursierChafaiLabbe2023}.
The law of $G+zC$ is the convolution of a Gaussian and a Cauchy law, and its density is a Voigt profile \cite{Voigt1912}, \cite[\S7.19]{OlverLozierBoisvertClark2010}. We use the total variation representation \eqref{eq:model-cauchy-profiles} for $\cV$. In the low-temperature sections, the variable $C$ arises as the ratio of two independent centered Gaussian variables.
\end{remark}

The next lemma converts pointwise convergence of a nonincreasing distance to a profile into locally uniform convergence and convergence of the mixing times.

\begin{lemma}[Monotone profiles and mixing times]\label{hp-monotone-profile-transfer}
Let $D_n:\Omega\times[0,\infty)\to[0,1]$ be jointly measurable, with nonincreasing sample functions $t\mapsto D_n(t)$ satisfying $\lim_{t\to\infty}D_n(t)=0$ almost surely, and let $b_n,w_n>0$ be random variables with $b_n/w_n\to\infty$ in probability. Let $V:\R\to(0,1)$ be continuous and strictly decreasing, with $V(u)\to1$ as $u\to-\infty$ and $V(u)\to0$ as $u\to\infty$. Suppose that for each fixed $u\in\R$ and $\eps>0$,
\begin{equation}\label{eq:model-pointwise}
\PP\big(b_n+w_nu\ge0,\ |D_n(b_n+w_nu)-V(u)|>\eps\big)\longrightarrow0 .
\end{equation}
Then the following hold, with all limits in probability.
\begin{enumerate}
\item For each compact interval $K\subset\R$, we have $\sup_{u\in K}|D_n(b_n+w_nu)-V(u)|\to0$, where the supremum is over $u\in K$ with $b_n+w_nu\ge0$; with probability tending to one, this is all of $K$.
\item Let $t_n(\eps)=\inf\{t\ge0:D_n(t)\le\eps\}$. For each compact interval $I\subset(0,1)$,
\[
\sup_{\eps\in I}\Big|\frac{t_n(\eps)-b_n}{w_n}-V^{-1}(\eps)\Big|\longrightarrow0 .
\]
\item For every sequence of random variables $\omega_n\to\infty$ in probability, $\inf\{D_n(t):0\le t\le b_n-w_n\omega_n\}\to1$, where the infimum over the empty set is $1$.
\end{enumerate}
If the hypotheses hold for deterministic $D_n$, $b_n$, $w_n$, with ordinary convergence in place of convergence in probability, then the conclusions hold with ordinary convergence.
\end{lemma}

\begin{proof}
For an empty $K$, the error supremum in the first part is zero. In its proof assume that $K$ is nonempty. For each fixed $u$, the event $\{b_n+w_nu\ge0\}$ has probability tending to one, because $b_n/w_n\to\infty$ in probability. We work on these events below. The restricted suprema in the first part are measurable. To see this, write $K=[a,b]$ and $\ell_n=\max\{a,-b_n/w_n\}$. If $\ell_n>b$, set the supremum over the empty interval to $0$. Otherwise, use a fixed countable dense subset of $K$ containing its endpoints, retain the points $u$ with $b_n+w_nu\ge0$, and also include the random left endpoint $\ell_n$. At every interior point, monotonicity places $D_n(b_n+w_nu)$ between its one-sided limits; continuity of $V$ and convexity of $x\mapsto|x-V(u)|$ therefore show that these values have the same supremum as the whole restricted interval. The countable supremum and the additional value $|D_n(b_n+w_n\ell_n)-V(\ell_n)|$ are measurable by joint measurability.

For the first part, fix $\delta>0$ and let $u_0<u_1<\cdots<u_k$ be a mesh with $K\subset[u_0,u_k]$ and $V(u_{j})-V(u_{j+1})\le\delta$ for all $j$, which is possible because $V$ is uniformly continuous on $[u_0,u_k]$. Let $e_n=\max_j|D_n(b_n+w_nu_j)-V(u_j)|$. Using \eqref{eq:model-pointwise} and a union bound over the finitely many mesh points, we find that $e_n\to0$ in probability. For $u\in[u_j,u_{j+1}]$, since $w_n>0$ and $D_n$ is nonincreasing, we have
\[
\begin{split}
V(u)-\delta-e_n&\le V(u_{j+1})-e_n\le D_n(b_n+w_nu_{j+1})\le D_n(b_n+w_nu)\\
&\le D_n(b_n+w_nu_j)\le V(u_j)+e_n\le V(u)+\delta+e_n .
\end{split}
\]
Taking the supremum over $u\in K$, we find $\sup_{u\in K}|D_n(b_n+w_nu)-V(u)|\le\delta+e_n$, and $\delta$ is arbitrary.

For the second part, the conclusion for $I=\emptyset$ is immediate, with the error supremum over the empty set equal to zero. Assume henceforth that $I$ is nonempty. Write $v=V^{-1}$, which is continuous on $(0,1)$. Fix $h>0$. The functions $\eps\mapsto V(v(\eps)-h)-\eps$ and $\eps\mapsto\eps-V(v(\eps)+h)$ are continuous and positive on the compact set $I$. Let $\gamma_h>0$ be a common lower bound for them on $I$. Let $K_h=[\min_Iv-h,\max_Iv+h]$. By the first part, with probability tending to one we have $\sup_{u\in K_h}|D_n(b_n+w_nu)-V(u)|<\gamma_h$, and then, simultaneously for all $\eps\in I$,
\[
D_n\big(b_n+w_n(v(\eps)-h)\big)>\eps,\qquad D_n\big(b_n+w_n(v(\eps)+h)\big)<\eps .
\]
The second inequality gives $t_n(\eps)\le b_n+w_n(v(\eps)+h)$. Because $D_n$ is nonincreasing, the first inequality implies that $D_n(t)>\eps$ for all $t\le b_n+w_n(v(\eps)-h)$, and then $t_n(\eps)\ge b_n+w_n(v(\eps)-h)$. We have shown that $|(t_n(\eps)-b_n)/w_n-v(\eps)|\le h$ for all $\eps\in I$, and $h$ is arbitrary. No continuity of $D_n$ is needed.

For the third part, fix $\eps>0$ and let $A>0$ be such that $V(-A)>1-\eps/2$. On the event $\{\omega_n\ge A\}$, which has probability tending to one, the infimum is either $1$ or equal to $D_n(b_n-w_n\omega_n)\ge D_n(b_n-w_nA)$, since $D_n$ is nonincreasing. By \eqref{eq:model-pointwise}, $D_n(b_n-w_nA)>1-\eps$ with probability tending to one.

The deterministic version follows from the same inequalities.
\end{proof}

\begin{corollary}[Cutoff profiles imply cutoff]\label{cor:model-profile-cutoff}
If $D_N$ has cutoff profile $P$ with center $T_N$ and window $w_N$ in the sense of \Cref{def:model-cutoff}, then $(t_N(\eps)-T_N)/w_N\to P^{-1}(\eps)$ in probability, uniformly for $\eps$ in compact subsets of $(0,1)$, and there is cutoff.
\end{corollary}

\begin{proof}
The definition of a cutoff profile includes the hypotheses of \Cref{hp-monotone-profile-transfer} with $b_n=T_N$ and $V=P$, since $D_N$ is nonincreasing by \Cref{lem:model-tv}. It is also jointly measurable in $(W_N,t)$, because it is measurable in $W_N$ for each $t$ and continuous in $t$: the density $P_th$ below is continuous in $t$ in $L^2(\pi_{N,c})$. Also $D_N(t)\to0$ as $t\to\infty$. Indeed, $\nu_N$ has a bounded density $h$ with respect to $\pi_{N,c}$, the density of $\nu_NP_t$ is $P_th$ by \eqref{eq:model-dirichlet}, and $\|P_th-1\|_{L^2(\pi_{N,c})}\to0$ because the spectrum of $-L$ on the compact connected manifold $S_N$ is discrete with kernel spanned by the constants. Then $2D_N(t)\le\|P_th-1\|_{L^2(\pi_{N,c})}$ by the Cauchy--Schwarz inequality. The first claim then follows from its second part. Fix $\eps\in(0,1/2)$ and write $t_N(\eps)=T_N\big(1+(w_N/T_N)(P^{-1}(\eps)+o_{\PP}(1))\big)$, and similarly for $1-\eps$. Since $w_N/T_N\to0$ in probability, we have $t_N(1-\eps)>0$ with probability tending to one and $t_N(\eps)/t_N(1-\eps)\to1$ in probability.
\end{proof}

%% file: sections/04-spectral.tex
\chapter{Random-matrix inputs and the equilibrium Lagrange multiplier}\label{sec:spectral}\label{sec-spectral}

This section collects the properties of the GOE spectrum used in the paper, and it determines the Lagrange multiplier of \Cref{def:model-multiplier} in each temperature regime.
\Cref{sec:spec-inputs} states the published random-matrix results that we use, in our normalization. These are rigidity and convergence at the spectral edge (\Cref{sp-goe-rigidity}), simultaneous control of the eigenvalue locations (\Cref{sp-location-control}), a localized estimate for the Stieltjes transform (\Cref{sp-published-counts}), and the regularized inverse-gap statistic (\Cref{sp-raw-gap-resolvent}). The proofs below give the precise published estimates used to derive the stated bounds.
\Cref{sec:spec-geometry} proves two-sided bounds on all eigenvalue gaps below the top eigenvalue at every fixed confidence (\Cref{sp-fixed-confidence-geometry}), and derives from them the spectral hypotheses used at low temperature (\Cref{sp-condensed-geometry}).
\Cref{sec:spec-counts} proves a law of large numbers for the eigenvalues near the edge at every scale between $N^{-2/3}$ and $1$ (\Cref{sp-mesoscopic-counts}), together with its version for the gaps below the top eigenvalue (\Cref{mc-raw-edge-measure}).
\Cref{sgl-scalar-section} determines the Lagrange multiplier at fixed high temperature and along every approach $c_N=1-\delta_N$ with $N\delta_N^3\to\infty$ (\Cref{sgl-canonical-quantitative,sp-canonical-saddle}).
Finally, \Cref{sec:spec-critical} treats the critical window. It proves almost-sure properties of the reflected GOE Airy point process and of the limiting equation for the Lagrange multiplier (\Cref{sp-airy-counts}), and the convergence of the scaled half-precisions together with uniform bounds on them (\Cref{cg-canonical-weyl}).

This section uses the definitions of \Cref{sec:model}. \Cref{sp-canonical-saddle,sp-mesoscopic-counts} are used at high temperature, in \Cref{sec:hot-fixed,sec:hot-meso,sec:infinite}, and \Cref{mc-raw-edge-measure} is used in \Cref{sec:hot-meso}. \Cref{sp-condensed-geometry} supplies the spectral hypotheses in the approach to the critical temperature from below (\Cref{sec:cold-meso}). At a fixed low temperature, the proof of the main result of \Cref{sec:cold-fixed} uses instead \Cref{sp-fixed-confidence-geometry,sp-goe-rigidity}, through the law of large numbers for the inverse gaps of \Cref{lem:coldf-inverse-gap-lln}. The critical window uses \Cref{cg-canonical-weyl} and the conditions \eqref{cg-weyl-hypotheses}, in \Cref{sec:inequalities,sec:density,sec:crit-process,sec:crit-profile}. \Cref{sp-airy-counts} is used for the limits of the critical profile far from the critical temperature (\Cref{sec:outer-hot,sec:outer-cold}).

\paragraph{Notation.}
Throughout this section, $\lambda_1\ge\cdots\ge\lambda_N$ are the eigenvalues of $W_N$. For $E>\lambda_1$ and $E>2$, respectively, we write
\begin{equation}\label{eq:spec-stieltjes}
\mathfrak m_N(E)=\frac1N\sum_{i=1}^N\frac1{E-\lambda_i},\qquad
\mathfrak m_{\mathrm{sc}}(E)=\int\frac{\rho_{\mathrm{sc}}(x)}{E-x}\,dx=\frac{E-\sqrt{E^2-4}}2
\end{equation}
for the Stieltjes transforms of the empirical eigenvalue distribution and of the semicircle law. With this sign convention both are positive. The papers \cite{ErdosYauYin2012,Landon2022,LandonSosoe2022} use the opposite sign, which does not affect absolute differences. We let $\gamma_1\ge\gamma_2\ge\cdots\ge\gamma_N$ be the semicircle quantiles, defined by $\int_{\gamma_i}^2\rho_{\mathrm{sc}}(x)\,dx=i/N$. We write
\[
C_N(t)=\#\{i:\lambda_i\ge2-tN^{-2/3}\},\qquad
\Delta_{i,N}=N^{2/3}(\lambda_1-\lambda_i)\quad(1\le i\le N),
\]
for the number of eigenvalues within distance $tN^{-2/3}$ of the edge and for the scaled gaps below the top eigenvalue. The following elementary bounds on the quantiles are used several times.

\begin{lemma}[Semicircle quantiles]\label{lem:spec-quantiles}
For $1\le i\le N$, we have
\[
\Big(\frac{3\pi i}{2N}\Big)^{2/3}\le2-\gamma_i\le7\Big(\frac iN\Big)^{2/3}.
\]
Moreover, $2-\gamma_i=(3\pi i/(2N))^{2/3}\big(1+O((i/N)^{2/3})\big)$ uniformly for $1\le i\le N/2$.
\end{lemma}

\begin{proof}
For $0\le v\le4$, we have $\rho_{\mathrm{sc}}(2-v)=(2\pi)^{-1}\sqrt{v(4-v)}$. Using $\sqrt{4-v}\le2$, we find that $i/N=\int_0^{2-\gamma_i}\rho_{\mathrm{sc}}(2-v)\,dv\le2(2-\gamma_i)^{3/2}/(3\pi)$, which is the lower bound. For $i\le N/2$, we have $\gamma_i\ge0$ by symmetry of $\rho_{\mathrm{sc}}$. Since $\sqrt{4-v}\ge\sqrt2$ for $v\le2$, we then have $i/N\ge\sqrt2\,(2-\gamma_i)^{3/2}/(3\pi)$ and $2-\gamma_i\le(3\pi/\sqrt2)^{2/3}(i/N)^{2/3}\le7(i/N)^{2/3}$. For $i>N/2$, we use $2-\gamma_i\le4\le7(i/N)^{2/3}$. Finally, since $\sqrt{4-v}=2(1+O(v))$, we have $\int_0^u\rho_{\mathrm{sc}}(2-v)\,dv=2u^{3/2}(1+O(u))/(3\pi)$ for $u\le2$. Setting $u=2-\gamma_i\le7(i/N)^{2/3}$ and solving for $u$, we obtain the last claim.
\end{proof}

\section{Published random-matrix inputs}\label{sec:spec-inputs}

\paragraph{Imported results and their normalization.}
Apart from standard tools of analysis and probability, the following are the only random-matrix inputs to the proofs of Theorems~1.1\nobreakdash--1.4: eigenvalue rigidity; convergence at the edge to the reflected GOE Airy point process, including the GOE Tracy--Widom law; published counting estimates, used with rigidity to obtain simultaneous control of the eigenvalue locations; the localized Stieltjes-transform estimate; and the regularized inverse-gap statistic, including Du and Huang's joint inverse-gap convergence in $\R\times\ell^2$. The versions collected in this subsection suffice for the downstream profile estimates; proofs also cite the sharper published estimates from which they are obtained. Du and Huang's limiting equation $\mathscr S$ and their critical half-precision result at $\sigma=0$ are identified where they occur in the critical-window statements below; the quantitative bounds and the extensions in $\sigma$ are proved here. All statements use the GOE variances $1/N$ off the diagonal and $2/N$ on the diagonal, the reflected edge coordinates $N^{2/3}(2-\lambda_i)$, and the Stieltjes-transform sign convention fixed above.

We record the published results that we use, in the normalization of \Cref{sec:model}. The random-matrix ensemble parameter of Ram\'irez, Rider, and Vir\'ag \cite{RamirezRiderVirag2011} equals $1$ for the GOE and is unrelated to the inverse temperature $\beta$.

\begin{lemma}[{Rigidity and convergence at the edge \cite[Theorem~2.1, (2.16)]{Landon2022}, \cite[Theorem~2.2, (2.25)]{ErdosYauYin2012}, \cite[Theorem~1.1, (1.7), and Proposition~3.5]{RamirezRiderVirag2011}}]\label{sp-goe-rigidity}\label{sp-goe-edge}
\leavevmode
\begin{enumerate}
\item For every $\eta\in(0,1)$ there exist $C>0$ and $N_0$ such that, for $N\ge N_0$, the event
\begin{equation}\label{sgl-rigidity-input}
F_C=\Big\{\max_{1\le i\le N}|\lambda_i-\gamma_i|\le C N^{-5/12}\Big\}
\end{equation}
has probability at least $1-\eta$.
\item There exists a random sequence $\chi_1<\chi_2<\cdots$, the reflected GOE Airy point process, which almost surely is strictly increasing, has no finite accumulation point, and satisfies $\chi_i\to\infty$, such that for every fixed $k$,
\[
\big(N^{2/3}(2-\lambda_i)\big)_{i=1}^k\Longrightarrow(\chi_i)_{i=1}^k .
\]
The law of $-\chi_1$ is the GOE Tracy--Widom law $\mathrm{TW}_1$. In particular, $N^{2/3}(\lambda_1-2)$ is tight, and for every fixed $k$, $(\Delta_{i,N})_{i=2}^k\Rightarrow(\Delta_i)_{i=2}^k$, where $\Delta_i=\chi_i-\chi_1\in(0,\infty)$ almost surely.
\item Since $-W_N$ has the law of $W_N$, the same statements hold at the lower edge. In particular, $\lambda_N\to-2$ in probability, and $\max_i|\lambda_i|\le2+C N^{-5/12}$ on $F_C$.
\end{enumerate}
\end{lemma}
\usedin{The \hyperref[sec:hot-fixed]{high-temperature}, \hyperref[sec:cold-fixed]{low-temperature}, and \hyperref[sec:crit-process]{critical-window} analyses, through the consequences below.}

\begin{proof}
The first part is a consequence of the sharper published rigidity estimate \cite[Theorem~2.1]{Landon2022}, based on \cite[Theorem~2.2]{ErdosYauYin2012}. Choosing its exponent smaller than $1/4$ gives the stated fixed-confidence bound. The variance normalization in the latter reference applies to $\sqrt{N/(N+1)}\,W_N$; undoing this scaling changes eigenvalues by $O(N^{-1})$ on a bounded-spectrum event and is absorbed by $N^{-5/12}$. We use the sharper published estimates in a few proofs below, with explicit citations, but state only the bounds needed here.
For the second part, the eigenvalues of $\sqrt N\,W_N$ have the law of the Hermite $\beta$-ensemble with $\beta=1$, whose density is proportional to $\prod_{i<j}|\lambda_i-\lambda_j|\exp(-\sum_i\lambda_i^2/4)$. By \cite[Theorem~1.1, (1.7)]{RamirezRiderVirag2011}, the vector $(N^{1/6}(2\sqrt N-\sqrt N\lambda_i))_{i\le k}=(N^{2/3}(2-\lambda_i))_{i\le k}$ converges in distribution to the $k$ smallest eigenvalues $\Lambda_0<\cdots<\Lambda_{k-1}$ of the stochastic Airy operator $-d^2/dx^2+x+2b'(x)$ on $L^2(0,\infty)$ with Dirichlet boundary condition at $0$. Here $b$ is a standard Brownian motion, and $b'$ is its derivative in the sense of distributions, that is, white noise. Since $b$ is not differentiable, this is not an ordinary differential operator, and we use the definition of \cite[Section~2]{RamirezRiderVirag2011}. There, the product $fb'$ is defined through integration by parts, and $\lambda$ is an eigenvalue if there exists a nonzero $f$ with $f(0)=0$ and $\int_0^\infty((f')^2+(1+x)f^2)\,dx<\infty$ such that $-f''+xf+2fb'=\lambda f$ in the sense of distributions \cite[Definition~2.1]{RamirezRiderVirag2011}. We set $\chi_i=\Lambda_{i-1}$. These eigenvalues are almost surely distinct, have no finite accumulation point, and tend to infinity \cite[Proposition~3.5]{RamirezRiderVirag2011}.
The stochastic Airy operator was proposed by Edelman and Sutton \cite{EdelmanSutton2007} on the basis of the tridiagonal models of Dumitriu and Edelman \cite{DumitriuEdelman2002}. We note that the points $\chi_i$ form one random sequence, and that for every $k$ the limit in the second part is the law of its first $k$ coordinates. We write $\mathrm{TW}_1$ for the law of $-\chi_1$. After a change of sign, the case $k=1$ of the second part reads $N^{2/3}(\lambda_1-2)\Rightarrow-\chi_1$. When $\mathrm{TW}_1$ appears as a random variable in a joint limit with other functions of the $\chi_i$, it denotes $-\chi_1$ for this same sequence. The law $\mathrm{TW}_1$ is the GOE Tracy--Widom distribution, whose distribution function is $F_1$ in \cite[Section~I and (53) in Section~VII]{TracyWidom1996}. Indeed, $F_1$ is defined there as the limiting distribution function of the largest eigenvalue in edge scaling. Tracy and Widom normalize the GOE so that its off-diagonal entries have variance $1/2$, which in our notation is the matrix $\sqrt{N/2}\,W_N$. Their edge coordinate for its largest eigenvalue is $\sqrt2\,N^{1/6}(\sqrt{N/2}\,\lambda_1-\sqrt{2N})=N^{2/3}(\lambda_1-2)$, which converges in distribution to $-\chi_1$. The universality of this law for Wigner matrices is due to Soshnikov \cite{Soshnikov1999}. The statements about $\Delta_{i,N}$ follow from the continuous mapping theorem. The third part follows from the first two parts.
\end{proof}

\begin{lemma}[Simultaneous control of the eigenvalue locations]\label{sp-location-control}
For every $\eta\in(0,1)$, there exist $C_\eta>0$, an integer $N_0$, and measurable events $\mathcal H_N^\eta$ with $\PP(\mathcal H_N^\eta)\ge1-\eta$ for $N\ge N_0$, on which
\begin{equation}\label{eq:spec-location-control}
N^{2/3}|\lambda_i-\gamma_i|\le C_\eta(1+i)^{1/4}\qquad(1\le i\le N).
\end{equation}
\end{lemma}
\usedin{The fixed-confidence gap bounds, mesoscopic edge counts, and almost-sure Airy geometry below.}

\begin{proof}
Write $q_{i,N}=N^{2/3}(2-\gamma_i)$ and $a=2/(3\pi)$. Choose a fixed $b>0$ so small that $7b^{2/3}<1/2$. By \Cref{lem:spec-quantiles}, uniformly for $i\le bN^{2/5}$,
\[
q_{i,N}\asymp i^{2/3},\qquad aq_{i,N}^{3/2}=i+O(i^{5/3}N^{-2/3})=i+O(1).
\]
Consequently, for all sufficiently large fixed $K$ and all large $N$, the thresholds $s_\pm=q_{i,N}\pm i^{1/4}$, $K\le i\le bN^{2/5}$, lie in $[t_0,N^{4/15}]$ and satisfy
\[
as_+^{3/2}-i\ge c i^{7/12},\qquad i-as_-^{3/2}\ge c i^{7/12},
\]
where $t_0$ is any fixed sufficiently large constant. Here the exponent $7/12$ is the sum of $1/3$, from the derivative of $s^{3/2}$ at $s\asymp i^{2/3}$, and $1/4$.
The published bounds \cite[Proposition~6.5, (6.11)--(6.12)]{LandonSosoe2022} give $|\E C_N(s)-as^{3/2}|\le C$ and $\operatorname{Var}(C_N(s))\le C\log(2+s)$ throughout this range. These counting estimates follow there from the Airy estimates of Soshnikov \cite{Soshnikov2000}, the GUE estimates of Gustavsson \cite{Gustavsson2005}, and the superposition identity of Forrester and Rains \cite{ForresterRains2001}.
If $N^{2/3}(2-\lambda_i)<s_-$, then $C_N(s_-)\ge i$; if $N^{2/3}(2-\lambda_i)>s_+$, then $C_N(s_+)<i$. Chebyshev's inequality therefore gives
\[
\PP\big(N^{2/3}|\lambda_i-\gamma_i|>i^{1/4}\big)
\le C\log(2+i)i^{-7/6}\qquad(K\le i\le bN^{2/5}).
\]
The series on the right is summable. Choose $K$, depending only on $\eta$, so that its sum over $i\ge K$ is at most $\eta/4$.

For the remaining indices $i>bN^{2/5}$, use the sharper rigidity estimate \cite[Theorem~2.1]{Landon2022}, with exponent $1/10$, on an event whose probability tends to one. If $i\le N/2$, it gives
\[
N^{2/3}|\lambda_i-\gamma_i|\le N^{1/10}i^{-1/3}\le C_b i^{1/4},
\]
since $i>bN^{2/5}$; if $i>N/2$, it gives the upper bound $N^{1/10}\le C i^{1/4}$. Finally, the first $K-1$ scaled eigenvalues are tight by \Cref{sp-goe-rigidity}, and $q_{i,N}\to(3\pi i/2)^{2/3}$ for each fixed $i$. We can therefore choose $C_\eta$ so that \eqref{eq:spec-location-control} holds simultaneously for these first indices with limiting failure probability at most $\eta/4$. Enlarge $C_\eta$ to dominate the constants for the other indices. Intersecting the three events gives failure probability at most $\eta$ for all sufficiently large $N$.
\end{proof}

\begin{lemma}[Localized Stieltjes transform estimate]\label{sp-published-counts}
For every $\eta\in(0,1)$ there are $U_\eta,C_\eta>0$, an integer $N_0$, and measurable events $\mathcal R_N^\eta$ of probability at least $1-\eta$ for $N\ge N_0$, such that $\lambda_1<2+U_\eta N^{-2/3}$ on these events and, for every deterministic $u\ge U_\eta$, with $E=2+uN^{-2/3}$,
\begin{equation}\label{sp-local-resolvent}
\E\Big[\ind_{\mathcal R_N^\eta}\,\big|\mathfrak m_N(E)-\mathfrak m_{\mathrm{sc}}(E)\big|\Big]
\le C_\eta N^{-1/3}\Big(u^{-1/8}+N^{-1/3}u^{-1/2}+N^{-1/6}+u^{-1}\Big).
\end{equation}
The random variable inside the expectation is defined to be zero off $\mathcal R_N^\eta$; on this event $E>\lambda_1$, so the resolvent is defined.
\end{lemma}
\usedin{The high-temperature multiplier estimates below.}
\aliaslabel{sgl-localized-resolvent-input}{sp-local-resolvent}

\begin{proof}
Fix $\xi=1/200$. The localized estimate of \cite[Lemmas~2.2 and~2.6]{Landon2022} supplies, on a common event of confidence $1-\eta$, the bound
$C_\eta\{N^{-1/3}(1+\log^2u)/u+N^{-1+\xi}\}$ for $U_\eta\le u<N^{1/15-\xi}$, with $U_\eta$ enlarged to put $E$ strictly above the top eigenvalue. Since $(1+\log^2u)/u\le C u^{-1/8}$ and $N^{-1+\xi}\le N^{-1/2}$, this is bounded by the right side of \eqref{sp-local-resolvent}. Intersect this event with the sharper rigidity event of \cite[Theorem~2.1]{Landon2022}, choosing both failure probabilities at most $\eta/2$.
For $u\ge N^{1/15-\xi}$, that rigidity estimate and the semicircle-quantile quadrature give, on this same event,
\[
|\mathfrak m_N(2+uN^{-2/3})-\mathfrak m_{\mathrm{sc}}(2+uN^{-2/3})|
\le C N^{-1/3}\frac{N^\xi}{u}.
\]
To obtain this inequality, split the resolvent comparison at $i\asymp u^{3/2}$, use $2-\gamma_i\asymp(i/N)^{2/3}$ below the midpoint and a fixed denominator above it, and add the quadrature error $(N(E-2))^{-1}$; when $E\ge3$, the fixed denominators only improve the bound. Here $N^\xi/u\le u^{-1/8}$ for all large $N$, since $\xi<(7/8)(1/15-\xi)$. Integration over the common event proves \eqref{sp-local-resolvent} on the remaining range. All event and threshold choices precede the choice of $u$.
\end{proof}

\begin{lemma}[{Regularized inverse gaps \cite[Theorem~6.1, (6.3)--(6.4)]{LandonSosoe2022}, \cite[Propositions~1.3 and~4.1, (4.1)]{DuHuang2026}}]\label{sp-raw-gap-resolvent}
Let $t_k=(3\pi k/2)^{2/3}$.
\begin{enumerate}
\item Almost surely, the limit
\begin{equation}\label{sp-regularized-edge}
\Xi=\lim_{k\to\infty}\Big(\sum_{i=2}^k\frac1{\Delta_i}-\frac2\pi\sqrt{t_k}\Big)
\end{equation}
exists and is finite. We call $\Xi$ the regularized inverse-gap statistic.
\item Let $\Xi_N=\sum_{i=2}^N\Delta_{i,N}^{-1}-N^{1/3}$, and let $\mathbf b_N=(\Delta_{2,N}^{-1},\dots,\Delta_{N,N}^{-1},0,0,\dots)\in\ell^2$. Then
\[
(\Xi_N,\mathbf b_N)\Longrightarrow\big(\Xi,(\Delta_i^{-1})_{i\ge2}\big)\quad\text{in }\R\times\ell^2 .
\]
In particular, $\Xi_N$ is tight.
\item For every $c>0$,
\[
\frac1N\sum_{i=2}^N\frac1{c(\lambda_1-\lambda_i)}=\frac1c+\frac{\Xi_N}{cN^{1/3}} .
\]
\item If $c_N=1-\delta_N$ with $\delta_N\to0$ and $M_N=N\delta_N^3\to\infty$, then
\[
\frac1{\delta_N}\Big(\frac1N\sum_{i=2}^N\frac1{c_N(\lambda_1-\lambda_i)}-1\Big)\longrightarrow1\quad\text{in probability}.
\]
\end{enumerate}
\end{lemma}
\usedin{The \hyperref[sec:hot-meso]{high-temperature multiplier estimates}, the \hyperref[sec:cold-fixed]{low-temperature} and \hyperref[sec:cold-meso]{varying low-temperature} analyses, the \hyperref[sec:crit-process]{critical process} and \hyperref[sec:crit-profile]{profile}, through the consequences below.}

\begin{proof}
The first part, and the convergence in distribution of $\Xi_N$ to $\Xi$, are due to Landon and Sosoe \cite[Theorem~6.1, (6.3)--(6.4)]{LandonSosoe2022}. Note that $2\sqrt{t_k}/\pi=\pi^{-1}\int_0^{t_k}x^{-1/2}\,dx$ and that the random variable in (6.3) there equals $\Xi_N$. The joint convergence in $\R\times\ell^2$ is \cite[Proposition~4.1, (4.1)]{DuHuang2026}, whose inverse-gap vector has an additional first coordinate equal to $0$. See also \cite[Proposition~1.3]{DuHuang2026}, which restates the result of Landon and Sosoe.
For the third part, recall that $\sum_{i\ge2}\Delta_{i,N}^{-1}=\Xi_N+N^{1/3}$ by the definition of $\Xi_N$. Then
\[
\frac1N\sum_{i=2}^N\frac1{c(\lambda_1-\lambda_i)}=\frac{N^{2/3}}{cN}\big(\Xi_N+N^{1/3}\big)=\frac1c+\frac{\Xi_N}{cN^{1/3}} .
\]
For the fourth part, the third part implies that
\[
\frac1{\delta_N}\Big(\frac1N\sum_{i=2}^N\frac1{c_N(\lambda_1-\lambda_i)}-1\Big)
=\frac1{c_N}+\frac{\Xi_N}{c_N\delta_NN^{1/3}}
=\frac1{c_N}+\frac{\Xi_N}{c_NM_N^{1/3}},
\]
where we used $1/c_N-1=\delta_N/c_N$. The right side tends to $1$ in probability, because $c_N\to1$, $M_N\to\infty$, and $\Xi_N$ is tight. The error is $O(\delta_N)+O_{\PP}(M_N^{-1/3})$.
\end{proof}

\section{Eigenvalue gaps at fixed confidence}\label{sec:spec-geometry}

The published results determine the locations of any fixed number of edge eigenvalues and give quantitative control away from the edge. The next lemma provides two-sided bounds on all gaps $\lambda_1-\lambda_i$ with constants independent of $N$, at every fixed confidence in the sense of \Cref{sec:model-quantifiers}. The proof uses the simultaneous location bound of \Cref{sp-location-control}, and treats the first few gaps through edge convergence.

\begin{lemma}[Eigenvalue gaps at fixed confidence]\label{sp-fixed-confidence-geometry}
For every $\eta\in(0,1)$, there exist constants $A,K,C,c_\eta,C_\eta>0$, depending only on $\eta$, and events $\mathcal G_N^\eta$ with $\liminf_N\PP(\mathcal G_N^\eta)\ge1-\eta$, on which, for all sufficiently large $N$,
\begin{equation}\label{sp-count-envelope}
\begin{gathered}
2-\lambda_i\ge-AN^{-2/3}\quad(1\le i\le N),\qquad
\#\{i:\lambda_i>2\}\le K,\\
\#\{i:2-\lambda_i\le u\}\le C(1+Nu^{3/2})\quad(u\ge0),
\end{gathered}
\end{equation}
and
\begin{equation}\label{sp-indexed-raw-gaps}
c_\eta(i-1)^{2/3}\le\Delta_{i,N}=N^{2/3}(\lambda_1-\lambda_i)\le C_\eta(i-1)^{2/3}\qquad(2\le i\le N).
\end{equation}
\end{lemma}

\begin{proof}
Fix $\eta\in(0,1)$ and use \Cref{sp-location-control} with confidence $\eta/2$. Write $d_{i,N}=N^{2/3}(2-\lambda_i)$ and $q_{i,N}=N^{2/3}(2-\gamma_i)$. On its event, $|d_{i,N}-q_{i,N}|\le C_{\eta/2}(1+i)^{1/4}$ simultaneously for every $i$. Since \Cref{lem:spec-quantiles} gives $(3\pi i/2)^{2/3}\le q_{i,N}\le7i^{2/3}$, there exist $K\ge2$ and $0<c_2\le C_2$, depending only on $\eta$, such that on this event
\begin{equation}\label{eq:spec-edge-distances}
c_2(i/N)^{2/3}\le2-\lambda_i\le C_2(i/N)^{2/3}\qquad(K\le i\le N).
\end{equation}
The location bound at $i=1$ also gives $|d_{1,N}|\le A$ for a constant $A$ depending only on $\eta$. Ordering implies $d_{i,N}\ge-A$ for all $i$. If $i\ge K$ and $2-\lambda_i\le u$ with $u\ge0$, then \eqref{eq:spec-edge-distances} implies $i\le N(u/c_2)^{3/2}$. Counting the first $K-1$ indices separately gives
\[
\#\{i:2-\lambda_i\le u\}\le K+c_2^{-3/2}Nu^{3/2},\qquad
\#\{i:\lambda_i>2\}\le K.
\]
This proves \eqref{sp-count-envelope} after increasing its constant $C$.

Choose $i_0\ge K$ so large that $c_2i_0^{2/3}\ge2A$ and $C_2i_0^{2/3}\ge A$. For $i\ge i_0$, subtracting $d_{1,N}$ from \eqref{eq:spec-edge-distances} gives
\[
\frac{c_2}2 i^{2/3}\le\Delta_{i,N}=d_{i,N}-d_{1,N}\le2C_2i^{2/3}.
\]
For the first few gaps, \Cref{sp-goe-rigidity} gives $(\Delta_{2,N},\Delta_{i_0,N})\Rightarrow(\Delta_2,\Delta_{i_0})$, where $0<\Delta_2\le\Delta_{i_0}<\infty$ almost surely. Choose $0<\delta_*<D_*$ so that $\PP(\Delta_2\le\delta_*)+\PP(\Delta_{i_0}\ge D_*)\le\eta/2$. By the closed-set portmanteau bound, the event $\{\delta_*<\Delta_{2,N}\le\Delta_{i_0,N}<D_*\}$ has limiting probability at least $1-\eta/2$. On it, for $2\le i<i_0$, ordering gives
\[
\delta_*i_0^{-2/3}(i-1)^{2/3}\le\Delta_{i,N}\le D_*(i-1)^{2/3}.
\]
Intersect this event with $\mathcal H_N^{\eta/2}$. Its limiting probability is at least $1-\eta$. Since $(i-1)^{2/3}\le i^{2/3}\le2^{2/3}(i-1)^{2/3}$ for $i\ge2$, the last two displays prove \eqref{sp-indexed-raw-gaps} on this intersection, with $c_\eta=\min(c_2/2,\delta_*i_0^{-2/3})$ and $C_\eta=\max(2^{5/3}C_2,D_*)$.
\end{proof}

We now derive the spectral hypotheses used at low temperature. Recall from \eqref{eq:model-raw} and \eqref{eq:model-cold-parameters} the scaled eigenvalue gaps $a_i=c(\lambda_1-\lambda_i)/2$, the top fraction $\theta_N$, $R_N=Na_2$, and $m_N=\theta_NR_N$. The lemma covers both a fixed temperature $c>1$ and an approach $c_N=1+\epsilon_N$ to the critical temperature from below. The low-temperature sections use its conclusions as follows. The bounds of the second part are the deterministic spectral hypotheses there, and the last part describes the Gaussian vector of \Cref{sec:model-equilibrium}.

\begin{lemma}[Eigenvalue gaps and the top fraction at low temperature]\label{sp-condensed-geometry}\label{lem:spec-cold-geometry}
We consider the following two cases, with $c_\infty=\lim_Nc_N$:
\begin{itemize}
\item[(F)] $c_N=c>1$ is fixed;
\item[(M)] $c_N=1+\epsilon_N$ with $\epsilon_N>0$, $\epsilon_N\to0$, and $N\epsilon_N^3\to\infty$.
\end{itemize}
Let $a_i=c_N(\lambda_1-\lambda_i)/2$, and let $\theta_N$, $R_N$, $m_N$ be as in \eqref{eq:model-cold-parameters} with $c=c_N$.
\begin{enumerate}
\item We have the identity
\begin{equation}\label{eq:spec-top-fraction}
\theta_N=1-\frac1{c_N}-\frac{\Xi_N}{c_NN^{1/3}} .
\end{equation}
In case (F), $\theta_N\to\theta=1-1/c$ in probability. In case (M), $\theta_N/\epsilon_N\to1$ in probability, and in particular $\theta_N>0$ with probability tending to one. In both cases, $N^{2/3}a_2\Rightarrow c_\infty\Delta_2/2$, and $m_N\to\infty$ in probability. In case (F), moreover, $\log R_N/\log N\to1/3$ and $R_N/\log^2N\to\infty$ in probability.
\item For every $\eta\in(0,1)$, there exist constants $B,c_*,C_*,\varepsilon_*>0$, depending only on $\eta$ (and on $c$ in case (F)), and events with limiting probability at least $1-\eta$, on which for all sufficiently large $N$:
\begin{equation}\label{eq:spec-cold-geometry}
\begin{gathered}
c_*(i-1)^{2/3}N^{-2/3}\le a_i\le C_*(i-1)^{2/3}N^{-2/3}\quad(2\le i\le N),\\
a_N\le B,\qquad
\frac{a_3}{a_2}\ge1+\varepsilon_* .
\end{gathered}
\end{equation}
On these events, for every integer $2\le k\le N$ and every integer $m'\ge2$,
\begin{equation}\label{eq:spec-cold-consequences}
\frac{a_k}{a_2}\le\frac{C_*}{c_*}(k-1)^{2/3},\qquad
a_2^2\sum_{i=2}^Na_i^{-2}\le4\Big(\frac{C_*}{c_*}\Big)^2,\qquad
\sum_{i>m'}\Big(\frac{a_2}{a_i}\Big)^2\le4\Big(\frac{C_*}{c_*}\Big)^2m'^{-1/3},
\end{equation}
and $c_*N^{1/3}\le R_N\le C_*N^{1/3}$. In case (F), for any fixed $\theta_0\in(0,1-1/c)$, these events may also be chosen so that $\theta_N\ge\theta_0$.
\item Conditional on $W_N$, let $(Z_i)_{i\ge2}$ be independent centered Gaussian random variables with variances $(2a_i)^{-1}$. Then $\E[\sum_{i\ge2}Z_i^2\mid W_N]=N(1-\theta_N)$, and for every $\varepsilon>0$,
\[
\PP\Big(\Big|\sum_{i=2}^NZ_i^2-N(1-\theta_N)\Big|>\varepsilon N\Bigm| W_N\Big)\longrightarrow0\quad\text{in probability}.
\]
More precisely, on the events of the second part, this conditional probability is at most $C\varepsilon^{-2}N^{-2/3}$, with $C$ depending only on $c_*$.
\end{enumerate}
\end{lemma}

\begin{proof}
The identity \eqref{eq:spec-top-fraction} is the third part of \Cref{sp-raw-gap-resolvent}, since $(2a_i)^{-1}=(c_N(\lambda_1-\lambda_i))^{-1}$. In case (F), we have $\theta_N\to1-1/c$, because $\Xi_N$ is tight. In case (M), using $1-1/c_N=\epsilon_N/(1+\epsilon_N)$, we find
\[
\frac{\theta_N}{\epsilon_N}=\frac1{1+\epsilon_N}-\frac{\Xi_N}{(1+\epsilon_N)\,\epsilon_NN^{1/3}}\longrightarrow1
\]
in probability, because $\epsilon_NN^{1/3}=(N\epsilon_N^3)^{1/3}\to\infty$. Next, $N^{2/3}a_2=c_N\Delta_{2,N}/2\Rightarrow c_\infty\Delta_2/2$ by \Cref{sp-goe-rigidity}, and the limit is almost surely positive and finite. We have $m_N=\theta_NN^{1/3}\cdot N^{2/3}a_2$. In both cases $\theta_NN^{1/3}$ tends to infinity in probability, and therefore $m_N\to\infty$ in probability. In case (F), $\log R_N=(\log N)/3+\log(N^{2/3}a_2)$ with $\log(N^{2/3}a_2)=O_{\PP}(1)$, which implies the remaining two claims of the first part.

For the second part, fix $\eta$ and work on the events $\mathcal G^{\eta/3}_N$ of \Cref{sp-fixed-confidence-geometry}. Using \eqref{sp-indexed-raw-gaps} and $1\le c_N\le C$, we obtain the two-sided bound on $a_i$ in \eqref{eq:spec-cold-geometry}, with $c_*=c_{\eta/3}/2$ and $C_*=CC_{\eta/3}/2$. Taking $i=N$, we also have $a_N\le C_*$. For the third gap, $a_3/a_2=\Delta_{3,N}/\Delta_{2,N}\Rightarrow\Delta_3/\Delta_2$, which is almost surely larger than $1$ because the GOE Airy point process is simple (\Cref{sp-goe-rigidity}). Let $\varepsilon_*>0$ be such that $\PP(\Delta_3/\Delta_2\le1+\varepsilon_*)\le\eta/3$. The portmanteau theorem gives $\limsup_N\PP(a_3/a_2\le1+\varepsilon_*)\le\eta/3$. In case (F), the event $\{\theta_N\ge\theta_0\}$ has probability tending to one by the first part. The intersection of these events has the properties stated in the second part. The bounds \eqref{eq:spec-cold-consequences} follow from \eqref{eq:spec-cold-geometry}, the bounds $\sum_{j\ge1}j^{-4/3}\le4$ and $\sum_{j\ge m'}j^{-4/3}\le m'^{-4/3}+\int_{m'}^\infty x^{-4/3}\,dx\le4m'^{-1/3}$, and $R_N=N^{1/3}\cdot N^{2/3}a_2$.

For the third part, the conditional mean is $\sum_{i\ge2}(2a_i)^{-1}=N(1-\theta_N)$ by the definition of $\theta_N$, and the conditional variance is $2\sum_{i\ge2}(2a_i)^{-2}$. On the events of the second part, it is at most $c_*^{-2}N^{4/3}\sum_{j\ge1}j^{-4/3}/2\le2c_*^{-2}N^{4/3}$. Chebyshev's inequality bounds the conditional probability by $2c_*^{-2}\varepsilon^{-2}N^{-2/3}$ on these events, and the convergence in probability follows from \Cref{lem:model-localization}.
\end{proof}

\section{Edge counts at a varying scale}\label{sec:spec-counts}

We now prove a law of large numbers for the eigenvalues within distance $y/h_N$ of the edge, at each scale $h_N^{-1}$ between $N^{-2/3}$ and $1$. The theorem is used at the scale $h_N\asymp\delta_N^{-2}$ in \Cref{sp-canonical-saddle}, and at the smaller scales $h_N=t$ of the times $t$ in the high-temperature profile windows. To cover the second use, we allow a random shift of the edge and a factor $\alpha_N\to1$. For counts, the restriction $h_N=o(N^{2/3})$ is what allows the number of eigenvalues at the scale $h_N^{-1}$ to grow arbitrarily slowly.

\begin{theorem}[Edge counts at a varying scale]\label{sp-mesoscopic-counts}
Let $h_N>0$ be deterministic with $h_N\to\infty$ and $h_N=o(N^{2/3})$, and set $K_N=Nh_N^{-3/2}$. Let $\alpha_N>0$ be deterministic with $\alpha_N\to1$, and let $\xi_N$ be real random variables with $h_N\xi_N\to0$ in probability. We define the measure
\begin{equation}\label{eq:spec-edge-measure}
\omega_N=\frac1{K_N}\sum_{i=1}^N\delta_{\alpha_Nh_N(2-\lambda_i-\xi_N)} .
\end{equation}
\begin{enumerate}
\item For every compact $Y\subset\R$, $\sup_{y\in Y}\big|\omega_N((-\infty,y])-2y_+^{3/2}/(3\pi)\big|\to0$ in probability. In particular, for $\alpha_N=1$ and $\xi_N=0$, the first limit in \eqref{sp-heat-counts} below holds.
\item With probability tending to one, every atom of $\omega_N$ lies in $(-1/2,\infty)$. For every $\eta\in(0,1)$, there exist $C_\eta$ and events with limiting probability at least $1-\eta$ on which $\omega_N((-\infty,y])\le C_\eta(K_N^{-1}+y^{3/2})$ for all $y\ge1$.
\item Let $k>3/2$, and let $\varphi:[-1/2,\infty)\to\R$ be continuous with $\sup_{y\ge0}(1+y)^k|\varphi(y)|<\infty$. Then
\begin{equation}\label{eq:spec-weighted-tests}
\int\varphi\,d\omega_N\longrightarrow\frac1\pi\int_0^\infty\varphi(y)\sqrt y\,dy\quad\text{in probability}.
\end{equation}
The same holds for deterministic continuous $\varphi_N$ that converge to $\varphi$ uniformly on compact subsets of $[-1/2,\infty)$ and satisfy $\sup_N\big(\sup_{[-1/2,0]}|\varphi_N|+\sup_{y\ge0}(1+y)^k|\varphi_N(y)|\big)<\infty$. In particular, $\omega_N$ converges vaguely in probability to $\pi^{-1}\sqrt y\,\ind_{\{y\ge0\}}\,dy$.
\item For $\alpha_N=1$ and $\xi_N=0$, we have, for each $y>0$ and each fixed $k>3/2$,
\begin{equation}\label{sp-heat-counts}
\begin{gathered}
\frac1{K_N}\#\Big\{i:2-\lambda_i\le\frac y{h_N}\Big\}\longrightarrow\frac2{3\pi}y^{3/2}\quad\text{in probability},\\
\sum_{i=1}^Ne^{-h_N(2-\lambda_i)}=\frac N{2\sqrt\pi\,h_N^{3/2}}\big(1+o_{\PP}(1)\big),\\
\sum_{i=1}^N\big(1+h_N(2-\lambda_i)\big)^{-k}=K_NC_k\big(1+o_{\PP}(1)\big),
\end{gathered}
\end{equation}
where $C_k=\pi^{-1}B(3/2,k-3/2)$. In the last sum, the finitely many terms with $1+h_N(2-\lambda_i)\le1/2$ are excluded, and with probability tending to one there are none.
\end{enumerate}
In the third part, the integral is taken on the event of the second part that all atoms lie in $(-1/2,\infty)$; on the complementary event, we define it to be $0$. Any other measurable finite choice gives the same convergence in probability, and the same convention applies to $\varphi_N$.
\end{theorem}

\begin{proof}
The proof has four steps. We first prove the count asymptotic for $\alpha_N=1$, $\xi_N=0$, at a fixed $y>0$, using the simultaneous location bound. We then use the uniform upper bound \eqref{sp-count-envelope} on the counting function to bound the counts uniformly in $y$, add the shift and the factor $\alpha_N$, and integrate.

\paragraph{Step 1: counts without shift.}
Let $F^0_N(y)=K_N^{-1}\#\{i:h_N(2-\lambda_i)\le y\}$, and fix $y>0$. We have $K_N\to\infty$ and $K_N=o(N)$. Fix $r\in(0,2y^{3/2}/(3\pi))$ and let $i_\pm=\lfloor(2y^{3/2}/(3\pi)\pm r)K_N\rfloor$. On the events of \Cref{sp-location-control}, for every fixed confidence $\eta>0$,
\[
h_N|\lambda_{i_\pm}-\gamma_{i_\pm}|\le C_\eta h_NN^{-2/3}(1+i_\pm)^{1/4}
\le C_{\eta,y,r}K_N^{-5/12}\longrightarrow0,
\]
because $h_NN^{-2/3}=K_N^{-2/3}$. By \Cref{lem:spec-quantiles}, $h_N(2-\gamma_{i_\pm})\to(y^{3/2}\pm3\pi r/2)^{2/3}$. Thus, for all large $N$ on these events, ordering brackets $K_NF_N^0(y)$ between $i_-$ and $i_+$. Letting $r\downarrow0$ and then $\eta\downarrow0$ proves $F_N^0(y)\to2y^{3/2}/(3\pi)$ in probability, however slowly $K_N$ tends to infinity.

For $y\le0$, we have $F^0_N(y)\le K_N^{-1}\#\{i:\lambda_i\ge2\}$, which tends to zero in probability by \eqref{sp-count-envelope} and \Cref{lem:model-localization}. Altogether, $F^0_N(y)\to F(y)=2y_+^{3/2}/(3\pi)$ for every $y\in\R$. Each $F^0_N$ is nondecreasing and $F$ is continuous. Convergence at the points of a finite mesh with spacing $\varrho$ of a compact interval $Y'$, together with monotonicity, then gives $\sup_{Y'}|F^0_N-F|\le o_{\PP}(1)+\sup\{|F(y)-F(y')|:y,y'\in Y',|y-y'|\le\varrho\}$. Letting $\varrho\to0$, we obtain $\sup_{Y'}|F^0_N-F|\to0$ in probability.

\paragraph{Step 2: a uniform bound on the counts.}
On the events of \Cref{sp-fixed-confidence-geometry} with confidence $\eta/2$, the last bound of \eqref{sp-count-envelope} with $u=y/h_N$ shows that $F_N^0(y)\le C(K_N^{-1}+y^{3/2})$ for all $y\ge0$, and by the first bound we have $h_N(2-\lambda_i)\ge-Ah_NN^{-2/3}$, which tends to zero. Let $F_N(y)=\omega_N((-\infty,y])$. On the further event $\{|h_N\xi_N|\le1/8,\ \alpha_N\in[1/2,2]\}$, whose probability tends to one, every atom $\alpha_N(h_N(2-\lambda_i)-h_N\xi_N)$ of $\omega_N$ is larger than $-1/2$ for $N$ large, and for $y\ge1$,
\[
F_N(y)=F_N^0\big(y/\alpha_N+h_N\xi_N\big)\le F_N^0(2y+1)\le C\big(K_N^{-1}+(3y)^{3/2}\big).
\]
This proves the second part.

\paragraph{Step 3: shift and factor.}
Fix a compact interval $Y$ and $\varrho\in(0,1)$. With probability tending to one, $|y/\alpha_N+h_N\xi_N-y|\le\varrho$ for all $y\in Y$, and then $F^0_N(y-\varrho)\le F_N(y)\le F^0_N(y+\varrho)$ by monotonicity. By Step 1 on the interval $Y'=Y+[-1,1]$ and the uniform continuity of $F$, we obtain $\sup_Y|F_N-F|\le o_{\PP}(1)+\sup_{y\in Y}|F(y\pm\varrho)-F(y)|$. Letting $\varrho\to0$ proves the first part.

\paragraph{Step 4: integration.}
Let $\varphi$ be as in the third part, with $\sup_{[-1/2,0]}|\varphi|+\sup_{y\ge0}(1+y)^k|\varphi(y)|\le\Lambda$. Fix $\eta,\varepsilon>0$ and work on the events of the second part. For $R\ge1$, we decompose $(R,\infty)$ into the intervals $(2^jR,2^{j+1}R]$ and find
\[
\int_{(R,\infty)}|\varphi|\,d\omega_N\le\Lambda\sum_{j\ge0}(2^jR)^{-k}F_N(2^{j+1}R)
\le C_{\eta,k}\Lambda\big(R^{3/2-k}+K_N^{-1}R^{-k}\big),
\]
and also $\pi^{-1}\int_R^\infty|\varphi(y)|\sqrt y\,dy\le C_k\Lambda R^{3/2-k}$. Since $k>3/2$, we may choose $R$, depending on $\eta,\varepsilon,k,\Lambda$, such that both tails are at most $\varepsilon$ for all large $N$. On $[-1/2,R]$, we fix a mesh $-1/2=y_0<y_1<\cdots<y_n=R$ on which $\varphi$ oscillates by at most $\varepsilon/(1+F(R))$ on each interval $[y_{j-1},y_j]$. Then
\[
\Big|\int_{(-1/2,R]}\varphi\,d\omega_N-\sum_{j=1}^n\varphi(y_j)\big(F_N(y_j)-F_N(y_{j-1})\big)\Big|\le\frac{\varepsilon\,F_N(R)}{1+F(R)},
\]
and the same holds with $F$ in place of $F_N$ and $\pi^{-1}\sqrt y\,\ind_{\{y\ge0\}}\,dy$ in place of $\omega_N$. By the first part, the Riemann--Stieltjes sums converge in probability, and $F_N(R)\to F(R)$. Combining the three estimates, we find that $|\int\varphi\,d\omega_N-\pi^{-1}\int_0^\infty\varphi\sqrt y\,dy|\le4\varepsilon$ with probability at least $1-\eta-o(1)$. The parameters $\eta$ and $\varepsilon$ are arbitrary, and \eqref{eq:spec-weighted-tests} follows. For the sequence $\varphi_N$, the tail bound is uniform in $N$, and on $[-1/2,R]$ we add the error $\sup_{[-1/2,R]}|\varphi_N-\varphi|\cdot F_N(R)$, which tends to zero in probability. Vague convergence is the case of compactly supported $\varphi$.

For the fourth part, the first limit in \eqref{sp-heat-counts} is the first part with $\alpha_N=1$ and $\xi_N=0$. For the other two, take $\varphi(y)=e^{-y}$ and $\varphi(y)=(1+y)^{-k}$ in \eqref{eq:spec-weighted-tests}. We have $\pi^{-1}\int_0^\infty e^{-y}\sqrt y\,dy=\Gamma(3/2)/\pi=1/(2\sqrt\pi)$ and $\pi^{-1}\int_0^\infty\sqrt y(1+y)^{-k}\,dy=\pi^{-1}B(3/2,k-3/2)=C_k$, and $K_N/(2\sqrt\pi)=N/(2\sqrt\pi h_N^{3/2})$.
\end{proof}

The theorem applies in particular to the gaps below the top eigenvalue at the scale of the times in the window of the high-temperature profile. Let $c_N=1-\delta_N$, $M_N=N\delta_N^3$ and $d_N$ be as in \Cref{sec:model-equilibrium}, and let $t_N>0$ be deterministic with
\begin{equation}\label{mc-time-hypotheses}
\delta_N^2t_N\to\infty,\qquad \delta_N^2t_N=o\big(M_N^{2/3}\big).
\end{equation}
The second condition is equivalent to $t_N=o(N^{2/3})$, because $M_N^{2/3}=N^{2/3}\delta_N^2$. Note that $c_N(\lambda_1-\lambda_i)=p_i-d_N$ in terms of the precisions \eqref{sp-canonical-definition}.

\begin{corollary}[Gaps below the top eigenvalue at a smaller scale]\label{mc-raw-edge-measure}
Assume $\delta_N\to0$, $M_N\to\infty$, and \eqref{mc-time-hypotheses}. Let
\[
\omega_N^{\mathrm{gap}}=\frac{t_N^{3/2}}N\sum_{i=1}^N\delta_{t_Nc_N(\lambda_1-\lambda_i)} .
\]
Then $\omega_N^{\mathrm{gap}}$ converges vaguely in probability to $\pi^{-1}\sqrt y\,dy$ on $[0,\infty)$. If $\varphi:[0,\infty)\to\R$ is continuous with $\sup_{y\ge0}(1+y)^2|\varphi(y)|<\infty$, then
\[
\int\varphi\,d\omega_N^{\mathrm{gap}}\longrightarrow\frac1\pi\int_0^\infty\varphi(y)\sqrt y\,dy\quad\text{in probability}.
\]
The same conclusion holds for deterministic continuous $\varphi_N$ that converge to $\varphi$ uniformly on compact subsets of $[0,\infty)$ and satisfy $\sup_N\sup_{y\ge0}(1+y)^2|\varphi_N(y)|<\infty$. The atom of $\omega^{\mathrm{gap}}_N$ at $0$ has mass $t_N^{3/2}/N\to0$.
\end{corollary}

\begin{proof}
We use \Cref{sp-mesoscopic-counts} with $h_N=t_N$, $\alpha_N=c_N$, and $\xi_N=2-\lambda_1$. Then $K_N=Nt_N^{-3/2}$ and $\omega_N=\omega_N^{\mathrm{gap}}$. Its hypotheses hold. Indeed, $t_N\to\infty$ because $\delta_N\to0$ and $\delta_N^2t_N\to\infty$, we have $t_N=o(N^{2/3})$ by \eqref{mc-time-hypotheses}, and $h_N\xi_N=t_NN^{-2/3}\cdot N^{2/3}(2-\lambda_1)\to0$ in probability, since $N^{2/3}(2-\lambda_1)$ is tight by \Cref{sp-goe-rigidity}. All atoms are nonnegative. We may therefore extend $\varphi$ and $\varphi_N$ to $[-1/2,0)$ by their values at $0$, and the claims follow from the third part of \Cref{sp-mesoscopic-counts} with $k=2$.
\end{proof}

Only $t_N\to\infty$, $t_N=o(N^{2/3})$ and $c_N\to1$ were used in this proof.

\section{The Lagrange multiplier at high temperature}\label{sgl-scalar-section}\label{sec:spec-hot}

At high temperature, $0\le c<1$, the Lagrange multiplier is determined by the Stieltjes transform of the empirical eigenvalue distribution. Indeed, for $c>0$, set $E_N=z_N/c$. Then $E_N>\lambda_1$, and \eqref{sp-canonical-definition} is equivalent to
\begin{equation}\label{eq:spec-root-equation}
\mathfrak m_N(E_N)=c .
\end{equation}
For $0<c<1$, the semicircle equation $\mathfrak m_{\mathrm{sc}}(E)=c$ has the unique solution $E_*=c+c^{-1}$, since $\sqrt{E_*^2-4}=c^{-1}-c$. Correspondingly, $cE_*=1+c^2$. Equation \eqref{eq:spec-root-equation} is the saddle-point equation of the contour-integral representation of the partition function in \cite[Lemma~1.3]{BaikLee2016}, which goes back to \cite{KosterlitzThoulessJones1976}, as noted after that lemma.
Since $\mathfrak m_N$ is random, we compare it with $\mathfrak m_{\mathrm{sc}}$ only at finitely many deterministic points and transfer the comparison to the root by monotonicity. The following deterministic lemma does this.

\begin{lemma}[Comparison of roots and derivatives]\label{sgl-five-point-bracket}
Let $\lambda_1\ge\cdots\ge\lambda_n$ be real numbers and $w_1,\dots,w_n>0$, and let $f(x)=\sum_{i=1}^nw_i(x-\lambda_i)^{-1}$ for $x>\lambda_1$. Let $x_*\in\R$ and $h>0$ with $x_*-h>\lambda_1$, let $I=[x_*-h,x_*+h]$, and let $\bar f\in C^1(I)$ with $\Lambda=-\bar f'(x_*)>0$ and
\[
(1-\alpha)\Lambda\le-\bar f'(x)\le(1+\alpha)\Lambda\qquad(x\in I)
\]
for some $\alpha\in[0,1)$.
\begin{enumerate}
\item If $|f(x_*\pm h/2)-\bar f(x_*\pm h/2)|\le e$ for both signs, where $e<(1-\alpha)\Lambda h/2$, then $\bar f(x_*)>0$, the equation $f(x)=\bar f(x_*)$ has a unique solution $x_f\in(\lambda_1,\infty)$, and $|x_f-x_*|<h/2$.
\item If, in addition, $|f(x_*\pm h)-\bar f(x_*\pm h)|\le e$ for both signs, then
\begin{equation}\label{sgl-five-point-derivative}
\Big|\frac{-f'(x_f)}\Lambda-1\Big|\le\alpha+\frac{4e}{h\Lambda} .
\end{equation}
\item Let $a\in(0,h]$. If $|f(x_*\pm a)-\bar f(x_*\pm a)|\le e_a$ for both signs, where $e_a<(1-\alpha)\Lambda a$, then the equation $f(x)=\bar f(x_*)$ has a unique solution $x_f\in(\lambda_1,\infty)$, and $|x_f-x_*|<a$.
\end{enumerate}
\end{lemma}

\begin{proof}
We prove the third part first. The mean value theorem and the bound on $\bar f'$ give $\bar f(x_*-a)\ge\bar f(x_*)+(1-\alpha)\Lambda a$ and $\bar f(x_*+a)\le\bar f(x_*)-(1-\alpha)\Lambda a$. Combining these bounds with the hypothesis on the errors, we obtain
\[
f(x_*-a)\ge\bar f(x_*-a)-e_a>\bar f(x_*),\qquad
\bar f(x_*)>\bar f(x_*+a)+e_a\ge f(x_*+a)>0 .
\]
The function $f$ is continuous and strictly decreasing on $(\lambda_1,\infty)$, with limits $+\infty$ and $0$. As the level $\bar f(x_*)$ is positive, it is attained exactly once, at a point of $(x_*-a,x_*+a)$. The first part is the case $a=h/2$.

For the second part, the function $q=-f'=\sum_iw_i(x-\lambda_i)^{-2}$ is positive and decreasing on $(\lambda_1,\infty)$. We have $x_*-h<x_*-h/2<x_f<x_*+h/2<x_*+h$, and by the mean value theorem,
\[
\frac{f(x_*+h/2)-f(x_*+h)}{h/2}\le q(x_f)\le\frac{f(x_*-h)-f(x_*-h/2)}{h/2} .
\]
By the mean value theorem, the corresponding difference quotients of $\bar f$ lie in $[(1-\alpha)\Lambda,(1+\alpha)\Lambda]$. Replacing $\bar f$ by $f$ at the two endpoints changes each quotient by at most $2e/(h/2)=4e/h$. We conclude that $(1-\alpha)\Lambda-4e/h\le q(x_f)\le(1+\alpha)\Lambda+4e/h$, which is \eqref{sgl-five-point-derivative}.
\end{proof}

We now determine the Lagrange multiplier along an approach to the critical temperature from above. The error $e_N$ below comes from the common-event localized estimate \eqref{sp-local-resolvent}. No lower bound on the growth of $M_N$ is assumed.

\begin{proposition}[Quantitative Lagrange multiplier near the critical temperature]\label{sgl-canonical-quantitative}
Let $c_N=1-\delta_N$ with $\delta_N\in(0,1)$, $\delta_N\to0$, and $M_N=N\delta_N^3\to\infty$. We write
\[
\ell_N=\log(2+M_N),\qquad
\upsilon_N=\frac{\delta_N^2}{c_N},\qquad
E_*=c_N+c_N^{-1}=2+\upsilon_N,
\]
\[
e_N=M_N^{-5/12}+N^{-1/3}M_N^{-2/3}+N^{-1/6}M_N^{-1/3}+M_N^{-1}.
\]
Let $z_N$ be the Lagrange multiplier of $c_NW_N$, let $E_N=z_N/c_N$, so that $\mathfrak m_N(E_N)=c_N$, and let $d_N$ and $q_i$ be as in \eqref{sp-canonical-definition}. Then
\begin{align}
|E_N-E_*|&=O_{\PP}(\upsilon_Ne_N),\label{sgl-quantitative-root}\\
\Big|\frac{1-c_N^2}N\sum_{i=1}^Nq_i^2-1\Big|&=O_{\PP}\big(\sqrt{e_N}\big).\label{sgl-quantitative-trace}
\end{align}
Moreover, in probability,
\begin{gather}
\ell_N^2\,\frac{|z_N-(1+c_N^2)|}{\delta_N^2}\longrightarrow0,\qquad
\ell_N\,\Big|\frac{1-c_N^2}N\sum_{i=1}^Nq_i^2-1\Big|\longrightarrow0,\label{sgl-log-precise-consequences}\\
\ell_N\,\Big|\frac{d_N}{\delta_N^2}-1\Big|\longrightarrow0.\label{sgl-edge-precise-consequences}
\end{gather}

\end{proposition}

\begin{proof}
We write $c,\delta,M,\ell,\upsilon,e$ for $c_N,\delta_N,M_N,\ell_N,\upsilon_N,e_N$. Note that $\delta=(M/N)^{1/3}$ and $N^{2/3}\upsilon=M^{2/3}/c$, and that $e\to0$. The proof has four steps. In Step 1, we record properties of $\mathfrak m_{\mathrm{sc}}$ near $E_*$, and in Step 2, we bound $\mathfrak m_N-\mathfrak m_{\mathrm{sc}}$ at deterministic points. Step 3 proves the estimate \eqref{sgl-quantitative-root} for the root, and Step 4 proves \eqref{sgl-quantitative-trace} and the consequences.

\paragraph{Step 1: the semicircle transform.}
Differentiating \eqref{eq:spec-stieltjes}, we have $-\mathfrak m_{\mathrm{sc}}'(E)=\mathfrak m_{\mathrm{sc}}(E)/\sqrt{E^2-4}$ and
\[
\frac d{dE}\log\big(-\mathfrak m_{\mathrm{sc}}'(E)\big)=-\frac{E+\sqrt{E^2-4}}{E^2-4} .
\]
At $E_*$, using $\sqrt{E_*^2-4}=c^{-1}-c$, we find
\begin{equation}\label{sgl-semicircle-local-derivative}
\Lambda_N=-\mathfrak m_{\mathrm{sc}}'(E_*)=\frac{c^2}{1-c^2},\qquad
\Big|\frac{\mathfrak m'_{\mathrm{sc}}(E)}{\mathfrak m'_{\mathrm{sc}}(E_*)}-1\Big|\le C_0\frac{|E-E_*|}{\upsilon}\quad\Big(|E-E_*|\le\frac\upsilon2\Big),
\end{equation}
with a universal constant $C_0$. For the second bound, note that $E-2\ge\upsilon/2$ and $E\le3$ on this interval for $N$ large. The logarithmic derivative is then bounded by $C/(E-2)\le2C/\upsilon$. Integrating it from $E_*$ to $E$, we bound the absolute value of the logarithm of the ratio by $s_0=2C|E-E_*|/\upsilon\le C$, and the claim follows from $|e^{s}-1|\le e^{C}|s|$ for $|s|\le C$. Note also that $\Lambda_N\upsilon=c\delta/(1+c)\ge\delta/4$ for $c\ge1/2$. Let $h_0=\min(1/2,1/(2C_0))$. On $I_0=[E_*-h_0\upsilon,E_*+h_0\upsilon]$, \eqref{sgl-semicircle-local-derivative} shows that the hypothesis of \Cref{sgl-five-point-bracket} holds with $\bar f=\mathfrak m_{\mathrm{sc}}$, $x_*=E_*$, $\Lambda=\Lambda_N$, and $\alpha=1/2$, and on a subinterval of half-length $h\le h_0\upsilon$ it holds with $\alpha=C_0h/\upsilon$. The interval $I_0$ lies in $(\lambda_1,\infty)$ with probability tending to one, because $N^{2/3}\upsilon\asymp M^{2/3}\to\infty$ and $N^{2/3}(\lambda_1-2)$ is tight.

\paragraph{Step 2: the transform at deterministic points.}
We show that for every $\varepsilon>0$ there exist $L,N_0$ such that for all $N\ge N_0$ and all deterministic $E$ with $|E-E_*|\le\upsilon/2$,
\begin{equation}\label{sgl-one-resolvent-error}
\PP\Big(E\le\lambda_1\ \text{ or }\ \big[E>\lambda_1\text{ and }|\mathfrak m_N(E)-\mathfrak m_{\mathrm{sc}}(E)|>L\,\delta e\big]\Big)\le\varepsilon .
\end{equation}
Here $\mathfrak m_N(E)$ is considered only on the event $E>\lambda_1$, where it is defined. This is a bound for each deterministic point, uniform in its choice, and not a bound for the supremum over a continuum of points. We apply it below at four points.

Let $u=N^{2/3}(E-2)$, so that $u\asymp M^{2/3}$ uniformly over these deterministic points. For large $N$ it exceeds the fixed threshold in \Cref{sp-published-counts}. On its common confidence event $\mathcal R_N$, $E>\lambda_1$, and \eqref{sp-local-resolvent}, divided by $\delta=M^{1/3}N^{-1/3}$, gives
\[
\begin{aligned}
\frac1\delta\E\big[\ind_{\mathcal R_N}|\mathfrak m_N(E)-\mathfrak m_{\mathrm{sc}}(E)|\big]
&\le C_\varepsilon M^{-1/3}\Big(M^{-1/12}+N^{-1/3}M^{-1/3}+N^{-1/6}+M^{-2/3}\Big)\\
&=C_\varepsilon e.
\end{aligned}
\]
Choose the event with failure probability at most $\varepsilon/2$, then apply Markov's inequality with a sufficiently large $L$. This proves \eqref{sgl-one-resolvent-error}; the constants are uniform in the deterministic choice of $E$.

\paragraph{Step 3: the root.}
Fix $\varepsilon>0$, let $L$ be as in \eqref{sgl-one-resolvent-error}, and set $a=16L\upsilon e$, which is at most $h_0\upsilon$ for $N$ large. By \eqref{sgl-one-resolvent-error} at the two points $E_*\pm a$, with probability at least $1-2\varepsilon-o(1)$ both errors are at most $L\delta e$, and $I_0\subset(\lambda_1,\infty)$. The threshold in the third part of \Cref{sgl-five-point-bracket} with $\alpha=1/2$ is $\Lambda_Na/2\ge2L\delta e$, by Step 1. Recall that $\mathfrak m_N(E_N)=c=\mathfrak m_{\mathrm{sc}}(E_*)$. The lemma implies that $|E_N-E_*|<16L\upsilon e$, and since $\varepsilon$ is arbitrary, this proves \eqref{sgl-quantitative-root}.

\paragraph{Step 4: the derivative and the consequences.}
Fix $\varepsilon>0$ and $L$ as before, and apply the first two parts of \Cref{sgl-five-point-bracket} with $h=\upsilon\sqrt e\le h_0\upsilon$ and $\alpha=C_0\sqrt e$. With probability at least $1-4\varepsilon-o(1)$, the errors at the four points $E_*\pm h/2$, $E_*\pm h$ are at most $L\delta e$. The condition $L\delta e<(1-\alpha)\Lambda_Nh/2$ holds for $N$ large, since $\Lambda_Nh\ge\delta\sqrt e/4$ and $e\to0$. By \eqref{sgl-five-point-derivative},
\[
\Big|\frac{-\mathfrak m_N'(E_N)}{\Lambda_N}-1\Big|\le C_0\sqrt e+\frac{4L\delta e}{\Lambda_N\upsilon\sqrt e}\le(C_0+16L)\sqrt e .
\]
We have $N^{-1}\sum_iq_i^2=c^{-2}N^{-1}\sum_i(E_N-\lambda_i)^{-2}=c^{-2}(-\mathfrak m_N'(E_N))$ and $c^{-2}\Lambda_N=(1-c^2)^{-1}$, which gives \eqref{sgl-quantitative-trace}.

For the consequences, $1\le M\le N$ eventually, so $e\le4M^{-5/12}$. Thus $\ell^2e\to0$ and $\ell\sqrt e\to0$. Since $z_N-(1+c^2)=c(E_N-E_*)=O_{\PP}(\delta^2e)$, the first limit in \eqref{sgl-log-precise-consequences} follows. The second follows from \eqref{sgl-quantitative-trace}.
Finally, since $1+c^2-\delta^2=2c$,
\begin{equation}\label{eq:spec-d-identity}
d_N-\delta^2=\big(z_N-(1+c^2)\big)+c\,(2-\lambda_1).
\end{equation}
The last term is $O_{\PP}(N^{-2/3})$ by \Cref{sp-goe-rigidity}, and $N^{-2/3}/\delta^2=M^{-2/3}$. Dividing \eqref{eq:spec-d-identity} by $\delta^2$, we find $\ell|d_N/\delta^2-1|=O_{\PP}(\ell^2e+\ell M^{-2/3})\to0$.
\end{proof}

At a fixed temperature the same comparison is simpler, because the edge stays at a fixed distance from $E_*$.

\begin{lemma}[The Lagrange multiplier at fixed high temperature]\label{lem:spec-fixed-inversion}
Fix $0<c<1$. Then $z_N-(1+c^2)=O_{\PP}(N^{-5/12})$ and $N^{-1}\sum_iq_i^2\to(1-c^2)^{-1}$ in probability.
\end{lemma}

\begin{proof}
Let $E_*=c+c^{-1}$, choose a fixed compact interval $I\subset(2,\infty)$ around $E_*$, and set $\Lambda=-\mathfrak m_{\mathrm{sc}}'(E_*)=c^2/(1-c^2)>0$. On $F_C$ of \Cref{sp-goe-rigidity}, all denominators on $I$ stay uniformly positive for large $N$. Comparing eigenvalues with quantiles, and then using monotone semicircle quadrature, gives
\[
\sup_{E\in I}|\mathfrak m_N(E)-\mathfrak m_{\mathrm{sc}}(E)|\le C_c(CN^{-5/12}+N^{-1}).
\]
The root bracket \Cref{sgl-five-point-bracket} gives $|E_N-E_*|\le C_{c,C}N^{-5/12}$ on $F_C$. Taking confidence arbitrarily close to one proves the stated multiplier rate. For the derivative bracket take $h=N^{-5/24}$; the relative derivative error is bounded by $C_{c,C}(h+N^{-5/12}/h)\to0$ on $F_C$. Since $N^{-1}\sum_iq_i^2=c^{-2}(-\mathfrak m_N'(E_N))$ and $c^{-2}\Lambda=(1-c^2)^{-1}$, this gives the trace limit.
\end{proof}

We collect the consequences used in the high-temperature sections.

\begin{theorem}[The Lagrange multiplier above the critical temperature]\label{sp-canonical-saddle}
\leavevmode
\begin{enumerate}
\item For fixed $0<c<1$, in probability,
\[
z_N-(1+c^2)=O_{\PP}(N^{-5/12}),\quad d_N\to(1-c)^2,\quad s_N\to(1+c)^2,\quad \frac1N\sum_{i=1}^Nq_i^2\to\frac1{1-c^2}.
\]
\item Let $c_N=1-\delta_N$ with $\delta_N\in(0,1)$, $\delta_N\to0$, $M_N=N\delta_N^3\to\infty$, and $\ell_N=\log(2+M_N)$. Then, in probability,
\begin{equation}\label{sp-log-precise-saddle}
\begin{gathered}
\ell_N^2\,\frac{|z_N-(1+c_N^2)|}{\delta_N^2}\to0,\qquad
\ell_N\Big|\frac{d_N}{\delta_N^2}-1\Big|\to0,\\
s_N\to4,\qquad
\ell_N\Big|\frac{1-c_N^2}N\sum_{i=1}^Nq_i^2-1\Big|\to0 .
\end{gathered}
\end{equation}
\item In the setting of the second part, for every fixed $k>3/2$,
\begin{equation}\label{sp-inverse-traces}
\begin{gathered}
\sum_{i=1}^Nq_i^k=Nc_N^{-3/2}\delta_N^{3-2k}C_k\big(1+o_{\PP}(1)\big),\qquad C_k=\frac1\pi B\Big(\frac32,k-\frac32\Big),\\
\frac{\max_iq_i}{\sqrt{2\sum_iq_i^2}}=M_N^{-1/2}\big(1+o_{\PP}(1)\big).
\end{gathered}
\end{equation}
\item In the setting of the second part, fix $A>0$, and let $J_N$ be the number of indices $i$ with $2-\lambda_i\le A\delta_N^2/\ell_N$. Then
\begin{equation}\label{sp-growing-head}
J_N=\frac{2A^{3/2}}{3\pi}\,\frac{M_N}{\ell_N^{3/2}}\big(1+o_{\PP}(1)\big),\qquad
\frac{\sum_{i\le J_N}q_i^2}{\sum_{i=1}^Nq_i^2}=\frac{4A^{3/2}}{3\pi}\,\ell_N^{-3/2}\big(1+o_{\PP}(1)\big).
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
In the first part, the statements on $z_N$ and on $\sum_iq_i^2$ are contained in \Cref{lem:spec-fixed-inversion}. The limits of $d_N$ and $s_N$ follow from the identities $d_N=(z_N-(1+c^2))+(1-c)^2+c(2-\lambda_1)$ and $s_N=(z_N-(1+c^2))+(1+c)^2-c(2+\lambda_N)$, together with $\lambda_1\to2$ and $\lambda_N\to-2$ in probability (\Cref{sp-goe-rigidity}). In the second part, all statements except $s_N\to4$ are \eqref{sgl-log-precise-consequences} and \eqref{sgl-edge-precise-consequences}, and $s_N\to4$ follows from the same identity for $s_N$.

For the third part, write $\upsilon_N=\delta_N^2/c_N$ and $E_N=z_N/c_N$ as in \Cref{sgl-canonical-quantitative}, and set $y_i=(2-\lambda_i)/\upsilon_N$ and $\vartheta_N=(E_N-2)/\upsilon_N$. Then $q_i=c_N^{-1}(E_N-\lambda_i)^{-1}=c_N^{-1}\upsilon_N^{-1}(\vartheta_N+y_i)^{-1}$, and $\vartheta_N=1+O_{\PP}(e_N)\to1$ in probability by \eqref{sgl-quantitative-root}. We apply \Cref{sp-mesoscopic-counts} with $h_N=\upsilon_N^{-1}$, $\alpha_N=1$, and $\xi_N=0$; this is admissible because $h_N\to\infty$ and $h_N/N^{2/3}=c_N/M_N^{2/3}\to0$, and then $K_N=N\upsilon_N^{3/2}$. With probability tending to one, $\min_iy_i\ge-1/4$ and $|\vartheta_N-1|\le1/4$, and then, by the mean value theorem,
\[
\big|(\vartheta_N+y_i)^{-k}-(1+y_i)^{-k}\big|\le k\,2^{k+2}\,|\vartheta_N-1|\,(1+y_i)^{-k},
\]
since every point between $\vartheta_N+y_i$ and $1+y_i$ is at least $(1+y_i)/2$, and $1+y_i\ge3/4$. The fourth part of \Cref{sp-mesoscopic-counts} gives $K_N^{-1}\sum_i(1+y_i)^{-k}\to C_k$ in probability. We conclude that $\sum_i(\vartheta_N+y_i)^{-k}=K_NC_k(1+o_{\PP}(1))$, and
\[
\sum_{i=1}^Nq_i^k=c_N^{-k}\upsilon_N^{-k}K_NC_k\big(1+o_{\PP}(1)\big)=Nc_N^{-k}\upsilon_N^{3/2-k}C_k\big(1+o_{\PP}(1)\big),
\]
and $c_N^{-k}\upsilon_N^{3/2-k}=c_N^{-3/2}\delta_N^{3-2k}$. For the ratio, we have $\max_iq_i=q_1=d_N^{-1}=\delta_N^{-2}(1+o_{\PP}(1))$ by the second part, and $\sum_iq_i^2=(N/(2\delta_N))(1+o_{\PP}(1))$ by the case $k=2$, where $C_2=1/2$. These two asymptotics give $q_1/\sqrt{2\sum_iq_i^2}=\delta_N^{-2}(N/\delta_N)^{-1/2}(1+o_{\PP}(1))=M_N^{-1/2}(1+o_{\PP}(1))$.

For the fourth part, apply \Cref{sp-mesoscopic-counts} with $h_N=\ell_N/(A\delta_N^2)$, $\alpha_N=1$, and $\xi_N=0$. This is admissible because $h_N\to\infty$ and $h_N/N^{2/3}=\ell_N/(AM_N^{2/3})\to0$. Here $K_N=A^{3/2}M_N/\ell_N^{3/2}$, and the asymptotic for $J_N$ is the count at $y=1$. The eigenvalues are ordered, and the selected indices are $1,\dots,J_N$. For these indices, by \eqref{eq:spec-d-identity},
\[
p_i=z_N-c_N\lambda_i=\delta_N^2+\big(z_N-(1+c_N^2)\big)+c_N(2-\lambda_i),
\]
where $z_N-(1+c_N^2)=o_{\PP}(\delta_N^2)$, $0\le c_N(2-\lambda_i)\le A\delta_N^2/\ell_N=o(\delta_N^2)$ when $\lambda_i\le2$, and $c_N(2-\lambda_i)\ge-c_N(\lambda_1-2)=O_{\PP}(N^{-2/3})=o_{\PP}(\delta_N^2)$ otherwise. Thus $q_i^2=\delta_N^{-4}(1+o_{\PP}(1))$ uniformly for $i\le J_N$. Dividing $J_N\delta_N^{-4}(1+o_{\PP}(1))$ by $\sum_iq_i^2=(N/(2\delta_N))(1+o_{\PP}(1))$ we arrive at the second claim, since $2J_N/(N\delta_N^3)=2J_N/M_N$.
\end{proof}

\begin{remark}[Scales of the precisions and counts when $t_N=o(N^{2/3})$]\label{rem:spec-small-time-scales}
In the setting of the second part of \Cref{sp-canonical-saddle}, assume also \eqref{mc-time-hypotheses}. Then, in probability,
\begin{equation}\label{mc-scales}
\frac{d_Nt_N}{\delta_N^2t_N}\to1,\qquad
\frac{Nd_N^{3/2}}{M_N}\to1,\qquad
t_N=o(N^{2/3}),\qquad
Nt_N^{-3/2}\to\infty,\qquad
\frac{t_N}{N\delta_N}=\frac{\delta_N^2t_N}{M_N}\to0 .
\end{equation}
\end{remark}

\section{The critical window}\label{sec:spec-critical}

In the critical window, $c_N=1+\sigma N^{-1/3}$, the Lagrange multiplier is determined by the gaps at the top of the spectrum. This section first studies the GOE Airy point process and the limiting equation for the multiplier, and then the half-precisions at finite $N$.

\paragraph{The limiting equation.}
Recall the reflected GOE Airy point process $\chi_1<\chi_2<\cdots$ of \Cref{sp-goe-rigidity}, the limit of $N^{2/3}(2-\lambda_i)$, its gaps $\Delta_i=\chi_i-\chi_1$, the regularized inverse-gap statistic $\Xi$ of \Cref{sp-raw-gap-resolvent}, and $t_k=(3\pi k/2)^{2/3}$. By \cite[Proposition~1.4]{DuHuang2026}, almost surely $\chi_k/t_k\to1$, and the function
\begin{equation}\label{sp-airy-root-function}
\mathscr S(x)=\Xi+\frac1x+\sum_{i=2}^\infty\Big(\frac1{x+\Delta_i}-\frac1{\Delta_i}\Big)
=\lim_{k\to\infty}\Big(\sum_{i=1}^k\frac1{x+\Delta_i}-\frac2\pi\sqrt{t_k}\Big)\qquad(x>0)
\end{equation}
is well defined, strictly decreasing on $(0,\infty)$, and tends to $+\infty$ as $x\downarrow0$ and to $-\infty$ as $x\to\infty$. We prove these facts, with quantitative bounds, in \Cref{sp-airy-counts} below. For $\sigma\in\R$, we let $\varrho_\sigma>0$ be the unique solution of $\mathscr S(\varrho_\sigma)=\sigma$. We set
\begin{equation}\label{eq:spec-limiting-half-precisions}
R_1^\sigma=\frac{\varrho_\sigma}2,\qquad R_i^\sigma=\frac{\Delta_i+\varrho_\sigma}2\quad(i\ge2).
\end{equation}
We call the $R_i^\sigma$ the limiting scaled half-precisions. In the third part of \Cref{cg-canonical-weyl} below, we prove that the scaled half-precisions $N^{2/3}r_i$ converge to them in distribution, jointly for finitely many $i$.
The map $\sigma\mapsto\varrho_\sigma$ is a continuous strictly decreasing bijection of $\R$ onto $(0,\infty)$. At $\sigma=0$, the root $\varrho_0$ is the quantity $\Delta(\chi)$ of \cite[Proposition~1.4(b)]{DuHuang2026}, which describes the Gibbs measure at the critical temperature.

\begin{theorem}[{The GOE Airy point process and the limiting equation (cf.\ \cite[Proposition~1.4]{DuHuang2026})}]\label{sp-airy-counts}\label{sp-airy-saddle}
Let $C_A(T)=\#\{i:\chi_i\le T\}$ and $\mathcal E(T)=C_A(T)-2T^{3/2}/(3\pi)$. There exists an event of probability one on which the following hold, with random constants $C_\omega$ (and $C_{\omega,k}$, depending also on $k$).
\begin{enumerate}
\item $|\mathcal E(T)|\le C_\omega(1+T)^{7/8}$ for all $T\ge0$, and $|\chi_k-t_k|\le C_\omega t_k^{3/8}$ for all $k\ge1$. In particular, $C_\omega^{-1}(i-1)^{2/3}\le\Delta_i\le C_\omega(i-1)^{2/3}$ for $i\ge2$, and $\sum_{i\ge2}\Delta_i^{-2}<\infty$.
\item The series in \eqref{sp-airy-root-function} converges locally uniformly on $(0,\infty)$, together with its derivative, both expressions in \eqref{sp-airy-root-function} agree, and $\mathscr S$ is continuously differentiable and strictly decreasing, with $\mathscr S(x)\to+\infty$ as $x\downarrow0$ and $\mathscr S(x)\to-\infty$ as $x\to\infty$. For $x>\max(0,\chi_1)$ and $t=x-\chi_1$,
\begin{equation}\label{sp-airy-stieltjes}
\mathscr S(x)=-\sqrt t+\int_0^\infty\frac{\mathcal E(u)}{(t+u)^2}\,du+B_\omega(t),\qquad
B_\omega(t)=\sum_{i:\chi_i<0}\Big(\frac1{t+\chi_i}-\frac1t\Big).
\end{equation}
\item As $h\downarrow0$ and $x\to\infty$, respectively, and for each fixed $k>3/2$,
\begin{equation}\label{sp-airy-traces}
\begin{gathered}
\sum_{i\ge1}e^{-h\Delta_i}=\frac{1+O_\omega(h^{5/8})}{2\sqrt\pi\,h^{3/2}},\qquad
-\mathscr S'(x)=\frac{1+O_\omega(x^{-5/8})}{2\sqrt x},\\
\sum_{i\ge1}\frac1{(x+\Delta_i)^k}=C_kx^{3/2-k}\big(1+O_{\omega,k}(x^{-5/8})\big),
\end{gathered}
\end{equation}
where $C_k=\pi^{-1}B(3/2,k-3/2)$.
\item As $S\to\infty$, we have $\varrho_{-S}=S^2+O_\omega(S^{3/4})$ on this event. Moreover, with probability over the GOE Airy point process,
\begin{equation}\label{sp-outer-airy-saddle}
\varrho_{-S}=S^2+\chi_1+O_{\PP}\Big(S^{3/4}\Big)\qquad(S\to\infty).
\end{equation}
\end{enumerate}
\end{theorem}
\usedin{The \hyperref[sec:outer-hot]{high-temperature} and \hyperref[sec:outer-cold]{low-temperature} limits of the critical profile.}

\begin{proof}
Let $a=2/(3\pi)$. We first transfer the simultaneous location bound to the Airy limit and derive its counting asymptotics. We then use Stieltjes integration to study $\mathscr S$, the traces, and the root.

\paragraph{Step 1: the points and the counting function.}
Fix $\eta\in(0,1)$ and use \Cref{sp-location-control}. For each fixed $L$, the vector $(N^{2/3}(2-\lambda_i))_{i\le L}$ converges in law to $(\chi_i)_{i\le L}$, and $q_{i,N}=N^{2/3}(2-\gamma_i)\to t_i$. Hence, for every $\varepsilon>0$ and all large $N$,
\[
\PP\big(|N^{2/3}(2-\lambda_i)-t_i|\le C_\eta(1+i)^{1/4}+\varepsilon\text{ for }1\le i\le L\big)\ge1-\eta.
\]
The set defined by these inequalities is closed. The portmanteau theorem, followed by $\varepsilon\downarrow0$ and then $L\to\infty$, gives
\[
\PP\big(|\chi_i-t_i|\le C_\eta(1+i)^{1/4}\text{ for all }i\ge1\big)\ge1-\eta.
\]
Taking the union of these events for $\eta=2^{-j}$, $j\ge1$, gives an event of probability one on which $|\chi_i-t_i|\le C_\omega t_i^{3/8}$ for all $i$. In particular, $\chi_i/t_i\to1$. Intersect this event with the probability-one events of \Cref{sp-goe-rigidity,sp-raw-gap-resolvent} on which the $\chi_i$ are distinct, tend to infinity, and $\Xi$ exists.

For large $T$, write $k=C_A(T)$, so that $\chi_k\le T<\chi_{k+1}$. The point asymptotics first imply $t_k\asymp T\asymp t_{k+1}$, and the point bounds then give
\[
t_k\le T+C_\omega T^{3/8},\qquad t_{k+1}\ge T-C_\omega T^{3/8}.
\]
Using $k=at_k^{3/2}$ and $k+1=at_{k+1}^{3/2}$ in these inequalities proves $|k-aT^{3/2}|\le C_\omega T^{7/8}$. The counting function is finite on bounded intervals, so enlarging $C_\omega$ proves $|\mathcal E(T)|\le C_\omega(1+T)^{7/8}$ for every $T\ge0$.

\paragraph{Step 2: the gaps.}
The point bound gives $\Delta_i=\chi_i-\chi_1\asymp_\omega i^{2/3}$ for large $i$. The finitely many remaining $\Delta_i$, $i\ge2$, are positive, so the two-sided bound in the first part follows, as does $\sum_{i\ge2}\Delta_i^{-2}<\infty$. For all sufficiently large $k$, we also have
\begin{equation}\label{eq:spec-sqrt-difference}
\sqrt{\chi_k}-\sqrt{t_k}=\frac{\chi_k-t_k}{\sqrt{\chi_k}+\sqrt{t_k}}=O_\omega(t_k^{-1/8})\longrightarrow0 .
\end{equation}

\paragraph{Step 3: the function $\mathscr S$.}
For $x>0$ and $i\ge2$, we have $|(x+\Delta_i)^{-1}-\Delta_i^{-1}|\le x\Delta_i^{-2}$ and $|\partial_x(x+\Delta_i)^{-1}|\le\Delta_i^{-2}$. By the first part, the series in \eqref{sp-airy-root-function} and its termwise derivative converge uniformly on compact subsets of $(0,\infty)$, and $\mathscr S$ is continuously differentiable with
\[
-\mathscr S'(x)=\sum_{i\ge1}(x+\Delta_i)^{-2}>0 .
\]
The two expressions in \eqref{sp-airy-root-function} agree because the partial sums of the second expression equal $x^{-1}+\sum_{i=2}^k((x+\Delta_i)^{-1}-\Delta_i^{-1})+(\sum_{i=2}^k\Delta_i^{-1}-2\sqrt{t_k}/\pi)$, and the last bracket tends to $\Xi$ by \eqref{sp-regularized-edge}. As $x\downarrow0$, we have $\mathscr S(x)\to+\infty$, because the term $x^{-1}$ tends to infinity and the series stays bounded.

Now fix $x>\max(0,\chi_1)$ and let $t=x-\chi_1>0$, so that $x+\Delta_i=t+\chi_i>0$ for all $i$. For a real cutoff $T>0$, we have the exact identity
\begin{equation}\label{eq:spec-finite-stieltjes}
\sum_{i:\chi_i\le T}\frac1{t+\chi_i}=\frac{C_A(T)}{t+T}+\int_0^T\frac{C_A(u)}{(t+u)^2}\,du+B_\omega(t).
\end{equation}
Indeed, a point $\chi_i\in[0,T]$ contributes $(t+T)^{-1}+\int_{\chi_i}^T(t+u)^{-2}\,du=(t+\chi_i)^{-1}$ to the first two terms on the right, and a point $\chi_i<0$ contributes $(t+T)^{-1}+\int_0^T(t+u)^{-2}\,du=t^{-1}$, which $B_\omega(t)$ corrects to $(t+\chi_i)^{-1}$. Inserting $C_A(u)=au^{3/2}+\mathcal E(u)$ and integrating by parts in the continuum term, we obtain
\[
\frac{aT^{3/2}}{t+T}+\int_0^T\frac{au^{3/2}}{(t+u)^2}\,du=\frac1\pi\int_0^T\frac{\sqrt u}{t+u}\,du=\frac2\pi\Big(\sqrt T-\sqrt t\arctan\sqrt{T/t}\Big),
\]
where we used $3a/2=1/\pi$. We obtain
\[
\sum_{i:\chi_i\le T}\frac1{t+\chi_i}-\frac2\pi\sqrt T
=-\frac2\pi\sqrt t\arctan\sqrt{T/t}+\frac{\mathcal E(T)}{t+T}+\int_0^T\frac{\mathcal E(u)}{(t+u)^2}\,du+B_\omega(t).
\]
As $T\to\infty$, the right side tends to the right side of \eqref{sp-airy-stieltjes}, since $\mathcal E(T)/(t+T)=O_\omega(T^{-1/8})$ and the integral converges absolutely by Step 1. On the left side, for $\chi_k\le T<\chi_{k+1}$, the sum equals $\sum_{i\le k}(x+\Delta_i)^{-1}$, and $2(\sqrt T-\sqrt{t_k})/\pi\to0$ by \eqref{eq:spec-sqrt-difference} applied at $k$ and $k+1$, together with $\sqrt{t_{k+1}}-\sqrt{t_k}\to0$. By the second expression in \eqref{sp-airy-root-function}, the left side tends to $\mathscr S(x)$, and \eqref{sp-airy-stieltjes} follows. For $t\ge1$, Step 1 gives
\[
\Big|\int_0^\infty\frac{\mathcal E(u)}{(t+u)^2}\,du\Big|\le C_\omega\int_0^\infty\frac{(1+u)^{7/8}}{(t+u)^2}\,du\le C_\omega t^{-1/8},
\]
and $|B_\omega(t)|\le C_\omega t^{-2}$ for $t\ge2|\chi_1|$, since only finitely many points are negative and all are at least $\chi_1$. Combining these bounds with \eqref{sp-airy-stieltjes}, we find $\mathscr S(x)=-\sqrt{x-\chi_1}+O_\omega((x-\chi_1)^{-1/8})\to-\infty$. This completes the proof of the second part.

\paragraph{Step 4: traces.}
For $h\in(0,1]$, the same bookkeeping as in \eqref{eq:spec-finite-stieltjes} shows that
\[
\sum_{i\ge1}e^{-h\chi_i}=h\int_0^\infty e^{-hu}C_A(u)\,du+\sum_{i:\chi_i<0}\big(e^{-h\chi_i}-1\big).
\]
The leading part is $ah\int_0^\infty e^{-hu}u^{3/2}\,du=a\Gamma(5/2)h^{-3/2}=(2\sqrt\pi)^{-1}h^{-3/2}$, the part coming from $\mathcal E$ is at most $C_\omega h\int_0^\infty e^{-hu}(1+u)^{7/8}\,du\le C_\omega h^{-7/8}$, and the finite sum is $O_\omega(h)$. Multiplying by $e^{h\chi_1}=1+O_\omega(h)$, we obtain the first formula in \eqref{sp-airy-traces}. For $k>3/2$ and $t=x-\chi_1\ge1$, similarly,
\[
\sum_{i\ge1}\frac1{(t+\chi_i)^k}=\int_0^\infty\frac{k\,C_A(u)}{(t+u)^{k+1}}\,du+\sum_{i:\chi_i<0}\Big(\frac1{(t+\chi_i)^k}-\frac1{t^k}\Big).
\]
The leading part is $\pi^{-1}\int_0^\infty\sqrt u\,(t+u)^{-k}\,du=\pi^{-1}t^{3/2-k}B(3/2,k-3/2)=C_kt^{3/2-k}$, the part coming from $\mathcal E$ is at most $C_{\omega,k}t^{7/8-k}$, and the finite sum is $O_{\omega,k}(t^{-k-1})$. The third formula follows, because $x+\Delta_i=t+\chi_i$ and $t^{3/2-k}=x^{3/2-k}(1+O_{\omega,k}(x^{-1}))$. The second formula is the case $k=2$, since $-\mathscr S'(x)=\sum_i(x+\Delta_i)^{-2}$ and $C_2=\pi^{-1}B(3/2,1/2)=1/2$.

\paragraph{Step 5: the root.}
Let $x=\varrho_{-S}$ and $t=x-\chi_1$. We have $x\to\infty$ as $S\to\infty$, because $\mathscr S$ decreases from $+\infty$ to $-\infty$. From the end of Step 3, we have $\sqrt t=S+O_\omega(t^{-1/8})$. Then $t/S^2\to1$ and $\sqrt t-S=O_\omega(S^{-1/4})$, and multiplying by $\sqrt t+S\le3S$, we obtain $t-S^2=O_\omega(S^{3/4})$, that is, $\varrho_{-S}=S^2+\chi_1+O_\omega(S^{3/4})=S^2+O_\omega(S^{3/4})$.

For \eqref{sp-outer-airy-saddle}, the pathwise bound just proved and the finiteness of $\chi_1$ imply that $S^{-3/4}(\varrho_{-S}-S^2-\chi_1)$ is bounded eventually on each sample path. The root is continuous in $S$, so its eventual bounds can be tested on rational $S$ and then localized by measurable events at any fixed confidence. This gives the asserted $O_{\PP}(S^{3/4})$ estimate.
\end{proof}

\paragraph{The half-precisions at finite $N$.}
The critical sections use the following deterministic conditions on the half-precisions. Recall from \eqref{eq:model-precision-form} that the Gibbs measure is $\pi\propto\exp(-\sum_ir_ix_i^2)\nu_N$, where $r_i=p_i/2$.

\begin{definition}[Critical spectral conditions]\label{def:spec-critical-conditions}
Let $0<c_0\le C_0$ and $\delta>0$. A sequence $0<r_1\le r_2\le\cdots\le r_N$ satisfies the critical spectral conditions with constants $(c_0,C_0,\delta)$ if
\begin{equation}\label{cg-weyl-hypotheses}
\sum_{i=1}^N\frac1{2r_i}=N,\qquad
c_0\Big(\frac iN\Big)^{2/3}\le r_i\le C_0\Big(\frac iN\Big)^{2/3}\quad(1\le i\le N),\qquad
r_2-r_1\ge\frac{\delta}{N^{2/3}} .
\end{equation}
\end{definition}

For $M>0$, $N>(2M)^3$, and $|\sigma|\le M$, let $c_{N,\sigma}=1+\sigma N^{-1/3}\in[1/2,3/2]$. Let $z_{N,\sigma}$ be the Lagrange multiplier of $c_{N,\sigma}W_N$, let $d_{N,\sigma}=z_{N,\sigma}-c_{N,\sigma}\lambda_1$ be the smallest precision, and let
\[
r_{i,N,\sigma}=\frac{z_{N,\sigma}-c_{N,\sigma}\lambda_i}2,\qquad
\varrho_{N,\sigma}=\frac{N^{2/3}d_{N,\sigma}}{c_{N,\sigma}} .
\]
Then $r_{1,N,\sigma}=d_{N,\sigma}/2$ and $N^{2/3}r_{i,N,\sigma}=c_{N,\sigma}(\varrho_{N,\sigma}+\Delta_{i,N})/2$, where $\Delta_{1,N}=0$. The condition $N>(2M)^3$ ensures $c_{N,\sigma}>0$. Without such a condition the analysis below fails at small $N$: if $c_{N,\sigma}<0$, then $c_{N,\sigma}\lambda_1$ is the smallest of the numbers $c_{N,\sigma}\lambda_i$, and the half-precisions are no longer ordered as above.

\begin{lemma}[{Half-precisions in the critical window (cf.\ \cite[Proposition~4.1, (4.2)]{DuHuang2026})}]\label{cg-canonical-weyl}
Fix $M>0$, and let $N>(2M)^3$.
\begin{enumerate}
\item For $|\sigma|\le M$, the root $\varrho_{N,\sigma}$ is the unique positive solution of $\mathscr S_N(\varrho_{N,\sigma})=\sigma$, where
\begin{equation}\label{eq:spec-finite-root}
\mathscr S_N(x)=\Xi_N+\frac1x+\sum_{i=2}^N\Big(\frac1{x+\Delta_{i,N}}-\frac1{\Delta_{i,N}}\Big),
\end{equation}
and $\Xi_N$ is as in \Cref{sp-raw-gap-resolvent}. The map $\sigma\mapsto\varrho_{N,\sigma}$ is strictly decreasing.
\item For every $\eta\in(0,1)$, there exist $0<c_0\le C_0$ and $\delta>0$, depending only on $\eta$ and $M$, and events $\mathcal A_N$ with $\liminf_N\PP(\mathcal A_N)\ge1-\eta$, on which, for every $\sigma\in[-M,M]$ simultaneously, the sequence $(r_{i,N,\sigma})_{i=1}^N$ satisfies the critical spectral conditions \eqref{cg-weyl-hypotheses} with constants $(c_0,C_0,\delta)$.
\item Let $\sigma_1,\dots,\sigma_m\in[-M,M]$. Let $\mathbf v_{N,\sigma}=((N^{2/3}r_{i,N,\sigma})^{-1})_{i\ge1}$, padded with zeros for $i>N$, and $\mathbf v_\sigma=((R_i^\sigma)^{-1})_{i\ge1}$, with $R^\sigma_i$ as in \eqref{eq:spec-limiting-half-precisions}, where $\varrho_\sigma$ solves
\begin{equation}\label{cg-airy-root}
\Xi+\frac1x-\sum_{i\ge2}\frac{x\,\Delta_i^{-2}}{1+x\Delta_i^{-1}}=\sigma .
\end{equation}
Then, jointly in distribution,
\[
\big(\Xi_N,\mathbf b_N,(\varrho_{N,\sigma_j})_{j\le m},(\mathbf v_{N,\sigma_j})_{j\le m}\big)\Longrightarrow\big(\Xi,(\Delta_i^{-1})_{i\ge2},(\varrho_{\sigma_j})_{j\le m},(\mathbf v_{\sigma_j})_{j\le m}\big)
\]
in $\R\times\ell^2\times\R^m\times(\ell^2)^m$, with $\mathbf b_N$ as in \Cref{sp-raw-gap-resolvent}. All limits are functions of the same GOE Airy point process.
\end{enumerate}
\end{lemma}
\usedin{The \hyperref[sec:inequalities]{functional inequalities}, \hyperref[sec:density]{density estimates}, \hyperref[sec:crit-process]{critical process}, \hyperref[sec:crit-profile]{critical profile}.}

The left side of \eqref{cg-airy-root} is $\mathscr S(x)$, since $(x+\Delta_i)^{-1}-\Delta_i^{-1}=-x\Delta_i^{-2}/(1+x\Delta_i^{-1})$; thus $\varrho_\sigma$ is the root defined before \Cref{sp-airy-counts}. Similarly, $\mathscr S_N$ is $\mathscr S$ with the GOE Airy point process replaced by the scaled eigenvalues.

\begin{proof}
We write $c=c_{N,\sigma}$ and $\varrho_N=\varrho_{N,\sigma}$ when $\sigma$ is fixed. The proof has three steps: the finite equation, convergence through a deterministic continuous map, and the bounds at fixed confidence.

\paragraph{Step 1: the finite equation.}
We have $z_{N,\sigma}-c\lambda_i=cN^{-2/3}(\varrho_N+\Delta_{i,N})$, and the equation \eqref{sp-canonical-definition} reads $\sum_{i=1}^N(\varrho_N+\Delta_{i,N})^{-1}=cN^{1/3}=N^{1/3}+\sigma$. Subtracting $\sum_{i\ge2}\Delta_{i,N}^{-1}=\Xi_N+N^{1/3}$, which is finite because the eigenvalues are almost surely distinct, we obtain $\mathscr S_N(\varrho_N)=\sigma$. The function $\mathscr S_N$ is continuous and strictly decreasing on $(0,\infty)$, with limit $+\infty$ at $0$ and limit $\Xi_N-\sum_{i\ge2}\Delta_{i,N}^{-1}=-N^{1/3}$ at $\infty$. Since $\sigma\ge-M>-N^{1/3}$, the level $\sigma$ is attained exactly once, and the root is decreasing in $\sigma$. The condition $z_{N,\sigma}>c\lambda_1$ of \Cref{def:model-multiplier} is equivalent to $\varrho_N>0$.

\paragraph{Step 2: convergence.}
For $\xi\in\R$, a sequence $u=(u_i)_{i\ge2}\in\ell^2$ with $u_i\ge0$, and $x>0$, let
\[
\Theta(\xi,u;x)=\xi+\frac1x-\sum_{i\ge2}\frac{xu_i^2}{1+xu_i},
\]
so that $\mathscr S_N(x)=\Theta(\Xi_N,\mathbf b_N;x)$ and $\mathscr S(x)=\Theta(\Xi,(\Delta_i^{-1})_{i\ge2};x)$. For $0<x\le L$ and $u_i,w_i\ge0$, the derivative of $v\mapsto xv^2/(1+xv)$ is $xv(2+xv)/(1+xv)^2\le2xv$. Integrating this bound between $w_i$ and $u_i$, we obtain
\[
\Big|\frac{xu_i^2}{1+xu_i}-\frac{xw_i^2}{1+xw_i}\Big|\le2L(u_i+w_i)|u_i-w_i| .
\]
Summing and using the Cauchy--Schwarz inequality, we obtain
\[
\sup_{0<x\le L}|\Theta(\xi,u;x)-\Theta(\xi',w;x)|\le|\xi-\xi'|+2L\big(\|u\|_2+\|w\|_2\big)\|u-w\|_2 .
\]
By \Cref{sp-raw-gap-resolvent} and the Skorokhod representation theorem \cite[Theorem~6.7]{Billingsley1999}, we may assume that $(\Xi_N,\mathbf b_N)\to(\Xi,(\Delta_i^{-1})_{i\ge2})$ almost surely in $\R\times\ell^2$, where the limit is built from a GOE Airy point process. Then $\mathscr S_N\to\mathscr S$ uniformly on compact subsets of $(0,\infty)$, almost surely. Let $x_-=\varrho_M/2$ and $x_+=2\varrho_{-M}$, so that $\mathscr S(x_-)>M$ and $\mathscr S(x_+)<-M$. For $N$ large, we have $\mathscr S_N(x_-)>M$ and $\mathscr S_N(x_+)<-M$, and by monotonicity all roots $\varrho_{N,\sigma}$, $|\sigma|\le M$, lie in $(x_-,x_+)$. For $\varepsilon\in(0,x_-/2)$, the quantity
\[
\gamma_\varepsilon=\min_{|\sigma|\le M}\min\big(\mathscr S(\varrho_\sigma-\varepsilon)-\sigma,\ \sigma-\mathscr S(\varrho_\sigma+\varepsilon)\big)
\]
is positive, by continuity and compactness. Once $\sup_{[x_-/2,2x_+]}|\mathscr S_N-\mathscr S|<\gamma_\varepsilon$, we have $|\varrho_{N,\sigma}-\varrho_\sigma|<\varepsilon$ for all $|\sigma|\le M$, by monotonicity. We conclude that $\varrho_{N,\sigma}\to\varrho_\sigma$ almost surely, uniformly for $|\sigma|\le M$. Finally,
\[
\big(N^{2/3}r_{1,N,\sigma}\big)^{-1}=\frac2{c\,\varrho_{N,\sigma}},\qquad
\big(N^{2/3}r_{i,N,\sigma}\big)^{-1}=\frac2c\,\frac{\Delta_{i,N}^{-1}}{1+\varrho_{N,\sigma}\Delta_{i,N}^{-1}}\quad(i\ge2).
\]
The map $v\mapsto v/(1+xv)$ is $1$-Lipschitz on $[0,\infty)$, and $|v/(1+xv)-v/(1+x'v)|\le v^2|x-x'|$. These two bounds show that the map $(x,u)\mapsto(u_i/(1+xu_i))_{i\ge2}$ from $(0,\infty)\times\ell^2_+$ to $\ell^2$ is continuous, with modulus bounded by $\|u-w\|_2+\|u\|_4^2|x-x'|$. Since $c_{N,\sigma}\to1$, we conclude that $\mathbf v_{N,\sigma}\to\mathbf v_\sigma$ in $\ell^2$ almost surely, for each $\sigma$. This proves the third part.

\paragraph{Step 3: bounds at fixed confidence.}
Fix $\eta\in(0,1)$. By \Cref{sp-fixed-confidence-geometry} with confidence $\eta/2$, there exist $0<c_1\le C_1$ and events of limiting probability at least $1-\eta/2$ on which
\begin{equation}\label{cg-all-index-gaps}
c_1(i-1)^{2/3}\le\Delta_{i,N}\le C_1(i-1)^{2/3}\qquad(2\le i\le N).
\end{equation}
These events and constants do not depend on $\sigma$. By Step 2, $(\varrho_{N,M},\varrho_{N,-M})\Rightarrow(\varrho_M,\varrho_{-M})$, and the limit is almost surely in $(0,\infty)^2$. Let $0<\varrho_{\min}<\varrho_{\max}$ be such that $\PP(\varrho_M\le\varrho_{\min})+\PP(\varrho_{-M}\ge\varrho_{\max})\le\eta/2$. By the portmanteau theorem, $\limsup_N\PP(\varrho_{N,M}\le\varrho_{\min}\text{ or }\varrho_{N,-M}\ge\varrho_{\max})\le\eta/2$. Let $\mathcal A_N$ be the intersection of the complement of this event with the events above. On $\mathcal A_N$, by the monotonicity in Step 1, $\varrho_{\min}\le\varrho_{N,\sigma}\le\varrho_{\max}$ for all $|\sigma|\le M$, and since $1/2\le c_{N,\sigma}\le3/2$,
\[
\begin{gathered}
\frac{\varrho_{\min}}4\le N^{2/3}r_{1,N,\sigma}\le\frac{3\varrho_{\max}}4,\\
\frac{\varrho_{\min}+c_1(i-1)^{2/3}}4\le N^{2/3}r_{i,N,\sigma}\le\frac{3(\varrho_{\max}+C_1(i-1)^{2/3})}4\quad(i\ge2).
\end{gathered}
\]
Using $2^{-2/3}i^{2/3}\le(i-1)^{2/3}\le i^{2/3}$ for $i\ge2$, we deduce from these bounds that $c_0(i/N)^{2/3}\le r_{i,N,\sigma}\le C_0(i/N)^{2/3}$ for all $i$, with $c_0=\min(\varrho_{\min},c_1)/8$ and $C_0=3(\varrho_{\max}+C_1)/4$. For the first gap, $N^{2/3}(r_{2,N,\sigma}-r_{1,N,\sigma})=c_{N,\sigma}\Delta_{2,N}/2\ge c_1/4$, which allows $\delta=c_1/4$. The half-precisions are nondecreasing in $i$ because the eigenvalues are, and $\sum_i(2r_{i,N,\sigma})^{-1}=N$ holds by the definition of the Lagrange multiplier. This proves the second part. All constants are chosen before $N\to\infty$, and they do not depend on $\sigma\in[-M,M]$.
\end{proof}

At $\sigma=0$, the convergence in distribution of $\mathbf v_{N,0}$ is equivalent to \cite[Proposition~4.1, (4.2)]{DuHuang2026}, whose coefficients $(N^{2/3}p_i)^{-1}$ are half of ours. There it is used to describe the Gibbs measure at the critical temperature as a Gaussian sequence conditioned on a renormalized radial constraint. The extension to bounded $\sigma$ and the uniform bounds of the second part are the deterministic arguments above.

%% file: sections/05-conditioning.tex
\chapter{Gaussian laws conditioned on a sphere}\label{sec:conditioning}
\label{sec-common-hot-tools}%

This section and the next collect deterministic estimates for a centered Gaussian vector with independent coordinates, conditioned on the event that its squared norm equals its expectation.
We show in \cref{prop:cond-bingham} that the Gibbs measures $\pi_A$ of \cref{sec:model} are laws of this kind, and so are the Bingham comparison laws $\mu_t$ of \cref{sec:heat}.
The main results are a quantitative local limit theorem for weighted sums of centered squares of Gaussian variables (\cref{gp-local-limit}); a formula for the density of a set of coordinates under the conditioned law, relative to independent Gaussian variables, together with a comparison when these coordinates carry a small fraction of the variance (\cref{gp-head-density,gp-growing-head}); moment bounds (\cref{gp-moments}); an exact formula for quadratic exponential moments (\cref{gp-real-tilt}); and moment bounds for quadratic statistics (\cref{gp-quadratic-lp,gp-quadratic-variance}).
We treat finite and countably infinite variance sequences together.
The countable case is needed in the critical window, where the limiting Gibbs law is a countable Gaussian sequence conditioned on a renormalized radial constraint.
We construct this law in \cref{lem:cond-consistent}, identify its finite-coordinate marginals in \cref{gp-head-density}, and prove in \cref{prop:cond-continuity} that it depends continuously on the variance sequence, with moment bounds that hold uniformly along a converging sequence of finite approximations; \cref{sec:crit-process} specializes these results to the critical variances.

The proofs use only the notation of \cref{sec:model,sec:spectral}.
The results are used in \cref{sec:likelihood}, in the comparison and moment bounds of \cref{sec:comparison,sec:process,sec:density}, in \cref{part:hot}, and in \cref{sec:crit-process}.
All statements are deterministic.
A constant is called universal if it does not depend on the number of coordinates, on the size of the smallest variance, or on any other feature of the variance sequence.

\section{Notation}\label{sec:cond-notation}

A \emph{variance sequence} is a family $v=(v_i)_{i\in I}$ of positive real numbers, indexed by a nonempty finite or countably infinite set $I$, such that $\sum_{i\in I}v_i^2<\infty$.
We call $v$ finite or countable according to whether $I$ is finite or countably infinite.
Let $g=(g_i)_{i\in I}$ be independent standard Gaussian random variables, and define
\begin{equation}\label{gp-standardization}
T_v=\sum_{i\in I}v_i(g_i^2-1),\qquad
S_v=\Big(2\sum_{i\in I}v_i^2\Big)^{1/2},\qquad
\hat v_i=\frac{v_i}{S_v},\qquad
\eta_v=\max_{i\in I}\hat v_i .
\end{equation}
For countable $I$, the summands of $T_v$ are independent and centered, with variances $2v_i^2$ whose sum is finite.
The series converges in $L^2$ to a limit that does not depend on the order of summation.
For any enumeration of $I$, its partial sums form a martingale bounded in $L^2$, which converges almost surely by the martingale convergence theorem.
We have $\Var T_v=S_v^2$ and $\sum_i\hat v_i^2=1/2$, so that $\eta_v\le2^{-1/2}$; the maximum in \eqref{gp-standardization} is attained because $\hat v_i\to0$ along any enumeration of a countable $I$.
The quantity $\eta_v$ is small exactly when no single coordinate carries a macroscopic part of the variance of $T_v$.
For instance, if $v_i=1$ for $1\le i\le n$, then $S_v=(2n)^{1/2}$ and $\eta_v=(2n)^{-1/2}$.

When $T_v$ has a continuous density, we denote it by $p_v$, and write $f_v(x)=S_vp_v(S_vx)$ for the density of $T_v/S_v$.
We write $\hat f_v(t)=\E e^{\mathrm itT_v/S_v}$ for the characteristic function of $T_v/S_v$.
The standard Gaussian density and distribution function are $\phi$ and $\Phi$, and $G$ denotes a standard Gaussian random variable.

For $A\subset I$, we write $v|_A$ for the restriction of $v$ to $A$, and $T_{v,A}=\sum_{i\in A}v_i(g_i^2-1)$ and $p_{v,A}$ for the corresponding sum and its density.
We let $\gamma_A$ be the standard Gaussian law on $\R^A$, the product of standard Gaussian laws on the coordinates, and, for finite $A$, $\phi_A(z)=\prod_{i\in A}\phi(z_i)$ its density.
For $z\in\R^A$ we set
\begin{equation}\label{gp-head-quantities}
U_A(z)=\sum_{i\in A}v_i(z_i^2-1),\qquad
h_A=\frac{\sum_{i\in A}v_i^2}{\sum_{i\in I}v_i^2},\qquad
S_{v|_{I\setminus A}}=S_v(1-h_A)^{1/2}.
\end{equation}
For infinite $A$, the series $U_A(z)$ is defined for $\gamma_A$-almost every $z$, as the almost sure and $L^2(\gamma_A)$ limit of its partial sums.
Note that $T_{v,A}=U_A(g_A)$, where $g_A=(g_i)_{i\in A}$, and $h_A$ is the fraction of the variance of $T_v$ contributed by the coordinates in $A$.

Under the conditioned laws defined below, the random point is denoted by $Y=(Y_i)_{i\in I}$, and its standardized coordinates are $Z_i=Y_i/\sqrt{v_i}$.
For a probability measure $\mu$ and a coordinate set $A$, we write $\mu^{Z_A}$ for the law of $Z_A=(Z_i)_{i\in A}$ under $\mu$.
For $r>0$, let $\mathcal S_r=\{y\in\R^I:|y|^2=r\}$ when $I$ is finite, with $(|I|-1)$-dimensional surface measure $\mathcal H^{|I|-1}$; in particular $\mathcal S_N=S_N$ when $I=\{1,\dots,N\}$.

\section{Densities of weighted sums of centered squares}\label{sec:cond-densities}

The following lemma is the basis of all density estimates in this section.

\begin{lemma}[A differential equation for the characteristic function]\label{gp-scalar-ode}
Let $v$ be a variance sequence.
The characteristic function $\hat f_v$ is continuously differentiable and satisfies
\begin{equation}\label{gp-scalar-ode-equation}
\hat f_v'(t)=\omega_v(t)\hat f_v(t),\qquad
\omega_v(t)=-2t\sum_{i\in I}\frac{\hat v_i^2}{1-2\mathrm it\hat v_i},\qquad
\hat f_v(0)=1,
\end{equation}
where the series defining $\omega_v$ converges uniformly on bounded intervals.
Further,
\begin{equation}\label{gp-fourier-envelope}
|\hat f_v(t)|=\prod_{i\in I}\big(1+4t^2\hat v_i^2\big)^{-1/4}
\le\big(1+4\eta_v^2t^2\big)^{-1/(8\eta_v^2)},
\end{equation}
and, if $|t|\eta_v\le1/4$, then
\begin{equation}\label{gp-fourier-central-error}
\big|\hat f_v(t)-e^{-t^2/2}\big|\le\eta_v|t|^3e^{-2t^2/5}.
\end{equation}
\end{lemma}

\begin{proof}
We begin with one coordinate.
For $b>0$, let $k_b(t)=\E e^{\mathrm itb(G^2-1)}$.
We may differentiate under the expectation, since $\E G^2<\infty$.
Applying Gaussian integration by parts, $\E[G\psi(G)]=\E[\psi'(G)]$, to $\psi(x)=xe^{\mathrm itbx^2}$, we find that
\[
\E\big[G^2e^{\mathrm itbG^2}\big]=\E\big[e^{\mathrm itbG^2}\big]+2\mathrm itb\,\E\big[G^2e^{\mathrm itbG^2}\big],
\quad\text{that is,}\quad
(1-2\mathrm itb)\,\E\big[G^2e^{\mathrm itbG^2}\big]=\E\big[e^{\mathrm itbG^2}\big].
\]
Inserting this into $k_b'(t)=\mathrm ib\,e^{-\mathrm itb}\big(\E[G^2e^{\mathrm itbG^2}]-\E[e^{\mathrm itbG^2}]\big)$, we obtain
\[
k_b'(t)=-\frac{2tb^2}{1-2\mathrm itb}\,k_b(t).
\]
Taking the real part of $2\overline{k_b}k_b'$, we find that $|k_b|^2$ solves the real equation
\[
\frac{\dd}{\dd t}|k_b(t)|^2=-\frac{4tb^2}{1+4t^2b^2}|k_b(t)|^2,
\]
and solving this equation with $|k_b(0)|=1$ gives $|k_b(t)|=(1+4t^2b^2)^{-1/4}$.
For finite $I$, the variable $T_v/S_v$ is the sum of the independent variables $\hat v_i(g_i^2-1)$, and $\hat f_v=\prod_ik_{\hat v_i}$.
Differentiating this finite product yields \eqref{gp-scalar-ode-equation} and the identity in \eqref{gp-fourier-envelope}.

Let $I$ be countable, fix an enumeration of $I$, and let $X_n$ be the $n$-th partial sum of the series $X=T_v/S_v$.
The characteristic functions $\hat f_n$ of $X_n$ converge to $\hat f_v$ uniformly on bounded intervals, because $X_n\to X$ in $L^2$.
Their derivatives $\hat f_n'(t)=\mathrm i\E[X_ne^{\mathrm itX_n}]$ also converge uniformly for $|t|\le T$, since
\[
\begin{split}
\big|\E[X_ne^{\mathrm itX_n}]-\E[Xe^{\mathrm itX}]\big|
&\le\E|X_n-X|+\E\big[|X|\,|e^{\mathrm itX_n}-e^{\mathrm itX}|\big]\\
&\le\|X_n-X\|_2+T\|X\|_2\|X_n-X\|_2 .
\end{split}
\]
The summands of $\omega_v$ have modulus at most $2T\hat v_i^2$ for $|t|\le T$, and the coefficients of the finite equations converge to $\omega_v$ uniformly for $|t|\le T$.
Passing to the limit in the finite equations, we find \eqref{gp-scalar-ode-equation}; the finite products of moduli converge to the infinite product in \eqref{gp-fourier-envelope}.

For the inequality in \eqref{gp-fourier-envelope}, we use that $a\mapsto a^{-1}\log(1+ax)$ is nonincreasing on $a>0$ for every $x\ge0$, since its derivative has the sign of $ax/(1+ax)-\log(1+ax)\le0$.
Using $\hat v_i^2\le\eta_v^2$, we find
\[
\sum_{i\in I}\log\big(1+4t^2\hat v_i^2\big)
\ge\sum_{i\in I}\frac{\hat v_i^2}{\eta_v^2}\log\big(1+4\eta_v^2t^2\big)
=\frac{1}{2\eta_v^2}\log\big(1+4\eta_v^2t^2\big),
\]
which is the inequality in \eqref{gp-fourier-envelope}.
Next, using $\log(1+x)\ge x/(1+x)$, we have
\[
|\hat f_v(t)|\le\exp\Big\{-\sum_{i\in I}\frac{t^2\hat v_i^2}{1+4t^2\hat v_i^2}\Big\}
\le\exp\Big\{-\frac{t^2}{2(1+4\eta_v^2t^2)}\Big\}
\le e^{-2t^2/5},\qquad |t|\eta_v\le1/4 .
\]
Since $\sum_i\hat v_i^2=1/2$, we have
\[
|\omega_v(t)+t|=\Big|2t\sum_{i\in I}\hat v_i^2\,\frac{2\mathrm it\hat v_i}{1-2\mathrm it\hat v_i}\Big|
\le4t^2\sum_{i\in I}\hat v_i^3\le2\eta_vt^2 .
\]
By variation of constants in \eqref{gp-scalar-ode-equation}, we have, for $t\ge0$,
\[
\hat f_v(t)-e^{-t^2/2}=\int_0^te^{-(t^2-s^2)/2}\big(\omega_v(s)+s\big)\hat f_v(s)\dd s .
\]
For $0\le s\le t\le(4\eta_v)^{-1}$, the integrand has modulus at most $2\eta_vs^2e^{-t^2/2+s^2/2-2s^2/5}\le2\eta_vs^2e^{-2t^2/5}$.
Integrating in $s$ gives \eqref{gp-fourier-central-error} for $t\ge0$.
Negative $t$ follow by complex conjugation.
\end{proof}

\begin{lemma}[Bounded densities from three coordinates]\label{lem:cond-three}
Let $v$ be a variance sequence such that $I$ has at least three elements.
\begin{enumerate}
\item The variable $T_v$ has a bounded continuous density $p_v$.
For any three distinct indices $j_1,j_2,j_3\in I$,
\begin{equation}\label{eq:cond-three-sup}
\|p_v\|_\infty\le\frac{c_3}{\min\{v_{j_1},v_{j_2},v_{j_3}\}},\qquad
c_3=\frac1{4\pi}\int_{\R}(1+s^2)^{-3/4}\dd s .
\end{equation}
\item We have $p_v(t)>0$ for every $t>-\sum_iv_i$, where the sum may be infinite.
If $\sum_iv_i<\infty$, then $p_v(t)=0$ for $t\le-\sum_iv_i$.
\item If $A\subset I$ and $I\setminus A$ has at least three elements, then
\begin{equation}\label{eq:cond-convolution}
p_v(t)=\E\,p_{v,I\setminus A}\big(t-T_{v,A}\big)\qquad\text{for every }t\in\R .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
By \eqref{gp-fourier-envelope} with $t=uS_v$, we have $|\E e^{\mathrm iuT_v}|=\prod_i(1+4u^2v_i^2)^{-1/4}$.
Every factor is at most one.
Keeping only the three factors with indices $j_1,j_2,j_3$, we have $|\E e^{\mathrm iuT_v}|\le(1+4u^2m^2)^{-3/4}$, where $m=\min\{v_{j_1},v_{j_2},v_{j_3}\}$.
This bound is integrable in $u$, and Fourier inversion yields a bounded continuous density $p_v$ with $\|p_v\|_\infty\le(2\pi)^{-1}\int(1+4u^2m^2)^{-3/4}\dd u=c_3/m$, which proves the first part.

For the third part, $T_v=T_{v,A}+T_{v,I\setminus A}$ with independent summands.
By Fubini's theorem, the right side of \eqref{eq:cond-convolution} is a density of $T_v$, and it is continuous in $t$ by dominated convergence, since $p_{v,I\setminus A}$ is bounded and continuous.
Two continuous densities of the same law agree everywhere, and \eqref{eq:cond-convolution} follows.

For the second part, if $\sum_iv_i<\infty$, then $T_v\ge-\sum_iv_i$ and $p_v$ vanishes on $(-\infty,-\sum_iv_i)$, and by continuity also at $-\sum_iv_i$.
Now let $t>-\sum_iv_i$, and choose a finite set $B\subset I$ with at least three elements and $\sum_{i\in B}v_i>-t$.
By \cite[Lemma~2.2]{DuHuang2026}, the variable $\sum_{i\in B}v_ig_i^2$ has a continuous density that is positive on $(0,\infty)$.
Equivalently, $p_{v,B}$ is positive on $(-\sum_{i\in B}v_i,\infty)$.
By \eqref{eq:cond-convolution} with $A=I\setminus B$, we have
\[
p_v(t)=\E\,p_{v,B}\big(t-T_{v,I\setminus B}\big)
\ge\E\big[p_{v,B}\big(t-T_{v,I\setminus B}\big)\ind\{T_{v,I\setminus B}\le0\}\big]>0 .
\]
In the last step, we used that $t-T_{v,I\setminus B}\ge t>-\sum_{i\in B}v_i$ on the event $\{T_{v,I\setminus B}\le0\}$, and that this event has positive probability because $T_{v,I\setminus B}$ has mean zero (it is identically zero if $B=I$).
\end{proof}

\begin{theorem}[A quantitative local limit theorem]\label{gp-local-limit}
For each integer $j\ge0$, there exist universal constants $\eta_j>0$ and $C_j<\infty$ with the following property.
If $v$ is a variance sequence with $\eta_v\le\eta_j$, then $f_v$ has $j$ continuous derivatives and
\begin{equation}\label{gp-local-limit-bound}
\sup_{x\in\R}\big|f_v^{(j)}(x)-\phi^{(j)}(x)\big|\le C_j\eta_v .
\end{equation}
Further, there exist universal constants $\eta_{\mathrm{loc}},c_0>0$ and $C<\infty$ such that $\eta_v\le\eta_{\mathrm{loc}}$ implies
\begin{equation}\label{gp-local-limit-consequences}
f_v(0)\ge c_0,\qquad \|f_v\|_\infty+\|f_v''\|_\infty\le C,\qquad
|f_v'(0)|\le C\eta_v,\qquad \int_{\R}t^2|\hat f_v(t)|\dd t\le C .
\end{equation}
\end{theorem}

The constants do not depend on the number of coordinates, the smallest variance, or the relative sizes of the variances, and the theorem applies to finite and countable sequences alike.
Note that $\eta_v\le\eta_j$ forces $I$ to have at least $(2\eta_j^2)^{-1}$ elements.

\begin{proof}
Fix $j\ge0$ and let $\eta_j^2\le a_j$, where $a_j=1/(8(j+4))$.
The function $a\mapsto(1+4at^2)^{-1/(8a)}$ is nondecreasing on $a>0$, by the monotonicity used in the proof of \cref{gp-scalar-ode}.
Then \eqref{gp-fourier-envelope} implies that, for $\eta_v\le\eta_j$,
\[
|\hat f_v(t)|\le(1+4a_jt^2)^{-1/(8a_j)}=(1+4a_jt^2)^{-(j+4)},
\]
and $|t|^j|\hat f_v(t)|$ is integrable.
By Fourier inversion, $f_v$ exists, is $j$ times continuously differentiable, and
\[
f_v^{(j)}(x)-\phi^{(j)}(x)=\frac1{2\pi}\int_{\R}(-\mathrm it)^je^{-\mathrm itx}\big(\hat f_v(t)-e^{-t^2/2}\big)\dd t .
\]
We bound the integral of $|t|^j|\hat f_v(t)-e^{-t^2/2}|$ over two regions.
On $|t|\le(4\eta_v)^{-1}$, \eqref{gp-fourier-central-error} bounds it by $\eta_v\int|t|^{j+3}e^{-2t^2/5}\dd t=C_j\eta_v$.
On $|t|>(4\eta_v)^{-1}$, we set $u=2\eta_v|t|\ge1/2$ and split the exponent in \eqref{gp-fourier-envelope} into two equal halves:
\[
|\hat f_v(t)|\le(1+u^2)^{-1/(16\eta_v^2)}(1+u^2)^{-1/(16\eta_v^2)}
\le e^{-\log(5/4)/(16\eta_v^2)}(1+u^2)^{-(j+4)/2},
\]
where we used $u^2\ge1/4$ in the first factor and $1/(16\eta_v^2)\ge(j+4)/2$ in the second.
Changing variables, we find
\[
\int_{|t|>(4\eta_v)^{-1}}|t|^j|\hat f_v(t)|\dd t
\le e^{-\log(5/4)/(16\eta_v^2)}(2\eta_v)^{-j-1}\int_{\R}|u|^j(1+u^2)^{-(j+4)/2}\dd u
\le C_j\eta_v,
\]
since $x^{-j-2}e^{-\log(5/4)/(16x^2)}$ is bounded on $x>0$.
The Gaussian tail $\int_{|t|>(4\eta_v)^{-1}}|t|^je^{-t^2/2}\dd t$ is also at most $C_j\eta_v$.
This proves \eqref{gp-local-limit-bound}, and also $\int|t|^j|\hat f_v(t)-e^{-t^2/2}|\dd t\le C_j\eta_v$.

For \eqref{gp-local-limit-consequences}, let $\eta_{\mathrm{loc}}\le\min\{\eta_0,\eta_1,\eta_2\}$ be so small that $C_0\eta_{\mathrm{loc}}\le\phi(0)/2$.
Using \eqref{gp-local-limit-bound} with $j=0,1,2$ and $\phi'(0)=0$, we have $f_v(0)\ge\phi(0)/2$, the bounds on $\|f_v\|_\infty$ and $\|f_v''\|_\infty$, and $|f_v'(0)|\le C_1\eta_v$.
Finally, $\int t^2|\hat f_v|\le\int t^2e^{-t^2/2}\dd t+C_2\eta_v\le C$ by the last bound of the previous paragraph.
\end{proof}

\section{Conditioning on the sphere: finite sequences}\label{sec:cond-finite}

\begin{definition}[Gaussian law conditioned on a sphere]\label{def:cond-finite}
Let $v$ be a finite variance sequence and $R^2=\sum_{i\in I}v_i$.
The \emph{Gaussian law $\mu_v$ conditioned on the sphere} is the probability measure on $\mathcal S_{R^2}$ given by
\begin{equation}\label{gp-pin-definition}
\mu_v(\dd y)=\frac1{\mathcal Z_v}\exp\Big\{-\frac12\sum_{i\in I}\frac{y_i^2}{v_i}\Big\}\,\mathcal H^{|I|-1}(\dd y),
\qquad y\in\mathcal S_{R^2},
\end{equation}
where $\mathcal Z_v$ is the normalizing constant.
\end{definition}

This is a Bingham distribution \cite{Bingham1974}: a probability measure on a sphere whose density with respect to surface measure is the exponential of a quadratic form.
The next lemma justifies the name: $\mu_v$ is the law of $Y=(\sqrt{v_i}\,g_i)_{i\in I}$ conditioned on $|Y|^2=R^2$, that is, on $T_v=0$.
This description is classical; see \cite[Abstract]{KumeWood2005} for its use in the computation of Bingham normalizing constants, \cite[Section~1.2, (1.7)--(1.8)]{DuHuang2026} for the case of the spherical Sherrington--Kirkpatrick model at the critical temperature, and \cite[Proposition~2.7]{AruKorzhenkova2024} for a lattice spherical model.

\begin{lemma}[Radial densities]\label{lem:cond-radial}
Let $v$ be a finite variance sequence, $n=|I|$, $R^2=\sum_iv_i$, and $Y=(\sqrt{v_i}\,g_i)_{i\in I}$, with density $\gamma_v(y)=\prod_i(2\pi v_i)^{-1/2}e^{-y_i^2/(2v_i)}$.
For a bounded nonnegative measurable function $F$, or a continuous real-valued function $F$, on $\R^I$, and for $t>-R^2$, let
\begin{equation}\label{eq:cond-weighted-density}
p_v[F](t)=\frac{1}{2(R^2+t)^{1/2}}\int_{\mathcal S_{R^2+t}}F(y)\gamma_v(y)\,\mathcal H^{n-1}(\dd y).
\end{equation}
\begin{enumerate}
\item For bounded nonnegative measurable $F$ on $\R^I$ and nonnegative measurable $K$ on $\R$, we have $\E[F(Y)K(T_v)]=\int_{-R^2}^\infty K(t)\,p_v[F](t)\dd t$.
\item If $F$ is continuous, then $p_v[F]$ is finite and continuous on $(-R^2,\infty)$.
In particular, $p_v[1]$ is a continuous and positive version of the density of $T_v$ on $(-R^2,\infty)$.
\item For every continuous $F$, we have $\mu_v(F)=p_v[F](0)/p_v[1](0)$.
For every bounded continuous $F$, we have $\E[F(Y)\,|\,|T_v|\le\eps]\to\mu_v(F)$ as $\eps\downarrow0$.
\end{enumerate}
\end{lemma}

\begin{proof}
In polar coordinates, $\int_{\R^n}H(y)\dd y=\int_0^\infty\int_{\mathcal S_{r^2}}H\,\dd\mathcal H^{n-1}\dd r$ for nonnegative measurable $H$.
Substituting $s=r^2$, we find that $\int_{\R^n}H(y)\dd y=\int_0^\infty(2\sqrt s)^{-1}\int_{\mathcal S_s}H\,\dd\mathcal H^{n-1}\dd s$.
With $H(y)=F(y)\gamma_v(y)K(|y|^2-R^2)$ and $t=s-R^2$, this is the first part, since $T_v=|Y|^2-R^2$.
For the second part, by scaling the sphere, we have
\[
\int_{\mathcal S_{R^2+t}}F\gamma_v\,\dd\mathcal H^{n-1}
=(R^2+t)^{(n-1)/2}\int_{\mathcal S_1}F\big((R^2+t)^{1/2}\theta\big)\gamma_v\big((R^2+t)^{1/2}\theta\big)\,\mathcal H^{n-1}(\dd\theta).
\]
The integrand is jointly continuous in $(t,\theta)$ and the unit sphere is compact, so the integral is continuous in $t>-R^2$.
Taking $F=1$ in the first part, we see that $p_v[1]$ is a density of $T_v$; it is positive because $\gamma_v>0$.

For the third part, recall from \eqref{gp-pin-definition} that the density of $\mu_v$ with respect to surface measure is proportional to $\gamma_v$ on $\mathcal S_{R^2}$, which is the identity $\mu_v(F)=p_v[F](0)/p_v[1](0)$.
Finally, for bounded continuous $F$, the second part implies that
\[
\E\big[F(Y)\,\big|\,|T_v|\le\eps\big]=\frac{\int_{-\eps}^\eps p_v[F](t)\dd t}{\int_{-\eps}^\eps p_v[1](t)\dd t}
\longrightarrow\frac{p_v[F](0)}{p_v[1](0)}=\mu_v(F),
\]
as $\eps\downarrow0$.
\end{proof}

For a nonnegative continuous $F$ that is unbounded on $\R^I$, bounded radial truncation justifies each later use of the coarea identity: on any compact interval $J\subset(-R^2,\infty)$, multiply $F$ by a continuous compactly supported function of $|y|^2$ that equals one on the radii $R^2+J$. The resulting test is bounded and agrees with $F$ on the relevant spheres. Thus the first part applies on $J$; increasing such intervals gives any nonnegative integral identity used below. The exact-level identity already applies directly to continuous polynomial and exponential tests.

For every finite variance sequence, we define $p_v(t)=p_v[1](t)$ for $t>-R^2$ and $p_v(t)=0$ for $t\le-R^2$; this is a density of $T_v$.
When $I$ has at least three elements, it agrees everywhere with the continuous density of \cref{lem:cond-three}, since both are densities of $T_v$ that are continuous on $(-R^2,\infty)$ and vanish on $(-\infty,-R^2]$.
When $I$ has one or two elements, $p_v$ is continuous only on $(-R^2,\infty)$: for one variance $v_1$, it equals $(2\pi v_1(t+v_1))^{-1/2}e^{-(t+v_1)/(2v_1)}$ for $t>-v_1$, which is unbounded near $-v_1$.
Taking $F=1$ in \eqref{eq:cond-weighted-density} at $t=0$ gives the normalization
\begin{equation}\label{eq:cond-normalization}
\int_{\mathcal S_{R^2}}\gamma_v\,\dd\mathcal H^{|I|-1}=2R\,p_v(0),\qquad
\frac{\dd\mu_v}{\dd\mathcal H^{|I|-1}}(y)=\frac{\gamma_v(y)}{2R\,p_v(0)},\quad y\in\mathcal S_{R^2}.
\end{equation}

\begin{proposition}[Bingham laws as conditioned Gaussian laws]\label{prop:cond-bingham}
Let $N\ge2$.
\begin{enumerate}
\item The uniform measure $\nu_N$ on $S_N$ is $\mu_v$ for $v=(1,\dots,1)\in\R^N$.
If $g$ is a standard Gaussian vector in $\R^N$, then $g/|g|$ is independent of $|g|$, and $\sqrt N\,g/|g|$ has law $\nu_N$.
\item Let $v$ be a variance sequence on $\{1,\dots,N\}$ with $\sum_iv_i=N$, let $z\in\R$, and let $b_i=z-v_i^{-1}$.
Then the probability measure on $S_N$ proportional to $\exp\{\frac12\sum_ib_ix_i^2\}\,\nu_N(\dd x)$ is $\mu_v$.
\item Let $A$ be a real symmetric $N\times N$ matrix with eigenvalues $\alpha_1\ge\dots\ge\alpha_N$, and let $z>\alpha_1$ be its Lagrange multiplier, the unique solution of $N^{-1}\sum_i(z-\alpha_i)^{-1}=1$.
In the eigencoordinates of $A$, the Gibbs measure $\pi_A\propto e^{x^\T Ax/2}\nu_N$ is $\mu_q$, where $q_i=(z-\alpha_i)^{-1}$.
\item For every variance sequence $v$ and $\lambda>0$, if $Y$ has law $\mu_v$, then $\lambda Y$ has law $\mu_{\lambda^2v}$.
Each $\mu_v$ is invariant under the reflections $y_i\mapsto-y_i$, $i\in I$.
\end{enumerate}
\end{proposition}

The last part also holds for countable $v$, with $\mu_v$ as in \cref{def:cond-countable} below; see the remark after that definition.

\begin{proof}
For the first part, we note that the density in \eqref{gp-pin-definition} with $v_i=1$ equals $e^{-N/2}$ on $S_N$, and $\mu_v$ is normalized surface measure, that is, $\nu_N$.
In polar coordinates $g=r\theta$, the density of $g$ is $(2\pi)^{-N/2}e^{-r^2/2}r^{N-1}$ times the surface measure $\mathcal H^{N-1}(\dd\theta)$ on the unit sphere.
This density is a product of a function of $r$ and a function of $\theta$.
It follows that $|g|$ and $g/|g|$ are independent, and that $g/|g|$ is uniformly distributed on the unit sphere.
For the second part, on $S_N$ we have $\frac12\sum_ib_ix_i^2=\frac{zN}2-\frac12\sum_ix_i^2/v_i$.
The first term is constant, and $\mu_v$ lives on $S_N$ because $\sum_iv_i=N$, so the two densities agree up to a constant factor.
We obtain the third part as the case $v_i=q_i$ and $b_i=\alpha_i$ of the second, since $\sum_iq_i=N$ by the definition of $z$.
The existence and uniqueness of $z$ follow since $z\mapsto N^{-1}\sum_i(z-\alpha_i)^{-1}$ decreases continuously from $+\infty$ to $0$ on $(\alpha_1,\infty)$; see \cref{sec:spectral}.
For the fourth part, the map $y\mapsto\lambda y$ carries $\mathcal S_{R^2}$ onto $\mathcal S_{\lambda^2R^2}$ and multiplies surface measure by a constant, and $\sum_i(\lambda y_i)^2/(\lambda^2v_i)=\sum_iy_i^2/v_i$.
The density in \eqref{gp-pin-definition} and the sphere are invariant under each reflection.
\end{proof}

The spherical constraint goes back to the spherical model of \cite[Abstract]{BerlinKac1952}, and its spin-glass version was introduced in \cite[Abstract]{KosterlitzThoulessJones1976}.
In the present normalization, the Lagrange multiplier $z$ is the unique critical point on $(\alpha_1,\infty)$ of
\[
\mathcal A_N(u)=\frac{Nu}2-\frac12\sum_i\log(u-\alpha_i),
\]
since $\mathcal A_N'(u)=\frac12[N-\sum_i(u-\alpha_i)^{-1}]$ is increasing and vanishes exactly at $u=z$.

\section{Countable sequences and coordinate marginals}\label{sec:cond-countable}

For countable $v$ there is no sphere of finite radius when $\sum_iv_i=\infty$, which is the case in the critical window.
We define the conditioned law through its finite-coordinate marginals, following \cite[Section~2.2]{DuHuang2026}, where this is done for sequences with the decay of the inverse Airy gaps; the arguments apply to every variance sequence.
For finite $A\subset I$ such that $I\setminus A$ has at least three elements, we define
\begin{equation}\label{eq:cond-marginal-density}
r_{v,A}(z)=\frac{p_{v,I\setminus A}\big(-U_A(z)\big)}{p_v(0)},\qquad z\in\R^A .
\end{equation}
This is well defined by \cref{lem:cond-three}, since $p_v(0)>0$.

\begin{lemma}[Consistent marginals]\label{lem:cond-consistent}
Let $v$ be a countable variance sequence.
For every finite $A\subset I$, $r_{v,A}$ is a probability density with respect to $\gamma_A$.
If $A\subset A'$ are finite, then the image of $r_{v,A'}\dd\gamma_{A'}$ under the projection $\R^{A'}\to\R^A$ is $r_{v,A}\dd\gamma_A$.
There exists a unique probability measure on $\R^I$ whose image under the projection to $\R^A$ is $r_{v,A}\dd\gamma_A$ for every finite $A\subset I$.
\end{lemma}

\begin{proof}
By \eqref{eq:cond-convolution} at $t=0$, we have $\int r_{v,A}\dd\gamma_A=\E\,p_{v,I\setminus A}(-T_{v,A})/p_v(0)=1$.
It suffices to check consistency when $A'=A\cup\{j\}$.
For fixed $z\in\R^A$, integrating out the coordinate $j$ and applying \eqref{eq:cond-convolution} to the sequence $v|_{I\setminus A}$, split into $\{j\}$ and $I\setminus A'$, we have
\[
\int_{\R}p_{v,I\setminus A'}\big(-U_A(z)-v_j(x^2-1)\big)\phi(x)\dd x=p_{v,I\setminus A}\big(-U_A(z)\big).
\]
Dividing by $p_v(0)$ proves the consistency.
The last statement follows from Kolmogorov's extension theorem.
\end{proof}

\begin{definition}[Countable conditioned law]\label{def:cond-countable}
Let $v$ be a countable variance sequence, and let $Z=(Z_i)_{i\in I}$ have the law constructed in \cref{lem:cond-consistent}.
The \emph{Gaussian law $\mu_v$ conditioned on $T_v=0$} is the law of $Y=(\sqrt{v_i}\,Z_i)_{i\in I}$ on $\R^I$.
\end{definition}

By \eqref{eq:cond-marginal-density}, the laws $\mu_v^{Z_A}$ are invariant under each reflection $z_i\mapsto-z_i$, and the standardized coordinates of $\lambda Y$ with respect to $\lambda^2v$ are again $Z$.
This proves the fourth part of \cref{prop:cond-bingham} for countable $v$.
As shown in \cref{prop:cond-constraint,prop:cond-continuity} below, $\mu_v$ is supported on the set where $\sum_i(y_i^2-v_i)=0$, and, for any enumeration $(i_k)_{k\ge1}$ of $I$, it is the limit of the finite laws $\mu_{v|_{\{i_1,\dots,i_n\}}}$ as $n\to\infty$, in total variation on every finite set of coordinates.

\begin{lemma}[Marginal densities]\label{gp-head-density}
Let $v$ be a variance sequence, and let $A\subset I$.
Suppose that $I\setminus A$ has at least three elements, or that $A$ is infinite and $T_{v,I\setminus A}$ has a bounded density $p_{v,I\setminus A}$.
Then $\mu_v^{Z_A}$ has density
\begin{equation}\label{gp-head-likelihood}
r_{v,A}(z)=\frac{p_{v,I\setminus A}\big(-U_A(z)\big)}{p_v(0)}
\end{equation}
with respect to $\gamma_A$.
If $A$ is infinite, $U_A(z)$ is the series defined for $\gamma_A$-almost every $z$ after \eqref{gp-head-quantities}, and the right side of \eqref{gp-head-likelihood} does not depend on the choice of a version of $p_{v,I\setminus A}$, since $U_A$ has an absolutely continuous law under $\gamma_A$.
\end{lemma}

\begin{proof}
Let $I$ be finite, and let $F$ be a bounded continuous function of $z\in\R^A$.
Define the bounded continuous physical-coordinate test $\widetilde F(y)=F((y_i/\sqrt{v_i})_{i\in A})$ on $\R^I$.
By independence of $g_A$ and $g_{I\setminus A}$, for bounded nonnegative measurable $K$,
\[
\begin{split}
\E[\widetilde F(Y)K(T_v)]&=\int_{\R^A}F(z)\phi_A(z)\int_{\R}K\big(U_A(z)+x\big)p_{v,I\setminus A}(x)\dd x\dd z\\
&=\int_{\R}K(t)\Big[\int_{\R^A}F\phi_A\,p_{v,I\setminus A}\big(t-U_A\big)\dd z\Big]\dd t .
\end{split}
\]
The bracket is a continuous function of $t$, by dominated convergence, since $p_{v,I\setminus A}$ is bounded and continuous (\cref{lem:cond-three}).
By \cref{lem:cond-radial}, applied to the positive and negative parts of $\widetilde F$, $p_v[\widetilde F]$ is another density of the same measure, continuous on $(-R^2,\infty)$.
The two densities agree at $t=0$, by continuity.
Dividing by $p_v[1](0)=p_v(0)$ and using the third part of \cref{lem:cond-radial}, we obtain $\mu_v(\widetilde F)=\int F\,r_{v,A}\dd\gamma_A$, that is, $\E_{\mu_v}F(Z_A)=\int F\,r_{v,A}\dd\gamma_A$.
Since bounded continuous functions determine a probability measure on $\R^A$, this proves \eqref{gp-head-likelihood} for finite $I$.

Let $I$ be countable.
For finite $A$, \eqref{gp-head-likelihood} is the definition of $\mu_v$.
Let $A$ be infinite, and let $\lambda_A(\dd z)=p_v(0)^{-1}p_{v,I\setminus A}(-U_A(z))\gamma_A(\dd z)$, where $p_{v,I\setminus A}$ is a bounded density of $T_{v,I\setminus A}$; this holds in both cases of the hypothesis, by \cref{lem:cond-three}.
For every infinite $A'\subset A$, the variable $T_{v,A'}$ has a bounded continuous density $p_{v,A'}$, by \cref{lem:cond-three}, and the convolution $t\mapsto\int p_{v,I\setminus A}(t-x)p_{v,A'}(x)\dd x$ of a bounded and an integrable function is continuous.
It is a density of $T_{v,(I\setminus A)\cup A'}$, which has a continuous density by \cref{lem:cond-three}, and the two agree everywhere:
\begin{equation}\label{eq:cond-convolution-infinite}
p_{v,(I\setminus A)\cup A'}(t)=\E\,p_{v,I\setminus A}\big(t-T_{v,A'}\big)\qquad\text{for every }t\in\R .
\end{equation}
With $A'=A$ and $t=0$, this shows that $\lambda_A$ is a probability measure.
Let $A_0\subset A$ be finite.
Since $U_A=U_{A_0}+U_{A\setminus A_0}$ almost surely and the coordinates are independent under $\gamma_A$, integrating out the coordinates in $A\setminus A_0$ yields the density
\[
\frac{\E\,p_{v,I\setminus A}\big(-U_{A_0}(z)-T_{v,A\setminus A_0}\big)}{p_v(0)}
=\frac{p_{v,I\setminus A_0}\big(-U_{A_0}(z)\big)}{p_v(0)}=r_{v,A_0}(z),\qquad z\in\R^{A_0},
\]
where we used \eqref{eq:cond-convolution-infinite} with $A'=A\setminus A_0$.
We conclude that $\lambda_A$ and $\mu_v^{Z_A}$ have the same finite-dimensional marginals.
Since two probability measures on $\R^A$ that agree on cylinder sets are equal, we have $\lambda_A=\mu_v^{Z_A}$.
\end{proof}

For finite $A$, the formula \eqref{gp-head-likelihood} appears in \cite[Lemma~4.6]{DuHuang2026} for finite sequences and in \cite[(2.14)]{DuHuang2026} for countable ones.

\begin{proposition}[The radial constraint]\label{prop:cond-constraint}
Let $v$ be a countable variance sequence and $(i_k)_{k\ge1}$ an enumeration of $I$.
Under $\mu_v$, the partial sums $\sum_{k\le n}(Y_{i_k}^2-v_{i_k})=\sum_{k\le n}v_{i_k}(Z_{i_k}^2-1)$ converge to zero almost surely and in $L^2(\mu_v)$.
\end{proposition}

\begin{proof}
This is proved in \cite[Lemma~2.4]{DuHuang2026} for sequences with the decay of the inverse Airy gaps; we give the argument for general $v$.
Let $A_n=\{i_1,\dots,i_n\}$ and $Q_n=U_{A_n}(Z_{A_n})$.
For $n\ge3$, the density $q_n$ of $T_{v,A_n}$ under the Gaussian product law satisfies $\|q_n\|_\infty\le\|p_{v,A_3}\|_\infty$, since $T_{v,A_n}$ is the sum of $T_{v,A_3}$ and an independent variable.
By \cref{gp-head-density}, we have
\[
\E_{\mu_v}Q_n^2=\frac{1}{p_v(0)}\int_{\R}x^2q_n(x)\,p_{v,I\setminus A_n}(-x)\dd x
\le\frac{\|p_{v,A_3}\|_\infty}{p_v(0)}\,\E\,T_{v,I\setminus A_n}^2
=\frac{\|p_{v,A_3}\|_\infty}{p_v(0)}\,2\sum_{k>n}v_{i_k}^2,
\]
which tends to zero.
For almost sure convergence, let $B=A_3$.
Applying \cref{gp-head-density} with $A=I\setminus B$, we find that the law of $Z_{I\setminus B}$ under $\mu_v$ is absolutely continuous with respect to $\gamma_{I\setminus B}$.
Under $\gamma_{I\setminus B}$, the partial sums $\sum_{3<k\le n}v_{i_k}(z_{i_k}^2-1)$ converge almost surely, as noted after \eqref{gp-standardization}.
It follows that $Q_n$ converges $\mu_v$-almost surely, and its limit is zero because $Q_n\to0$ in $L^2(\mu_v)$.
\end{proof}

The next theorem compares a set of coordinates of $\mu_v$ with independent Gaussian variables when the coordinates carry at most a fixed fraction of the variance of $T_v$.

\begin{theorem}[Gaussian approximation of coordinate marginals]\label{gp-growing-head}
There exist universal constants $\eta_*>0$ and $C<\infty$ with the following property.
Let $v$ be a variance sequence with $\eta_v\le\eta_*$, and let $A\subset I$ with $h_A\le1/2$.
Then $I\setminus A$ has at least three elements, and
\begin{equation}\label{gp-growing-head-bound}
\big\|\mu_v^{Z_A}-\gamma_A\big\|_{\TV}\le C(\eta_v+h_A),\qquad 0\le r_{v,A}\le C .
\end{equation}
Further, for each $\eps\in(0,1)$ there exist $\eta(\eps)>0$ and $C_\eps<\infty$ such that $\eta_v\le\eta(\eps)$ and $h_A\le1-\eps$ imply that $I\setminus A$ has at least three elements and $r_{v,A}\le C_\eps$.
\end{theorem}

For the uniform measure, Borel gave the Gaussian limit of one coordinate; see \cite[Section~6.1]{DiaconisFreedman1987}. Stam proved a bound in total variation for a number of coordinates that grows more slowly than $\sqrt N$ \cite{Stam1982}, and Diaconis and Freedman proved a bound of order $k/N$ for $k$ coordinates, which is small whenever $k=o(N)$ \cite[(1)]{DiaconisFreedman1987}; see \cite[Sections~6.1 and~6.4]{DiaconisFreedman1987} for the history.
\Cref{gp-growing-head} allows arbitrary variances, with constants that do not depend on the smallest variance.

\begin{proof}
The standardized variances of $v|_{I\setminus A}$ are $v_i/S_{v|_{I\setminus A}}=\hat v_i(1-h_A)^{-1/2}$, and in particular $\eta_{v|_{I\setminus A}}\le\eta_v(1-h_A)^{-1/2}$.
Let $\eta_{\mathrm{loc}}$, $c_0$, $C_0$ be as in \cref{gp-local-limit}.
If $\eta_v(1-h_A)^{-1/2}\le\eta_{\mathrm{loc}}$, then $I\setminus A$ has at least $(2\eta_{\mathrm{loc}}^2)^{-1}\ge3$ elements, and \cref{gp-head-density} applies.
Writing $p_{v,I\setminus A}(x)=S_{v|_{I\setminus A}}^{-1}f_{v|_{I\setminus A}}(x/S_{v|_{I\setminus A}})$ and $p_v(0)=S_v^{-1}f_v(0)$ in \eqref{gp-head-likelihood}, we obtain
\begin{equation}\label{eq:cond-head-ratio}
r_{v,A}(z)=\frac{1}{(1-h_A)^{1/2}}\,\frac{f_{v|_{I\setminus A}}(-\tau_A)}{f_v(0)},\qquad
\tau_A=\frac{U_A(z)}{S_v(1-h_A)^{1/2}} .
\end{equation}
By \cref{gp-local-limit} with $j=0$, we have $f_{v|_{I\setminus A}}=\phi+e_1$ and $f_v(0)=\phi(0)+e_2$, where
\[
\|e_1\|_\infty\le C_0\eta_v(1-h_A)^{-1/2},\qquad |e_2|\le C_0\eta_v .
\]

Let $h_A\le1/2$ and $\eta_*\le\eta_{\mathrm{loc}}/\sqrt2$, with $\sqrt2C_0\eta_*\le\phi(0)/2$.
Then $f_v(0)\ge\phi(0)/2$ and $f_{v|_{I\setminus A}}\le\phi(0)+\sqrt2C_0\eta_v$, and \eqref{eq:cond-head-ratio} gives $r_{v,A}\le C$.
Further, we have $|(1-h)^{-1/2}-1|\le h$ for $h\in[0,1/2]$ and $|\phi(x)-\phi(0)|\le\phi(0)x^2/2$.
Inserting these bounds into the numerator of $r_{v,A}-1=[(1-h_A)^{-1/2}f_{v|_{I\setminus A}}(-\tau_A)-f_v(0)]/f_v(0)$, we find that it is at most $C(\eta_v+h_A+\tau_A^2)$ in absolute value.
We conclude that
\[
|r_{v,A}(z)-1|\le C\big(\eta_v+h_A+\tau_A(z)^2\big).
\]
Under $\gamma_A$, we have $\E\,U_A^2=2\sum_{i\in A}v_i^2=h_AS_v^2$, which gives $\int\tau_A^2\dd\gamma_A=h_A/(1-h_A)\le2h_A$.
Recalling that $\|\mu_v^{Z_A}-\gamma_A\|_{\TV}=\frac12\int|r_{v,A}-1|\dd\gamma_A$, we conclude that \eqref{gp-growing-head-bound} holds.

Now let $h_A\le1-\eps$, and let $\eta(\eps)=\min\{\eta_{\mathrm{loc}}\eps^{1/2},\phi(0)/(2C_0)\}$.
Then $\eta_{v|_{I\setminus A}}\le\eta_v\eps^{-1/2}\le\eta_{\mathrm{loc}}$ and $f_v(0)\ge\phi(0)/2$, so that \eqref{eq:cond-head-ratio} yields $r_{v,A}\le\eps^{-1/2}(\phi(0)+C_0\eta_v\eps^{-1/2})/(\phi(0)/2)\le C_\eps$.
\end{proof}

\section{Moments of coordinate marginals}\label{sec:cond-moments}

The density bounds of \cref{gp-growing-head} transfer moments of Gaussian observables to the conditioned law.

\begin{theorem}[Moments under the conditioned law]\label{gp-moments}
Let $\eta_*\le1/2$ be as in \cref{gp-growing-head}, and let $v$ be a variance sequence with $\eta_v\le\eta_*$.
If $A\subset I$ satisfies $h_A\le1/2$, $p>1$, and $F\in L^p(\gamma_A)$, then $F(Z_A)$ is integrable under $\mu_v$ and
\begin{equation}\label{gp-head-moment-comparison}
\big|\E_{\mu_v}F(Z_A)-\E_{\gamma_A}F\big|\le C_p\|F\|_{L^p(\gamma_A)}(\eta_v+h_A)^{1-1/p}.
\end{equation}
In particular, uniformly in $i\in I$,
\begin{equation}\label{gp-second-fourth}
\begin{aligned}
\E_{\mu_v}Y_i^2&=v_i\big[1+O(\eta_v^{1/2})\big],\\
\E_{\mu_v}Y_i^4&=3v_i^2\big[1+O(\eta_v^{1/2})\big],\\
\Var_{\mu_v}(Y_i^2)&=2v_i^2\big[1+O(\eta_v^{1/2})\big],
\end{aligned}
\end{equation}
where the implicit constants are universal.
For each $\eps\in(0,1)$, let $\eta(\eps)$ and $C_\eps$ be as in \cref{gp-growing-head}.
If $\eta_v\le\eta(\eps)$ and $h_A\le1-\eps$, then for every $p>1$, $F\in L^p(\gamma_A)$, and $L>0$,
\begin{equation}\label{eq:cond-ui}
\E_{\mu_v}\big[|F(Z_A)|\ind\{|F(Z_A)|>L\}\big]\le C_\eps L^{1-p}\|F\|_{L^p(\gamma_A)}^p .
\end{equation}
In particular, every family of such observables $F(Z_A)$ with bounded $L^p(\gamma_A)$ norms is uniformly integrable under the corresponding conditioned laws.
\end{theorem}

\begin{proof}
For \eqref{gp-head-moment-comparison}, let $q=p/(p-1)$.
We have $\|r_{v,A}-1\|_\infty\le C$ and $\int|r_{v,A}-1|\dd\gamma_A\le C(\eta_v+h_A)$ by \cref{gp-growing-head}, so
\[
\|r_{v,A}-1\|_{L^q(\gamma_A)}\le\|r_{v,A}-1\|_\infty^{1-1/q}\|r_{v,A}-1\|_{L^1(\gamma_A)}^{1/q}\le C_p(\eta_v+h_A)^{1-1/p}.
\]
The bound $r_{v,A}\le C$ implies that $F(Z_A)$ is integrable under $\mu_v$.
By \cref{gp-head-density} and H\"older's inequality,
\[
\big|\E_{\mu_v}F(Z_A)-\E_{\gamma_A}F\big|
=\Big|\int F(r_{v,A}-1)\dd\gamma_A\Big|
\le\|F\|_{L^p(\gamma_A)}\|r_{v,A}-1\|_{L^q(\gamma_A)},
\]
which proves \eqref{gp-head-moment-comparison}.
For $A=\{i\}$ we have $h_A=2\hat v_i^2\le2\eta_v^2\le1/2$.
Taking $p=2$ and $F(z)=z_i^2$ or $F(z)=z_i^4$, whose Gaussian $L^2$ norms are universal constants, gives
\[
\big|\E_{\mu_v}Z_i^2-1\big|+\big|\E_{\mu_v}Z_i^4-3\big|
\le C(\eta_v+2\eta_v^2)^{1/2}\le C\eta_v^{1/2}.
\]
Scaling by $v_i$ and $v_i^2$ gives the first two estimates in \eqref{gp-second-fourth}; the third follows by subtracting $(\E_{\mu_v}Y_i^2)^2$ from $\E_{\mu_v}Y_i^4$.
Finally, under the assumptions of the last statement, $r_{v,A}\le C_\eps$ by \cref{gp-growing-head}, and
\[
\E_{\mu_v}\big[|F(Z_A)|\ind\{|F(Z_A)|>L\}\big]\le C_\eps\int|F|\ind\{|F|>L\}\dd\gamma_A\le C_\eps L^{1-p}\int|F|^p\dd\gamma_A,
\]
which is \eqref{eq:cond-ui}.
\end{proof}

\section{Exponential tilts and quadratic statistics}\label{sec:cond-quadratic}

\begin{lemma}[Quadratic exponential moments]\label{gp-real-tilt}
Let $v$ be a variance sequence, and let $w=(w_i)_{i\in I}$ be real numbers, with only finitely many nonzero when $I$ is countable.
Let $t\in\R$ satisfy $1-tw_i>0$ for every $i$, and let
\[
v_i(t)=\frac{v_i}{1-tw_i},\qquad \Delta(t)=\sum_{i\in I}\big(v_i(t)-v_i\big).
\]
Then $v(t)$ is a variance sequence, and
\begin{equation}\label{gp-real-tilt-identity}
\E_{\mu_v}\exp\Big\{\frac t2\sum_{i\in I}w_iZ_i^2\Big\}
=\prod_{i\in I}(1-tw_i)^{-1/2}\,\frac{p_{v(t)}\big(-\Delta(t)\big)}{p_v(0)} .
\end{equation}
\end{lemma}

All the quantities on the right side are real, and no smallness of $\Delta(t)$ is assumed.

\begin{proof}
For one coordinate, multiplying the Gaussian density with variance $v_i$ by $\exp\{tw_iy^2/(2v_i)\}$ gives $(1-tw_i)^{-1/2}$ times the Gaussian density with variance $v_i(t)$.
Multiplying over $i$, we have, with $\gamma_v$ as in \cref{lem:cond-radial},
\begin{equation}\label{eq:cond-tilt-density}
\exp\Big\{\frac t2\sum_iw_i\frac{y_i^2}{v_i}\Big\}\gamma_v(y)=\prod_i(1-tw_i)^{-1/2}\,\gamma_{v(t)}(y).
\end{equation}
Let $I$ be finite, $R^2=\sum_iv_i$, and let $W(y)$ be the exponential on the left of \eqref{eq:cond-tilt-density}.
Since $\sum_iv_i(t)=R^2+\Delta(t)$, the definition \eqref{eq:cond-weighted-density} applied to $v(t)$ at the point $s-\Delta(t)$ integrates over the same sphere $\mathcal S_{R^2+s}$ as $p_v[W](s)$, and \eqref{eq:cond-tilt-density} implies that
\[
p_v[W](s)=\prod_i(1-tw_i)^{-1/2}\,p_{v(t)}\big(s-\Delta(t)\big),\qquad s>-R^2 .
\]
Evaluating at $s=0$ and dividing by $p_v(0)$, we obtain \eqref{gp-real-tilt-identity} from the third part of \cref{lem:cond-radial}.

Let $I$ be countable, and let $F\subset I$ be a finite set containing the indices with $w_i\neq0$.
The sequence $v(t)$ agrees with $v$ off $F$.
In particular, it is a variance sequence and $p_{v(t),I\setminus F}=p_{v,I\setminus F}$.
By \cref{gp-head-density} and \eqref{eq:cond-tilt-density},
\[
\E_{\mu_v}\exp\Big\{\frac t2\sum_{i\in F}w_iZ_i^2\Big\}
=\prod_{i\in F}(1-tw_i)^{-1/2}\,\frac{\E\,p_{v,I\setminus F}\big(-\sum_{i\in F}(v_i(t)g_i^2-v_i)\big)}{p_v(0)} .
\]
Since $\sum_{i\in F}(v_i(t)g_i^2-v_i)=T_{v(t),F}+\Delta(t)$, the expectation equals $p_{v(t)}(-\Delta(t))$ by \eqref{eq:cond-convolution} for $v(t)$.
This proves \eqref{gp-real-tilt-identity}.
\end{proof}

For independent Gaussian variables, the analogous moment bound for quadratic statistics is classical; we record it with its short proof, since it is also used in \cref{prop:cond-continuity}.

\begin{lemma}[Quadratic statistics of independent Gaussians]\label{lem:cond-chaos}
For every $p\ge1$ there exists $C_p<\infty$ such that, for every finite or countable index set $J$ and every real $w\in\ell^2(J)$, the series $X=\sum_{i\in J}w_i(g_i^2-1)$ satisfies $\E e^{tX}\le e^{2t^2\|w\|_2^2}$ for $|t|\le(4\|w\|_2)^{-1}$, and $\|X\|_{L^p}\le C_p\|w\|_2$. Here $(4\|w\|_2)^{-1}=+\infty$ when $w=0$.
\end{lemma}

\begin{proof}
If $w=0$, then $X=0$ and both claims hold immediately. Fix a finite nonzero $w$ and $t$ with $|t|\le(4\|w\|_2)^{-1}$, so that $|2tw_i|\le1/2$ for every $i$.
For $|2u|\le1/2$, we have $-u-\frac12\log(1-2u)=\sum_{k\ge2}(2u)^k/(2k)\le\frac14(2u)^2/(1-|2u|)\le2u^2$.
Since $\E e^{sw(g^2-1)}=e^{-sw}(1-2sw)^{-1/2}$ for $2sw<1$, we have $\log\E e^{tX}=\sum_i[-tw_i-\frac12\log(1-2tw_i)]\le2t^2\|w\|_2^2$.
For countable $J$, the partial sums converge almost surely along a subsequence, and the same bound follows from Fatou's lemma.
At $t=\pm(4\|w\|_2)^{-1}$, Markov's inequality implies that $\PP(|X|>s\|w\|_2)\le2e^{1/8}e^{-s/4}$ for $s\ge0$.
Integrating this tail against $ps^{p-1}\dd s$ yields $\E|X|^p\le C_p^p\|w\|_2^p$.
\end{proof}

\begin{theorem}[Quadratic statistics under the conditioned law]\label{gp-quadratic-lp}
There exist universal constants $\eta_0,c_*>0$ and $C<\infty$ such that the following holds for every variance sequence $v$ with $\eta_v\le\eta_0$.
Let $w=(w_i)_{i\in I}$ be real numbers, with only finitely many nonzero, and let
\[
Q_w=\sum_{i\in I}w_i\big(Z_i^2-1\big)=\sum_{i\in I}w_i\Big(\frac{Y_i^2}{v_i}-1\Big),\qquad \|w\|_2=\Big(\sum_iw_i^2\Big)^{1/2}>0 .
\]
Then
\begin{equation}\label{gp-quadratic-exponential-bound}
\E_{\mu_v}e^{tQ_w}\le Ce^{Ct^2\|w\|_2^2},\qquad |t|\le c_*/\|w\|_2 .
\end{equation}
For every real $p\ge1$, there exists $C_p<\infty$ such that
\begin{equation}\label{gp-quadratic-lp-bound}
\|Q_w\|_{L^p(\mu_v)}\le C_p\|w\|_2 .
\end{equation}
If $I$ is countable and $w\in\ell^2(I)$, then the series defining $Q_w$ converges in $L^p(\mu_v)$ for every $p\ge1$, and its limit satisfies the same two bounds.
\end{theorem}

If $w=0$, then $Q_w=0$ and there is nothing to prove.
The theorem bounds $Q_w$ itself, which is centered at the mean under the independent Gaussian law; the mean $\E_{\mu_v}Q_w$ need not vanish.

\begin{proof}
We set $c_*=1/8$ and fix $t$ with $|t|\le c_*/\|w\|_2$, so that $|2tw_i|\le1/4$ for every $i$.
We apply \cref{gp-real-tilt} to the coefficients $2w_i$, with
\[
v_i(t)=\frac{v_i}{1-2tw_i}\in\Big[\frac45v_i,\frac43v_i\Big],\qquad
\frac45S_v\le S_{v(t)}\le\frac43S_v,\qquad
\eta_{v(t)}\le\frac53\eta_v .
\]
Since $tQ_w=t\sum_iw_iZ_i^2-t\sum_iw_i$, we find from \eqref{gp-real-tilt-identity} that
\[
\E_{\mu_v}e^{tQ_w}=\exp\Big\{\sum_{i\in I}\Big[-tw_i-\frac12\log(1-2tw_i)\Big]\Big\}\,\frac{p_{v(t)}\big(-\Delta(t)\big)}{p_v(0)} .
\]
Let $\eta_0=\frac35\eta_{\mathrm{loc}}$, so that \eqref{gp-local-limit-consequences} applies to $v$ and $v(t)$.
Using the upper bound for $f_{v(t)}$ and the lower bound for $f_v(0)$, we have
\[
\frac{p_{v(t)}(-\Delta(t))}{p_v(0)}\le\frac{C/S_{v(t)}}{c_0/S_v}\le C,
\]
whatever the size of $\Delta(t)$.
The elementary inequality in the proof of \cref{lem:cond-chaos} bounds the exponent by $2t^2\|w\|_2^2$, which proves \eqref{gp-quadratic-exponential-bound}.

At $t=\pm c_*/\|w\|_2$, Markov's inequality and \eqref{gp-quadratic-exponential-bound} give $\mu_v(|Q_w|>s\|w\|_2)\le Ce^{-c_*s}$ for $s\ge0$.
Integrating this tail against $ps^{p-1}\dd s$ gives \eqref{gp-quadratic-lp-bound}.
For countable $I$ and $w\in\ell^2(I)$, the bound \eqref{gp-quadratic-lp-bound} applied to differences of partial sums shows that the partial sums form a Cauchy sequence in every $L^p(\mu_v)$.
The limits for different $p$ agree almost surely, since they are also limits in probability.
Along an almost surely convergent subsequence, Fatou's lemma yields \eqref{gp-quadratic-exponential-bound} for the limit, since $c_*/\|w\|_2$ is at most the corresponding threshold for each partial sum; norm convergence yields \eqref{gp-quadratic-lp-bound}.
\end{proof}

The case $p=2$ is used often enough to be stated separately, in the variables $Y_i$.
Its left side is a second moment about the deterministic center $\sum_iw_iv_i$, and it bounds the variance of $\sum_iw_iY_i^2$ under $\mu_v$.

\begin{corollary}[Quadratic second-moment bound]\label{gp-quadratic-variance}
Let $\eta_0$ be the constant of \cref{gp-quadratic-lp}.
There exists a universal constant $C$ such that, for every variance sequence $v$ with $\eta_v\le\eta_0$ and all real $w_i$, only finitely many nonzero,
\begin{equation}\label{gp-quadratic-variance-bound}
\E_{\mu_v}\Big[\sum_{i\in I}w_i\big(Y_i^2-v_i\big)\Big]^2\le C\sum_{i\in I}w_i^2v_i^2 .
\end{equation}
For countable $I$ and $\sum_iw_i^2v_i^2<\infty$, the series is the $L^2(\mu_v)$ limit of its partial sums, and \eqref{gp-quadratic-variance-bound} holds.
\end{corollary}

\begin{proof}
We have $\sum_iw_i(Y_i^2-v_i)=Q_{w'}$ with $w_i'=w_iv_i$, and the claim is \cref{gp-quadratic-lp} with $p=2$.
\end{proof}

\section{Continuity in the variance sequence}\label{sec:cond-continuity}

The estimates of the previous sections assume that $\eta_v$ is small.
The conditioned law in the critical window has a fixed positive $\eta_v$. Instead, we use the following domination by independent Gaussian variables, together with continuity of the law under convergence of the variance sequence in $\ell^2$.
For finite $B\subset I$ such that $B$ and $I\setminus B$ both have at least three elements, let
\begin{equation}\label{eq:cond-domination-constant}
M(v,B)=\frac{\max\{\|p_{v,B}\|_\infty,\|p_{v,I\setminus B}\|_\infty\}}{p_v(0)} .
\end{equation}

\begin{proposition}[Continuity and domination]\label{prop:cond-continuity}
Let $v$ be a variance sequence.
\begin{enumerate}
\item Let $B\subset I$ be finite, and suppose that $B$ and $I\setminus B$ both have at least three elements.
Then for all nonnegative measurable functions $H_1$ on $\R^B$ and $H_2$ on $\R^{I\setminus B}$,
\begin{equation}\label{eq:cond-domination}
\E_{\mu_v}H_1(Z_B)\le M(v,B)\int H_1\dd\gamma_B,\qquad
\E_{\mu_v}H_2(Z_{I\setminus B})\le M(v,B)\int H_2\dd\gamma_{I\setminus B}.
\end{equation}
In particular, for every $p\ge1$ we have $\sup_{i\in I}\E_{\mu_v}|Z_i|^p\le M(v,B)\,\E|G|^p$, and $\E_{\mu_v}\sum_iu_iZ_i^2\le M(v,B)\sum_iu_i$ for all $u_i\ge0$.
For every real $w\in\ell^2(I)$, the series $\sum_iw_i(Z_i^2-1)$ converges in $L^p(\mu_v)$, and
\begin{equation}\label{eq:cond-chaos-bound}
\Big\|\sum_{i\in I}w_i\big(Z_i^2-1\big)\Big\|_{L^p(\mu_v)}\le2C_pM(v,B)^{1/p}\|w\|_2,
\end{equation}
where $C_p$ is the constant of \cref{lem:cond-chaos}.
\item Let $v^{(n)}$, $n\ge1$, be variance sequences indexed by subsets $I_n\subset I$, extended by zero to $I$, such that $\sum_{i\in I}(v_i^{(n)}-v_i)^2\to0$.
Suppose that $I$ has at least three elements.
Then $p_{v^{(n)}}(0)\to p_v(0)$.
Let $A\subset I$ be finite such that $I\setminus A$ has at least three elements.
Then $A\subset I_n$ and $I_n\setminus A$ has at least three elements for all large $n$, and
\[
\begin{gathered}
\sup_{x\in\R}\big|p_{v^{(n)},I_n\setminus A}(x)-p_{v,I\setminus A}(x)\big|\to0,\\
\big\|\mu_{v^{(n)}}^{Z_A}-\mu_v^{Z_A}\big\|_{\TV}\to0,\qquad
\big\|\mu_{v^{(n)}}^{Y_A}-\mu_v^{Y_A}\big\|_{\TV}\to0,
\end{gathered}
\]
where $\mu^{Y_A}$ is the law of $Y_A=(Y_i)_{i\in A}$ under $\mu$.
If $B$ is as in the first part, then $M(v^{(n)},B)\to M(v,B)$.
In particular, there exists $n_0$ such that the bounds of the first part hold for $\mu_{v^{(n)}}$, $n\ge n_0$, with $M(v,B)$ replaced by $2M(v,B)$.
\end{enumerate}
\end{proposition}

For variance sequences with the decay of the inverse Airy gaps, the convergence of finite-coordinate marginals in the second part, with uniform bounds on second moments, is proved in \cite[Lemma~4.7]{DuHuang2026}; see (4.24)--(4.27) there.
The domination in the first part, from which we obtain all moments and the bound \eqref{eq:cond-chaos-bound}, is the additional input needed in \cref{sec:crit-process}.

\begin{proof}
For the first part, we use \cref{gp-head-density} with $A=B$ and with $A=I\setminus B$.
The densities $r_{v,B}=p_{v,I\setminus B}(-U_B)/p_v(0)$ and $r_{v,I\setminus B}=p_{v,B}(-U_{I\setminus B})/p_v(0)$ are bounded by $M(v,B)$, which proves \eqref{eq:cond-domination}.
We obtain the bound on $\E_{\mu_v}|Z_i|^p$ by applying \eqref{eq:cond-domination} to $H(z)=|z_i|^p$ in whichever of the two sets contains $i$, and the bound on $\E_{\mu_v}\sum_iu_iZ_i^2$ follows by monotone convergence.
For \eqref{eq:cond-chaos-bound}, the partial sums of $\sum_{i\in I\setminus B}w_i(Z_i^2-1)$, along any enumeration, form a Cauchy sequence in $L^p(\mu_v)$, since by \eqref{eq:cond-domination} and \cref{lem:cond-chaos},
\[
\E_{\mu_v}\Big|\sum_{i\in F}w_i\big(Z_i^2-1\big)\Big|^p\le M(v,B)\,C_p^p\Big(\sum_{i\in F}w_i^2\Big)^{p/2}
\]
for every finite $F\subset I\setminus B$.
The same bound holds for the limit, with $F$ replaced by $I\setminus B$, and for the sum over $B$.
The triangle inequality and $\|w|_B\|_2+\|w|_{I\setminus B}\|_2\le2\|w\|_2$ prove \eqref{eq:cond-chaos-bound}.

For the second part, we take the same independent variables $g$ for all $n$, so that $T_{v^{(n)}}=\sum_{i\in I}v_i^{(n)}(g_i^2-1)$.
Then $\E|T_{v^{(n)}}-T_v|^2=2\sum_i(v_i^{(n)}-v_i)^2\to0$, and the characteristic functions $\varphi_n$ of $T_{v^{(n)}}$ converge pointwise to the characteristic function $\varphi$ of $T_v$.
Fix three indices $j_1,j_2,j_3\in I$, and let $m=\frac12\min_kv_{j_k}$.
For large $n$, we have $v_{j_k}^{(n)}\ge m$, and the argument in the proof of \cref{lem:cond-three} shows that $|\varphi_n(u)|+|\varphi(u)|\le2(1+4m^2u^2)^{-3/4}$.
By Fourier inversion and dominated convergence,
\[
\sup_x\big|p_{v^{(n)}}(x)-p_v(x)\big|\le\frac1{2\pi}\int_{\R}|\varphi_n(u)-\varphi(u)|\dd u\to0 .
\]
The same argument, with three indices of $I\setminus A$, proves the uniform convergence of $p_{v^{(n)},I_n\setminus A}$.
Every finite subset of $I$ is contained in $I_n$ for large $n$, since $v_i^{(n)}\to v_i>0$ for each $i$; this proves the claims about $A\subset I_n$.
The laws $\mu_{v^{(n)}}^{Z_A}$ and $\mu_v^{Z_A}$ have the densities $r_{v^{(n)},A}$ and $r_{v,A}$ with respect to $\gamma_A$, by \cref{gp-head-density}.
Using $U_A^{(n)}(z)=\sum_{i\in A}v^{(n)}_i(z_i^2-1)\to U_A(z)$, the uniform convergence of densities, the continuity of $p_{v,I\setminus A}$, and $p_{v^{(n)}}(0)\to p_v(0)>0$, we find that $r_{v^{(n)},A}\to r_{v,A}$ pointwise.
By Scheff\'e's lemma, we have $\int|r_{v^{(n)},A}-r_{v,A}|\dd\gamma_A\to0$, which is the convergence of $\mu_{v^{(n)}}^{Z_A}$ in total variation.

For $Y_A$, let $D_n$ and $D$ be the diagonal matrices with entries $(v_i^{(n)})^{1/2}$ and $v_i^{1/2}$, $i\in A$.
Total variation is invariant under the bijection $D_n$, and by the triangle inequality we have
\[
\big\|\mu_{v^{(n)}}^{Y_A}-\mu_v^{Y_A}\big\|_{\TV}
\le\big\|\mu_{v^{(n)}}^{Z_A}-\mu_v^{Z_A}\big\|_{\TV}+\big\|\Law(D_nD^{-1}Y_A)-\Law(Y_A)\big\|_{\TV},
\]
where $Y_A$ has law $\mu_v^{Y_A}$.
The law of $Y_A$ has a Lebesgue density $\rho\in L^1(\R^A)$, and the law of $D_nD^{-1}Y_A$ has the density $\rho(DD_n^{-1}y)\det(DD_n^{-1})$.
Since $D_nD^{-1}\to\mathrm{Id}$, this density converges to $\rho$ in $L^1$: this is clear for continuous $\rho$ with compact support, by dominated convergence, and the general case follows by approximation, since the change of variables preserves the $L^1$ norm.
This proves the convergence of $\mu_{v^{(n)}}^{Y_A}$.
Finally, the same Fourier argument shows that $p_{v^{(n)},B}\to p_{v,B}$ and $p_{v^{(n)},I_n\setminus B}\to p_{v,I\setminus B}$ uniformly, so that their suprema converge, and together with $p_{v^{(n)}}(0)\to p_v(0)$ this gives $M(v^{(n)},B)\to M(v,B)$.
\end{proof}

%% file: sections/06-likelihood.tex
\chapter{Likelihood ratios on a common sphere}\label{sec:likelihood}

This section compares two Gaussian laws conditioned on the same sphere, $\mu_v$ and $\mu_{\tilde v}$ with $\sum_iv_i=\sum_i\tilde v_i$.
We write $\tilde v_i=v_i(1+e_i)$, so that $I=\cI(v,\tilde v)=\frac12\sum_ie_i^2$ is the information of $\tilde v$ relative to $v$ (\cref{def:model-information}).
The main result, \cref{gp-pinned-lan-quantitative-third}, states that under $\mu_v$ the logarithm of the likelihood ratio $\dd\mu_{\tilde v}/\dd\mu_v$ is close in the Wasserstein distance $W_1$ to the Gaussian law $\cN(-I/2,I)$, with an error $C_B(\eta_v+\max_i|e_i|)$ that is uniform over $I\le B$, including $I=0$.
As a consequence, $\|\mu_{\tilde v}-\mu_v\|_{\TV}$ is close to $2\Phi(\sqrt I/2)-1$.
With $I=e^{-4u}$, this is the Gaussian profile $\Psi(u)$ of \cref{sec:model}, which is how $\Psi$ arises at high temperature.
In \cref{gp-pinned-lan}, we deduce the corresponding limit statements, including convergence of exponential moments and the case of diverging information.

The proof has four ingredients: an identity expressing total variation through the likelihood ratio (\cref{lem:lik-tv}); a bound on inverse moments of a positive quadratic form under $\mu_v$ (\cref{gp-pin-radial-inverse-fourth}); an exact integration by parts formula for quadratic statistics under $\mu_v$ (\cref{gp-pin-tangent-ibp-fourth}); and Stein's method, which turns this formula into a normal approximation for quadratic statistics (\cref{gp-scalar-stein-tests-fourth,gp-conditional-normal-third}).
The log likelihood ratio is a quadratic statistic plus a constant, and the information $I$ is its asymptotic variance.
We use \cref{gp-local-limit,gp-head-density,gp-growing-head,gp-real-tilt,gp-quadratic-lp,gp-quadratic-variance} from \cref{sec:conditioning}.
The results are used in the high-temperature profiles of \cref{sec:hot-fixed,sec:hot-meso,sec:infinite} and in the outer limit of \cref{sec:outer-hot}.

The Gaussian law $\cN(-I/2,I)$ and the profile $2\Phi(\sqrt I/2)-1$ are those of the Gaussian shift experiment in Le Cam's theory of local asymptotic normality \cite[Section~2, pp.~40--43]{LeCam1960}; see \cite[Chapters~6--7]{vanDerVaart1998}.
The results below concern the log likelihood ratio of two fixed laws, or of finitely many, and do not involve a parametrized family of laws.
Normal approximation by an integration by parts identity is Stein's method \cite{Stein1972}; see \cite[Sections~3.1--3.5]{NourdinPeccati2012} and \cite[Chapter~2]{ChenGoldsteinShao2011} for modern accounts.

\paragraph{Conventions.}
Throughout this section, all variance sequences are finite, indexed by $\{1,\dots,n\}$, and $\mu_v$ is the law of \cref{def:cond-finite} on the sphere $\mathcal S_{R^2}$, $R^2=\sum_iv_i$.
We keep the notation $S_v$, $\hat v_i$, $\eta_v$ of \eqref{gp-standardization} and write $Z_i=Y_i/\sqrt{v_i}$ under $\mu_v$.
Recall that $|Y|^2=R^2$ under $\mu_v$; dividing $|Y|^2-R^2=\sum_iv_i(Z_i^2-1)$ by $S_v$, we obtain the identity
\begin{equation}\label{eq:lik-constraint}
\sum_{i=1}^n\hat v_i\big(Z_i^2-1\big)=0\qquad\text{everywhere on }\mathcal S_{R^2}.
\end{equation}
For probability measures $\lambda_1,\lambda_2$ on $\R$ with finite first moments, $W_1(\lambda_1,\lambda_2)=\sup_h|\int h\dd\lambda_1-\int h\dd\lambda_2|$, the supremum being over $1$-Lipschitz functions $h$.
We write $\Law_\mu(X)$ for the law of $X$ under $\mu$, and $\cN(m,0)$ is the point mass at $m$.
For $w\in\R^n$, $\|w\|_2$ and $\|w\|_\infty$ are the Euclidean and maximum norms, and $\langle\cdot,\cdot\rangle$ is the Euclidean inner product.

\section{Total variation and likelihood ratios}\label{sec:lik-tv}

\begin{lemma}[Total variation through the likelihood ratio]\label{lem:lik-tv}
Let $P,Q$ be probability measures on a common space, with $Q$ absolutely continuous with respect to $P$, and let $\ell=\log(\dd Q/\dd P)\in[-\infty,\infty)$.
Then
\begin{equation}\label{gp-tv-bounded-test}
\|P-Q\|_{\TV}=\E_P\big(1-e^{\ell}\big)_+ .
\end{equation}
Let $I\ge0$ and let $X$ have law $\cN(-I/2,I)$.
Then
\begin{equation}\label{eq:lik-gaussian-profile}
\E\big(1-e^X\big)_+=2\Phi\big(\sqrt I/2\big)-1,\qquad \E e^{tX}=e^{(t^2-t)I/2}\quad(t\in\R).
\end{equation}
Further, the function $x\mapsto(1-e^x)_+$ is bounded by one and $1$-Lipschitz on $\R$, which gives $|\E_P(1-e^\ell)_+-\E(1-e^X)_+|\le W_1(\Law_P(\ell),\cN(-I/2,I))$ whenever $\ell$ is real-valued and integrable under $P$.
\end{lemma}

Note that $\cN(-I/2,I)$ is the law of $\log(\dd\cN(\sqrt I,1)/\dd\cN(0,1))$ under $\cN(0,1)$, so that \eqref{gp-tv-bounded-test} and \eqref{eq:lik-gaussian-profile} imply that $\|\cN(\sqrt I,1)-\cN(0,1)\|_{\TV}=2\Phi(\sqrt I/2)-1$.

\begin{proof}
Let $L=\dd Q/\dd P=e^\ell$.
Note that $\E_P(1-L)=0$, so that $\E_P(1-L)_+=\E_P(1-L)_-=\frac12\E_P|1-L|$, and $\frac12\E_P|1-L|=\frac12\int|\dd P-\dd Q|=\|P-Q\|_{\TV}$.
This proves \eqref{gp-tv-bounded-test}.
The first identity in \eqref{eq:lik-gaussian-profile} is immediate at $I=0$, when $X=0$; for its proof we may therefore assume $I>0$.
We write $X=-I/2+\sqrt I\,G$ and $x=\sqrt I/2$, so that $X<0$ exactly when $G<x$.
Completing the square, we have $e^{-I/2+\sqrt Ig}\phi(g)=\phi(g-\sqrt I)$, and
\[
\E\big(1-e^X\big)_+=\Phi(x)-\int_{-\infty}^x\phi\big(g-\sqrt I\big)\dd g=\Phi(x)-\Phi(x-\sqrt I)=2\Phi(x)-1 ,
\]
where we used $x-\sqrt I=-x$.
The second identity in \eqref{eq:lik-gaussian-profile} is the Gaussian moment generating function.
The function $(1-e^x)_+$ vanishes for $x\ge0$ and has derivative $-e^x\in[-1,0)$ for $x<0$, which implies the last statement.
\end{proof}

\section{Integration by parts under the conditioned law}\label{sec:lik-ibp}

\begin{lemma}[Inverse moments of a quadratic form]\label{gp-pin-radial-inverse-fourth}
There exist universal constants $\eta_{\mathrm{inv}}>0$ and $C<\infty$ such that every finite variance sequence $v$ with $\eta_v\le\eta_{\mathrm{inv}}$ satisfies
\begin{equation}\label{gp-pin-radial-inverse-bound-fourth}
\E_{\mu_v}V^{-p}\le C,\qquad p=1,2,\qquad\text{where}\quad V=\sum_{i=1}^n\hat v_i^2Z_i^2 .
\end{equation}
\end{lemma}

The constant does not depend on the dimension or on the smallest variance.
Note that $V>0$ everywhere on $\mathcal S_{R^2}$.

\begin{proof}
We fix $\eta_{\mathrm{inv}}$ such that $\eta_{\mathrm{inv}}^2\le1/48$ and $\eta_{\mathrm{inv}}$ is at most the constant $\eta_*$ of \cref{gp-growing-head}.
We add indices $1,2,\dots$ to a set $J$ until $q_J=\sum_{i\in J}\hat v_i^2$ first reaches $1/6$.
This happens, since $\sum_i\hat v_i^2=1/2$, and since the last index added contributes at most $\eta_v^2\le1/48$, we have $1/6\le q_J\le3/16$.
The fraction of the variance of $T_v$ carried by $J$ is $h_J=2q_J\le3/8\le1/2$, and \cref{gp-growing-head} implies that $r_{v,J}\le C$.
Using $V\ge\sum_{i\in J}\hat v_i^2Z_i^2$ and \cref{gp-head-density}, we obtain
\[
\E_{\mu_v}V^{-p}\le\int\Big(\sum_{i\in J}\hat v_i^2z_i^2\Big)^{-p}r_{v,J}(z)\,\gamma_J(\dd z)
\le C\,\E\Big(\sum_{i\in J}\hat v_i^2g_i^2\Big)^{-p}.
\]
Using $x^{-p}=\Gamma(p)^{-1}\int_0^\infty t^{p-1}e^{-tx}\dd t$, Tonelli's theorem, and $\E e^{-sg^2}=(1+2s)^{-1/2}$, we have
\[
\E\Big(\sum_{i\in J}\hat v_i^2g_i^2\Big)^{-p}=\frac1{\Gamma(p)}\int_0^\infty t^{p-1}\prod_{i\in J}\big(1+2t\hat v_i^2\big)^{-1/2}\dd t .
\]
Let $m_J=\max_{i\in J}\hat v_i^2\le\eta_v^2$.
The function $x\mapsto\log(1+2tx)$ is concave and lies above its chord on $[0,m_J]$, that is, $\log(1+2t\hat v_i^2)\ge(\hat v_i^2/m_J)\log(1+2tm_J)$ for $i\in J$.
Then the product is at most $(1+2tm_J)^{-a}$ with $a=q_J/(2m_J)$, and with the substitution $s=2tm_J$ and the beta integral we find
\[
\frac1{\Gamma(p)}\int_0^\infty t^{p-1}(1+2tm_J)^{-a}\dd t=\frac{\Gamma(a-p)}{(2m_J)^p\,\Gamma(a)}=\prod_{r=1}^p\big(q_J-2rm_J\big)^{-1},\qquad p=1,2 .
\]
Since $2pm_J\le4\eta_v^2\le1/12\le q_J/2$, each factor satisfies $q_J-2rm_J\ge q_J/2\ge1/12$; in particular $a>p$, and the integral converges.
This bounds the product by $12^p$ and proves \eqref{gp-pin-radial-inverse-bound-fourth}.
\end{proof}

\begin{lemma}[Integration by parts for quadratic statistics]\label{gp-pin-tangent-ibp-fourth}
Let $v$ be a finite variance sequence, and let $w\in\R^n$ satisfy $\sum_i\hat v_iw_i=0$.
Define, on $\mathcal S_{R^2}$,
\[
\begin{gathered}
Q_w=\sum_iw_i\big(Z_i^2-1\big),\qquad V=\sum_i\hat v_i^2Z_i^2,\qquad K_w=\sum_i\hat v_iw_iZ_i^2,\\
J_w=\sum_iw_i^2Z_i^2,\qquad L_w=\sum_i\hat v_i^2w_iZ_i^2,\qquad V_3=\sum_i\hat v_i^3Z_i^2,
\end{gathered}
\]
and
\begin{equation}\label{gp-pin-tangent-coefficients-fourth}
A_w=2J_w-\frac{2K_w^2}{V},\qquad R_w=\frac{2L_w}{V}-\frac{2K_wV_3}{V^2}.
\end{equation}
For every continuously differentiable $f:\R\to\R$,
\begin{equation}\label{gp-pin-tangent-identity-fourth}
\E_{\mu_v}\big[(Q_w+R_w)f(Q_w)\big]=\E_{\mu_v}\big[A_wf'(Q_w)\big].
\end{equation}
Further, there exist universal constants $\eta_{\mathrm{ibp}}>0$ and $C<\infty$ such that, if $\eta_v\le\eta_{\mathrm{ibp}}$, then
\begin{equation}\label{gp-pin-tangent-error-fourth}
\begin{gathered}
\E_{\mu_v}\big|A_w-2\|w\|_2^2\big|\le C\big(\|w\|_\infty\|w\|_2+\eta_v^2\|w\|_2^2\big),\\
\E_{\mu_v}|R_w|\le C\eta_v\|w\|_2,\qquad
\E_{\mu_v}|R_wQ_w|\le C\eta_v\|w\|_2^2 .
\end{gathered}
\end{equation}
\end{lemma}

The identity \eqref{gp-pin-tangent-identity-fourth} is exact and holds without any smallness assumption.
If $\mu_v$ were replaced by the law of independent Gaussian variables, the corresponding identity would hold with $R_w=0$ and $A_w=2J_w$; the term $-2K_w^2/V$ and the correction $R_w$ come from the constraint \eqref{eq:lik-constraint}.

\begin{proof}
We first prove the identity, using a vector field tangent to the spheres $\mathcal S_r$, and then bound the coefficients.

\paragraph{Step 1: a divergence identity on spheres.}
Let $X$ be a continuously differentiable vector field on $\R^n\setminus\{0\}$ with $X(y)\cdot y=0$ for all $y$.
We claim that $\int_{\mathcal S_r}\operatorname{div}X\dd\mathcal H^{n-1}=0$ for every $r>0$.
Indeed, for $0<a<b$, the divergence theorem on the shell $\{a\le|y|\le b\}$ gives $\int_{a\le|y|\le b}\operatorname{div}X\dd y=0$, since the outward normals at the two boundary spheres are $\pm y/|y|$ and $X\cdot y=0$ there.
In polar coordinates, this says that $\int_a^b\big(\int_{\mathcal S_{s^2}}\operatorname{div}X\dd\mathcal H^{n-1}\big)\dd s=0$ for all $0<a<b$.
The inner integral is continuous in $s$, and it vanishes for every $s>0$.

\paragraph{Step 2: the identity \eqref{gp-pin-tangent-identity-fourth}.}
We regard $z_i=y_i/\sqrt{v_i}$, and hence $Q_w,V,K_w,J_w,L_w,V_3,A_w,R_w$, as functions of $y\in\R^n$; they are smooth on $\R^n\setminus\{0\}$, where $V>0$.
Let $\alpha=K_w/V$ and define the vector field $\widetilde T$ on $\R^n\setminus\{0\}$ by
\[
\widetilde T_i(y)=\sqrt{v_i}\,\big(w_i-\alpha\hat v_i\big)z_i .
\]
Using $\sqrt{v_i}z_i=y_i$ and $v_i=S_v\hat v_i$, we have
\[
\widetilde T(y)\cdot y=S_v\sum_i\hat v_i(w_i-\alpha\hat v_i)z_i^2=S_v(K_w-\alpha V)=0 .
\]
Recalling that $\partial_{y_i}=v_i^{-1/2}\partial_{z_i}$, we find by direct computation that
\[
\begin{gathered}
\operatorname{div}\widetilde T=\sum_i(w_i-\alpha\hat v_i)-\sum_i\hat v_iz_i\partial_{z_i}\alpha,\qquad
\widetilde T\cdot\nabla\log\rho=-\sum_i(w_i-\alpha\hat v_i)z_i^2,\\
\widetilde T\cdot\nabla Q_w=2J_w-2\alpha K_w=A_w,
\end{gathered}
\]
where $\rho(y)=\exp\{-\frac12\sum_iy_i^2/v_i\}$.
Further, $\partial_{z_i}\alpha=2\hat v_iw_iz_i/V-2K_w\hat v_i^2z_i/V^2$, which gives $\sum_i\hat v_iz_i\partial_{z_i}\alpha=R_w$.
Adding the first two identities gives
\[
\rho^{-1}\operatorname{div}\big(\rho\widetilde T\big)=-\sum_i(w_i-\alpha\hat v_i)\big(z_i^2-1\big)-R_w=-Q_w+\alpha\sum_i\hat v_i\big(z_i^2-1\big)-R_w .
\]
On $\mathcal S_{R^2}$, the middle term vanishes by \eqref{eq:lik-constraint}.
Now apply Step~1 to $X=\rho f(Q_w)\widetilde T$, which is continuously differentiable on $\R^n\setminus\{0\}$ and satisfies $X\cdot y=0$.
Since $\operatorname{div}X=\rho\big[f(Q_w)\rho^{-1}\operatorname{div}(\rho\widetilde T)+f'(Q_w)\widetilde T\cdot\nabla Q_w\big]$, we obtain
\[
\int_{\mathcal S_{R^2}}\rho\big[-(Q_w+R_w)f(Q_w)+A_wf'(Q_w)\big]\dd\mathcal H^{n-1}=0 .
\]
The density of $\mu_v$ with respect to $\mathcal H^{n-1}$ on $\mathcal S_{R^2}$ is proportional to $\rho$, by \eqref{gp-pin-definition}, and this identity is \eqref{gp-pin-tangent-identity-fourth}.

\paragraph{Step 3: the error bounds.}
We take $\eta_{\mathrm{ibp}}\le\min\{\eta_0,\eta_{\mathrm{inv}}\}$, where $\eta_0$ is the constant of \cref{gp-quadratic-lp} and $\eta_{\mathrm{inv}}$ that of \cref{gp-pin-radial-inverse-fourth}.
All norms below are in $L^p(\mu_v)$.
We have $\|Q_w\|_4\le C\|w\|_2$ by \cref{gp-quadratic-lp}.
Since $\sum_i\hat v_iw_i=0$, we have $K_w=\sum_i\hat v_iw_i(Z_i^2-1)$, and $\|K_w\|_4\le C\eta_v\|w\|_2$ by \cref{gp-quadratic-lp} with coefficients $\hat v_iw_i$.
Similarly, using $J_w-\|w\|_2^2=\sum_iw_i^2(Z_i^2-1)$, we find that
\[
\big\|J_w-\|w\|_2^2\big\|_1\le\big\|J_w-\|w\|_2^2\big\|_2\le C\Big(\sum_iw_i^4\Big)^{1/2}\le C\|w\|_\infty\|w\|_2 .
\]
Next, $L_w=\sum_i\hat v_i^2w_i+\sum_i\hat v_i^2w_i(Z_i^2-1)$.
By the Cauchy--Schwarz inequality, $|\sum_i\hat v_i^2w_i|\le(\sum_i\hat v_i^2)^{1/2}(\sum_i\hat v_i^2w_i^2)^{1/2}\le\eta_v\|w\|_2$, and \cref{gp-quadratic-lp} bounds the second sum in $L^4$ by $C(\sum_i\hat v_i^4w_i^2)^{1/2}\le C\eta_v^2\|w\|_2$.
We conclude that $\|L_w\|_4\le C\eta_v\|w\|_2$.
Finally, $0\le V_3\le\eta_vV$ pointwise, so that $|R_w|\le2(|L_w|+\eta_v|K_w|)/V$, and $\|V^{-1}\|_2\le C$ by \cref{gp-pin-radial-inverse-fourth}.

We now combine these bounds.
By H\"older's inequality,
\[
\E\big|A_w-2\|w\|_2^2\big|\le2\big\|J_w-\|w\|_2^2\big\|_1+2\|K_w\|_4^2\|V^{-1}\|_2\le C\big(\|w\|_\infty\|w\|_2+\eta_v^2\|w\|_2^2\big).
\]
Using the Cauchy--Schwarz inequality, we find
\[
\E|R_w|\le2\big(\|L_w\|_2+\eta_v\|K_w\|_2\big)\|V^{-1}\|_2\le C\eta_v\|w\|_2,
\]
and by H\"older's inequality with exponents $4$, $4$, and $2$,
\[
\E|R_wQ_w|\le2\big(\|L_w\|_4+\eta_v\|K_w\|_4\big)\|Q_w\|_4\|V^{-1}\|_2\le C\eta_v\|w\|_2^2 .
\]
This proves \eqref{gp-pin-tangent-error-fourth}.
\end{proof}

\section{Normal approximation of quadratic statistics}\label{sec:lik-normal}

\begin{lemma}[Solutions of the Stein equation]\label{gp-scalar-stein-tests-fourth}
There exists a universal constant $C$ with the following property.
Let $h:\R\to\R$ be smooth, and suppose that $h$ is $1$-Lipschitz or that $\|h\|_\infty\le1$.
Then there exists a smooth bounded solution $f$ of
\begin{equation}\label{gp-scalar-stein-equation-fourth}
f'(x)-xf(x)=h(x)-\E h(G),\qquad x\in\R,
\end{equation}
with $\|f\|_\infty+\|f'\|_\infty\le C$.
\end{lemma}

For background on Stein's equation and the generator approach, see \cite{Stein1972} and \cite[Chapter~2]{ChenGoldsteinShao2011}. We prove the bounds here.

\begin{proof}
We set $\bar h=h-\E h(G)$ and define
\[
f(x)=e^{x^2/2}\int_{-\infty}^x\bar h(u)e^{-u^2/2}\dd u=-e^{x^2/2}\int_x^\infty\bar h(u)e^{-u^2/2}\dd u,
\]
where the two expressions agree since $\int\bar h\phi=0$.
Differentiation shows that $f$ is smooth and solves \eqref{gp-scalar-stein-equation-fourth}.
It is the only bounded solution, since the solutions of the homogeneous equation are the multiples of $e^{x^2/2}$.

Suppose $\|h\|_\infty\le1$, so that $|\bar h|\le2$.
For $x>0$, the substitution $u=x+s$ shows that
\[
e^{x^2/2}\int_x^\infty e^{-u^2/2}\dd u=\int_0^\infty e^{-xs-s^2/2}\dd s\le\min\big\{\sqrt{\pi/2},\,1/x\big\},
\]
and the second expression for $f$ gives $|f(x)|\le2\sqrt{\pi/2}$ and $|xf(x)|\le2$.
The case $x<0$ follows from the first expression in the same way, and the bounds at $x=0$ follow by continuity.
Finally, \eqref{gp-scalar-stein-equation-fourth} gives $|f'|\le|xf|+|\bar h|\le4$.

Suppose $h$ is $1$-Lipschitz, and assume first that all positive-order derivatives of $h$ are bounded.
Let $P_th(x)=\E h(e^{-t}x+s_tG)$ with $s_t=(1-e^{-2t})^{1/2}$ be the Ornstein--Uhlenbeck semigroup, and let
\[
F(x)=-\int_0^\infty e^{-t}P_t(h')(x)\dd t .
\]
Then $\|F\|_\infty\le\|h'\|_\infty\le1$.
For $t>0$, Gaussian integration by parts gives $(P_t(h'))'(x)=e^{-t}\E[h''(e^{-t}x+s_tG)]=e^{-t}s_t^{-1}\E[Gh'(e^{-t}x+s_tG)]$, and
\[
|F'(x)|\le\int_0^\infty\frac{e^{-2t}}{s_t}\,\E|G|\dd t=\E|G|=\sqrt{2/\pi},
\]
where we used $\int_0^\infty e^{-2t}(1-e^{-2t})^{-1/2}\dd t=1$.
Further, $(P_th)'=e^{-t}P_t(h')$, and $\partial_tP_th=(P_th)''-x(P_th)'$ by direct differentiation of the Gaussian integral.
We obtain
\[
F'(x)-xF(x)=-\int_0^\infty\big[(P_th)''(x)-x(P_th)'(x)\big]\dd t=-\int_0^\infty\partial_tP_th(x)\dd t=h(x)-\E h(G),
\]
since $P_0h=h$ and $P_th(x)\to\E h(G)$ as $t\to\infty$.
The bounds on the integrands justify the interchanges of derivatives and integrals.
We conclude that $F$ is a bounded solution of \eqref{gp-scalar-stein-equation-fourth}, and $F=f$.
For a general smooth $1$-Lipschitz $h$, let $h_\varepsilon=h*\rho_\varepsilon$ for a nonnegative smooth compactly supported mollifier of unit mass. Then $h_\varepsilon$ remains $1$-Lipschitz, has bounded derivatives of every positive order, and converges uniformly to $h$. The integral formula gives $f_\varepsilon(x)\to f(x)$, while $f_\varepsilon'(x)=xf_\varepsilon(x)+h_\varepsilon(x)-\E h_\varepsilon(G)\to f'(x)$ for each $x$. Thus $\|f\|_\infty\le1$ and $\|f'\|_\infty\le\sqrt{2/\pi}$.
\end{proof}

\begin{theorem}[Normal approximation of quadratic statistics]\label{gp-conditional-normal-third}
There exist universal constants $\eta_{\mathrm{nor}}>0$ and $C<\infty$ with the following property.
Let $v$ be a finite variance sequence with $\eta_v\le\eta_{\mathrm{nor}}$, and let $w\in\R^n$ be arbitrary.
Let
\[
w^\perp=w-2\langle\hat v,w\rangle\hat v,\qquad \sigma_w^2=2\|w^\perp\|_2^2,\qquad Q_w=\sum_iw_i\big(Z_i^2-1\big).
\]
If $\sigma_w=0$, then $Q_w=0$ on $\mathcal S_{R^2}$.
In all cases,
\begin{equation}\label{gp-conditional-normal-w1-third}
W_1\big(\Law_{\mu_v}(Q_w),\cN(0,\sigma_w^2)\big)\le C\big(\eta_v\sigma_w+\|w^\perp\|_\infty\big).
\end{equation}
If $\sigma_w>0$, then also
\begin{equation}\label{gp-conditional-normal-tv-third}
\big\|\Law_{\mu_v}(Q_w)-\cN(0,\sigma_w^2)\big\|_{\TV}\le\min\big\{1,C\big(\eta_v+\|w^\perp\|_\infty/\sigma_w\big)\big\}.
\end{equation}
Further,
\begin{align}
\big|\E_{\mu_v}Q_w\big|&\le C\big(\eta_v\sigma_w+\|w^\perp\|_\infty\big),\label{gp-conditional-normal-mean-third}\\
\big|\E_{\mu_v}Q_w^2-\sigma_w^2\big|&\le C\big(\eta_v\sigma_w^2+\sigma_w\|w^\perp\|_\infty\big).\label{gp-conditional-normal-second-third}
\end{align}
\end{theorem}

Since $\|\hat v\|_2^2=1/2$, the vector $w^\perp$ is the orthogonal projection of $w$ onto the orthogonal complement of $\hat v$.
The variance $\sigma_w^2$ is therefore no greater than the variance $2\|w\|_2^2$ of $\sum_iw_i(g_i^2-1)$ for independent Gaussian variables, by the part of $w$ along the constrained direction.
The constants do not depend on the dimension or on the smallest variance.

\begin{proof}
We set $\eta_{\mathrm{nor}}=\eta_{\mathrm{ibp}}$, the constant of \cref{gp-pin-tangent-ibp-fourth}.
By \eqref{eq:lik-constraint}, we have $Q_w-Q_{w^\perp}=2\langle\hat v,w\rangle\sum_i\hat v_i(Z_i^2-1)=0$, which means that $Q_w=Q_{w^\perp}$ on $\mathcal S_{R^2}$; also $\langle\hat v,w^\perp\rangle=0$.
If $\sigma_w=0$, then $w^\perp=0$ and $Q_w=0$.
Let $\sigma_w>0$ and $u=w^\perp/\sigma_w$, so that $\langle\hat v,u\rangle=0$, $2\|u\|_2^2=1$, and $Q_u=Q_w/\sigma_w$.

Let $h$ be smooth, and either $1$-Lipschitz with bounded derivatives of every positive order or bounded by one, and let $f$ be the solution of \eqref{gp-scalar-stein-equation-fourth} from \cref{gp-scalar-stein-tests-fourth}.
By \eqref{gp-pin-tangent-identity-fourth} for $u$, we have $\E[Q_uf(Q_u)]=\E[A_uf'(Q_u)]-\E[R_uf(Q_u)]$, and
\[
\E h(Q_u)-\E h(G)=\E\big[f'(Q_u)-Q_uf(Q_u)\big]=\E\big[(1-A_u)f'(Q_u)+R_uf(Q_u)\big].
\]
Since $1=2\|u\|_2^2$, the bounds \eqref{gp-pin-tangent-error-fourth} imply that
\begin{equation}\label{eq:lik-stein-bound}
\big|\E h(Q_u)-\E h(G)\big|\le C\big(\E|A_u-2\|u\|_2^2|+\E|R_u|\big)\le C\big(\eta_v+\|w^\perp\|_\infty/\sigma_w\big),
\end{equation}
where we used $\|u\|_\infty\|u\|_2\le\|w^\perp\|_\infty/\sigma_w$ and $\eta_v^2\le\eta_v$.

Let $h$ be $1$-Lipschitz.
The convolution $h_\delta$ of $h$ with a smooth probability density supported in $[-\delta,\delta]$ is smooth, $1$-Lipschitz, has bounded derivatives of every positive order, and satisfies $\|h_\delta-h\|_\infty\le\delta$.
Applying \eqref{eq:lik-stein-bound} to $h_\delta$ and letting $\delta\to0$, we find that \eqref{eq:lik-stein-bound} holds for $h$.
Taking the supremum over $h$, we obtain $W_1(\Law(Q_u),\cN(0,1))\le C(\eta_v+\|w^\perp\|_\infty/\sigma_w)$.
Since $W_1(\Law(\sigma X),\Law(\sigma X'))=\sigma W_1(\Law(X),\Law(X'))$ for $\sigma>0$, this is \eqref{gp-conditional-normal-w1-third}.

For \eqref{gp-conditional-normal-tv-third}, we claim that the total variation distance between two probability measures $\lambda_1,\lambda_2$ on $\R$ is the supremum of $|\int h\dd\lambda_1-\int h\dd\lambda_2|$ over smooth $h$ with $0\le h\le1$.
Indeed, given a Borel set $E$ and $\delta>0$, by regularity of the finite measure $\lambda_1+\lambda_2$ there exist a compact $K$ and an open $O$ with $K\subset E\subset O$ and $(\lambda_1+\lambda_2)(O\setminus K)\le\delta$.
Covering $K$ by finitely many open intervals whose closures lie in $O$, we find a smooth $h$ with $\ind_K\le h\le\ind_O$, and then $|\lambda_j(E)-\int h\dd\lambda_j|\le\delta$ for $j=1,2$.
By the claim and \eqref{eq:lik-stein-bound} for smooth $h$ with values in $[0,1]$, we have $\|\Law(Q_u)-\cN(0,1)\|_{\TV}\le C(\eta_v+\|w^\perp\|_\infty/\sigma_w)$.
Total variation is invariant under multiplication of both variables by $\sigma_w$, and it is at most one, which proves \eqref{gp-conditional-normal-tv-third}.

For the moment bounds, we apply \eqref{gp-pin-tangent-identity-fourth} to $w^\perp$ with $f(x)=1$ and $f(x)=x$, which gives
\[
\E Q_{w^\perp}=-\E R_{w^\perp},\qquad \E Q_{w^\perp}^2=\E A_{w^\perp}-\E\big[R_{w^\perp}Q_{w^\perp}\big].
\]
Using $Q_w=Q_{w^\perp}$, $2\|w^\perp\|_2^2=\sigma_w^2$, and \eqref{gp-pin-tangent-error-fourth}, we have $|\E Q_w|\le C\eta_v\|w^\perp\|_2\le C\eta_v\sigma_w$, which implies \eqref{gp-conditional-normal-mean-third}, and
\[
\big|\E Q_w^2-\sigma_w^2\big|\le\E\big|A_{w^\perp}-2\|w^\perp\|_2^2\big|+\E|R_{w^\perp}Q_{w^\perp}|
\le C\big(\|w^\perp\|_\infty\sigma_w+\eta_v\sigma_w^2\big),
\]
which is \eqref{gp-conditional-normal-second-third}.
\end{proof}

\section{Likelihood ratios}\label{sec:lik-lan}

Let $v$ and $\tilde v$ be finite variance sequences on $\{1,\dots,n\}$ with $\sum_iv_i=\sum_i\tilde v_i=R^2$.
Then $\mu_v$ and $\mu_{\tilde v}$ are laws on the same sphere $\mathcal S_{R^2}$, with positive continuous densities, so they are mutually absolutely continuous.
We write
\begin{equation}\label{eq:lik-perturbation}
\tilde v_i=v_i(1+e_i),\qquad \tilde e_i=\frac{e_i}{1+e_i},\qquad \bar e=\max_i|e_i|,\qquad I=\frac12\sum_ie_i^2,
\end{equation}
where $I=\cI(v,\tilde v)$ is the information of $\tilde v$ relative to $v$ (\cref{def:model-information}).
The equality of the traces means that $\sum_iv_ie_i=0$, that is,
\begin{equation}\label{eq:lik-trace}
\sum_i\hat v_ie_i=0 .
\end{equation}
By \eqref{eq:cond-normalization}, $\dd\mu_v/\dd\mathcal H^{n-1}=\gamma_v/(2Rp_v(0))$ on $\mathcal S_{R^2}$, and $\gamma_{\tilde v}(y)/\gamma_v(y)=\prod_i(1+e_i)^{-1/2}\exp\{\frac12\sum_i\tilde e_iy_i^2/v_i\}$, since $v_i^{-1}-\tilde v_i^{-1}=\tilde e_i/v_i$.
We conclude that the log likelihood ratio $\ell=\log(\dd\mu_{\tilde v}/\dd\mu_v)$ is, exactly,
\begin{equation}\label{gp-lan-score-center-third}
\ell=k_0+Q_w,\qquad w=\tfrac12\tilde e,\qquad
k_0=\frac12\sum_i\big[\tilde e_i-\log(1+e_i)\big]+\log\frac{p_v(0)}{p_{\tilde v}(0)},
\end{equation}
where $Q_w=\sum_iw_i(Z_i^2-1)$ as in \cref{gp-conditional-normal-third}.
Equivalently, with $\ell^{\mathrm{prod}}=-\frac12\sum_i\log(1+e_i)+\frac12\sum_i\tilde e_iZ_i^2$ the log likelihood ratio of the unconditioned Gaussian laws,
\begin{equation}\label{gp-lan-exact-likelihood}
e^{\ell}=e^{\ell^{\mathrm{prod}}}\,\frac{p_v(0)}{p_{\tilde v}(0)} .
\end{equation}

\begin{theorem}[Quantitative likelihood ratios on a common sphere]\label{gp-pinned-lan-quantitative-third}
There exists a universal constant $\eta_{\mathrm{lik}}>0$ such that, for every $B<\infty$, there exists $C_B<\infty$ with the following property.
Let $v,\tilde v$ be finite variance sequences with $\sum_iv_i=\sum_i\tilde v_i$, and define $e_i,\bar e,I$ by \eqref{eq:lik-perturbation}.
Suppose that
\[
\bar e\le\frac14,\qquad \eta_v\le\eta_{\mathrm{lik}},\qquad I\le B .
\]
Then, with $\ell=\log(\dd\mu_{\tilde v}/\dd\mu_v)$,
\begin{equation}\label{gp-pinned-lan-w1-third}
W_1\big(\Law_{\mu_v}(\ell),\cN(-I/2,I)\big)\le C_B\big(\eta_v+\bar e\big),
\end{equation}
and
\begin{equation}\label{gp-pinned-lan-profile-error-third}
\Big|\big\|\mu_{\tilde v}-\mu_v\big\|_{\TV}-\big(2\Phi(\sqrt I/2)-1\big)\Big|\le C_B\big(\eta_v+\bar e\big).
\end{equation}
\end{theorem}

The threshold $\eta_{\mathrm{lik}}$ does not depend on $B$, and the bounds hold uniformly down to $I=0$.
The constants do not depend on the dimension or on the smallest variance.

\begin{proof}
If $I=0$, then $\tilde v=v$, $\ell=0$, and the left sides of \eqref{gp-pinned-lan-w1-third} and \eqref{gp-pinned-lan-profile-error-third} vanish, so both inequalities hold.
Let $I>0$.
We use the exact decomposition \eqref{gp-lan-score-center-third}: we show that the constant $k_0$ is close to $-I/2$, that the projected coefficient vector $w^\perp$ of \cref{gp-conditional-normal-third} has small entries and norm close to $\sqrt{I/2}$, and then apply \cref{gp-conditional-normal-third,lem:lik-tv}.
We take $\eta_{\mathrm{lik}}\le\min\{\frac35\eta_{\mathrm{loc}},\eta_{\mathrm{nor}}\}$, where $\eta_{\mathrm{loc}}$ is the constant of \cref{gp-local-limit} and $\eta_{\mathrm{nor}}$ that of \cref{gp-conditional-normal-third}.
Note that $|\tilde e_i|\le|e_i|/(1-\bar e)\le\frac43|e_i|$.

\paragraph{Step 1: the constant $k_0$.}
Recall that $S_{\tilde v}^2=2\sum_iv_i^2(1+e_i)^2$, so that $1-\bar e\le S_{\tilde v}/S_v\le1+\bar e$ and $\eta_{\tilde v}\le\frac{1+\bar e}{1-\bar e}\eta_v\le\frac53\eta_v\le\eta_{\mathrm{loc}}$.
Writing $p_v(0)=f_v(0)/S_v$, and similarly for $\tilde v$, we have
\[
\log\frac{p_v(0)}{p_{\tilde v}(0)}=\log\frac{f_v(0)}{f_{\tilde v}(0)}+\log\frac{S_{\tilde v}}{S_v}.
\]
By \cref{gp-local-limit}, $f_v(0)$ and $f_{\tilde v}(0)$ are at least $\phi(0)/2$ and differ from $\phi(0)$ by at most $C\eta_v$, and the first logarithm is at most $C\eta_v$ in absolute value; the second is at most $\frac43\bar e$.
Thus
\begin{equation}\label{gp-lan-normalizer}
\Big|\log\frac{p_v(0)}{p_{\tilde v}(0)}\Big|\le C\big(\eta_v+\bar e\big).
\end{equation}
Next, the function $\kappa(e)=\frac12[e/(1+e)-\log(1+e)]+e^2/4$ satisfies $\kappa(0)=\kappa'(0)=\kappa''(0)=0$ and $\kappa'''(e)=(2-e)(1+e)^{-4}$, which is at most $8$ for $|e|\le1/4$.
Taylor's formula gives $|\kappa(e)|\le\frac43|e|^3$ for $|e|\le1/4$. Summing over $i$, we obtain
\[
\Big|\frac12\sum_i\big[\tilde e_i-\log(1+e_i)\big]+\frac I2\Big|\le\frac43\sum_i|e_i|^3\le\frac83\bar eI .
\]
We conclude that
\begin{equation}\label{eq:lik-center}
|k_0+I/2|\le C\big(\eta_v+\bar e\big)+3\bar eI\le C_B\big(\eta_v+\bar e\big).
\end{equation}

\paragraph{Step 2: the projected coefficients.}
With $w=\frac12\tilde e$, we have $2\langle\hat v,w\rangle=\langle\hat v,\tilde e\rangle$ and $w^\perp=\frac12\tilde e-\langle\hat v,\tilde e\rangle\hat v$.
By \eqref{eq:lik-trace} and $\tilde e_i-e_i=-e_i^2/(1+e_i)$,
\[
\big|\langle\hat v,\tilde e\rangle\big|=\Big|\sum_i\hat v_i\frac{e_i^2}{1+e_i}\Big|\le\frac43\eta_v\sum_ie_i^2=\frac83\eta_vI .
\]
This cancellation, which comes from the equality of the traces, keeps the projection small, and it gives
\[
\|w^\perp\|_\infty\le\frac23\bar e+\frac83\eta_v^2I .
\]
Recall that $w^\perp$ is the orthogonal projection of $w$ onto the complement of $\hat v$ and $\|\hat v\|_2^2=1/2$, so that
\[
\sigma_w^2=2\|w^\perp\|_2^2=\frac12\|\tilde e\|_2^2-\langle\hat v,\tilde e\rangle^2 .
\]
Using $|\tilde e_i^2-e_i^2|=e_i^2|(1+e_i)^{-2}-1|\le4\bar ee_i^2$, we find
\[
\big|\sigma_w^2-I\big|\le4\bar eI+8\eta_v^2I^2,\qquad \sigma_w^2\le\frac12\|\tilde e\|_2^2\le2I .
\]
Dividing by $\sigma_w+\sqrt I\ge\sqrt I$, we find
\begin{equation}\label{eq:lik-sigma}
\big|\sigma_w-\sqrt I\big|\le4\bar e\sqrt I+8\eta_v^2I^{3/2}.
\end{equation}

\paragraph{Step 3: conclusion.}
By \cref{gp-conditional-normal-third} and Step~2,
\[
W_1\big(\Law_{\mu_v}(Q_w),\cN(0,\sigma_w^2)\big)\le C\big(\eta_v\sigma_w+\|w^\perp\|_\infty\big)\le C_B\big(\eta_v+\bar e\big).
\]
Coupling $\cN(0,\sigma_w^2)$ and $\cN(0,I)$ as $\sigma_wG$ and $\sqrt IG$, and using \eqref{eq:lik-sigma}, we have $W_1(\cN(0,\sigma_w^2),\cN(0,I))\le\E|G|\,|\sigma_w-\sqrt I|\le C_B(\eta_v+\bar e)$.
Since $\ell=k_0+Q_w$ and a deterministic shift changes $W_1$ by at most its size, \eqref{eq:lik-center} implies that
\[
W_1\big(\Law_{\mu_v}(\ell),\cN(-I/2,I)\big)\le|k_0+I/2|+W_1\big(\Law_{\mu_v}(Q_w),\cN(0,I)\big)\le C_B\big(\eta_v+\bar e\big),
\]
which is \eqref{gp-pinned-lan-w1-third}.
Finally, by \cref{lem:lik-tv} with $P=\mu_v$ and $Q=\mu_{\tilde v}$, we have $\|\mu_{\tilde v}-\mu_v\|_{\TV}=\E_{\mu_v}(1-e^\ell)_+$, and the last statement of \cref{lem:lik-tv}, together with \eqref{eq:lik-gaussian-profile}, proves \eqref{gp-pinned-lan-profile-error-third}.
\end{proof}

\begin{remark}[Disorder-dependent sequences]\label{rem:lik-random}
\Cref{gp-pinned-lan-quantitative-third} is deterministic.
In the applications, $v$ and $\tilde v$ depend on the disorder and on time, and the hypotheses are verified on events of high probability.
The bound $B$ is then fixed before $N\to\infty$: if $\eta_v+\bar e\to0$ in probability and the information is tight, then for each $\delta>0$ we choose a deterministic $B$ with $\limsup_N\PP(I>B)\le\delta$, apply \eqref{gp-pinned-lan-profile-error-third} on the event $\{I\le B,\ \bar e\le1/4,\ \eta_v\le\eta_{\mathrm{lik}}\}$, and then let $\delta\to0$.
We obtain $\|\mu_{\tilde v}-\mu_v\|_{\TV}-(2\Phi(\sqrt I/2)-1)\to0$ in probability.
The statement concerns a fixed pair of laws; uniformity over a family of pairs indexed by time requires the hypotheses to hold uniformly over the family.
\end{remark}

\begin{theorem}[Gaussian limits of likelihood ratios on a common sphere]\label{gp-pinned-lan}
For each $N\ge1$, let $v=v^{(N)}$ and $\tilde v=\tilde v^{(N)}$ be finite variance sequences with
\begin{equation}\label{gp-lan-assumptions}
\sum_iv_i=\sum_i\tilde v_i,\qquad \tilde v_i=v_i(1+e_i),\qquad \bar e_N=\max_i|e_i|\to0,\qquad \eta_v\to0,
\end{equation}
as $N\to\infty$, where the indices $i$ and the coefficients $e_i$ depend on $N$.
Let $I_N=\frac12\sum_ie_i^2$ and $\ell_N=\log(\dd\mu_{\tilde v}/\dd\mu_v)$.
If $I_N\to I\in[0,\infty)$, then under $\mu_v$,
\begin{equation}\label{gp-lan-mgf}
\ell_N\Rightarrow\cN(-I/2,I),\qquad \E_{\mu_v}e^{t\ell_N}\to e^{(t^2-t)I/2}\quad\text{for each fixed }t\in\R,
\end{equation}
and
\begin{equation}\label{gp-lan-tv}
\big\|\mu_{\tilde v}-\mu_v\big\|_{\TV}\to2\Phi\big(\sqrt I/2\big)-1 .
\end{equation}
If $I_N\to\infty$, then $\|\mu_{\tilde v}-\mu_v\|_{\TV}\to1$.
\end{theorem}

The convergence of exponential moments is for each fixed $t$; in its proof, the tilted variances are positive only for $N$ large depending on $t$.
In the case $I_N\to\infty$, no relation between $\eta_v$ and $I_N$ is assumed.

\begin{proof}
We prove the three assertions in turn.

\paragraph{Weak convergence and total variation.}
Let $I_N\to I<\infty$ and $B=I+1$.
For $N$ large, $\bar e_N\le1/4$, $\eta_v\le\eta_{\mathrm{lik}}$, and $I_N\le B$, and by \cref{gp-pinned-lan-quantitative-third} we have $W_1(\Law_{\mu_v}(\ell_N),\cN(-I_N/2,I_N))\le C_B(\eta_v+\bar e_N)\to0$.
Coupling with one standard Gaussian variable, we have $W_1(\cN(-I_N/2,I_N),\cN(-I/2,I))\le|I_N-I|/2+\E|G|\,|\sqrt{I_N}-\sqrt I|\to0$.
Convergence in $W_1$ implies weak convergence, which proves the first part of \eqref{gp-lan-mgf}, including the case $I=0$.
By \eqref{gp-pinned-lan-profile-error-third} and continuity of $I\mapsto2\Phi(\sqrt I/2)-1$, we obtain \eqref{gp-lan-tv}.

\paragraph{Exponential moments.}
Fix $t\in\R$.
Recall that $|\tilde e_i|\le\frac43\bar e_N\to0$; we have $|t\tilde e_i|\le1/2$ and $|(1-t)e_i|\le1/2$ for all $i$ when $N$ is large. We assume this from now on.
By \eqref{gp-lan-exact-likelihood},
\[
\E_{\mu_v}e^{t\ell_N}=\Big(\frac{p_v(0)}{p_{\tilde v}(0)}\Big)^t\prod_i(1+e_i)^{-t/2}\,\E_{\mu_v}\exp\Big\{\frac t2\sum_i\tilde e_iZ_i^2\Big\}.
\]
We apply \cref{gp-real-tilt} with coefficients $\tilde e_i$.
The tilted variances are
\begin{equation}\label{gp-lan-tilt}
v_i(t)=\frac{v_i}{1-t\tilde e_i}=\frac{v_i(1+e_i)}{1+(1-t)e_i},\qquad
K_N(t)=\prod_i(1+e_i)^{-t/2}(1-t\tilde e_i)^{-1/2},
\end{equation}
and we obtain
\[
\E_{\mu_v}e^{t\ell_N}=\Big(\frac{p_v(0)}{p_{\tilde v}(0)}\Big)^tK_N(t)\,\frac{p_{v(t)}(-\Delta_N(t))}{p_v(0)},\qquad \Delta_N(t)=\sum_i\big(v_i(t)-v_i\big).
\]
We treat the three factors separately.
The first tends to one, by \eqref{gp-lan-normalizer}.
For the third, using the identity $\sum_iv_ie_i=0$, we find, exactly,
\begin{equation}\label{gp-lan-radial-shift}
\Delta_N(t)=\sum_i\frac{tv_ie_i}{1+(1-t)e_i}=-t(1-t)\sum_i\frac{v_ie_i^2}{1+(1-t)e_i},\quad
|\Delta_N(t)|\le2|t(1-t)|\,\eta_vS_v\sum_ie_i^2 .
\end{equation}
The ratios $v_i(t)/v_i$ tend to one uniformly in $i$, so that $S_{v(t)}/S_v\to1$ and $\eta_{v(t)}\le\eta_v(1+o(1))\to0$.
As $I_N$ is bounded, we deduce from \eqref{gp-lan-radial-shift} that $\Delta_N(t)/S_{v(t)}\to0$.
Using \cref{gp-local-limit} with $j=0$, we find that $f_{v(t)}\to\phi$ and $f_v\to\phi$ uniformly. Since $\phi$ is continuous, it follows that
\begin{equation}\label{gp-lan-density-ratio}
\frac{p_{v(t)}(-\Delta_N(t))}{p_v(0)}=\frac{S_v}{S_{v(t)}}\,\frac{f_{v(t)}(-\Delta_N(t)/S_{v(t)})}{f_v(0)}\to1 .
\end{equation}
For the second factor, $\log K_N(t)=\sum_ik_t(e_i)$ with
\[
k_t(e)=\frac{1-t}2\log(1+e)-\frac12\log\big(1+(1-t)e\big),
\]
which follows from $1-t\tilde e_i=(1+(1-t)e_i)/(1+e_i)$.
We have $k_t(0)=k_t'(0)=0$ and $k_t''(0)=(t^2-t)/2$, and Taylor's formula gives $|k_t(e)-(t^2-t)e^2/4|\le C_t|e|^3$ for $|e|$ small, depending on $t$.
We obtain
\[
\log K_N(t)=\frac{t^2-t}4\sum_ie_i^2+O_t\Big(\bar e_N\sum_ie_i^2\Big)\to\frac{(t^2-t)I}2 .
\]
Combining the three factors, we obtain the second part of \eqref{gp-lan-mgf}.

\paragraph{Diverging information.}
Let $I_N\to\infty$, and consider the single quadratic statistic
\[
Q_N(y)=\sum_ie_i\Big(\frac{y_i^2}{v_i}-1\Big).
\]
For $N$ large, $\eta_v$ and $\eta_{\tilde v}\le\frac53\eta_v$ are at most the constant $\eta_0$ of \cref{gp-quadratic-lp}.
Under $\mu_v$, by \cref{gp-quadratic-lp} with $p=2$, we have $\E_{\mu_v}Q_N^2\le C\sum_ie_i^2=2CI_N$.
Under $\mu_{\tilde v}$, with $\tilde Z_i=Y_i/\sqrt{\tilde v_i}$, we have $y_i^2/v_i=(1+e_i)\tilde Z_i^2$, and hence the exact identity
\[
Q_N=2I_N+\sum_ie_i(1+e_i)\big(\tilde Z_i^2-1\big).
\]
By \cref{gp-quadratic-lp} under $\mu_{\tilde v}$, we have $\E_{\mu_{\tilde v}}(Q_N-2I_N)^2\le C\sum_ie_i^2(1+e_i)^2\le CI_N$.
By Chebyshev's inequality,
\[
\mu_v\big(Q_N>I_N\big)\le\frac{C}{I_N},\qquad \mu_{\tilde v}\big(Q_N\le I_N\big)\le\mu_{\tilde v}\big(|Q_N-2I_N|\ge I_N\big)\le\frac{C}{I_N}.
\]
We conclude that $\|\mu_{\tilde v}-\mu_v\|_{\TV}\ge\mu_{\tilde v}(Q_N>I_N)-\mu_v(Q_N>I_N)\ge1-2C/I_N\to1$, as desired.
\end{proof}

%% file: sections/07-heat.tex
\chapter{Deterministic covariance evolution and heat estimates}\label{sec:heat}

This section collects deterministic facts about the exponential of a diagonal matrix perturbed by a matrix of rank one. For positive precisions $p_1,\dots,p_N$ with $\sum_ip_i^{-1}=N$, we study the heat matrix $H=-2\diag(p)+(2/N)\mathbf 1\mathbf 1^\T$, the heat vector $h(t)=e^{tH}\mathbf 1$, and its mean $\bar h(t)$. These objects describe the evolution of Gaussian variances that we use at high temperature to approximate the time-$t$ law, and they also describe the second moments of the unnormalized process of \cref{sec:process}. In \cref{sec:heat-algebra}, we prove the algebraic facts once (\cref{lem:heat-algebra}): positivity of $e^{tH}$, the kernel of $H$ and the weight of its zero eigenvalue, a representation of $\bar h$ by a positive spectral measure, the coordinate Duhamel formula, and the resolvent of $H$. We also prove an exact formula for the information in terms of $\bar h$ (\cref{mc-exact-info}) and rescale the spectral measure at the scale of the smallest precision (\cref{lem:heat-rescaled}). In \cref{sec:heat-covariance}, we define the covariance evolution and the Bingham comparison law $\mu_t$ of a symmetric matrix $A$, and prove their basic properties (\cref{ht-covariance-system,ht-effective-normalization}). The next two subsections prove estimates under two different hypotheses on the precisions. In \cref{sec:heat-hot}, the smallest precision $d$ is at most one and the other precisions exceed $d$ by an amount of order $((i-1)/N)^{2/3}$, which is the situation at high temperature (\cref{hi3-finite-heat,iw-all-time-heat,hi3-information-envelopes,hmr-heat-derivatives}). In \cref{sec:heat-critical}, the half-precisions $r_i=p_i/2$ are of order $(i/N)^{2/3}$ for all $i$, including $i=1$, which is the situation in the critical window (\cref{cd-heat-profiles}). Finally, in \cref{pr-sec:real-measures}, we show that convergence of the real squared resolvents of positive measures implies their convergence against a large class of test functions (\cref{pr-real-measure-transfer}).

We use only the definitions of \cref{sec:model}, namely the operators \eqref{eq:model-general} and the Lagrange multiplier of \cref{def:model-multiplier}, and the identification of Bingham laws with conditioned Gaussian laws in \cref{prop:cond-bingham}. All statements are deterministic, except for the random version of \cref{pr-real-measure-transfer}. The covariance evolution and the Bingham comparison law are used in \cref{sec:comparison} and in \cref{part:hot}. The algebra of \cref{lem:heat-algebra} is used in \cref{sec:process,sec:hot-meso}, and the estimates of \cref{sec:heat-hot} are used in \cref{sec:process,sec:hot-meso,sec:outer-hot}. \Cref{cd-heat-profiles} is used in \cref{sec:inequalities,sec:process,sec:density,sec:crit-process,sec:crit-profile}, and \cref{mc-exact-info,pr-real-measure-transfer} are used in \cref{sec:hot-meso,sec:outer-hot}.

\paragraph{Notation.}
Throughout this section, $N\ge2$ and $p=(p_1,\dots,p_N)$ is a sequence of positive numbers such that
\begin{equation}\label{eq:heat-trace}
\sum_{i=1}^N\frac1{p_i}=N .
\end{equation}
Recall from \cref{def:model-multiplier} that the precisions $p_i=z-\alpha_i$ of a real symmetric matrix $A$ with eigenvalues $\alpha_1\ge\dots\ge\alpha_N$ satisfy \eqref{eq:heat-trace}. Conversely, every sequence $p$ satisfying \eqref{eq:heat-trace} arises in this way up to a permutation of the eigencoordinates, since the Lagrange multiplier of $A=-\diag(p)$ is $z=0$. We write
\begin{equation}\label{ht-effective-normalization-definition}
q_i=\frac1{p_i},\qquad d=\min_ip_i,\qquad s=\max_ip_i,\qquad \vartheta=\frac N{\sum_{i=1}^Nq_i^2} .
\end{equation}
For the matrix $A$, we have $\vartheta=N/\Tr Q^2$ with $Q=(zI-A)^{-1}$. We call $\vartheta$ the weight of the zero eigenvalue; \cref{lem:heat-algebra} below explains the name. We distinguish this weight from the low-temperature top fraction $\theta_N$. Let $\mathbf 1=(1,\dots,1)^\T$. We define the heat matrix, the heat vector, and its mean by
\begin{equation}\label{eq:heat-objects}
H=-2\diag(p)+\frac2N\mathbf 1\mathbf 1^\T,\qquad h(t)=e^{tH}\mathbf 1,\qquad \bar h(t)=\frac1N\sum_{i=1}^Nh_i(t),\qquad t\ge0 .
\end{equation}
The heat vector $h(t)$ has positive coordinates (\cref{lem:heat-algebra} below). We define the variances and the relative errors, and recall the information $\cI_N(t)=\cI(q,v(t))$ of $v(t)$ relative to $q$ from \cref{def:model-information}:
\begin{equation}\label{eq:heat-errors}
v_i(t)=\frac{h_i(t)}{\bar h(t)},\qquad e_i(t)=\frac{v_i(t)}{q_i}-1=p_iv_i(t)-1,\qquad \cI_N(t)=\frac12\sum_{i=1}^Ne_i(t)^2 .
\end{equation}
For a matrix $A$, we show in \cref{sec:heat-covariance} that $v(t)$ is the covariance evolution of $A$; in particular, \eqref{eq:heat-errors} agrees with \eqref{eq:intro-information} and with \cref{def:model-information}. Finally, for complex $\zeta$ with $\zeta\ne-2p_i$ for all $i$, let
\begin{equation}\label{eq:heat-GS}
\mathsf G(\zeta)=\frac1N\sum_{i=1}^N\frac1{p_i+\zeta/2},\qquad
\mathsf S(\zeta)=\frac1N\sum_{i=1}^N\frac1{p_i(p_i+\zeta/2)},
\end{equation}
and for a locally integrable function $f$ on $[0,\infty)$ of at most exponential growth, let $\widehat f(\zeta)=\int_0^\infty e^{-\zeta t}f(t)\,dt$ be its Laplace transform, for real $\zeta$ large enough.

\section{The heat matrix}\label{sec:heat-algebra}

The following lemma contains the algebra used in all later estimates. A real square matrix whose off-diagonal entries are nonnegative is called a Metzler matrix, after \cite{Metzler1945}. The positivity of its exponential, which we use below, follows from the series argument in the proof of the first part; for background on positive linear systems, see \cite[Chapter~2, pp.~7--15]{FarinaRinaldi2000}.

\begin{lemma}[The heat matrix]\label{lem:heat-algebra}
Let $p$ satisfy \eqref{eq:heat-trace}.
\begin{enumerate}
\item The matrix $H$ is symmetric, and its off-diagonal entries are positive. For every $t\ge0$, the matrix $e^{tH}$ has nonnegative entries, and $h_i(t)\ge e^{-2p_it}>0$ for all $i$.
\item We have $d\le1\le s$ and $d\le\vartheta\le1$. The matrix $H$ is negative semidefinite, and its kernel is spanned by the vector $q=(q_1,\dots,q_N)^\T$. Every eigenvalue of the restriction of $-H$ to the orthogonal complement of $q$ lies in $[2d,2s]$.
\item There exists a positive measure $\rho$ on $[2d,2s]$ with total mass $1-\vartheta$ such that
\begin{equation}\label{eq:heat-spectral}
\bar h(t)=\vartheta+\int e^{-\lambda t}\,\rho(d\lambda),\qquad t\ge0 .
\end{equation}
In particular, $\bar h$ is completely monotone, $\bar h(0)=1$, $\vartheta\le \bar h(t)\le1$, and $\bar h(t)$ decreases to $\vartheta$ as $t\to\infty$. For every integer $j\ge1$ and all $0\le t_0\le t$ with $t>0$,
\begin{equation}\label{eq:heat-derivatives}
\begin{gathered}
0\le(-1)^j\bar h^{(j)}(t)\le(2s)^j\big(\bar h(t)-\vartheta\big),\qquad
(-1)^j\bar h^{(j)}(t)\le\Big(\frac{2j}{et}\Big)^j\big(\bar h(t/2)-\vartheta\big),\\
(-1)^j\bar h^{(j)}(t)\le e^{-2d(t-t_0)}(-1)^j\bar h^{(j)}(t_0).
\end{gathered}
\end{equation}
\item For all $t\ge0$ and $1\le i,j\le N$,
\begin{equation}\label{eq:heat-entries}
(e^{tH})_{ij}=e^{-2p_it}\delta_{ij}+\frac2N\int_0^te^{-2p_i(t-u)}h_j(u)\,du,
\end{equation}
and in particular
\begin{equation}\label{eq:heat-duhamel}
h_i(t)=e^{-2p_it}+2\int_0^te^{-2p_i(t-u)}\bar h(u)\,du .
\end{equation}
With $k(t)=N^{-1}\sum_ie^{-2p_it}$, we have $\bar h(t)=k(t)+2\int_0^tk(t-u)\bar h(u)\,du$.
\item For all $t\ge0$, we have $\sum_iq_ih_i(t)=N$.
\item For every complex $\zeta\notin\{0\}\cup[-2s,-2d]$, the matrix $\zeta I-H$ is invertible, $\mathsf G(\zeta)\ne1$, and
\begin{equation}\label{hi3-hot-renewal-transform}
\frac1N\mathbf 1^\T(\zeta I-H)^{-1}\mathbf 1=\frac\vartheta\zeta+\int\frac{\rho(d\lambda)}{\zeta+\lambda}=\frac{\mathsf G(\zeta)}{2\big(1-\mathsf G(\zeta)\big)},\qquad
1-\mathsf G(\zeta)=\frac\zeta2\,\mathsf S(\zeta).
\end{equation}
For real $\zeta>0$, these quantities are equal to $\widehat{\bar h}(\zeta)$.
\item For all $t\ge0$ and all $i$, we have $\sum_iv_i(t)=N$, $\sum_iq_ie_i(t)=0$, and
\begin{equation}\label{eq:heat-derivative-identity}
h_i'(t)=-2\bar h(t)e_i(t),\qquad \bar h'(t)=-\frac{2\bar h(t)}N\sum_{j=1}^Ne_j(t).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We prove the parts in order, except that the lower bound on $h_i(t)$ in the first part uses \eqref{eq:heat-duhamel}, whose proof does not use it.

\paragraph{Part 1.}
The off-diagonal entries of $H$ are equal to $2/N$. Since the diagonal entries of $H+2sI$ are $2(s-p_i)+2/N\ge0$, the matrix $H+2sI$ and all its powers have nonnegative entries. The expansion
\[
e^{tH}=e^{-2st}\sum_{n=0}^\infty\frac{t^n(H+2sI)^n}{n!}
\]
shows that $e^{tH}$ has nonnegative entries for $t\ge0$. In particular, $h(t)$ has nonnegative coordinates and $\bar h(t)\ge0$. The integral in \eqref{eq:heat-duhamel} is nonnegative, and $h_i(t)\ge e^{-2p_it}$.

\paragraph{Part 2.}
The numbers $q_i$ lie in $[1/s,1/d]$, and their average is one by \eqref{eq:heat-trace}. Hence $d\le1\le s$. By the Cauchy--Schwarz inequality, we have $N^2=(\sum_iq_i)^2\le N\sum_iq_i^2$, that is, $\vartheta\le1$. Also $\sum_iq_i^2\le d^{-1}\sum_iq_i=N/d$, that is, $\vartheta\ge d$. For $y\in\R^N$, we have
\begin{equation}\label{eq:heat-form}
-y^\T Hy=2\sum_ip_iy_i^2-\frac2N\Big(\sum_iy_i\Big)^2 .
\end{equation}
Writing $y_i=\sqrt{q_i}\cdot\sqrt{p_i}\,y_i$ and using the Cauchy--Schwarz inequality and \eqref{eq:heat-trace}, we find $(\sum_iy_i)^2\le\sum_iq_i\sum_ip_iy_i^2=N\sum_ip_iy_i^2$, with equality if and only if $(\sqrt{p_i}\,y_i)_i$ is proportional to $(\sqrt{q_i})_i$, that is, if and only if $y$ is proportional to $q$. We conclude that $-H$ is positive semidefinite and that $y^\T Hy=0$ only for $y\in\operatorname{span}(q)$. Every vector $y$ in the kernel satisfies $y^\T Hy=0$, and $(Hq)_i=-2+2N^{-1}\sum_jq_j=0$. Therefore the kernel is spanned by $q$. Since $H$ is symmetric and $Hq=0$, the orthogonal complement $q^\perp$ is invariant under $H$. Let $y\in q^\perp$. Using $p_iq_i=1$ and $\sum_iq_iy_i=0$, we find $\sum_iy_i=\sum_i(p_i-d)q_iy_i$, where the numbers $p_i-d$ are nonnegative. Then the Cauchy--Schwarz inequality implies that
\[
\Big(\sum_iy_i\Big)^2\le\sum_i(p_i-d)q_i^2\sum_i(p_i-d)y_i^2\le N\sum_i(p_i-d)y_i^2,
\]
where in the last step we used $\sum_i(p_i-d)q_i^2=N-dN/\vartheta\le N$. Inserting this bound into \eqref{eq:heat-form} gives $-y^\T Hy\ge2d|y|^2$. Also $-y^\T Hy\le2\sum_ip_iy_i^2\le2s|y|^2$. This shows that the eigenvalues of $-H$ on $q^\perp$ lie in $[2d,2s]$.

\paragraph{Part 3.}
By the second part, there exists an orthonormal basis $u_0,u_1,\dots,u_{N-1}$ of $\R^N$ with $u_0=q/|q|$ and $Hu_k=-\lambda_ku_k$, where $\lambda_0=0$ and $\lambda_k\in[2d,2s]$ for $k\ge1$. Then
\[
\bar h(t)=\frac1N\mathbf 1^\T e^{tH}\mathbf 1=\sum_{k=0}^{N-1}e^{-\lambda_kt}\,\frac{(\mathbf 1^\T u_k)^2}N .
\]
By \eqref{eq:heat-trace}, the term $k=0$ is $(\sum_iq_i)^2/(N\sum_iq_i^2)=\vartheta$. Let $\rho=\sum_{k\ge1}N^{-1}(\mathbf 1^\T u_k)^2\delta_{\lambda_k}$. Its mass is $N^{-1}|\mathbf 1|^2-\vartheta=1-\vartheta$ by Parseval's identity, and \eqref{eq:heat-spectral} holds. Differentiating the finite sum, we have $(-1)^j\bar h^{(j)}(t)=\int\lambda^je^{-\lambda t}\rho(d\lambda)\ge0$. In particular, $\bar h$ is completely monotone and decreases from $\bar h(0)=1$ to its limit $\vartheta$. For $\lambda\in[2d,2s]$, we have $\lambda^je^{-\lambda t}\le(2s)^je^{-\lambda t}$ and $\lambda^je^{-\lambda t}\le e^{-2d(t-t_0)}\lambda^je^{-\lambda t_0}$. Since $\sup_{x>0}x^je^{-xt/2}=(2j/(et))^j$, we also have $\lambda^je^{-\lambda t}\le(2j/(et))^je^{-\lambda t/2}$. Integrating these three inequalities against $\rho$ and recalling that $\int e^{-\lambda t}\rho(d\lambda)=\bar h(t)-\vartheta$, we obtain \eqref{eq:heat-derivatives}.

\paragraph{Part 4.}
Since $e^{tH}$ is symmetric, we have $\sum_k(e^{tH})_{kj}=(e^{tH}\mathbf 1)_j=h_j(t)$. The equation $\frac d{dt}e^{tH}=He^{tH}$ reads, entrywise,
\[
\frac d{dt}(e^{tH})_{ij}=-2p_i(e^{tH})_{ij}+\frac2N\sum_k(e^{tH})_{kj}=-2p_i(e^{tH})_{ij}+\frac2Nh_j(t),
\]
and the variation of constants formula with $(e^{0H})_{ij}=\delta_{ij}$ yields \eqref{eq:heat-entries}. Summing \eqref{eq:heat-entries} over $j$ gives \eqref{eq:heat-duhamel}, and averaging \eqref{eq:heat-duhamel} over $i$ gives the equation for $\bar h$.

\paragraph{Part 5.}
Since $Hq=0$, we have $e^{tH}q=q$. By the symmetry of $e^{tH}$, we find $\sum_iq_ih_i(t)=q^\T e^{tH}\mathbf 1=(e^{tH}q)^\T\mathbf 1=\sum_iq_i=N$.

\paragraph{Part 6.}
The eigenvalues of $\zeta I-H$ are $\zeta$ and $\zeta+\lambda_k$, $k\ge1$, which do not vanish for $\zeta\notin\{0\}\cup[-2s,-2d]$. Expanding $\mathbf 1$ in the basis of the third part gives the first identity in \eqref{hi3-hot-renewal-transform}. Let $y=(\zeta I-H)^{-1}\mathbf 1$ and $\bar y=N^{-1}\sum_iy_i$. The $i$th coordinate of $(\zeta I-H)y=\mathbf 1$ reads $(\zeta+2p_i)y_i-2\bar y=1$. Since $\zeta+2p_i\ne0$, we obtain $y_i=(1+2\bar y)/(\zeta+2p_i)$. Averaging over $i$, we find $\bar y=(1+2\bar y)\,\mathsf G(\zeta)/2$, that is,
\[
\bar y\big(1-\mathsf G(\zeta)\big)=\mathsf G(\zeta)/2 .
\]
If $\mathsf G(\zeta)=1$, this identity would read $0=1/2$. Therefore $\mathsf G(\zeta)\ne1$ and $\bar y=\mathsf G(\zeta)/(2(1-\mathsf G(\zeta)))$. By \eqref{eq:heat-trace}, $1-\mathsf G(\zeta)=N^{-1}\sum_i(q_i-(p_i+\zeta/2)^{-1})=(\zeta/2)\,\mathsf S(\zeta)$. For real $\zeta>0$, we have $\widehat{\bar h}(\zeta)=\vartheta/\zeta+\int\rho(d\lambda)/(\zeta+\lambda)$ by \eqref{eq:heat-spectral} and Fubini's theorem.

\paragraph{Part 7.}
We have $\sum_iv_i=\sum_ih_i/\bar h=N$ by \eqref{eq:heat-objects}, and $\sum_iq_ie_i=\sum_iv_i-\sum_iq_i=0$ by \eqref{eq:heat-trace}. The equation $h'=Hh$ reads $h_i'=-2p_ih_i+2\bar h=-2\bar h(p_iv_i-1)=-2\bar h\,e_i$. Averaging over $i$ gives the formula for $\bar h'$.
\end{proof}

The positivity in the first part holds more generally for the solutions of the linear system $y'=My$ for every real matrix $M$ with nonnegative off-diagonal entries: if $y(0)$ has nonnegative coordinates, then $y(t)=e^{tM}y(0)$ has nonnegative coordinates for all $t\ge0$. The proof is the same, with $H+2sI$ replaced by $M+\tau I$ for $\tau$ large. We use this in the proof of \cref{ht-covariance-system}.

\begin{remark}[Precisions and half-precisions]\label{rem:heat-conventions}
The critical sections use the half-precisions $r_i=p_i/2$. In terms of these, the trace condition \eqref{eq:heat-trace} and the heat matrix read
\begin{equation}\label{cd-heat-matrix}
\sum_{i=1}^N\frac1{2r_i}=N,\qquad H=-4\diag(r)+\frac2N\mathbf 1\mathbf 1^\T,\qquad h(t)=e^{tH}\mathbf 1,\qquad \sum_{j=1}^Nh_j(t)=N\bar h(t),
\end{equation}
and the matrix $-4\diag(r)+(2/N)\mathbf 1\mathbf 1^\T$ of the critical sections is the same matrix $H$. With $k(t)=N^{-1}\sum_ie^{-4r_it}$, the fourth and sixth parts of \cref{lem:heat-algebra} read $N\bar h=Nk+2k*(N\bar h)$ and, for $\zeta>0$,
\begin{equation}\label{cd-renewal-resolvent}
\widehat{N\bar h}(\zeta)=\frac{N\widehat k(\zeta)}{1-2\widehat k(\zeta)},\qquad
\widehat k(\zeta)=\frac1N\sum_{i=1}^N\frac1{\zeta+4r_i},\qquad
1-2\widehat k(\zeta)=\frac\zeta{2N}\sum_{i=1}^N\frac1{r_i(\zeta+4r_i)} .
\end{equation}
Indeed $2\widehat k(\zeta)=\mathsf G(\zeta)$ and $\mathsf S(\zeta)=N^{-1}\sum_i[r_i(\zeta+4r_i)]^{-1}$. \Cref{tab:heat-conventions} lists the two conventions side by side.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
 & precisions $p_i$ & half-precisions $r_i=p_i/2$\\
\midrule
trace condition & $\sum_ip_i^{-1}=N$ & $\sum_i(2r_i)^{-1}=N$\\
heat matrix $H$ & $-2\diag(p)+(2/N)\mathbf 1\mathbf 1^\T$ & $-4\diag(r)+(2/N)\mathbf 1\mathbf 1^\T$\\
kernel of $H$ & spanned by $(p_i^{-1})_i$ & spanned by $(r_i^{-1})_i$\\
decay in \eqref{eq:heat-entries} & $e^{-2p_it}$ & $e^{-4r_it}$\\
limit of $\sum_jh_j(t)$ & $N\vartheta=N^2/\sum_ip_i^{-2}$ & $4N^2/\sum_ir_i^{-2}$\\
\bottomrule
\end{tabular}
\caption{The heat matrix in terms of precisions and of half-precisions.}\label{tab:heat-conventions}
\end{table}

At low temperature the potential is written with the scaled eigenvalue gaps $a_i=c(\lambda_1-\lambda_i)/2$ of \eqref{eq:model-raw}, and $a_i=r_i-d/2$. More generally, for a real number $\tau$, the matrix built from the coefficients $r_i-\tau/2$ is $-4\diag(r_i-\tau/2)+(2/N)\mathbf 1\mathbf 1^\T=H+2\tau I$, and its exponential is $e^{2\tau t}e^{tH}$. For $\tau=d$, the zero eigenvalue of $H$ becomes the eigenvalue $2d$, and the exponential grows at rate $2d$ instead of converging.
\end{remark}

The next lemma expresses the information through the function $\bar h$ alone. This is how the information is computed in \cref{sec:hot-meso}.

\begin{lemma}[An exact formula for the information]\label{mc-exact-info}
Let $p$ satisfy \eqref{eq:heat-trace}. For every $t\ge0$,
\begin{equation}\label{mc-info-formula}
\cI_N(t)=\frac12\sum_{i=1}^Ne_i(t)^2=\frac{N\,\bar h''(2t)}{8\,\bar h(t)^2} .
\end{equation}
Moreover, there exists a finite positive measure $\rho$ supported on $[2d,\infty)$ such that
\begin{equation}\label{mc-positive-measure}
\bar h(t)=\vartheta+\int e^{-\lambda t}\,\rho(d\lambda),\qquad \rho([2d,\infty))=1-\vartheta .
\end{equation}
\end{lemma}

\begin{proof}
The measure $\rho$ of \cref{lem:heat-algebra} has the required properties. Since $H$ is symmetric and commutes with $e^{tH}$,
\[
\bar h''(2t)=\frac1N\mathbf 1^\T H^2e^{2tH}\mathbf 1=\frac1N\big(He^{tH}\mathbf 1\big)^\T\big(He^{tH}\mathbf 1\big)=\frac1N\big|Hh(t)\big|^2 .
\]
By \eqref{eq:heat-derivative-identity}, $(Hh(t))_i=h_i'(t)=-2\bar h(t)e_i(t)$. Inserting this into the last display gives $\bar h''(2t)=4\bar h(t)^2N^{-1}\sum_ie_i(t)^2=8\bar h(t)^2\cI_N(t)/N$, which is \eqref{mc-info-formula}.
\end{proof}

At high temperature the relevant times are of order $d^{-1}$, and the transient part of $\bar h$ is best viewed at that scale. The total mass of the measure $\mathfrak n_N$ below is $(1-\vartheta)/\sqrt d$, which need not stay bounded as $N\to\infty$.

\begin{lemma}[The transient spectral measure at the scale of the smallest precision]\label{lem:heat-rescaled}
Let $p$ satisfy \eqref{eq:heat-trace}, and let $\rho$ be the measure of \eqref{mc-positive-measure}. Let $\mathfrak n_N$ be $d^{-1/2}$ times the image of $\rho$ under the map $\lambda\mapsto\lambda/(2d)-1$; it is a finite positive measure on $[0,s/d-1]$. For $w\ge0$, let
\begin{equation}\label{mc-j-definitions}
f_N(w)=\frac{\bar h(w/d)}{\sqrt d},\qquad
j_N(w)=f_N(w)-\frac\vartheta{\sqrt d}=e^{-2w}\int e^{-2wx}\,\mathfrak n_N(dx).
\end{equation}
Then $f_N(w)$ decreases to $\vartheta/\sqrt d$ as $w\to\infty$. For every complex $\zeta\notin\{0\}\cup[-2s/d,-2]$, and in particular for every real $\zeta\in(-2,\infty)$ with $\zeta\ne0$,
\begin{equation}\label{mc-transform}
\int\frac{\mathfrak n_N(dx)}{\zeta+2+2x}=\frac{\sqrt d}{2\big(1-\mathsf G(d\zeta)\big)}-\frac{\sqrt d}2-\frac\vartheta{\sqrt d\,\zeta} .
\end{equation}
For real $\zeta>0$, the left side of \eqref{mc-transform} is $\widehat{j_N}(\zeta)$, and $\widehat{f_N}(\zeta)=\sqrt d/(2(1-\mathsf G(d\zeta)))-\sqrt d/2$.
\end{lemma}

\begin{proof}
The measure $\mathfrak n_N$ is supported in $[0,s/d-1]$ because $\rho$ is supported in $[2d,2s]$. By definition of $\mathfrak n_N$, we have $\int g(\lambda/(2d)-1)\,\rho(d\lambda)=\sqrt d\int g(x)\,\mathfrak n_N(dx)$ for every bounded measurable $g$. With $\lambda=2d(1+x)$, we find from \eqref{mc-positive-measure} that
\[
\bar h(w/d)-\vartheta=\int e^{-\lambda w/d}\rho(d\lambda)=\sqrt d\int e^{-2w(1+x)}\,\mathfrak n_N(dx),
\]
which is \eqref{mc-j-definitions}. By \cref{lem:heat-algebra}, $f_N$ decreases to $\vartheta/\sqrt d$. Let $\zeta\notin\{0\}\cup[-2s/d,-2]$. Then $d\zeta\notin\{0\}\cup[-2s,-2d]$, and
\[
\int\frac{\rho(d\lambda)}{d\zeta+\lambda}=\frac1d\int\frac{\rho(d\lambda)}{\zeta+\lambda/d}=\frac1{\sqrt d}\int\frac{\mathfrak n_N(dx)}{\zeta+2+2x} .
\]
Inserting this into \eqref{hi3-hot-renewal-transform} at $d\zeta$, multiplying by $\sqrt d$, and writing $\mathsf G/(2(1-\mathsf G))=1/(2(1-\mathsf G))-1/2$, we obtain \eqref{mc-transform}. For real $\zeta>0$, the substitution $t=w/d$ yields $\widehat{f_N}(\zeta)=\sqrt d\,\widehat{\bar h}(d\zeta)$, and the formula for $\widehat{f_N}$ follows from the sixth part of \cref{lem:heat-algebra}. Finally, $\widehat{j_N}(\zeta)=\int\mathfrak n_N(dx)/(\zeta+2+2x)$ by Fubini's theorem.
\end{proof}

\section{The covariance evolution and the Bingham comparison law}\label{sec:heat-covariance}

Let $A$ be a real symmetric matrix with eigenvalues $\alpha_1\ge\dots\ge\alpha_N$. We work in its eigencoordinates, in which $A=\diag(\alpha_1,\dots,\alpha_N)$, and we let $z$ be its Lagrange multiplier and $p_i=z-\alpha_i$ its precisions (\cref{def:model-multiplier}). Then $p$ satisfies \eqref{eq:heat-trace}, and $d=p_1\le p_2\le\dots\le p_N=s$. All notation of this section refers to this sequence $p$.

\begin{definition}[Covariance evolution and Bingham comparison law]\label{def:heat-covariance}
Let $m(t)\in\R^N$ be the solution of the linear system
\begin{equation}\label{ht-covariance-ode}
m_i'(t)=2\alpha_im_i(t)+\frac2N\sum_{j=1}^Nm_j(t),\qquad m_i(0)=1,\qquad\text{and let}\quad v_i(t)=\frac{Nm_i(t)}{\sum_jm_j(t)} .
\end{equation}
We define the moving multiplier $z(t)$, the coefficients $b_i(t)$, the matrix $B_t$, and the Bingham comparison law $\mu_t$ by
\begin{equation}\label{ht-bingham-proxy-definition}
\begin{gathered}
z(t)=1+\frac1N\sum_{i=1}^N\alpha_iv_i(t),\qquad b_i(t)=z(t)-\frac1{v_i(t)},\qquad B_t=\diag\big(b_i(t)\big),\\
\mu_t(dx)=\frac{e^{x^\T B_tx/2}\,\nu_N(dx)}{\int_{S_N}e^{y^\T B_ty/2}\,\nu_N(dy)} .
\end{gathered}
\end{equation}
We call $v(t)$ the covariance evolution of $A$.
\end{definition}

The matrix of \eqref{ht-covariance-ode} is $2\diag(\alpha)+(2/N)\mathbf 1\mathbf 1^\T=H+2zI$, so that $m(t)=e^{2zt}h(t)$. By \cref{lem:heat-algebra}, $m(t)$ has positive coordinates, and $v_i(t)=h_i(t)/\bar h(t)$ agrees with \eqref{eq:heat-errors}. In particular, $e_i(t)=v_i(t)/q_i-1$ and $\cI_N(t)$ are the relative errors and the information of the covariance evolution. On $S_N$ we have $x^\T B_tx/2=Nz(t)/2-\sum_ix_i^2/(2v_i(t))$. Since $\sum_iv_i(t)=N$, the second part of \cref{prop:cond-bingham} implies that $\mu_t=\mu_{v(t)}$ is the Gaussian law with variances $v_i(t)$ conditioned on $S_N$.

The covariance evolution has the following interpretation. Consider the linear system $dx_i=(\alpha_i-z(t))x_i\,dt+\sqrt2\,d\mathcal B_i(t)$, driven by independent standard Brownian motions $\mathcal B_i$ and started from independent standard Gaussian values, where $z(t)$ is chosen so that $\E|x(t)|^2=N$ for all $t$. The variances $\E x_i(t)^2$ then solve $v_i'=2+2(\alpha_i-z(t))v_i$, and the constraint forces $z(t)=1+N^{-1}\sum_i\alpha_iv_i(t)$; this is the system \eqref{ht-covariance-identities} below. In this system the spherical constraint holds only in expectation. For the spherical Sherrington--Kirkpatrick model, Cugliandolo and Dean solved this system in the limit $N\to\infty$ by diagonalizing the interaction matrix \cite[(II.2)--(II.4)]{CugliandoloDean1995}, and they reduced the multiplier to a scalar Volterra equation \cite[(II.6)--(II.7)]{CugliandoloDean1995}; see also \cite[Section~II, (2)--(6)]{ZippoldKuhnHorner2000}.
In our notation, the function $e^{2zt}\bar h(t)=N^{-1}\sum_jm_j(t)$ is equal to $\exp(2\int_0^tz(u)\,du)$, by \eqref{eq:heat-derivative-identity} and the identity $N^{-1}\sum_je_j(t)=z-z(t)$, and averaging the variation of constants formula for \eqref{ht-covariance-ode} shows that it solves
\[
e^{2zt}\bar h(t)=\frac1N\sum_ie^{2\alpha_it}+2\int_0^t\Big(\frac1N\sum_ie^{2\alpha_i(t-u)}\Big)e^{2zu}\bar h(u)\,du .
\]
This is the finite-dimensional form of the Volterra equation of Cugliandolo and Dean, at temperature one, with unit initial variances, and with the average over the spectrum taken with respect to the empirical spectral measure of $A$. What we add is the comparison of the Bingham comparison law $\mu_t$ with the time-$t$ law of the diffusion on $S_N$, which is carried out in \cref{sec:comparison}.

\begin{lemma}[Positive covariance evolution and uniform variance bounds]\label{ht-covariance-system}
All $m_i(t)$ are positive, $\sum_iv_i(t)=N$, and, for all $t\ge0$,
\begin{equation}\label{ht-covariance-identities}
v_i'=2+2\big(\alpha_i-z(t)\big)v_i,\qquad
b_i'=z'(t)+\frac{2(\alpha_i-b_i)}{v_i},\qquad
\sum_{i=1}^N\big(\alpha_i-b_i(t)\big)v_i(t)=0 .
\end{equation}
With $q_i=(z-\alpha_i)^{-1}$, $d=z-\alpha_1$, and $s=z-\alpha_N$, we have, for all $t\ge0$ and all $i$,
\begin{equation}\label{ht-covariance-variance-range}
\frac1s\le v_i(t)\le\frac1d,\qquad
|v_i(t)-q_i|\le\frac{s-d}{d^2}\,e^{-2dt} .
\end{equation}
If $\|A\|\le M$, then, uniformly in $t\ge0$,
\begin{equation}\label{ht-covariance-field-relaxation}
\|B_t\|\le2+3M,\qquad
\|A-B_t\|\le C_Md^{-1}e^{-2dt},\qquad
|z(t)-z|\le(1+2M)\,d^{-1}e^{-2dt},
\end{equation}
where $C_M=4M(1+M)$. Moreover, $\mu_0=\nu_N$, and $\mu_t\to\pi_A$ in total variation as $t\to\infty$, for fixed $N$ and $A$.
\end{lemma}

\begin{proof}
The proof has five steps: the identities \eqref{ht-covariance-identities}, a transformed linear system and the decay of its oscillation, the range of $v_i$, the bounds on $z(t)$ and $B_t$, and the values at $t=0$ and $t=\infty$.

\paragraph{Step 1: identities.}
We showed above that $m_i(t)>0$. Let $\Lambda(t)=N^{-1}\sum_jm_j(t)$. By \eqref{ht-covariance-ode}, $\Lambda'=N^{-1}\sum_j(2\alpha_jm_j+2\Lambda)=2\Lambda\big(1+N^{-1}\sum_j\alpha_jv_j\big)=2z(t)\Lambda$. Using $v_i=m_i/\Lambda$, we find
\[
v_i'=\frac{m_i'}\Lambda-\frac{m_i\Lambda'}{\Lambda^2}=2\alpha_iv_i+2-2z(t)v_i,
\]
which is the first identity in \eqref{ht-covariance-identities}. Also, $\sum_iv_i=N$ by definition. Differentiating $b_i=z(t)-v_i^{-1}$ and using the first identity, we obtain
\[
b_i'=z'(t)+\frac{v_i'}{v_i^2}=z'(t)+\frac2{v_i}\Big(\frac1{v_i}+\alpha_i-z(t)\Big)=z'(t)+\frac{2(\alpha_i-b_i)}{v_i} .
\]
Finally, $\sum_i(\alpha_i-b_i)v_i=\sum_i\alpha_iv_i-z(t)\sum_iv_i+N=N(z(t)-1)-Nz(t)+N=0$.

\paragraph{Step 2: a transformed system.}
Let $w_i(t)=p_ih_i(t)=e^{-2zt}m_i(t)/q_i$. Recall that $h_i'=-2p_ih_i+2\bar h$ and $\bar h=N^{-1}\sum_ih_i$. Multiplying by $p_i$, we find
\begin{equation}\label{ht-transformed-markov-system}
w_i'=2p_i\big(\bar h-w_i\big),\qquad w_i(0)=p_i,\qquad \bar h=\frac1N\sum_{i=1}^Nq_iw_i,\qquad v_i=\frac{q_iw_i}{\bar h} .
\end{equation}
Note that $\bar h(t)$ is an average of the numbers $w_i(t)$ with positive weights $q_i/N$ that sum to one. In particular, $\bar h(t)$ lies between $\underline w(t)=\min_iw_i(t)$ and $\overline w(t)=\max_iw_i(t)$. We claim that
\begin{equation}\label{ht-markov-oscillation}
\osc w(t)=\overline w(t)-\underline w(t)\le(s-d)\,e^{-2dt},\qquad t\ge0 .
\end{equation}
Fix $t$. By continuity, for small $\eps>0$ the maximum of $w_j(t+\eps)$ over $j$ is attained at an index $j$ that maximizes $w_j(t)$. It follows that the right derivative of $\overline w$ at $t$ exists and equals $\max\{w_i'(t):w_i(t)=\overline w(t)\}$. For such $i$, we have $w_i'(t)=2p_i(\bar h-\overline w)\le2d(\bar h-\overline w)$, since $\bar h-\overline w\le0$ and $p_i\ge d$. In the same way, the right derivative of $\underline w$ is at least $2d(\bar h-\underline w)$. Subtracting, we find that the right derivative of $\osc w$ is at most $-2d\osc w$. A continuous function whose right derivative exists everywhere and is nonpositive is nonincreasing. We conclude that $e^{2dt}\osc w(t)$ is nonincreasing, and \eqref{ht-markov-oscillation} follows from $\osc w(0)=s-d$. The same argument shows that $\overline w$ is nonincreasing and $\underline w$ is nondecreasing; in particular, $w_i(t)\in[d,s]$ for all $i$ and $t$.

By \cref{lem:heat-algebra}, we have $\bar h(t)\ge\vartheta\ge d$. Using also $q_i\le1/d$, we obtain
\[
|v_i-q_i|=\frac{q_i|w_i-\bar h|}{\bar h}\le\frac{\osc w}{d^2}\le\frac{s-d}{d^2}\,e^{-2dt},
\]
which is the second bound in \eqref{ht-covariance-variance-range}.

\paragraph{Step 3: the range of $v_i$.}
The right side of \eqref{eq:heat-duhamel} is a nonincreasing function of $p_i$, because $\bar h\ge0$. Then $v_1(t)\ge v_2(t)\ge\dots\ge v_N(t)$, and it suffices to show $v_1\le1/d$ and $v_N\ge1/s$.

For the upper bound, let $k_i=w_i-w_1$ for $2\le i\le N$. We have $\bar h-w_1=N^{-1}\sum_jq_j(w_j-w_1)=N^{-1}\sum_{j\ge2}q_jk_j$, and \eqref{ht-transformed-markov-system} yields
\[
k_i'=2p_i(\bar h-w_i)-2d(\bar h-w_1)=\frac{2(p_i-d)}N\sum_{j\ge2}q_jk_j-2p_ik_i,\qquad k_i(0)=p_i-d\ge0 .
\]
This is a linear system whose matrix has the nonnegative off-diagonal entries $2(p_i-d)q_j/N$. As noted after \cref{lem:heat-algebra}, its solution stays nonnegative, since it starts from nonnegative values. Thus $w_1=\underline w\le \bar h$, and $v_1=q_1w_1/\bar h\le q_1=1/d$.

For the lower bound, \eqref{eq:heat-duhamel} with $p_N=s$ implies that
\[
w_N(t)=se^{-2st}+2s\int_0^te^{-2s(t-u)}\bar h(u)\,du\ge se^{-2st}+\bar h(t)\big(1-e^{-2st}\big)\ge \bar h(t),
\]
where we used that $\bar h$ is nonincreasing and $s\ge1\ge \bar h(t)$ (\cref{lem:heat-algebra}). We conclude that $v_N=q_Nw_N/\bar h\ge q_N=1/s$. This proves the first bound in \eqref{ht-covariance-variance-range}.

\paragraph{Step 4: the multiplier and the quadratic coefficient matrix.}
Let $w_{\mathrm{av}}=N^{-1}\sum_iw_i$. Since $N^{-1}\sum_ip_iv_i=w_{\mathrm{av}}/\bar h$ and $N^{-1}\sum_ip_iv_i=z-N^{-1}\sum_i\alpha_iv_i=z-z(t)+1$, we have
\begin{equation}\label{eq:heat-multiplier-identity}
z(t)-z=\frac{\bar h-w_{\mathrm{av}}}{\bar h},\qquad v_i^{-1}-p_i=\frac{\bar h-w_i}{\bar h\,v_i},
\end{equation}
where the second identity follows from $v_i=q_iw_i/\bar h$. Both $\bar h$ and $w_{\mathrm{av}}$ lie between $\underline w$ and $\overline w$. Since also $v_i\ge1/s$, we conclude that
\begin{equation}\label{eq:heat-field-bounds}
|z(t)-z|\le\frac{\osc w(t)}{\bar h(t)},\qquad |v_i^{-1}-p_i|\le\frac{s\osc w(t)}{\bar h(t)},\qquad
\|A-B_t\|\le\frac{(1+s)\osc w(t)}{\bar h(t)},
\end{equation}
where for the last bound we used $\alpha_i-b_i=(v_i^{-1}-p_i)-(z(t)-z)$. Suppose now that $\|A\|\le M$. Then $s-d=\alpha_1-\alpha_N\le2M$ and, since $d\le1$, also $s\le1+2M$. By \eqref{ht-markov-oscillation} and $\bar h\ge d$, we have $|z(t)-z|\le2Md^{-1}e^{-2dt}$ and $\|A-B_t\|\le(2+2M)2Md^{-1}e^{-2dt}$, which are the last two bounds in \eqref{ht-covariance-field-relaxation}. Also $|z(t)|\le1+MN^{-1}\sum_iv_i=1+M$ and $v_i^{-1}\le s\le1+2M$, so that $\|B_t\|=\max_i|b_i(t)|\le2+3M$.

\paragraph{Step 5: the endpoints.}
At $t=0$, $v_i(0)=1$ and $b_i(0)=z(0)-1=N^{-1}\Tr A$ for all $i$. The density of $\mu_0$ with respect to $\nu_N$ is then constant on $S_N$, and $\mu_0=\nu_N$. As $t\to\infty$, we have $b_i(t)\to\alpha_i$ by \eqref{ht-covariance-variance-range} and \eqref{eq:heat-field-bounds}. Then the densities of $\mu_t$ with respect to $\nu_N$ converge uniformly on $S_N$ to that of $\pi_A$, and the total variation distance, which is half the $L^1(\nu_N)$ distance of the densities, tends to zero.
\end{proof}

For the model $A=cW_N$, where $\alpha_i=c\lambda_i$, the first identity in \eqref{ht-covariance-identities} shows that $v$ solves the system \eqref{eq:intro-covariance} of the introduction. Its right side is a polynomial in $v$, and in particular locally Lipschitz. Therefore $v$ is the unique solution of that system, and the two definitions agree.

The proof of \cref{ht-covariance-system} contains a conserved quantity and a more precise form of the bounds on $z(t)-z$ and $A-B_t$, which we record separately.

\begin{lemma}[A conserved quantity and the weight of the zero eigenvalue]\label{ht-effective-normalization}
For the covariance evolution of \cref{def:heat-covariance}, let $w_i(t)=p_ih_i(t)=e^{-2zt}m_i(t)/q_i$; then $\bar h(t)=N^{-1}\sum_iq_iw_i(t)$. For all $t\ge0$,
\begin{equation}\label{ht-effective-normalization-bound}
\sum_{i=1}^Nq_i^2w_i(t)=N,\qquad 1\ge \bar h(t)\ge\vartheta,\qquad \bar h(t)\longrightarrow\vartheta\quad(t\to\infty).
\end{equation}
Moreover, with $\Omega_t=(s-d)e^{-2dt}$,
\begin{equation}\label{ht-effective-field-relaxation}
\osc w(t)\le\Omega_t,\qquad |z(t)-z|\le\frac{\Omega_t}{\bar h(t)},\qquad \|A-B_t\|\le\frac{(1+s)\,\Omega_t}{\bar h(t)} .
\end{equation}
\end{lemma}

\begin{proof}
By the fifth part of \cref{lem:heat-algebra}, we have $\sum_iq_i^2w_i=\sum_iq_ih_i=N$, and the remaining assertions of \eqref{ht-effective-normalization-bound} are contained in the third part of that lemma. The bounds \eqref{ht-effective-field-relaxation} are \eqref{ht-markov-oscillation} and \eqref{eq:heat-field-bounds}.
\end{proof}

Note that $\vartheta$ is the long-time limit of $\bar h$, not a rate of decay. The decay of $\bar h$ towards $\vartheta$ is governed by the spectral measure $\rho$ on $[2d,2s]$. Under the hypothesis \eqref{hi3-indexed-geometry} of the next subsection, \cref{hi3-finite-heat} shows that $\bar h(t)$ is comparable to $(1+t)^{-1/2}$ for $0\le t\le d^{-1}$ and to $\sqrt d$ for $t\ge d^{-1}$, with constants depending only on the constant $K$ in \eqref{hi3-indexed-geometry}.

\begin{remark}[The variances are not second moments]\label{rem:heat-not-moments}
The Bingham comparison law $\mu_t$ is an explicit comparison law. In general, it is not equal to the time-$t$ law $\nu_NP^A_t$ of the diffusion, since the dynamics does not preserve the family of Bingham laws; the two laws agree at $t=0$, and for all $t$ when $A$ is a multiple of the identity. The numbers $v_i(t)$ are the variances of the Gaussian law that is conditioned on $S_N$ to obtain $\mu_t$. In general, they are equal neither to the second moments $\mu_t(x_i^2)$ nor to the second moments of the time-$t$ law, and in general $q_i$ is not equal to $\pi_A(x_i^2)$. The difference is already visible in the first derivative at $t=0$. On $S_N$ we have
\[
L_Ax_i^2=2+2(\alpha_i-1)x_i^2-\frac2N\,x_i^2\,x^\T Ax,
\]
and under $\nu_N$ we have $\int x_i^2x_j^2\,d\nu_N=N(1+2\delta_{ij})/(N+2)$. With $\bar\alpha=N^{-1}\Tr A$, we find
\[
\frac d{dt}\Big|_{t=0}\int x_i^2\,d(\nu_NP^A_t)=\int L_Ax_i^2\,d\nu_N=\frac{2N}{N+2}\,(\alpha_i-\bar\alpha),
\qquad
v_i'(0)=2(\alpha_i-\bar\alpha),
\]
so the two vectors of initial derivatives differ unless $A$ is a multiple of the identity. For a general nonscalar $A$, the equations for the second moments of the coordinates under the time-$t$ law involve mixed fourth moments, since $L_Ax_i^2$ contains the term $x_i^2x^\T Ax$. Our use of $\mu_t$ in \cref{sec:comparison} does not require any identification of moments: it compares the two laws through the forward equation.
\end{remark}

\section{Estimates under two-sided precision-spacing bounds}\label{sec:heat-hot}

In this subsection we fix $K\ge1$ and assume the following two-sided precision-spacing bounds with constant $K$:
\begin{equation}\label{hi3-indexed-geometry}
\begin{gathered}
0<d\le1,\qquad p_1=d,\qquad \frac1K\Big(\frac{i-1}N\Big)^{2/3}\le p_i-d\le K\Big(\frac{i-1}N\Big)^{2/3}\quad(2\le i\le N),\\
\sum_{i=1}^N\frac1{p_i}=N,\qquad Nd^{3/2}\ge1 .
\end{gathered}
\end{equation}
In particular, $d=\min_ip_i$ and $s\le d+K\le1+K$. Constants denoted $C_K$ or $c_K$ are positive and depend only on $K$; their values may change from line to line. For positive $X,Y$, we write $X\asymp_KY$ if $c_KY\le X\le C_KY$. We abbreviate
\begin{equation}\label{eq:heat-envelope}
\mathsf a(t)=\sqrt d+(1+t)^{-1/2},\qquad t\ge0 .
\end{equation}
We use the following elementary properties of $\mathsf a$: it is decreasing, $\mathsf a(t/2)\le\sqrt2\,\mathsf a(t)$, $\int_0^t\mathsf a(u)\,du\le\sqrt d\,t+2\sqrt t$, $\mathsf a(t)\le3(1+t)^{-1/2}$ for $t\le d^{-1}$, and $\mathsf a(t)\le2\sqrt d$ for $t\ge d^{-1}$.

\begin{remark}[Precision-spacing bounds and the order of the coordinates]\label{rem:heat-hot-hypothesis}
The hypothesis does not depend on the order of the indices $i\ge2$, in the following sense. Let $g_1=0$ and $g_i=p_i-d$, and let $g_{(1)}\le\dots\le g_{(N)}$ be the increasing rearrangement. The bounds in \eqref{hi3-indexed-geometry} increase with $i$. Thus the $i$ numbers $g_1,\dots,g_i$ are at most $K((i-1)/N)^{2/3}$, which implies that $g_{(i)}\le K((i-1)/N)^{2/3}$. The $N-i+1$ numbers $g_j$ with $j\ge i$ are at least $K^{-1}((i-1)/N)^{2/3}$; at most $i-1$ of the $g_j$ are smaller, and $g_{(i)}\ge K^{-1}((i-1)/N)^{2/3}$. Hence the increasing rearrangement of $p$ satisfies \eqref{hi3-indexed-geometry} with the same $K$. For the model at fixed high temperature and in the approach to the critical temperature from above, $p_i-d=c(\lambda_1-\lambda_i)$, and \eqref{hi3-indexed-geometry} holds at every fixed confidence in the sense of \cref{sec:model-quantifiers}, with $K$ depending on the confidence (and on $c$ at fixed temperature), by \cref{sp-fixed-confidence-geometry,sp-canonical-saddle}. This is checked in \cref{sec:hot-fixed,sec:hot-meso}.
\end{remark}

\begin{lemma}[Bounds on $\bar h$ under precision-spacing bounds]\label{hi3-finite-heat}
Assume \eqref{hi3-indexed-geometry}. Then, for all $t\ge0$,
\begin{equation}\label{hi3-all-time-heat}
\vartheta\asymp_K\sqrt d,\qquad \bar h(t)\asymp_K\sqrt d+(1+t)^{-1/2}=\mathsf a(t).
\end{equation}
Moreover, $\bar h$ is completely monotone and has the representation
\begin{equation}\label{hi3-positive-transient}
\bar h(t)=\vartheta+\int_{[2d,\infty)}e^{-\lambda t}\,\rho(d\lambda),\qquad \rho\ge0,\qquad \rho([2d,\infty))=1-\vartheta .
\end{equation}
\end{lemma}

\begin{proof}
The representation \eqref{hi3-positive-transient} and complete monotonicity are the third part of \cref{lem:heat-algebra}. It remains to prove \eqref{hi3-all-time-heat}. The proof has four steps: a bound on the sum $\mathsf S$ of \eqref{eq:heat-GS}, from which $\vartheta\asymp_K\sqrt d$ follows; bounds on the Laplace transform of $\bar h$; the upper bound on $\bar h$; and the lower bound on $\bar h$.

\paragraph{Step 1: a rational sum.}
We show that, for $0\le\zeta\le1$,
\begin{equation}\label{hi3-rational-sum}
\mathsf S(\zeta)=\frac1N\sum_{i=1}^N\frac1{p_i(p_i+\zeta/2)}\asymp_K\frac1{\sqrt d+\sqrt{d+\zeta}} .
\end{equation}
Let $d_\zeta=d+\zeta/2$, and let $\phi(x)=[(d+x)(d_\zeta+x)]^{-1}$ for $x\ge0$, a decreasing function. For $i\ge2$ and $y_i=(i-1)/N$, we have $\phi(Ky_i^{2/3})\le[p_i(p_i+\zeta/2)]^{-1}\le\phi(K^{-1}y_i^{2/3})$ by \eqref{hi3-indexed-geometry}. For a decreasing function $g$ on $[0,1]$, we have
\[
\int_{1/N}^1g(y)\,dy\le\frac1N\sum_{j=1}^{N-1}g(j/N)\le\int_0^1g(y)\,dy,\qquad \int_0^{1/N}g(y)\,dy\le\frac{g(0)}N .
\]
The summand $i=1$ in \eqref{hi3-rational-sum} equals $\phi(0)/N=(Ndd_\zeta)^{-1}$. Applying these inequalities to $g(y)=\phi(Ky^{2/3})$ and to $g(y)=\phi(K^{-1}y^{2/3})$, we obtain
\begin{equation}\label{eq:heat-rational-sandwich}
I_K\le\mathsf S(\zeta)\le I_{K^{-1}}+\frac1{Ndd_\zeta},\qquad
I_L=\int_0^1\phi(Ly^{2/3})\,dy=\frac3{2L^{3/2}}\int_0^L\frac{\sqrt x\,dx}{(d+x)(d_\zeta+x)},
\end{equation}
where we substituted $x=Ly^{2/3}$. The substitution $x=y^2$ and partial fractions give, for $d\ne d_\zeta$, and by continuity also for $d=d_\zeta$,
\begin{equation}\label{eq:heat-sqrt-integral}
\int_0^\infty\frac{\sqrt x\,dx}{(x+d)(x+d_\zeta)}=\frac\pi{\sqrt d+\sqrt{d_\zeta}} .
\end{equation}
Since $d_\zeta\le d+\zeta\le2d_\zeta$, we have $\sqrt d+\sqrt{d_\zeta}\le\sqrt d+\sqrt{d+\zeta}\le\sqrt2(\sqrt d+\sqrt{d_\zeta})$. It therefore suffices to prove \eqref{hi3-rational-sum} with $d_\zeta$ in place of $d+\zeta$.

For the upper bound, we have $I_{K^{-1}}\le\frac32K^{3/2}\pi(\sqrt d+\sqrt{d_\zeta})^{-1}$ by \eqref{eq:heat-sqrt-integral}. For the summand $i=1$, we use $Nd^{3/2}\ge1$ and $d\le d_\zeta$ to find
\[
\frac1{Ndd_\zeta}=\frac1{Nd^{3/2}}\cdot\frac{\sqrt d}{d_\zeta}\le\frac{\sqrt d}{d_\zeta}=\frac1{\sqrt d+\sqrt{d_\zeta}}\Big(\frac d{d_\zeta}+\sqrt{\frac d{d_\zeta}}\Big)\le\frac2{\sqrt d+\sqrt{d_\zeta}} .
\]
For the lower bound, we bound $I_K$ from below. If $2d_\zeta\le K$, we restrict the integral in \eqref{eq:heat-rational-sandwich} to $[d_\zeta,2d_\zeta]$, where $\sqrt x\ge\sqrt{d_\zeta}$, $d+x\le3d_\zeta$, and $d_\zeta+x\le3d_\zeta$. This gives
\[
\int_0^K\frac{\sqrt x\,dx}{(d+x)(d_\zeta+x)}\ge d_\zeta\cdot\frac{\sqrt{d_\zeta}}{9d_\zeta^2}=\frac1{9\sqrt{d_\zeta}}\ge\frac1{9(\sqrt d+\sqrt{d_\zeta})} .
\]
If $2d_\zeta>K$, then $d_\zeta\ge1/2$ (since $K\ge1$) and $d_\zeta\le3/2$. Restricting the integral to $[K/4,K/2]$, we find that it is at least a positive constant depending only on $K$, while $(\sqrt d+\sqrt{d_\zeta})^{-1}\le\sqrt2$. In both cases, $I_K\ge c_K(\sqrt d+\sqrt{d_\zeta})^{-1}$, which completes the proof of \eqref{hi3-rational-sum}. At $\zeta=0$, we have $\mathsf S(0)=N^{-1}\sum_iq_i^2=1/\vartheta$, and \eqref{hi3-rational-sum} implies that $\vartheta\asymp_K\sqrt d$.

\paragraph{Step 2: the Laplace transform.}
Let $0<\zeta\le1$. By \eqref{hi3-hot-renewal-transform}, $\widehat{\bar h}(\zeta)=\mathsf G(\zeta)/(\zeta\,\mathsf S(\zeta))$. We have $\mathsf G(\zeta)\le\mathsf G(0)=1$ and $\mathsf G(\zeta)\ge(1+K+1/2)^{-1}$, since $p_i\le1+K$. Using \eqref{hi3-rational-sum} and $\sqrt d+\sqrt{d+\zeta}\asymp\sqrt d+\sqrt\zeta$, we obtain
\begin{equation}\label{hi3-transform-bounds}
\widehat{\bar h}(\zeta)\asymp_K\frac{\sqrt d+\sqrt{d+\zeta}}\zeta\asymp_K\frac{\sqrt d+\sqrt\zeta}\zeta,\qquad0<\zeta\le1 .
\end{equation}

\paragraph{Step 3: the upper bound.}
Since $\bar h$ is nonincreasing and nonnegative, for every $t>0$,
\[
\widehat{\bar h}(1/t)\ge\int_0^te^{-u/t}\bar h(u)\,du\ge e^{-1}t\,\bar h(t) .
\]
For $t\ge1$, \eqref{hi3-transform-bounds} with $\zeta=1/t$ gives $\bar h(t)\le e\,t^{-1}\widehat{\bar h}(1/t)\le C_K(\sqrt d+t^{-1/2})\le C_K\mathsf a(t)$. For $t\le1$, we have $\bar h(t)\le1\le\sqrt2\,\mathsf a(t)$. Thus $\bar h(t)\le C_1\mathsf a(t)$ for all $t\ge0$, for a constant $C_1=C_1(K)$.

\paragraph{Step 4: the lower bound.}
By \eqref{hi3-transform-bounds}, there exists $c_1=c_1(K)>0$ such that $\widehat{\bar h}(1/t)\ge c_1\sqrt t$ for $t\ge1$. Fix $\eps=\eps(K)\in(0,1)$ such that $C_1(\eps+2\sqrt\eps)\le c_1/2$, and let $1\le t\le d^{-1}$. Using Step~3 and $\sqrt d\,t\le\sqrt t$, we have
\[
\int_0^{\eps t}e^{-u/t}\bar h(u)\,du\le C_1\int_0^{\eps t}\mathsf a(u)\,du\le C_1\big(\sqrt d\,\eps t+2\sqrt{\eps t}\big)\le C_1(\eps+2\sqrt\eps)\sqrt t\le\frac{c_1}2\sqrt t .
\]
Since $\bar h$ is nonincreasing, the remaining part of the integral defining $\widehat{\bar h}(1/t)$ is at most $\bar h(\eps t)\int_0^\infty e^{-u/t}\,du=t\bar h(\eps t)$. Then $t\bar h(\eps t)\ge(c_1/2)\sqrt t$, that is, $\bar h(v)\ge(c_1\sqrt\eps/2)v^{-1/2}$ for $v=\eps t\in[\eps,\eps/d]$. On this interval, we have $\sqrt d\le\sqrt{\eps/v}$ and hence $\mathsf a(v)\le(1+\eps^{-1/2})v^{-1/2}$. Then $\bar h(v)\ge c_K\mathsf a(v)$ for $\eps\le v\le\eps/d$. For $0\le v\le\eps$, we have $\bar h(v)\ge e^{-2sv}\ge e^{-2(1+K)}$ by the first part of \cref{lem:heat-algebra}, while $\mathsf a(v)\le2$. For $v\ge\eps/d$, we have $\bar h(v)\ge\vartheta\ge c_K\sqrt d$ by Step~1, while $\mathsf a(v)\le(1+\eps^{-1/2})\sqrt d$. The three intervals cover $[0,\infty)$, since $d\le1$. This proves the lower bound in \eqref{hi3-all-time-heat}.
\end{proof}

\begin{lemma}[The coordinates of the heat vector]\label{iw-all-time-heat}
Assume \eqref{hi3-indexed-geometry}. Uniformly for every $t\ge0$ and $1\le i\le N$,
\[
\bar h(t)\asymp_K\mathsf a(t),\qquad h_i(t)\asymp_K\mathsf a(t)\,\frac{1+t}{1+p_it},\qquad \max_jh_j(t)\le\frac{C_K}{\sqrt d} .
\]
Moreover, for every nonzero $y\in[0,\infty)^N$,
\begin{equation}\label{iw-backward-ratio}
\max_jh_j(L-u)\,\frac{h(u)^\T y}{h(L)^\T y}\le C_K\,\frac{\mathsf a(u)}d,\qquad0\le u\le L<\infty .
\end{equation}
\end{lemma}

\begin{proof}
The bound on $\bar h$ is \cref{hi3-finite-heat}. We use \eqref{eq:heat-duhamel}, $h_i(t)=e^{-2p_it}+2\int_0^te^{-2p_i(t-u)}\bar h(u)\,du$, and recall that $p_i\le1+K$.

For $t\le1$, we have $e^{-2(1+K)}\le h_i(t)\le1+2t\le3$, since $\bar h\le1$, while $1/(2(2+K))\le\mathsf a(t)(1+t)/(1+p_it)\le4$. This proves the bounds on $h_i$ for $t\le1$. Let $t\ge1$. For the lower bound, we keep only the integral over $[t/2,t]$, where $\bar h(u)\ge \bar h(t)$:
\[
h_i(t)\ge2\bar h(t)\int_0^{t/2}e^{-2p_iv}\,dv=\bar h(t)\,\frac{1-e^{-p_it}}{p_i}\ge \bar h(t)\,\frac t{1+p_it}\ge c_K\mathsf a(t)\,\frac{1+t}{1+p_it},
\]
where we used $1-e^{-x}\ge x/(1+x)$ and $t\ge(1+t)/2$. For the upper bound, on $[t/2,t]$ we use $\bar h(u)\le C_K\mathsf a(t/2)\le C_K\mathsf a(t)$ and $2\int_0^{t/2}e^{-2p_iv}\,dv\le\min\{t,p_i^{-1}\}\le2t/(1+p_it)$. On $[0,t/2]$ we use $e^{-2p_i(t-u)}\le e^{-p_it}\le(1+p_it)^{-1}$ and $\int_0^{t/2}\bar h\le C_K(\sqrt d\,t+\sqrt t)\le C_K\mathsf a(t)(1+t)$. Finally, $e^{-2p_it}\le(1+p_it)^{-1}\le\mathsf a(t)(1+t)/(1+p_it)$, since $\mathsf a(t)(1+t)\ge\sqrt{1+t}\ge1$. Adding the three contributions gives the upper bound on $h_i(t)$.

For the maximum, note that $\mathsf a(t)(1+t)/(1+p_it)\le\mathsf a(t)(1+t)/(1+dt)$. Since $d\le1$, we have $\sqrt d(1+t)/(1+dt)\le\sqrt d\max\{1,d^{-1}\}=d^{-1/2}$. Further, $\sqrt{1+t}/(1+dt)$ is at most $\sqrt{1+d^{-1}}\le\sqrt{2/d}$ if $dt\le1$, and at most $\sqrt{2t}/(dt)\le\sqrt2\,d^{-1/2}$ if $dt\ge1$. With the upper bound on $h_j$, this gives $\max_jh_j(t)\le C_Kd^{-1/2}$.

For \eqref{iw-backward-ratio}, let $0\le u\le L$. Since $y\ne0$ has nonnegative coordinates and $h_i(L)>0$, we have $h(u)^\T y/h(L)^\T y\le\max_ih_i(u)/h_i(L)$. By the bounds on $h_i$,
\[
\frac{h_i(u)}{h_i(L)}\le C_K\,\frac{\mathsf a(u)}{\mathsf a(L)}\cdot\frac{1+p_iL}{1+L}\cdot\frac{1+u}{1+p_iu}\le C_K\,\frac{\mathsf a(u)}{\sqrt d}\,\max\{1,p_i\}\le C_K\,\frac{\mathsf a(u)}{\sqrt d} .
\]
In the second step, we used $\mathsf a(L)\ge\sqrt d$ and that $x\mapsto(1+p_ix)/(1+x)$ is monotone with values between $1$ and $p_i$; the ratio of its values at $L$ and at $u\le L$ is therefore at most $\max\{1,p_i\}$. Multiplying by $\max_jh_j(L-u)\le C_Kd^{-1/2}$ yields \eqref{iw-backward-ratio}.
\end{proof}

The next lemma bounds the relative errors $e_i(t)=p_iv_i(t)-1$ of \eqref{eq:heat-errors}, and their mean square $N^{-1}\sum_ie_i(t)^2=2\cI_N(t)/N$, before and after the time $d^{-1}$.

\begin{lemma}[Relative errors before and after the time $d^{-1}$]\label{hi3-information-envelopes}
Assume \eqref{hi3-indexed-geometry}, and let $T=d^{-1}$. There exists $C_K<\infty$ such that, for all $1\le i\le N$,
\begin{align}
|e_i(t)|&\le\frac{C_K}{1+p_it}&&(0\le t\le T),\label{hi3-early-coordinate}\\
\frac1N\sum_{j=1}^Ne_j(t)^2&\le C_K(1+t)^{-3/2}&&(0\le t\le T),\label{hi3-early-information}\\
|e_i(T+\tau)|&\le C_K\,\frac d{p_i}\,(1+d\tau)\,e^{-2d\tau}&&(\tau\ge0),\label{hi3-late-coordinate}\\
\frac1N\sum_{j=1}^Ne_j(T+\tau)^2&\le C_Kd^{3/2}(1+d\tau)^2e^{-4d\tau}&&(\tau\ge0).\label{hi3-late-information}
\end{align}
\end{lemma}

The factor $1+d\tau$ in \eqref{hi3-late-coordinate} comes from the coordinates with $p_i-d\le d$, whose own relaxation rate $2p_i$ is comparable to the rate $2d$ at which $\bar h$ approaches $\vartheta$; it is integrated in later estimates and cannot be dropped in this argument.

\begin{proof}
We first prove the coordinate bounds before $T$, then the bound on the mean square before $T$, and finally the bounds after $T$. By the third part of \cref{lem:heat-algebra} with $j=1$, for every $v>0$,
\begin{equation}\label{hi3-derivative-heat}
-\bar h'(v)\le\frac2{ev}\,\bar h(v/2) .
\end{equation}

\paragraph{Coordinates before $T$.}
For $t\le1$, we have $h_i(t)\le1+2t\le3$ by \eqref{eq:heat-duhamel} and $\bar h\le1$, and $\bar h(t)\ge c_K$ by \cref{hi3-finite-heat}. Since $p_i\le1+K$, this gives $|e_i(t)|\le p_ih_i(t)/\bar h(t)+1\le C_K\le C_K(2+K)/(1+p_it)$. Let now $1\le t\le T$. Then $\bar h(t)\asymp_Kt^{-1/2}$ by \cref{hi3-finite-heat}, since $\mathsf a(t)\le3(1+t)^{-1/2}$ for $t\le d^{-1}$.

If $p_it\le1$, then \eqref{eq:heat-duhamel} and $\sqrt d\,t\le\sqrt t$ give $h_i(t)\le1+2\int_0^t\bar h\le1+C_K(\sqrt d\,t+\sqrt t)\le C_K\sqrt t$. Then $p_ih_i(t)/\bar h(t)\le C_Kp_it\le C_K$, and $|e_i(t)|\le C_K+1\le2(C_K+1)/(1+p_it)$.

If $p_it\ge1$, we split the integral in \eqref{eq:heat-duhamel} at $t/2$ and integrate the part over $[t/2,t]$ by parts, using $\frac d{du}e^{-2p_i(t-u)}=2p_ie^{-2p_i(t-u)}$. The result is the exact identity
\begin{equation}\label{eq:heat-split}
\begin{split}
p_ih_i(t)-\bar h(t)&=p_ie^{-2p_it}+2p_i\int_0^{t/2}e^{-2p_i(t-u)}\bar h(u)\,du\\
&\quad-e^{-p_it}\bar h(t/2)-\int_{t/2}^te^{-2p_i(t-u)}\bar h'(u)\,du .
\end{split}
\end{equation}
We divide \eqref{eq:heat-split} by $\bar h(t)\ge c_Kt^{-1/2}$ and bound the four terms on the right. The first contributes at most $C_Kp_i\sqrt te^{-2p_it}\le C_Kp_ite^{-p_it}$. Using $\int_0^{t/2}\bar h\le C_K\sqrt t$, we see that the second contributes at most $2p_ie^{-p_it}\int_0^{t/2}\bar h/\bar h(t)\le C_Kp_ite^{-p_it}$. The third contributes at most $e^{-p_it}\bar h(t/2)/\bar h(t)\le C_Ke^{-p_it}$. For $u\in[t/2,t]$, \eqref{hi3-derivative-heat} implies that $-\bar h'(u)\le(4/(et))\bar h(t/4)\le C_K\bar h(t)/t$, and the last term contributes at most $C_Kt^{-1}\int_0^\infty e^{-2p_iv}\,dv\le C_K/(p_it)$. Since $(1+x)e^{-x}\le C/x$ for $x\ge1$, we obtain $|e_i(t)|=|p_ih_i(t)-\bar h(t)|/\bar h(t)\le C_K/(p_it)\le2C_K/(1+p_it)$. This proves \eqref{hi3-early-coordinate}.

\paragraph{Mean square before $T$.}
By \eqref{hi3-early-coordinate}, it suffices to show that $N^{-1}\sum_j(1+p_jt)^{-2}\le C_K(1+t)^{-3/2}$ for $t\le T$. At $t=0$ the sum equals one. For $0<t\le T$, the summand $j=1$ is at most $1/N\le d^{3/2}$, and $d^{3/2}\le\min\{1,t^{-3/2}\}\le2^{3/2}(1+t)^{-3/2}$. For $j\ge2$, we have $p_j\ge K^{-1}((j-1)/N)^{2/3}$, and $y\mapsto(1+K^{-1}ty^{2/3})^{-2}$ is decreasing. For $t\ge1$, we find
\[
\frac1N\sum_{j\ge2}\frac1{(1+p_jt)^2}\le\int_0^1\frac{dy}{(1+K^{-1}ty^{2/3})^2}
=\frac32\Big(\frac Kt\Big)^{3/2}\int_0^{t/K}\frac{\sqrt x\,dx}{(1+x)^2}\le\frac{3\pi}4\Big(\frac Kt\Big)^{3/2},
\]
where we substituted $x=K^{-1}ty^{2/3}$ and used $\int_0^\infty\sqrt x(1+x)^{-2}dx=\pi/2$. For $t\le1$, the sum is at most one. Squaring \eqref{hi3-early-coordinate} proves \eqref{hi3-early-information}.

\paragraph{After $T$.}
Using \eqref{hi3-derivative-heat} and \cref{hi3-finite-heat}, we find that $-\bar h'(T)\le2d\,\bar h(T/2)/e\le C_Kd\,\mathsf a(T/2)\le C_Kd^{3/2}$. The last bound in \eqref{eq:heat-derivatives} with $j=1$ implies that
\begin{equation}\label{eq:heat-late-derivative}
-\bar h'(T+u)\le C_Kd^{3/2}e^{-2du},\qquad u\ge0 .
\end{equation}
Let $\kappa_i=p_ih_i-\bar h=\bar h\,e_i$. From $h_i'=-2p_ih_i+2\bar h$, we find $\kappa_i'=-2p_i\kappa_i-\bar h'$. Solving this equation from time $T$ by variation of constants and dividing by $\bar h(T+\tau)$, we obtain
\begin{equation}\label{hi3-deficit-restart}
e_i(T+\tau)=e^{-2p_i\tau}\,\frac{\bar h(T)}{\bar h(T+\tau)}\,e_i(T)-\frac1{\bar h(T+\tau)}\int_0^\tau e^{-2p_i(\tau-u)}\bar h'(T+u)\,du .
\end{equation}
By \cref{hi3-finite-heat}, we have $\bar h(T)\le C_K\mathsf a(T)\le C_K\sqrt d$ and $\bar h(T+\tau)\ge\vartheta\ge c_K\sqrt d$, so that $\bar h(T)/\bar h(T+\tau)\le C_K$. Further, \eqref{hi3-early-coordinate} at $t=T$ gives $|e_i(T)|\le C_K/(1+p_i/d)\le C_Kd/p_i$. The first term in \eqref{hi3-deficit-restart} is at most $C_K(d/p_i)e^{-2d\tau}$. By \eqref{eq:heat-late-derivative}, the second term is at most
\[
\begin{split}
C_K\,\frac{d^{3/2}}{\sqrt d}\int_0^\tau e^{-2p_i(\tau-u)}e^{-2du}\,du&=C_Kd\,e^{-2d\tau}\int_0^\tau e^{-2(p_i-d)(\tau-u)}\,du\\
&\le C_Kd\,e^{-2d\tau}\min\Big\{\tau,\frac1{2(p_i-d)}\Big\},
\end{split}
\]
where the minimum is $\tau$ when $p_i=d$. We claim that $d\min\{\tau,(2(p_i-d))^{-1}\}\le2(1+d\tau)d/p_i$. If $p_i-d\le d$, then $d/p_i\ge1/2$ and $d\tau\le2(1+d\tau)d/p_i$. If $p_i-d>d$, then $2(p_i-d)\ge p_i$ and $d/(2(p_i-d))\le d/p_i$. This proves \eqref{hi3-late-coordinate}. Finally, $N^{-1}\sum_j(d/p_j)^2=d^2/\vartheta\le C_Kd^{3/2}$ by \cref{hi3-finite-heat}, and squaring \eqref{hi3-late-coordinate} proves \eqref{hi3-late-information}.
\end{proof}

\begin{lemma}[Derivatives of the heat vector]\label{hmr-heat-derivatives}
Assume \eqref{hi3-indexed-geometry}. There exists $C_K<\infty$ such that, for every $t\ge0$ and $1\le i\le N$,
\begin{equation}\label{hmr-heat-derivative-bounds}
\max_jp_jh_j(t)^2\le C_K(1+dt),\qquad
\max_j\sqrt{p_j}\,|h_j'(t)|\le\frac{C_K}{1+t},\qquad
|h_i'(t)|\le\frac{C_Kh_i(t)}{1+t} .
\end{equation}
In particular, for all $t,u\ge0$,
\begin{equation}\label{hmr-difference-kernel}
\max_jp_j\big[h_j(t+u)-h_j(t)\big]^2\le C_K\log^2\Big(1+\frac u{1+t}\Big),
\end{equation}
and, for every nonzero $y\in[0,\infty)^N$, $\big|\frac d{dt}h(t)^\T y\big|\le C_K\,h(t)^\T y/(1+t)$.
\end{lemma}

\begin{proof}
Let $T=d^{-1}$. We use \cref{iw-all-time-heat}, the identity $h_i'=-2\bar h\,e_i$ of \eqref{eq:heat-derivative-identity}, and \cref{hi3-information-envelopes}.

For the first bound, let $t\ge1$. Since $(1+x)^2\ge4x$, we have $p_i/(1+p_it)^2\le1/(4t)$. Using \cref{iw-all-time-heat}, we find
\[
\begin{split}
p_ih_i(t)^2&\le C_K\mathsf a(t)^2\,\frac{p_i(1+t)^2}{(1+p_it)^2}\le C_K\mathsf a(t)^2\,\frac{(1+t)^2}{4t}\\
&\le C_K\big(d+(1+t)^{-1}\big)(1+t)\le C_K(1+dt),
\end{split}
\]
where we used $\mathsf a(t)^2\le2(d+(1+t)^{-1})$, $(1+t)/(4t)\le1/2$, and $d\le1$. For $t\le1$, we use $p_i\le1+K$ and $h_i\le3$.

For the third bound, note that \cref{iw-all-time-heat} implies $\bar h(t)/h_i(t)\le C_K(1+p_it)/(1+t)$. If $t\le T$, then \eqref{hi3-early-coordinate} yields
\[
\frac{|h_i'(t)|}{h_i(t)}=\frac{2\bar h(t)|e_i(t)|}{h_i(t)}\le C_K\,\frac{1+p_it}{1+t}\cdot\frac1{1+p_it}=\frac{C_K}{1+t} .
\]
If $t=T+\tau$ with $\tau\ge0$, we use \eqref{hi3-late-coordinate} and $d(1+p_it)/p_i\le1+dt=2+d\tau$ to find
\[
\frac{|h_i'(t)|}{h_i(t)}\le C_K\,\frac{1+p_it}{1+t}\cdot\frac d{p_i}(1+d\tau)e^{-2d\tau}\le\frac{C_K}{1+t}\,(2+d\tau)(1+d\tau)e^{-2d\tau}\le\frac{C_K}{1+t} .
\]

For the second bound, $\sqrt{p_i}|h_i'|=2\sqrt{p_i}\,\bar h|e_i|$. For $t\le1$, this is at most $2\sqrt{1+K}\,C_K$. For $1\le t\le T$, we have $\sqrt{p_i}/(1+p_it)\le1/(2\sqrt t)$, since $1+x\ge2\sqrt x$, and $\bar h(t)\le C_K(1+t)^{-1/2}$. Then \eqref{hi3-early-coordinate} implies that $\sqrt{p_i}|h_i'(t)|\le C_K/(\sqrt t\sqrt{1+t})\le C_K/(1+t)$. For $t=T+\tau$, we have $\bar h(t)\le C_K\mathsf a(t)\le C_K\sqrt d$. Using \eqref{hi3-late-coordinate} and $p_i\ge d$, we obtain
\[
\begin{split}
\sqrt{p_i}\,|h_i'(t)|&\le C_K\,\frac{d^{3/2}}{\sqrt{p_i}}\,(1+d\tau)e^{-2d\tau}\le C_Kd(1+d\tau)e^{-2d\tau}\\
&\le\frac{C_K}{1+t}\,(2+d\tau)(1+d\tau)e^{-2d\tau}\le\frac{C_K}{1+t},
\end{split}
\]
where we used $d(1+t)=d+1+d\tau\le2+d\tau$.

Integrating the second bound in \eqref{hmr-heat-derivative-bounds}, we find $\sqrt{p_j}|h_j(t+u)-h_j(t)|\le C_K\int_t^{t+u}(1+v)^{-1}\,dv=C_K\log(1+u/(1+t))$, and squaring yields \eqref{hmr-difference-kernel}. Finally, for $y\ge0$, we have $|\frac d{dt}h(t)^\T y|\le\sum_j|h_j'(t)|y_j\le C_K(1+t)^{-1}\sum_jh_j(t)y_j$ by the third bound.
\end{proof}

\section{Estimates in the critical window}\label{sec:heat-critical}

In the critical window, the smallest half-precision is of order $N^{-2/3}$ and no gap between the first two half-precisions is assumed. The following lemma uses only the trace condition and two-sided bounds of order $(i/N)^{2/3}$ on all half-precisions. These hypotheses are part of the critical spectral conditions \eqref{cg-weyl-hypotheses}, which hold for the model at every fixed confidence by \cref{cg-canonical-weyl}. We write $X\asymp Y$ if $c_*Y\le X\le C\,Y$ for positive constants $c_*,C$ that depend only on the quantities named in the statement.

\begin{lemma}[Heat estimates in the critical window]\label{cd-heat-profiles}
Let $N\ge2$ and $0<c_0\le C_0$, and let $r_1,\dots,r_N>0$, not necessarily ordered, satisfy
\begin{equation}\label{eq:heat-weyl}
\sum_{i=1}^N\frac1{2r_i}=N,\qquad c_0\Big(\frac iN\Big)^{2/3}\le r_i\le C_0\Big(\frac iN\Big)^{2/3}\quad(1\le i\le N).
\end{equation}
Let $H$, $h(t)$, and $\bar h(t)$ be as in \eqref{eq:heat-objects} with $p_i=2r_i$; then $H$ is the matrix \eqref{cd-heat-matrix}. For every fixed $K<\infty$, uniformly in $0\le t\le KN^{2/3}$ and $1\le i\le N$,
\begin{equation}\label{cd-heat-bounds}
\bar h(t)=\frac1N\sum_{j=1}^Nh_j(t)\asymp\frac1{\sqrt{1+t}},\qquad h_i(t)\asymp\frac{\sqrt{1+t}}{1+r_it},
\end{equation}
with constants depending only on $c_0$, $C_0$, and $K$. There exists $C<\infty$, depending only on $c_0$ and $C_0$, such that for all $u,w\ge0$,
\begin{equation}\label{cd-heat-sum}
\sum_{i=1}^N\frac1{(1+r_iw)^2(1+r_iu)}\le\frac{CN}{(1+w)^{3/2}}\min\Big\{1,\frac{1+w}{1+u}\Big\} .
\end{equation}
The entries of $e^{tH}$ are given by
\begin{equation}\label{cd-rank-one-heat}
(e^{tH})_{ij}=e^{-4r_it}\delta_{ij}+\frac2N\int_0^te^{-4r_i(t-u)}h_j(u)\,du .
\end{equation}
\end{lemma}

\begin{proof}
The identity \eqref{cd-rank-one-heat} is \eqref{eq:heat-entries} with $p_i=2r_i$. In this proof, $c_*$ and $C$ denote positive constants depending only on $c_0$ and $C_0$, and $C_K$ also depends on $K$. Note that $p_i=2r_i\le2C_0$. The proof has five steps: bounds on the Laplace transform of $\bar h$, the upper bound on $\bar h$, the lower bound on $\bar h$, the bounds on $h_i$, and the bound \eqref{cd-heat-sum}.

\paragraph{Step 1: the Laplace transform.}
By \eqref{hi3-hot-renewal-transform} and \eqref{cd-renewal-resolvent}, for $\zeta>0$,
\[
\widehat{\bar h}(\zeta)=\frac{\mathsf G(\zeta)}{\zeta\,\mathsf S(\zeta)},\qquad \mathsf G(\zeta)=\frac1N\sum_i\frac1{2r_i+\zeta/2},\qquad \mathsf S(\zeta)=\frac1N\sum_i\frac1{r_i(\zeta+4r_i)} .
\]
For $0<\zeta\le1$, we have $(2C_0+1/2)^{-1}\le\mathsf G(\zeta)\le\mathsf G(0)=1$. We show that
\begin{equation}\label{eq:heat-crit-S}
\mathsf S(\zeta)\le C\zeta^{-1/2}\quad(\zeta>0),\qquad \mathsf S(\zeta)\ge c_*\,\zeta^{-1/2}\quad(N^{-2/3}\le\zeta\le1).
\end{equation}
For the upper bound, the lower bound in \eqref{eq:heat-weyl} and the monotonicity of $y\mapsto[c_0y^{2/3}(\zeta+4c_0y^{2/3})]^{-1}$ give
\[
\mathsf S(\zeta)\le\int_0^\infty\frac{dy}{c_0y^{2/3}(\zeta+4c_0y^{2/3})}=\frac6{(4c_0)^{3/2}\sqrt\zeta}\int_0^\infty\frac{dx}{\sqrt x\,(1+x)}=\frac{3\pi}{4c_0^{3/2}\sqrt\zeta},
\]
where we substituted $4c_0y^{2/3}=\zeta x$. For the lower bound, suppose first that $N^{-2/3}\le\zeta\le2^{-2/3}$. The interval $[N\zeta^{3/2},2N\zeta^{3/2}]$ has length at least one and lies in $[1,N]$. It contains at least $N\zeta^{3/2}/2$ integers $i$, and for each of them we have $r_i\le C_0(2\zeta^{3/2})^{2/3}\le2C_0\zeta$ and $[r_i(\zeta+4r_i)]^{-1}\ge[2C_0(1+8C_0)\zeta^2]^{-1}$. Summing over these $i$ yields $\mathsf S(\zeta)\ge c_*\,\zeta^{-1/2}$. If $2^{-2/3}\le\zeta\le1$, the bound $r_i\le C_0$ yields $\mathsf S(\zeta)\ge[C_0(1+4C_0)]^{-1}\ge c_*\,\zeta^{-1/2}$. Combining \eqref{eq:heat-crit-S} with the bounds on $\mathsf G$, we obtain
\begin{equation}\label{eq:heat-crit-transform}
c_*\,\zeta^{-1/2}\le\widehat{\bar h}(\zeta)\le C\zeta^{-1/2},\qquad N^{-2/3}\le\zeta\le1 .
\end{equation}

\paragraph{Step 2: the upper bound on $\bar h$.}
As in the proof of \cref{hi3-finite-heat}, $\bar h(t)\le e\,t^{-1}\widehat{\bar h}(1/t)$ for $t>0$. For $1\le t\le N^{2/3}$, this bound and \eqref{eq:heat-crit-transform} imply that $\bar h(t)\le Ct^{-1/2}$. For $t\le1$, we have $\bar h(t)\le1$. For $N^{2/3}\le t\le KN^{2/3}$, monotonicity gives $\bar h(t)\le \bar h(N^{2/3})\le CN^{-1/3}\le C\sqrt K\,t^{-1/2}$. Altogether, $\bar h(t)\le C_K(1+t)^{-1/2}$ for $0\le t\le KN^{2/3}$.

\paragraph{Step 3: the lower bound on $\bar h$.}
Let $\bar\rho=\vartheta\delta_0+\rho$. By \cref{lem:heat-algebra}, we have $\bar h(t)=\int e^{-\lambda t}\bar\rho(d\lambda)$ and $\widehat{\bar h}(\zeta)=\int\bar\rho(d\lambda)/(\zeta+\lambda)$ for $\zeta>0$. Let $c_2,C_2$ be the constants in \eqref{eq:heat-crit-transform}, and fix $L\ge1$ such that $2C_2L^{-1/2}\le c_2/2$. Let $N^{-2/3}\le\zeta\le1/L$. For $\lambda>L\zeta$, we have $(\zeta+\lambda)^{-1}\le\lambda^{-1}\le2(L\zeta+\lambda)^{-1}$, so
\[
\int_{(L\zeta,\infty)}\frac{\bar\rho(d\lambda)}{\zeta+\lambda}\le2\widehat{\bar h}(L\zeta)\le2C_2(L\zeta)^{-1/2}\le\frac{c_2}2\,\zeta^{-1/2},
\]
where we used \eqref{eq:heat-crit-transform} at $L\zeta\in[N^{-2/3},1]$. It follows that $\int_{[0,L\zeta]}\bar\rho(d\lambda)/(\zeta+\lambda)\ge(c_2/2)\zeta^{-1/2}$. The integrand is at most $\zeta^{-1}$, which implies that $\bar\rho([0,L\zeta])\ge(c_2/2)\zeta^{1/2}$. Then
\[
\bar h(1/\zeta)\ge\int_{[0,L\zeta]}e^{-\lambda/\zeta}\,\bar\rho(d\lambda)\ge e^{-L}\bar\rho([0,L\zeta])\ge e^{-L}\frac{c_2}2\,\zeta^{1/2} .
\]
Setting $t=1/\zeta$, we obtain $\bar h(t)\ge c_*t^{-1/2}$ for $L\le t\le N^{2/3}$. For $t\le L$, we have $\bar h(t)\ge e^{-4C_0t}\ge e^{-4C_0L}$ by the first part of \cref{lem:heat-algebra}. For $t\ge N^{2/3}$, we use $\bar h(t)\ge\vartheta$. By \eqref{ht-effective-normalization-definition}, $\vartheta=N/\sum_i(2r_i)^{-2}=4N/\sum_ir_i^{-2}$, and \eqref{eq:heat-weyl} gives
\[
C_0^{-2}N^{4/3}\le r_1^{-2}\le\sum_ir_i^{-2}\le c_0^{-2}N^{4/3}\sum_{i\ge1}i^{-4/3}\le4c_0^{-2}N^{4/3}.
\]
This gives $c_0^2N^{-1/3}\le\vartheta\le4C_0^2N^{-1/3}$; in particular, $\sum_jh_j(t)$ decreases to $N\vartheta\asymp N^{2/3}$. For $t\ge N^{2/3}$, we have $(1+t)^{-1/2}\le N^{-1/3}$ and therefore $\bar h(t)\ge c_0^2(1+t)^{-1/2}$. We conclude that $\bar h(t)\ge c_*(1+t)^{-1/2}$ for all $t\ge0$, and together with Step~2 this proves the first bound in \eqref{cd-heat-bounds}.

\paragraph{Step 4: the coordinates.}
By \eqref{eq:heat-duhamel}, $h_i(t)=e^{-4r_it}+2\int_0^te^{-4r_i(t-u)}\bar h(u)\,du$. For $t\le1$, we have $e^{-4C_0}\le h_i(t)\le3$, while $(1+C_0)^{-1}\le\sqrt{1+t}/(1+r_it)\le\sqrt2$. Let $1\le t\le KN^{2/3}$. For the lower bound, we keep the integral over $[t/2,t]$ and use Step~3 and $1-e^{-x}\ge x/(1+x)$:
\[
h_i(t)\ge2\bar h(t)\int_0^{t/2}e^{-4r_iv}\,dv=\bar h(t)\,\frac{1-e^{-2r_it}}{2r_i}\ge \bar h(t)\,\frac t{1+2r_it}\ge c_*\,\frac{\sqrt{1+t}}{1+r_it} .
\]
For the upper bound, we have $\bar h(u)\le C_K(1+t)^{-1/2}$ for $u\in[t/2,t]$ by Step~2, and $2\int_0^{t/2}e^{-4r_iv}\,dv\le\min\{t,(2r_i)^{-1}\}\le2t/(1+r_it)$. Thus the integral over $[t/2,t]$ is at most $C_K\sqrt{1+t}/(1+r_it)$. The integral over $[0,t/2]$ is at most $2e^{-2r_it}\int_0^{t/2}\bar h\le C_Ke^{-2r_it}\sqrt t\le C_K\sqrt{1+t}/(1+r_it)$, and $e^{-4r_it}\le(1+r_it)^{-1}$. This proves the second bound in \eqref{cd-heat-bounds}.

\paragraph{Step 5: the sum \eqref{cd-heat-sum}.}
Let $\bar w=1+w$ and $\bar u=1+u$. Since $r_i\le C_0$, we have $1+r_i\bar w\le(1+C_0)(1+r_iw)$, and similarly for $u$. The summand in \eqref{cd-heat-sum} is a decreasing function of $r_i$, and the lower bound in \eqref{eq:heat-weyl} gives
\[
\sum_{i=1}^N\frac1{(1+r_iw)^2(1+r_iu)}\le(1+C_0)^3\sum_{i=1}^N\phi\big(c_0(i/N)^{2/3}\big),\qquad \phi(x)=\frac1{(1+\bar wx)^2(1+\bar ux)} .
\]
Since $\phi$ is decreasing, the right side is at most $(1+C_0)^3N\int_0^1\phi(c_0y^{2/3})\,dy$, and the substitution $x=c_0y^{2/3}$ bounds this by $CN\int_0^\infty\sqrt x\,\phi(x)\,dx$. If $\bar u\le\bar w$, we bound the last factor of $\phi$ by one and substitute $x=x'/\bar w$:
\[
\int_0^\infty\sqrt x\,\phi(x)\,dx\le\int_0^\infty\frac{\sqrt x\,dx}{(1+\bar wx)^2}=\bar w^{-3/2}\int_0^\infty\frac{\sqrt{x'}\,dx'}{(1+x')^2}=\frac\pi2\,\bar w^{-3/2} .
\]
If $\bar u\ge\bar w$, we use $(1+\bar ux)^{-1}\le(\bar ux)^{-1}$ and the same substitution:
\[
\int_0^\infty\sqrt x\,\phi(x)\,dx\le\frac1{\bar u}\int_0^\infty\frac{dx}{\sqrt x\,(1+\bar wx)^2}=\frac{\bar w^{-1/2}}{\bar u}\int_0^\infty\frac{dx'}{\sqrt{x'}\,(1+x')^2}=\frac\pi2\,\bar w^{-3/2}\,\frac{\bar w}{\bar u} .
\]
In both cases, the integral is at most $(\pi/2)\bar w^{-3/2}\min\{1,\bar w/\bar u\}$, and \eqref{cd-heat-sum} follows.
\end{proof}

\section{Positive measures from real squared resolvents}\label{pr-sec:real-measures}

The following lemma identifies limits of positive measures on $[0,\infty)$ from the convergence of their squared resolvents at real arguments. It is used in \cref{sec:hot-meso,sec:outer-hot}, where these squared resolvents are computed from exact resolvent identities such as \eqref{hi3-hot-renewal-transform}. The compact-interval moment method goes back to Hausdorff \cite{Hausdorff1921a,Hausdorff1921b}; see \cite[Chapter~III, pp.~100--143]{Widder1941}. After compactifying $[0,\infty)$ to $[0,1]$, we recover the moments from the squared resolvents by the finite-difference calculation below. A related use of compactification and Hausdorff moments for generalized Stieltjes transforms appears in \cite[proof of Theorem~2, (13)]{Sokal2010}. We then approximate continuous functions by Bernstein polynomials \cite[pp.~1--2]{Bernstein1912}.
We include the short proof because we need versions with varying test functions, with uniformity over families of test functions, and with random measures.

\begin{lemma}[Positive measures from real squared resolvents]\label{pr-real-measure-transfer}
Let $\mu_n$, $n\ge1$, and $\mu$ be positive Borel measures on $[0,\infty)$, and let
\[
T_n(\zeta)=\int_{[0,\infty)}\frac{\mu_n(dy)}{(\zeta+y)^2},\qquad T(\zeta)=\int_{[0,\infty)}\frac{\mu(dy)}{(\zeta+y)^2},\qquad\zeta\ge1 .
\]
Suppose that $T_n(1)$ and $T(1)$ are finite and that $T_n(\zeta)\to T(\zeta)$ for every rational $\zeta\ge1$.
\begin{enumerate}
\item For every continuous function $f:[0,1]\to\R$,
\begin{equation}\label{pr-eq:weighted-transform-convergence}
\int_{[0,\infty)}\frac{f\big((1+y)^{-1}\big)}{(1+y)^2}\,\mu_n(dy)\longrightarrow\int_{[0,\infty)}\frac{f\big((1+y)^{-1}\big)}{(1+y)^2}\,\mu(dy).
\end{equation}
In particular, $\mu_n\to\mu$ vaguely.
\item Let $\varphi_n,\varphi:[0,\infty)\to\R$ be continuous functions such that $\sup_{0\le y\le R}|\varphi_n(y)-\varphi(y)|\to0$ for every $R<\infty$, and
\begin{equation}\label{pr-eq:weighted-test-tails}
\lim_{R\to\infty}\sup_n\sup_{y\ge R}(1+y)^2|\varphi_n(y)|=0,\qquad
\lim_{R\to\infty}\sup_{y\ge R}(1+y)^2|\varphi(y)|=0 .
\end{equation}
Then $\int\varphi_n\,d\mu_n\to\int\varphi\,d\mu$.
\item Let $\Theta$ be a set, and let $\varphi_{n,\theta},\varphi_\theta$, $\theta\in\Theta$, be continuous functions on $[0,\infty)$. Suppose that $\sup_\theta\sup_{0\le y\le R}|\varphi_{n,\theta}(y)-\varphi_\theta(y)|\to0$ for every $R$, and that \eqref{pr-eq:weighted-test-tails} holds with $\sup_\theta$ inserted before $\sup_{y\ge R}$ in both conditions. Suppose also that the family $(\varphi_\theta)_{\theta\in\Theta}$ is uniformly bounded and uniformly equicontinuous on $[0,R]$ for every $R$. Then $\sup_\theta|\int\varphi_{n,\theta}\,d\mu_n-\int\varphi_\theta\,d\mu|\to0$.
\item Suppose instead that $\mu_n$ and $\mu$ are random measures, that $T_n(1)$ and $T(1)$ are almost surely finite, and that $T_n(\zeta)-T(\zeta)\to0$ in probability for every rational $\zeta\ge1$. Then the conclusion of the first part holds in probability for every continuous $f$, and also for every random $f$ that is a measurable random element of $C([0,1])$. The conclusions of the second and third parts hold in probability for deterministic tests that satisfy their hypotheses. They also hold in probability for random tests under the following conditions.
\begin{itemize}
\item The tests are measurable random elements of $C([0,\infty))$, with the topology of uniform convergence on compact sets. In the third part, all suprema over $\theta$ that appear in the hypotheses and in the conclusion are measurable.
\item For each $n$, $\int|\varphi_n|\,d\mu_n+\int|\varphi|\,d\mu<\infty$ almost surely, and in the third part the same holds for each $\theta$.
\item For every $R<\infty$, $\sup_\theta\sup_{0\le y\le R}|\varphi_{n,\theta}(y)-\varphi_\theta(y)|\to0$ in probability.
\item For every $\eps>0$, there exist events $\mathcal E_n^\eps$ with $\liminf_n\PP(\mathcal E_n^\eps)\ge1-\eps$ and a deterministic function $\tau_\eps$ with $\tau_\eps(R)\to0$ as $R\to\infty$ such that, for each $n$, on $\mathcal E_n^\eps$,
\[
\sup_{\theta\in\Theta}\sup_{y\ge R}(1+y)^2\big(|\varphi_{n,\theta}(y)|+|\varphi_\theta(y)|\big)\le\tau_\eps(R)\qquad\text{for every }R\ge1 .
\]
In the third part, we also assume that on $\mathcal E_n^\eps$ the functions $\varphi_\theta$ are bounded by a deterministic constant $B_\eps$ and have, on each interval $[0,R]$, a modulus of continuity bounded by a deterministic function $\varpi_{\eps,R}$ with $\varpi_{\eps,R}(r)\to0$ as $r\downarrow0$.
\end{itemize}
In the second part, the suprema over $\theta$ are omitted.
\end{enumerate}
\end{lemma}

\begin{proof}
We first compactify, then recover the moments by finite differences, approximate continuous functions by Bernstein polynomials, and finally treat varying tests, families of tests, and random measures.

\paragraph{Step 1: compactification.}
Let $\lambda_n$ and $\lambda$ be the images of the finite measures $(1+y)^{-2}\mu_n(dy)$ and $(1+y)^{-2}\mu(dy)$ under the map $y\mapsto x=(1+y)^{-1}$ from $[0,\infty)$ to $(0,1]$. They are finite measures on $[0,1]$ with no atom at $0$ and with total masses $T_n(1)$ and $T(1)$. The left side of \eqref{pr-eq:weighted-transform-convergence} is $\int f\,d\lambda_n$. For $t\ge0$, let $F_t(x)=(1+tx)^{-2}$. Since $(1+t/(1+y))^{-2}(1+y)^{-2}=(1+t+y)^{-2}$, we have
\begin{equation}\label{pr-eq:compact-resolvent-test}
\int F_t\,d\lambda_n=T_n(1+t),\qquad\int F_t\,d\lambda=T(1+t).
\end{equation}
In particular, $\lambda_n([0,1])=T_n(1)\to T(1)=\lambda([0,1])$.

\paragraph{Step 2: moments.}
Fix an integer $k\ge1$ and a rational $\delta>0$, and let
\[
D_{k,\delta}(x)=\frac1{(-1)^k(k+1)!\,\delta^k}\sum_{j=0}^k(-1)^{k-j}\binom kjF_{j\delta}(x) .
\]
We have $\partial_t^kF_t(x)=(-1)^k(k+1)!\,x^k(1+tx)^{-k-2}$. The $k$th forward difference of $t\mapsto F_t(x)$ with step $\delta$ is the integral of $\partial_t^kF_t(x)$ at $t=t_1+\dots+t_k$ over $(t_1,\dots,t_k)\in[0,\delta]^k$, by the fundamental theorem of calculus applied $k$ times. Hence
\[
D_{k,\delta}(x)=\delta^{-k}\int_{[0,\delta]^k}\frac{x^k}{(1+(t_1+\dots+t_k)x)^{k+2}}\,dt_1\cdots dt_k .
\]
For $x\in[0,1]$ and $0\le\tau\le k\delta$, Bernoulli's inequality $(1+\tau x)^{-k-2}\ge1-(k+2)\tau x$ implies that $0\le x^k-x^k(1+\tau x)^{-k-2}\le(k+2)k\delta$. Taking $\tau=t_1+\dots+t_k$ and averaging over the cube, we obtain
\begin{equation}\label{pr-eq:finite-difference-error}
\sup_{0\le x\le1}\big|D_{k,\delta}(x)-x^k\big|\le k(k+2)\,\delta .
\end{equation}
By \eqref{pr-eq:compact-resolvent-test}, $\int D_{k,\delta}\,d\lambda_n$ is a finite linear combination of the numbers $T_n(1+j\delta)$, at rational arguments, and it converges to $\int D_{k,\delta}\,d\lambda$. Further, \eqref{pr-eq:finite-difference-error} gives
\[
\Big|\int x^k\,\lambda_n(dx)-\int x^k\,\lambda(dx)\Big|\le\Big|\int D_{k,\delta}\,d\lambda_n-\int D_{k,\delta}\,d\lambda\Big|+k(k+2)\delta\big(T_n(1)+T(1)\big) .
\]
Letting $n\to\infty$ and then $\delta\downarrow0$ through the rationals, we find that every moment of $\lambda_n$ converges to the corresponding moment of $\lambda$. For $k=0$ this is $T_n(1)\to T(1)$.

\paragraph{Step 3: continuous functions.}
For a continuous $f$ on $[0,1]$ and $m\ge1$, let $B_mf(x)=\sum_{j=0}^mf(j/m)\binom mjx^j(1-x)^{m-j}$ be its Bernstein polynomial, and let $\omega_f$ be its modulus of continuity. Let $J$ be a binomial random variable with parameters $m$ and $x$. Then $B_mf(x)-f(x)=\E[f(J/m)-f(x)]$, and $J/m$ has mean $x$ and variance $x(1-x)/m\le1/(4m)$. Splitting according to whether $|J/m-x|\le r$ and using Chebyshev's inequality, we find
\[
\|B_mf-f\|_\infty\le\omega_f(r)+2\|f\|_\infty\,\frac1{4mr^2}=\omega_f(r)+\frac{\|f\|_\infty}{2mr^2} .
\]
With $r=m^{-1/4}$, the right side tends to zero as $m\to\infty$. Then
\[
\Big|\int f\,d\lambda_n-\int f\,d\lambda\Big|\le\Big|\int B_mf\,d\lambda_n-\int B_mf\,d\lambda\Big|+\|B_mf-f\|_\infty\big(T_n(1)+T(1)\big).
\]
The first term tends to zero as $n\to\infty$ by Step~2, since $B_mf$ is a polynomial. Letting $n\to\infty$ and then $m\to\infty$ proves \eqref{pr-eq:weighted-transform-convergence}. If $\varphi$ is continuous with compact support in $[0,\infty)$, then $f(x)=x^{-2}\varphi(x^{-1}-1)$ for $x\in(0,1]$ and $f(0)=0$ defines a continuous function on $[0,1]$ that vanishes near zero, with $\int f\,d\lambda_n=\int\varphi\,d\mu_n$, and vague convergence follows from \eqref{pr-eq:weighted-transform-convergence}.

\paragraph{Step 4: varying tests.}
Define $f_n(x)=x^{-2}\varphi_n(x^{-1}-1)$ and $f(x)=x^{-2}\varphi(x^{-1}-1)$ for $x\in(0,1]$, and $f_n(0)=f(0)=0$. With $y=x^{-1}-1$, we have $|f(x)|=(1+y)^2|\varphi(y)|$. The second condition in \eqref{pr-eq:weighted-test-tails} then shows that $f$ is continuous at zero, and similarly for each $f_n$. Also $\int\varphi_n\,d\mu_n=\int f_n\,d\lambda_n$ and $\int\varphi\,d\mu=\int f\,d\lambda$. Let $R>0$. For $x\ge(1+R)^{-1}$, that is $y\le R$, we have $|f_n(x)-f(x)|\le(1+R)^2\sup_{[0,R]}|\varphi_n-\varphi|$. For $x<(1+R)^{-1}$, we have $|f_n(x)-f(x)|\le\sup_{y\ge R}(1+y)^2(|\varphi_n(y)|+|\varphi(y)|)$. Choosing first $R$ large and then $n$ large, we find $\|f_n-f\|_\infty\to0$. Then
\[
\Big|\int f_n\,d\lambda_n-\int f\,d\lambda\Big|\le\|f_n-f\|_\infty\,T_n(1)+\Big|\int f\,d\lambda_n-\int f\,d\lambda\Big|\longrightarrow0,
\]
by Step~3. This proves the second part.

\paragraph{Step 5: families of tests.}
Define $f_{n,\theta}$ and $f_\theta$ as in Step~4. As in Step~4, we have $\sup_\theta\|f_{n,\theta}-f_\theta\|_\infty\to0$. We claim that $\{f_\theta:\theta\in\Theta\}$ is uniformly bounded and uniformly equicontinuous on $[0,1]$. Let $\tau(R)=\sup_\theta\sup_{y\ge R}(1+y)^2|\varphi_\theta(y)|$, which tends to zero. On $[0,(1+R)^{-1}]$ we have $|f_\theta|\le\tau(R)$. On $[(1+R)^{-1},1]$, the map $x\mapsto x^{-1}-1$ is Lipschitz with constant $(1+R)^2$, and $x\mapsto x^{-2}$ is bounded by $(1+R)^2$ and Lipschitz with constant $2(1+R)^3$. Therefore the uniform bound and the uniform modulus of continuity of $(\varphi_\theta)$ on $[0,R]$ yield a uniform bound and a uniform modulus of continuity of $(f_\theta)$ there. Given $\eps>0$, we choose $R$ with $2\tau(R)\le\eps$; two points of $[0,1]$ at distance at most $r$ that are not both in $[(1+R)^{-1},1]$ can be compared through the point $(1+R)^{-1}$, where $|f_\theta|\le\tau(R)$. This proves the claim. By the Arzel\`a--Ascoli theorem, for every $\eps>0$ there exist finitely many continuous functions $g_1,\dots,g_L$ on $[0,1]$ such that every $f_\theta$ satisfies $\|f_\theta-g_l\|_\infty\le\eps$ for some $l$. Then
\[
\sup_\theta\Big|\int f_\theta\,d\lambda_n-\int f_\theta\,d\lambda\Big|\le\max_{l\le L}\Big|\int g_l\,d\lambda_n-\int g_l\,d\lambda\Big|+\eps\big(T_n(1)+T(1)\big),
\]
and the maximum tends to zero by Step~3. Since $\eps$ is arbitrary and $\sup_\theta\|f_{n,\theta}-f_\theta\|_\infty\,T_n(1)\to0$, the third part follows.

\paragraph{Step 6: random measures.}
Under the hypotheses of the fourth part, $T_n(1)$ converges in probability to the almost surely finite $T(1)$. The total masses are therefore tight, that is, for every $\eps>0$ there exists $M_\eps$ with $\PP(T_n(1)+T(1)>M_\eps)\le\eps$ for all large $n$. In Step~2, at fixed $k$ and $\delta$, $\int D_{k,\delta}\,d\lambda_n-\int D_{k,\delta}\,d\lambda$ tends to zero in probability. Given $\eps>0$, we choose $\delta$ with $k(k+2)\delta M_\eps\le\eps$ and then $n$ large; this shows that every moment difference tends to zero in probability. In Step~3, for deterministic $f$, we choose $m$ with $\|B_mf-f\|_\infty M_\eps\le\eps$. For a random $f$ that is a measurable random element of $C([0,1])$, $\int B_mf\,d\lambda_n-\int B_mf\,d\lambda$ is a sum of $m+1$ products of the almost surely finite random variables $f(j/m)$ with moment differences of $x^j(1-x)^{m-j}$, which tend to zero in probability. Hence it tends to zero in probability, and $\|B_mf-f\|_\infty\to0$ almost surely as $m\to\infty$. This proves the first part in probability.

For random tests, the integrals in the second and third parts are almost surely defined by the integrability assumption, and the measurability assumptions make the events below measurable. Since the limit tests $\varphi_\theta$ do not depend on $n$, the event on which their weighted tails are bounded by $\tau_\eps$, and in the third part also the bound $B_\eps$ and the moduli $\varpi_{\eps,R}$ hold, contains $\mathcal E_n^\eps$ for every $n$, and so has probability at least $1-\eps$. On this event, the transformed limit tests $f_\theta$ are continuous at zero, and in the third part they lie in a fixed deterministic set $\mathcal K_\eps$ of functions on $[0,1]$ with a common bound and a common modulus of continuity, as in Step~5. This set is compact in the uniform topology by the Arzel\`a--Ascoli theorem, so the functions $g_1,\dots,g_L$ of Step~5 can be chosen deterministic. On $\mathcal E_n^\eps$, as in Step~4,
\[
\sup_\theta\|f_{n,\theta}-f_\theta\|_\infty\le(1+R)^2\sup_\theta\sup_{0\le y\le R}|\varphi_{n,\theta}(y)-\varphi_\theta(y)|+\tau_\eps(R)
\]
for every $R\ge1$. We choose $R$ with $\tau_\eps(R)$ small and then let $n\to\infty$; since the complements of the events above have probability at most $\eps$ asymptotically, $\sup_\theta\|f_{n,\theta}-f_\theta\|_\infty\to0$ in probability. The first part, in probability, applied to $g_1,\dots,g_L$ and to $f$, together with the tightness of $T_n(1)+T(1)$, completes the proof as in Steps~4 and~5.
\end{proof}

%% file: sections/08-inequalities.tex
\chapter{Functional inequalities on the sphere}\label{sec:inequalities}

In this section, we prove the functional inequalities used in the rest of the paper. They concern the Langevin generator of a quadratic potential on $\Sph$ and its Gibbs measure, which is a Bingham distribution. We note that all statements of this section are deterministic. They hold for a fixed matrix, or for a fixed sequence of precisions, that satisfies explicit hypotheses. In the applications, these hypotheses are verified on events of the disorder, following the convention of \cref{sec:model-quantifiers}.

In \cref{sec:ineq-setting}, we fix the conventions and collect standard tools. In \cref{sec:ineq-calculus}, we write the Bochner formula for the generator in ambient coordinates (\cref{sgl-ambient-bochner}). With a weight built from the equilibrium covariance, we then prove a weighted gradient estimate for the semigroup and a lower bound on the spectral gap (\cref{sgl-weighted-square,sgl-semigroup-gradient}). These results are used in \cref{sec:comparison,sec:process}. \Cref{sec:ineq-many} contains a lower bound on the spectral gap that is sharp when many precisions are comparable to the smallest one (\cref{ht-many-soft-sharp-gaps}), and the Poincar\'e inequality that follows from it (\cref{cg-many-soft-pi}). The first is used in \cref{sec:comparison}, and the second in \cref{sec:density,sec:cold-meso,sec:crit-profile}. In \cref{sec:ineq-lsi}, we extend functions from the sphere to Gaussian space and obtain logarithmic Sobolev inequalities with an additive error term (\cref{cg-canonical-tube-entropy}). We also bound the density of a weighted sum of squared Gaussian variables (\cref{cg-mean-level-density}). Together with a Poincar\'e inequality, these results give logarithmic Sobolev inequalities (\cref{cg-three-soft-lsi}). \Cref{sec:ineq-few} treats the case where only a few precisions are close to the smallest one (\cref{cg-folded-pi,cg-full-sphere-bridge}), which is the situation in the critical window. In \cref{sec:ineq-critical}, we combine these results. We bound the Poincar\'e and logarithmic Sobolev constants of the Gibbs measure by $CN^{2/3}$ in the critical window, and those of the Bingham comparison law at time $t\le KN^{2/3}$ by $C_K(1+t)$ (\cref{cg-critical-lsi}). This is used in \cref{sec:density,sec:crit-profile}.

We use the definitions of \cref{sec:model}, the conditioned Gaussian laws $\mu_v$ of \cref{def:cond-finite}, the hypotheses \eqref{cg-weyl-hypotheses} on the critical half-precisions, and the heat estimates of \cref{cd-heat-profiles}. The analytic inputs are classical; we recall them in \cref{lem:ineq-tools}. They are the Bochner formula and the $\Gamma_2$ calculus of Bakry and \'Emery \cite{BakryEmery1985,BakryGentilLedoux2014}, the Gaussian logarithmic Sobolev inequality \cite{Gross1975}, Rothaus's lemma \cite{Rothaus1985}, the Brascamp--Lieb inequality \cite{BrascampLieb1976} in its version on convex domains \cite{KolesnikovMilman2017}, and the perturbation argument of Holley and Stroock \cite[Lemma~5.1, pp.~1183--1184]{HolleyStroock1987}.

\section{Conventions and standard tools}\label{sec:ineq-setting}

\paragraph{Dirichlet forms.}
Throughout this section, $N\ge2$. For a function $f$ defined near $\Sph$, we write $\nabla_Sf$ for its gradient along $\Sph$ and set $\Gamma(f,g)=\langle\nabla_Sf,\nabla_Sg\rangle$ and $\Gamma(f)=\Gamma(f,f)=|\nabla_Sf|^2$. For a probability measure $\mu$ on $\Sph$ with a smooth positive density with respect to $\nu_N$, we write
\[
\cE_\mu(f)=\int\Gamma(f)\,d\mu
\]
for the spherical Dirichlet form, defined on the closure $H^1(\Sph)$ of the smooth functions in the norm $(\mu(f^2)+\cE_\mu(f))^{1/2}$, and $C_{\mathrm P}(\mu)$ and $C_{\mathrm{LS}}(\mu)$ for the smallest constants such that the Poincar\'e and logarithmic Sobolev inequalities \eqref{eq:model-fi} hold. Recall from \cref{sec:model} that every such inequality in this paper refers to this spherical form, which is the Dirichlet form of the Langevin generator with noise coefficient $\sqrt2$. Ambient Euclidean and Gaussian forms appear only inside proofs, where they are named. The inequalities \eqref{eq:model-fi} for smooth $f$ extend to $H^1(\Sph)$: if $f_n\to f$ in $H^1(\Sph)$ and almost everywhere, then $\Var_\mu(f_n)\to\Var_\mu(f)$ and $\cE_\mu(f_n)\to\cE_\mu(f)$, and Fatou's lemma, applied to $f_n^2\log f_n^2+e^{-1}\ge0$, gives $\Ent_\mu(f^2)\le\liminf_n\Ent_\mu(f_n^2)$. We use this density argument without further comment.

\paragraph{Quadratic potentials.}
Let $A$ be a real symmetric $N\times N$ matrix with eigenvalues $\alpha_1\ge\dots\ge\alpha_N$, and recall the generator $L_A$, the semigroup $P_t^A$ and the Gibbs measure $\pi_A$ from \eqref{eq:model-general}. In the notation of this section, the integration by parts formula \eqref{eq:model-dirichlet} reads
\begin{equation}\label{sgl-euclidean-ibp}
\int f\,(-L_Ag)\,d\pi_A=\int\Gamma(f,g)\,d\pi_A
\end{equation}
for smooth $f$ and $g$. By elliptic spectral theory on the compact connected weighted manifold $\Sph$ \cite[Section~2, p.~30]{Setti1998}, the closure of $-L_A$ is self-adjoint and nonnegative on $L^2(\pi_A)$, its spectrum is discrete, its eigenfunctions are smooth, and its kernel consists of the constant functions. In particular, the spectral gap $\lambda_{\mathrm{gap}}(L_A)$ of \cref{sec:model} is the smallest $\lambda>0$ for which there exists a nonconstant smooth $f$ with $L_Af=-\lambda f$, and $C_{\mathrm P}(\pi_A)=1/\lambda_{\mathrm{gap}}(L_A)$.

We recall from \cref{def:model-multiplier} the Lagrange multiplier $z>\alpha_1$, the precisions $p_i=z-\alpha_i$, the variances $q_i=1/p_i$, which satisfy $\sum_iq_i=N$, the smallest and largest precisions $d=p_1$ and $s=p_N$, the ratio $\kappa=s/d$, and the half-precisions $r_i=p_i/2$. We also write $Q=(zI-A)^{-1}$. Unless stated otherwise, we work in an orthonormal eigenbasis of $A$, so that $A=\diag(\alpha_1,\dots,\alpha_N)$, $Q=\diag(q_1,\dots,q_N)$, and $x_1,\dots,x_N$ are the eigencoordinates. Recall from \cref{prop:cond-bingham} that $\pi_A$ is the conditioned Gaussian law $\mu_q$ of \cref{def:cond-finite}; on $\Sph$, it is proportional to $\exp(-\frac12\sum_ip_ix_i^2)\,\nu_N=\exp(-\sum_ir_ix_i^2)\,\nu_N$. By \eqref{eq:model-shift}, adding a multiple of the identity to $A$ changes neither $L_A$ nor $\pi_A$. It shifts $z$ by the same amount and leaves the precisions and variances unchanged. In particular, $L_A=L_{-P}$ and $\pi_A=\pi_{-P}$ for $P=\diag(p_1,\dots,p_N)$. Conversely, for every $q\in(0,\infty)^N$ with $\sum_iq_i=N$, the law $\mu_q$ equals $\pi_A$ for $A=-\diag(q_1^{-1},\dots,q_N^{-1})$, whose Lagrange multiplier is $z=0$ and whose variances are $q_1,\dots,q_N$. We use this identification without further comment: a statement about $\pi_A$ in terms of its precisions is a statement about every $\mu_q$. As in \cref{def:model-multiplier}, the variances $q_i$ are the parameters of the Gaussian vector before conditioning; they need not equal the second moments of $\pi_A$.

\paragraph{Reflections.}
For $1\le j\le N$, let $R_j$ be the reflection that changes the sign of $x_j$. When $A$ is diagonal, $R_j$ preserves $\nu_N$, $\pi_A$, $L_A$ and $\Gamma$ (see \cref{lem:model-symmetry}). Let $\mu$ be a probability measure on $\Sph$ with a smooth positive density that is invariant under $R_j$. We write $H_j^+=\{x\in\Sph:x_j\ge0\}$ and $\mu_j^+=\mu(\cdot\mid H_j^+)$, and we equip $\mu_j^+$ with the reflecting form
\[
\cE_{\mu_j^+}(u)=\int_{H_j^+}\Gamma(u)\,d\mu_j^+,\qquad u\in H^1(H_j^+).
\]
No boundary condition is imposed on $u$. When $\mu$ is invariant under every $R_i$, we similarly equip the orthant $O=\{x\in\Sph:x_i\ge0\text{ for all }i\}$ with $\mu_O=\mu(\cdot\mid O)$ and the reflecting form. A function invariant under every $R_i$, that is, a function in the coordinate-even sector of \cref{def:model-sectors}, is determined by its restriction to $O$. We call $C_{\mathrm P}(\mu_O)$ and $C_{\mathrm{LS}}(\mu_O)$ the constants of the coordinate-even sector. When $j=1$ we write $\mu_+=\mu_1^+$.

\begin{lemma}[Reflecting hemispheres and the coordinate-even sector]\label{lem:ineq-reflection}
Let $\mu$ be invariant under $R_j$, and let $\alpha,\beta\ge0$. Suppose that
\[
\Ent_\mu(f^2)\le\alpha\,\cE_\mu(f)+\beta\mu(f^2)\qquad\text{for all }f\in H^1(\Sph).
\]
Then the same inequality holds for $\mu_j^+$ and every $u\in H^1(H_j^+)$. Also, $C_{\mathrm P}(\mu_j^+)\le C_{\mathrm P}(\mu)$ and $C_{\mathrm{LS}}(\mu_j^+)\le C_{\mathrm{LS}}(\mu)$. If $\mu$ is invariant under every $R_i$, the same conclusions hold for $\mu_O$.
\end{lemma}

\begin{proof}
Let $\phi_j(x)$ be $x$ with $x_j$ replaced by $|x_j|$. For $u\in H^1(H_j^+)$, the even extension $\tilde u=u\circ\phi_j$ belongs to $H^1(\Sph)$, and $\Gamma(\tilde u)=\Gamma(u)\circ\phi_j$ almost everywhere, because $R_j$ is an isometry of $\Sph$ whose fixed set is the smooth hypersurface $\{x_j=0\}$. We have $\int g\circ\phi_j\,d\mu=\int g\,d\mu_j^+$ for every measurable $g\ge0$ on $H_j^+$, because $\mu$ is $R_j$-invariant. Applying this to $g=u^2$, $u^2\log u^2$ and $\Gamma(u)$, we find that the variance, the entropy and the energy of $\tilde u$ under $\mu$ coincide with those of $u$ under $\mu_j^+$. This proves the claims for $\mu_j^+$. For $\mu_O$, use $\phi(x)=(|x_1|,\dots,|x_N|)$.
\end{proof}

\begin{lemma}[Standard tools]\label{lem:ineq-tools}
The following hold.
\begin{enumerate}[label=(\roman*)]
\item\label{i:ineq-perturb} (Bounded perturbation.) Let $\mu$ and $\mu'=\rho\mu$ be probability measures on a finite-dimensional Euclidean space carrying an energy $\int\Gamma(u)\,d\mu$ with the same pointwise energy density $\Gamma(u)\ge0$ for both measures. If $\sup\rho/\inf\rho\le e^{\omega}$, then $C_{\mathrm P}(\mu')\le e^{\omega}C_{\mathrm P}(\mu)$.
\item\label{i:ineq-rothaus} (Rothaus's lemma.) For every probability measure $\mu$ on $S_N$ with a smooth strictly positive density relative to $\nu_N$, every smooth real-valued $f$ on $S_N$, and every $a\in\R$, we have $\Ent_\mu(f^2)\le\Ent_\mu((f-a)^2)+2\mu((f-a)^2)$. If $\Ent_\mu(f^2)\le\alpha\cE_\mu(f)+\beta\mu(f^2)$ for all smooth $f$, with $\alpha,\beta\ge0$, then $C_{\mathrm{LS}}(\mu)\le\alpha+(\beta+2)C_{\mathrm P}(\mu)$.
\item\label{i:ineq-ground} (Positive test functions.) For every smooth positive $w$ and every smooth $u$ on $\Sph$,
\[
\int u^2\,\frac{-L_Aw}{w}\,d\pi_A\le\int\Gamma(u)\,d\pi_A .
\]
\item\label{i:ineq-gross} (Gaussian logarithmic Sobolev inequality.) If $\gamma$ is the standard Gaussian measure on $\R^m$, then $\Ent_\gamma(F^2)\le2\int|\nabla F|^2\,d\gamma$ for every smooth compactly supported $F$.
\item\label{i:ineq-bl} (Brascamp--Lieb inequality on a convex domain.) Let $m\ge1$, let $\Omega\subset\R^m$ be a nonempty bounded convex open set with smooth boundary, let $\Omega'$ be an open set containing $\bar\Omega$, and let $U\in C^{1,1}(\Omega')$. Suppose that $\nabla^2U\succeq\Lambda$ almost everywhere on $\Omega'$, where $\Lambda$ is a continuous field of positive definite matrices on $\Omega'$. If $\mu$ is the probability measure on $\Omega$ proportional to $e^{-U}dy$, then
\[
\Var_\mu(u)\le\int\langle\Lambda^{-1}\nabla u,\nabla u\rangle\,d\mu\qquad\text{for every }u\in C^1(\R^m).
\]
\item\label{i:ineq-sphere} (Spheres.) The uniform probability measure on the unit sphere $S^{k-1}\subset\R^k$, $k\ge2$, with its spherical gradient, has Poincar\'e constant $1/(k-1)$, and so does the uniform measure on the unit hemisphere $\{\omega\in S^{k-1}:\omega_1\ge0\}$ with its reflecting form. In particular, $C_{\mathrm P}(\nu_N)=N/(N-1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For \ref{i:ineq-perturb}, we have
\[
\begin{aligned}
\Var_{\mu'}(f)&\le\int(f-\mu f)^2\,d\mu'\le(\sup\rho)\Var_\mu(f)\\
&\le(\sup\rho)\,C_{\mathrm P}(\mu)\int\Gamma(f)\,d\mu\le\frac{\sup\rho}{\inf\rho}\,C_{\mathrm P}(\mu)\int\Gamma(f)\,d\mu'.
\end{aligned}
\]
This is the Poincar\'e version of the perturbation argument of Holley and Stroock \cite[Lemma~5.1, pp.~1183--1184]{HolleyStroock1987}. The inequality in \ref{i:ineq-rothaus} is due to Rothaus \cite{Rothaus1985}; see also \cite[Lemma~4]{BartheRoberto2003}.
Applying it with $a=\mu(f)$, and then the hypothesis to $f-\mu(f)$, we obtain
\[
\Ent_\mu(f^2)\le\alpha\,\cE_\mu(f)+(\beta+2)\Var_\mu(f)\le\big(\alpha+(\beta+2)C_{\mathrm P}(\mu)\big)\cE_\mu(f).
\]
For a reflecting hemisphere or orthant obtained from a reflection-invariant smooth positive spherical law, the same Rothaus inequality follows by even extension and approximation in $H^1$, as in \cref{lem:ineq-reflection}. Consequently the tightening implication also holds for each of these reflecting forms, using its own Poincar\'e constant.
For \ref{i:ineq-ground}, \eqref{sgl-euclidean-ibp} with $f=u^2/w$ and $g=w$ gives
\[
\begin{aligned}
\int u^2\,\frac{-L_Aw}{w}\,d\pi_A&=\int\Gamma\Big(\frac{u^2}w,w\Big)\,d\pi_A\\
&=\int\big(2u\,\Gamma(u,\log w)-u^2\,\Gamma(\log w)\big)\,d\pi_A\le\int\Gamma(u)\,d\pi_A,
\end{aligned}
\]
where in the last step we used $|\nabla_Su-u\nabla_S\log w|^2\ge0$. This elementary inequality is the basis of the Lyapunov-function method; see \cite[Section~4.6.1, (4.6.4)--(4.6.5), p.~202]{BakryGentilLedoux2014}.
For the marginal generators below, the diffusion matrices are symmetric and positive definite on the open chart. The same proof then applies once the integration by parts produces no boundary term; we check this in each use. Item \ref{i:ineq-gross} is Gross's inequality \cite[Corollary~4.2, (3.4), p.~1073]{Gross1975}, multiplied by $2$.

For \ref{i:ineq-bl}, we first suppose that $U$ is smooth on $\bar\Omega$ and that $\nabla^2U$ is positive definite there. Then the claim with $\Lambda=\nabla^2U$ is \cite[Theorem~1.2(1)]{KolesnikovMilman2017},
applied with $1/N=0$ to the weighted manifold $\bar\Omega$ with the Euclidean metric and the measure $e^{-U}dy$. Its boundary is locally convex because $\Omega$ is convex, and its generalized Ricci tensor is $\nabla^2U$. For $\Omega=\R^m$ this is the inequality of Brascamp and Lieb \cite{BrascampLieb1976}. In general, let $U_\varepsilon=U*\phi_\varepsilon$ for a standard mollifier $\phi_\varepsilon$, defined on $\bar\Omega$ for small $\varepsilon$. The gradient $\nabla U$ is locally Lipschitz, and $\nabla^2U_\varepsilon=(\nabla^2U)*\phi_\varepsilon$. Fix $\theta\in(0,1)$. There exists $\varepsilon_0>0$ such that $\Lambda(y-w)\succeq(1-\theta)\Lambda(y)$ for $y\in\bar\Omega$ and $|w|\le\varepsilon_0$, because $\Lambda$ is continuous and positive definite on a compact neighborhood of $\bar\Omega$. Then $\nabla^2U_\varepsilon\succeq(1-\theta)\Lambda$ on $\bar\Omega$ for $\varepsilon\le\varepsilon_0$, and the smooth case gives the claim for $e^{-U_\varepsilon}$ with the factor $(1-\theta)^{-1}$. Finally, $U_\varepsilon\to U$ uniformly on $\bar\Omega$, and we may let $\varepsilon\to0$ and then $\theta\to0$.

For \ref{i:ineq-sphere}, the eigenvalues of the Laplacian of $S^{k-1}$ are $\ell(\ell+k-2)$, $\ell\ge0$, and the first positive one, $k-1$, has the linear functions as eigenfunctions. For $k\ge3$, this value also attains the Lichnerowicz bound \cite[Section~4.8, (4.8.1), p.~213]{BakryGentilLedoux2014}.
The reflecting form of the hemisphere corresponds to the functions on $S^{k-1}$ that are even in $\omega_1$, as in \cref{lem:ineq-reflection}, and $\omega_2$ is such an eigenfunction. Scaling by $\sqrt N$ gives $C_{\mathrm P}(\nu_N)=N/(N-1)$.
\end{proof}

\section{Ambient calculus for the quadratic generator}\label{sec:ineq-calculus}\label{sgl-euclidean-section}

The results of this section use only Euclidean derivatives, matrix algebra and \eqref{sgl-euclidean-ibp}. We fix a real symmetric matrix $A$, which we do not assume to be diagonal. For $x\in\Sph$, let
\[
\Pi_x=I-\frac{xx^\T}N,\qquad e_A(x)=\frac{x^\T Ax}N,\qquad b_A(x)=Ax-\Big(e_A(x)+\frac{N-1}N\Big)x.
\]
For a smooth function $u$ defined near $\Sph$, we write $Du$ and $D^2u$ for its Euclidean gradient and Hessian. Then
\begin{equation}\label{sgl-euclidean-generator}
L_Au=\operatorname{tr}(\Pi_xD^2u)+b_A(x)\cdot Du,\qquad\Gamma(u,v)=(Du)^\T \Pi_xDv
\end{equation}
on $\Sph$. The second formula holds because $\Pi_xDu$ is the tangential part of $Du$. For the first, we note that its right side depends only on the restriction of $u$ to $\Sph$. Indeed, suppose $u=0$ on $\Sph$. Then $\Pi_xDu=0$. For a unit vector $e$ orthogonal to $x$, the curve $\gamma_e(r)=(x+re)/(1+r^2/N)^{1/2}$ stays on $\Sph$ and satisfies $\gamma_e'(0)=e$ and $\gamma_e''(0)=-x/N$. Differentiating $u(\gamma_e(r))=0$ twice at $r=0$ gives $e^\T D^2u\,e=x\cdot Du/N$, and summing over an orthonormal basis of $x^\perp$, we find $\operatorname{tr}(\Pi_xD^2u)=(N-1)x\cdot Du/N$. Also, $Du$ is parallel to $x$, which gives $b_A(x)\cdot Du=(x\cdot Du)(x^\T Ax-Ne_A(x)-(N-1))/N=-(N-1)x\cdot Du/N$. The two terms cancel, and the right side vanishes. It suffices to check \eqref{sgl-euclidean-generator} for an extension that is constant along rays. For such $u$, the identities $x\cdot Du=0$ and $x^\T D^2u\,x=0$ imply that $\operatorname{tr}(\Pi_xD^2u)=\Delta u=\Delta_Su$, and $b_A(x)\cdot Du=(Ax)^\T \Pi_xDu$ is the drift term of $L_A$.

For a smooth positive function $w$ on $\Sph$, we define
\[
\Gamma_2(f)=\tfrac12\big(L_A\Gamma(f)-2\Gamma(f,L_Af)\big),\qquad
\Gamma_{w,2}(f)=\tfrac12\big(L_A(w\Gamma(f))-2w\,\Gamma(f,L_Af)\big).
\]

\begin{lemma}[Bochner formula in ambient coordinates]\label{sgl-ambient-bochner}
Let $f$ be smooth on $\Sph$, and extend it to $\{\sqrt N/2<|x|<2\sqrt N\}$ by $f(x)=f(\sqrt Nx/|x|)$. On $\Sph$, let
\[
g=Df,\qquad E=D^2f,\qquad \nabla_S^2f=\Pi_xE\Pi_x.
\]
Then $x\cdot g=0$, $\Gamma(f)=|g|^2$, and
\begin{align}
Ex&=-g,\qquad E=\nabla_S^2f-\frac{gx^\T+xg^\T}N,\label{sgl-block-decomposition}\\
\|E\|_{\mathrm{HS}}^2&=\|\nabla_S^2f\|_{\mathrm{HS}}^2+\frac{2|g|^2}N,\qquad
\operatorname{tr}(\Pi_xE^2)=\|\nabla_S^2f\|_{\mathrm{HS}}^2+\frac{|g|^2}N.\label{sgl-block-norms}
\end{align}
Moreover,
\begin{equation}\label{sgl-euclidean-bochner}
\Gamma_2(f)=\|\nabla_S^2f\|_{\mathrm{HS}}^2+g^\T\Big[\Big(e_A+1-\frac2N\Big)I-A\Big]g,
\end{equation}
and for every smooth positive $w$ on $\Sph$, with $a=\nabla_S\log w$,
\begin{equation}\label{sgl-euclidean-weighted-bochner}
\Gamma_{w,2}(f)=w\|\nabla_S^2f\|_{\mathrm{HS}}^2+w\,g^\T\Big[\Big(e_A+1-\frac2N+\frac{L_Aw}{2w}\Big)I-A\Big]g+2w\,\nabla_S^2f(a,g).
\end{equation}
\end{lemma}

Here $\nabla_S^2f(a,g)=a^\T(\nabla_S^2f)g$. The matrix $\nabla_S^2f$ represents the Hessian of $f$ on $\Sph$, since the extension is constant along rays, and \eqref{sgl-euclidean-bochner} is Bochner's formula for $L_A$, written in ambient coordinates; compare \cite[equations (1.38)--(1.41)]{ChafaiFathi2025}, with potential $V=-\frac12x^\T Ax$.
For $A=0$, the identity \eqref{sgl-euclidean-bochner} implies that $\Gamma_2(f)\ge(1-2/N)\Gamma(f)$, the curvature bound $\mathrm{Ric}=(N-2)/N$ of $\Sph$. The semigroup interpolation argument based on $\Gamma_2$ is the method of Bakry and \'Emery \cite{BakryEmery1985}; see \cite[Corollary~3.3.19, p.~163]{BakryGentilLedoux2014}. The weighted expression used here is computed directly in \eqref{sgl-euclidean-weighted-bochner} and specialized to the covariance weight in \cref{sgl-weighted-square}.

\begin{proof}
Since the extension is constant along rays, Euler's identity implies that $x\cdot Df=0$. Differentiating it once, we obtain $g+Ex=0$, and multiplying by $x^\T$ yields $x^\T Ex=0$. We decompose $E$ with the orthogonal projections $\Pi_x$ and $xx^\T/N$. Using $Ex=-g$ and $\Pi_xg=g$, we find $\Pi_xE(xx^\T/N)=-gx^\T/N$. Its transpose is $(xx^\T/N)E\Pi_x=-xg^\T/N$, and $(xx^\T/N)E(xx^\T/N)=0$. This proves \eqref{sgl-block-decomposition}. The three matrices $\nabla_S^2f$, $gx^\T/N$ and $xg^\T/N$ are orthogonal for the Hilbert--Schmidt inner product, since $(\nabla_S^2f)x=0$ and $x\cdot g=0$, and the last two have squared norm $|g|^2|x|^2/N^2=|g|^2/N$. This proves the first identity in \eqref{sgl-block-norms}. For the second, we compute $\Pi_xE=\nabla_S^2f-gx^\T/N$ and
\[
\Pi_xE^2=\Big(\nabla_S^2f-\frac{gx^\T}N\Big)\Big(\nabla_S^2f-\frac{gx^\T+xg^\T}N\Big)
=(\nabla_S^2f)^2-\frac{(\nabla_S^2f)g\,x^\T}N+\frac{gg^\T}N,
\]
whose trace is $\|\nabla_S^2f\|_{\mathrm{HS}}^2+|g|^2/N$.

Let $G=|Df|^2$ on the annulus. The function $G$ is homogeneous of degree $-2$, because the gradient of a function that is homogeneous of degree zero is homogeneous of degree $-1$. By Euler's identity, we have $x\cdot DG=-2G$ and $x^\T D^2G\,x=6G$. Also $DG=2Eg$ and $D^2G=2E^2+2\sum_jg_jD^2(\partial_jf)$; taking the trace, we find $\operatorname{tr}(D^2G)=2\|E\|_{\mathrm{HS}}^2+2g\cdot D\Delta f$. By \eqref{sgl-euclidean-generator}, using $x^\T Eg=-|g|^2$, we find
\[
L_AG=2\|E\|_{\mathrm{HS}}^2+2g\cdot D\Delta f-\frac{6G}N+2g^\T EAx+2\Big(e_A+\frac{N-1}N\Big)G.
\]
By \eqref{sgl-euclidean-generator}, the function $\Delta f+Ax\cdot Df$ is an extension of $L_Af$, since $x\cdot Df=0$ and $x^\T Ex=0$. Its gradient is $D\Delta f+Ag+EAx$, and taking the inner product with $g$, we find
\[
2\Gamma(f,L_Af)=2g\cdot D\Delta f+2g^\T Ag+2g^\T EAx.
\]
Subtracting and using the first identity in \eqref{sgl-block-norms}, we have
\[
\Gamma_2(f)=\|E\|_{\mathrm{HS}}^2+\Big(e_A+1-\frac4N\Big)|g|^2-g^\T Ag,
\]
which is \eqref{sgl-euclidean-bochner}. Finally, by the product rule $L_A(wG)=wL_AG+GL_Aw+2\Gamma(w,G)$, we have
\[
\Gamma_{w,2}(f)=w\Gamma_2(f)+\tfrac12G\,L_Aw+\Gamma(w,G).
\]
The tangential part of $DG=2Eg$ is $2\Pi_xEg=2(\nabla_S^2f)g$ by \eqref{sgl-block-decomposition}. Since $a=\nabla_S\log w$, we have $\Gamma(w,G)=2w\,\nabla_S^2f(a,g)$, which proves \eqref{sgl-euclidean-weighted-bochner}.
\end{proof}

\begin{corollary}[Gradient of the norm of the gradient]\label{sgl-gradient-norm}
In the notation of \cref{sgl-ambient-bochner}, for every $\varepsilon>0$ the function $u_\varepsilon=(\Gamma(f)+\varepsilon^2)^{1/2}$ satisfies
\[
\Gamma(u_\varepsilon)=\frac{|(\nabla_S^2f)g|^2}{|g|^2+\varepsilon^2}\le\|\nabla_S^2f\|_{\mathrm{HS}}^2.
\]
\end{corollary}

\begin{proof}
As shown at the end of the previous proof, the tangential gradient of $\Gamma(f)=G$ is $2(\nabla_S^2f)g$. Using the chain rule, we find $\nabla_Su_\varepsilon=(\nabla_S^2f)g/u_\varepsilon$, and the claim follows from $|(\nabla_S^2f)g|\le\|\nabla_S^2f\|_{\mathrm{HS}}|g|$.
\end{proof}

We now use the equilibrium covariance $Q=(zI-A)^{-1}$ as a weight. Let
\[
\varphi(x)=\frac{x^\T Qx}N,\qquad x\in\Sph.
\]
Note that $1/s\le\varphi\le1/d$ on $\Sph$, because the eigenvalues of $Q$ lie in $[1/s,1/d]$.

\begin{lemma}[The weight $\varphi$ and a weighted curvature bound]\label{sgl-weighted-square}
Let $a=\nabla_S\log\varphi$ and $J=(\kappa+\kappa^{-1}-2)/N$. Then
\begin{equation}\label{sgl-F-cancellation}
L_A\varphi=2(z-1-e_A)\varphi,\qquad |a|^2\le J,
\end{equation}
and, in the notation of \cref{sgl-ambient-bochner},
\begin{equation}\label{sgl-canonical-weighted-identity}
\Gamma_{\varphi,2}(f)=\varphi\Big\{\|\nabla_S^2f\|_{\mathrm{HS}}^2+2\nabla_S^2f(a,g)+g^\T\Big[(zI-A)-\frac2NI\Big]g\Big\}.
\end{equation}
In particular, with $r_0=d-(\kappa+\kappa^{-1})/N$,
\begin{equation}\label{sgl-canonical-curvature}
\Gamma_{\varphi,2}(f)\ge r_0\,\varphi\,\Gamma(f).
\end{equation}
\end{lemma}

The identity \eqref{sgl-canonical-weighted-identity} and the bound \eqref{sgl-canonical-curvature} hold for every symmetric $A$, also when $r_0\le0$.

\begin{proof}
By \eqref{sgl-euclidean-generator} with $D\varphi=2Qx/N$ and $D^2\varphi=2Q/N$, and using $\operatorname{tr}Q=N$, we have
\[
\begin{aligned}
L_A\varphi&=\frac2N\Big(\operatorname{tr}Q-\frac{x^\T Qx}N\Big)+\frac2N\Big(x^\T AQx-\Big(e_A+\frac{N-1}N\Big)x^\T Qx\Big)\\
&=2-2\varphi+\frac2Nx^\T AQx-2e_A\varphi.
\end{aligned}
\]
Recall that $AQ=zQ-I$. Then $x^\T AQx=Nz\varphi-N$, and the first identity in \eqref{sgl-F-cancellation} follows. For the second, we work in an eigenbasis of $A$ and write $\omega_i=x_i^2/N$, so that $\omega_i\ge0$ and $\sum_i\omega_i=1$. We have
\[
|a|^2=\frac{4}{N^2\varphi^2}\Big(|Qx|^2-N\varphi^2\Big)=\frac4N\bigg(\frac{\sum_i\omega_iq_i^2}{(\sum_i\omega_iq_i)^2}-1\bigg),
\]
where we used that the tangential part of $D\varphi$ is $2Qx/N-2\varphi x/N$. Let $\ell=1/s$ and $\bar u=1/d$. Then $q_i\in[\ell,\bar u]$, and therefore $q_i^2\le(\ell+\bar u)q_i-\ell\bar u$. With $m=\sum_i\omega_iq_i\in[\ell,\bar u]$, the ratio above is at most $((\ell+\bar u)m-\ell\bar u)/m^2$. As a function of $m>0$, this is maximized at $m=2\ell\bar u/(\ell+\bar u)$, where it equals $(\ell+\bar u)^2/(4\ell\bar u)=(\kappa+2+\kappa^{-1})/4$. We conclude that $|a|^2\le(\kappa+\kappa^{-1}-2)/N=J$. This is the elementary form of the Kantorovich inequality \cite[pp.~142--143]{Kantorovich1948}. For the equivalent second-moment form and its earlier history, including the work of Frucht, see \cite[Section~1, (1.3)]{Moslehian2013}.

Inserting $L_A\varphi/(2\varphi)=z-1-e_A$ into \eqref{sgl-euclidean-weighted-bochner}, we find that the function $e_A$ cancels, which proves \eqref{sgl-canonical-weighted-identity}. For \eqref{sgl-canonical-curvature}, let $T=(ag^\T+ga^\T)/2$. Then $\langle\nabla_S^2f,T\rangle_{\mathrm{HS}}=\nabla_S^2f(a,g)$ and $\|T\|_{\mathrm{HS}}^2=(|a|^2|g|^2+(a\cdot g)^2)/2\le|a|^2|g|^2$. Completing the square, we find
\[
\|\nabla_S^2f\|_{\mathrm{HS}}^2+2\nabla_S^2f(a,g)=\|\nabla_S^2f+T\|_{\mathrm{HS}}^2-\|T\|_{\mathrm{HS}}^2\ge-|a|^2|g|^2\ge-J|g|^2.
\]
The eigenvalues of $zI-A$ are at least $d$. Inserting these two bounds into \eqref{sgl-canonical-weighted-identity}, we obtain $\Gamma_{\varphi,2}(f)\ge\varphi(d-2/N-J)|g|^2=r_0\varphi\Gamma(f)$.
\end{proof}

\begin{theorem}[Weighted gradient estimate and spectral gap]\label{sgl-semigroup-gradient}\label{ht-trace-contraction}
Let $r_0=d-(\kappa+\kappa^{-1})/N$. For every $t\ge0$ and every smooth $f$ on $\Sph$,
\begin{equation}\label{sgl-weighted-gradient}
\varphi\,\Gamma(P_t^Af)\le e^{-2r_0t}P_t^A\big(\varphi\,\Gamma(f)\big),\qquad
\Gamma(P_t^Af)\le\kappa\,e^{-2r_0t}P_t^A\Gamma(f).
\end{equation}
If $r_0>0$, then $\lambda_{\mathrm{gap}}(L_A)\ge r_0$. These conclusions remain true when $r_0$ is replaced by any smaller number, for instance by $r=d-(\kappa+1+\kappa^{-1})/N=r_0-1/N$.
\end{theorem}

\begin{proof}
Fix $t>0$. The function $(u,x)\mapsto P_u^Af(x)$ is smooth on $[0,t]\times\Sph$, by parabolic regularity on the compact manifold $\Sph$. For $0\le u\le t$, let
\[
\mathcal K(u)=e^{-2r_0u}P_u^A\big(\varphi\,\Gamma(P^A_{t-u}f)\big).
\]
Using $\partial_uP^A_{t-u}f=-L_AP^A_{t-u}f$ and the definition of $\Gamma_{\varphi,2}$, we find
\[
\begin{aligned}
\mathcal K'(u)&=e^{-2r_0u}P_u^A\Big(L_A\big(\varphi\Gamma(P^A_{t-u}f)\big)-2\varphi\Gamma\big(P^A_{t-u}f,L_AP^A_{t-u}f\big)-2r_0\varphi\Gamma(P^A_{t-u}f)\Big)\\
&=2e^{-2r_0u}P_u^A\Big(\Gamma_{\varphi,2}(P^A_{t-u}f)-r_0\varphi\Gamma(P^A_{t-u}f)\Big),
\end{aligned}
\]
which is nonnegative by \eqref{sgl-canonical-curvature} and the positivity of $P_u^A$. Comparing $\mathcal K(0)$ and $\mathcal K(t)$ proves the first inequality in \eqref{sgl-weighted-gradient}. The second follows from $1/s\le\varphi\le1/d$.

Let $f$ be a nonconstant smooth eigenfunction, $L_Af=-\lambda f$. By \eqref{sgl-euclidean-ibp}, we have $\int L_A(\varphi\Gamma(f))\,d\pi_A=0$. Using also $\Gamma(f,L_Af)=-\lambda\Gamma(f)$, we find
\[
\int\Gamma_{\varphi,2}(f)\,d\pi_A=\lambda\int\varphi\,\Gamma(f)\,d\pi_A.
\]
The last integral is positive. Integrating \eqref{sgl-canonical-curvature}, we find $\lambda\ge r_0$. Since this holds for every nonconstant eigenfunction, we conclude that $\lambda_{\mathrm{gap}}(L_A)\ge r_0$. The last assertion is immediate, since $e^{-2r_0t}\le e^{-2rt}$ and $r\le r_0$.
\end{proof}

The rate $r_0$ is positive only when $d>(\kappa+\kappa^{-1})/N$. Near the critical temperature, $\kappa$ is of order $d^{-1}$, and this condition requires $Nd^2$ to be large. The next section proves a lower bound on $\lambda_{\mathrm{gap}}(L_A)$ without this restriction, and \cref{sec:ineq-few,sec:ineq-critical} treat the critical window, where $Nd^2$ tends to zero.

\section{Many precisions comparable to the smallest one}\label{sec:ineq-many}

In this section, $A$ is diagonal, with precisions $p_i$, variances $q_i$, smallest precision $d=p_1$ and weight $\varphi=x^\T Qx/N$, as in \cref{sec:ineq-setting,sec:ineq-calculus}. Let $L\ge1$, and let $K\subset\{1,\dots,N\}$ be a set of $k\ge3$ indices such that
\begin{equation}\label{eq:ineq-many-hyp}
p_i\le L\,d\qquad\text{for every }i\in K.
\end{equation}
We write $\ell=k-2$ and $S_K(x)=\sum_{i\in K}x_i^2$. The gradient of $\log\varphi$ can be large where the coordinates in $K$ are small. The following inequality, of Hardy type, controls its square on average by $1/S_K$, which is small on average when $k$ is large.

\begin{lemma}[A Hardy-type inequality]\label{lem:ineq-hardy}
Assume \eqref{eq:ineq-many-hyp}. For every smooth $u$ on $\Sph$,
\begin{equation}\label{cg-many-soft-hardy}
\pi_A\big(\Gamma(\log\varphi)\,u^2\big)\le\frac{8L^2d}{k-2}\,\pi_A(u^2)+\frac{32L(1+L)}{(k-2)^2}\,\pi_A\big(\Gamma(u)\big).
\end{equation}
\end{lemma}

\begin{proof}
Since $L_A=L_{-P}$ and $\pi_A=\pi_{-P}$, we may assume that $A=-P$, so that $z=0$ and $e_A=-\bar p$, where $\bar p(x)=N^{-1}\sum_ip_ix_i^2$. By \eqref{sgl-euclidean-generator}, for every $i$,
\[
L_Ax_i^2=2-2x_i^2-2p_ix_i^2+2\bar p\,x_i^2.
\]
Multiplying by $q_i/N$ and summing over $i$, and using $\sum_iq_i=N$ and $|x|^2=N$, we find $L_A\varphi=2(\bar p-1)\varphi$, in agreement with \eqref{sgl-F-cancellation}. It follows that $L_A\log\varphi=2\bar p-2-\Gamma(\log\varphi)$. Summing over $i\in K$ instead, and using $\Gamma(S_K)=4S_K-4S_K^2/N$, we find
\[
L_A\log S_K=\frac{L_AS_K}{S_K}-\frac{\Gamma(S_K)}{S_K^2}=\frac{2(k-2)}{S_K}-2-2\bar p_K+2\bar p+\frac4N,
\qquad \bar p_K=\frac{\sum_{i\in K}p_ix_i^2}{S_K}.
\]
Let $\Upsilon=\log(S_K/\varphi)$. Subtracting the two identities, we obtain
\begin{equation}\label{eq:ineq-hardy-drift}
L_A\Upsilon=\frac{2(k-2)}{S_K}-2\bar p_K+\frac4N+\Gamma(\log\varphi).
\end{equation}
By the computation of $|a|^2$ in the proof of \cref{sgl-weighted-square},
\[
\Gamma(\log\varphi)=\frac{4\sum_iq_i^2x_i^2}{(\sum_iq_ix_i^2)^2}-\frac4N\le\frac{4q_1}{\sum_{i\in K}q_ix_i^2}\le\frac{4L}{S_K},
\]
where we used $q_i\le q_1=1/d$ for all $i$ and $q_i\ge1/(Ld)$ for $i\in K$. Together with $\Gamma(\log S_K)\le4/S_K$, this gives $\Gamma(\Upsilon)\le2\Gamma(\log S_K)+2\Gamma(\log\varphi)\le8(1+L)/S_K$.

We claim that
\begin{equation}\label{eq:ineq-hardy-ibp}
\int u^2L_A\Upsilon\,d\pi_A=-2\int u\,\Gamma(u,\Upsilon)\,d\pi_A.
\end{equation}
If $k=N$, then $S_K=N$, the function $\Upsilon$ is smooth, and \eqref{eq:ineq-hardy-ibp} is a case of \eqref{sgl-euclidean-ibp}. If $k<N$, then $\Upsilon$ is smooth on $\{S_K>0\}$, and $|L_A\Upsilon|$ and $\Gamma(\Upsilon)$ are bounded by a constant multiple of $1/S_K$. Under $\nu_N$, the variable $S_K/N$ has the Beta$(k/2,(N-k)/2)$ distribution, whose density is proportional to $s^{k/2-1}(1-s)^{(N-k)/2-1}$, and $1/S_K$ is integrable because $k\ge3$; the same holds under $\pi_A$, whose density with respect to $\nu_N$ is bounded. For $0<\varepsilon<N$, we apply the divergence theorem on $\{S_K>\varepsilon\}$. Its boundary $\{S_K=\varepsilon\}$ is a product of spheres of dimensions $k-1$ and $N-k-1$ with radii $\sqrt\varepsilon$ and $\sqrt{N-\varepsilon}$, and its $(N-2)$-dimensional volume is at most $C_{N,k}\varepsilon^{(k-1)/2}$. The normal derivative of $\Upsilon$ there is at most $\Gamma(\Upsilon)^{1/2}\le(8(1+L)/\varepsilon)^{1/2}$. The boundary term is $O(\varepsilon^{(k-2)/2})$, which tends to zero, and the two integrals over $\{S_K>\varepsilon\}$ converge to those in \eqref{eq:ineq-hardy-ibp} by dominated convergence. This proves \eqref{eq:ineq-hardy-ibp}.

Let $n=\pi_A(u^2)$, $U=\pi_A(u^2/S_K)$ and $E=\pi_A(\Gamma(u))$. In \eqref{eq:ineq-hardy-drift}, we drop the nonnegative terms $4/N+\Gamma(\log\varphi)$ and use $\bar p_K\le Ld$. Then \eqref{eq:ineq-hardy-ibp} and the Cauchy--Schwarz inequality give
\[
\begin{aligned}
2(k-2)U-2Ld\,n&\le2\big(\pi_A(u^2\Gamma(\Upsilon))\big)^{1/2}E^{1/2}\\
&\le2\big(8(1+L)UE\big)^{1/2}\le(k-2)U+\frac{8(1+L)}{k-2}E.
\end{aligned}
\]
Absorbing the term $(k-2)U$, we find $U\le2Ld\,n/(k-2)+8(1+L)E/(k-2)^2$. Multiplying by $4L$ and using $\Gamma(\log\varphi)\le4L/S_K$, we obtain \eqref{cg-many-soft-hardy}.
\end{proof}

\begin{theorem}[Spectral gap when many precisions are comparable to the smallest one]\label{ht-many-soft-sharp-gaps}
Assume \eqref{eq:ineq-many-hyp}, and set
\[
A_{\mathrm H}=\frac{8L^2d}{\ell},\qquad B_{\mathrm H}=\frac{32L(1+L)}{\ell^2},\qquad \rho_\varepsilon=\frac12+\frac1{4\varepsilon}\quad(\varepsilon>0).
\]
\begin{enumerate}[label=(\roman*)]
\item For every smooth $f$ on $\Sph$,
\begin{equation}\label{ht-many-soft-gradient-hardy}
\pi_A\big(\Gamma(\log\varphi)\Gamma(f)\big)\le A_{\mathrm H}\,\pi_A\big(\Gamma(f)\big)+B_{\mathrm H}\,\pi_A\big(\|\nabla_S^2f\|_{\mathrm{HS}}^2\big).
\end{equation}
\item Let $f$ be a nonconstant smooth function with $L_Af=-\lambda f$, and write $E_1=\pi_A(\Gamma(f))$ and $E_2=\pi_A(\|\nabla_S^2f\|_{\mathrm{HS}}^2)$. Then for every $\varepsilon>0$,
\begin{equation}\label{ht-many-soft-bochner-lower}
\lambda E_1\ge(1-\varepsilon-\rho_\varepsilon B_{\mathrm H})\,E_2+\Big(d-\frac2N-\rho_\varepsilon A_{\mathrm H}\Big)E_1.
\end{equation}
\item If $\ell\ge64L^2$, then
\[
\lambda_{\mathrm{gap}}(L_A)\ge d-\frac2N-\frac{8L^2d}{\ell}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
For (i), we apply \cref{lem:ineq-hardy} in the form
\begin{equation}\label{ht-many-soft-hardy-coefficients}
\pi_A\big(\Gamma(\log\varphi)u^2\big)\le A_{\mathrm H}\,\pi_A(u^2)+B_{\mathrm H}\,\pi_A\big(\Gamma(u)\big)
\end{equation}
to the smooth function $u_\varepsilon=(\Gamma(f)+\varepsilon^2)^{1/2}$. Using $\Gamma(f)\le u_\varepsilon^2$ and the bound $\Gamma(u_\varepsilon)\le\|\nabla_S^2f\|_{\mathrm{HS}}^2$ of \cref{sgl-gradient-norm}, we find
\[
\pi_A\big(\Gamma(\log\varphi)\Gamma(f)\big)\le\pi_A\big(\Gamma(\log\varphi)u_\varepsilon^2\big)\le A_{\mathrm H}\big(E_1+\varepsilon^2\big)+B_{\mathrm H}E_2,
\]
and we let $\varepsilon\to0$.

For (ii), we again take $A=-P$, so that $e_A=-\bar p$ and \eqref{sgl-euclidean-bochner} reads
\[
\Gamma_2(f)=\|\nabla_S^2f\|_{\mathrm{HS}}^2+\sum_ip_ig_i^2+\Big(1-\frac2N-\bar p\Big)|g|^2,
\]
with $g=Df$ as in \cref{sgl-ambient-bochner}. Recall from the proof of \cref{lem:ineq-hardy} that $1-\bar p=-\frac12L_A\log\varphi-\frac12\Gamma(\log\varphi)$. By \eqref{sgl-euclidean-ibp}, $\pi_A(\Gamma_2(f))=\pi_A((L_Af)^2)=\lambda E_1$. Also by \eqref{sgl-euclidean-ibp}, and since the tangential gradient of $\Gamma(f)$ is $2(\nabla_S^2f)g$,
\[
-\frac12\int(L_A\log\varphi)\,\Gamma(f)\,d\pi_A=\frac12\int\Gamma\big(\log\varphi,\Gamma(f)\big)\,d\pi_A=\int\nabla_S^2f(a,g)\,d\pi_A,
\]
where $a=\nabla_S\log\varphi$. Integrating the expression for $\Gamma_2(f)$, we obtain
\[
\lambda E_1=E_2+\pi_A\Big(\sum_ip_ig_i^2\Big)-\frac2NE_1+\pi_A\big(\nabla_S^2f(a,g)\big)-\frac12\pi_A\big(\Gamma(\log\varphi)\Gamma(f)\big).
\]
We have $\sum_ip_ig_i^2\ge d|g|^2$, and $|\nabla_S^2f(a,g)|\le\varepsilon\|\nabla_S^2f\|_{\mathrm{HS}}^2+|a|^2|g|^2/(4\varepsilon)$ with $|a|^2=\Gamma(\log\varphi)$. Inserting these bounds, we have
\[
\lambda E_1\ge(1-\varepsilon)E_2+\Big(d-\frac2N\Big)E_1-\rho_\varepsilon\,\pi_A\big(\Gamma(\log\varphi)\Gamma(f)\big),
\]
and \eqref{ht-many-soft-bochner-lower} follows from \eqref{ht-many-soft-gradient-hardy}.

For (iii), we take $\varepsilon=1/2$, so that $\rho_\varepsilon=1$. If $\ell\ge64L^2$, then $B_{\mathrm H}\le64L^2/\ell^2\le1/(64L^2)<1/2$, and the coefficient of $E_2$ in \eqref{ht-many-soft-bochner-lower} is nonnegative. Dropping this term and dividing by $E_1>0$, we find $\lambda\ge d-2/N-A_{\mathrm H}$ for every nonconstant eigenfunction, which proves (iii).
\end{proof}

\begin{corollary}[Poincar\'e inequality when many precisions are comparable to the smallest one]\label{cg-many-soft-pi}
Assume \eqref{eq:ineq-many-hyp} with $\ell\ge64L^2$, and suppose that $Nd\ge8$. Then $C_{\mathrm P}(\pi_A)\le2/d$. The same bound holds for every coordinate hemisphere with its reflecting form and for the coordinate-even sector. Equivalently, in terms of the half-precisions $r_i=p_i/2$ and $r_{\min}=d/2$: if $r_i\le Lr_{\min}$ for $i\in K$, $k-2\ge64L^2$, and $Nr_{\min}\ge4$, then $C_{\mathrm P}(\pi_A)\le1/r_{\min}$.
\end{corollary}

\begin{proof}
Under these hypotheses, $8L^2d/\ell\le d/8$ and $2/N\le d/4$. \Cref{ht-many-soft-sharp-gaps} implies that $\lambda_{\mathrm{gap}}(L_A)\ge5d/8\ge d/2$, that is, $C_{\mathrm P}(\pi_A)\le2/d$. The other cases follow from \cref{lem:ineq-reflection}.
\end{proof}

Several later arguments apply these inequalities to conditional laws on spheres of other radii. We record the scaling.

\begin{remark}[Spheres of other radii]\label{rem:ineq-scaling}
Let $n\ge2$, $S>0$ and $v\in(0,\infty)^n$ with $\sum_iv_i=S$, and let $\mu_v$ be the probability measure on $\{y\in\R^n:|y|^2=S\}$ proportional to $\exp(-\sum_iy_i^2/(2v_i))$ times the surface measure, as in \eqref{gp-pin-definition}, with the spherical Dirichlet form of that sphere. The map $x\mapsto(S/n)^{1/2}x$ carries $\mu_{nv/S}$ on $S_n$ to $\mu_v$. If $f$ is a function on $\{|y|^2=S\}$ and $f'(x)=f((S/n)^{1/2}x)$, then $\Gamma(f')=(S/n)\Gamma(f)$ at corresponding points, while variances and entropies are unchanged. It follows that $C_{\mathrm P}(\mu_v)=(S/n)C_{\mathrm P}(\mu_{nv/S})$, and similarly for $C_{\mathrm{LS}}$. With $r_i=1/(2v_i)$ and $r_{\min}=\min_ir_i$, \cref{cg-many-soft-pi} reads as follows: if $r_i\le Lr_{\min}$ for $k$ indices $i$, with $k-2\ge64L^2$, and $Sr_{\min}\ge4$, then $C_{\mathrm P}(\mu_v)\le1/r_{\min}$. Likewise, the inequalities of \cref{cg-three-soft-lsi} below hold for $\mu_v$ in the form $C_{\mathrm{LS}}(\mu_v)\le C_\delta\max_iv_i+C_\delta C_{\mathrm P}(\mu_v)$, since this form is invariant under the scaling.
\end{remark}

\section{Logarithmic Sobolev inequalities from a Gaussian extension}\label{sec:ineq-lsi}\label{cg-tube-section}

In this section, $q\in(0,\infty)^N$ satisfies $\sum_iq_i=N$, and $\mu=\mu_q$; recall from \cref{sec:ineq-setting} that $\mu_q=\pi_A$ for $A=-\diag(q_1^{-1},\dots,q_N^{-1})$, whose smallest precision is $1/\max_iq_i$. We write $|q|^2=\sum_iq_i^2$. Let $G_1,\dots,G_N$ be independent standard Gaussian variables, and let $h_q$ be the density of $\sum_iq_iG_i^2$. The number $h_q(N)$ is the value of this density at its mean $\E\sum_iq_iG_i^2=N$.

Recall that $\mu_q$ is the conditional law of a Gaussian vector given that its squared norm equals $N$. In the next proof, we extend a function $f$ on $\Sph$ to Gaussian space, in a thin layer outside the sphere, so that the Gaussian norm, energy and entropy of the extension are controlled by those of $f$. We then apply the Gaussian logarithmic Sobolev inequality to the extension. The extension must compensate for the Jacobian of the coarea formula, which varies along the sphere. We obtain a logarithmic Sobolev inequality with an additive error term, which we then remove with a Poincar\'e inequality.

\begin{theorem}[A logarithmic Sobolev inequality with an error term]\label{cg-canonical-tube-entropy}
After relabeling the coordinates, let $q_1\ge q_2\ge\dots\ge q_N$, and write $\osc q=q_1-q_N$. Fix $\eta\in(0,1]$ and suppose that
\begin{equation}\label{eq:ineq-tube-hyp}
|q|^2\ge(1+\eta)(\osc q)^2.
\end{equation}
There exists $C_\eta<\infty$, depending only on $\eta$, such that for every $f\in H^1(\Sph)$,
\begin{align}
\Ent_\mu(f^2)&\le C_\eta\,q_1\,\cE_\mu(f)+\big[C_\eta+\log\big(h_q(N)^2|q|^2\big)\big]\mu(f^2),\label{cg-canonical-tube-defect}\\
\Ent_\mu(f^2)&\le C_\eta\,q_1\,\cE_\mu(f)+\Big[C_\eta+\log\frac{|q|^2}{q_1q_2}\Big]\mu(f^2).\label{cg-tube-physical-defective-entropy}
\end{align}
Moreover,
\begin{equation}\label{cg-tube-physical-lsi-from-actual-pi}
C_{\mathrm{LS}}(\mu)\le C_\eta\,q_1+\Big[C_\eta+2+\log\frac{|q|^2}{q_1q_2}\Big]C_{\mathrm P}(\mu).
\end{equation}
The same three inequalities hold for every coordinate hemisphere and for the coordinate-even sector, with $\Ent$, $\cE$ and $C_{\mathrm P}$ of that form. In particular, if $q_2\ge\delta q_1$ and $|q|^2\le K'q_1^2$ for some $\delta\in(0,1]$ and $K'<\infty$, then $C_{\mathrm{LS}}(\mu)\le C_\delta q_1+C_{\delta,K'}C_{\mathrm P}(\mu)$.
\end{theorem}

In terms of the half-precisions $r_i=1/(2q_i)$, the first term is $C_\eta q_1=C_\eta/(2\min_ir_i)$.

\begin{proof}
The proof has seven steps. Step~1 transfers the problem to an ellipsoid in Gaussian coordinates. Step~2 proves a weighted estimate on the ellipsoid. Steps~3--5 construct the extension along a normal flow and bound its norm and energy. Step~6 applies the Gaussian logarithmic Sobolev inequality and absorbs a logarithmic weight. Step~7 bounds $h_q(N)$ and concludes. We may take $f$ smooth, by the density argument of \cref{sec:ineq-setting}. By \cref{lem:ineq-reflection}, it suffices to prove \eqref{cg-canonical-tube-defect} and \eqref{cg-tube-physical-defective-entropy} on the full sphere: they then hold for every hemisphere and for the orthant, and \eqref{cg-tube-physical-lsi-from-actual-pi} for each of these forms follows from \cref{lem:ineq-tools}\ref{i:ineq-rothaus}, since the bracket in \eqref{cg-tube-physical-defective-entropy} is nonnegative (see Step~7).

\paragraph{Step 1: an ellipsoid in Gaussian coordinates.}
Let $Q=\diag(q_1,\dots,q_N)$, $\mathcal Q(y)=y^\T Qy$, and $\varpi(y)=y^\T Q^2y=|\nabla\mathcal Q(y)|^2/4$. For $\ell>0$, the level set $E_\ell=\{\mathcal Q=\ell\}$ is a smooth ellipsoid with unit normal $n=Qy/\varpi^{1/2}$. Let $\gamma$ be the standard Gaussian measure on $\R^N$ and $\sigma_\ell$ the surface measure of $E_\ell$. By the coarea formula \cite[Chapter~2, Section~6, (6.3), p.~66]{Simon2014}, for bounded measurable $g$,
\[
\int g\,d\gamma=\int_0^\infty\int_{E_\ell}g(y)\,\frac{e^{-|y|^2/2}}{(2\pi)^{N/2}\,2\varpi(y)^{1/2}}\,\sigma_\ell(dy)\,d\ell .
\]
In particular, the inner integral with $g=1$ is $h_q(\ell)$, and the probability measure $\mu^{(\ell)}$ on $E_\ell$ with density proportional to $e^{-|y|^2/2}\varpi^{-1/2}$ with respect to $\sigma_\ell$ is the conditional law of a standard Gaussian vector $G$ given $\mathcal Q(G)=\ell$. The vector $X=Q^{1/2}G$ has independent $\cN(0,q_i)$ coordinates and $|X|^2=\mathcal Q(G)$. By the coarea formula in the coordinates $x$, where $|\nabla|x|^2|$ is constant on each sphere, the conditional law of $X$ given $|X|^2=\ell$ is proportional to $e^{-\sum_ix_i^2/(2q_i)}$ times the surface measure; for $\ell=N$ this is $\mu_q$. Both families of conditional laws depend continuously on $\ell$, and they describe the same random vector given the same variable. We conclude that $\mu^E=\mu^{(N)}$ is the image of $\mu_q$ under $x\mapsto Q^{-1/2}x$. We write $E=E_N$.

Let $\Gamma_E(\hat f)=|(I-nn^\T)\nabla\hat f|^2$ be the Euclidean tangential energy on $E$. For $f$ smooth near $\Sph$, let $\hat f(y)=f(Q^{1/2}y)$. Using $\partial_{y_i}\hat f=q_i^{1/2}\partial_if$ and $\nabla\mathcal Q=2Qy$, we find, at $x=Q^{1/2}y$,
\[
\Gamma_E(\hat f)=\min_{b\in\R}\big|\nabla\hat f-2bQy\big|^2=\min_{b\in\R}\sum_iq_i\big(\partial_if-2bx_i\big)^2\le q_1\min_{b\in\R}\sum_i\big(\partial_if-2bx_i\big)^2=q_1\Gamma(f).
\]
Here $\partial_if$ are the derivatives of any smooth extension of $f$, and both minima are tangential energies, which do not depend on the extension. The image map preserves $\Ent$ and $\mu(f^2)$, and it suffices to show that for every smooth $f$ on $E$,
\begin{equation}\label{eq:ineq-tube-goal}
\Ent_{\mu^E}(f^2)\le C_\eta\int\Gamma_E(f)\,d\mu^E+\big[C_\eta+\log\big(h_q(N)^2|q|^2\big)\big]\mu^E(f^2).
\end{equation}

\paragraph{Step 2: a weighted estimate on $E$.}
For $y\in E$, let $w_i(y)=q_i^2y_i^2/\varpi(y)$. These weights form a probability vector, and we write $\langle q\rangle_w=\sum_iw_iq_i$ and $\Var_w(q)=\sum_iw_iq_i^2-\langle q\rangle_w^2$. Then $\langle q\rangle_w\in[q_N,q_1]$ and $\Var_w(q)\le(\osc q)^2/4$. The generator $L_E$ of the form $\int\Gamma_E\,d\mu^E$ is $\Delta_E+\nabla_E\log\rho\cdot\nabla_E$, where $\rho\propto e^{-|y|^2/2}\varpi^{-1/2}$ and $\Delta_E$ is the Laplace--Beltrami operator of $E$. For a smooth function $f$ defined near $E$, we have $\Delta_Ef=\operatorname{tr}((I-nn^\T)D^2f)-(\operatorname{div}n)\,n\cdot Df$, where $\operatorname{div}n=(\operatorname{tr}Q-\langle q\rangle_w)/\varpi^{1/2}$ is the mean curvature of $E$. The tangential part of $\nabla\log\rho=-y-Q^2y/\varpi$ is $-y+\mathcal Q(y)Qy/\varpi-Q^2y/\varpi+\langle q\rangle_wQy/\varpi$, since $n\cdot y=\mathcal Q(y)/\varpi^{1/2}$ and $n\cdot Q^2y=\langle q\rangle_w\varpi^{1/2}$. Adding the term $-(\operatorname{div}n)\,n\cdot Df$ and using $\operatorname{tr}Q=N=\mathcal Q(y)$ on $E$, we obtain
\[
L_Ef=\operatorname{tr}\big((I-nn^\T)D^2f\big)+\Big(-y-\frac{Q^2y}{\varpi}+\frac{2\langle q\rangle_wQy}{\varpi}\Big)\cdot Df .
\]
For $\varpi$, with $D\varpi=2Q^2y$ and $D^2\varpi=2Q^2$, this formula gives
\begin{equation}\label{cg-tube-conditional-p-identities}
\begin{gathered}
L_E\varpi=2|q|^2-2\varpi-4\Var_w(q),\qquad\Gamma_E(\varpi)=4\varpi\Var_w(q),\\
L_E\log\varpi=\frac{2|q|^2}{\varpi}-2-\frac{8\Var_w(q)}{\varpi}.
\end{gathered}
\end{equation}
The formula for $\Gamma_E(\varpi)$ uses only the normal $n$ and holds on every level set $E_\ell$. Let $\mathcal W=\varpi^{-\eta}$. Then
\[
\frac{-L_E\mathcal W}{\mathcal W}=\eta L_E\log\varpi-\eta^2\Gamma_E(\log\varpi)=\frac{2\eta|q|^2-(8\eta+4\eta^2)\Var_w(q)}{\varpi}-2\eta\ge\frac{\Lambda_\eta}{\varpi}-2\eta,
\]
with $\Lambda_\eta=\eta[2|q|^2-(2+\eta)(\osc q)^2]$. We claim $\Lambda_\eta\ge\eta^2q_1^2/4$. If $\osc q\ge q_1/2$, then \eqref{eq:ineq-tube-hyp} implies that $2|q|^2-(2+\eta)(\osc q)^2\ge\eta(\osc q)^2$, and $\Lambda_\eta\ge\eta^2(\osc q)^2\ge\eta^2q_1^2/4$. If $\osc q<q_1/2$, then $|q|^2\ge q_1^2$ and $(2+\eta)(\osc q)^2<3q_1^2/4$, and $\Lambda_\eta\ge5\eta q_1^2/4\ge\eta^2q_1^2/4$. The manifold $E$ is compact and has no boundary. The argument of \cref{lem:ineq-tools}\ref{i:ineq-ground} applies to $L_E$ and $\mathcal W$, and we obtain
\begin{equation}\label{cg-tube-weighted-normal-occupation}
\int f^2\,\frac{q_1^2}{\varpi}\,d\mu^E\le\frac4{\eta^2}\int\Gamma_E(f)\,d\mu^E+\frac8\eta\,\mu^E(f^2).
\end{equation}
We also record that $\int L_E\varpi\,d\mu^E=0$. Integrating the first identity in \eqref{cg-tube-conditional-p-identities} against $\mu^E$, we find $\mu^E(\varpi)=|q|^2-2\mu^E(\Var_w(q))\le|q|^2$.

\paragraph{Step 3: the normal flow.}
For $\omega\in E$, let $(Y_\ell(\omega))_{\ell\ge N}$ solve
\[
\frac{dY_\ell}{d\ell}=V(Y_\ell),\qquad V(y)=\frac{Qy}{2\varpi(y)},\qquad Y_N(\omega)=\omega.
\]
We have $\mathcal Q(Y_\ell)=\ell$, because $\nabla\mathcal Q\cdot V=1$. On $\{\mathcal Q\ge N\}$, we have $\varpi\ge q_N\mathcal Q>0$, and $V$ is smooth with linear growth. The solution exists for all $\ell\ge N$, and the flow, with its inverse obtained by running it backward, maps $E$ diffeomorphically onto $E_\ell$. We write $u=\ell-N$, $\varpi_\ell(\omega)=\varpi(Y_\ell(\omega))$ and $\varpi_0=\varpi_N$. Using $d\varpi_\ell/d\ell=D\varpi\cdot V=\langle q\rangle_w(Y_\ell)$, we find
\begin{equation}\label{cg-tube-normal-p-growth}
\frac{d\varpi_\ell}{d\ell}\in[q_N,q_1],\qquad\varpi_0\le\varpi_\ell\le\varpi_0+q_1u.
\end{equation}
For tangent vectors $\xi,\xi'$ to $E$ at $\omega$, let $\xi_\ell=DY_\ell(\omega)\xi$ and $\xi'_\ell=DY_\ell(\omega)\xi'$, which are tangent to $E_\ell$. Then
\[
\frac d{d\ell}\langle\xi_\ell,\xi'_\ell\rangle=\langle DV\xi_\ell,\xi'_\ell\rangle+\langle\xi_\ell,DV\xi'_\ell\rangle=\frac{\xi_\ell^\T Q\xi'_\ell}{\varpi_\ell},
\]
because $DV\xi=Q\xi/(2\varpi)-Qy\,(D\varpi\cdot\xi)/(2\varpi^2)$ and $Qy\perp\xi'_\ell$. In particular $|\xi_\ell|$ is nondecreasing in $\ell$. We say that a function $\tilde g$ on $E_\ell$ is transported from $E_{\ell'}$, $N\le\ell'\le\ell$, if $\tilde g(Y_\ell(\omega))=g(Y_{\ell'}(\omega))$ for a function $g$ on $E_{\ell'}$. Writing $\Gamma_\ell$ for the tangential energy on $E_\ell$, we see from the monotonicity of $|\xi_\ell|$ that
\begin{equation}\label{cg-tube-tangent-energy-monotonicity}
\Gamma_\ell(\tilde g)\big(Y_\ell(\omega)\big)\le\Gamma_{\ell'}(g)\big(Y_{\ell'}(\omega)\big).
\end{equation}
Applying \eqref{cg-tube-conditional-p-identities} on each level, we find that $\Gamma_\ell(\log\varpi)\le(\osc q)^2/\varpi$ on $E_\ell$. Combined with \eqref{cg-tube-tangent-energy-monotonicity} and \eqref{cg-tube-normal-p-growth}, this shows that for every $N\le\ell'\le\ell$ the function $\log\varpi_{\ell'}$, viewed on $E_\ell$, satisfies $\Gamma_\ell(\log\varpi_{\ell'})\le(\osc q)^2/\varpi_0$.

We now compute the Gaussian density in the coordinates $(\omega,\ell)\in E\times[N,\infty)$. We write $\gamma(dy)=j_\ell(\omega)\,\sigma_N(d\omega)\,d\ell$ on $\{\mathcal Q\ge N\}$. At $\ell=N$, the factor $j_N(\omega)=(2\pi)^{-N/2}e^{-|\omega|^2/2}/(2\varpi_0^{1/2})$ is the coarea density of Step~1, and $j_N(\omega)\,\sigma_N(d\omega)=h_q(N)\,\mu^E(d\omega)$. By the Liouville formula, $\partial_\ell\log j_\ell=(\operatorname{div}V-y\cdot V)(Y_\ell)$, where $y\cdot V$ comes from the Gaussian factor. We have $\operatorname{div}V=\operatorname{tr}Q/(2\varpi)-\langle q\rangle_w/\varpi$ and $y\cdot V=\mathcal Q/(2\varpi)$. On $E_\ell$, where $\mathcal Q=N+u$ and $\operatorname{tr}Q=N$, this gives $\partial_\ell\log j_\ell=-u/(2\varpi_\ell)-\langle q\rangle_w/\varpi_\ell$. Integrating, and using $\partial_\ell\log\varpi_\ell=\langle q\rangle_w/\varpi_\ell$, we arrive at
\begin{equation}\label{cg-tube-exact-coarea-jacobian}
\frac{j_\ell}{j_N}=\frac{\varpi_0}{\varpi_\ell}\,e^{-I_\ell},\qquad I_\ell=\int_0^u\frac{v}{2\varpi_{N+v}}\,dv .
\end{equation}
For $0\le u\le\varpi_0^{1/2}$, we have $0\le I_\ell\le u^2/(4\varpi_0)\le1/4$.

\paragraph{Step 4: the extension and its norm.}
Fix once and for all a nonzero $\chi\in C_c^\infty((1/4,3/4))$, and let $\chi_0=\int\chi^2$, $\chi_1=\int(\chi')^2$ and $\chi_2=\int\chi^2\log\chi^2$. For smooth $f$ on $E$, we define $\mathcal F=0$ on $\{\mathcal Q<N\}$ and
\begin{equation}\label{cg-tube-explicit-gaussian-extension}
\mathcal F\big(Y_\ell(\omega)\big)=\mathfrak a_\ell(\omega)f(\omega)\chi\big(u/\varpi_0(\omega)^{1/2}\big),\qquad
\mathfrak a_\ell=\Big(\frac{j_N}{j_\ell}\Big)^{1/2}\varpi_0^{-1/4}=\Big(\frac{\varpi_\ell}{\varpi_0}\Big)^{1/2}e^{I_\ell/2}\varpi_0^{-1/4}.
\end{equation}
On the support of $\mathcal F$, we have $\varpi_0^{1/2}/4\le u\le3\varpi_0^{1/2}/4$. The function $\varpi_0$ is bounded above and below on $E$, and this support is compact and at positive distance from $E$, and $\mathcal F$ is smooth on $\R^N$. The amplitude cancels the Jacobian: $\mathfrak a_\ell^2j_\ell=j_N\varpi_0^{-1/2}$. Substituting $u=\varpi_0^{1/2}t$, we find
\begin{equation}\label{cg-tube-extension-exact-norm}
\int\mathcal F^2\,d\gamma=\int_E j_N(\omega)f(\omega)^2\int_0^\infty\chi(t)^2\,dt\,\sigma_N(d\omega)=\chi_0\,h_q(N)\,\mu^E(f^2).
\end{equation}

\paragraph{Step 5: the energy of the extension.}
For a function $\mathcal G$ on $\{\mathcal Q>N\}$, the gradient splits into its tangential part on $E_\ell$ and its normal part. As $V=n/(2\varpi^{1/2})$, the derivative $\partial_\ell$ along the flow at fixed $\omega$ satisfies $n\cdot\nabla\mathcal G=2\varpi_\ell^{1/2}\partial_\ell\mathcal G$, and so
\[
|\nabla\mathcal G|^2=\Gamma_\ell(\mathcal G)+4\varpi_\ell\,(\partial_\ell\mathcal G)^2 .
\]
Let $\tilde f$ be $f$ transported along the flow, so that $\partial_\ell\tilde f=0$ and $\Gamma_\ell(\tilde f)\le\Gamma_E(f)$ by \eqref{cg-tube-tangent-energy-monotonicity}. Let $H_0=q_1^2/\varpi_0$, a function on $E$, and recall $\osc q\le q_1$. We bound the derivatives of the two other factors in \eqref{cg-tube-explicit-gaussian-extension} on the support of $\mathcal F$.

First, $\log\mathfrak a_\ell=\frac12\log\varpi_\ell-\frac34\log\varpi_0+\frac12I_\ell$. Tangential differentiation fixes $u$. By the bound at the end of Step~3 and Minkowski's inequality,
\[
\Gamma_\ell(I_\ell)^{1/2}\le\int_0^u\frac{v}{2\varpi_{N+v}}\,\Gamma_\ell(\log\varpi_{N+v})^{1/2}\,dv\le\frac{\osc q}{\varpi_0^{1/2}}\int_0^u\frac{v}{2\varpi_0}\,dv\le\frac{\osc q}{4\varpi_0^{1/2}},
\]
since $u\le\varpi_0^{1/2}$. Using the inequality $(\theta_1+\theta_2+\theta_3)^2\le3(\theta_1^2+\theta_2^2+\theta_3^2)$ and the bounds of Step~3, we obtain
\[
\Gamma_\ell(\log\mathfrak a_\ell)\le3\Big(\frac14+\frac9{16}+\frac14\cdot\frac1{16}\Big)\frac{(\osc q)^2}{\varpi_0}=\frac{159}{64}\,\frac{(\osc q)^2}{\varpi_0}\le\frac{159}{64}H_0.
\]
In the normal direction, $\partial_\ell\log\mathfrak a_\ell=\langle q\rangle_w/(2\varpi_\ell)+u/(4\varpi_\ell)$. Since $\langle q\rangle_w\le q_1$, $\varpi_\ell\ge\varpi_0$ and $u\le\varpi_0^{1/2}$, we have
\[
4\varpi_\ell(\partial_\ell\log\mathfrak a_\ell)^2\le\frac{2\langle q\rangle_w^2}{\varpi_\ell}+\frac{u^2}{2\varpi_\ell}\le2H_0+\frac12 .
\]
Together, $|\nabla\log\mathfrak a_\ell|^2\le5H_0+1$. Second, let $t=u/\varpi_0^{1/2}\le1$. Then $\partial_\ell t=\varpi_0^{-1/2}$, and the tangential gradient of $t$ is $-(t/2)$ times that of $\log\varpi_0$, and $\Gamma_\ell(t)\le(\osc q)^2/(4\varpi_0)\le H_0/4$. Using \eqref{cg-tube-normal-p-growth} and $4H_0^{1/2}\le2+2H_0$, we find
\[
|\nabla\chi(t)|^2=\chi'(t)^2\Big(\Gamma_\ell(t)+\frac{4\varpi_\ell}{\varpi_0}\Big)\le\chi'(t)^2\Big(\frac{H_0}4+4+\frac{4q_1u}{\varpi_0}\Big)\le\chi'(t)^2\Big(6+\frac94H_0\Big).
\]
By the product rule and the same elementary inequality,
\[
|\nabla\mathcal F|^2\le3\mathfrak a_\ell^2\Big(\tilde f^2\chi(t)^2(5H_0+1)+\chi(t)^2\,\Gamma_E(f)+\tilde f^2\chi'(t)^2\Big(6+\frac94H_0\Big)\Big).
\]
We integrate against $j_\ell(\omega)\,\sigma_N(d\omega)\,d\ell$, use $\mathfrak a_\ell^2j_\ell=j_N\varpi_0^{-1/2}$ and $d\ell=\varpi_0^{1/2}dt$, and obtain
\begin{equation}\label{cg-tube-extension-full-energy}
\int|\nabla\mathcal F|^2\,d\gamma\le3h_q(N)\Big\{\chi_0\int\Gamma_E(f)\,d\mu^E+(\chi_0+6\chi_1)\,\mu^E(f^2)+\Big(5\chi_0+\frac94\chi_1\Big)\mu^E(f^2H_0)\Big\}.
\end{equation}
By \eqref{cg-tube-weighted-normal-occupation}, the right side is at most $\chi_0h_q(N)\big(A_\eta\int\Gamma_E(f)\,d\mu^E+B_\eta\,\mu^E(f^2)\big)$, where
\[
A_\eta=3+\frac{12}{\eta^2}\Big(5+\frac{9\chi_1}{4\chi_0}\Big),\qquad B_\eta=3\Big(1+\frac{6\chi_1}{\chi_0}\Big)+\frac{24}\eta\Big(5+\frac{9\chi_1}{4\chi_0}\Big).
\]

\paragraph{Step 6: the Gaussian inequality and the absorption of a weight.}
Let $n_f=\mu^E(f^2)$. Computing $\int\mathcal F^2\log\mathcal F^2\,d\gamma$ as in \eqref{cg-tube-extension-exact-norm} and using $\int\mathcal F^2\,d\gamma=\chi_0h_q(N)n_f$, we obtain
\[
\frac{\Ent_\gamma(\mathcal F^2)}{\chi_0h_q(N)}=\Ent_{\mu^E}(f^2)+\frac1{\chi_0}\int f^2\Big(\int_0^\infty\chi(t)^2\log\big(\mathfrak a_\ell^2\chi(t)^2\big)\,dt\Big)\,d\mu^E-n_f\log\big(\chi_0h_q(N)\big).
\]
We have $\log\mathfrak a_\ell^2=\log(\varpi_\ell/\varpi_0)+I_\ell-\frac12\log\varpi_0\ge-\frac12\log\varpi_0$, and the inner integral is at least $\chi_2-\frac{\chi_0}2\log\varpi_0$. By \cref{lem:ineq-tools}\ref{i:ineq-gross} and Step~5,
\begin{equation}\label{cg-tube-entropy-before-absorption}
\Ent_{\mu^E}(f^2)\le2A_\eta\int\Gamma_E(f)\,d\mu^E+C'_\eta\,n_f+\frac12\int f^2\log\varpi\,d\mu^E+n_f\log h_q(N),
\end{equation}
with $C'_\eta=2B_\eta+\log\chi_0-\chi_2/\chi_0$. The weight $\log\varpi$ must be paid with the factor $f^2$. By the variational formula for the entropy, $\int f^2g\,d\mu^E\le\Ent_{\mu^E}(f^2)+n_f\log\int e^g\,d\mu^E$ for every bounded measurable real function $g$; with $g=\log(\varpi/q_1^2)$, which is bounded since $E$ is compact and $\varpi>0$, and the bound $\mu^E(\varpi)\le|q|^2$ from Step~2,
\[
\int f^2\log\frac{\varpi}{q_1^2}\,d\mu^E\le\Ent_{\mu^E}(f^2)+n_f\log\frac{|q|^2}{q_1^2}.
\]
Writing $\log\varpi=\log(\varpi/q_1^2)+2\log q_1$, we find $\frac12\int f^2\log\varpi\,d\mu^E\le\frac12\Ent_{\mu^E}(f^2)+\frac12n_f\log|q|^2$. Inserting this into \eqref{cg-tube-entropy-before-absorption} and absorbing half of the entropy, we obtain \eqref{eq:ineq-tube-goal} with $C_\eta=\max\{4A_\eta,2C'_\eta,0\}$, which depends only on $\eta$ since $\chi$ is fixed. Together with Step~1, this proves \eqref{cg-canonical-tube-defect}.

\paragraph{Step 7: the density at the mean.}
The variable $q_iG_i^2$ has density $e^{-y/(2q_i)}/(2\pi q_iy)^{1/2}$ on $(0,\infty)$. The density of $q_1G_1^2+q_2G_2^2$ at $y>0$ is the convolution of these densities, which is at most
\[
\frac1{2\pi(q_1q_2)^{1/2}}\int_0^y\frac{dv}{(v(y-v))^{1/2}}=\frac1{2(q_1q_2)^{1/2}} .
\]
Convolution with the law of $\sum_{i\ge3}q_iG_i^2$ preserves this bound. Thus $h_q(N)^2\le1/(4q_1q_2)$, and \eqref{cg-canonical-tube-defect} implies
\begin{equation}\label{cg-tube-induced-defective-entropy}
\Ent_\mu(f^2)\le C_\eta\,q_1\,\cE_\mu(f)+\Big[C_\eta+\log\frac{|q|^2}{4q_1q_2}\Big]\mu(f^2),
\end{equation}
which gives \eqref{cg-tube-physical-defective-entropy}. The bracket in \eqref{cg-tube-physical-defective-entropy} is nonnegative, because $|q|^2\ge q_1^2+q_2^2\ge2q_1q_2$, and \cref{lem:ineq-tools}\ref{i:ineq-rothaus} implies \eqref{cg-tube-physical-lsi-from-actual-pi}. Finally, if $q_2\ge\delta q_1$ and $|q|^2\le K'q_1^2$, then $|q|^2\ge(1+\delta^2)q_1^2\ge(1+\delta^2)(\osc q)^2$, which is \eqref{eq:ineq-tube-hyp} with $\eta=\delta^2$, and $\log(|q|^2/(q_1q_2))\le\log(K'/\delta)$. This completes the proof.
\end{proof}

The second inequality is useful only when $|q|^2/q_1^2$ is bounded. When at least three variances are comparable to the largest one, the density $h_q(N)$ in \eqref{cg-canonical-tube-defect} is bounded by a constant multiple of $|q|^{-1}$, whatever the size of $|q|^2/q_1^2$. This is the content of the next lemma, which is also used in \cref{sec:density,sec:cold-meso,sec:crit-profile}.

\begin{lemma}[Densities of weighted sums of squared Gaussians]\label{cg-mean-level-density}
Let $b_1,\dots,b_n>0$, $\beta=\max_ib_i$, $M_1=\sum_ib_i$ and $|b|^2=\sum_ib_i^2$. Let $G_1,\dots,G_n$ be independent standard Gaussian variables, let $h_b$ be the density of $Q_b=\sum_ib_iG_i^2$, let $f_i$ be the density of $b_iG_i^2$, and let $h_{b,-i}$ be the density of $Q_b-b_iG_i^2$. Fix $\delta\in(0,1]$ and suppose that there exist three distinct indices $i$ with $b_i\ge\delta\beta$. Then there exist $c_\delta,C_\delta>0$, depending only on $\delta$, such that
\[
h_b(M_1)\ge\frac{c_\delta}{|b|},\qquad\sup_yh_b(y)\le\frac{C_\delta}{|b|},\qquad\sup_yh_{b,-i}(y)\le\frac{C_\delta}{|b|}\quad\text{for every }i.
\]
Moreover, for every $i$, the conditional expectation at the exact level,
\[
\E\big[b_iG_i^2\,\big|\,Q_b=M_1\big]=\frac1{h_b(M_1)}\int_0^{M_1}y\,f_i(y)\,h_{b,-i}(M_1-y)\,dy,
\]
satisfies $\E[b_iG_i^2\mid Q_b=M_1]\le C_\delta b_i$.
\end{lemma}

\begin{proof}
Let $R=|b|^2/\beta^2\ge1$. We distinguish bounded and large values of $R$, with a threshold $R_0$ fixed below that depends on nothing.

\paragraph{Large $R$.}
Let $\sigma^2=2|b|^2$, which is the variance of $Q_b$, let $Z=(Q_b-M_1)/\sigma$, and let $\widehat h(t)=\E e^{\mathrm itZ}$. With $u_j=b_j/\beta\le1$, we have $\sum_ju_j^2=R$ and
\[
\widehat h(t)=\prod_je^{-\mathrm itb_j/\sigma}\big(1-2\mathrm itb_j/\sigma\big)^{-1/2},\qquad
|\widehat h(t)|=\prod_j\Big(1+\frac{2t^2u_j^2}R\Big)^{-1/4}\le\Big(1+\frac{2t^2}R\Big)^{-R/4},
\]
where we used $\log(1+xs)\ge s\log(1+x)$ for $x\ge0$ and $s=u_j^2\in[0,1]$, which holds because the left side is concave in $s$. For $|t|\le R^{1/2}$, we have $|\widehat h(t)|\le e^{-t^2/6}$ by the bound $\log(1+x)\ge x/3$ on $[0,2]$. For $|t|\ge R^{1/2}$, the bound $1+2y^2\ge3y$ for $y\ge1$ gives $\int_{|t|\ge R^{1/2}}|\widehat h(t)|\,dt\le2R^{1/2}3^{-R/4}/(R/4-1)$ when $R>4$. Next, with $w_j=2\mathrm itb_j/\sigma$, we have $|w_j|\le\sqrt2|t|R^{-1/2}$ and $-\frac12\log(1-w)=\frac12w+\frac14w^2+\frac12\epsilon(w)$ with $|\epsilon(w)|\le\frac23|w|^3$ for $|w|\le\frac12$. The linear terms cancel the factors $e^{-\mathrm itb_j/\sigma}$, the quadratic terms sum to $-t^2|b|^2/\sigma^2=-t^2/2$, and since $\sum_jb_j^3\le\beta|b|^2$, the remainders sum to at most $|t|^3R^{-1/2}$ in absolute value. It follows that $\widehat h(t)\to e^{-t^2/2}$ uniformly on compact sets of $t$ as $R\to\infty$, uniformly in $b$. Let $\epsilon_0=(2\pi)^{-1/2}/4$. We first choose $T_0$ such that $\pi^{-1}\int_{T_0}^\infty(e^{-t^2/6}+e^{-t^2/2})\,dt\le\epsilon_0/3$, and then $R_F\ge\max\{8,8T_0^2\}$ such that, for $R\ge R_F$, the integral of $\pi^{-1}|\widehat h(t)-e^{-t^2/2}|$ over $[0,T_0]$ and the quantity $\pi^{-1}R^{1/2}3^{-R/4}/(R/4-1)$ are each at most $\epsilon_0/3$. For $R\ge R_F$, Fourier inversion shows that $Z$ has a continuous density $g_Z$ with $|g_Z(x)-(2\pi)^{-1/2}e^{-x^2/2}|\le\epsilon_0$ for all $x$. In particular, $g_Z(0)\ge\frac34(2\pi)^{-1/2}$ and $\sup g_Z\le\frac54(2\pi)^{-1/2}$. The identity $h_b(y)=\sigma^{-1}g_Z((y-M_1)/\sigma)$ then yields the first two bounds with absolute constants when $R\ge R_F$.

Let $R_0=R_F+1$ and suppose $R>R_0$. Deleting coordinate $i$ leaves weights $b^{(-i)}$ with $|b^{(-i)}|^2\ge|b|^2-\beta^2\ge|b|^2/2$ and maximum at most $\beta$, and the ratio of $|b^{(-i)}|^2$ to the square of this maximum is at least $R-1>R_F$. Applying the previous paragraph to these weights, we find that $\sup h_{b,-i}\le C|b^{(-i)}|^{-1}\le\sqrt2C|b|^{-1}$.

\paragraph{Bounded $R$.}
Suppose $R\le R_0$. Let $i_1$ be an index with $b_{i_1}=\beta$, let $i_2\ne i_1$ be one of the distinguished indices, so that $b_{i_2}\ge\delta\beta$, and let $U$ be the sum of the remaining terms $b_jG_j^2$. Then $\Var U\le2|b|^2\le2R_0\beta^2$. Let $s_0=(b_{i_1}+b_{i_2})/2\ge\beta/2$. By Cantelli's inequality,
\[
\PP\big(U-\E U\le s_0\big)\ge\frac{s_0^2}{\Var U+s_0^2}\ge\frac1{8R_0+1}=:p_0,
\]
and by Chebyshev's inequality, $\PP(U-\E U<-L_0\beta)\le2R_0/L_0^2\le p_0/2$ if $L_0^2=4R_0/p_0$. On the event $\{-L_0\beta\le U-\E U\le s_0\}$, which has probability at least $p_0/2$, the variable $M_1-U=b_{i_1}+b_{i_2}-(U-\E U)$ lies in $[s_0,(2+L_0)\beta]$. The density of $b_{i_1}G_{i_1}^2+b_{i_2}G_{i_2}^2$ at $y$ is
\[
\frac1{2\pi(b_{i_1}b_{i_2})^{1/2}}\int_0^y\frac{e^{-v/(2b_{i_1})-(y-v)/(2b_{i_2})}}{(v(y-v))^{1/2}}\,dv\ge\frac{e^{-y/(2b_{i_2})}}{2(b_{i_1}b_{i_2})^{1/2}}\ge\frac{e^{-(2+L_0)/(2\delta)}}{2\beta}
\]
for $y\le(2+L_0)\beta$, where we used $b_{i_2}\le b_{i_1}$ and $\int_0^y(v(y-v))^{-1/2}dv=\pi$. Averaging over $U$, we obtain $h_b(M_1)\ge(p_0/4)e^{-(2+L_0)/(2\delta)}\beta^{-1}$, and $\beta\le|b|\le R_0^{1/2}\beta$. For the upper bounds, after deleting any coordinate $i$, at least two of the three distinguished indices remain, say $j$ and $j'$. By the computation in Step~7 of the proof of \cref{cg-canonical-tube-entropy}, the density of $b_jG_j^2+b_{j'}G_{j'}^2$ is at most $(2(b_jb_{j'})^{1/2})^{-1}\le(2\delta\beta)^{-1}$, and convolution with the other terms preserves this bound. Using $|b|\le R_0^{1/2}\beta$, we find $\sup h_{b,-i}\le R_0^{1/2}/(2\delta|b|)$.

\paragraph{Conclusion.}
In both cases, $\sup h_b\le\sup h_{b,-i}$, since $h_b=h_{b,-i}*f_i$. Finally,
\[
\E\big[b_iG_i^2\,\big|\,Q_b=M_1\big]\le\frac{\sup h_{b,-i}}{h_b(M_1)}\int_0^\infty y\,f_i(y)\,dy=\frac{\sup h_{b,-i}}{h_b(M_1)}\,b_i\le C_\delta b_i .
\]
\end{proof}

\begin{corollary}[Logarithmic Sobolev inequality when three variances are comparable to the largest one]\label{cg-three-soft-lsi}
Let $q\in(0,\infty)^N$ with $\sum_iq_i=N$, write $q_{\max}=\max_iq_i$, and let $\delta\in(0,1]$. Suppose that there exist three distinct indices $i$ with $q_i\ge\delta q_{\max}$. There exists $C_\delta$, depending only on $\delta$, such that for the full sphere, every coordinate hemisphere with its reflecting form, and the coordinate-even sector,
\[
\Ent_{\mu_q}(f^2)\le C_\delta\,q_{\max}\,\cE_{\mu_q}(f)+C_\delta\,\mu_q(f^2),\qquad
C_{\mathrm{LS}}(\mu_q)\le C_\delta\,q_{\max}+C_\delta\,C_{\mathrm P}(\mu_q),
\]
where $\cE$, $\Ent$ and $C_{\mathrm P}$ refer to the corresponding form.
\end{corollary}

In terms of half-precisions, $q_{\max}=1/(2r_{\min})$, and the hypothesis says that three of the $r_i$ are at most $r_{\min}/\delta$.

\begin{proof}
At least two of the three indices differ from an index where the maximum is attained, and their squares contribute at least $2\delta^2q_{\max}^2$ to $|q|^2$. Using $\osc q\le q_{\max}$, we see that $|q|^2\ge(1+2\delta^2)q_{\max}^2\ge(1+\eta)(\osc q)^2$ with $\eta=\min\{1,2\delta^2\}$. By \cref{cg-mean-level-density} with $b=q$ and $M_1=N$, we have $h_q(N)\le C_\delta|q|^{-1}$, that is, $\log(h_q(N)^2|q|^2)\le2\log C_\delta$. Inserting this into \eqref{cg-canonical-tube-defect} proves the first inequality, for all three forms. The second follows from \cref{lem:ineq-tools}\ref{i:ineq-rothaus}, applied to each form with its own Poincar\'e constant.
\end{proof}

\section{A few precisions close to the smallest one}\label{sec:ineq-few}\label{cg-unequal-section}

In the critical window, the smallest precision is of order $N^{-2/3}$, the gap between the two smallest precisions is of the same order, and the conditions \eqref{cg-weyl-hypotheses} place only a bounded number of precisions within a fixed factor of the smallest one. These conditions do not guarantee the hypotheses of \cref{cg-many-soft-pi}. In this section we prove a Poincar\'e inequality on the hemisphere $\{x_1\ge0\}$ with its reflecting form (\cref{cg-folded-pi}), and then pass to the full sphere (\cref{cg-full-sphere-bridge}).

\paragraph{Setting.}
Throughout this section, $k\ge5$ and $N>k$ are integers, and $a_1,\dots,a_N\ge0$ are quadratic potential coefficients such that, for some $0<\bar a\le a$,
\begin{equation}\label{cg-folded-H1}
a_1=0,\qquad 0<a_2\le a_i\le\bar a\quad(2\le i\le k),\qquad a_j\ge a\quad(j>k).
\end{equation}
Let $F(x)=\sum_ia_ix_i^2$, let $\mu$ be the probability measure proportional to $e^{-F}\nu_N$, and let $\mu_+=\mu(\cdot\mid x_1\ge0)$. Note that $\mu=\pi_A$ with $A=-2\diag(a_1,\dots,a_N)$: the coefficients $a_i$ are half-precisions shifted so that the smallest one is zero. We write $x=(\sqrt S\,\omega,y)$, where $y=(x_{k+1},\dots,x_N)\in B_N=\{y\in\R^{N-k}:|y|^2<N\}$, $S=N-|y|^2=\sum_{i\le k}x_i^2$ and $\omega$ is in the unit sphere $S^{k-1}\subset\R^k$. Let $\sigma^k$ be the uniform probability measure on $S^{k-1}$ and $\sigma^k_+$ that on $S^{k-1}_+=\{\omega\in S^{k-1}:\omega_1\ge0\}$. In these coordinates, the metric of $\Sph$ is $(I+yy^\T/S)\oplus S\,g_{S^{k-1}}$, whose volume element with respect to $dy\,\sigma^k(d\omega)$ is proportional to $S^{k/2-1}$. We obtain
\begin{equation}\label{eq:ineq-disintegration}
\mu(dx)\propto e^{-V(y)}e^{-S\mathcal A(\omega)}S^{k/2-1}\,dy\,\sigma^k(d\omega),\qquad
V(y)=\sum_{j>k}a_jy_j^2,\qquad\mathcal A(\omega)=\sum_{i\le k}a_i\omega_i^2,
\end{equation}
and, since the inverse of $I+yy^\T/S$ is $M_y=I-yy^\T/N$,
\begin{equation}\label{eq:ineq-energy-split}
\Gamma(f)=\Gamma_y(f)+S^{-1}|\nabla_\omega f|^2,\qquad\Gamma_y(f)=(\nabla_yf)^\T M_y\nabla_yf.
\end{equation}
Here $\nabla_\omega f$ is the gradient on $S^{k-1}$ of $\omega\mapsto f(\sqrt S\omega,y)$, and $\nabla_yf$ is the gradient of $y\mapsto f(\sqrt{N-|y|^2}\,\omega,y)$ at fixed $\omega$. The marginal law of $y$ under $\mu$, and also under $\mu_+$ since $\mathcal A$ is even in $\omega_1$, is
\[
\mu_{\mathrm{rem}}(dy)\propto e^{-V(y)}S^{k/2-1}Z(S)\,dy,\qquad Z(S)=\int e^{-S\mathcal A}\,d\sigma^k=\int e^{-S\mathcal A}\,d\sigma^k_+ .
\]
Given $y$, the conditional law of $\omega$ is $\vartheta_S\propto e^{-S\mathcal A}\sigma^k$ under $\mu$, and $\vartheta_S^+=\vartheta_S(\cdot\mid\omega_1\ge0)$ under $\mu_+$. We write $\langle\mathcal A\rangle_S$ and $\Var_{\vartheta_S}(\mathcal A)$ for the mean and variance of $\mathcal A$ under $\vartheta_S$, which are the same under $\vartheta_S^+$. With $\psi=\log Z$, differentiation under the integral gives $\psi'(S)=-\langle\mathcal A\rangle_S$ and $\psi''(S)=\Var_{\vartheta_S}(\mathcal A)\ge0$. For functions $u$ of $y$ alone, \eqref{eq:ineq-energy-split} shows that the Dirichlet form of $\mu$ restricts to $\int\Gamma_y(u)\,d\mu_{\mathrm{rem}}$, whose generator on $B_N$ is $L_{\mathrm{rem}}u=\rho^{-1}\operatorname{div}(\rho M_y\nabla u)$, where $\rho$ is the density of $\mu_{\mathrm{rem}}$.

\begin{lemma}[Moments of the angular law]\label{lem:ineq-angular}
There exist absolute constants $C_1,C_2,C_A,C_V$ such that the following hold.
\begin{enumerate}[label=(\roman*)]
\item For $\alpha\ge2$ and $\tau\ge0$, let $\nu_{\alpha,\tau}$ be the probability measure on $(0,1)$ proportional to $v^{\alpha-1}(1-v)^{-1/2}e^{-\tau v}\,dv$. Then
\begin{equation}\label{cg-angular-1}
\E_{\nu_{\alpha,\tau}}[\tau v]\le\alpha+C_1\sqrt\alpha,\qquad\E_{\nu_{\alpha,\tau}}\big[(\tau v)^2\big]\le C_2\alpha^2.
\end{equation}
\item Let $a_1=0$ and $a_2,\dots,a_k\ge0$, with $k\ge5$, and let $\vartheta_S\propto e^{-S\mathcal A}\sigma^k$. Then for every $S>0$,
\begin{equation}\label{cg-angular-2}
S\langle\mathcal A\rangle_S\le\frac{k-1}2+C_1\sqrt{\frac{k-1}2}\le C_Ak,\qquad S^2\Var_{\vartheta_S}(\mathcal A)\le S^2\E_{\vartheta_S}[\mathcal A^2]\le C_Vk^2 .
\end{equation}
The same bounds hold under $\vartheta_S^+$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $p_\alpha(w)=w^{\alpha-1}e^{-w}/\Gamma(\alpha)$ be the Gamma$(\alpha,1)$ density. We first show that there exist absolute constants $c,C>0$ such that, for all $\alpha\ge2$,
\begin{equation}\label{cg-angular-3}
\begin{aligned}
p_\alpha(w)&\ge\frac c{\sqrt\alpha}&&\text{for }\alpha-\tfrac12\sqrt\alpha\le w\le\alpha,\\
p_\alpha(w)&\le\frac C{\sqrt\alpha}e^{-(w-\alpha)^2/(16\alpha)}&&\text{for }\alpha\le w\le4\alpha,\\
p_\alpha(w)&\le\frac C{\sqrt\alpha}e^{-w/10}&&\text{for }w\ge2\alpha.
\end{aligned}
\end{equation}
Stirling's formula gives $p_\alpha(\alpha)\asymp\alpha^{-1/2}$. For $w=\alpha(1+x)$, we have $\log(p_\alpha(w)/p_\alpha(\alpha))=(\alpha-1)\log(1+x)-\alpha x$. Using $\log(1+x)\le x-x^2/(2(1+x))$ for $x\ge0$ and $\alpha-1\ge\alpha/2$, we see that this is at most $-\alpha x^2/16$ for $0\le x\le3$, which proves the second bound. For $w\ge2\alpha$, it is at most $\alpha(\log(1+x)-x)\le-\alpha(1+x)/10=-w/10$, because $\log y-y+1\le-y/10$ for $y\ge2$; this proves the third bound. For $-1/(2\sqrt\alpha)\le x\le0$, the inequality $\log(1+x)\ge x-x^2/(2(1+x))$ shows that the logarithm is at least $-(\alpha-1)x^2\ge-1/4$, which gives the first bound.

For (i), the claims are immediate if $\tau\le\alpha$, since $\tau v\le\tau$. Let $\tau>\alpha$. The variable $w=\tau v$ has density proportional to $p_\alpha(w)(\tau-w)^{-1/2}$ on $(0,\tau)$, with normalizing integral $H(\tau)$. Integrating the first bound in \eqref{cg-angular-3} over its interval, we find
\begin{equation}\label{cg-angular-4}
H(\tau)\ge\frac c2\,(\tau-\alpha+\sqrt\alpha)^{-1/2}.
\end{equation}
Then $\E w\le\alpha+K(\tau)/H(\tau)$ with $K(\tau)=\int_\alpha^\tau(w-\alpha)(\tau-w)^{-1/2}p_\alpha(w)\,dw$. Suppose first $\alpha<\tau\le4\alpha$, and let $T=(\tau-\alpha)/\sqrt\alpha$. Substituting $w=\alpha+\sqrt\alpha\,x$ and using the second bound in \eqref{cg-angular-3}, we find
\[
K(\tau)\le C\alpha^{1/4}\int_0^Tx(T-x)^{-1/2}e^{-x^2/16}\,dx\le\frac{C\alpha^{1/4}}{\sqrt{T+1}} .
\]
For the last inequality: if $T\le2$, the integral is at most $\int_0^Tx(T-x)^{-1/2}dx=\frac43T^{3/2}$; if $T>2$, the part over $[0,T/2]$ is at most $(T/2)^{-1/2}\int_0^\infty xe^{-x^2/16}dx=8(2/T)^{1/2}$, and the part over $[T/2,T]$ is at most $Te^{-T^2/64}(2T)^{1/2}$. Then \eqref{cg-angular-4} implies that $K/H\le C\sqrt\alpha$, because $\tau-\alpha+\sqrt\alpha=\sqrt\alpha(T+1)$. Suppose next $\tau\ge4\alpha$, and split $K$ at $\tau/2\ge2\alpha$. On $[\alpha,\tau/2]$, we have $(\tau-w)^{-1/2}\le(2/\tau)^{1/2}$ and $\int(w-\alpha)_+p_\alpha(w)\,dw\le\sqrt\alpha$, the standard deviation of $p_\alpha$. On $[\tau/2,\tau]$, the third bound in \eqref{cg-angular-3} gives at most $\tau\cdot C\alpha^{-1/2}e^{-\tau/20}(2\tau)^{1/2}$. Using $H(\tau)\ge(c/2)\tau^{-1/2}$ and the boundedness of $\tau^2e^{-\tau/20}$, we again find $K/H\le C\sqrt\alpha$. This proves the first bound in \eqref{cg-angular-1}. For the second, suppose first $\alpha<\tau\le4\alpha$. The bound $w^2\le\alpha^2+2\alpha(w-\alpha)_++(w-\alpha)_+^2$ gives $\E w^2\le\alpha^2+2\alpha K(\tau)/H(\tau)+K_2(\tau)/H(\tau)$, where $K_2(\tau)=\int_\alpha^\tau(w-\alpha)^2(\tau-w)^{-1/2}p_\alpha(w)\,dw$. The same substitution and the same split, with $x^2$ in place of $x$, give $K_2(\tau)\le C\alpha^{3/4}(T+1)^{-1/2}$. Then $K_2/H\le C\alpha$ and $\E w^2\le C\alpha^2$. If $\tau\ge4\alpha$, the integral of $w^2(\tau-w)^{-1/2}p_\alpha(w)$ over $[0,\tau/2]$ is at most $(2/\tau)^{1/2}\alpha(\alpha+1)$, and over $[\tau/2,\tau]$ it is at most $C\alpha^{-1/2}\tau^{5/2}e^{-\tau/20}$. Dividing by $H(\tau)\ge(c/2)\tau^{-1/2}$, and using that $\tau^3e^{-\tau/20}$ is bounded, we find $\E w^2\le C\alpha^2$.

For (ii), we write $\omega=(\omega_1,(1-\omega_1^2)^{1/2}\eta)$ with $\eta$ in the unit sphere of the coordinates $2,\dots,k$. Under $\sigma^k$, the variable $v=1-\omega_1^2$ has density proportional to $v^{(k-3)/2}(1-v)^{-1/2}$ and is independent of $\eta$, which is uniform. In these coordinates, $\mathcal A(\omega)=v\sum_{i\ge2}a_i\eta_i^2$, and $S\mathcal A=\tau v$ with $\tau=S\sum_{i\ge2}a_i\eta_i^2\ge0$. Given $\eta$, the law of $v$ under $\vartheta_S$ is then $\nu_{\alpha,\tau}$ with $\alpha=(k-1)/2\ge2$. The bounds \eqref{cg-angular-1} are uniform in $\tau$, and integrating them over $\eta$, we obtain \eqref{cg-angular-2}; in the second bound, we bounded the variance by the second moment. The sign of $\omega_1$ plays no role in this argument, and the same bounds hold under $\vartheta_S^+$.
\end{proof}

\begin{lemma}[A drift inequality for the remaining coordinates]\label{lem:ineq-drift}
Assume \eqref{cg-folded-H1}. For $\zeta\in(0,1/2]$, let $\tilde a_j=a_j-\zeta a\ge a/2$ for $j>k$, and
\[
Q_\zeta(y)=\sum_{j>k}\frac{y_j^2}{2\tilde a_j},\qquad R_\zeta=\frac{Q_\zeta}S,\qquad D_\zeta=N-\sum_{j>k}\frac1{2\tilde a_j}.
\]
\begin{enumerate}[label=(\roman*)]
\item On $B_N$,
\begin{equation}\label{cg-angular-5}
L_{\mathrm{rem}}R_\zeta=2-\frac{2D_\zeta}S-4\zeta aR_\zeta+4\langle\mathcal A\rangle_SR_\zeta-\frac{2(k-4)R_\zeta}S .
\end{equation}
\item There exists $k_0(\zeta)$, depending only on $\zeta$, such that if $k\ge k_0(\zeta)$ and
\begin{equation}\label{cg-folded-H2}
D_\zeta\ge0,
\end{equation}
then on $B_N$,
\begin{equation}\label{cg-angular-6}
L_{\mathrm{rem}}R_\zeta\le2-2\zeta aR_\zeta .
\end{equation}
\item We have $\mu_{\mathrm{rem}}(L_{\mathrm{rem}}R_\zeta)=0$. For $w=(1+aR_\zeta)^{1/2}$ and every bounded $u\in C^1(B_N)$ with $\int\Gamma_y(u)\,d\mu_{\mathrm{rem}}<\infty$,
\[
\int u^2\,\frac{-L_{\mathrm{rem}}w}{w}\,d\mu_{\mathrm{rem}}\le\int\Gamma_y(u)\,d\mu_{\mathrm{rem}} .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), we compute $L_{\mathrm{rem}}u=\operatorname{div}(M_y\nabla u)+\nabla\log\rho\cdot M_y\nabla u$, with
\[
\nabla\log\rho=-2(a_jy_j)_{j>k}-2y\Big(\frac{k/2-1}S-\langle\mathcal A\rangle_S\Big),
\]
where we used $\nabla S=-2y$ and $\psi'=-\langle\mathcal A\rangle_S$. For a smooth $u$, we have $\operatorname{div}(M_y\nabla u)=\Delta u-((N-k+1)\,y\cdot\nabla u+y^\T\nabla^2u\,y)/N$. For $u=S$, we have $M_y\nabla S=-2Sy/N$ and $\operatorname{div}(M_y\nabla S)=-2(N-k)+2(N-k+2)|y|^2/N$. For $u=Q_\zeta$, we have $M_y\nabla Q_\zeta=\nabla Q_\zeta-2Q_\zeta y/N$ and $\operatorname{div}(M_y\nabla Q_\zeta)=\sum_{j>k}\tilde a_j^{-1}-2(N-k+2)Q_\zeta/N$. We also use $\sum_{j>k}a_jy_j^2/\tilde a_j=|y|^2+2\zeta aQ_\zeta$, $|y|^2=N-S$ and $\sum_{j>k}\tilde a_j^{-1}=2N-2D_\zeta$. Collecting terms, we obtain, with $V_*=V+S\langle\mathcal A\rangle_S$,
\[
L_{\mathrm{rem}}S=2k-2S-4S\langle\mathcal A\rangle_S+\frac{4SV_*}N,\qquad
L_{\mathrm{rem}}Q_\zeta=2S-2D_\zeta-(2+4\zeta a)Q_\zeta+\frac{4Q_\zeta V_*}N,
\]
\[
\Gamma_y(S)=4S\Big(1-\frac SN\Big),\qquad\Gamma_y(Q_\zeta,S)=-\frac{4Q_\zeta S}N .
\]
The quotient rule $L(Q/S)=L Q/S-QLS/S^2-2\Gamma(Q,S)/S^2+2Q\Gamma(S)/S^3$ then gives \eqref{cg-angular-5}; the terms containing $V_*$ and the terms of order $R_\zeta/N$ cancel.

For (ii), by \eqref{cg-angular-2}, we have $4\langle\mathcal A\rangle_S-2(k-4)/S\le(6+C_4\sqrt k)/S$ with $C_4=2\sqrt2\,C_1$. Let $L_\zeta=\max\{1,(C_4+6/\sqrt5)/(2\zeta)\}$ and $k_0(\zeta)=\max\{8,\lceil16L_\zeta^2\rceil\}$. If $S\ge L_\zeta\sqrt k/a$, then $(6+C_4\sqrt k)/S\le(6/\sqrt5+C_4)a/L_\zeta\le2\zeta a$. If $S<L_\zeta\sqrt k/a$, we use $\langle\mathcal A\rangle_S\le\bar a\le a$ and $2(k-4)/(L_\zeta\sqrt k)\ge\sqrt k/L_\zeta\ge4$, which hold for $k\ge k_0(\zeta)$; then $4\langle\mathcal A\rangle_S-2(k-4)/S\le4a-4a\le2\zeta a$. In both cases the coefficient of $R_\zeta$ in \eqref{cg-angular-5} is at most $-2\zeta a$. Together with $D_\zeta\ge0$, this proves \eqref{cg-angular-6}.

For (iii), we fix the finite model; the constants $C$ below may depend on it. Near $\partial B_N=\{S=0\}$, the density $\rho$ is at most $CS^{k/2-1}$, since $Z\le1$ and $V\ge0$. We have $Q_\zeta\le C$, and $Q_\zeta\ge c>0$ near $\partial B_N$, where $|y|^2$ is close to $N$. Using $\nabla R_\zeta=\nabla Q_\zeta/S+2Q_\zeta y/S^2$ and $M_yy=Sy/N$, we find $|M_y\nabla R_\zeta|\le C/S$ and $\Gamma_y(R_\zeta)\le C/S^3$, and \eqref{cg-angular-5} gives $|L_{\mathrm{rem}}R_\zeta|\le C/S^2$. Integrating $L_{\mathrm{rem}}R_\zeta\,\rho=\operatorname{div}(\rho M_y\nabla R_\zeta)$ over $\{S>\varepsilon\}$, the boundary term is at most $C\varepsilon^{k/2-1}\varepsilon^{-1}=C\varepsilon^{k/2-2}$, which tends to zero because $k\ge5$. The function $S^{-2}$ is $\mu_{\mathrm{rem}}$-integrable, because $\int_0S^{-2}S^{k/2-1}dS<\infty$ for $k\ge5$, and dominated convergence gives $\mu_{\mathrm{rem}}(L_{\mathrm{rem}}R_\zeta)=0$. For $w=(1+aR_\zeta)^{1/2}$, we have $\nabla\log w=a\nabla R_\zeta/(2(1+aR_\zeta))$ and
\[
\frac{-L_{\mathrm{rem}}w}{w}=\frac{-aL_{\mathrm{rem}}R_\zeta}{2(1+aR_\zeta)}+\frac{a^2\Gamma_y(R_\zeta)}{4(1+aR_\zeta)^2}.
\]
Near $\partial B_N$, we have $1+aR_\zeta\ge c/S$, which implies that $|L_{\mathrm{rem}}w/w|$ and $\Gamma_y(\log w)$ are at most $C/S$, a $\mu_{\mathrm{rem}}$-integrable function, and $|M_y\nabla w|/w\le C/S$. As in \cref{lem:ineq-tools}\ref{i:ineq-ground}, on $\{S>\varepsilon\}$ we have
\[
\int_{\{S>\varepsilon\}}u^2\,\frac{-L_{\mathrm{rem}}w}w\,d\mu_{\mathrm{rem}}=\int_{\{S>\varepsilon\}}\big(2u\Gamma_y(u,\log w)-u^2\Gamma_y(\log w)\big)\,d\mu_{\mathrm{rem}}+O\big(\varepsilon^{k/2-2}\big),
\]
where the error is the boundary term, bounded using $\sup|u|$. The integrand on the right is at most $\Gamma_y(u)$, and it is integrable by the Cauchy--Schwarz inequality. Letting $\varepsilon\to0$ proves (iii).
\end{proof}

The next lemma combines a Poincar\'e inequality on a set $\Omega$ with an inequality of the type in \cref{lem:ineq-drift}(iii), which has a gain outside $\Omega$. This is the Lyapunov-function method; see \cite[Theorem~4.6.2, pp.~202--203]{BakryGentilLedoux2014}.

\begin{lemma}[From a local to a global Poincar\'e inequality]\label{cg-local-global-form}
Let $\mu$ be a probability measure and $\cE(u)=\int\Gamma(u)\,d\mu$ an energy with $\Gamma(u)\ge0$ and $\Gamma(u+c)=\Gamma(u)$ for constants $c$. Let $\Omega$ be measurable with $\mu(\Omega)>0$, and let $P_{\mathrm{loc}},\lambda>0$ and $B\ge0$. Suppose that, for every $u$ in a class of square-integrable functions of finite energy that is stable under the addition of constants,
\[
\Var_{\mu(\cdot\mid\Omega)}(u)\le P_{\mathrm{loc}}\int\Gamma(u)\,d\mu(\cdot\mid\Omega),\qquad
\int u^2\big(\lambda\ind_{\Omega^c}-B\ind_\Omega\big)\,d\mu\le\cE(u).
\]
Then $\Var_\mu(u)\le\big[\lambda^{-1}+(1+B/\lambda)P_{\mathrm{loc}}\big]\cE(u)$ for every such $u$.
\end{lemma}

\begin{proof}
Let $c=\int u\,d\mu(\cdot\mid\Omega)$ and $v=u-c$. The first hypothesis and $\Gamma\ge0$ give $\int_\Omega v^2\,d\mu\le P_{\mathrm{loc}}\int_\Omega\Gamma(u)\,d\mu\le P_{\mathrm{loc}}\cE(u)$. The second hypothesis, applied to $v$, gives $\lambda\int_{\Omega^c}v^2\,d\mu\le\cE(u)+B\int_\Omega v^2\,d\mu$. Adding the two bounds, we find $\int v^2\,d\mu\le[\lambda^{-1}+(1+B/\lambda)P_{\mathrm{loc}}]\cE(u)$, and $\Var_\mu(u)\le\int v^2\,d\mu$.
\end{proof}

If the class contains a function $u$ with $\mu(u^2)+\cE(u)<\infty$, then applying the second hypothesis to $u+c$, dividing by $c^2$, and letting $|c|\to\infty$, we find $\lambda\mu(\Omega^c)-B\mu(\Omega)\le0$, that is, $\mu(\Omega)\ge\lambda/(\lambda+B)$. In particular, the lemma does not apply to sets of arbitrarily small mass with fixed $\lambda$ and $B$. We first use it on the unit hemisphere, where it yields the angular part of the estimate.

\begin{lemma}[Poincar\'e inequality on a hemisphere with a quadratic potential]\label{lem:ineq-tilted}
Let $k\ge5$, let $t_2,\dots,t_k\ge t\ge8k$, and let $\vartheta$ be the probability measure on $S^{k-1}_+$ proportional to $\exp(-\sum_{i\ge2}t_i\omega_i^2)\,\sigma^k_+$, with the reflecting form of the unit hemisphere. Then
\begin{equation}\label{cg-folded-7}
C_{\mathrm P}(\vartheta)\le\frac{14}t .
\end{equation}
\end{lemma}

No upper bound on the $t_i$ is needed.

\begin{proof}
Let $z=\omega_1^2$, $F_t(\omega)=\sum_{i\ge2}t_i\omega_i^2\ge t(1-z)$, and let $L_t$ be the generator of $\vartheta$. On the unit sphere, we have $\Delta\omega_1^2=2-2kz$, and the tangential inner product of the gradients of $F_t$ and $z$ is $-4F_tz$. Then
\[
L_tz=2-2kz+4F_tz,\qquad\Gamma(z)=4z(1-z).
\]
Let $\varepsilon=4/t$ and $w=(z+\varepsilon)^{-1}$. Then
\[
\frac{-L_tw}{w}=\frac{L_tz}{z+\varepsilon}-\frac{8z(1-z)}{(z+\varepsilon)^2}.
\]
On $\{z\le1/4\}$, we have $F_t\ge3t/4$ and $2k\le t/4$, so that $L_tz\ge2+\frac52tz$ and
\[
\frac{-L_tw}{w}\ge\frac{2\varepsilon-6z}{(z+\varepsilon)^2}+\frac{\frac52tz}{z+\varepsilon}\ge\frac t2 .
\]
For the last inequality, write $s=tz$; after multiplying by $(s+4)^2/t$, the difference of the two sides is $8-6s+\frac52s(s+4)-\frac12(s+4)^2=2s^2\ge0$. Everywhere, dropping $F_t\ge0$ and using $z/(z+\varepsilon)^2\le1/(4\varepsilon)$, we have $-L_tw/w\ge-2k-t/2\ge-t$. The function $w$ depends on $\omega_1$ only through $\omega_1^2$, and its normal derivative on the boundary $\{\omega_1=0\}$ vanishes. The argument of \cref{lem:ineq-tools}\ref{i:ineq-ground} then shows that $\int u^2(-L_tw/w)\,d\vartheta\le\int\Gamma(u)\,d\vartheta$ for every smooth $u$ on the closed hemisphere. This is the second hypothesis of \cref{cg-local-global-form}, with $\Omega=\{z>1/4\}$, $\lambda=t/2$ and $B=t$.

On $\Omega$, we use the coordinates $v=(\omega_2,\dots,\omega_k)$ in the ball $\{|v|^2<3/4\}$, with $\omega_1=(1-|v|^2)^{1/2}$. In these coordinates, the uniform measure has density proportional to $z^{-1/2}$, the metric is $I+vv^\T/z$, and its inverse is $I-vv^\T\succeq zI\succeq\frac14I$. The density of $\vartheta$ is proportional to $e^{-U}$ with $U(v)=\sum_{i\ge2}t_iv_i^2+\frac12\log(1-|v|^2)$, and
\[
\nabla^2U=2\diag(t_i)-\frac Iz-\frac{2vv^\T}{z^2}\succeq(2t-4-24)I\succeq t\,I,
\]
since $z\ge1/4$, $|v|^2\le3/4$ and $t\ge8k\ge40$. A smooth spherical test is smooth on a neighborhood of the closure of this chart ball and, after multiplication by a cutoff outside that neighborhood, admits an ambient smooth extension. By \cref{lem:ineq-tools}\ref{i:ineq-bl}, $\Var_{\vartheta(\cdot\mid\Omega)}(u)\le t^{-1}\int|\nabla_vu|^2\,d\vartheta(\cdot\mid\Omega)\le4t^{-1}\int\Gamma(u)\,d\vartheta(\cdot\mid\Omega)$. \Cref{cg-local-global-form} with $P_{\mathrm{loc}}=4/t$ gives $C_{\mathrm P}(\vartheta)\le2/t+3\cdot4/t=14/t$.
\end{proof}

\begin{lemma}[Poincar\'e inequality on the hemisphere with a few small precisions]\label{cg-folded-pi}
Assume \eqref{cg-folded-H1}, and suppose that \eqref{cg-folded-H2} holds for some $\zeta\in(0,1/2]$. There exist $k_0(\zeta)$ and $C(\zeta)<\infty$, depending only on $\zeta$, such that if $k\ge k_0(\zeta)$, then
\begin{equation}\label{cg-folded-P}
C_{\mathrm P}(\mu_+)\le C(\zeta)\exp\Big\{C(\zeta)k^2+\frac{8k\bar a}{a_2}\Big\}\Big(\frac ka+\frac1{a_2}\Big).
\end{equation}
The same bound holds for the coordinate-even sector.
\end{lemma}

The lemma assumes no upper bound on the coefficients $a_j$, $j>k$. It does not control the full sphere: functions that are odd in $x_1$ are treated in \cref{cg-full-sphere-bridge}.

\begin{proof}
We decompose the variance of $f$ into the variance of its conditional mean given $y$ and the conditional variance given $y$. The marginal law $\mu_{\mathrm{rem}}$ of $y$ satisfies a Poincar\'e inequality by \cref{cg-local-global-form}: on a region where $S$ is not small, a convexity argument applies after a bounded modification of the density (Steps~2 and~3), and \cref{lem:ineq-drift} controls the complement of this region (Step~4). The angular law is controlled by \cref{lem:ineq-tilted} and a bounded perturbation (Step~1). Step~5 combines the two, using an exact formula for the gradient of the conditional mean. \Cref{tab:ineq-folded} lists the constants, in the order in which they are chosen. By density, it suffices to consider $f$ smooth on the closed hemisphere $\{x_1\ge0\}$.

\begin{table}[ht]
\centering
\caption{Constants in the proof of \cref{cg-folded-pi}, in the order of their choice.}\label{tab:ineq-folded}
\begin{tabular}{lll}
\toprule
Constant & Choice & Depends on\\
\midrule
$C_A,C_V$ & \cref{lem:ineq-angular} & nothing\\
$L_\zeta$, $k_0(\zeta)$ & \cref{lem:ineq-drift}(ii) & $\zeta$\\
$K_0$ & $2/\zeta$ & $\zeta$\\
$C_T$ & $\max\{1,4C_A/\zeta,32C_VK_0\}$ & $\zeta$\\
$\lambda_0$, $T$ & $a/(8K_0)$, $C_Tk^2/a$ & $\zeta$, $k$, $a$\\
$\Theta$ & $\exp(8k\bar a/a_2)$ & $k$, $\bar a/a_2$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Step 1: the angular law.}
By \cref{lem:ineq-angular}(ii) and $\langle\mathcal A\rangle_S\le\bar a$,
\begin{equation}\label{cg-folded-1}
\langle\mathcal A\rangle_S\le\min\Big\{\bar a,\frac{C_Ak}S\Big\},\qquad\Var_{\vartheta_S}(\mathcal A)\le\frac{C_Vk^2}{S^2}.
\end{equation}
Let $\Theta=\exp(8k\bar a/a_2)$. If $Sa_2\ge8k$, \cref{lem:ineq-tilted} with $t_i=Sa_i$ and $t=Sa_2$ implies that $C_{\mathrm P}(\vartheta_S^+)\le14/(Sa_2)$. If $Sa_2<8k$, then $S\mathcal A$ has oscillation at most $S\bar a\le\log\Theta$, and \cref{lem:ineq-tools}\ref{i:ineq-perturb},\ref{i:ineq-sphere} give $C_{\mathrm P}(\vartheta_S^+)\le\Theta/(k-1)$. In both cases, for every $S>0$ and every smooth $g$ on the closed unit hemisphere,
\begin{equation}\label{cg-folded-8}
\Var_{\vartheta_S^+}(g)\le\frac{2\Theta}k\int|\nabla_\omega g|^2\,d\vartheta_S^+,\qquad
\Var_{\vartheta_S^+}(g)\le\frac{14\Theta}{a_2}\int S^{-1}|\nabla_\omega g|^2\,d\vartheta_S^+ .
\end{equation}
For the first bound we used $14/(Sa_2)\le14/(8k)$ and $1/(k-1)\le2/k$; for the second, $\Theta/(k-1)\le(8k/(Sa_2))\Theta/(k-1)\le10\Theta/(Sa_2)$ when $Sa_2<8k$ and $k\ge5$.

\paragraph{Step 2: a modification of the marginal density.}
Recall that $\psi=\log Z$ is convex with $-\bar a\le\psi'\le0$. Let $T=C_Tk^2/a$, and let $\tilde\psi$ be the $C^1$ convex function equal to $\psi$ on $[T,\infty)$ and to its tangent line at $T$ on $[0,T)$; if $T>N$, only the tangent line is used on $[0,N]$. For $S<T$, convexity implies that $\psi(S)\ge\tilde\psi(S)$, and $\psi(S)-\psi(T)\le\bar a(T-S)$ together with $\psi'(T)\le0$ gives $\psi(S)-\tilde\psi(S)\le\bar a T$. We conclude that, on the whole interval $[0,N]$,
\begin{equation}\label{cg-folded-2}
0\le\psi-\tilde\psi\le\bar aT\le C_Tk^2 .
\end{equation}
Let $\tilde\mu_{\mathrm{rem}}$ be the probability measure on $B_N$ proportional to $e^{-\tilde U}dy$, where $\tilde U=V-(\frac k2-1)\log S-\tilde\psi(S)$. The density of $\mu_{\mathrm{rem}}$ with respect to $\tilde\mu_{\mathrm{rem}}$ is proportional to $e^{\psi-\tilde\psi}$.

\paragraph{Step 3: a local inequality for the marginal.}
Let $K_0=2/\zeta$ and $\lambda_0=a/(8K_0)=\zeta a/16$, and let
\[
\Omega=\{R_\zeta<K_0/a\}=\Big\{\sum_{j>k}\Big(\frac1{2\tilde a_j}+\frac{K_0}a\Big)y_j^2<\frac{K_0N}a\Big\},
\]
with $R_\zeta$, $Q_\zeta$ and $\tilde a_j$ as in \cref{lem:ineq-drift}. This is a nonempty convex ellipsoid with smooth boundary, and its closure lies in $B_N$, since $Q_\zeta\le K_0S/a$ on $\bar\Omega$ forces $S>0$. Similarly, $\Omega'=\{R_\zeta<2K_0/a\}$ is an open neighborhood of $\bar\Omega$ whose closure is a compact subset of $B_N$. The function $\tilde U$ belongs to $C^{1,1}_{\mathrm{loc}}(B_N)$, and in particular to $C^{1,1}(\Omega')$. Almost everywhere,
\begin{equation}\label{cg-folded-3}
\nabla^2\tilde U=2\diag(a_j)_{j>k}+\Big(\frac{k-2}S+2\tilde\psi'\Big)I+\Big(\frac{2(k-2)}{S^2}-4\tilde\psi''\Big)yy^\T .
\end{equation}
We claim that $\nabla^2\tilde U\succeq\lambda_0M_y^{-1}$ almost everywhere on $\Omega'$, where $M_y^{-1}=I+yy^\T/S$. First, $\tilde\psi'\ge-C_Ak/T$ on $(0,N]$ by \eqref{cg-folded-1}, and $\tilde\psi''=0$ below $T$ while $0\le\tilde\psi''\le C_Vk^2/S^2$ above $T$. The diagonal part of $\nabla^2\tilde U-\lambda_0M_y^{-1}$ is
\[
\Lambda_y=2\diag(a_j)+\Big(\frac{k-2}S+2\tilde\psi'-\lambda_0\Big)I\succeq2\diag(\tilde a_j),
\]
because $2C_Ak/T+\lambda_0\le\zeta a/(2k)+\zeta a/16\le2\zeta a$ by the choice of $C_T$. The remaining part is $\xi\,yy^\T$ with $\xi=2(k-2)/S^2-4\tilde\psi''-\lambda_0/S$. If $\xi\ge0$, there is nothing to prove. If $\xi<0$, then $\Lambda_y+\xi yy^\T\succeq0$ as soon as $|\xi|\,y^\T\Lambda_y^{-1}y\le1$, by the Cauchy--Schwarz inequality $(y^\T e)^2\le(y^\T\Lambda_y^{-1}y)(e^\T\Lambda_ye)$. We have $y^\T\Lambda_y^{-1}y\le Q_\zeta$ and $|\xi|\le\lambda_0/S+4\tilde\psi''$. On $\Omega'$ with $S\le T$, this gives $|\xi|y^\T\Lambda_y^{-1}y\le\lambda_0R_\zeta<2\lambda_0K_0/a=1/4$. On $\Omega'$ with $S>T$, it gives at most $(\lambda_0+4C_Vk^2/T)R_\zeta<1/4+8C_VK_0/C_T\le1/2$. This proves the claim. The matrix field $M_y^{-1}$ is continuous and positive definite on $B_N$. Applying \cref{lem:ineq-tools}\ref{i:ineq-bl} with $\Lambda=\lambda_0M_y^{-1}$, we obtain, for ambient $C^1$ tests $u$,
\[
\Var_{\tilde\mu_{\mathrm{rem}}(\cdot\mid\Omega)}(u)\le\frac1{\lambda_0}\int(\nabla u)^\T M_y\nabla u\,d\tilde\mu_{\mathrm{rem}}(\cdot\mid\Omega)=\frac{8K_0}a\int\Gamma_y(u)\,d\tilde\mu_{\mathrm{rem}}(\cdot\mid\Omega).
\]
By \eqref{cg-folded-2} and \cref{lem:ineq-tools}\ref{i:ineq-perturb}, applied to the conditioned measures,
\begin{equation}\label{cg-folded-4}
\Var_{\mu_{\mathrm{rem}}(\cdot\mid\Omega)}(u)\le P_{\mathrm{loc}}\int\Gamma_y(u)\,d\mu_{\mathrm{rem}}(\cdot\mid\Omega),\qquad P_{\mathrm{loc}}=\frac{8K_0}a\,e^{C_Tk^2}.
\end{equation}

\paragraph{Step 4: the Poincar\'e inequality for the marginal.}
Let $w=(1+aR_\zeta)^{1/2}$. By \eqref{cg-angular-6} and $\Gamma_y(R_\zeta)\ge0$, we have
\[
\frac{-L_{\mathrm{rem}}w}w\ge\frac{-aL_{\mathrm{rem}}R_\zeta}{2(1+aR_\zeta)}\ge a\,\frac{\zeta aR_\zeta-1}{1+aR_\zeta}.
\]
The right side is at least $-a$ everywhere. It is increasing in $aR_\zeta$, and for $aR_\zeta\ge K_0=2/\zeta$ it is at least $a\zeta/(\zeta+2)\ge\zeta a/4$. With $\lambda=\zeta a/4$, this means that
\begin{equation}\label{cg-folded-5}
\frac{-L_{\mathrm{rem}}w}w\ge\lambda\ind_{\Omega^c}-a\ind_\Omega .
\end{equation}
By \cref{lem:ineq-drift}(iii), the second hypothesis of \cref{cg-local-global-form} holds with $B=a$ for every bounded $u\in C^1(B_N)$ with finite energy, and \eqref{cg-folded-4} is the first hypothesis. Applying \cref{cg-local-global-form}, we obtain, for every such $u$,
\begin{equation}\label{cg-folded-6}
\Var_{\mu_{\mathrm{rem}}}(u)\le P\int\Gamma_y(u)\,d\mu_{\mathrm{rem}},\qquad
P=\frac1\lambda+\Big(1+\frac a\lambda\Big)P_{\mathrm{loc}}\le\frac{C'(\zeta)}a\,e^{C_Tk^2},
\end{equation}
where $C'(\zeta)$ depends only on $\zeta$.

\paragraph{Step 5: the conditional mean and the conclusion.}
For $y\in B_N$, let $m(y)=\int f(\sqrt S\omega,y)\,\vartheta_S^+(d\omega)$. Differentiating the conditional law, whose density is proportional to $e^{-S\mathcal A}$, and using $\nabla S=-2y$, we find
\[
\nabla_ym=\int\nabla_yf\,d\vartheta_S^++2y\Cov_{\vartheta_S^+}(f,\mathcal A).
\]
By Jensen's inequality for the quadratic form $M_y$, the Cauchy--Schwarz inequality, $y^\T M_yy=|y|^2S/N\le S$, \eqref{cg-folded-1}, and the first bound in \eqref{cg-folded-8},
\begin{equation}\label{cg-folded-9}
\begin{aligned}
\Gamma_y(m)&\le2\int\Gamma_y(f)\,d\vartheta_S^++8S\Var_{\vartheta_S^+}(\mathcal A)\Var_{\vartheta_S^+}(f)\\
&\le2\int\Gamma_y(f)\,d\vartheta_S^++16C_Vk\Theta\int S^{-1}|\nabla_\omega f|^2\,d\vartheta_S^+ .
\end{aligned}
\end{equation}
The function $m$ is bounded and $C^1$ on $B_N$, and $\Gamma_y(f)+S^{-1}|\nabla_\omega f|^2=\Gamma(f)$ is bounded. Further, $m$ has finite energy by \eqref{cg-folded-9}, and \eqref{cg-folded-6} applies to it. By the conditional variance formula, the second bound in \eqref{cg-folded-8}, \eqref{cg-folded-6} and \eqref{cg-folded-9},
\[
\begin{aligned}
\Var_{\mu_+}(f)&=\int\Var_{\vartheta_S^+}(f)\,d\mu_{\mathrm{rem}}+\Var_{\mu_{\mathrm{rem}}}(m)\\
&\le2P\int\Gamma_y(f)\,d\mu_++\Big(\frac{14\Theta}{a_2}+16C_Vk\Theta P\Big)\int S^{-1}|\nabla_\omega f|^2\,d\mu_+ .
\end{aligned}
\]
By \eqref{eq:ineq-energy-split}, the two integrals add up to $\cE_{\mu_+}(f)$. Using $\Theta\ge1$, $2+16C_Vk\le(2+16C_V)k$ and the bound on $P$ in \eqref{cg-folded-6}, we see that the right side is at most $\big((2+16C_V)C'(\zeta)\Theta e^{C_Tk^2}k/a+14\Theta/a_2\big)\cE_{\mu_+}(f)$. This proves \eqref{cg-folded-P} with $C(\zeta)=\max\{C_T,14,(2+16C_V)C'(\zeta)\}$. Finally, since $\mu_+$ is invariant under $R_2,\dots,R_N$, the argument of \cref{lem:ineq-reflection} bounds the constant of the coordinate-even sector by $C_{\mathrm P}(\mu_+)$.
\end{proof}

\begin{lemma}[From the hemisphere to the full sphere]\label{cg-full-sphere-bridge}
Assume the hypotheses of \cref{cg-folded-pi}, and suppose in addition that
\[
D_0=N-\sum_{j>k}\frac1{2a_j}\le\frac{M_0k}a
\]
for some $M_0\ge0$. Let $M_1=M_0+1/\zeta$ and $T_1=2M_1k/a$. Then
\[
C_{\mathrm P}(\mu)\le5C_{\mathrm P}(\mu_+)+\frac{4T_1e^{\bar aT_1}}{k-1}.
\]
\end{lemma}

\begin{proof}
We first show that $\mu(S\le T_1)\ge1/2$. Let $R_0=\sum_{j>k}y_j^2/(2a_jS)$. For $j>k$, we have $\partial_j\log\rho=-2a_jy_j-(k-2)y_j/S+2\langle\mathcal A\rangle_Sy_j$, and the divergence of the vector field $\rho(y)y_je_j/(2a_j)$ is $\rho(1+y_j\partial_j\log\rho)/(2a_j)$. We integrate it over $\{S>\varepsilon\}$. The boundary term is $O(\varepsilon^{k/2-1})$, and the integrand is $O(1/S)$ near $\partial B_N$, which is integrable. Letting $\varepsilon\to0$ and summing over $j>k$, we obtain
\[
\sum_{j>k}\frac1{2a_j}=\E_{\mu_{\mathrm{rem}}}[N-S]+(k-2)\E_{\mu_{\mathrm{rem}}}[R_0]-2\E_{\mu_{\mathrm{rem}}}\big[S\langle\mathcal A\rangle_SR_0\big],
\]
so that $\E S\le D_0+(k-2)\E R_0$. We have $R_0\le R_\zeta$, because $a_j\ge\tilde a_j$, and \cref{lem:ineq-drift}(iii) and \eqref{cg-angular-6} give $0=\E[L_{\mathrm{rem}}R_\zeta]\le2-2\zeta a\E R_\zeta$. We obtain $\E R_0\le1/(\zeta a)$ and $\E S\le M_0k/a+k/(\zeta a)=M_1k/a$. By Markov's inequality, the set $B_0=\{S\le T_1\}$ satisfies $\mu(B_0)\ge1/2$.

For $S\le T_1$, the conditional law $\vartheta_S$ on the full unit sphere has potential $S\mathcal A$ with oscillation at most $\bar aT_1$. By \cref{lem:ineq-tools}\ref{i:ineq-perturb},\ref{i:ineq-sphere}, for every smooth $g$ on $S^{k-1}$,
\[
\Var_{\vartheta_S}(g)\le\frac{e^{\bar aT_1}}{k-1}\int|\nabla_\omega g|^2\,d\vartheta_S\le J_1\int S^{-1}|\nabla_\omega g|^2\,d\vartheta_S,\qquad J_1=\frac{T_1e^{\bar aT_1}}{k-1}.
\]

Let $f$ be smooth on $\Sph$, and let $f_{\mathrm e}$ and $f_{\mathrm o}$ be its even and odd parts under $R_1$. Since $\mu$ and $\Gamma$ are invariant under $R_1$, the cross terms are odd and integrate to zero, so that $\Var_\mu(f)=\Var_\mu(f_{\mathrm e})+\mu(f_{\mathrm o}^2)$ and $\cE_\mu(f)=\cE_\mu(f_{\mathrm e})+\cE_\mu(f_{\mathrm o})$. As in \cref{lem:ineq-reflection}, $\Var_\mu(f_{\mathrm e})\le C_{\mathrm P}(\mu_+)\cE_\mu(f_{\mathrm e})$. For the odd part, for each $y$, the function $\omega\mapsto f_{\mathrm o}(\sqrt S\omega,y)$ is odd in $\omega_1$, and its mean under $\vartheta_S$ vanishes. By the last display and \eqref{eq:ineq-energy-split}, we have
\[
\int_{B_0}f_{\mathrm o}^2\,d\mu=\int_{\{S\le T_1\}}\Var_{\vartheta_S}(f_{\mathrm o})\,d\mu_{\mathrm{rem}}\le J_1\,\cE_\mu(f_{\mathrm o}).
\]
Let $m=\mu_+(f_{\mathrm o})$. The restriction of $f_{\mathrm o}$ to the hemisphere is a function of the reflecting form, with no boundary condition, and $f_{\mathrm o}^2$, $\Gamma(f_{\mathrm o})$ and $\ind_{B_0}$ are even. Using $\mu_+(B_0)=\mu(B_0)\ge1/2$, we find
\[
\frac{m^2}2\le m^2\mu_+(B_0)\le2\int_{B_0}f_{\mathrm o}^2\,d\mu_++2\int_{B_0}(f_{\mathrm o}-m)^2\,d\mu_+\le2J_1\cE_\mu(f_{\mathrm o})+2C_{\mathrm P}(\mu_+)\cE_\mu(f_{\mathrm o}).
\]
We conclude that
\[
\mu(f_{\mathrm o}^2)=\mu_+(f_{\mathrm o}^2)=\Var_{\mu_+}(f_{\mathrm o})+m^2\le\big(5C_{\mathrm P}(\mu_+)+4J_1\big)\cE_\mu(f_{\mathrm o}).
\]
Combining the two parts proves the lemma. Note that the indicator of $B_0$ is only integrated, never differentiated.
\end{proof}

\section{The critical window}\label{sec:ineq-critical}

We now prove the Poincar\'e and logarithmic Sobolev inequalities used in the critical window. In this section, $r_1\le r_2\le\dots\le r_N$ are positive half-precisions with $\sum_i(2r_i)^{-1}=N$, and $\pi_r$ is the probability measure proportional to $e^{-\sum_ir_ix_i^2}\nu_N$. We abbreviate $b=N^{2/3}$. In the application to the GOE, $r_i=(z_N-c_N\lambda_i)/2$ with $c_N>0$ and $\lambda_1\ge\dots\ge\lambda_N$. These half-precisions are ordered, and on the events of \cref{cg-canonical-weyl} they satisfy \eqref{cg-weyl-hypotheses}.

\begin{lemma}[Poincar\'e and logarithmic Sobolev constants for half-precisions of order $(i/N)^{2/3}$]\label{lem:ineq-critical-stationary}
Let $0<c_*\le C_*$ and $\delta_*>0$. There exist $N_0$ and $C$, depending only on $c_*$, $C_*$ and $\delta_*$, such that the following holds for $N\ge N_0$. Suppose that $0<r_1\le\dots\le r_N$ satisfy $\sum_i(2r_i)^{-1}=N$ and
\begin{equation}\label{eq:ineq-weyl-type}
c_*\Big(\frac iN\Big)^{2/3}\le r_i\le C_*\Big(\frac iN\Big)^{2/3}\quad(1\le i\le N),\qquad r_2-r_1\ge\frac{\delta_*}{b}.
\end{equation}
Then $C_{\mathrm P}(\pi_r)\le Cb$ and $C_{\mathrm{LS}}(\pi_r)\le Cb$. The same bounds hold for every coordinate hemisphere with its reflecting form and for the coordinate-even sector.
\end{lemma}

\begin{proof}
Let $a_i=r_i-r_1$, so that $\pi_r$ is the measure $\mu$ of \cref{sec:ineq-few} with these coefficients, since a common shift of the coefficients does not change it. We use \cref{cg-folded-pi,cg-full-sphere-bridge} with a fixed number $J$ of coordinates in place of $k$. The parameters are chosen in the order of \cref{tab:ineq-critical}.

\begin{table}[ht]
\centering
\caption{Parameters in the proof of \cref{lem:ineq-critical-stationary}, in the order of their choice.}\label{tab:ineq-critical}
\begin{tabular}{lll}
\toprule
Parameter & Choice & Depends on\\
\midrule
$\zeta$ & $\min\{1/4,\,c_*^2/(96C_*^2)\}$ & $c_*$, $C_*$\\
$J$ & smallest integer with $c_*(J+1)^{2/3}\ge2C_*$, & $c_*$, $C_*$\\
 & $J^{2/3}\ge48C_*^2/c_*^2$ and $J\ge k_0(\zeta)$ & \\
$N_0$ & $J+1$ & $c_*$, $C_*$\\
\bottomrule
\end{tabular}
\end{table}

We take $k=J$, $\bar a=a_J$ and $a=a_{J+1}$. By the ordering, we have $a_2\le a_i\le\bar a\le a\le a_j$ for $2\le i\le J<j$, and $a_2=r_2-r_1\ge\delta_*/b>0$. This is \eqref{cg-folded-H1}. From \eqref{eq:ineq-weyl-type} and the choice of $J$,
\[
\frac{c_*(J+1)^{2/3}}{2b}\le\frac{c_*(J+1)^{2/3}-C_*}b\le a\le r_{J+1}\le\frac{2C_*J^{2/3}}b,\qquad\bar a\le r_J\le\frac{C_*J^{2/3}}b .
\]
We check \eqref{cg-folded-H2}. By the choice of $\zeta$ and $c_*\le C_*$, we have $\zeta a\le c_*J^{2/3}/(48b)$, and $r_1\le C_*/b\le c_*(J+1)^{2/3}/(2b)$. For $j>J$, it follows that $r_1+\zeta a\le\frac34c_*(J+1)^{2/3}/b\le\frac34r_j$, that is, $\tilde a_j=r_j-r_1-\zeta a\ge r_j/4$. By the trace condition $\sum_i(2r_i)^{-1}=N$, we have
\[
D_\zeta=\sum_{i\le J}\frac1{2r_i}-\sum_{j>J}\frac{r_1+\zeta a}{2r_j\tilde a_j}.
\]
The first sum is at least $J/(2r_J)\ge bJ^{1/3}/(2C_*)$. Using $\sum_{j>J}j^{-4/3}\le3J^{-1/3}$ and $r_1+\zeta a\le(C_*/b)(1+2\zeta J^{2/3})$, we see that the second sum is at most
\[
2(r_1+\zeta a)\sum_{j>J}\frac1{r_j^2}\le\frac{6C_*b}{c_*^2}\big(J^{-1/3}+2\zeta J^{1/3}\big)\le\frac{bJ^{1/3}}{4C_*},
\]
where the last inequality uses $J^{2/3}\ge48C_*^2/c_*^2$ for the first term and $\zeta\le c_*^2/(96C_*^2)$ for the second. Then $D_\zeta>0$. Moreover, since $a_j\le r_j$ and $\tilde a_j\le a_j$,
\[
0\le D_\zeta\le D_0\le\sum_{i\le J}\frac1{2r_i}\le\frac b{2c_*}\sum_{i\le J}i^{-2/3}\le\frac{3bJ^{1/3}}{2c_*}\le\frac{3C_*}{c_*}\,\frac Ja,
\]
so the hypothesis of \cref{cg-full-sphere-bridge} holds with $M_0=3C_*/c_*$.

We have $8J\bar a/a_2\le8C_*J^{5/3}/\delta_*$, $J/a\le2J^{1/3}b/c_*$ and $1/a_2\le b/\delta_*$, and \cref{cg-folded-pi} implies that $C_{\mathrm P}(\pi_{r,+})\le Cb$, where $\pi_{r,+}=\pi_r(\cdot\mid x_1\ge0)$. In \cref{cg-full-sphere-bridge}, we have $T_1=2M_1J/a\le4M_1J^{1/3}b/c_*$ and $\bar aT_1\le4M_1C_*J/c_*$, and the lemma implies that $C_{\mathrm P}(\pi_r)\le Cb$. For the entropy, the variances $v_i=1/(2r_i)$ satisfy $\max_iv_i=v_1\le b/(2c_*)$ and $v_i/v_1=r_1/r_i\ge c_*/(3^{2/3}C_*)$ for $i\le3$. \Cref{cg-three-soft-lsi} implies that $C_{\mathrm{LS}}(\pi_r)\le C(v_1+C_{\mathrm P}(\pi_r))\le Cb$. The bounds for hemispheres and for the coordinate-even sector follow from \cref{lem:ineq-reflection}.
\end{proof}

We now state the result in the form used later. Part (ii) concerns the Bingham comparison law of \cref{def:heat-covariance} for the matrix with half-precisions $r_i$. With $H=-4\diag(r_1,\dots,r_N)+\frac2N\ind\ind^\T$ and $h(t)=e^{tH}\ind$, as in \eqref{eq:heat-objects} with $p_i=2r_i$, its Gaussian variance parameters are, by \eqref{eq:heat-errors},
\[
v_i(t)=\frac{h_i(t)}{\bar h(t)},\qquad\bar h(t)=\frac1N\sum_jh_j(t),
\]
and $\mu_t=\mu_{v(t)}$ is proportional to $e^{-\sum_ir_i(t)x_i^2}\nu_N$ with $r_i(t)=1/(2v_i(t))=\bar h(t)/(2h_i(t))$. Since $\sum_iv_i(t)=N$, these are the half-precisions of $\mu_t$ in the sense of \cref{sec:ineq-setting}, and $\mu_0=\nu_N$. We emphasize that $\mu_t$ is a comparison law; in general, it need not coincide with the law $\nu_NP_t$ of the diffusion.

\begin{proposition}[Poincar\'e and logarithmic Sobolev constants in the critical window]\label{cg-critical-lsi}
Let $r_1\le\dots\le r_N$ satisfy \eqref{cg-weyl-hypotheses} with constants $c_0,C_0,\delta$, that is, $\sum_i(2r_i)^{-1}=N$, $c_0(i/N)^{2/3}\le r_i\le C_0(i/N)^{2/3}$ for all $i$, and $r_2-r_1\ge\delta N^{-2/3}$.
\begin{enumerate}[label=(\roman*)]
\item There exist $N_0$ and $C$, depending only on $c_0$, $C_0$ and $\delta$, such that for $N\ge N_0$,
\[
C_{\mathrm P}(\pi_r)\le CN^{2/3},\qquad C_{\mathrm{LS}}(\pi_r)\le CN^{2/3}.
\]
\item For every $K<\infty$, there exist $N_0$ and $C_K$, depending only on $K$, $c_0$, $C_0$ and $\delta$, such that for $N\ge N_0$ and $0\le t\le KN^{2/3}$,
\begin{equation}\label{cg-moving-lsi}
C_{\mathrm P}(\mu_t)+C_{\mathrm{LS}}(\mu_t)\le C_K(1+t).
\end{equation}
\end{enumerate}
These bounds hold for the full sphere, for every coordinate hemisphere with its reflecting form, and for the coordinate-even sector.
\end{proposition}

\begin{proof}
Part (i) is \cref{lem:ineq-critical-stationary} with $(c_*,C_*,\delta_*)=(c_0,C_0,\delta)$. For part (ii), we may enlarge the time horizon by replacing $K$ with $\max\{K,1\}$, and hence assume $K\ge1$. The hypotheses \eqref{eq:heat-weyl} of \cref{cd-heat-profiles} hold; that lemma uses only the trace condition and the two-sided bounds on the $r_i$, for every $N\ge2$. It gives constants $0<c_K\le C_K$, depending only on $K$, $c_0$ and $C_0$, such that for $0\le t\le Kb$ we have $\bar h(t)\asymp(1+t)^{-1/2}$ and $h_i(t)\asymp(1+t)^{1/2}/(1+r_it)$, with these constants. After adjusting $c_K$ and $C_K$, we find
\begin{equation}\label{eq:ineq-moving-rates}
c_K\,\frac{1+r_it}{1+t}\le r_i(t)\le C_K\,\frac{1+r_it}{1+t}\qquad(1\le i\le N,\ 0\le t\le Kb).
\end{equation}
The coordinates of $h$ solve $h_i'=-4r_ih_i+2\bar h$ with $h_i(0)=1$. By variation of constants, $h_i(t)=\mathfrak h_t(r_i)$ and $r_i(t)=\mathfrak r_t(r_i)$, where
\[
\mathfrak h_t(r)=e^{-4rt}+2\int_0^te^{-4r\tau}\,\bar h(t-\tau)\,d\tau,\qquad\mathfrak r_t(r)=\frac{\bar h(t)}{2\mathfrak h_t(r)}.
\]
The function $\mathfrak h_t$ is decreasing and $\mathfrak r_t$ is increasing. Hence $r_1(t)\le\dots\le r_N(t)$. The parameters are chosen as follows: $c_K$ and $C_K$ as above; $L=2C_K/c_K$; $k$ the smallest integer with $k-2\ge64L^2$; $\varepsilon_0=\min\{1,1/(C_0k^{2/3})\}$; and finally $N_0$, as specified below. All of them depend only on $K$, $c_0$, $C_0$ and $\delta$.

\paragraph{Early times, $0\le t\le\varepsilon_0b$.}
For $i\le k$, we have $r_it\le C_0(k/N)^{2/3}\varepsilon_0b\le1$, and \eqref{eq:ineq-moving-rates} implies that $r_i(t)\le2C_K/(1+t)\le Lr_1(t)$. Also, the trace condition and $r_i(t)\le Lr_1(t)$ for $i\le k$ give
\[
N=\sum_{i=1}^N\frac1{2r_i(t)}\ge\frac k{2Lr_1(t)},\qquad\text{that is,}\qquad Nr_1(t)\ge\frac k{2L}\ge4,
\]
since $k\ge64L^2+2\ge8L$. \Cref{cg-many-soft-pi}, in its form with half-precisions and with $K=\{1,\dots,k\}$, gives $C_{\mathrm P}(\mu_t)\le1/r_1(t)\le(1+t)/c_K$. For $i\le3$, the variances satisfy $v_i(t)=1/(2r_i(t))\ge v_1(t)/L$, and $\max_iv_i(t)=v_1(t)\le(1+t)/(2c_K)$. We conclude from \cref{cg-three-soft-lsi} that $C_{\mathrm{LS}}(\mu_t)\le C(1+t)$.

\paragraph{Late times, $\varepsilon_0b\le t\le Kb$.}
We take $N$ large enough that $\varepsilon_0b\ge1$. Then \eqref{eq:ineq-moving-rates} gives $r_i(t)\ge c_Kr_it/(1+t)\ge(c_K/2)r_i\ge(c_Kc_0/2)(i/N)^{2/3}$. Also, since $1/t\le1/(\varepsilon_0b)\le\varepsilon_0^{-1}(i/N)^{2/3}$, we have $r_i(t)\le C_K(1/t+r_i)\le C_K(\varepsilon_0^{-1}+C_0)(i/N)^{2/3}$. It remains to bound $r_2(t)-r_1(t)$ from below. Differentiating $\mathfrak r_t$, we find
\[
\mathfrak r_t'(r)=\frac{4\,\mathfrak r_t(r)}{\mathfrak h_t(r)}\Big(te^{-4rt}+2\int_0^t\tau e^{-4r\tau}\,\bar h(t-\tau)\,d\tau\Big).
\]
Let $r\in[r_1,r_2]$. Then $r\le2^{2/3}C_0/b$ and $4r\tau\le2^{5/3}C_0K$ for $\tau\le t/2$. Restricting the integral to $\tau\in[t/4,t/2]$ and using $\bar h(t-\tau)\ge c_K(1+t)^{-1/2}$, we see that the bracket is at least $c\,t^2(1+t)^{-1/2}$, with $c>0$ depending only on $K$, $c_0$ and $C_0$. Also $\mathfrak h_t(r)\le\mathfrak h_t(r_1)=h_1(t)\le C_K(1+t)^{1/2}$ and $\mathfrak r_t(r)\ge\mathfrak r_t(r_1)=r_1(t)\ge c_K/(1+t)$. Combining these bounds, we find $\mathfrak r_t'(r)\ge c't^2/(1+t)^2\ge c'/4$, since $t\ge1$. By the mean value theorem, $r_2(t)-r_1(t)\ge(c'/4)(r_2-r_1)\ge c'\delta/(4b)$. We have shown that the half-precisions $r_i(t)$ satisfy \eqref{eq:ineq-weyl-type}, and the trace condition, with
\[
c_*=\frac{c_Kc_0}2,\qquad C_*=C_K\big(\varepsilon_0^{-1}+C_0\big),\qquad\delta_*=\frac{c'\delta}4,
\]
which depend only on $K$, $c_0$, $C_0$ and $\delta$. For $N\ge N_0(c_*,C_*,\delta_*)$, \cref{lem:ineq-critical-stationary} gives $C_{\mathrm P}(\mu_t)+C_{\mathrm{LS}}(\mu_t)\le Cb\le(C/\varepsilon_0)\,t$.

Taking $N_0$ to be the largest of the thresholds above proves \eqref{cg-moving-lsi}. The bounds for hemispheres and for the coordinate-even sector follow from \cref{lem:ineq-reflection}.
\end{proof}

The restriction $N\ge N_0$ is used only to ensure that the fixed numbers $J$ and $k$ of eigencoordinates are smaller than $N$ and that $\varepsilon_0N^{2/3}\ge1$; in the applications $N\to\infty$.

%% file: sections/09-comparison.tex
\chapter{Comparison with Bingham laws through the forward equation}\label{sec:comparison}

In this section, we compare the time-$t$ law $\nu_NP^A_t$ of the Langevin diffusion started from the uniform distribution with the Bingham comparison law $\mu_t$ of \cref{sec:heat}. The law $\mu_t$ is built from the covariance evolution of the linear dynamics, whose scalar normalization goes back to Cugliandolo and Dean \cite[pp.~8--9, (II.2)--(II.7)]{CugliandoloDean1995}.
 In general, its density does not solve the forward (Fokker--Planck) equation of $L_A$, but it solves this equation up to an explicit error term, which we call the forward-equation defect (\cref{def:comp-defect}). In \cref{ht-forward-defect}, we show that the defect is $-1/N$ times a centered product of two quadratic forms. Duhamel's formula, tested against the backward evolution $P^A_{t-u}f$ of a bounded function $f$, then bounds $\|\nu_NP^A_t-\mu_t\|_{\TV}$ by an integral over $u\in[0,t]$ of the size of the defect at time $u$, measured against the gradient of $P^A_{t-u}f$. This is \cref{pc-centered-defect-transfer}. It has two forms. In the first, the defect is measured in $L^2(\mu_u)$, and a Poincaré inequality for $\mu_u$ bounds the variance of $P^A_{t-u}f$ by its Dirichlet energy. In the second, the defect is written as a divergence by solving a Poisson equation for the generator of $\mu_u$, and only the energy of the solution enters.

The section contains three applications. \Cref{ht-bingham-bridge} bounds $\|\nu_NP^A_t-\mu_t\|_{\TV}$ by $C_\Lambda d^{-2}e^{-rt}$ when $\|A\|\le\Lambda$ and $Nd^2$ is large; it is used at fixed high temperature in \cref{sec:hot-fixed}. In \cref{ht-small-field-direct-comparison}, we obtain a bound of order $\epsilon^2$, uniformly in time, when $A$ lies within $\epsilon$ of a multiple of the identity; this bound is used for the infinite-temperature crossover in \cref{sec:infinite}. \Cref{rp-general-flux} bounds the energy of the solution of the Poisson equation $-L_B\psi=R$ for a Bingham law whose variances satisfy explicit conditions at a scale $\delta$. Together with the second form of \cref{pc-centered-defect-transfer} and \cref{cor:comp-poisson-flux}, it is used in \cref{sec:hot-meso} near the critical temperature, where $Nd^2$ may tend to zero.

We use the covariance evolution of \cref{sec:heat} (\cref{ht-covariance-system,ht-effective-normalization}); the moment bounds and the bounds on marginal densities for Gaussian laws conditioned on the sphere from \cref{sec:conditioning} (\cref{gp-quadratic-lp,gp-growing-head}); and, from \cref{sec:inequalities}, the weighted gradient estimate of \cref{sgl-semigroup-gradient} and the lower bound on the spectral gap in \cref{ht-many-soft-sharp-gaps}.

In this section, we compare probability measures on $S_N$, and the time evolution is always given by the semigroup $P^A_t$ of the diffusion. The numbers $v_i(t)$ are the variance parameters of $\mu_t$ as a conditioned Gaussian law. They need not equal the second moments of either $\mu_t$ or $\nu_NP^A_t$ (\cref{rem:comp-parameters}). Accordingly, the quadratic forms below are centered at these parameters, and the only centering by an actual expectation is the one in the defect itself.

\section{Notation}\label{sec:comp-notation}

Throughout this section, we fix $N\ge2$ and a real symmetric $N\times N$ matrix $A$. We work in an orthonormal eigenbasis of $A$, with coordinates $x_1,\dots,x_N$, so that $A=\diag(\alpha_i)$ with $\alpha_1\ge\dots\ge\alpha_N$; all matrices below are diagonal in this basis. For a symmetric matrix $D$ we write $\Phi_D(x)=x^\T Dx/2$. As in \cref{sec:model}, $L_A=\Delta_{S_N}+\nabla_{S_N}\Phi_A\cdot\nabla_{S_N}$, $P^A_t=e^{tL_A}$ and $\pi_A\propto e^{\Phi_A}\nu_N$, where $\Delta_{S_N}$ is the Laplace--Beltrami operator of $S_N$ and $\nabla_{S_N}$ is the gradient along $S_N$. We write $\Gamma(f,g)=\langle\nabla_{S_N} f,\nabla_{S_N} g\rangle$ and $\Gamma(f)=|\nabla_{S_N} f|^2$. Adding a multiple of the identity to $D$ changes $\Phi_D$ only by a constant on $S_N$; it changes neither $L_D$ nor $\pi_D$. Recall that $\pi_D$ is reversible for $L_D$, that is, $\pi_D(f(-L_Dg))=\pi_D\Gamma(f,g)$, and that a positive lower bound $\lambda>0$ on the spectral gap $\lambda_{\mathrm{gap}}(L_D)$, the smallest positive eigenvalue of $-L_D$, is equivalent to the Poincaré inequality $\Var_{\pi_D}(f)\le\lambda^{-1}\pi_D\Gamma(f)$; see \cref{sec:model-model}.
For a probability measure $\mu$ and $p\ge1$, we denote by $\|\cdot\|_p$ the norm of $L^p(\mu)$ when $\mu$ is clear from the context.

We use two formulas of spherical calculus. Let $P_x=I-xx^\T/N$ be the orthogonal projection onto the tangent space of $S_N$ at $x$, and let $u_D=x^\T Dx$. For symmetric matrices $D$ and $D'$, we have $\nabla_{S_N}\Phi_D(x)=P_xDx$ and
\begin{equation}\label{eq:comp-sphere-calculus}
\Delta_{S_N}\Phi_D=\Tr D-u_D,\qquad \Gamma(\Phi_D,\Phi_{D'})=x^\T DD'x-\frac{u_Du_{D'}}N .
\end{equation}
The second formula follows from $\nabla_{S_N}\Phi_D=P_xDx$ and $P_x^2=P_x$. The first follows from the formula $\Delta_{S_N} f=\Tr(P_xD^2f)-(N-1)N^{-1}x\cdot Df$ for the Laplace--Beltrami operator of the sphere of radius $\sqrt N$, applied to $f=\Phi_D$, for which $D^2f=D$ and $x\cdot Df=u_D$.

Recall that the Lagrange multiplier of $A$ is the unique $z>\alpha_1$ such that $\sum_i(z-\alpha_i)^{-1}=N$. We write $p_i=z-\alpha_i$ for the precisions, $q_i=1/p_i$ for the variances, $Q=\diag(q_i)$, $d=p_1$, $s=p_N$ and $\kappa=s/d$, and we set
\begin{equation}\label{eq:comp-vartheta}
\vartheta=\frac N{\sum_iq_i^2},\qquad \varphi(x)=\frac{x^\T Qx}N=\frac1N\sum_iq_ix_i^2 .
\end{equation}
Using $\sum_iq_i=N$ and $q_i\le1/d$, we have $N\le\sum_iq_i^2\le N/d$, where the lower bound is the Cauchy--Schwarz inequality. Thus $d\le\vartheta\le1$. Also $1/s\le \varphi\le1/d$ on $S_N$. The function $\varphi$ is the weight of \cref{sgl-weighted-square}, and \eqref{eq:comp-gradient} below is \eqref{sgl-weighted-gradient}. Let
\[
r_0=d-\frac{\kappa+\kappa^{-1}}N,\qquad r=d-\frac{\kappa+1+\kappa^{-1}}N .
\]
Recall from \cref{sgl-semigroup-gradient} that, for all $t\ge0$ and smooth $f$,
\begin{equation}\label{eq:comp-gradient}
\varphi\Gamma(P^A_tf)\le e^{-2r_0t}P^A_t\bigl(\varphi\Gamma(f)\bigr),\qquad
\Gamma(P^A_tf)\le\kappa e^{-2r_0t}P^A_t\Gamma(f),
\end{equation}
and that $\lambda_{\mathrm{gap}}(L_A)\ge r_0$ when $r_0>0$. Both inequalities in \eqref{eq:comp-gradient} also hold with $r$ in place of $r_0$, because $r\le r_0$. We define the numbers $z$, $d$, $s$, $\kappa$ and $r_0$ in the same way for any symmetric matrix in place of $A$, in particular for the diagonal matrices $B$ below.

\paragraph{Gaussian laws conditioned on the sphere.}
For a positive sequence $v=(v_i)$ with $\sum_iv_i=N$, we write $\mu_v$ for the law of a vector with independent $\cN(0,v_i)$ coordinates conditioned on $|x|^2=N$ (\cref{gp-pin-definition}). It is the Bingham law with density proportional to $\exp(-\sum_ix_i^2/(2v_i))$ with respect to $\nu_N$. In particular, $\pi_A=\mu_q$, and $\mu_v=\pi_B$ for every matrix of the form $B=yI-\diag(v_i^{-1})$ with $y\in\R$. Note that the Lagrange multiplier of such a matrix $B$ is $y$, because $\sum_i(y-b_i)^{-1}=\sum_iv_i=N$, and that its precisions are the numbers $v_i^{-1}$. As in \cref{sec:conditioning}, $S_v=(2\sum_iv_i^2)^{1/2}$ and $\eta_v=\max_iv_i/S_v$. By the Cauchy--Schwarz inequality, $\sum_iv_i^2\ge N^{-1}(\sum_iv_i)^2=N$, which gives
\begin{equation}\label{eq:comp-eta}
\eta_v\le\frac{\max_iv_i}{\sqrt{2N}} .
\end{equation}

\paragraph{The covariance evolution.}
We now recall the objects of \cref{sec:heat}. Let $H=-2\diag(p_i)+(2/N)\ind\ind^\T$ and $h(t)=e^{tH}\ind$, and define
\begin{gather}
\bar h(t)=\frac1N\sum_ih_i(t),\qquad v_i(t)=\frac{h_i(t)}{\bar h(t)},\qquad w_i(t)=p_ih_i(t),\label{eq:comp-evolution}\\
z(t)=1+\frac1N\sum_i\alpha_iv_i(t),\qquad b_i(t)=z(t)-\frac1{v_i(t)} .\notag
\end{gather}
Let $B_t=\diag(b_i(t))$ and $C_t=A-B_t=\diag(C_i(t))$, so that $C_i(t)=\alpha_i-b_i(t)$. The Bingham comparison law is
\[
\mu_t(dx)=Z_t^{-1}e^{\Phi_{B_t}(x)}\nu_N(dx),\qquad Z_t=\nu_N\bigl(e^{\Phi_{B_t}}\bigr).
\]
Note that $\Phi_{B_t}(x)=Nz(t)/2-\sum_ix_i^2/(2v_i(t))$ on $S_N$. Therefore $\mu_t=\mu_{v(t)}$, and $z(t)$ is the Lagrange multiplier of $B_t$. The functions $v_i$, $z$ and $b_i$ are smooth on $[0,\infty)$. We use the following facts from \cref{ht-covariance-system,ht-effective-normalization}: for all $t\ge0$ and all $i$,
\begin{gather}
\sum_iv_i(t)=N,\qquad v_i(0)=1,\qquad \frac1s\le v_i(t)\le\frac1d,\label{eq:comp-v-range}\\
v_i'(t)=2+2\bigl(\alpha_i-z(t)\bigr)v_i(t),\qquad \sum_i\bigl(\alpha_i-b_i(t)\bigr)v_i(t)=0,\label{eq:comp-v-ode}\\
b_i'(t)=z'(t)+\frac{2(\alpha_i-b_i(t))}{v_i(t)},\notag\\
\sum_iq_ih_i(t)=N,\qquad \vartheta\le\bar h(t)\le1,\qquad \osc w(t)=\max_iw_i(t)-\min_iw_i(t)\le\Omega_t,\label{eq:comp-heat-facts}
\end{gather}
where $\Omega_t=(s-d)e^{-2dt}$ and $\vartheta=N/\sum_iq_i^2$ is the weight of the zero eigenvalue of $H$ (see \eqref{eq:comp-vartheta}). The first identity in \eqref{eq:comp-heat-facts} is the conserved quantity $\sum_iq_i^2w_i(t)=N$ of \cref{ht-effective-normalization}. In particular, $\mu_0=\nu_N$, since $v(0)=(1,\dots,1)$.

Let $e_i(t)=p_iv_i(t)-1=v_i(t)/q_i-1$ be the relative errors of the variances, so that $\cI_N(t)=\cI(q,v(t))=\sum_ie_i(t)^2/2$ is the information of \cref{def:model-information}. Two consequences of \eqref{eq:comp-heat-facts} are used repeatedly. Dividing the first identity in \eqref{eq:comp-heat-facts} by $\bar h(t)$, we have
\begin{equation}\label{eq:comp-qv}
\sum_iq_iv_i(t)=\frac N{\bar h(t)} .
\end{equation}
Further, $\bar h(t)=N^{-1}\sum_jq_jw_j(t)$ is an average of the numbers $w_j(t)$ with the weights $q_j/N$, which sum to one. It therefore lies between their minimum and their maximum, and $|w_i(t)-\bar h(t)|\le\Omega_t$ for every $i$. As $e_i(t)=(w_i(t)-\bar h(t))/\bar h(t)$, we obtain
\begin{equation}\label{eq:comp-relative-errors}
|e_i(t)|\le\frac{\Omega_t}{\bar h(t)}\le\frac{(s-d)e^{-2dt}}\vartheta .
\end{equation}

We record some elementary properties of the Lagrange multiplier.

\begin{lemma}[The Lagrange multiplier of a bounded or nearly isotropic matrix]\label{ht-small-field-geometry}
We have $0<d\le1\le s$ and $s-d=\alpha_1-\alpha_N$. In particular, if $\|A\|\le\Lambda$, then $s\le1+2\Lambda$. Let $\bar\alpha=N^{-1}\Tr A$ and $\epsilon=\|A-\bar\alpha I\|$. If $\epsilon\le1/4$, then for every $i$,
\[
\bigl|z-1-\bar\alpha\bigr|\le8\epsilon^2,\qquad \bigl|q_i-1-(\alpha_i-\bar\alpha)\bigr|\le8\epsilon^2,\qquad |d-1|\le2\epsilon,\qquad |s-1|\le2\epsilon .
\]
\end{lemma}

\begin{proof}
The numbers $q_i$ have average one. Then $\min_iq_i\le1\le\max_iq_i$, and $d=1/\max_iq_i\le1\le1/\min_iq_i=s$. Also $d>0$ because $z>\alpha_1$. The identity $s-d=\alpha_1-\alpha_N$ is immediate, and $\alpha_1-\alpha_N\le2\|A\|$.

For the second part, replacing $A$ by $A-\bar\alpha I$ replaces $z$ by $z-\bar\alpha$ and leaves the numbers $p_i$, $q_i$, $d$ and $s$ unchanged. We may therefore assume that $\bar\alpha=0$, so that $\sum_i\alpha_i=0$ and $|\alpha_i|\le\epsilon$. Let $y=z-1$ and $t_i=y-\alpha_i$, so that $p_i=1+t_i$. If $y>\epsilon$, then $p_i>1$ for every $i$ and $\sum_iq_i<N$; if $y<-\epsilon$, then $p_i<1$ for every $i$ and $\sum_iq_i>N$. We conclude that $|y|\le\epsilon$ and $|t_i|\le2\epsilon\le1/2$. Using $(1+t)^{-1}=1-t+t^2/(1+t)$ and $\sum_it_i=Ny$, the average of the $q_i$ is
\[
1=\frac1N\sum_i\frac1{1+t_i}=1-y+\frac1N\sum_i\frac{t_i^2}{1+t_i} .
\]
Each term $t_i^2/(1+t_i)$ lies in $[0,(2\epsilon)^2/(1/2)]=[0,8\epsilon^2]$, which gives $0\le y\le8\epsilon^2$. From the same expansion, we have $q_i-1-\alpha_i=-y+t_i^2/(1+t_i)$, which is the difference of two numbers in $[0,8\epsilon^2]$. Finally, $s-d\le2\epsilon$ and $d\le1\le s$ imply $1-2\epsilon\le d\le1\le s\le1+2\epsilon$.
\end{proof}

\section{The forward-equation defect}\label{sec:comp-defect}

\begin{definition}[Forward-equation defect]\label{def:comp-defect}
Let $(\mu_u)_{u\ge0}$ be a family of probability measures on $S_N$ with densities $g_u=d\mu_u/d\nu_N$ such that $(u,x)\mapsto g_u(x)$ is smooth and positive on $[0,\infty)\times S_N$. Let $L_A^*$ be the adjoint of $L_A$ in $L^2(\nu_N)$, that is, $L_A^*g=\Delta_{S_N} g-\operatorname{div}(g\nabla_{S_N}\Phi_A)$, so that $\nu_N(fL_A^*g)=\nu_N(gL_Af)$ for smooth $f$ and $g$. The forward-equation defect of the family (relative to $L_A$) is
\[
R_u=\partial_u\log g_u-\frac{L_A^*g_u}{g_u} .
\]
Equivalently, $\partial_ug_u=L_A^*g_u+R_ug_u$, which we also write as
\begin{equation}\label{ht-direct-defect-forward-equation}
\partial_u\mu_u=L_A^*\mu_u+R_u\mu_u .
\end{equation}
\end{definition}

The defect is smooth on $[0,\infty)\times S_N$, and it has mean zero:
\[
\mu_u(R_u)=\nu_N(\partial_ug_u)-\nu_N(L_A^*g_u)=\partial_u\nu_N(g_u)-\nu_N(g_uL_A1)=0 .
\]
If $\mu_u=\mu_0P^A_u$ for all $u$, then $g_u$ solves the forward equation $\partial_ug_u=L_A^*g_u$, and the defect vanishes identically.

\begin{lemma}[The defect of the Bingham comparison law]\label{ht-forward-defect}
For $t\ge0$, define the quadratic forms
\begin{equation}\label{ht-defect-centered-forms}
Q_B(t)=x^\T B_tx-N\bigl(z(t)-1\bigr),\qquad Q_C(t)=x^\T C_tx .
\end{equation}
The forward-equation defect of the Bingham comparison laws $(\mu_t)_{t\ge0}$ is
\begin{equation}\label{ht-exact-residual}
R_t=-\frac{Q_B(t)Q_C(t)-\mu_t\bigl(Q_B(t)Q_C(t)\bigr)}N .
\end{equation}
\end{lemma}

\begin{proof}
Fix $t\ge0$. In this proof we write $B=B_t$, $C=C_t$, $g=g_t=e^{\Phi_B}/Z_t$, $\zeta=z(t)$, $\zeta'=z'(t)$, $v_i=v_i(t)$, $b_i=b_i(t)$ and $C_i=C_i(t)$.

We begin with the adjoint. Using $\operatorname{div}(g\nabla_{S_N}\Phi_A)=\Gamma(g,\Phi_A)+g\Delta_{S_N}\Phi_A$, we have $L_A^*g=\Delta_{S_N} g-\Gamma(g,\Phi_A)-g\Delta_{S_N}\Phi_A$. For $g=e^{\Phi_B}/Z_t$, we also have $\Delta_{S_N} g=g(\Delta_{S_N}\Phi_B+\Gamma(\Phi_B))$ and $\Gamma(g,\Phi_A)=g\Gamma(\Phi_B,\Phi_A)$. Recalling that $C=A-B$, we obtain
\[
\frac{L_A^*g}g=\Delta_{S_N}\Phi_B-\Delta_{S_N}\Phi_A+\Gamma(\Phi_B,\Phi_B)-\Gamma(\Phi_B,\Phi_A)=-\Delta_{S_N}\Phi_C-\Gamma(\Phi_B,\Phi_C),
\]
and then \eqref{eq:comp-sphere-calculus} implies that
\begin{equation}\label{eq:comp-adjoint}
\frac{L_A^*g}g=-\Tr C+u_C-x^\T BCx+\frac{u_Bu_C}N .
\end{equation}

Next, we compute the time derivative. We have $\partial_t\log g=\partial_t\Phi_{B_t}-\mu_t(\partial_t\Phi_{B_t})$, because $\log g=\Phi_{B_t}-\log Z_t$ and $\partial_t\log Z_t=\mu_t(\partial_t\Phi_{B_t})$. By \eqref{eq:comp-v-ode} and $1/v_i=\zeta-b_i$, we have $b_i'=\zeta'+2C_i(\zeta-b_i)$. Using $|x|^2=N$, we find
\[
\partial_t\Phi_{B_t}=\frac12\sum_ib_i'x_i^2=\frac{N\zeta'}2+\zeta u_C-x^\T BCx .
\]
The constant $N\zeta'/2$ cancels against its mean, and we are left with
\begin{equation}\label{eq:comp-time-derivative}
\partial_t\log g=\zeta u_C-x^\T BCx-\mu_t\bigl(\zeta u_C-x^\T BCx\bigr).
\end{equation}

We subtract \eqref{eq:comp-adjoint} from \eqref{eq:comp-time-derivative}. The terms $x^\T BCx$ cancel, and we find
\[
R_t=(\zeta-1)u_C-\frac{u_Bu_C}N+c_t=-\frac{Q_B(t)Q_C(t)}N+c_t,
\]
where $c_t=\Tr C-\mu_t(\zeta u_C-x^\T BCx)$ does not depend on $x$. In the second equality, we used $u_B-N(\zeta-1)=Q_B(t)$ and $u_C=Q_C(t)$. Finally, $\mu_t(R_t)=0$ implies that $c_t=\mu_t(Q_B(t)Q_C(t))/N$, and \eqref{ht-exact-residual} follows.
\end{proof}

We record two other expressions for the forms in \eqref{ht-defect-centered-forms}. On $S_N$ we have $\sum_i(x_i^2-v_i(t))=0$, by \eqref{eq:comp-v-range}. By the definition of $b_i(t)$, we have $\sum_ib_i(t)v_i(t)=N(z(t)-1)$, and $\sum_iC_i(t)v_i(t)=0$ by \eqref{eq:comp-v-ode}. Combining these identities, we have
\[
Q_B(t)=\sum_ib_i(t)\bigl(x_i^2-v_i(t)\bigr),\qquad Q_C(t)=\sum_iC_i(t)\bigl(x_i^2-v_i(t)\bigr).
\]
We subtract $z(t)\sum_i(x_i^2-v_i(t))=0$ from the first identity and add $(z(t)-z)\sum_i(x_i^2-v_i(t))=0$ to the second. Recalling that $b_i(t)-z(t)=-1/v_i(t)$ and noting that $C_i(t)+z(t)-z=1/v_i(t)-p_i$, we find
\begin{equation}\label{eq:comp-centered-forms}
Q_B(t)=-\sum_i\Bigl(\frac{x_i^2}{v_i(t)}-1\Bigr),\qquad
Q_C(t)=-\sum_ie_i(t)\Bigl(\frac{x_i^2}{v_i(t)}-1\Bigr).
\end{equation}
Both forms are linear combinations of the variables $x_i^2/v_i(t)-1$, to which \cref{gp-quadratic-lp} applies under $\mu_t=\mu_{v(t)}$ whenever $\eta_{v(t)}\le\eta_0$, where $\eta_0$ is the universal threshold of that theorem. The coefficient vector of $Q_B(t)$ has Euclidean norm $\sqrt N$, and that of $Q_C(t)$ has Euclidean norm $(\sum_ie_i(t)^2)^{1/2}=(2\cI_N(t))^{1/2}$.

\begin{remark}\label{rem:comp-parameters}
The variance parameters $v_i(t)$ need not equal the second moments of either $\mu_t$ or $\nu_NP^A_t$. For $\mu_t$, we have $\mu_t(x_i^2)=v_i(t)(1+O(\eta_{v(t)}^{1/2}))$ by \cref{gp-moments} when $\eta_{v(t)}$ is small. For the time-$t$ law, the first derivatives at $t=0$ differ whenever $\alpha_i\ne\bar\alpha$, where $\bar\alpha=N^{-1}\Tr A$; thus the vectors of first derivatives differ unless $A$ is a multiple of the identity. Indeed, by \eqref{eq:comp-sphere-calculus} we have $L_Ax_i^2=2-2x_i^2+2\alpha_ix_i^2-2u_Ax_i^2/N$, and $\nu_N(x_i^2x_j^2)=N(1+2\cdot\ind_{i=j})/(N+2)$. We find
\[
\frac{d}{dt}\Big|_{t=0}\nu_NP^A_t(x_i^2)=\nu_N(L_Ax_i^2)=\frac{2N}{N+2}(\alpha_i-\bar\alpha),
\qquad\text{whereas}\qquad v_i'(0)=2(\alpha_i-\bar\alpha).
\]
For this reason, the forms \eqref{ht-defect-centered-forms} and \eqref{eq:comp-centered-forms} need not have mean zero under $\mu_t$, and none of the estimates below replaces an expectation under $\mu_t$ or $\nu_NP^A_t$ by its value at the parameters $v_i(t)$.
\end{remark}

\section{Comparison through the defect}\label{sec:comp-duhamel}

The following theorem compares $\mu_t$ with $\mu_0P^A_t$, the law at time $t$ of the diffusion started from $\mu_0$. The argument uses the classical backward-semigroup interpolation underlying Duhamel formulas; compare \cite[Section~3.1, pp.~130--131]{BakryGentilLedoux2014}. The forward-equation defect and resulting estimates are computed below.

\begin{theorem}[Comparison through the forward-equation defect]\label{pc-centered-defect-transfer}
Let $(\mu_u)_{u\ge0}$ be a family of probability measures as in \cref{def:comp-defect}, with forward-equation defect $R_u$. For every $t\ge0$ and every smooth $f$,
\begin{equation}\label{ht-direct-defect-duhamel}
\mu_t(f)-\mu_0P^A_t(f)=\int_0^t\mu_u\bigl(R_uP^A_{t-u}f\bigr)\,du .
\end{equation}
Fix $t>0$. All functions $\mathcal A$, $\mathcal C$, $\mathcal G$ and $\mathcal J$ below are Borel measurable.
\begin{enumerate}
\item[(a)] Suppose that $\mathcal A\colon(0,t)\to[0,\infty)$ satisfies $\|R_u\|_{L^2(\mu_u)}\le\mathcal A(u)$ for $u\in(0,t)$. Then
\[
\|\mu_0P^A_t-\mu_t\|_{\TV}\le\min\Bigl\{1,\frac12\int_0^t\mathcal A(u)\,du\Bigr\}.
\]
\item[(b)] Suppose, in addition to the hypothesis of (a), that $\mathcal C\colon(0,t)\to(0,\infty)$ and $\mathcal G\colon(0,t)\times(0,t)\to[0,\infty)$ satisfy, for all $u,\tau\in(0,t)$, all smooth $g$, and all smooth $f$ with $0\le f\le1$,
\begin{equation}\label{eq:comp-transfer-hyp}
\Var_{\mu_u}(g)\le\mathcal C(u)\,\mu_u\Gamma(g),\qquad \mu_u\Gamma(P^A_\tau f)\le\mathcal G(u,\tau).
\end{equation}
Then
\begin{equation}\label{pc-centered-defect-transfer-bound}
\|\mu_0P^A_t-\mu_t\|_{\TV}\le\min\Bigl\{1,\int_0^t\mathcal A(u)\min\Bigl(\frac12,\sqrt{\mathcal C(u)\mathcal G(u,t-u)}\Bigr)du\Bigr\}.
\end{equation}
\item[(c)] Suppose that $\mathcal G\colon(0,t)\times(0,t)\to[0,\infty)$ satisfies the second inequality in \eqref{eq:comp-transfer-hyp}, and that for each $u\in(0,t)$ there exists a smooth tangent vector field $j_u$ on $S_N$ such that, for all smooth $g$,
\begin{equation}\label{pc-centered-defect-flux-input}
\mu_u(R_ug)=\mu_u\langle j_u,\nabla_{S_N} g\rangle,\qquad \mu_u|j_u|^2\le\mathcal J(u),
\end{equation}
where $\mathcal J\colon(0,t)\to[0,\infty)$. Then
\begin{equation}\label{pc-centered-defect-flux-only-bound}
\|\mu_0P^A_t-\mu_t\|_{\TV}\le\min\Bigl\{1,\int_0^t\sqrt{\mathcal J(u)\mathcal G(u,t-u)}\,du\Bigr\}.
\end{equation}
If the hypothesis of (a) also holds, the integrand in \eqref{pc-centered-defect-flux-only-bound} may be replaced by $\min\{\mathcal A(u)/2,\sqrt{\mathcal J(u)\mathcal G(u,t-u)}\}$. If the hypotheses of (a) and (b) also hold, it may be replaced by
\begin{equation}\label{pc-centered-defect-flux-transfer-bound}
\min\Bigl\{\frac{\mathcal A(u)}2,\ \mathcal A(u)\sqrt{\mathcal C(u)\mathcal G(u,t-u)},\ \sqrt{\mathcal J(u)\mathcal G(u,t-u)}\Bigr\}.
\end{equation}
\end{enumerate}
\end{theorem}

Part (a) uses no gradient bound, and part (c) uses neither a bound on $\|R_u\|_{L^2(\mu_u)}$ nor a Poincaré inequality for $\mu_u$. The proof uses the smoothness of the family, the diffusion property of $L_A$ and the compactness of $S_N$.

\begin{proof}
We begin with \eqref{ht-direct-defect-duhamel}. Both sides vanish for $t=0$. Let $t>0$ and let $f$ be smooth. As $L_A$ is an elliptic operator with smooth coefficients on the compact manifold $S_N$, the function $(s,x)\mapsto P^A_sf(x)$ is smooth on $[0,\infty)\times S_N$, and $\partial_sP^A_sf=L_AP^A_sf$. Then $\Theta(u)=\mu_u(P^A_{t-u}f)=\nu_N(g_uP^A_{t-u}f)$ is continuously differentiable on $[0,t]$, and by \cref{def:comp-defect} we have
\[
\Theta'(u)=\nu_N\bigl((L_A^*g_u+R_ug_u)P^A_{t-u}f\bigr)-\nu_N\bigl(g_uL_AP^A_{t-u}f\bigr)=\mu_u\bigl(R_uP^A_{t-u}f\bigr).
\]
Integrating over $[0,t]$ and noting that $\Theta(t)=\mu_t(f)$ and $\Theta(0)=\mu_0P^A_t(f)$, we obtain \eqref{ht-direct-defect-duhamel}.

Next, let $f$ be smooth with $0\le f\le1$, fix $u\in(0,t)$, and let $g=P^A_{t-u}f$. Then $g$ is smooth and takes values in $[0,1]$. Using $\mu_u(R_u)=0$ and the Cauchy--Schwarz inequality, we have
\[
\bigl|\mu_u(R_ug)\bigr|=\bigl|\mu_u\bigl(R_u(g-\mu_ug)\bigr)\bigr|\le\|R_u\|_{L^2(\mu_u)}\Var_{\mu_u}(g)^{1/2}.
\]
As $g$ takes values in $[0,1]$, we have $\Var_{\mu_u}(g)\le\mu_u(g-1/2)^2\le1/4$. Under the hypotheses of (b), we also have $\Var_{\mu_u}(g)\le\mathcal C(u)\mu_u\Gamma(P^A_{t-u}f)\le\mathcal C(u)\mathcal G(u,t-u)$. Under the hypotheses of (c), we have instead, by the Cauchy--Schwarz inequality in $L^2(\mu_u)$,
\[
\bigl|\mu_u(R_ug)\bigr|=\bigl|\mu_u\langle j_u,\nabla_{S_N} g\rangle\bigr|\le\bigl(\mu_u|j_u|^2\,\mu_u\Gamma(g)\bigr)^{1/2}\le\sqrt{\mathcal J(u)\mathcal G(u,t-u)} .
\]
Each of these bounds uses only its own hypotheses. We bound $|\mu_u(R_uP^A_{t-u}f)|$ by the minimum of the available bounds and integrate in $u$. Using \eqref{ht-direct-defect-duhamel}, we find that $|\mu_t(f)-\mu_0P^A_t(f)|$ is at most the integral in the corresponding statement.

It remains to pass from smooth functions to the total variation distance. Let $\mu$ and $\rho$ be Borel probability measures on $S_N$, let $E$ be a Borel set, and let $\varepsilon>0$. By the regularity of the finite measure $\mu+\rho$ on the compact metric space $S_N$, there exist a compact set $K$ and an open set $O$ such that $K\subset E\subset O$ and $(\mu+\rho)(O\setminus K)<\varepsilon$. Let $f$ be a smooth function such that $\ind_K\le f\le\ind_O$. Then $|\mu(E)-\mu(f)|\le\mu(O\setminus K)$, and similarly for $\rho$. It follows that $|\mu(E)-\rho(E)|\le|\mu(f)-\rho(f)|+\varepsilon$, and $\|\mu-\rho\|_{\TV}$ is the supremum of $|\mu(f)-\rho(f)|$ over smooth $f$ with $0\le f\le1$. Applying this with $\mu=\mu_t$ and $\rho=\mu_0P^A_t$, and using that the total variation distance is at most one, we obtain each of the stated bounds.
\end{proof}

The flux hypothesis \eqref{pc-centered-defect-flux-input} is verified through a Poisson equation. This uses the standard spectral inverse on mean-zero functions \cite[Section~1.7.2, pp.~31--32]{BakryGentilLedoux2014}; the energy estimate is included below.

\begin{lemma}[The Poisson equation for a Bingham law]\label{lem:comp-poisson}
Let $B$ be a symmetric matrix, let $\mu=\pi_B$, and let $\lambda_{\mathrm{gap}}(L_B)>0$ be the smallest positive eigenvalue of $-L_B$. For every smooth $R$ with $\mu(R)=0$, there exists a unique smooth $\psi$ with $\mu(\psi)=0$ and $-L_B\psi=R$. It satisfies $\mu(Rg)=\mu\Gamma(\psi,g)$ for every smooth $g$, and
\[
\mu\Gamma(\psi)\le\lambda_{\mathrm{gap}}(L_B)^{-1}\|R\|_{L^2(\mu)}^2 .
\]
\end{lemma}

\begin{proof}
The operator $-L_B$ is symmetric and nonnegative in $L^2(\mu)$, with $\mu(f(-L_Bg))=\mu\Gamma(f,g)$. As an elliptic operator with smooth coefficients on the compact connected manifold $S_N$, it has discrete spectrum and smooth eigenfunctions, and its kernel consists of the constants. In particular, $-L_B$ is invertible on the orthogonal complement of the constants in $L^2(\mu)$, with inverse of norm at most $\lambda_{\mathrm{gap}}(L_B)^{-1}$, and the solution $\psi$ of $-L_B\psi=R$ with $\mu(\psi)=0$ exists. It is smooth by elliptic regularity, since $R$ is smooth. Two such solutions differ by a constant with mean zero, which must vanish. For smooth $g$, we have $\mu(Rg)=\mu(g(-L_B\psi))=\mu\Gamma(\psi,g)$. Taking $g=\psi$ and using the Poincaré inequality $\|\psi\|_{L^2(\mu)}^2\le\lambda_{\mathrm{gap}}(L_B)^{-1}\mu\Gamma(\psi)$, we find
\[
\mu\Gamma(\psi)=\mu(R\psi)\le\|R\|_{L^2(\mu)}\bigl(\lambda_{\mathrm{gap}}(L_B)^{-1}\mu\Gamma(\psi)\bigr)^{1/2},
\]
which gives the energy bound.
\end{proof}

\begin{corollary}[The defect of the Bingham comparison law as a divergence]\label{cor:comp-poisson-flux}
For $u\ge0$, let $R_u$ be the forward-equation defect of the Bingham comparison laws (\cref{ht-forward-defect}), and let $\psi_u$ be the smooth solution of $-L_{B_u}\psi_u=R_u$ with $\mu_u(\psi_u)=0$. Then $\mu_u(R_ug)=\mu_u\Gamma(\psi_u,g)$ for every smooth $g$. In particular, the family $(\mu_u)$ satisfies \eqref{pc-centered-defect-flux-input} with $j_u=\nabla_{S_N}\psi_u$ and any nonnegative Borel measurable function $\mathcal J$ satisfying $\mathcal J(u)\ge\mu_u\Gamma(\psi_u)$.
\end{corollary}

\begin{proof}
Note that $\mu_u=\pi_{B_u}$ and $\mu_u(R_u)=0$. The claim follows from \cref{lem:comp-poisson} with $B=B_u$ and $R=R_u$.
\end{proof}

\section{Reverse variance inequalities and exponential decay}\label{sec:comp-reverse}

To use \cref{pc-centered-defect-transfer}, we need bounds on the energy of $P^A_\tau f$ for bounded $f$. They follow from gradient estimates of the form \eqref{eq:comp-gradient} by the following reverse variance inequalities. The proof uses the semigroup interpolation method of the Bakry--Émery theory \cite{BakryEmery1985}; related local Poincaré inequalities are discussed in \cite[Section~4.7, (4.7.3), p.~208]{BakryGentilLedoux2014}. We prove below the precise forms used here, including the constant $K$ and the weight $F$.

\begin{lemma}[Reverse variance inequalities]\label{ht-weighted-reverse-variance}\label{ht-trace-reverse-poincare}
Let $t>0$, let $f$ be smooth, and write $V_t(f)=P^A_t(f^2)-(P^A_tf)^2$.
\begin{enumerate}
\item[(a)] Suppose that a smooth positive function $F$ on $S_N$ and constants $D>0$ and $\rho>0$ satisfy $F\le D$ and $F\Gamma(P^A_sf')\le e^{-2\rho s}P^A_s(F\Gamma(f'))$ for all $s\ge0$ and smooth $f'$. Then
\begin{equation}\label{ht-weighted-reverse-variance-bound}
\Gamma(P^A_tf)\le\frac{D\rho}{F(e^{2\rho t}-1)}V_t(f).
\end{equation}
In particular, for every probability measure $\mu$ on $S_N$ and every smooth $f$ with $0\le f\le1$,
\begin{equation}\label{ht-weighted-reverse-integrated}
\mu\Gamma(P^A_tf)\le\frac{D\rho\,\mu(F^{-1})}{4(e^{2\rho t}-1)} .
\end{equation}
\item[(b)] Suppose that constants $K\ge1$ and $\rho>0$ satisfy $\Gamma(P^A_sf')\le Ke^{-2\rho s}P^A_s\Gamma(f')$ for all $s\ge0$ and smooth $f'$. Then
\begin{equation}\label{ht-trace-reverse-variance}
\Gamma(P^A_tf)\le\frac{K\rho}{e^{2\rho t}-1}V_t(f).
\end{equation}
In particular, if $0\le f\le1$, then
\begin{equation}\label{ht-trace-bounded-gradient}
\sup_{S_N}\Gamma(P^A_tf)\le\frac{K\rho}{4(e^{2\rho t}-1)} .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For $0\le s\le t$, let $h_s=P^A_{t-s}f$. Using the diffusion property $L_A(h^2)=2hL_Ah+2\Gamma(h)$, we find
\[
\frac d{ds}P^A_s(h_s^2)=P^A_s\bigl(L_A(h_s^2)-2h_sL_Ah_s\bigr)=2P^A_s\Gamma(h_s).
\]
Integrating over $s\in[0,t]$, we obtain
\begin{equation}\label{eq:comp-variance-identity}
V_t(f)=2\int_0^tP^A_s\Gamma\bigl(P^A_{t-s}f\bigr)\,ds .
\end{equation}
Under the hypotheses of (a), using $F\le D$, the positivity of $P^A_s$ and the hypothesis with $f'=h_s$, we find
\[
P^A_s\Gamma(h_s)\ge D^{-1}P^A_s\bigl(F\Gamma(h_s)\bigr)\ge D^{-1}e^{2\rho s}F\Gamma(P^A_sh_s)=D^{-1}e^{2\rho s}F\Gamma(P^A_tf).
\]
Inserting this into \eqref{eq:comp-variance-identity} and using $2\int_0^te^{2\rho s}ds=(e^{2\rho t}-1)/\rho$, we obtain \eqref{ht-weighted-reverse-variance-bound}. If $0\le f\le1$, then $V_t(f)(x)$ is the variance of $f$ under the transition probability $P^A_t(x,\cdot)$, which is at most $1/4$. Integrating \eqref{ht-weighted-reverse-variance-bound} against $\mu$ then yields \eqref{ht-weighted-reverse-integrated}. The proof of (b) is the same, with $F\equiv1$, $D=1$ and the factor $K$ in place of $D$.
\end{proof}

\begin{lemma}[An elementary integral]\label{ht-elementary-comparison-convolution}
For $\rho>0$, $a\ge2\rho$ and $t\ge0$,
\begin{equation}\label{ht-comparison-convolution}
\int_0^t\frac{e^{-(a-\rho)u}}{\sqrt{1-e^{-2\rho(t-u)}}}\,du\le\frac{\sqrt{1-e^{-2\rho t}}}\rho\le\frac1\rho,
\end{equation}
with equality in the first inequality when $a=2\rho$.
\end{lemma}

\begin{proof}
As $a-\rho\ge\rho$, the integrand is at most $e^{-\rho u}(1-e^{-2\rho(t-u)})^{-1/2}$, with equality when $a=2\rho$. Substituting $\tau=t-u$, we have
\[
\int_0^t\frac{e^{-\rho u}\,du}{\sqrt{1-e^{-2\rho(t-u)}}}=e^{-\rho t}\int_0^t\frac{e^{2\rho\tau}\,d\tau}{\sqrt{e^{2\rho\tau}-1}}=\frac{e^{-\rho t}}\rho\sqrt{e^{2\rho t}-1}=\frac{\sqrt{1-e^{-2\rho t}}}\rho,
\]
where we used that $\rho^{-1}(e^{2\rho\tau}-1)^{1/2}$ is a primitive of $e^{2\rho\tau}(e^{2\rho\tau}-1)^{-1/2}$. The singularity of the integrand at $\tau=0$ is of order $\tau^{-1/2}$, hence integrable.
\end{proof}

\begin{theorem}[Comparison under an exponentially decaying defect]\label{ht-direct-defect-comparison}
Let $(\mu_u)_{u\ge0}$ be as in \cref{def:comp-defect}, with forward-equation defect $R_u$. Suppose that there exist constants $\mathcal A\ge0$ and $a>0$ such that
\begin{equation}\label{eq:comp-exp-defect}
\|R_u\|_{L^2(\mu_u)}\le\mathcal Ae^{-au}\qquad(u\ge0).
\end{equation}
Then, for every $t\ge0$,
\begin{equation}\label{ht-direct-defect-short-time}
\|\mu_0P^A_t-\mu_t\|_{\TV}\le\frac{\mathcal A}{2a}\bigl(1-e^{-at}\bigr)\le\frac{\mathcal A}2\min\bigl(t,a^{-1}\bigr).
\end{equation}
Suppose in addition that there exist constants $\mathcal C>0$, $K\ge1$ and $\rho\in(0,a/2]$ such that $\Var_{\mu_u}(g)\le\mathcal C\mu_u\Gamma(g)$ for all $u\ge0$ and smooth $g$, and $\Gamma(P^A_sf)\le Ke^{-2\rho s}P^A_s\Gamma(f)$ for all $s\ge0$ and smooth $f$. Then, for every $t\ge0$,
\begin{equation}\label{ht-direct-defect-TV}
\|\mu_0P^A_t-\mu_t\|_{\TV}\le\frac{\mathcal A}2\sqrt{\frac{\mathcal CK}\rho}\,e^{-\rho t}.
\end{equation}
\end{theorem}

The first estimate uses only \eqref{eq:comp-exp-defect}, and no Poincaré inequality or gradient bound.

\begin{proof}
Both estimates are trivial for $t=0$. Let $t>0$. By part (a) of \cref{pc-centered-defect-transfer} with $\mathcal A(u)=\mathcal Ae^{-au}$, we have
\[
\|\mu_0P^A_t-\mu_t\|_{\TV}\le\frac{\mathcal A}2\int_0^te^{-au}\,du=\frac{\mathcal A}{2a}\bigl(1-e^{-at}\bigr),
\]
and the inequality $1-e^{-at}\le\min(at,1)$ yields \eqref{ht-direct-defect-short-time}. For \eqref{ht-direct-defect-TV}, we use part (b) of \cref{pc-centered-defect-transfer} with $\mathcal C(u)=\mathcal C$ and, by \eqref{ht-trace-bounded-gradient},
\[
\mathcal G(u,\tau)=\frac{K\rho}{4(e^{2\rho\tau}-1)} .
\]
Writing $(e^{2\rho(t-u)}-1)^{-1/2}=e^{-\rho(t-u)}(1-e^{-2\rho(t-u)})^{-1/2}$, we see that the integrand in \eqref{pc-centered-defect-transfer-bound} is at most
\[
\mathcal A(u)\sqrt{\mathcal C\mathcal G(u,t-u)}=\frac{\mathcal A\sqrt{\mathcal CK\rho}}2\,e^{-\rho t}\,\frac{e^{-(a-\rho)u}}{\sqrt{1-e^{-2\rho(t-u)}}} .
\]
By \cref{ht-elementary-comparison-convolution}, the integral of the last factor over $u\in(0,t)$ is at most $1/\rho$, and \eqref{ht-direct-defect-TV} follows.
\end{proof}

\section{An inverse moment under conditioned Gaussian laws}\label{sec:comp-inverse}

The weighted inequality \eqref{ht-weighted-reverse-integrated} involves $\mu(F^{-1})$. For the weight $\varphi$ and the comparison laws, this is an inverse moment of a nonnegative quadratic form under a conditioned Gaussian law. The following lemma bounds such moments without any lower bound on the variances.

\begin{lemma}[An inverse moment of a nonnegative quadratic form]\label{ht-pin-inverse-quadratic}
There exist universal constants $\eta_{\mathrm{inv}}>0$ and $C_{\mathrm{inv}}<\infty$ with the following property. Let $v$ be a positive sequence with $\sum_iv_i=N$ and $\eta_v\le\eta_{\mathrm{inv}}$. Let $\gamma_1,\dots,\gamma_N\ge0$ satisfy
\[
H_\gamma=\sum_i\gamma_iv_i>0,\qquad \max_i\gamma_iv_i\le\frac{H_\gamma}8 .
\]
Then $\sum_i\gamma_ix_i^2>0$ for $\mu_v$-almost every $x$, and
\begin{equation}\label{ht-pin-inverse-quadratic-bound}
\mu_v\Bigl[\Bigl(\sum_i\gamma_ix_i^2\Bigr)^{-1}\Bigr]\le\frac{C_{\mathrm{inv}}}{H_\gamma} .
\end{equation}
\end{lemma}

\begin{proof}
We first fix the constants. Let $\eta_1=\eta(1/3)$ and $K_1=C_{1/3}$ be the universal constants of the second part of \cref{gp-growing-head}, applied with $\varepsilon=1/3$. Thus, if $\eta_v\le\eta_1$ and $J$ is a set of indices such that $\sum_{i\notin J}v_i^2\ge(1/3)\sum_iv_i^2$, then the law of $(x_i/\sqrt{v_i})_{i\in J}$ under $\mu_v$ has a density bounded by $K_1$ with respect to the standard Gaussian measure on $\R^J$. We set $\eta_{\mathrm{inv}}=\min\{\eta_1,24^{-1/2}\}$ and $C_{\mathrm{inv}}=4K_1$. Let $\Sigma_2=\sum_iv_i^2$. Each coordinate carries at most a fraction $v_i^2/\Sigma_2=2(v_i/S_v)^2\le2\eta_v^2\le1/12$ of $\Sigma_2$.

Next, we split the indices into two blocks. Let $n$ be the smallest index such that $\sum_{i\le n}v_i^2\ge\Sigma_2/3$, and let $J_0=\{1,\dots,n\}$. As each coordinate carries at most $\Sigma_2/12$, we have
\[
\frac{\Sigma_2}3\le\sum_{i\in J_0}v_i^2\le\frac{5\Sigma_2}{12},\qquad \frac{7\Sigma_2}{12}\le\sum_{i\notin J_0}v_i^2\le\frac{2\Sigma_2}3 .
\]
The complement of each of the blocks $J_0$ and $J_0^c$ carries at least $\Sigma_2/3$, and the density bound of the previous paragraph applies to both blocks.

Let $\omega_i=\gamma_iv_i$. One of the two blocks, which we call $J$, satisfies $H_J=\sum_{i\in J}\omega_i\ge H_\gamma/2$. Let $\omega_*=\max_{i\in J}\omega_i$. Then $\omega_*>0$, since $H_J>0$, and $\omega_*\le H_\gamma/8\le H_J/4$. Let $(G_i)_{i\in J}$ be independent standard Gaussian variables. Using $y^{-1}=\int_0^\infty e^{-\tau y}d\tau$ for $y>0$, $\E e^{-\tau\omega G^2}=(1+2\tau\omega)^{-1/2}$ and Tonelli's theorem, we have
\[
\E\Bigl(\sum_{i\in J}\omega_iG_i^2\Bigr)^{-1}=\int_0^\infty\prod_{i\in J}(1+2\tau\omega_i)^{-1/2}\,d\tau .
\]
For fixed $\tau\ge0$, the function $y\mapsto\log(1+2\tau y)$ is concave on $[0,\omega_*]$ and vanishes at zero. This implies that $\log(1+2\tau\omega_i)\ge(\omega_i/\omega_*)\log(1+2\tau\omega_*)$ for $i\in J$, and the product is at most $(1+2\tau\omega_*)^{-H_J/(2\omega_*)}$. Because $H_J/(2\omega_*)\ge2$, we have
\[
\int_0^\infty(1+2\tau\omega_*)^{-H_J/(2\omega_*)}\,d\tau=\frac1{H_J-2\omega_*}\le\frac2{H_J}\le\frac4{H_\gamma} .
\]
Finally, $\sum_i\gamma_ix_i^2\ge\sum_{i\in J}\omega_i(x_i/\sqrt{v_i})^2$, and the law of $(x_i/\sqrt{v_i})_{i\in J}$ under $\mu_v$ has density at most $K_1$ with respect to the law of $(G_i)_{i\in J}$. As the function $y\mapsto(\sum_{i\in J}\omega_iy_i^2)^{-1}$ is nonnegative, we conclude that
\[
\mu_v\Bigl[\Bigl(\sum_i\gamma_ix_i^2\Bigr)^{-1}\Bigr]\le K_1\,\E\Bigl(\sum_{i\in J}\omega_iG_i^2\Bigr)^{-1}\le\frac{4K_1}{H_\gamma} .
\]
In particular, $\sum_i\gamma_ix_i^2$ is positive $\mu_v$-almost surely.
\end{proof}

\section{Comparison when \texorpdfstring{$Nd^2$}{Nd squared} is large}\label{sec:comp-fixed}

In this section, the operator norm of $A$ is bounded by a constant $\Lambda\ge0$, and $Nd^2$ is larger than a constant depending only on $\Lambda$. We fix the following notation. Let $\eta_0>0$ and $C_4<\infty$ be the universal threshold and the constant for $p=4$ in \cref{gp-quadratic-lp}: if $\eta_v\le\eta_0$, then $\|\sum_ia_i(x_i^2/v_i-1)\|_{L^4(\mu_v)}\le C_4(\sum_ia_i^2)^{1/2}$ for all real $a_i$. Let $\eta_{\mathrm{inv}}$ and $C_{\mathrm{inv}}$ be as in \cref{ht-pin-inverse-quadratic}.

\begin{lemma}[Poincaré constants and defect bounds for the comparison laws]\label{ht-quantified-residual}
Let $\Lambda\ge0$, suppose that $\|A\|\le\Lambda$, and suppose that
\begin{equation}\label{ht-bridge-dimension-condition}
Nd^2\ge C_{\mathrm{dim}}(\Lambda),\qquad C_{\mathrm{dim}}(\Lambda)=\max\bigl\{2(3+2\Lambda),(2\eta_0^2)^{-1}\bigr\}.
\end{equation}
Then $r\ge d/2$. For every $t\ge0$, the law $\mu_t$ satisfies $\Var_{\mu_t}(g)\le(2/d)\mu_t\Gamma(g)$ for all smooth $g$, and its forward-equation defect satisfies
\begin{equation}\label{ht-residual-quantitative}
\|R_t\|_{L^2(\mu_t)}\le C_4^2\frac{\Omega_t}{\bar h(t)}\le2\Lambda C_4^2\,\vartheta^{-1}e^{-2dt} .
\end{equation}
\end{lemma}

\begin{proof}
We first show that $r\ge d/2$. We have $d\le1\le s\le1+2\Lambda$ by \cref{ht-small-field-geometry}. In particular $d+d^2/s\le2$, and
\[
\kappa+1+\kappa^{-1}=\frac{s+d+d^2/s}d\le\frac{s+2}d\le\frac{3+2\Lambda}d .
\]
Then \eqref{ht-bridge-dimension-condition} implies that $d-r=(\kappa+1+\kappa^{-1})/N\le(3+2\Lambda)/(Nd)\le d/2$.

Next, we prove the Poincaré inequality. Fix $t\ge0$. The Lagrange multiplier of $B_t$ is $z(t)$, and its precisions are the numbers $1/v_i(t)$, which lie in $[d,s]$ by \eqref{eq:comp-v-range}. In particular, the smallest precision $d_t$ of $B_t$ satisfies $d_t\ge d$, and its ratio $\kappa_t$ of largest to smallest precision satisfies $\kappa_t\le\kappa$. The function $y\mapsto y+y^{-1}$ is nondecreasing on $[1,\infty)$. By \cref{sgl-semigroup-gradient}, applied to $B_t$, the spectral gap $\lambda_{\mathrm{gap}}(L_{B_t})$ is therefore at least
\[
d_t-\frac{\kappa_t+\kappa_t^{-1}}N\ge d-\frac{\kappa+\kappa^{-1}}N=r_0\ge r\ge\frac d2 .
\]
As $\mu_t=\pi_{B_t}$, this is the Poincaré inequality with constant $2/d$.

Finally, we bound the defect. Using \eqref{eq:comp-eta} and \eqref{eq:comp-v-range}, we find $\eta_{v(t)}\le(2Nd^2)^{-1/2}\le\eta_0$, and \cref{gp-quadratic-lp} applies to $\mu_t=\mu_{v(t)}$. By \eqref{eq:comp-centered-forms} and \eqref{eq:comp-relative-errors}, we have
\[
\|Q_B(t)\|_4\le C_4\sqrt N,\qquad \|Q_C(t)\|_4\le C_4\Bigl(\sum_ie_i(t)^2\Bigr)^{1/2}\le C_4\sqrt N\,\frac{\Omega_t}{\bar h(t)} .
\]
For every square-integrable $Y$, we have $\|Y-\mu_t(Y)\|_2\le\|Y\|_2$. Using \eqref{ht-exact-residual} and Hölder's inequality, we find
\[
\|R_t\|_2\le\frac1N\|Q_B(t)Q_C(t)\|_2\le\frac1N\|Q_B(t)\|_4\|Q_C(t)\|_4\le C_4^2\frac{\Omega_t}{\bar h(t)} .
\]
This is the first inequality in \eqref{ht-residual-quantitative}. The same argument also gives $\|R_t\|_2\le C_4^2(2\cI_N(t)/N)^{1/2}$. The second inequality follows from $\bar h(t)\ge\vartheta$ and $s-d=\alpha_1-\alpha_N\le2\Lambda$.
\end{proof}

\begin{theorem}[Comparison with the Bingham comparison law when $Nd^2$ is large]\label{ht-bingham-bridge}
For every $\Lambda\ge0$, there exist constants $C_{\mathrm w}(\Lambda)>0$ and $C_\Lambda>0$ such that the following holds. Suppose that $\|A\|\le\Lambda$ and that
\begin{equation}\label{ht-weighted-bridge-dimension-condition}
Nd^2\ge C_{\mathrm w}(\Lambda).
\end{equation}
Then $r\ge d/2$, and for every $t\ge0$,
\begin{equation}\label{ht-bingham-bridge-bound}
\|\nu_NP^A_t-\mu_t\|_{\TV}\le C_\Lambda d^{-3/2}\vartheta^{-1/2}e^{-rt}\le C_\Lambda d^{-2}e^{-rt}.
\end{equation}
In particular, if $d\ge d_0>0$, then the left side of \eqref{ht-bingham-bridge-bound} is at most $C_\Lambda d_0^{-2}e^{-d_0t/2}$, which tends to zero along every sequence of times tending to infinity.
\end{theorem}

We choose $C_{\mathrm w}(\Lambda)$ sufficiently large that \eqref{ht-weighted-bridge-dimension-condition} implies the following four lower bounds on $Nd^2$.

\begin{table}[ht]
\centering
\caption{The conditions in \eqref{ht-weighted-bridge-dimension-condition}.}\label{tab:comp-Cw}
\begin{tabular}{@{}ll@{}}
\toprule
Condition & Use in the proof of \cref{ht-bingham-bridge}\\
\midrule
$Nd^2\ge2(3+2\Lambda)$ & $r\ge d/2$; Poincaré constant $2/d$ for $\mu_u$ (\cref{ht-quantified-residual})\\
$Nd^2\ge(2\eta_0^2)^{-1}$ & $\eta_{v(u)}\le\eta_0$, so \cref{gp-quadratic-lp} applies to $\mu_u$\\
$Nd^2\ge8$ & $\max_iq_iv_i(u)\le(1/8)\sum_iq_iv_i(u)$ in \cref{ht-pin-inverse-quadratic}\\
$Nd^2\ge(2\eta_{\mathrm{inv}}^2)^{-1}$ & $\eta_{v(u)}\le\eta_{\mathrm{inv}}$ in \cref{ht-pin-inverse-quadratic}\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Choose $C_{\mathrm w}(\Lambda)\ge\max\{C_{\mathrm{dim}}(\Lambda),8,(2\eta_{\mathrm{inv}}^2)^{-1}\}$ and $C_\Lambda\ge1+2\Lambda C_4^2\sqrt{2\max\{1,C_{\mathrm{inv}}\}}$. The proof has two steps. We first bound the energy of $P^A_\tau f$ under $\mu_u$, using the weighted gradient estimate \eqref{eq:comp-gradient} for the fixed weight $\varphi$ and an inverse moment of $\varphi$ under $\mu_u$. We then insert this bound, the Poincaré inequality and the defect bound of \cref{ht-quantified-residual} into part (b) of \cref{pc-centered-defect-transfer}, applied to the family $(\mu_u)$ of Bingham comparison laws, for which $\mu_0=\nu_N$. Recall from \cref{ht-quantified-residual} that $r\ge d/2$.

\paragraph{Step 1: the energy of $P^A_\tau f$ under $\mu_u$.}
Fix $u\ge0$. We verify the hypotheses of \cref{ht-pin-inverse-quadratic} with $v=v(u)$ and $\gamma_i=q_i$. We have $H_\gamma=\sum_iq_iv_i(u)=N/\bar h(u)$ by \eqref{eq:comp-qv}, and $\max_iq_iv_i(u)\le d^{-2}$ by \eqref{eq:comp-v-range} and $q_i\le1/d$. As $\bar h(u)\le1$ and $Nd^2\ge8$, we have $\max_iq_iv_i(u)\le N/8\le H_\gamma/8$. Also $\eta_{v(u)}\le(2Nd^2)^{-1/2}\le\eta_{\mathrm{inv}}$ by \eqref{eq:comp-eta}. Then \cref{ht-pin-inverse-quadratic} implies that $\mu_u[(\sum_iq_ix_i^2)^{-1}]\le C_{\mathrm{inv}}\bar h(u)/N$, that is,
\begin{equation}\label{ht-proxy-inverse-fixed-weight}
\mu_u\bigl(\varphi^{-1}\bigr)\le C_{\mathrm{inv}}\bar h(u).
\end{equation}
We note that this is a bound for an expectation under $\mu_u$. The number $N/\bar h(u)$, which is the value of $\sum_iq_ix_i^2$ at $x_i^2=v_i(u)$, enters only through the hypotheses of \cref{ht-pin-inverse-quadratic}. The weight $\varphi$ satisfies the hypothesis of \cref{ht-weighted-reverse-variance}(a) with $\rho=r$ and $D=1/d$, by \eqref{eq:comp-gradient} with $r$ in place of $r_0$. By \eqref{ht-weighted-reverse-integrated} and \eqref{ht-proxy-inverse-fixed-weight}, for every $\tau>0$ and smooth $f$ with $0\le f\le1$,
\begin{equation}\label{eq:comp-energy-fixed}
\mu_u\Gamma(P^A_\tau f)\le\frac{r\,\mu_u(\varphi^{-1})}{4d(e^{2r\tau}-1)}\le\frac{C_{\mathrm{inv}}\,r\,\bar h(u)}{4d(e^{2r\tau}-1)}=\mathcal G(u,\tau).
\end{equation}

\paragraph{Step 2: the Duhamel integral.}
Fix $t>0$. We use part (b) of \cref{pc-centered-defect-transfer} with $\mathcal G$ from \eqref{eq:comp-energy-fixed}, $\mathcal C(u)=2/d$ and $\mathcal A(u)=C_4^2\Omega_u/\bar h(u)$, which are admissible by \cref{ht-quantified-residual}. Using $(e^{2r(t-u)}-1)^{-1/2}=e^{-r(t-u)}(1-e^{-2r(t-u)})^{-1/2}$, we find
\[
\mathcal A(u)\sqrt{\mathcal C(u)\mathcal G(u,t-u)}=C_4^2(s-d)\sqrt{\frac{C_{\mathrm{inv}}\,r}{2}}\,\frac{e^{-rt}}{d\sqrt{\bar h(u)}}\,\frac{e^{-(2d-r)u}}{\sqrt{1-e^{-2r(t-u)}}} .
\]
We bound $\bar h(u)\ge\vartheta$ and $s-d\le2\Lambda$. As $r\le d$, \cref{ht-elementary-comparison-convolution} applies with $\rho=r$ and $a=2d$, and the integral over $u\in(0,t)$ of the last factor is at most $1/r$. Inserting these bounds into \eqref{pc-centered-defect-transfer-bound}, we obtain
\[
\|\nu_NP^A_t-\mu_t\|_{\TV}\le2\Lambda C_4^2\sqrt{\frac{C_{\mathrm{inv}}}{2r}}\,\frac{e^{-rt}}{d\sqrt\vartheta}\le C_\Lambda d^{-3/2}\vartheta^{-1/2}e^{-rt},
\]
where in the last step we used $r\ge d/2$. This is the first inequality in \eqref{ht-bingham-bridge-bound}, and the second follows from $\vartheta\ge d$. For $t=0$ the left side of \eqref{ht-bingham-bridge-bound} is zero. If $d\ge d_0$, then $rt\ge dt/2\ge d_0t/2$, which implies the last assertion.
\end{proof}

\section{Comparison for nearly isotropic matrices}\label{sec:comp-small}

When $A$ is close to a multiple of the identity, the defect is quadratically small, and the comparison holds uniformly in time without any condition relating $N$ and $d$ beyond $N\ge N_0$. This is the input for the infinite-temperature crossover in \cref{sec:infinite}.

\begin{proposition}[Comparison for a nearly isotropic matrix]\label{ht-small-field-direct-comparison}
There exist universal constants $\epsilon_0>0$, $N_0$ and $C_1$ such that the following holds. Suppose that $N\ge N_0$ and $\|A-(N^{-1}\Tr A)I\|\le\epsilon\le\epsilon_0$. Then $r>0$, and for every $t\ge0$,
\begin{equation}\label{ht-small-field-direct-TV}
\|\nu_NP^A_t-\mu_t\|_{\TV}\le C_1\epsilon^2\min(t,1),\qquad
\|\nu_NP^A_t-\mu_t\|_{\TV}\le C_1\epsilon^2e^{-rt}.
\end{equation}
\end{proposition}

The constants do not depend on $N^{-1}\Tr A$, so that no bound on the scalar part of $A$ is needed. One may take $\epsilon_0=1/4$, $N_0=\max\{35,2\eta_0^{-2}\}$ and $C_1=8\sqrt{32}\,C_4^2$, with $\eta_0$ and $C_4$ as in \cref{sec:comp-fixed}.

\begin{proof}
Let $\epsilon_0=1/4$ and $N_0=\max\{35,2\eta_0^{-2}\}$. By \cref{ht-small-field-geometry},
\[
\frac12\le1-2\epsilon\le d\le1\le s\le1+2\epsilon\le\frac32,\qquad s-d\le2\epsilon,\qquad \kappa\le3 .
\]
By \eqref{eq:comp-v-range}, every $v_i(t)$ lies in $[1/s,1/d]$. As $1/d-1=(1-d)/d\le4\epsilon$ and $1-1/s\le2\epsilon$, we have $|1-v_i(t)|\le4\epsilon$. Combining \eqref{eq:comp-relative-errors} with $\vartheta\ge d\ge1/2$ and $s-d\le2\epsilon$, we conclude that $|e_i(t)|\le4\epsilon e^{-2dt}$.

We first bound the defect. By \eqref{eq:comp-eta}, $\eta_{v(t)}\le d^{-1}(2N)^{-1/2}\le(2/N)^{1/2}\le\eta_0$, and \cref{gp-quadratic-lp} applies to $\mu_t$. On $S_N$, $\sum_i(x_i^2-v_i(t))=\sum_iv_i(t)(x_i^2/v_i(t)-1)=0$. Adding this to the first expression in \eqref{eq:comp-centered-forms}, we find
\[
Q_B(t)=-\sum_i\bigl(1-v_i(t)\bigr)\Bigl(\frac{x_i^2}{v_i(t)}-1\Bigr).
\]
The coefficients of $Q_B(t)$ and $Q_C(t)$ in the variables $x_i^2/v_i(t)-1$ are bounded in absolute value by $4\epsilon$ and $4\epsilon e^{-2dt}$, respectively. Then \cref{gp-quadratic-lp} implies that $\|Q_B(t)\|_4\le4C_4\epsilon\sqrt N$ and $\|Q_C(t)\|_4\le4C_4\epsilon e^{-2dt}\sqrt N$. As in the proof of \cref{ht-quantified-residual}, we deduce from \eqref{ht-exact-residual} and Hölder's inequality that
\[
\|R_t\|_{L^2(\mu_t)}\le\frac1N\|Q_B(t)\|_4\|Q_C(t)\|_4\le16C_4^2\epsilon^2e^{-2dt} .
\]

The first estimate in \eqref{ht-small-field-direct-TV} now follows from \eqref{ht-direct-defect-short-time} with $\mathcal A=16C_4^2\epsilon^2$ and $a=2d$, since $\mu_0=\nu_N$ and $\min(t,1/(2d))\le\min(t,1)$.

For the second estimate, we verify the remaining hypotheses of \cref{ht-direct-defect-comparison}. For $N\ge35$ and $\kappa\le3$, we have $r\ge1/2-(13/3)/N\ge3/8$. Also $r\le d$, and therefore $a=2d\ge2r$. By \eqref{eq:comp-gradient} with $r$ in place of $r_0$, the gradient hypothesis holds with $K=\kappa\le3$ and $\rho=r$. As in the proof of \cref{ht-quantified-residual}, the precisions $1/v_i(t)$ of $B_t$ lie in $[d,s]$, and $\lambda_{\mathrm{gap}}(L_{B_t})\ge d-(\kappa+\kappa^{-1})/N\ge1/2-(10/3)/N\ge1/4$. Thus $\mu_t=\pi_{B_t}$ satisfies the Poincaré inequality with $\mathcal C=4$. By \eqref{ht-direct-defect-TV}, we obtain
\[
\|\nu_NP^A_t-\mu_t\|_{\TV}\le8C_4^2\epsilon^2\sqrt{\frac{4\cdot3}{3/8}}\,e^{-rt}=8\sqrt{32}\,C_4^2\epsilon^2e^{-rt},
\]
which completes the proof.
\end{proof}

\section{A Poisson equation for Bingham laws}\label{sec:comp-poisson}

Near the critical temperature, $Nd^2$ may tend to zero, and the defect bound of \cref{ht-quantified-residual} is too weak. In \cref{sec:hot-meso}, the comparison is instead made with part (c) of \cref{pc-centered-defect-transfer}, through the Poisson equation of \cref{cor:comp-poisson-flux}. This section bounds the energy of the solution of this Poisson equation for a single Bingham law. The proof constructs an explicit approximate solution, a rational function of the quadratic form $F_v(x)=N^{-1}\sum_iv_ix_i^2$ multiplied by $Q_C$, and handles the remainder with the spectral gap.

Throughout this section, $v$ is a positive sequence with $\sum_iv_i=N$, and $\mu=\mu_v$. We let $B=-\diag(v_i^{-1})$, so that $\mu=\pi_B$ and the Lagrange multiplier of $B$ is zero. Any other matrix $yI-\diag(v_i^{-1})$ defines the same generator $L_B$. Let $S_k=\sum_iv_i^k$ for $k=2,3,4$ and $V=\diag(v_i)$, and set
\[
F_v(x)=\frac{x^\T Vx}N=\frac1N\sum_iv_ix_i^2,\qquad F_0=\frac{S_2}N,\qquad f(y)=-\frac12+\frac{F_0}{2y}\quad(y>0).
\]
Note that $F_0$ is the value of $F_v$ at $x_i^2=v_i$. Let $C=\diag(C_i)$ be a real diagonal matrix with $\sum_iC_iv_i=0$. We define
\[
Q_B=N-\sum_i\frac{x_i^2}{v_i},\qquad Q_C=x^\T Cx,\qquad R=-\frac{Q_BQ_C-\mu(Q_BQ_C)}N,\qquad \psi_0=f(F_v)\,Q_C,
\]
and
\[
I_C=\sum_i(C_iv_i)^2,\qquad J_C=\sum_iC_i^2,\qquad K_C=\sum_iC_i^2v_i .
\]
When $v=v(u)$ and $C=C_u$ for some $u\ge0$, the condition $\sum_iC_iv_i=0$ holds by \eqref{eq:comp-v-ode}, the forms $Q_B$ and $Q_C$ coincide on $S_N$ with those of \eqref{ht-defect-centered-forms} by \eqref{eq:comp-centered-forms}, and $R=R_u$ is the forward-equation defect of the Bingham comparison law at time $u$.

\begin{definition}[Variance conditions at scale $\delta$]\label{def:comp-variance-conditions}
Let $0<c_0<1\le C_0$ and $0<\delta\le1$, and set $M=N\delta^3$. We say that $v$ satisfies the variance conditions at scale $\delta$ with constants $(c_0,C_0)$ if
\begin{equation}\label{rp-covariance-hypotheses}
\begin{gathered}
c_0\le v_i\le C_0\delta^{-2}\quad(1\le i\le N),\qquad c_0N\delta^{-1}\le S_2\le C_0N\delta^{-1},\\
S_3\le C_0N\delta^{-3},\qquad S_4\le C_0N\delta^{-5},
\end{gathered}
\end{equation}
and if there exists a set $\mathcal S$ of indices such that
\begin{equation}\label{eq:comp-soft-set}
|\mathcal S|\ge c_0M,\qquad v_i\ge c_0\delta^{-2}\quad(i\in\mathcal S),\qquad \sum_{i\notin\mathcal S}v_i^2\ge c_0S_2 .
\end{equation}
\end{definition}

The set $\mathcal S$ consists of at least $c_0M$ coordinates whose variances are comparable to the largest one. Equivalently, their precisions $v_i^{-1}$ are comparable to the smallest precision. The last condition in \eqref{eq:comp-soft-set} says that the remaining coordinates carry a fixed fraction of $S_2$. For $M\ge M_0$, where $M_0$ is the constant of \cref{rp-general-flux} below, these conditions imply that $\lambda_{\mathrm{gap}}(L_B)\ge\delta^2/(2C_0)$, as proved in Step~6 of its proof. They also imply that $\mu\{F_v<F_0/2\}\le K/M$ for a constant $K$ depending only on $c_0$ and $C_0$, by \eqref{rp-radius-concentration} with $q=2$ and Markov's inequality applied to $(F_v-F_0)^2$.

\begin{theorem}[Energy of the solution of the Poisson equation]\label{rp-general-flux}
Let $0<c_0<1\le C_0$. There exist constants $M_0$ and $C_*$, depending only on $c_0$ and $C_0$, such that the following holds. Let $0<\delta\le1$ and let $v$ satisfy the variance conditions at scale $\delta$ with constants $(c_0,C_0)$, with $M=N\delta^3\ge M_0$. Let $C=\diag(C_i)$ be real with $\sum_iC_iv_i=0$. Then the solution $\psi$ of $-L_B\psi=R$ with $\mu(\psi)=0$ satisfies
\begin{equation}\label{rp-unaligned-energy}
\mu\Gamma(\psi)\le\frac{C_*}M\Bigl(K_C+\frac{J_C}{\delta^2}+\delta^2I_C\Bigr).
\end{equation}
Moreover, the function $\psi_0=f(F_v)Q_C$ satisfies
\begin{equation}\label{rp-unaligned-corrector}
\|\psi_0\|_{L^2(\mu)}\le C_*\sqrt{\frac{I_C}M},\qquad \mu\Gamma(\psi_0)\le\frac{C_*}M\bigl(K_C+\delta^2I_C\bigr).
\end{equation}
\end{theorem}

Recall that the solution $\psi$ exists by \cref{lem:comp-poisson}, because $\mu(R)=0$. The bound \eqref{rp-unaligned-energy} involves only the three sums $I_C$, $J_C$ and $K_C$. The theorem assumes no relation between $C$ and $v$ other than $\sum_iC_iv_i=0$, and no lower bound on $N\delta^4$. The lower bounds on $M$ used in the proof are collected in \cref{tab:comp-M0}.

\begin{table}[ht]
\centering
\caption{Lower bounds on $M=N\delta^3$ used in the proof of \cref{rp-general-flux}. Here $\eta_0$ is the threshold of \cref{gp-quadratic-lp} and $\eta(c_0)$ is the threshold of \cref{gp-growing-head} for complements carrying a fraction at least $c_0$ of $S_2$. The number $M_0$ is the smallest $M$ satisfying all of them, and depends only on $c_0$ and $C_0$.}\label{tab:comp-M0}
\begin{tabular}{@{}lll@{}}
\toprule
& Condition & Use\\
\midrule
1 & $M\ge1$ and $C_0^2\le2c_0\eta_0^2M$ & $\eta_v\le\eta_0$ (Step 1)\\
2 & $C_0^2\le2c_0\eta(c_0)^2M$ & bounded density of $(g_i)_{i\in\mathcal S}$ (Step 2)\\
3 & $c_0M\ge96$ & inverse moments of order $q\le24$ (Step 2)\\
4 & $c_0M\ge64(C_0/c_0)^2+2$ and $M\ge8C_0$ & $\lambda_{\mathrm{gap}}(L_B)\ge\delta^2/(2C_0)$ (Step 6)\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
The proof has six steps. Steps 1 and 2 collect moment bounds under $\mu$ for quadratic forms and for the inverse of $F_v$. Step 3 computes $L_B\psi_0$ exactly: $\psi_0$ solves the Poisson equation up to a remainder $\widetilde E$ with mean zero. Steps 4 and 5 bound the $L^2(\mu)$ norm of $\widetilde E$ and the energy of $\psi_0$. Step 6 solves the Poisson equation with right side $\widetilde E$, using the spectral gap of $-L_B$, whose lower bound $\delta^2/(2C_0)$ is proved in Step~6 using \cref{ht-many-soft-sharp-gaps}.

Here, and for the rest of this proof, we write $X\lesssim Y$ if $X\le KY$ for a constant $K$ depending only on $c_0$ and $C_0$ and, where an exponent $q$ appears, on $q$. All exponents below are at most $24$. The number $M_0$ is chosen so that the conditions in \cref{tab:comp-M0} hold whenever $M\ge M_0$. All norms are in $L^q(\mu)$.

\paragraph{Step 1: moments of quadratic forms.}
By \eqref{rp-covariance-hypotheses},
\[
\eta_v=\frac{\max_iv_i}{(2S_2)^{1/2}}\le\frac{C_0\delta^{-2}}{(2c_0N\delta^{-1})^{1/2}}=\frac{C_0}{(2c_0M)^{1/2}} .
\]
The first condition in \cref{tab:comp-M0} gives $\eta_v\le\eta_0$, the threshold of \cref{gp-quadratic-lp}. Writing $\sum_ia_i(x_i^2-v_i)=\sum_i(a_iv_i)(x_i^2/v_i-1)$ and using \cref{gp-quadratic-lp}, we find that for every real sequence $(a_i)$ and $q\ge1$,
\begin{equation}\label{rp-same-pin-moments}
\Bigl\|\sum_ia_i\bigl(x_i^2-v_i\bigr)\Bigr\|_q\lesssim\Bigl(\sum_ia_i^2v_i^2\Bigr)^{1/2}.
\end{equation}
If all $a_i\ge0$, then $(\sum_ia_i^2v_i^2)^{1/2}\le\sum_ia_iv_i$, and adding the constant $\sum_ia_iv_i$ we find $\|\sum_ia_ix_i^2\|_q\lesssim\sum_ia_iv_i$. We use these bounds for the following forms. Because $\sum_iC_iv_i=0$, we have $Q_C=\sum_iC_i(x_i^2-v_i)$. We also set $\widetilde Q_C=\sum_iC_i(x_i^2/v_i-1)$. By \eqref{rp-same-pin-moments}, we have
\begin{equation}\label{eq:comp-rp-moments}
\|Q_C\|_q\lesssim\sqrt{I_C},\qquad \|\widetilde Q_C\|_q\lesssim\sqrt{J_C},\qquad \|x^\T V^2x\|_q\lesssim S_3,\qquad \|x^\T C^2x\|_q\lesssim K_C .
\end{equation}
Next, $x^\T VCx=\sum_iv_i^2C_i+\sum_iv_iC_i(x_i^2-v_i)$. We have $|\sum_iv_i^2C_i|\le S_2^{1/2}I_C^{1/2}$ by the Cauchy--Schwarz inequality, and by \eqref{rp-same-pin-moments}, the $L^q$ norm of the second sum is at most a constant times $(\sum_iv_i^4C_i^2)^{1/2}\le(\max_iv_i)I_C^{1/2}$. Recalling that $(N\delta^{-1})^{1/2}=\delta^{-2}M^{1/2}$ and $M\ge1$, we obtain
\begin{equation}\label{eq:comp-rp-VC}
\|x^\T VCx\|_q\lesssim\bigl((N\delta^{-1})^{1/2}+\delta^{-2}\bigr)\sqrt{I_C}\lesssim\delta^{-2}\sqrt{MI_C} .
\end{equation}
Finally, $F_v-F_0=N^{-1}\sum_iv_i(x_i^2-v_i)$, and \eqref{rp-same-pin-moments} and \eqref{rp-covariance-hypotheses} yield
\begin{equation}\label{rp-radius-concentration}
\|F_v-F_0\|_q\lesssim\frac{\sqrt{S_4}}N\lesssim\frac{\delta^{-5/2}}{\sqrt N}=\frac{\delta^{-1}}{\sqrt M}\lesssim\frac{F_0}{\sqrt M},
\end{equation}
where in the last step we used $F_0=S_2/N\ge c_0\delta^{-1}$.

\paragraph{Step 2: inverse moments of $F_v$.}
Let $\mathcal S$ be as in \eqref{eq:comp-soft-set}, let $k=|\mathcal S|$, and write $g_i=x_i/\sqrt{v_i}$. On $S_N$, we have
\[
F_v=\frac1N\sum_iv_i^2g_i^2\ge\frac{c_0^2}{N\delta^4}\sum_{i\in\mathcal S}g_i^2,\qquad\text{so}\qquad \frac{F_0}{F_v}\le\frac{C_0}{c_0^2}\,\frac M{\sum_{i\in\mathcal S}g_i^2},
\]
where we used $F_0\le C_0\delta^{-1}$. The coordinates outside $\mathcal S$ carry at least a fraction $c_0$ of $S_2$, which means that the fraction carried by $\mathcal S$ is at most $1-c_0$. By the second part of \cref{gp-growing-head}, applied with $\varepsilon=c_0$, there exist $\eta(c_0)>0$ and $K(c_0)=C_{c_0}<\infty$ such that, if $\eta_v\le\eta(c_0)$, the law of $(g_i)_{i\in\mathcal S}$ under $\mu$ has a density bounded by $K(c_0)$ with respect to the standard Gaussian measure on $\R^{\mathcal S}$. We have $\eta_v\le\eta(c_0)$ by the second condition in \cref{tab:comp-M0}. Let $q\ge1$ be an integer such that $k\ge4q$. Recall that a chi-square variable $X$ with $k$ degrees of freedom has $\E X^{-q}=2^{-q}\Gamma(k/2-q)/\Gamma(k/2)$. Also $\Gamma(k/2)/\Gamma(k/2-q)=\prod_{j=1}^q(k/2-j)\ge(k/4)^q$. Then
\[
\mu\Bigl[\Bigl(\sum_{i\in\mathcal S}g_i^2\Bigr)^{-q}\Bigr]\le K(c_0)\,2^{-q}\Bigl(\frac4k\Bigr)^q=K(c_0)\Bigl(\frac2k\Bigr)^q .
\]
For real $1\le q\le24$, we apply this estimate with the integer $m=\lceil q\rceil\le24$ and use $\|Y\|_q\le\|Y\|_m$ for nonnegative $Y$ under a probability measure. Using $k\ge c_0M$ and the third condition in \cref{tab:comp-M0}, which gives $k\ge96$, we conclude that for every $1\le q\le24$
\begin{equation}\label{rp-inverse-radius}
\Bigl\|\frac{F_0}{F_v}\Bigr\|_q\lesssim1,\qquad \bigl\|f(F_v)\bigr\|_q\lesssim\frac1{\sqrt M}\quad(q\le12).
\end{equation}
For the second bound, we wrote $f(F_v)=-(F_v-F_0)/(2F_v)$ as $-1/2$ times the product of $(F_v-F_0)/F_0$ and $F_0/F_v$, and used Hölder's inequality, \eqref{rp-radius-concentration} and the first bound.

\paragraph{Step 3: an explicit approximate solution.}
We first compute the action of $L_B$ on the coordinates. By \eqref{eq:comp-sphere-calculus} with $D=\diag\bigl((\ind_{\{j=i\}})_{j=1}^N\bigr)$ and $D'=B$, we have $\Delta_{S_N} x_i^2=2-2x_i^2$ and $\Gamma(\Phi_B,x_i^2)=2(-x_i^2/v_i-u_Bx_i^2/N)$, where $u_B=x^\T Bx=Q_B-N$ on $S_N$. Inserting these into $L_Bx_i^2=\Delta_{S_N}x_i^2+\Gamma(\Phi_B,x_i^2)$, we find
\[
L_Bx_i^2=2-2x_i^2-\frac{2x_i^2}{v_i}-\frac{2(Q_B-N)x_i^2}N=2-\frac{2x_i^2}{v_i}-\frac{2Q_Bx_i^2}N .
\]
We multiply by $v_i/N$ or by $C_i$ and sum over $i$. Using $\sum_iv_i=\sum_ix_i^2=N$, we have
\begin{equation}\label{rp-generator-identities}
L_BF_v=-\frac{2Q_BF_v}N,\qquad L_BQ_C=-2\widetilde Q_C-\frac{2Q_BQ_C}N .
\end{equation}
Note that $F_v\ge\min_iv_i>0$ on $S_N$, which makes $\psi_0$ smooth. By the diffusion property of $L_B$,
\[
L_B\psi_0=f(F_v)L_BQ_C+Q_C\bigl(f'(F_v)L_BF_v+f''(F_v)\Gamma(F_v)\bigr)+2f'(F_v)\Gamma(F_v,Q_C).
\]
We have $f'(y)=-F_0/(2y^2)$ and $f''(y)=F_0/y^3$. Then $f'(F_v)L_BF_v=F_0Q_B/(NF_v)$, $f''(F_v)\Gamma(F_v)=(F_0/F_v)\Gamma(\log F_v)$ and $2f'(F_v)\Gamma(F_v,Q_C)=-(F_0/F_v)\Gamma(\log F_v,Q_C)$. Inserting these and \eqref{rp-generator-identities}, the two terms proportional to $Q_BQ_C/N$ have the total coefficient $F_0/F_v-2f(F_v)=1$, and we obtain
\begin{equation}\label{rp-rational-identity}
\begin{gathered}
-L_B\psi_0=-\frac{Q_BQ_C}N+E,\\
E=2f(F_v)\widetilde Q_C-\frac{F_0}{F_v}\,Q_C\,\Gamma(\log F_v)+\frac{F_0}{F_v}\,\Gamma(\log F_v,Q_C).
\end{gathered}
\end{equation}
The function $f$ is chosen so that $F_0/y-2f(y)=1$, which produces this cancellation, while $f(F_v)$ is small because $F_v$ concentrates around $F_0$. As the measure $\mu$ is stationary for $L_B$, we have $\mu(L_B\psi_0)=0$ and $\mu(Q_BQ_C)/N=\mu(E)$. Writing $\widetilde E=E-\mu(E)$, we conclude that
\begin{equation}\label{rp-centered-identity}
-L_B\psi_0=R+\widetilde E .
\end{equation}

\paragraph{Step 4: the remainder.}
A direct computation from $\nabla_{S_N} F_v=(2/N)P_xVx$ and $\nabla_{S_N} Q_C=2P_xCx$ shows that
\begin{equation}\label{rp-gradient-formulas}
\Gamma(\log F_v)=\frac{4x^\T V^2x}{N^2F_v^2}-\frac4N\le\frac{4x^\T V^2x}{N^2F_v^2},\qquad
\Gamma(\log F_v,Q_C)=\frac{4x^\T VCx}{NF_v}-\frac{4Q_C}N,
\end{equation}
and $\Gamma(Q_C)\le4x^\T C^2x$. By \eqref{rp-gradient-formulas}, Hölder's inequality, \eqref{eq:comp-rp-moments}, \eqref{rp-inverse-radius} and \eqref{rp-covariance-hypotheses}, for $q\le6$,
\[
\|\Gamma(\log F_v)\|_q\le\frac4{N^2F_0^2}\|x^\T V^2x\|_{2q}\Bigl\|\frac{F_0}{F_v}\Bigr\|_{4q}^2\lesssim\frac{S_3}{S_2^2}\lesssim\frac{\delta^{-1}}N=\frac{\delta^2}M .
\]
Similarly, by \eqref{eq:comp-rp-VC} and $F_0\ge c_0\delta^{-1}$, for $q\le4$,
\[
\|\Gamma(\log F_v,Q_C)\|_q\le\frac4{NF_0}\|x^\T VCx\|_{2q}\Bigl\|\frac{F_0}{F_v}\Bigr\|_{2q}+\frac4N\|Q_C\|_q\lesssim\frac{\sqrt{MI_C}}{N\delta}+\frac{\sqrt{I_C}}N\lesssim\delta^2\sqrt{\frac{I_C}M},
\]
where in the last step we used $(N\delta)^{-1}\sqrt M=\delta^2/\sqrt M$ and $N^{-1}=\delta^3/M\le\delta^2/\sqrt M$. We now bound the three terms of $E$ in $L^2(\mu)$ with Hölder's inequality:
\[
\begin{aligned}
\bigl\|2f(F_v)\widetilde Q_C\bigr\|_2&\le2\|f(F_v)\|_4\|\widetilde Q_C\|_4\lesssim\sqrt{\frac{J_C}M},\\
\Bigl\|\frac{F_0}{F_v}Q_C\Gamma(\log F_v)\Bigr\|_2&\le\Bigl\|\frac{F_0}{F_v}\Bigr\|_6\|Q_C\|_6\|\Gamma(\log F_v)\|_6\lesssim\frac{\delta^2\sqrt{I_C}}M,\\
\Bigl\|\frac{F_0}{F_v}\Gamma(\log F_v,Q_C)\Bigr\|_2&\le\Bigl\|\frac{F_0}{F_v}\Bigr\|_4\|\Gamma(\log F_v,Q_C)\|_4\lesssim\delta^2\sqrt{\frac{I_C}M} .
\end{aligned}
\]
As $M\ge1$ and centering does not increase the $L^2(\mu)$ norm, we arrive at
\begin{equation}\label{rp-unaligned-residue}
\|\widetilde E\|_2^2\le\|E\|_2^2\lesssim\frac{J_C+\delta^4I_C}M .
\end{equation}

\paragraph{Step 5: the approximate solution.}
By the chain rule,
\[
\nabla_{S_N}\psi_0=f(F_v)\nabla_{S_N} Q_C-\frac{F_0}{2F_v}\,Q_C\nabla_{S_N}\log F_v,
\]
and therefore
\[
\Gamma(\psi_0)\le2f(F_v)^2\Gamma(Q_C)+\frac12\Bigl(\frac{F_0}{F_v}\Bigr)^2Q_C^2\,\Gamma(\log F_v).
\]
By Hölder's inequality, \eqref{eq:comp-rp-moments}, \eqref{rp-inverse-radius} and the bound on $\Gamma(\log F_v)$ from Step 4,
\begin{gather*}
\mu\bigl[f(F_v)^2\Gamma(Q_C)\bigr]\le4\|f(F_v)\|_4^2\|x^\T C^2x\|_2\lesssim\frac{K_C}M,\\
\mu\Bigl[\Bigl(\frac{F_0}{F_v}\Bigr)^2Q_C^2\Gamma(\log F_v)\Bigr]\le\Bigl\|\frac{F_0}{F_v}\Bigr\|_6^2\|Q_C\|_6^2\|\Gamma(\log F_v)\|_3\lesssim\frac{\delta^2I_C}M .
\end{gather*}
This proves the second bound in \eqref{rp-unaligned-corrector}. The first follows from $\|\psi_0\|_2\le\|f(F_v)\|_4\|Q_C\|_4\lesssim\sqrt{I_C/M}$.

\paragraph{Step 6: the spectral gap and the solution.}
The precisions of $B$ are the numbers $v_i^{-1}$. By \eqref{rp-covariance-hypotheses}, the smallest one satisfies $d_B=1/\max_iv_i\ge\delta^2/C_0$, and for $i\in\mathcal S$ we have $v_i^{-1}\le\delta^2/c_0\le Ld_B$ with $L=C_0/c_0\ge1$. Thus at least $k$ of the precisions are at most $Ld_B$, and so are the $k$ smallest ones. By the fourth condition in \cref{tab:comp-M0}, $k-2\ge64L^2$. Then the lower bound of \cref{ht-many-soft-sharp-gaps}, applied to $B$, implies that
\[
\lambda_{\mathrm{gap}}(L_B)\ge d_B-\frac2N-\frac{8L^2d_B}{k-2}\ge d_B-\frac{d_B}4-\frac{d_B}8\ge\frac{d_B}2\ge\frac{\delta^2}{2C_0} .
\]
In the second inequality, we used $8L^2/(k-2)\le1/8$, and $2/N=2\delta^3/M\le\delta^2/(4C_0)\le d_B/4$, which holds because $M\ge8C_0$ and $\delta\le1$. As $\mu(\widetilde E)=0$, by \cref{lem:comp-poisson} there exists a smooth $\chi$ with $\mu(\chi)=0$ and $-L_B\chi=-\widetilde E$, and by \eqref{rp-unaligned-residue},
\[
\mu\Gamma(\chi)\le\lambda_{\mathrm{gap}}(L_B)^{-1}\|\widetilde E\|_2^2\lesssim\frac{J_C/\delta^2+\delta^2I_C}M .
\]
The function $\psi_0-\mu(\psi_0)+\chi$ is smooth and has mean zero, and by \eqref{rp-centered-identity}, $-L_B(\psi_0-\mu(\psi_0)+\chi)=R+\widetilde E-\widetilde E=R$. By the uniqueness in \cref{lem:comp-poisson}, it equals $\psi$. Finally, $\Gamma(\psi)\le2\Gamma(\psi_0)+2\Gamma(\chi)$, and \eqref{rp-unaligned-energy} follows from Step 5 and the last display. This completes the proof.
\end{proof}

In \cref{sec:hot-meso}, \cref{rp-general-flux} is applied at each time $u$ to $v=v(u)$ and $C=C_u$, with a scale $\delta=\delta(u)$ depending on $u$. Then $\psi$ is the function $\psi_u$ of \cref{cor:comp-poisson-flux}, and \eqref{rp-unaligned-energy} provides the function $\mathcal J$ in part (c) of \cref{pc-centered-defect-transfer}.

%% file: sections/10-process.tex
\chapter{The unnormalized process and its moments}\label{sec:process}

This section introduces the stochastic representation of the Langevin dynamics on which our moment bounds rest, and proves those bounds.
For real numbers $\rho_1,\dots,\rho_N$, the unnormalized process is the solution $Y$ in $\R^N$ of the stochastic differential equation $dY_i=-2\rho_iY_i\,dt+\sqrt{2/N}\,|Y|\,dB_i$.
We show in \cref{lem:proc-normalization} that it never vanishes and that its direction $\sqrt N\,Y/|Y|$ is the diffusion on $S_N$ with potential $\sum_i\rho_ix_i^2$, with the same time parameter and with noise coefficient $\sqrt2$.
If $Y(0)$ is a standard Gaussian vector, this diffusion starts from $\nu_N$.
The coordinates of $Y$ have linear drifts, and when $\E|Y(0)|^2<\infty$, the expectations of the squares $Y_i^2$ solve the linear equation with matrix $-4\diag(\rho)+(2/N)\ind\ind^\T$ studied in \cref{sec:heat}.
The only nonlinear feature is the random noise amplitude $|Y|$, and the estimates of this section bound the squared norm $|Y_t|^2$ from above and from below by solutions of the linear equation.

\Cref{sec:proc-normalization} proves the representation (\cref{lem:proc-normalization}), together with a representation $Y=\Phi X_0$, where $\Phi$ is a matrix-valued process independent of the initial point $X_0$.
\Cref{sec:proc-martingales} proves a criterion for positive martingales (\cref{pr-positive-martingale}): a uniform bound on conditional relative variances implies bounds on conditional moments of the maximum and of the inverse of the minimum, and on exponential moments of the quadratic variation of the logarithm.
In \cref{sec:proc-backward}, we bound conditional moments of $h(u)^\T Z_t$, where $Z_i=Y_i^2$ and $h$ is the solution of the linear equation started from $\ind$, by the corresponding solution of the linear equation (\cref{lem:proc-backward-moments}). We also bound moments of single coordinates by moments of the norm (\cref{lem:proc-coordinate-moments}).
\Cref{sec:proc-critical} applies these results in the critical window (\cref{cl2-horizon-second,cl2-direct-second,cd-adjoint-variance,cd-lift-moments}).
\Cref{sec:proc-hot,sec:proc-initial,sec:proc-maximal} treat precision sequences whose smallest element $d$ is small but satisfies $Nd^{3/2}\gg1$, which is the situation at temperatures above and near the critical temperature, on time intervals of length of order $d^{-1}\log(Nd^{3/2})$.
In \cref{sec:proc-hot}, we prove conditional moment bounds (\cref{iw-whole-horizon-positive}), inverse moment bounds (\cref{iw-w-inverse,iw-backward-inverse}), and an exponential moment bound for the time integral of $\Gamma(\log\varphi)$ along the path, where $\varphi$ is the quadratic form defined in \eqref{eq:proc-F} (\cref{iw-chemical-occupation}).
\Cref{sec:proc-initial} compares the initial state with all future solutions of the linear equation at once when the initial law is a Bingham comparison law (\cref{iw-early-pin-simultaneous-centers}).
\Cref{sec:proc-maximal} upgrades the fixed-time inverse moments of $|Y_t|^2$ to a bound for the supremum over the whole time interval (\cref{hmr-main}).
Finally, \cref{sec:proc-fk} proves a Feynman--Kac bound for a weighted gradient of the semigroup (\cref{hfk-pointwise-fk}).

We use the model and its stochastic differential equation from \cref{sec:model}, the conditioned Gaussian laws of \cref{sec:conditioning} (\cref{prop:cond-bingham,gp-growing-head}), the estimates for the linear equation from \cref{sec:heat} (\cref{cd-heat-profiles,iw-all-time-heat,hmr-heat-derivatives}), and the weighted Bochner identity \eqref{sgl-canonical-weighted-identity} from \cref{sec:inequalities}.
The representation is used in \cref{sec:cold-fixed,sec:cold-meso,sec:crit-process,sec:crit-profile}.
The estimates of \cref{sec:proc-critical} are used in \cref{sec:crit-process,sec:crit-profile}.
The estimates of \cref{sec:proc-hot,sec:proc-initial,sec:proc-maximal,sec:proc-fk} are used in \cref{sec:hot-meso}, and through it in \cref{sec:outer-hot}.

All statements in this section are deterministic in the disorder: the numbers $\rho_i$ and the precisions $p_i$ below are fixed, and probabilities and expectations refer only to the initial state and the Brownian motion.
We work on a filtered probability space $(\Omega,\mathcal F,(\mathcal F_t)_{t\ge0},\PP)$ satisfying the usual conditions and carrying an $(\mathcal F_t)$-Brownian motion $B=(B_1,\dots,B_N)$.
Stopping times are taken with respect to $(\mathcal F_t)$.
For a random variable $\xi$ and $r>0$, we write $\|\xi\|_r=(\E|\xi|^r)^{1/r}$; for $r\ge1$, this is the usual $L^r$ norm.
Since $B$ is an $(\mathcal F_t)$-Brownian motion, it is independent of $\mathcal F_0$; in particular, every $\mathcal F_0$-measurable initial value below is independent of $B$.
The estimates below are moment bounds for the process itself, obtained from It\^o's formula and martingale inequalities.
None of them uses a Gaussian approximation for the law of $Y_t$ or for the conditional law of a coordinate given the past.

\section{The unnormalized process}\label{sec:proc-normalization}

For $\rho=(\rho_1,\dots,\rho_N)\in\R^N$, we call the numbers $\rho_i$ the quadratic potential coefficients; they are the coefficients of the potential $\sum_i\rho_ix_i^2$.
We write $D_\rho=\diag(\rho_1,\dots,\rho_N)$ and
\begin{equation}\label{eq:proc-generator}
L_\rho=\Delta_{S_N}-\nabla_{S_N}\Big(\sum_{i=1}^N\rho_ix_i^2\Big)\cdot\nabla_{S_N}.
\end{equation}
In the notation of \eqref{eq:model-general}, we have $L_\rho=L_A$ with $A=-2D_\rho$, and by \eqref{eq:model-shift}, $L_{\rho+\tau\ind}=L_\rho$ for every $\tau\in\R$.

\begin{definition}[The unnormalized process]\label{def:proc-unnormalized}
Let $\rho\in\R^N$, and let $Y(0)$ be an $\mathcal F_0$-measurable random vector in $\R^N$ with $Y(0)\ne0$ almost surely.
The unnormalized process with quadratic potential coefficients $\rho$ and initial value $Y(0)$ is the solution of
\begin{equation}\label{eq:proc-sde}
dY_i(t)=-2\rho_iY_i(t)\,dt+\sqrt{2/N}\,|Y(t)|\,dB_i(t),\qquad 1\le i\le N,\quad t\ge0.
\end{equation}
We write
\begin{equation}\label{eq:proc-notation}
Z_i(t)=Y_i(t)^2,\qquad \mathcal A_t=|Y(t)|^2=\sum_{i=1}^NZ_i(t),\qquad X(t)=\frac{\sqrt N\,Y(t)}{|Y(t)|},
\end{equation}
and we call $\mathcal A_t$ the squared norm.
\end{definition}

We use the letter $\mathcal A$ for the squared norm to distinguish it from the matrix $A$ of \eqref{eq:model-general}.
When convenient, we also write $Y_t$, $Z_t$, and $X_t$ for $Y(t)$, $Z(t)$, and $X(t)$.

\begin{lemma}[The unnormalized process]\label{lem:proc-normalization}\label{cd-lift}\label{cq-ce-source-valid-unshifted-matrix-lift}
Let $N\ge2$ and $\rho\in\R^N$.
\begin{enumerate}
\item For every $\mathcal F_0$-measurable $Y(0)$ with $Y(0)\ne0$ almost surely, the equation \eqref{eq:proc-sde} has a pathwise unique strong solution.
Conditionally on $Y(0)=y$, the process $Y$ has the law of the solution started at $y$.
Almost surely, $Y(t)\ne0$ for all $t\ge0$, and
\begin{equation}\label{eq:proc-log-norm}
d\log\mathcal A_t=\Big(2-4\bar\rho_t-\frac4N\Big)\,dt+\sqrt{8/N}\,d\hat B_t,\qquad \bar\rho_t=\frac{1}{\mathcal A_t}\sum_{i=1}^N\rho_iZ_i(t),
\end{equation}
where $\hat B$ is a standard one-dimensional Brownian motion.
\item The process $X$ is the diffusion on $S_N$ generated by $L_\rho$, with noise coefficient $\sqrt2$ and initial point $X(0)=\sqrt N\,Y(0)/|Y(0)|$; no change of time is involved.
If $Y(0)$ is independent of $B$ and $X(0)$ has law $\mu$, then $X$ is this diffusion with initial law $\mu$.
In particular, if $Y(0)$ is independent of $B$ and is either a standard Gaussian vector or a random vector with law $\nu_N$, then $X$ is the diffusion generated by $L_\rho$ with initial law $\nu_N$.
\item Let $\lambda>0$ be an $\mathcal F_0$-measurable random variable.
Then $\lambda Y$ is the unnormalized process with coefficients $\rho$ and initial value $\lambda Y(0)$, driven by the same $B$.
For $\tau\in\R$, the process $(e^{-2\tau t}Y(t))_{t\ge0}$ is the unnormalized process with coefficients $\rho+\tau\ind$ and initial value $Y(0)$, driven by the same $B$.
In both cases $X$ is unchanged.
\item The squares satisfy
\begin{equation}\label{eq:proc-squares}
\begin{gathered}
dZ_i=\Big(-4\rho_iZ_i+\frac2N\,\mathcal A\Big)\,dt+dM_i,\qquad
dM_i=2\sqrt{2/N}\,Y_i\,|Y|\,dB_i,\\
d[M_i,M_j]_t=\delta_{ij}\,\frac8N\,\mathcal A_tZ_i(t)\,dt.
\end{gathered}
\end{equation}
\item Let $\mathcal B=(\mathcal B_{ij})_{i,j=1}^N$ be a matrix of independent standard Brownian motions, let $X_0$ be a random vector independent of $\mathcal B$ with $X_0\ne0$ almost surely, and let $\Phi$ be the solution of the linear matrix equation
\begin{equation}\label{eq:proc-matrix-flow}
d\Phi(t)=-2D_\rho\Phi(t)\,dt+\sqrt{2/N}\,d\mathcal B(t)\,\Phi(t),\qquad \Phi(0)=I.
\end{equation}
Then almost surely, for all $t\ge0$,
\begin{equation}\label{eq:proc-determinant}
\det\Phi(t)=\exp\Big\{-\Big(1+2\sum_{i=1}^N\rho_i\Big)t+\sqrt{2/N}\,\Tr\mathcal B(t)\Big\}>0 .
\end{equation}
The process $\Phi$ is independent of $X_0$.
The process $Y=\Phi X_0$ is the unnormalized process with coefficients $\rho$ and initial value $X_0$, with respect to the filtration generated by $X_0$ and $\mathcal B$ and driven by the Brownian motion $B(t)=\int_0^t d\mathcal B(s)\,Y(s)/|Y(s)|$, which is independent of $X_0$.
In particular, conditionally on $X_0=y$, the process $Y$ has the law of the unnormalized process started at $y$.
\end{enumerate}
\end{lemma}

\begin{proof}
We begin with the first part.
The drift $y\mapsto-2D_\rho y$ is linear, and the diffusion coefficient $y\mapsto\sqrt{2/N}\,|y|\,I$ is globally Lipschitz:
\[
\big\|\sqrt{2/N}\,\big(|y|-|y'|\big)I\big\|_{\mathrm{HS}}=\sqrt2\,\big||y|-|y'|\big|\le\sqrt2\,|y-y'| .
\]
By \cite[Theorem~IX.2.1, p.~375]{RevuzYor1999}, the equation \eqref{eq:proc-sde} has a pathwise unique strong solution for every deterministic initial value. The same Picard construction, localized on $\{|Y(0)|\le m\}$ and followed by $m\to\infty$, applies to every $\mathcal F_0$-measurable initial value.
For the conditional law, we use a stability estimate.
If $Y$ and $Y'$ are two solutions driven by the same $B$, with $\mathcal F_0$-measurable initial values, then $\Delta=Y-Y'$ satisfies $d\Delta=-2D_\rho\Delta\,dt+\sqrt{2/N}\,(|Y|-|Y'|)\,dB$.
Doob's $L^2$ inequality \cite[Theorem~II.1.7]{RevuzYor1999}, the Lipschitz bound above, and Gronwall's lemma, applied after localization and on events in $\mathcal F_0$, give
\begin{equation}\label{eq:proc-stability}
\E\Big[\sup_{s\le t}|\Delta_s|^2\,\Big|\,\mathcal F_0\Big]\le C_t\,|\Delta_0|^2,\qquad t\ge0,
\end{equation}
where $C_t$ depends only on $t$ and $\max_i|\rho_i|$.
For deterministic $y$, let $Y^y$ denote the solution started at $y$; it is adapted to the filtration generated by $B$.
Fix $t>0$ and a bounded continuous function $\Phi$ on $C([0,t],\R^N)$, and let $\psi(y)=\E\Phi(Y^y)$; by \eqref{eq:proc-stability}, $\psi$ is continuous.
For $n\ge1$, let $Y_n(0)$ be a measurable function of $Y(0)$ that takes countably many values $y_{n,k}$ and satisfies $|Y_n(0)-Y(0)|\le1/n$.
Since stochastic integrals commute with multiplication by indicators of events in $\mathcal F_0$, the process $Y^{(n)}=\sum_k\ind_{\{Y_n(0)=y_{n,k}\}}Y^{y_{n,k}}$ solves \eqref{eq:proc-sde} with initial value $Y_n(0)$.
As $Y(0)$ is independent of $B$, we have $\E[\Phi(Y^{(n)})g(Y(0))]=\E[\psi(Y_n(0))g(Y(0))]$ for every bounded measurable $g$.
By \eqref{eq:proc-stability}, $Y^{(n)}\to Y$ uniformly on $[0,t]$ in probability, and $\psi(Y_n(0))\to\psi(Y(0))$.
We conclude that $\E[\Phi(Y)g(Y(0))]=\E[\psi(Y(0))g(Y(0))]$, which is the second assertion of the first part.

Let $\zeta=\inf\{t\ge0:\mathcal A_t=0\}$.
For $t<\zeta$, It\^o's formula and the identity $\sum_id[Y_i]_t=2\mathcal A_t\,dt$ give
\[
d\mathcal A_t=(2-4\bar\rho_t)\,\mathcal A_t\,dt+2\sqrt{2/N}\,|Y_t|\,Y_t\cdot dB_t .
\]
Let $\hat B_t=\int_0^t\ind_{\{s<\zeta\}}|Y_s|^{-1}Y_s\cdot dB_s+\int_0^t\ind_{\{s\ge\zeta\}}\,dB_1(s)$.
Its integrands have unit length. Thus $\hat B$ is a continuous local martingale with $[\hat B]_t=t$, and by L\'evy's characterization \cite[Theorem~IV.3.6]{RevuzYor1999}, it is a standard Brownian motion.
For $t<\zeta$, we obtain \eqref{eq:proc-log-norm} from It\^o's formula for $\log\mathcal A_t$; the term $-4/N$ is $-\frac12\cdot\frac8N$.
Since $|\bar\rho_t|\le\max_i|\rho_i|$, we have
\[
\log\mathcal A_t\ge\log\mathcal A_0-\Big(2+4\max_i|\rho_i|+\frac4N\Big)t-\sqrt{8/N}\,\sup_{s\le t}|\hat B_s|,\qquad t<\zeta .
\]
On the event $\{\zeta<\infty\}$, the left side tends to $-\infty$ as $t\uparrow\zeta$, by continuity of $\mathcal A$, while the right side stays bounded below.
Hence $\zeta=\infty$ almost surely, and \eqref{eq:proc-log-norm} holds for all $t\ge0$.

For the second part, the map $f(y)=\sqrt N\,y/|y|$ is smooth on $\R^N\setminus\{0\}$, where $Y$ stays by the first part.
With $\Pi(x)=I-xx^\T/N$ as in \eqref{eq:model-sde}, its derivatives are
\[
\partial_kf_i(y)=\frac{\sqrt N}{|y|}\,\Pi\big(f(y)\big)_{ik},\qquad
\sum_{k=1}^N\partial_k^2f_i(y)=-\frac{(N-1)\sqrt N\,y_i}{|y|^3}.
\]
The martingale parts of the coordinates of $Y$ have covariations $(2/N)|Y|^2\delta_{kl}\,dt$, so the It\^o correction in $dX_i$ is $\frac12\cdot\frac2N|Y|^2\sum_k\partial_k^2f_i(Y)\,dt=-\frac{N-1}N\,X_i\,dt$.
It\^o's formula gives
\begin{equation}\label{eq:proc-normalized-sde}
dX_t=\sqrt2\,\Pi(X_t)\,dB_t+\Big(\Pi(X_t)(-2D_\rho)X_t-\frac{N-1}N\,X_t\Big)\,dt,
\end{equation}
where we used $\sqrt N\,Y/|Y|=X$ in the drift and $(\sqrt N/|Y|)\cdot\sqrt{2/N}\,|Y|=\sqrt2$ in the noise.
In coordinates, the drift of $X_i$ is $\big(-2\rho_i+\frac2N\sum_j\rho_jX_j^2-\frac{N-1}N\big)X_i$.
Equation \eqref{eq:proc-normalized-sde} is \eqref{eq:model-sde} with $cW_N$ replaced by $A=-2D_\rho$.
As shown in \cref{sec:model-model}, the solutions of this equation started on $S_N$ remain on $S_N$ and form the diffusion generated by $L_A=L_\rho$.
Its coefficients are smooth; the solution is therefore pathwise unique, and its law is determined by the law of its initial point.
If $Y(0)$ is independent of $B$, then so is $X(0)$. This gives the assertion about the initial law $\mu$.
If $Y(0)$ is a standard Gaussian vector, then $X(0)$ has law $\nu_N$ by the first part of \cref{prop:cond-bingham}; if $Y(0)$ has law $\nu_N$, then $X(0)=Y(0)$.

For the third part, since $\lambda$ is $\mathcal F_0$-measurable and $\lambda|Y|=|\lambda Y|$, multiplying \eqref{eq:proc-sde} by $\lambda$ shows that $\lambda Y$ solves \eqref{eq:proc-sde} with the same $B$.
The product rule shows that $\tilde Y(t)=e^{-2\tau t}Y(t)$ satisfies
\[
d\tilde Y_i=-2\tau\tilde Y_i\,dt+e^{-2\tau t}\big(-2\rho_iY_i\,dt+\sqrt{2/N}\,|Y|\,dB_i\big)=-2(\rho_i+\tau)\tilde Y_i\,dt+\sqrt{2/N}\,|\tilde Y|\,dB_i .
\]
In both cases $Y$ is multiplied by a positive scalar process, which leaves $X$ unchanged.
The fourth part follows from $dZ_i=2Y_i\,dY_i+d[Y_i]$ and $d[Y_i,Y_j]_t=\delta_{ij}(2/N)\mathcal A_t\,dt$.

For the last part, the linear equation \eqref{eq:proc-matrix-flow} has a unique strong solution, which is a measurable function of $\mathcal B$ and is independent of $X_0$.
The determinant is a polynomial in the entries of $\Phi$ that is affine in each row of $\Phi$.
The martingale part of $d\Phi_{ij}$ is $\sqrt{2/N}\sum_k\Phi_{kj}\,d\mathcal B_{ik}$, by \eqref{eq:proc-matrix-flow}. In particular, two entries in different rows have zero covariation.
Thus the second-order terms in It\^o's formula for $\det\Phi$ vanish, and we have
\[
\begin{aligned}
d\det\Phi&=\Tr\big(\operatorname{adj}(\Phi)\,d\Phi\big)
=\Tr\Big(\Phi\operatorname{adj}(\Phi)\Big(-2D_\rho\,dt+\sqrt{2/N}\,d\mathcal B\Big)\Big)\\
&=\det\Phi\,\Big(-2\sum_{i}\rho_i\,dt+\sqrt{2/N}\,d\Tr\mathcal B\Big),
\end{aligned}
\]
where $\operatorname{adj}(\Phi)$ is the adjugate matrix, which satisfies $\Phi\operatorname{adj}(\Phi)=\det(\Phi)I$.
The process $\Tr\mathcal B$ is a Brownian motion with variance $N$ per unit time.
The linear equation $dD=D\,dS$, $D_0=1$, with $S_t=-2t\sum_i\rho_i+\sqrt{2/N}\,\Tr\mathcal B(t)$, has the unique solution $D_t=\exp(S_t-[S]_t/2)$, and $[S]_t=2t$.
This proves \eqref{eq:proc-determinant}.
In particular, $\Phi(t)$ is invertible for all $t$, and $Y=\Phi X_0$ never vanishes.
Let $(\mathcal G_t)$ be the usual augmentation of the filtration generated by $X_0$ and $\mathcal B$; by independence, $\mathcal B$ is a $(\mathcal G_t)$-Brownian motion.
The process $B_i(t)=\sum_k\int_0^tY_k(s)|Y(s)|^{-1}\,d\mathcal B_{ik}(s)$ satisfies $d[B_i,B_j]_t=\delta_{ij}\,dt$. L\'evy's characterization implies that $B$ is a $(\mathcal G_t)$-Brownian motion, and it is independent of $\mathcal G_0\ni X_0$.
Multiplying \eqref{eq:proc-matrix-flow} by $X_0$ on the right, we obtain
\[
dY_i=-2\rho_iY_i\,dt+\sqrt{2/N}\sum_kY_k\,d\mathcal B_{ik}=-2\rho_iY_i\,dt+\sqrt{2/N}\,|Y|\,dB_i ,
\]
so $Y$ solves \eqref{eq:proc-sde} with initial value $X_0$ on the filtered space with filtration $(\mathcal G_t)$, and the last assertion follows from the first part.
\end{proof}

\begin{remark}[The two choices of coefficients]\label{rem:proc-choices}
Let $A$ be a real symmetric matrix with Lagrange multiplier $z$ and precisions $p_i=z-\alpha_i$ (\cref{def:model-multiplier}), and work in eigencoordinates of $A$.
On $S_N$ we have $-\frac12\sum_ip_ix_i^2=\frac12x^\T Ax-\frac{zN}2$, so $L_\rho=L_A$ for the half-precisions $\rho_i=r_i=p_i/2$.
The unnormalized process with these coefficients has drift rates $2r_i=p_i$ and solves
\begin{equation}\label{cd-lift-equation}
dY_i=-2r_iY_i\,dt+\sqrt{2/N}\,|Y|\,dB_i=-p_iY_i\,dt+\sqrt{2/N}\,|Y|\,dB_i .
\end{equation}
This choice is used in the critical window and above the critical temperature, and it is the equation \eqref{eq:intro-unnormalized} of the introduction.
For the model at low temperature, we use instead the scaled eigenvalue gaps $\rho_i=a_i=c(\lambda_1-\lambda_i)/2$ of \eqref{eq:model-raw} as coefficients, for which $L_\rho$ is the generator with potential $F=\sum_{i\ge2}a_ix_i^2$; the drift rates are $2a_i$, and the equation reads
\begin{equation}\label{eq:proc-sde-cold}
dY_i=-2a_iY_i\,dt+\sqrt{2\mathcal A_t/N}\,dB_i,\qquad \mathcal A_t=|Y(t)|^2 .
\end{equation}
Since $a_1=0$, the process $Y_1(t)-Y_1(0)$ is a continuous local martingale in this case; if $\E|Y(0)|^2<\infty$, then $Y_1$ is a square-integrable martingale on every bounded time interval, because $e^{-2s}\mathcal A_s$ is a nonnegative local supermartingale by \eqref{eq:proc-squares}, so that $\E\mathcal A_s\le e^{2s}\E\mathcal A_0$.
For $A=cW_N$, we have $r_i=a_i+d_N/2$, where $d_N=z_N-c\lambda_1$.
Using the third part of \cref{lem:proc-normalization}, we see that the two processes with the same initial value and the same Brownian motion are related by $Y^{(r)}(t)=e^{-d_Nt}\,Y^{(a)}(t)$, and that they have the same direction $X$.
\end{remark}

In \cite{CugliandoloDean1995}, Cugliandolo and Dean diagonalized the interaction of this model and, in the limit $N\to\infty$, reduced its dynamics to linear equations for the eigencoordinates and a scalar Volterra equation for the Lagrange multiplier \cite[Section~II, (II.2)--(II.7)]{CugliandoloDean1995}.
The unnormalized process is an exact analogue at finite $N$: its coordinates have linear drifts, and when $\E|Y(0)|^2<\infty$, the expectations of their squares solve the closed linear equation of \cref{sec:heat} (see \eqref{eq:proc-mean-squares} below), while its noise amplitude $|Y|$ is random.

\section{Positive martingales}\label{sec:proc-martingales}\label{pr-sec:positive-martingales}

The following criterion converts a bound on conditional relative variances of a positive martingale into bounds on its maximum, on the inverse of its minimum, and on the quadratic variation of its logarithm.
It is used in \cref{sec:proc-critical,sec:proc-hot} for martingales built from the squares $Z_i$, and its hypothesis is verified separately in each case.

\begin{lemma}[Maximum, minimum, and the quadratic variation of $\log V$]\label{pr-positive-martingale}
Let $T>0$, let $V=(V_t)_{0\le t\le T}$ be a strictly positive continuous square-integrable martingale, and let $\varepsilon\ge0$.
Suppose that for every stopping time $\tau\le T$,
\begin{equation}\label{pr-eq:conditional-relative-variance}
\E\big[(V_T-V_\tau)^2\,\big|\,\mathcal F_\tau\big]\le\varepsilon V_\tau^2 .
\end{equation}
\begin{enumerate}
\item For every $p>0$ with $2^p\cdot4\varepsilon<1$ and every stopping time $\tau\le T$,
\begin{equation}\label{pr-eq:inverse-max}
\E\Big[\sup_{\tau\le s\le T}\Big(\frac{V_\tau}{V_s}\Big)^p\,\Big|\,\mathcal F_\tau\Big]\le\frac{2^p}{1-2^p\cdot4\varepsilon} .
\end{equation}
\item For every $p>0$ with $2^p\varepsilon<1$ and every stopping time $\tau\le T$,
\begin{equation}\label{eq:proc-positive-max}
\E\Big[\sup_{\tau\le s\le T}\Big(\frac{V_s}{V_\tau}\Big)^p\,\Big|\,\mathcal F_\tau\Big]\le\frac{2^p}{1-2^p\varepsilon} .
\end{equation}
\item Suppose in addition that $\varepsilon\le1/32$, and that the quadratic variation of the logarithm of $V$ has the form
\[
Q_t=\int_0^tV_s^{-2}\,d[V]_s=\int_0^tq_s\,ds,\qquad 0\le t\le T,
\]
where $q\ge0$ is progressively measurable and $Q_T\le\bar Q$ for a deterministic constant $\bar Q$.
Then for every stopping time $\tau\le T$,
\begin{equation}\label{pr-eq:conditional-bracket}
\E\big[Q_T-Q_\tau\,\big|\,\mathcal F_\tau\big]\le K,\qquad K=6\sqrt{2\varepsilon},
\end{equation}
and for every $\lambda\ge0$ with $\lambda K<1$,
\begin{equation}\label{pr-eq:occupation}
\E\big[e^{\lambda(Q_T-Q_\tau)}\,\big|\,\mathcal F_\tau\big]\le\frac1{1-\lambda K} .
\end{equation}
\end{enumerate}
The constants in \eqref{pr-eq:inverse-max}--\eqref{pr-eq:occupation} depend only on $p$, $\varepsilon$, and $\lambda$; they do not depend on $T$ or $\bar Q$.
\end{lemma}

The bound $\bar Q$ is used only to show that the stochastic logarithm of $V$ is a square-integrable martingale.
The successive hitting-time argument in Steps~1--3 follows the classical martingale John--Nirenberg proof pattern; see \cite[Chapter~II, Exercise~(3.16), part~5, pp.~75--76]{RevuzYor1999}. We prove the conditional ordered-integral estimate \eqref{pr-eq:occupation} in Step~4 below; its Markov-process antecedent is \cite[Lemma~3, pp.~337--338]{Khasminskii1959}.

\begin{proof}
The proof has four steps: a bound for the probability that $V$ moves by a fixed fraction of its current value, its iteration at successive hitting times, the resulting moment bounds, and the two bounds on $Q$.

\paragraph{Step 1: one step.}
Fix a stopping time $\tau\le T$ and $\theta>0$, and let
\[
\sigma=\inf\{s\ge\tau:|V_s-V_\tau|\ge\theta V_\tau\}\wedge T,\qquad
G_\theta=\Big\{\sup_{\tau\le s\le T}|V_s-V_\tau|\ge\theta V_\tau\Big\}.
\]
By optional sampling, $\E[V_T-V_\tau\mid\mathcal F_\sigma]=V_\sigma-V_\tau$, and by the conditional Jensen inequality, $\E[(V_T-V_\tau)^2\mid\mathcal F_\sigma]\ge(V_\sigma-V_\tau)^2$.
On $G_\theta$, we have $|V_\sigma-V_\tau|=\theta V_\tau$ by continuity of $V$.
Taking conditional expectations given $\mathcal F_\tau$ and using \eqref{pr-eq:conditional-relative-variance}, we obtain
\[
\varepsilon V_\tau^2\ge\E\big[(V_\sigma-V_\tau)^2\mid\mathcal F_\tau\big]\ge\theta^2V_\tau^2\,\PP(G_\theta\mid\mathcal F_\tau),
\]
so $\PP(G_\theta\mid\mathcal F_\tau)\le\varepsilon/\theta^2$.
The events $\{\inf_{\tau\le s\le T}V_s\le V_\tau/2\}$ and $\{\sup_{\tau\le s\le T}V_s\ge2V_\tau\}$ are contained in $G_{1/2}$ and $G_1$, respectively.
We conclude that
\begin{equation}\label{eq:proc-one-step}
\PP\Big(\inf_{\tau\le s\le T}V_s\le\frac{V_\tau}2\,\Big|\,\mathcal F_\tau\Big)\le4\varepsilon,\qquad
\PP\Big(\sup_{\tau\le s\le T}V_s\ge2V_\tau\,\Big|\,\mathcal F_\tau\Big)\le\varepsilon .
\end{equation}

\paragraph{Step 2: iteration.}
Fix $\tau$, and for $j\ge0$ let $\sigma_j=\inf\{s\ge\tau:V_s\le2^{-j}V_\tau\}$, with $\inf\emptyset=\infty$, and $E_j=\{\sigma_j\le T\}$.
Then $\sigma_0=\tau$, $E_j\subset E_{j-1}$, and $E_{j-1}\in\mathcal F_{\sigma_{j-1}\wedge T}$.
On $E_{j-1}$, continuity gives $V_{\sigma_{j-1}}=2^{1-j}V_\tau$, and $V$ stays above $2^{-j}V_\tau$ before $\sigma_{j-1}$, so
\[
E_j=E_{j-1}\cap\Big\{\inf_{\sigma_{j-1}\wedge T\le s\le T}V_s\le\frac{V_{\sigma_{j-1}\wedge T}}2\Big\}.
\]
Applying \eqref{eq:proc-one-step} at the stopping time $\sigma_{j-1}\wedge T$ and conditioning on $\mathcal F_\tau$, we find $\PP(E_j\mid\mathcal F_\tau)\le4\varepsilon\,\PP(E_{j-1}\mid\mathcal F_\tau)$.
By induction,
\[
\PP\Big(\sup_{\tau\le s\le T}\frac{V_\tau}{V_s}\ge2^j\,\Big|\,\mathcal F_\tau\Big)=\PP(E_j\mid\mathcal F_\tau)\le(4\varepsilon)^j,\qquad j\ge0 .
\]
The same argument with the successive first hitting times of the levels $2^jV_\tau$ and the second bound in \eqref{eq:proc-one-step} yields
\[
\PP\Big(\sup_{\tau\le s\le T}\frac{V_s}{V_\tau}\ge2^j\,\Big|\,\mathcal F_\tau\Big)\le\varepsilon^j,\qquad j\ge0 .
\]

\paragraph{Step 3: moments.}
Let $R=\sup_{\tau\le s\le T}V_\tau/V_s$, which is finite and at least one.
Splitting according to the dyadic interval $[2^j,2^{j+1})$ that contains $R$, we have
\[
\E[R^p\mid\mathcal F_\tau]\le\sum_{j\ge0}2^{p(j+1)}\,\PP(R\ge2^j\mid\mathcal F_\tau)\le2^p\sum_{j\ge0}(2^p\cdot4\varepsilon)^j=\frac{2^p}{1-2^p\cdot4\varepsilon},
\]
which is \eqref{pr-eq:inverse-max}.
With the second bound of Step~2 in place of the first, the same computation gives \eqref{eq:proc-positive-max}.

\paragraph{Step 4: the quadratic variation of the logarithm.}
Let $\varepsilon\le1/32$, fix a stopping time $\tau\le T$, and let $R'=V_T/V_\tau$.
The hypothesis \eqref{pr-eq:conditional-relative-variance} states that $\E[(R'-1)^2\mid\mathcal F_\tau]\le\varepsilon$.
By \eqref{pr-eq:inverse-max} with $p=2$, for which $2^2\cdot4\varepsilon\le1/2$, we have $\E[R'^{-2}\mid\mathcal F_\tau]\le8$, and then $\E[(1+R'^{-1})^2\mid\mathcal F_\tau]\le2(1+8)=18$.
For every $r>0$, we have $|\log r|\le|r-1|(1+r^{-1})$: for $r\ge1$ this follows from $\log r\le r-1$, and for $r<1$ from $\log(1/r)\le1/r-1=(1-r)/r$.
Using the conditional Cauchy--Schwarz inequality, we find
\[
\E\big[|\log R'|\,\big|\,\mathcal F_\tau\big]\le\sqrt{\varepsilon}\cdot\sqrt{18}=3\sqrt{2\varepsilon}.
\]
Since $[\mathcal L]_T=Q_T\le\bar Q$, the stochastic logarithm $\mathcal L_t=\int_0^tV_s^{-1}\,dV_s$ is a square-integrable martingale on $[0,T]$, and by It\^o's formula, $\log V_t=\log V_0+\mathcal L_t-\frac12Q_t$.
Taking conditional expectations, we have
\[
\E[Q_T-Q_\tau\mid\mathcal F_\tau]=-2\,\E[\log R'\mid\mathcal F_\tau]\le6\sqrt{2\varepsilon},
\]
which is \eqref{pr-eq:conditional-bracket}.

For \eqref{pr-eq:occupation}, we show by induction that $\E[(Q_T-Q_\tau)^j\mid\mathcal F_\tau]\le j!\,K^j$ for every stopping time $\tau\le T$ and every integer $j\ge1$.
The case $j=1$ is \eqref{pr-eq:conditional-bracket}.
Since $s\mapsto(Q_T-Q_s)^j$ is absolutely continuous with derivative $-jq_s(Q_T-Q_s)^{j-1}$, we have
\[
(Q_T-Q_\tau)^j=j\int_0^T\ind_{\{s>\tau\}}\,q_s\,(Q_T-Q_s)^{j-1}\,ds .
\]
The factor $\ind_{\{s>\tau\}}q_s$ is $\mathcal F_s$-measurable.
By the conditional Tonelli theorem, the tower property, and the induction hypothesis at the deterministic time $s$, we obtain
\[
\begin{aligned}
\E\big[(Q_T-Q_\tau)^j\mid\mathcal F_\tau\big]
&=j\int_0^T\E\Big[\ind_{\{s>\tau\}}q_s\,\E\big[(Q_T-Q_s)^{j-1}\mid\mathcal F_s\big]\,\Big|\,\mathcal F_\tau\Big]\,ds\\
&\le j!\,K^{j-1}\,\E[Q_T-Q_\tau\mid\mathcal F_\tau]\le j!\,K^j .
\end{aligned}
\]
Summing the exponential series by monotone convergence, we find $\E[e^{\lambda(Q_T-Q_\tau)}\mid\mathcal F_\tau]\le\sum_{j\ge0}(\lambda K)^j=(1-\lambda K)^{-1}$.
\end{proof}

\section{Moment bounds with backward semigroup weights}\label{sec:proc-backward}

In this section, $\rho\in[0,\infty)^N$.
We write
\begin{equation}\label{eq:proc-heat}
H_\rho=-4D_\rho+\frac2N\,\ind\ind^\T,\qquad h(t)=e^{tH_\rho}\ind,\qquad \bar h(t)=\frac1N\ind^\T h(t),\qquad m(t)=\max_ih_i(t),
\end{equation}
and, for $y\in[0,\infty)^N$, we set $\mathcal H_y(t)=h(t)^\T y$.
When $\rho_i=p_i/2$ for precisions $p_i$, the matrix $H_\rho=-2\diag(p)+(2/N)\ind\ind^\T$ is the matrix $H$ of \cref{sec:heat}.
The matrix $H_\rho$ is symmetric and its off-diagonal entries are nonnegative.
For $c_\rho=4\max_i\rho_i$, the matrix $H_\rho+c_\rho I$ has nonnegative entries, so $e^{tH_\rho}=e^{-c_\rho t}e^{t(H_\rho+c_\rho I)}$ has nonnegative entries; this is the positivity used in the first part of \cref{lem:heat-algebra}.
By the variation of constants formula for the coordinates of the equation $h'=H_\rho h$, we have
\begin{equation}\label{eq:proc-coordinate-duhamel}
h_i(t)=e^{-4\rho_it}+\frac2N\int_0^te^{-4\rho_i(t-s)}\,N\bar h(s)\,ds\ge e^{-4\rho_it}>0 .
\end{equation}
In particular, $\mathcal H_y(t)>0$ for every nonzero $y\in[0,\infty)^N$.
We have $\ind^\T e^{tH_\rho}y=\mathcal H_y(t)$ by symmetry of $H_\rho$, and the same argument applied to $e^{tH_\rho}y$ yields
\begin{equation}\label{eq:proc-duhamel-y}
(e^{tH_\rho}y)_i=e^{-4\rho_it}y_i+\frac2N\int_0^te^{-4\rho_i(t-s)}\,\mathcal H_y(s)\,ds .
\end{equation}
For the unnormalized process with coefficients $\rho\in[0,\infty)^N$ and $\E|Y(0)|^2<\infty$, taking expectations in \eqref{eq:proc-squares} gives
\begin{equation}\label{eq:proc-mean-squares}
\E Z_t=e^{tH_\rho}\,\E Z_0,\qquad t\ge0 .
\end{equation}
Indeed, for a deterministic initial value, the local martingales $M_i$ in \eqref{eq:proc-squares} are square integrable on bounded intervals by the moment bound \eqref{eq:proc-crude} proved below, so $\E Z_t$ solves the linear equation with matrix $H_\rho$; the general case follows by conditioning on $Y(0)$, using the first part of \cref{lem:proc-normalization}.

The squares of the unnormalized process satisfy the following equations with $\epsilon\equiv0$, by \eqref{eq:proc-squares}.
The estimates below also allow a nonnegative perturbation $\epsilon$ of the drift, which may depend on the past of the process.
We say that a continuous adapted process $Z$ with values in $[0,\infty)^N$ and with $\mathcal A_t=\sum_iZ_i(t)>0$ for all $t$ satisfies \eqref{cl2-direct-lift} with perturbation bound $E_*\ge0$ if
\begin{equation}\label{cl2-direct-lift}
dZ_i=\Big[-4\rho_iZ_i+\big(2+\epsilon_i(t)\big)\frac{\mathcal A}N\Big]\,dt+dM_i,\qquad
d[M_i,M_j]_t=\delta_{ij}\,\frac8N\,\mathcal A_tZ_i(t)\,dt,
\end{equation}
where the $M_i$ are continuous local martingales and the $\epsilon_i$ are progressively measurable with $\epsilon_i\ge0$ and $\sum_i\epsilon_i(t)\le E_*$ for all $t$.

The following lemma bounds moments of $h(u)^\T Z_t$ by the corresponding power of $\mathcal H_{Z(0)}(u+t)$.
When $\epsilon\equiv0$, the process $s\mapsto h(u+t-s)^\T Z_s$, $0\le s\le u+t$, is a local martingale with initial value $\mathcal H_{Z(0)}(u+t)$, which we call a martingale with backward semigroup weights, and the lemma bounds its second and higher moments by powers of its initial value.
The size of the bound is governed by the quantity
\begin{equation}\label{eq:proc-Lambda}
\Lambda(\ell,\Theta)=\sup\bigg\{\int_0^tm(w-s)\,\frac{\mathcal H_y(s)}{\mathcal H_y(w)}\,ds:\ y\in[0,\infty)^N\setminus\{0\},\ 0\le t\le\ell,\ t\le w\le\Theta\bigg\},
\end{equation}
which depends only on $\rho$, $\ell$, and $\Theta$.

\begin{lemma}[Moment bounds with backward semigroup weights]\label{lem:proc-backward-moments}
Let $\rho\in[0,\infty)^N$, let $Z$ satisfy \eqref{cl2-direct-lift} with perturbation bound $E_*$, let $k\ge2$ be an integer, and let $0<\ell\le\Theta<\infty$.
Set
\begin{equation}\label{eq:proc-alpha}
\alpha=\frac{k\,(E_*+4k-4)}N\,\Lambda(\ell,\Theta),
\end{equation}
and suppose that $\alpha<1$.
Then for every bounded stopping time $\tau$, and all $\mathcal F_\tau$-measurable random variables $u\ge0$ and $t\in[0,\ell]$ with $u+t\le\Theta$,
\begin{equation}\label{eq:proc-backward-moments}
\E\big[(h(u)^\T Z_{\tau+t})^k\,\big|\,\mathcal F_\tau\big]\le\frac{\mathcal H_{Z_\tau}(u+t)^k}{1-\alpha}\qquad\text{almost surely}.
\end{equation}
In particular, if $Z(0)=y$ is deterministic, then $\E[(h(u)^\T Z_t)^k]\le\mathcal H_y(u+t)^k/(1-\alpha)$ for all $t\in[0,\ell]$ and $u\ge0$ with $u+t\le\Theta$.
\end{lemma}

The conditional statement allows the drift perturbation $\epsilon$ after time $\tau$ to depend on the whole past; no Markov property is used.

\begin{proof}
The proof has three steps.
We first prove a crude bound on moments of $\mathcal A$, which shows that a normalized supremum $\mathcal B$ of the left side of \eqref{eq:proc-backward-moments} is finite.
We then compute the evolution of $h(w-s)^\T Z_{\tau+s}$ with It\^o's formula, and finally we show that $\mathcal B\le1+\alpha\mathcal B$.

\paragraph{Step 1: a crude moment bound.}
Let $\mathcal M=\sum_iM_i$; as the $M_i$ have zero mutual covariation, $d[\mathcal M]_t=(8/N)\mathcal A_t^2\,dt$.
Summing \eqref{cl2-direct-lift} and using $\rho\ge0$ and $\sum_i\epsilon_i\le E_*$, we see that $\mathcal A$ has drift at most $(2+E_*/N)\mathcal A$.
For an integer $j\ge1$, It\^o's formula shows that the drift of $\mathcal A^j$ is at most $c_j\mathcal A^j$, with
\[
c_j=2j+\frac{jE_*+4j(j-1)}N .
\]
Fix a bounded stopping time $\sigma$.
Relative to the filtration $(\mathcal F_{\sigma+s})_{s\ge0}$, It\^o's formula shows that
\[
R_s=e^{-c_js}\Big(\frac{\mathcal A_{\sigma+s}}{\mathcal A_\sigma}\Big)^j
\]
is a nonnegative local supermartingale with $R_0=1$; by Fatou's lemma, it is a supermartingale, without any moment assumption on $\mathcal A_\sigma$.
If $\sigma\le\sigma'\le\sigma+\ell$ for a stopping time $\sigma'$, then $\sigma'-\sigma$ is a stopping time for the shifted filtration, and optional sampling gives $\E[e^{-c_j(\sigma'-\sigma)}(\mathcal A_{\sigma'}/\mathcal A_\sigma)^j\mid\mathcal F_\sigma]\le1$.
Since $c_j\ge0$ and $\mathcal A_\sigma$ is $\mathcal F_\sigma$-measurable, we obtain
\begin{equation}\label{eq:proc-crude}
\E\big[\mathcal A_{\sigma'}^j\,\big|\,\mathcal F_\sigma\big]\le e^{c_j\ell}\,\mathcal A_\sigma^j .
\end{equation}
Let $m_\Theta=\max_{s\le\Theta}m(s)$ and $h_\Theta=\min_{s\le\Theta}\min_ih_i(s)$, which is positive by \eqref{eq:proc-coordinate-duhamel}.
Call a pair $(u,t)$ of $\mathcal F_\tau$-measurable random variables admissible if $u\ge0$, $t\in[0,\ell]$, and $u+t\le\Theta$.
For an admissible pair, $\tau+t$ is a bounded stopping time. We set
\[
\beta(u,t)=\frac{\E[(h(u)^\T Z_{\tau+t})^k\mid\mathcal F_\tau]}{\mathcal H_{Z_\tau}(u+t)^k} .
\]
We have $h(u)^\T Z_{\tau+t}\le m_\Theta\mathcal A_{\tau+t}$ and $\mathcal H_{Z_\tau}(u+t)\ge h_\Theta\mathcal A_\tau$, and \eqref{eq:proc-crude} implies that $\beta(u,t)\le(m_\Theta/h_\Theta)^ke^{c_k\ell}$.
Let $\mathcal B$ be the essential supremum of $\beta(u,t)$ over all admissible pairs.
It is an $\mathcal F_\tau$-measurable random variable, $\beta(u,t)\le\mathcal B$ almost surely for every admissible pair, and
\begin{equation}\label{eq:proc-B-finite}
\mathcal B\le(m_\Theta/h_\Theta)^k\,e^{c_k\ell}<\infty .
\end{equation}

\paragraph{Step 2: the backward semigroup weights.}
Fix an admissible pair $(u,t)$, let $w=u+t$, and set $X_s=h(w-s)^\T Z_{\tau+s}$ for $0\le s\le t$.
Since $h'=H_\rho h$ and $H_\rho$ is symmetric, the terms of \eqref{cl2-direct-lift} that involve $H_\rho$ cancel, and we have
\[
dX_s=D_s\,ds+\sum_ih_i(w-s)\,dM_i(\tau+s),\qquad
D_s=\frac{\mathcal A_{\tau+s}}N\sum_i\epsilon_i(\tau+s)\,h_i(w-s).
\]
The drift satisfies $0\le D_s\le(E_*/N)\,m(w-s)\,\mathcal A_{\tau+s}$, and since $\sum_ih_i^2Z_i\le m\sum_ih_iZ_i$, the quadratic variation satisfies
\[
d[X]_s=\frac8N\,\mathcal A_{\tau+s}\sum_ih_i(w-s)^2Z_i(\tau+s)\,ds\le\frac8N\,m(w-s)\,\mathcal A_{\tau+s}X_s\,ds .
\]
Applying It\^o's formula to $X^k$, we see that the drift of $X^k$ is at most
\[
kX_s^{k-1}D_s+\frac{k(k-1)}2X_s^{k-2}\,\frac{d[X]_s}{ds}\le\frac{k(E_*+4k-4)}N\,m(w-s)\,\mathcal A_{\tau+s}X_s^{k-1}.
\]
We stop at the first time that $\mathcal A_{\tau+s}$ exceeds $n$, take conditional expectations given $\mathcal F_\tau$, and let $n\to\infty$, using conditional Fatou on the left and monotone convergence on the right.
Since $X_0=\mathcal H_{Z_\tau}(w)$ and $X_t=h(u)^\T Z_{\tau+t}$, this gives
\begin{equation}\label{eq:proc-ito-backward}
\begin{split}
\E\big[(h(u)^\T Z_{\tau+t})^k\,\big|\,\mathcal F_\tau\big]&\le\mathcal H_{Z_\tau}(w)^k\\
&\quad+\frac{k(E_*+4k-4)}N\int_0^\ell\ind_{\{s<t\}}\,m\big(w-(s\wedge t)\big)\,\E\big[\mathcal A_{\tau+s}X_{s\wedge t}^{k-1}\,\big|\,\mathcal F_\tau\big]\,ds .
\end{split}
\end{equation}
\aliaslabel{cl2-direct-ito-bound}{eq:proc-ito-backward}%
Here we used that $\ind_{\{s<t\}}$ and $m(w-(s\wedge t))$ are $\mathcal F_\tau$-measurable, which allows us to take them out of the conditional expectation; the argument $w-(s\wedge t)$ is nonnegative, and on $\{s<t\}$ it equals $w-s$.

\paragraph{Step 3: absorption.}
For $s\le\ell$, both $(0,s)$ and $(w-s\wedge t,s\wedge t)$ are admissible pairs, and $\mathcal A_{\tau+s}=h(0)^\T Z_{\tau+s}$.
By the conditional H\"older inequality and the definition of $\mathcal B$, on the event $\{s<t\}$,
\[
\E\big[\mathcal A_{\tau+s}X_s^{k-1}\,\big|\,\mathcal F_\tau\big]
\le\E\big[\mathcal A_{\tau+s}^k\,\big|\,\mathcal F_\tau\big]^{1/k}\,\E\big[X_s^k\,\big|\,\mathcal F_\tau\big]^{(k-1)/k}
\le\mathcal B\,\mathcal H_{Z_\tau}(s)\,\mathcal H_{Z_\tau}(w)^{k-1}.
\]
Inserting this into \eqref{eq:proc-ito-backward} and dividing by $\mathcal H_{Z_\tau}(w)^k$, we obtain
\[
\beta(u,t)\le1+\frac{k(E_*+4k-4)}N\,\mathcal B\int_0^tm(w-s)\,\frac{\mathcal H_{Z_\tau}(s)}{\mathcal H_{Z_\tau}(w)}\,ds\le1+\alpha\mathcal B,
\]
where in the last step we used the definition \eqref{eq:proc-Lambda} with $y=Z_\tau$, which is a nonzero vector in $[0,\infty)^N$.
This holds almost surely for every admissible pair, and we conclude that $\mathcal B\le1+\alpha\mathcal B$ almost surely.
Since $\mathcal B$ is finite by \eqref{eq:proc-B-finite} and $\alpha<1$, we conclude that $\mathcal B\le(1-\alpha)^{-1}$, which is \eqref{eq:proc-backward-moments}.
\end{proof}

The next lemma bounds the moments of a single square by moments of the squared norm.

\begin{lemma}[Moments of single coordinates]\label{lem:proc-coordinate-moments}
Let $\rho\in[0,\infty)^N$, let $k\ge1$ be an integer, and let $Y$ be the unnormalized process with coefficients $\rho$ and an $\mathcal F_0$-measurable initial value with $\E|Y(0)|^{4k}<\infty$.
Then for every $i$ and $t\ge0$,
\begin{equation}\label{eq:proc-coordinate-moments}
\|Z_i(t)\|_k\le e^{-4\rho_it}\,\|Z_i(0)\|_k+\frac{2(2k-1)}N\int_0^te^{-4\rho_i(t-s)}\,\|\mathcal A_s\|_k\,ds .
\end{equation}
\end{lemma}

\begin{proof}
All moments used below are finite and locally bounded in time, by \eqref{eq:proc-crude} with $\sigma=0$ and $j=2k$.
Using \eqref{eq:proc-squares} and It\^o's formula, we find
\[
d(Z_i^k)=\Big[-4k\rho_iZ_i^k+\frac{2k}N\,\mathcal AZ_i^{k-1}+\frac{k(k-1)}2\cdot\frac8N\,\mathcal AZ_i^{k-1}\Big]dt+kZ_i^{k-1}\,dM_i,
\]
and $2k+4k(k-1)=2k(2k-1)$.
The martingale term has integrable quadratic variation, since $Z_i^{2k-2}\mathcal AZ_i\le\mathcal A^{2k}$.
Taking expectations, we see that $\phi(t)=\E Z_i(t)^k$ is absolutely continuous, and by H\"older's inequality,
\[
\begin{aligned}
\phi'(t)&=-4k\rho_i\phi(t)+\frac{2k(2k-1)}N\,\E\big[\mathcal A_tZ_i(t)^{k-1}\big]\\
&\le-4k\rho_i\phi(t)+\frac{2k(2k-1)}N\,\|\mathcal A_t\|_k\,\phi(t)^{(k-1)/k}.
\end{aligned}
\]
For $\eta>0$, let $\psi_\eta=(\phi+\eta)^{1/k}$.
Using $\phi(\phi+\eta)^{1/k-1}\ge(\phi+\eta)^{1/k}-\eta^{1/k}$ and $\phi^{(k-1)/k}(\phi+\eta)^{1/k-1}\le1$, we find
\[
\psi_\eta'(t)\le-4\rho_i\psi_\eta(t)+4\rho_i\eta^{1/k}+\frac{2(2k-1)}N\,\|\mathcal A_t\|_k .
\]
Integrating this linear differential inequality and letting $\eta\downarrow0$, we obtain \eqref{eq:proc-coordinate-moments}.
\end{proof}

\section{The critical window}\label{sec:proc-critical}\label{cl2-direct-moments-section}

In this section, we specialize \cref{lem:proc-backward-moments,lem:proc-coordinate-moments} to the half-precisions of the critical window.
Let $0<r_1\le\dots\le r_N$ be real numbers, and suppose that for fixed constants $0<c_0\le C_0<\infty$,
\begin{equation}\label{eq:proc-critical-weyl}
\sum_{i=1}^N\frac1{2r_i}=N,\qquad c_0\Big(\frac iN\Big)^{2/3}\le r_i\le C_0\Big(\frac iN\Big)^{2/3}\quad(1\le i\le N).
\end{equation}
These are the hypotheses \eqref{eq:heat-weyl} of \cref{cd-heat-profiles}, and they are the first two of the critical spectral conditions \eqref{cg-weyl-hypotheses}; the bound on the first gap in \eqref{cg-weyl-hypotheses} is not used in this section.
For the model, fix $\sigma_0>0$ and $\eta\in(0,1)$; the second part of \cref{cg-canonical-weyl} supplies constants depending only on $\sigma_0$ and $\eta$, and events $\mathcal E_N$ with $\liminf_{N\to\infty}\PP(\mathcal E_N)\ge1-\eta$, on which \eqref{cg-weyl-hypotheses} holds simultaneously for the half-precisions of $(1+\sigma N^{-1/3})W_N$, $|\sigma|\le\sigma_0$, when $N>(2\sigma_0)^3$.
Here the probability is over the disorder $W_N$, and the constants are fixed before $N\to\infty$.
Note that $r_i\le C_0$ for all $i$.
We take $\rho=r$ in \eqref{eq:proc-heat}; then $H_r$ is the matrix $H$ of \cref{sec:heat} with $p=2r$.
By \cref{cd-heat-profiles}, for every fixed $K<\infty$, uniformly in $0\le t\le KN^{2/3}$,
\begin{equation}\label{eq:proc-critical-heat}
N\bar h(t)\asymp\frac{N}{\sqrt{1+t}},\qquad h_i(t)\asymp\frac{\sqrt{1+t}}{1+r_it},
\end{equation}
with constants depending only on $c_0$, $C_0$, and $K$.

The first two statements of this section assume only a two-sided bound on the coordinates of $h$ on a general time interval $[0,\Theta]$; they do not use \eqref{eq:proc-critical-weyl}.

\begin{corollary}[Second-moment bounds with backward semigroup weights]\label{cl2-horizon-second}
Let $N\ge1$, let $0<r_i\le C_0$ for $1\le i\le N$, and let $h(t)=e^{tH_r}\ind$ with $H_r=-4\diag(r)+(2/N)\ind\ind^\T$.
Fix $\Theta>0$, and assume that for $0\le t\le\Theta$,
\begin{equation}\label{cl2-direct-profile}
c_*\,\frac{\sqrt{1+t}}{1+r_it}\le h_i(t)\le C_*\,\frac{\sqrt{1+t}}{1+r_it},\qquad 1\le i\le N .
\end{equation}
Let $Z$ satisfy \eqref{cl2-direct-lift} with $\rho=r$ and perturbation bound $E_*$.
There exists a constant $C$ depending only on $c_*$, $C_*$, $C_0$, and $E_*$ such that the following holds.
For $0<\ell\le\Theta$, let $\alpha=C(1+\Theta)\sqrt\ell/N$.
If $\alpha<1$, then every deterministic nonzero initial state $Z(0)=y\in[0,\infty)^N$ satisfies
\begin{equation}\label{cl2-horizon-second-bound}
\E\big[(h(u)^\T Z_t)^2\big]\le\frac{[h(u+t)^\T y]^2}{1-\alpha},\qquad 0\le t\le\ell,\quad u\ge0,\quad u+t\le\Theta .
\end{equation}
The same bound holds conditionally on $\mathcal F_\tau$, for every bounded stopping time $\tau$, with $y$ replaced by $Z_\tau$ and with $\mathcal F_\tau$-measurable $u$ and $t$ in the same ranges.
\end{corollary}

\begin{proof}
We bound $\Lambda(\ell,\Theta)$ and apply \cref{lem:proc-backward-moments} with $k=2$.
Let $0\le s\le w\le\Theta$ and $y\in[0,\infty)^N\setminus\{0\}$.
The ratio $\mathcal H_y(s)/\mathcal H_y(w)$ is at most $\max_ih_i(s)/h_i(w)$, because $y\ge0$.
The function $x\mapsto(1+xw)/(1+xs)$ is nondecreasing, and for $r_i\le1$ it is at most $(1+w)/(1+s)$.
For $1\le r_i\le C_0$, we have $(1+r_iw)/(1+r_is)\le r_i(1+w)/(1+s)$.
Thus
\[
\frac{1+r_iw}{1+r_is}\le\max(1,C_0)\,\frac{1+w}{1+s},
\]
and by \eqref{cl2-direct-profile}, we have
\[
\frac{h_i(s)}{h_i(w)}\le\frac{C_*}{c_*}\sqrt{\frac{1+s}{1+w}}\cdot\frac{1+r_iw}{1+r_is}\le\frac{C_*}{c_*}\max(1,C_0)\sqrt{\frac{1+w}{1+s}} .
\]
Together with $m(w-s)\le C_*\sqrt{1+w}$, this yields
\begin{equation}\label{cl2-direct-heat-ratio}
m(w-s)\,\frac{\mathcal H_y(s)}{\mathcal H_y(w)}\le C_1\,\frac{1+w}{\sqrt{1+s}},\qquad C_1=\frac{C_*^2}{c_*}\max(1,C_0).
\end{equation}
Since $\int_0^t(1+s)^{-1/2}\,ds\le2\sqrt t$, we have $\Lambda(\ell,\Theta)\le2C_1(1+\Theta)\sqrt\ell$.
With $k=2$, the quantity \eqref{eq:proc-alpha} is at most $(2E_*+8)\cdot2C_1(1+\Theta)\sqrt\ell/N$.
Thus \cref{lem:proc-backward-moments} applies with $C=2(2E_*+8)C_1$ and gives \eqref{cl2-horizon-second-bound} and its conditional form.
\end{proof}

\begin{corollary}[Second moments on short intervals in the critical window]\label{cl2-direct-second}
Fix $K>0$, and suppose that the hypotheses of \cref{cl2-horizon-second} hold with $\Theta=KN^{2/3}$ and with constants $c_*$, $C_*$, $C_0$, $E_*$.
For every $\eta>0$, there exists $\delta>0$, depending only on $\eta$, $K$, $c_*$, $C_*$, $C_0$, and $E_*$, such that every deterministic nonzero initial state $Z(0)=y$ satisfies
\begin{equation}\label{cl2-direct-short-second}
\E\big[(h(u)^\T Z_t)^2\big]\le(1+\eta)\,[h(u+t)^\T y]^2,\qquad 0\le t\le\delta N^{2/3},\quad u\ge0,\quad u+t\le KN^{2/3}.
\end{equation}
The same bound holds conditionally after every bounded stopping time, as in \cref{cl2-horizon-second}.
\end{corollary}

\begin{proof}
Let $C$ be the constant of \cref{cl2-horizon-second}, and choose
\[
\delta=\min\Big\{K,\ \Big[\frac{\eta}{(1+\eta)\,C\,(K+1)}\Big]^2\Big\}.
\]
Let $\ell=\delta N^{2/3}\le\Theta$ in \cref{cl2-horizon-second}.
Since $N\ge1$, we have $1+KN^{2/3}\le(1+K)N^{2/3}$, and therefore
\[
\alpha=\frac{C(1+KN^{2/3})\sqrt{\delta N^{2/3}}}N\le C(1+K)\sqrt\delta\le\frac\eta{1+\eta}.
\]
Then $(1-\alpha)^{-1}\le1+\eta$, and \eqref{cl2-horizon-second-bound} implies \eqref{cl2-direct-short-second}.
\end{proof}

For the rest of this section, $Y$ is the unnormalized process with coefficients $r$, so that by \cref{rem:proc-choices} its direction is the diffusion generated by $L_\rho$ with $\rho=r$, and its squares satisfy \eqref{cl2-direct-lift} with $\epsilon\equiv0$.
We see from \eqref{eq:proc-critical-heat} that the hypotheses of \cref{cl2-direct-second} hold with $\Theta=KN^{2/3}$, $E_*=0$, and constants $c_*,C_*$ depending only on $c_0$, $C_0$, and $K$.

\begin{lemma}[A martingale with small conditional variance]\label{cd-adjoint-variance}
Assume \eqref{eq:proc-critical-weyl}, fix $K<\infty$ and a terminal time $T\le KN^{2/3}$, and let $\mathsf M_s=h(T-s)^\T Z(s)$ for $0\le s\le T$, where $Y$ has a deterministic nonzero initial value.
Then $\mathsf M$ is a positive continuous square-integrable martingale with $\mathsf M_T=\mathcal A_T$.
For every $\epsilon_0>0$ there exists $\delta>0$, depending only on $c_0$, $C_0$, $K$, and $\epsilon_0$, such that for every interval $[s_1,s_2]\subset[0,T]$ of length at most $\delta N^{2/3}$ and every stopping time $\tau$ with $s_1\le\tau\le s_2$,
\begin{equation}\label{cd-cond-var}
\E\big[(\mathsf M_{s_2}-\mathsf M_\tau)^2\,\big|\,\mathcal F_\tau\big]\le\epsilon_0\,\mathsf M_\tau^2 .
\end{equation}
This holds uniformly over all deterministic nonzero initial values.
\end{lemma}

\begin{proof}
The process $\mathsf M$ is a positive continuous local martingale, by Step~2 of the proof of \cref{lem:proc-backward-moments} with $\epsilon\equiv0$.
Its quadratic variation satisfies $[\mathsf M]_T\le C\int_0^T\mathcal A_s^2\,ds$, with $C=(8/N)\max_{v\le T}m(v)^2$, and the right side is integrable by \eqref{eq:proc-crude}. Thus $\mathsf M$ is a square-integrable martingale.
We have $\mathsf M_T=\mathcal A_T$, because $h(0)=\ind$.
Let $\delta$ be given by \cref{cl2-direct-second} with $\eta=\epsilon_0$ and $E_*=0$.
For a stopping time $\tau\in[s_1,s_2]$, we apply the conditional form of \cref{cl2-direct-second} with $u=T-s_2$ and $t=s_2-\tau$, which is $\mathcal F_\tau$-measurable and at most $\delta N^{2/3}$; note that $u+t=T-\tau\le KN^{2/3}$.
It gives
\[
\E\big[\mathsf M_{s_2}^2\,\big|\,\mathcal F_\tau\big]=\E\big[(h(T-s_2)^\T Z_{\tau+t})^2\,\big|\,\mathcal F_\tau\big]\le(1+\epsilon_0)\,\big(h(T-\tau)^\T Z_\tau\big)^2=(1+\epsilon_0)\,\mathsf M_\tau^2 .
\]
By optional sampling, $\E[\mathsf M_{s_2}\mid\mathcal F_\tau]=\mathsf M_\tau$, and \eqref{cd-cond-var} follows.
\end{proof}

\begin{lemma}[Two-sided moments in the critical window]\label{cd-lift-moments}
Assume \eqref{eq:proc-critical-weyl}, and fix $p>0$ and $K<\infty$.
There exists $C_{K,p}$, depending only on $c_0$, $C_0$, $K$, and $p$, such that the following holds for $0\le T\le KN^{2/3}$.
\begin{enumerate}
\item For every deterministic initial value $Y(0)=y\ne0$, the two inequalities
\begin{equation}\label{cd-anisotropic-moments}
\E\,\mathcal A_T^{\,p}\le C_{K,p}\Big(\sum_ih_i(T)y_i^2\Big)^{p},\qquad
\E\,\mathcal A_T^{-p}\le C_{K,p}\Big(\sum_ih_i(T)y_i^2\Big)^{-p}
\end{equation}
hold.
\item Let $Y(0)=g$ be a standard Gaussian vector independent of $B$.
There exists $N_0$, depending only on $c_0$, $C_0$, $K$, and $p$, such that for $N\ge N_0$,
\begin{equation}\label{cd-two-sided-gaussian}
\E\Big[\Big(\frac{\mathcal A_T}{N\bar h(T)}\Big)^p\Big]+\E\Big[\Big(\frac{N\bar h(T)}{\mathcal A_T}\Big)^p\Big]\le C_{K,p},
\end{equation}
and, if in addition $p\ge1$,
\begin{equation}\label{cd-coordinate-moments}
\|Y_i(T)^2\|_p\le C_{K,p}\,h_i(T),\qquad 1\le i\le N .
\end{equation}
\end{enumerate}
\end{lemma}

In the notation of \cref{sec:heat}, $N\bar h(T)=\ind^\T h(T)$ is the total mass of the solution of the linear equation started from $\ind$; by \eqref{eq:proc-critical-heat}, it is of order $N/\sqrt{1+T}$.

\begin{proof}
For the first part, let $\epsilon_0>0$ satisfy $2^p\cdot4\epsilon_0\le1/2$, and let $\delta$ be given by \cref{cd-adjoint-variance}.
Partition $[0,T]$ into $J\le\lceil K/\delta\rceil$ intervals $[s_{j-1},s_j]$ of length at most $\delta N^{2/3}$.
On each interval, the martingale $(\mathsf M_s)_{s_{j-1}\le s\le s_j}$, with respect to $(\mathcal F_s)$, satisfies the hypothesis \eqref{pr-eq:conditional-relative-variance} of \cref{pr-positive-martingale} with terminal time $s_j$ and $\varepsilon=\epsilon_0$, by \eqref{cd-cond-var}.
Then \eqref{pr-eq:inverse-max} and \eqref{eq:proc-positive-max} at $\tau=s_{j-1}$ imply that
\[
\E\Big[\Big(\frac{\mathsf M_{s_{j-1}}}{\mathsf M_{s_j}}\Big)^p\,\Big|\,\mathcal F_{s_{j-1}}\Big]\le2^{p+1},\qquad
\E\Big[\Big(\frac{\mathsf M_{s_j}}{\mathsf M_{s_{j-1}}}\Big)^p\,\Big|\,\mathcal F_{s_{j-1}}\Big]\le2^{p+1},
\]
since $2^p\epsilon_0\le2^p\cdot4\epsilon_0\le1/2$.
Writing $\mathsf M_T/\mathsf M_0$ as a product of the $J$ ratios and taking iterated conditional expectations, we have $\E[(\mathsf M_T/\mathsf M_0)^{\pm p}]\le2^{(p+1)J}$.
Here $\mathsf M_0=h(T)^\T Z(0)=\sum_ih_i(T)y_i^2$ is deterministic and $\mathsf M_T=\mathcal A_T$, which proves \eqref{cd-anisotropic-moments} with $C_{K,p}=2^{(p+1)\lceil K/\delta\rceil}$.

For the second part, let $S=\sum_ih_i(T)g_i^2$, $h_{\max}=\max_ih_i(T)$, and $D=N\bar h(T)/(2h_{\max})$.
Conditionally on $g$, the process $Y$ is the solution started at $g$, by the first part of \cref{lem:proc-normalization}. Then \eqref{cd-anisotropic-moments} implies that $\E[\mathcal A_T^{\pm p}\mid g]\le C_{K,p}S^{\pm p}$.
It remains to bound $\E S^{\pm p}$ by a constant times $(N\bar h(T))^{\pm p}$.
For the positive moments, we have $\E S^p\le C_p(N\bar h(T))^p$ by Minkowski's inequality when $p\ge1$ and by Jensen's inequality when $p<1$, since $\E S=N\bar h(T)$.
For the inverse moments, note that the function $x\mapsto\log(1+x)$ is concave and vanishes at zero, which implies that $\log(1+2\lambda h_i(T))\ge(h_i(T)/h_{\max})\log(1+2\lambda h_{\max})$ for $\lambda\ge0$.
This gives
\[
\E e^{-\lambda S}=\prod_i\big(1+2\lambda h_i(T)\big)^{-1/2}\le(1+2\lambda h_{\max})^{-D}.
\]
Let $\kappa_p=\int_0^\infty x^{p-1}e^{-x}\,dx$.
Using $s^{-p}=\kappa_p^{-1}\int_0^\infty\lambda^{p-1}e^{-\lambda s}\,d\lambda$ and substituting $x=2\lambda h_{\max}$, we find
\[
\E S^{-p}\le\frac{(2h_{\max})^{-p}}{\kappa_p}\int_0^\infty x^{p-1}(1+x)^{-D}\,dx .
\]
If $D\ge2p+2$, then the last integral is at most $C_pD^{-p}$: on $[0,1]$ we use $(1+x)^{-D}\le e^{-Dx/2}$, and on $[1,\infty)$ we use $(1+x)^{-D}\le2^{-D/2}x^{-D/2}$.
We conclude that $\E S^{-p}\le C_p(2h_{\max}D)^{-p}=C_p(N\bar h(T))^{-p}$.
Recall from \eqref{eq:proc-critical-heat} that $N\bar h(T)\ge c_1N/\sqrt{1+T}$ and $h_{\max}\le C\sqrt{1+T}$, with $c_1>0$ and $C$ depending only on $c_0$, $C_0$, and $K$. It follows that $D\ge(c_1/2C)N/(1+T)\ge c_KN^{1/3}$, which is at least $2p+2$ for $N\ge N_0$.
This proves \eqref{cd-two-sided-gaussian}.

For \eqref{cd-coordinate-moments}, let first $p$ be an integer.
Then \eqref{cd-two-sided-gaussian} implies that $\|\mathcal A_s\|_p\le C_{K,p}N\bar h(s)$ for $0\le s\le T$.
Using \cref{lem:proc-coordinate-moments} with $k=p$ and $\|g_i^2\|_p\le C_p$, we obtain
\[
\|Z_i(T)\|_p\le C_pe^{-4r_iT}+\frac{2(2p-1)C_{K,p}}N\int_0^Te^{-4r_i(T-s)}\,N\bar h(s)\,ds\le C'_{K,p}\,h_i(T),
\]
where in the last step we compared with \eqref{eq:proc-coordinate-duhamel}.
For noninteger $p$, note that $\|\cdot\|_p\le\|\cdot\|_{\lceil p\rceil}$.
\end{proof}

\section{Above the critical temperature: moments and occupation}\label{sec:proc-hot}

In \cref{sec:proc-hot,sec:proc-initial,sec:proc-maximal}, we fix $K\ge1$ and a sequence of precisions $0<p_1\le p_2\le\dots\le p_N$ that satisfies the hypothesis \eqref{hi3-indexed-geometry} of \cref{sec:heat}, that is,
\[
\begin{gathered}
0<d\le1,\qquad p_1=d,\qquad \frac1K\Big(\frac{i-1}N\Big)^{2/3}\le p_i-d\le K\Big(\frac{i-1}N\Big)^{2/3}\quad(2\le i\le N),\\
\sum_{i=1}^N\frac1{p_i}=N,\qquad Nd^{3/2}\ge1 .
\end{gathered}
\]
We write $q_i=1/p_i$ and $M=Nd^{3/2}$.
For a real symmetric matrix $A$ with eigenvalues $\alpha_1\ge\dots\ge\alpha_N$ and Lagrange multiplier $z$, the precisions $p_i=z-\alpha_i$ are nondecreasing in $i$; for a general sequence, the increasing rearrangement satisfies \eqref{hi3-indexed-geometry} with the same $K$ (\cref{rem:heat-hot-hypothesis}).
For the model with $c_N=1-\delta_N$, $\delta_N\to0$, and $N\delta_N^3\to\infty$, and for every $\eta\in(0,1)$, there exist $K=K_\eta$ and events $\mathcal E_N$ with $\liminf_{N\to\infty}\PP(\mathcal E_N)\ge1-\eta$ on which the precisions satisfy \eqref{hi3-indexed-geometry}; the probability is over the disorder, and $K_\eta$ is fixed before $N\to\infty$. This is checked in \cref{sec:hot-meso}.
Note that $p_N\le d+K\le1+K$ and $q_i\in[(1+K)^{-1},d^{-1}]$.

Throughout these three sections, $Y$ is the unnormalized process with coefficients $\rho_i=p_i/2$, which solves \eqref{cd-lift-equation}.
Its direction $X$ is the diffusion generated by $L_A$ when $p_i=z-\alpha_i$ (\cref{rem:proc-choices}).
The heat matrix \eqref{eq:proc-heat} is $H=-2\diag(p)+(2/N)\ind\ind^\T$, as in \eqref{eq:heat-objects}. We use the notation $h$, $\bar h$, $m$, $\mathcal H_y$ of \eqref{eq:proc-heat}.
As in \cref{sec:heat,sec:inequalities}, we set
\begin{equation}\label{eq:proc-F}
\mathsf a(t)=\sqrt d+(1+t)^{-1/2},\qquad \vartheta=\frac{N}{\sum_iq_i^2},\qquad \varphi(x)=\frac1N\sum_iq_ix_i^2,
\end{equation}
so that $\varphi(x)=x^\T(zI-A)^{-1}x/N$ in eigencoordinates of $A$.
Along the unnormalized process, we write
\begin{equation}\label{eq:proc-W}
\mathcal W_t=\sum_iq_iZ_i(t),\qquad V_2(t)=\sum_iq_i^2Z_i(t),\qquad \varphi(X_t)=\frac{\mathcal W_t}{\mathcal A_t}.
\end{equation}
The last identity holds since $X_i(t)^2=NZ_i(t)/\mathcal A_t$.
Since $q_i\le1/d$ and $1=p_iq_i\le p_Nq_i$, we have
\begin{equation}\label{eq:proc-W-bounds}
\mathcal A_t\le p_N\mathcal W_t,\qquad V_2(t)\le d^{-1}\mathcal W_t .
\end{equation}

We use the following properties of the heat vector.
Recall from \cref{lem:heat-algebra} that $H$ is symmetric and negative semidefinite, its kernel is spanned by $q$, the function $\bar h$ decreases to $\vartheta$, and $\sum_iq_ih_i(t)=N$.
The vector $h(t)$ converges to the orthogonal projection of $\ind$ onto the kernel, which is $(q^\T\ind/|q|^2)\,q=\vartheta q$, and by self-adjointness, $\ind^\T e^{tH}e^{uH}\ind=\ind^\T e^{(t+u)H}\ind$.
We obtain
\begin{equation}\label{eq:proc-hot-identities}
\lim_{t\to\infty}h(t)=\vartheta q,\qquad \bar h(t)\ge\vartheta,\qquad \sum_ih_i(t)h_i(u)=N\bar h(t+u),\qquad \sum_iq_ih_i(t)=N .
\end{equation}
We see from \eqref{eq:heat-duhamel} that $h_i(t)$ is a nonincreasing function of $p_i$; in particular, $h_1(t)\ge h_2(t)\ge\dots\ge h_N(t)$.
By \cref{iw-all-time-heat}, there exists $C_{\mathrm h}\ge1$, depending only on $K$, such that for all $t\ge0$,
\begin{equation}\label{eq:proc-hot-heat}
\begin{gathered}
C_{\mathrm h}^{-1}\mathsf a(t)\le \bar h(t)\le C_{\mathrm h}\mathsf a(t),\qquad
C_{\mathrm h}^{-1}\mathsf a(t)\frac{1+t}{1+p_it}\le h_i(t)\le C_{\mathrm h}\mathsf a(t)\frac{1+t}{1+p_it},\qquad
m(t)\le\frac{C_{\mathrm h}}{\sqrt d},
\end{gathered}
\end{equation}
and, by \eqref{iw-backward-ratio}, for every nonzero $y\in[0,\infty)^N$,
\begin{equation}\label{eq:proc-hot-ratio}
m(w-s)\,\frac{\mathcal H_y(s)}{\mathcal H_y(w)}\le C_{\mathrm h}\,\frac{\mathsf a(s)}d,\qquad 0\le s\le w .
\end{equation}

The statements below hold for all sufficiently large $M$, uniformly in $N$, $d$, the sequence $(p_i)$, and, in \cref{sec:proc-initial,sec:proc-maximal}, the time parameter $u\ge0$ of the initial law.
\Cref{tab:proc-parameters} lists the parameters and the order in which they are chosen.

\begin{table}[ht]
\centering
\caption{Parameters in \cref{sec:proc-hot,sec:proc-initial,sec:proc-maximal}, in the order in which they are fixed.}\label{tab:proc-parameters}
\begin{tabular}{@{}lll@{}}
\toprule
Parameter & Role & Depends on \\
\midrule
$K$ & constant in \eqref{hi3-indexed-geometry} & fixed first \\
$C_T$ & time range $[0,T_*]$, $T_*=C_Td^{-1}\log M$ & fixed \\
$k$, $r$, $\gamma$, $\lambda$ & moment orders and exponential tilt & fixed \\
$C$, $C_r$, \dots & constants in the conclusions & $K$, $C_T$, orders \\
$M_1$, $M_2$, \dots & lower bounds for $M=Nd^{3/2}$ & $K$, $C_T$, orders \\
$N$, $d$, $(p_i)$, $u$ & precisions, initial law & arbitrary, with $M$ large \\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[Conditional moments on long time intervals]\label{iw-whole-horizon-positive}
Assume \eqref{hi3-indexed-geometry}.
For every integer $k\ge2$, let $C_k=8k(k-1)C_{\mathrm h}$ and
\begin{equation}\label{eq:proc-alpha-hot}
\alpha_k(T)=\frac{C_k}{Nd}\big(\sqrt T+\sqrt d\,T\big),\qquad T>0 .
\end{equation}
If $\alpha_k(T)<1$, then for every deterministic nonzero initial value $Y(0)$, with $y=Z(0)$,
\begin{equation}\label{iw-positive-bound}
\E\big[(h(u)^\T Z_t)^k\big]\le\frac{\mathcal H_y(u+t)^k}{1-\alpha_k(T)},\qquad 0\le t\le T,\quad u\ge0 .
\end{equation}
The same bound holds conditionally on $\mathcal F_\tau$, for every $\mathcal F_0$-measurable initial value and every bounded stopping time $\tau$, with $y$ replaced by $Z_\tau$ and with $\mathcal F_\tau$-measurable $u\ge0$ and $t\in[0,T]$.
If $\alpha_k(T)\le1/2$, then for every $\omega\in[0,\infty)^N$,
\begin{equation}\label{iw-positive-quadratic}
\E\big[(\omega^\T Z_t)^k\big]\le C'_k\,\big(\omega^\T e^{tH}y\big)^k,\qquad 0\le t\le T,\qquad C'_k=\big(2^{1/k}(2k-1)\big)^k .
\end{equation}
\end{lemma}

\begin{proof}
Using \eqref{eq:proc-hot-ratio}, we find that for every $\Theta\ge T$,
\[
\Lambda(T,\Theta)\le\frac{C_{\mathrm h}}d\int_0^T\mathsf a(s)\,ds\le\frac{C_{\mathrm h}}d\big(\sqrt d\,T+2\sqrt T\big),
\]
since $\int_0^T(1+s)^{-1/2}\,ds\le2\sqrt T$.
The squares satisfy \eqref{cl2-direct-lift} with $\epsilon\equiv0$, and the quantity \eqref{eq:proc-alpha} with $E_*=0$ and $\ell=T$ is at most $4k(k-1)\Lambda(T,\Theta)/N\le\alpha_k(T)$, for every $\Theta\ge T$.
Let $u\ge0$ and $t\in[0,T]$ be $\mathcal F_\tau$-measurable.
For $n\ge1$, \cref{lem:proc-backward-moments} with $\Theta=n+T$ applies to the pair $(u\wedge n,t)$, and on the $\mathcal F_\tau$-measurable event $\{u\le n\}$ it yields the conditional form of \eqref{iw-positive-bound}.
Letting $n\to\infty$ proves the conditional form, and the case $\tau=0$ is \eqref{iw-positive-bound}.

Now let $\alpha_k(T)\le1/2$.
Then \eqref{iw-positive-bound} with $u=0$ implies that $\|\mathcal A_s\|_k\le2^{1/k}\mathcal H_y(s)$ for $s\le T$.
Using \cref{lem:proc-coordinate-moments} with $\rho_i=p_i/2$, and then \eqref{eq:proc-duhamel-y}, we find
\[
\|Z_i(t)\|_k\le e^{-2p_it}y_i+\frac{2(2k-1)2^{1/k}}N\int_0^te^{-2p_i(t-s)}\,\mathcal H_y(s)\,ds\le2^{1/k}(2k-1)\,(e^{tH}y)_i .
\]
Since $\|\omega^\T Z_t\|_k\le\sum_i\omega_i\|Z_i(t)\|_k$ by Minkowski's inequality, \eqref{iw-positive-quadratic} follows.
\end{proof}

For $T\le C_Td^{-1}\log M$, we have $\sqrt T/(Nd)\le\sqrt{C_T\log M}/M$ and $\sqrt d\,T/(Nd)\le C_T\log M/M$, so
\begin{equation}\label{eq:proc-alpha-small}
\alpha_k(T)\le C_k\,\frac{\sqrt{C_T\log M}+C_T\log M}{M},\qquad T\le C_Td^{-1}\log M .
\end{equation}
This tends to zero as $M\to\infty$, for fixed $k$ and $C_T$.

The vector $q$ is a stationary solution of the linear equation, and weighting the squares by $q$ produces a martingale.

\begin{lemma}[The martingale $\mathcal W_t=\sum_iq_iZ_i(t)$]\label{lem:proc-zero-mode}
Assume \eqref{hi3-indexed-geometry}, and let $Y(0)$ be $\mathcal F_0$-measurable with $\E|Y(0)|^4<\infty$.
Then $\mathcal W$ is a strictly positive continuous square-integrable martingale on every bounded interval, with
\begin{equation}\label{eq:proc-W-bracket}
d\mathcal W_t=\sum_iq_i\,dM_i(t),\qquad d[\mathcal W]_t=\frac8N\,\mathcal A_tV_2(t)\,dt .
\end{equation}
Let $k\ge2$ be an integer and let $T>0$ satisfy $\alpha_k(T)<1$.
For every bounded stopping time $\tau$ and every $\mathcal F_\tau$-measurable $t\in[0,T]$,
\begin{equation}\label{iw-w-positive}
\E\big[\mathcal W_{\tau+t}^k\,\big|\,\mathcal F_\tau\big]\le\frac{\mathcal W_\tau^k}{1-\alpha_k(T)} .
\end{equation}
In particular, if $\alpha_2(T)<1$, then for all stopping times $\tau\le D\le T$,
\begin{equation}\label{iw-w-conditional-variance}
\E\big[(\mathcal W_D-\mathcal W_\tau)^2\,\big|\,\mathcal F_\tau\big]\le\varepsilon_T\,\mathcal W_\tau^2,\qquad \varepsilon_T=\frac{\alpha_2(T)}{1-\alpha_2(T)} .
\end{equation}
\end{lemma}

\begin{proof}
Using \eqref{eq:proc-squares} and $Hq=0$, we find that the drift of $\mathcal W=q^\T Z$ is $q^\T HZ=(Hq)^\T Z=0$, and \eqref{eq:proc-W-bracket} holds because the $M_i$ have zero mutual covariation.
We have $\mathcal A_sV_2(s)\le d^{-2}\mathcal A_s^2$ by \eqref{eq:proc-W-bounds}, and the right side is integrable on bounded intervals by \eqref{eq:proc-crude}. Thus $\mathcal W$ is a square-integrable martingale; it is positive because $\mathcal W\ge\mathcal A/p_N>0$.
For \eqref{iw-w-positive}, apply the conditional form of \eqref{iw-positive-bound} with lag $u$ and let $u\to\infty$.
By \eqref{eq:proc-hot-identities}, we have $h(u)^\T Z_{\tau+t}\to\vartheta\mathcal W_{\tau+t}$ and $\mathcal H_{Z_\tau}(u+t)\to\vartheta\mathcal W_\tau$. The conditional Fatou lemma then implies \eqref{iw-w-positive}, after division by $\vartheta^k$.

For \eqref{iw-w-conditional-variance}, note that $D\le T\le\tau+T$. By optional sampling, $\mathcal W_D=\E[\mathcal W_{\tau+T}\mid\mathcal F_D]$, and by the conditional Jensen inequality and \eqref{iw-w-positive} with $k=2$ and $t=T$,
\[
\E\big[\mathcal W_D^2\,\big|\,\mathcal F_\tau\big]\le\E\big[\mathcal W_{\tau+T}^2\,\big|\,\mathcal F_\tau\big]\le\frac{\mathcal W_\tau^2}{1-\alpha_2(T)} .
\]
Since $\E[\mathcal W_D\mid\mathcal F_\tau]=\mathcal W_\tau$, the conditional variance is at most $(1-\alpha_2(T))^{-1}\mathcal W_\tau^2-\mathcal W_\tau^2=\varepsilon_T\mathcal W_\tau^2$.
\end{proof}

\begin{lemma}[Moments of the maximum and inverse minimum of $\mathcal W$]\label{iw-w-inverse}
In the setting of \cref{lem:proc-zero-mode}, let $p>0$, and suppose that $\alpha_2(T)<1$ and $2^p\cdot4\varepsilon_T\le1/2$.
Then for all stopping times $\tau\le D\le T$,
\begin{equation}\label{iw-inverse-bound}
\E\Big[\sup_{\tau\le s\le D}\Big(\frac{\mathcal W_\tau}{\mathcal W_s}\Big)^p\,\Big|\,\mathcal F_\tau\Big]\le2^{p+1}.
\end{equation}
In particular, if $\mathcal W_0=N$, then $\E[\sup_{s\le T}(N/\mathcal W_s)^p]\le2^{p+1}$.
Further, for every integer $k\ge2$ with $\alpha_k(T)<1$,
\begin{equation}\label{eq:proc-W-max}
\E\Big[\sup_{\tau\le s\le D}\Big(\frac{\mathcal W_s}{\mathcal W_\tau}\Big)^k\,\Big|\,\mathcal F_\tau\Big]\le\Big(\frac k{k-1}\Big)^k\frac1{1-\alpha_k(T)} .
\end{equation}
\end{lemma}

\begin{proof}
We apply \cref{pr-positive-martingale} on $[0,T]$ to the stopped martingale $\mathcal W^D_s=\mathcal W_{s\wedge D}$, with $\varepsilon=\varepsilon_T$.
To verify \eqref{pr-eq:conditional-relative-variance}, let $\sigma\le T$ be a stopping time and $G\in\mathcal F_\sigma$.
Then $G\cap\{\sigma<D\}\in\mathcal F_{\sigma\wedge D}$, and $\mathcal W^D_T-\mathcal W^D_\sigma$ vanishes outside $\{\sigma<D\}$.
By \eqref{iw-w-conditional-variance} at the stopping times $\sigma\wedge D\le D$, we obtain
\[
\E\big[\ind_G(\mathcal W_D-\mathcal W_{\sigma\wedge D})^2\big]=\E\big[\ind_{G\cap\{\sigma<D\}}(\mathcal W_D-\mathcal W_{\sigma\wedge D})^2\big]\le\varepsilon_T\,\E\big[\ind_G\,\mathcal W_{\sigma\wedge D}^2\big],
\]
which is \eqref{pr-eq:conditional-relative-variance} for $\mathcal W^D$.
Then \eqref{pr-eq:inverse-max} implies \eqref{iw-inverse-bound}, since $2^p/(1-2^p\cdot4\varepsilon_T)\le2^{p+1}$.
For \eqref{eq:proc-W-max}, Doob's $L^k$ inequality \cite[Theorem~II.1.7]{RevuzYor1999}, applied conditionally on $\mathcal F_\tau$ to the martingale $(\mathcal W_{(\tau+s)\wedge D})_{s\ge0}$, yields
\[
\E\Big[\sup_{\tau\le s\le D}\mathcal W_s^k\,\Big|\,\mathcal F_\tau\Big]\le\Big(\frac k{k-1}\Big)^k\E\big[\mathcal W_D^k\,\big|\,\mathcal F_\tau\big].
\]
As in the proof of \eqref{iw-w-conditional-variance}, optional sampling, the conditional Jensen inequality, and \eqref{iw-w-positive} give $\E[\mathcal W_D^k\mid\mathcal F_\tau]\le\E[\mathcal W_{\tau+T}^k\mid\mathcal F_\tau]\le\mathcal W_\tau^k/(1-\alpha_k(T))$.
\end{proof}

\begin{lemma}[Inverse moments of the squared norm]\label{iw-backward-inverse}
Assume \eqref{hi3-indexed-geometry}, let $p>0$, and suppose that $\alpha_2(T)<1$ and $2^p\cdot4\varepsilon_T\le1/2$, with $\varepsilon_T$ as in \eqref{iw-w-conditional-variance}.
Fix a deterministic $D\in(0,T]$ and $u\ge0$, and let $V_s=h(u+D-s)^\T Z_s$ for $0\le s\le D$.
For every deterministic nonzero initial value, with $y=Z(0)$, and every stopping time $\tau\le D$,
\[
\E\Big[\sup_{\tau\le s\le D}\Big(\frac{V_\tau}{V_s}\Big)^p\,\Big|\,\mathcal F_\tau\Big]\le2^{p+1}.
\]
In particular,
\begin{equation}\label{iw-terminal-norm-inverse}
\E\,\mathcal A_D^{-p}\le2^{p+1}\,\mathcal H_y(D)^{-p},\qquad 0<D\le T .
\end{equation}
If $Y(0)$ is random and independent of $B$, then $\E[\mathcal A_D^{-p}\mid Y(0)]\le2^{p+1}\mathcal H_{Z(0)}(D)^{-p}$.
\end{lemma}

\begin{proof}
The process $V$ is a positive continuous local martingale by Step~2 of the proof of \cref{lem:proc-backward-moments}, and it is square integrable, as in the proof of \cref{cd-adjoint-variance}.
Let $\sigma\le D$ be a stopping time.
By the conditional form of \eqref{iw-positive-bound} with $k=2$, lag $u$, and duration $D-\sigma$, which is $\mathcal F_\sigma$-measurable and at most $T$, we have
\[
\E\big[V_D^2\,\big|\,\mathcal F_\sigma\big]=\E\big[(h(u)^\T Z_{\sigma+(D-\sigma)})^2\,\big|\,\mathcal F_\sigma\big]\le\frac{\mathcal H_{Z_\sigma}(u+D-\sigma)^2}{1-\alpha_2(T)}=\frac{V_\sigma^2}{1-\alpha_2(T)} .
\]
Since $\E[V_D\mid\mathcal F_\sigma]=V_\sigma$, the hypothesis \eqref{pr-eq:conditional-relative-variance} holds on $[0,D]$ with $\varepsilon=\varepsilon_T$, and the first assertion follows from \eqref{pr-eq:inverse-max}.
For $u=0$, we have $V_D=h(0)^\T Z_D=\mathcal A_D$ and $V_0=\mathcal H_y(D)$, and the first assertion at $\tau=0$ implies \eqref{iw-terminal-norm-inverse}.
The last assertion follows from the first part of \cref{lem:proc-normalization}.
\end{proof}

We now turn to the occupation bound.
For $x\in S_N$, we compute the tangential gradient of $\varphi$ and find
\begin{equation}\label{eq:proc-gamma-logF}
\begin{gathered}
\Gamma(\log\varphi)(x)=\frac{|\nabla_{S_N}\varphi(x)|^2}{\varphi(x)^2}=\frac4N\bigg(\frac{N\sum_iq_i^2x_i^2}{\big(\sum_iq_ix_i^2\big)^2}-1\bigg),\\
\Gamma(\log\varphi)(X_t)=\frac4N\Big(\frac{\mathcal A_tV_2(t)}{\mathcal W_t^2}-1\Big).
\end{gathered}
\end{equation}
Indeed, the tangential gradient is $\nabla_{S_N}\varphi(x)=(2/N)\big((q_i-\varphi(x))x_i\big)_i$.
Using $\sum_iq_ix_i^2=N\varphi(x)$ and $|x|^2=N$, we find $|\nabla_{S_N}\varphi(x)|^2=(4/N^2)\big(\sum_iq_i^2x_i^2-N\varphi(x)^2\big)$, which is the first formula after division by $\varphi(x)^2$.
The second follows from $X_i(t)^2=NZ_i(t)/\mathcal A_t$.

\begin{theorem}[Exponential moments of $\int_0^T\Gamma(\log\varphi)(X_s)\,ds$]\label{iw-chemical-occupation}
Fix $C_T>0$ and $\lambda>0$.
There exist $M_1$, depending only on $K$, $C_T$, and $\lambda$, and $C$, depending only on $K$ and $C_T$, such that every sequence satisfying \eqref{hi3-indexed-geometry} with $M\ge M_1$ and every $T\le C_Td^{-1}\log M$ satisfy
\begin{equation}\label{iw-occupation-bound}
\sup_{Y(0)\ne0}\E\exp\Big[\lambda\int_0^T\Gamma(\log\varphi)(X_s)\,ds\Big]\le\frac1{1-3\sqrt2\,\lambda\sqrt{\varepsilon_T}}\le1+C\lambda\sqrt{\frac{\log M}M},
\end{equation}
where the supremum is over deterministic initial values.
The same bound holds for every initial value $Y(0)$ independent of $B$, and hence for the diffusion generated by $L_A$ with an arbitrary initial law.
\end{theorem}

\begin{proof}
Using \eqref{eq:proc-alpha-small}, we choose $M_1$ such that $M\ge M_1$ implies $\alpha_2(T)\le1/64$, $\varepsilon_T\le1/32$, and $3\sqrt2\,\lambda\sqrt{\varepsilon_T}\le1/2$.
Let $Y(0)\ne0$ be deterministic.
The quadratic variation of $\log\mathcal W$ is, by \eqref{eq:proc-W-bracket},
\[
Q_t=\int_0^t\frac{d[\mathcal W]_s}{\mathcal W_s^2}=\int_0^t\frac8N\,\frac{\mathcal A_sV_2(s)}{\mathcal W_s^2}\,ds,
\]
and by \eqref{eq:proc-W-bounds} its density is at most $8p_N/(Nd)$; in particular, $Q_T\le8p_NT/(Nd)$ deterministically.
The process $\mathcal W$ satisfies \eqref{pr-eq:conditional-relative-variance} on $[0,T]$ with $\varepsilon=\varepsilon_T$, by \cref{lem:proc-zero-mode}.
Then \eqref{pr-eq:conditional-bracket} and \eqref{pr-eq:occupation} apply with $K=6\sqrt{2\varepsilon_T}$, and we obtain
\begin{equation}\label{iw-bracket-conditional-mean}
\E[Q_T-Q_\tau\mid\mathcal F_\tau]\le6\sqrt{2\varepsilon_T},\qquad
\E e^{\lambda Q_T/2}\le\frac1{1-\lambda K/2}=\frac1{1-3\sqrt2\,\lambda\sqrt{\varepsilon_T}} .
\end{equation}
Using \eqref{eq:proc-gamma-logF}, we obtain the exact identity
\[
\int_0^T\Gamma(\log\varphi)(X_s)\,ds=\frac{Q_T}2-\frac{4T}N,
\]
and dropping the negative term proves the first inequality in \eqref{iw-occupation-bound}.
For the second, we use $(1-x)^{-1}\le1+2x$ for $x\le1/2$ and $\sqrt{\varepsilon_T}\le\sqrt{2\alpha_2(T)}\le C\sqrt{\log M/M}$, by \eqref{eq:proc-alpha-small}.
The bound does not depend on the deterministic initial value, and the first part of \cref{lem:proc-normalization} extends it to every initial value independent of $B$.
Every initial law of $X$ arises in this way, by the second part of that lemma; for instance, one may take $Y(0)=X(0)$.
\end{proof}

\section{Initial laws equal to Bingham comparison laws}\label{sec:proc-initial}

We keep the setting of \cref{sec:proc-hot}.
For $u\ge0$, let $v_i(u)=h_i(u)/\bar h(u)$, so that $\sum_iv_i(u)=N$, and let $\mu_u=\mu_{v(u)}$ be the Gaussian law with variances $v(u)$ conditioned on $S_N$ (\cref{def:cond-finite}).
By the second part of \cref{prop:cond-bingham}, $\mu_u$ is the Bingham comparison law at time $u$ of \cref{sec:heat}, and $\mu_0=\nu_N$.
We consider the unnormalized process with the initial value
\begin{equation}\label{eq:proc-hot-initial}
Y(0)=\frac{X(0)}{\sqrt{\varphi(X(0))}},\qquad X(0)\sim\mu_u\ \text{independent of }B .
\end{equation}
Then $\mathcal W_0=\sum_iq_iX_i(0)^2/\varphi(X(0))=N$, and $\sqrt N\,Y(0)/|Y(0)|=X(0)$ since $|X(0)|^2=N$.
We see from the second part of \cref{lem:proc-normalization} that $X$ is the diffusion generated by $L_A$ with initial law $\mu_u$.
We write
\begin{equation}\label{eq:proc-center}
\mathcal H(t)=\mathcal H_{Z(0)}(t)=\sum_ih_i(t)\,Y_i(0)^2 .
\end{equation}
The martingale with backward semigroup weights $s\mapsto h(t-s)^\T Z_s$, $0\le s\le t$, is a martingale (see the proof of \cref{iw-backward-inverse}) with terminal value $\mathcal A_t$, and we have $\E[\mathcal A_t\mid Y(0)]=\mathcal H(t)$; that is, $\mathcal H(t)$ is the conditional mean of the squared norm given the initial state.
The following lemma compares $\mathcal H(t)$ with its deterministic counterpart $N\bar h(u+t)$ simultaneously for all $t\ge0$, with one random constant.

\begin{lemma}[Uniform-in-time comparison of the initial quadratic forms]\label{iw-early-pin-simultaneous-centers}\label{hmr-all-pin-centers}
For every $r>0$ there exist $M_2$ and $C_r$, depending only on $r$ and $K$, such that the following holds for every sequence satisfying \eqref{hi3-indexed-geometry} with $M\ge M_2$ and every $u\ge0$.
With the initial value \eqref{eq:proc-hot-initial}, there exists a random variable $C_{\mathrm{init}}\ge1$, measurable with respect to $X(0)$, with $\E C_{\mathrm{init}}^r\le C_r$ and such that simultaneously for all $t\ge0$,
\begin{equation}\label{iw-early-pin-heat-center-bound}
C_{\mathrm{init}}^{-1}\le\frac{\mathcal H(t)}{N\bar h(u+t)}\le C_{\mathrm{init}} .
\end{equation}
\aliaslabel{hmr-all-pin-center-bound}{iw-early-pin-heat-center-bound}%
\end{lemma}

The point of the lemma is that one random constant serves for all future times.
The proof uses one comparison of the initial law with independent Gaussian variables on each of two sets of coordinates, together with Abel summation; it involves no union bound over times.

\begin{proof}
The proof has four steps.

\paragraph{Step 1: the weights carry no macroscopic fraction.}
Let $\zeta_i=X_i(0)/\sqrt{v_i(u)}$ be the standardized coordinates of $X(0)$.
For $t\ge0$, define the weight sequences
\[
w_i(t)=h_i(t)\,v_i(u),\qquad w_i^q=q_i\,v_i(u),\qquad 1\le i\le N .
\]
Each of them is a positive nonincreasing function of $i$, since $h_i(t)$, $v_i(u)$, and $q_i$ are.
Using \eqref{eq:proc-hot-identities}, we compute
\begin{equation}\label{eq:proc-row-sums}
\sum_iw_i(t)=\frac{N\bar h(u+t)}{\bar h(u)},\qquad\sum_iw_i^q=\frac N{\bar h(u)},\qquad\sum_iv_i(u)^2=\frac{N\bar h(2u)}{\bar h(u)^2} .
\end{equation}
By \eqref{eq:proc-hot-heat} with $p_1=d$, we have $h_1(t)\le C_{\mathrm h}\mathsf a(t)(1+t)/(1+dt)\le4C_{\mathrm h}\mathsf a(t)^{-1}$, where we used that $\mathsf a(t)^2(1+t)\le2(d(1+t)+1)\le4(1+dt)$ for $d\le1$.
Using $\mathsf a\ge\sqrt d$ and $\bar h\ge C_{\mathrm h}^{-1}\mathsf a$, we find
\[
\frac{w_1(t)}{\sum_iw_i(t)}=\frac{h_1(t)h_1(u)}{N\bar h(u+t)}\le\frac{C}{N\mathsf a(t)\mathsf a(u)\mathsf a(u+t)}\le\frac CM,\qquad
\frac{w^q_1}{\sum_iw^q_i}=\frac{h_1(u)}{Nd}\le\frac{C}{Nd\mathsf a(u)}\le\frac CM,
\]
and similarly $v_1(u)^2/\sum_iv_i(u)^2=h_1(u)^2/(N\bar h(2u))\le C/M$.
Fix $C_*\ge1$, depending only on $K$, such that each of these three fractions is at most $C_*/M$, for all $t,u\ge0$.
In the notation \eqref{gp-standardization} of \cref{sec:conditioning}, the last bound gives $\eta_{v(u)}^2\le C_*/(2M)$.

\paragraph{Step 2: two blocks of coordinates.}
Let $I_1$ and $I_2$ be the sets of odd and of even indices.
For a positive nonincreasing weight sequence $x$, the alternating sum $x_1-x_2+x_3-\cdots$ lies in $[0,x_1]$, so $\sum_{I_1}x$ and $\sum_{I_2}x$ both lie in $[\frac12(\sum_ix_i-x_1),\frac12(\sum_ix_i+x_1)]$.
Applied to the three weight sequences of Step~1, this shows that for $M\ge3C_*$, each block carries between $1/3$ and $2/3$ of the sum of each of them, and that the maximal entry of $w(t)$ or $w^q$ on a block is at most $3C_*/M$ times the sum of that weight sequence over the block.
In particular, the fraction $h_{I_b}=\sum_{i\in I_b}v_i(u)^2/\sum_iv_i(u)^2$ of the variance of the radial constraint carried by the block $I_b$ is at most $2/3$, for $b=1,2$.
By the second part of \cref{gp-growing-head} with $\epsilon=1/3$, for $M$ large enough that $\eta_{v(u)}\le\eta(1/3)$, the law of $(\zeta_i)_{i\in I_b}$ under $\mu_u$ has a density with respect to the standard Gaussian measure on $\R^{I_b}$ that is bounded by a universal constant $C_{1/3}$.

\paragraph{Step 3: prefix sums.}
Fix $b\in\{1,2\}$, enumerate $I_b$ in increasing order as $j_1<j_2<\cdots<j_n$, and let $\Sigma_k=\sum_{l\le k}\zeta_{j_l}^2$.
Let $m_0=\lfloor M/(24C_*)\rfloor$; since $M\le N$, we have $m_0\le n$.
We define
\[
\underline s_b=\min_{m_0\le k\le n}\frac{\Sigma_k}k,\qquad \overline s_b=\max_{m_0\le k\le n}\frac{\Sigma_k}k .
\]
Under independent standard Gaussian variables, $\Sigma_k$ has the chi-squared distribution with $k$ degrees of freedom, and Chernoff's bound yields $\PP(\Sigma_k\le kx)\le(xe^{1-x})^{k/2}\le(ex)^{k/2}$ for $x\le1$, and $\PP(\Sigma_k\ge kx)\le e^{-kx/4}2^{k/2}\le e^{-kx/8}$ for $x\ge8$.
Summing over $k\ge m_0$, we obtain
\[
\PP(\underline s_b<x)\le2(ex)^{m_0/2}\quad\Big(0<x\le\frac1{4e}\Big),\qquad
\PP(\overline s_b>x)\le2e^{-m_0x/8}\quad(x\ge8).
\]
Integrating these tails, we find that for every $r>0$ there exists $C_r$ such that $\E\underline s_b^{-r}+\E\overline s_b^{\,r}\le C_r$ whenever $m_0\ge2r+2$.
Using the density bound of Step~2, we find that the same bounds hold under $\mu_u$, with $C_r$ replaced by $C_{1/3}C_r$.

Let $x$ be one of the weight sequences $w(t)$ or $w^q$, restricted to $I_b$ and written as $x_{j_1}\ge\dots\ge x_{j_n}$, and set $x_{j_{n+1}}=0$.
Abel summation gives
\[
\sum_{l=1}^nx_{j_l}\zeta_{j_l}^2=\sum_{k=1}^n(x_{j_k}-x_{j_{k+1}})\,\Sigma_k .
\]
The coefficients $x_{j_k}-x_{j_{k+1}}$ are nonnegative. We also have $\sum_k(x_{j_k}-x_{j_{k+1}})k=\sum_lx_{j_l}$ and $\sum_{k<m_0}(x_{j_k}-x_{j_{k+1}})k\le m_0\max_lx_{j_l}$.
For the lower bound, we use $\Sigma_k\ge0$ for $k<m_0$ and $\Sigma_k\ge k\underline s_b$ for $k\ge m_0$, which gives at least $\underline s_b(\sum_lx_{j_l}-m_0\max_lx_{j_l})$.
For the upper bound, we use $\Sigma_k\le\Sigma_{m_0}\le m_0\overline s_b$ for $k<m_0$ and $\Sigma_k\le k\overline s_b$ for $k\ge m_0$, which gives at most $\overline s_b(\sum_lx_{j_l}+m_0\max_lx_{j_l})$.
Since $m_0\max_lx_{j_l}\le\frac{M}{24C_*}\cdot\frac{3C_*}M\sum_lx_{j_l}=\frac18\sum_lx_{j_l}$ by Step~2, we conclude that
\begin{equation}\label{eq:proc-abel}
\frac78\,\underline s_b\sum_{i\in I_b}x_i\le\sum_{i\in I_b}x_i\zeta_i^2\le\frac98\,\overline s_b\sum_{i\in I_b}x_i .
\end{equation}

\paragraph{Step 4: conclusion.}
Let $\mathcal S=1+\underline s_1^{-1}+\overline s_1+\overline s_2$.
Using the lower bound in \eqref{eq:proc-abel} on $I_1$, the upper bounds on both blocks, and the fact that $I_1$ carries at least a third of each weight sequence, we find that simultaneously for every weight sequence $x$ among $w(t)$, $t\ge0$, and $w^q$,
\[
\frac7{24}\,\mathcal S^{-1}\sum_ix_i\le\sum_ix_i\zeta_i^2\le\frac98\,\mathcal S\sum_ix_i .
\]
No independence between the two blocks is needed.
Since $X_i(0)^2=v_i(u)\zeta_i^2$ and $\varphi(X(0))=N^{-1}\sum_iw^q_i\zeta_i^2$, we have exactly
\[
\mathcal H(t)=\frac{\sum_ih_i(t)X_i(0)^2}{\varphi(X(0))}=N\,\frac{\sum_iw_i(t)\zeta_i^2}{\sum_iw^q_i\zeta_i^2},
\]
and by \eqref{eq:proc-row-sums}, $\sum_iw_i(t)/\sum_iw_i^q=\bar h(u+t)$.
This implies \eqref{iw-early-pin-heat-center-bound} with $C_{\mathrm{init}}=\frac{27}7\mathcal S^2$.
By Step~3 and the elementary inequality $(\sum_{l=1}^4x_l)^{2r}\le4^{2r}\sum_lx_l^{2r}$, we have $\E C_{\mathrm{init}}^r\le C_r$ for $M\ge M_2(r)$.
All constants depend only on $r$ and $K$, and not on $u$, $N$, or $d$.
\end{proof}

\begin{corollary}[Fixed-time moments for Bingham comparison initial laws]\label{iw-early-pin-actual-fixed-time}
For every $r>0$ and $C_T>0$, there exist $M_3$ and $C_r$, depending only on $r$, $C_T$, and $K$, such that the following holds for every sequence satisfying \eqref{hi3-indexed-geometry} with $M\ge M_3$, every $u\ge0$, and every $0\le t\le C_Td^{-1}\log M$.
With the initial value \eqref{eq:proc-hot-initial},
\begin{equation}\label{iw-source-fixed-radius-moments}
\E\Big(\frac{\mathcal A_t}{N\bar h(u+t)}\Big)^r+\E\Big(\frac{N\bar h(u+t)}{\mathcal A_t}\Big)^r\le C_r .
\end{equation}
For the diffusion $X$ with initial law $\mu_u$,
\begin{equation}\label{iw-source-fixed-chemical-moments}
\E\big[\big(\varphi(X_t)\bar h(u+t)\big)^r\big]+\E\big[\big(\varphi(X_t)\bar h(u+t)\big)^{-r}\big]\le C_r,\qquad
\E\big[\big(\vartheta\varphi(X_t)\big)^r\big]\le C_r .
\end{equation}
These are bounds at each fixed time, uniform in the time; a bound for the expectation of the supremum over $t$ is proved in \cref{hmr-main}.
\end{corollary}

\begin{proof}
Let $T=C_Td^{-1}\log M$.
By H\"older's inequality, it suffices to treat integer $r\ge2$.
Using \eqref{eq:proc-alpha-small}, we choose $M_3\ge M_2(2r)$ so that $\alpha_{2r}(T)\le1/2$ and $2^{2r}\cdot4\varepsilon_T\le1/2$; note that $\alpha_k(T)$ increases with $k$.
We condition on $Y(0)$, which is independent of $B$.
By the conditional form of \eqref{iw-positive-bound} at $\tau=0$ with $u=0$, and by the last assertion of \cref{iw-backward-inverse}, we have
\[
\E\big[\mathcal A_t^r\,\big|\,Y(0)\big]\le2\,\mathcal H(t)^r,\qquad\E\big[\mathcal A_t^{-r}\,\big|\,Y(0)\big]\le2^{r+1}\mathcal H(t)^{-r}.
\]
By \eqref{iw-early-pin-heat-center-bound}, $\mathcal H(t)^{\pm r}\le C_{\mathrm{init}}^r(N\bar h(u+t))^{\pm r}$, and taking expectations, we obtain \eqref{iw-source-fixed-radius-moments}.
Next, we have $\varphi(X_t)\bar h(u+t)=(\mathcal W_t/N)\cdot N\bar h(u+t)/\mathcal A_t$ by \eqref{eq:proc-W}.
Since $\mathcal W_0=N$, \cref{iw-w-inverse} and \eqref{iw-w-positive} bound $\E(\mathcal W_t/N)^{\pm2r}$, and the first bound in \eqref{iw-source-fixed-chemical-moments} follows from the Cauchy--Schwarz inequality and \eqref{iw-source-fixed-radius-moments} at order $2r$.
Finally, $\bar h(u+t)\ge\vartheta$ by \eqref{eq:proc-hot-identities}. Thus $\vartheta\varphi(X_t)\le\varphi(X_t)\bar h(u+t)$ pointwise, and the last bound follows.
\end{proof}

\section{The maximal inverse of the squared norm}\label{sec:proc-maximal}\label{hmr-section}

We keep the setting of \cref{sec:proc-initial}: the precisions satisfy \eqref{hi3-indexed-geometry}, $u\ge0$, and the initial value is \eqref{eq:proc-hot-initial}.
Fix $C_T>0$ and let $T_*=C_Td^{-1}\log M$.
In this section, constants depend only on $K$, $C_T$, and the indicated moment orders, and the lower bounds for $M$ depend on the same quantities.

\begin{theorem}[Maximal inverse moments of the squared norm]\label{hmr-main}
For every $r>0$, there exist $M_4$ and $C_r$, depending only on $r$, $C_T$, and $K$, such that for every sequence satisfying \eqref{hi3-indexed-geometry} with $M\ge M_4$ and every $u\ge0$,
\begin{equation}\label{hmr-maximal-inverse}
\E\Big[\sup_{0\le t\le T_*}\Big(\frac{\mathcal H(t)}{\mathcal A_t}\Big)^r\Big]\le C_r,\qquad
\E\Big[\sup_{0\le t\le T_*}\Big(\frac{N\bar h(u+t)}{\mathcal A_t}\Big)^r\Big]\le C_r .
\end{equation}
In particular, for the diffusion $X$ with initial law $\mu_u$,
\begin{equation}\label{hmr-source-cap}
\E\Big[\sup_{0\le t\le T_*}\big(\vartheta\varphi(X_t)\big)^r\Big]\le C_r .
\end{equation}
\end{theorem}

The proof occupies the rest of this section.
Its outline is as follows.
We write $\mathcal A_t=\mathcal H(t)+S_t$, where $S_t$ is a stochastic convolution, and bound the moments of the increments of $J_t=S_t/\mathcal H(t)$ on the blocks $[0,1]$ and $[L,2L]$, $1\le L\le T_*$ (\cref{hmr-block-holder}).
A chaining argument turns these into bounds for the H\"older norm of $J$ on each block.
Combined with the fixed-time inverse moments, this yields small-ball bounds for $\inf\mathcal A_t/\mathcal H(t)$ on each block (\cref{hmr-block-smallball}), with a factor that is summable over dyadic blocks.
A union bound over the blocks then proves \cref{hmr-main}.
Both the H\"older bound and the fixed-time inverse moments are needed.

\paragraph{Inputs.}
We collect the estimates of \cref{sec:proc-hot,sec:proc-initial} that are used below, on the doubled interval $[0,2T_*]$; doubling the interval only replaces $C_T$ by $2C_T$.
For every $r>0$, there exist $C_r$ and a lower bound for $M$ such that, for all $t\ge0$ in the first two lines and all $s,t\in[0,2T_*]$ in the last two,
\begin{align}
\bar h(t)&\asymp \mathsf a(t),\qquad h_i(t)\asymp \mathsf a(t)\,\frac{1+t}{1+p_it},\label{hmr-heat-input}\\
C_{\mathrm{init}}^{-1}&\le\frac{\mathcal H(t)}{N\bar h(u+t)}\le C_{\mathrm{init}},\label{hmr-center-input}\\
\E C_{\mathrm{init}}^r&\le C_r,\qquad\|\mathcal A_s\|_r\le C_rN\bar h(u+s),\qquad\Big\|\sup_{s\le2T_*}\frac{\mathcal W_s}N\Big\|_r\le C_r,\label{hmr-positive-input}\\
\E\Big[\Big(\frac{\mathcal H(t)}{\mathcal A_t}\Big)^r\Big]&\le C_r .\label{hmr-point-inverse-input}
\end{align}
Here \eqref{hmr-heat-input} is \eqref{eq:proc-hot-heat}, \eqref{hmr-center-input} and the first bound of \eqref{hmr-positive-input} are \cref{iw-early-pin-simultaneous-centers}, the second bound of \eqref{hmr-positive-input} is \eqref{iw-source-fixed-radius-moments}, and the third follows from \eqref{eq:proc-W-max} with $\tau=0$ and $\mathcal W_0=N$.
For \eqref{hmr-point-inverse-input}, we condition on $Y(0)$ and apply \eqref{iw-terminal-norm-inverse} at the deterministic initial state $Y(0)$; no Gaussian approximation of $\mathcal A_t$ is involved.
We also use the following bounds on the derivatives of $h$, which hold for all $t,z\ge0$ by \cref{hmr-heat-derivatives}:
\begin{equation}\label{eq:proc-heat-derivatives}
\begin{gathered}
\max_ip_ih_i(t)^2\le C(1+dt),\qquad
\max_i\sqrt{p_i}\,|h_i'(t)|\le\frac C{1+t},\\
\max_ip_i\big[h_i(t+z)-h_i(t)\big]^2\le C\log^2\Big(1+\frac z{1+t}\Big),
\end{gathered}
\end{equation}
and $|\mathcal H'(t)|\le C\mathcal H(t)/(1+t)$, which follows by summing $|h_i'(t)|\le Ch_i(t)/(1+t)$ against $Y_i(0)^2\ge0$.
Finally, we use two elementary facts about $\mathsf a$: for all $u,t\ge0$,
\begin{equation}\label{eq:proc-a-facts}
\int_0^t\mathsf a(u+v)\,dv\le2t\,\mathsf a(u+t),\qquad \mathsf a(u+v)\le\sqrt2\,\mathsf a(u+t)\quad\text{for }t/2\le v\le t .
\end{equation}
The first follows from $\int_0^t(1+u+v)^{-1/2}\,dv=2t/(\sqrt{1+u+t}+\sqrt{1+u})\le2t/\sqrt{1+u+t}$, and the second from $1+u+t\le2(1+u+v)$.

\paragraph{The stochastic convolution.}
For fixed $t$, the martingale with backward semigroup weights $s\mapsto h(t-s)^\T Z_s$, $0\le s\le t$, has initial value $\mathcal H(t)$ and terminal value $\mathcal A_t$.
It follows that
\begin{equation}\label{hmr-volterra}
\mathcal A_t=\mathcal H(t)+S_t,\qquad S_t=\sum_i\int_0^th_i(t-s)\,dM_i(s),\qquad J_t=\frac{S_t}{\mathcal H(t)},
\end{equation}
so that $\mathcal A_t/\mathcal H(t)=1+J_t$.
The random variable $\mathcal H(t)$ is $\mathcal F_0$-measurable.

\begin{lemma}[Increments of the normalized stochastic convolution]\label{hmr-block-holder}
For every $r\ge2$ there exist $C_r$ and a lower bound for $M$ such that the following holds.
Let $1\le L\le T_*$, and let $L\le s\le t\le2L$.
Then
\begin{equation}\label{hmr-block-increments}
\|J_L\|_r\le C_r\sigma_L,\qquad
\|J_t-J_s\|_r\le C_r\sigma_L\sqrt{\frac{t-s}L},\qquad
\sigma_L^2=\frac{L(1+dL)}{N\mathsf a(u+L)}\le\frac{dL+(dL)^2}M .
\end{equation}
On the initial block, for $0\le s\le t\le1$, we have $J_0=0$ and $\|J_t-J_s\|_r\le C_r\sigma_*\sqrt{t-s}$, with $\sigma_*^2=[N\mathsf a(u+1)]^{-1}\le d/M$.
After the linear change of time that maps the block to $[0,1]$, let $\mathcal K$ be the sum of the supremum of $|J|$ and the $1/4$-H\"older seminorm of $J$ on $[0,1]$.
For every $r>4$,
\begin{equation}\label{hmr-holder-moment}
\|\mathcal K\|_r\le C_r\sigma_L\quad\text{on }[L,2L],\qquad \|\mathcal K\|_r\le C_r\sigma_*\quad\text{on }[0,1].
\end{equation}
\end{lemma}

The restriction $L\le T_*$ is necessary: the moment inputs above hold only on $[0,2T_*]$, and the bounds \eqref{hmr-block-increments} fail for large $L$ at fixed $N$ and $d$.
Indeed, we have $\mathcal A_tV_2(t)\ge\mathcal W_t^2$ by the Cauchy--Schwarz inequality, and \eqref{eq:proc-W-bracket} implies that $\E\mathcal W_t^2\ge N^2e^{8t/N}$; thus $\|J_t\|_2$ grows exponentially in $t/N$. Moreover, since $\log\mathcal W$ has quadratic variation at least $8t/N$, the martingale $\mathcal W_t$ tends to zero almost surely, so that $\mathcal A_t/\mathcal H(t)\to0$.

\begin{proof}
We begin with a general bound.
Let $\omega_i(v)$ be deterministic functions, and let $\mathcal N_t=\sum_i\int_0^t\omega_i(v)\,dM_i(v)$.
Its quadratic variation is $\frac8N\int_0^t\mathcal A_v\sum_i\omega_i(v)^2Z_i(v)\,dv$, and $\sum_i\omega_i^2Z_i=\sum_i(p_i\omega_i^2)q_iZ_i\le(\max_ip_i\omega_i^2)\,\mathcal W$.
By the Burkholder--Davis--Gundy inequality \cite[Theorem~IV.4.1]{RevuzYor1999} and Minkowski's inequality in $L^{r/2}$, for $r\ge2$,
\begin{equation}\label{eq:proc-bdg}
\|\mathcal N_t\|_r^2\le\frac{C_r}N\int_0^t\max_ip_i\omega_i(v)^2\,\|\mathcal A_v\mathcal W_v\|_{r/2}\,dv\le C_rN\int_0^t\max_ip_i\omega_i(v)^2\,\mathsf a(u+v)\,dv,
\end{equation}
where in the last step we used $\|\mathcal A_v\mathcal W_v\|_{r/2}\le\|\mathcal A_v\|_r\|\mathcal W_v\|_r\le C_rN^2\mathsf a(u+v)$, by \eqref{hmr-heat-input} and \eqref{hmr-positive-input}.

\paragraph{Pointwise bound.}
With $\omega_i(v)=h_i(t-v)$, the first bound in \eqref{eq:proc-heat-derivatives} and \eqref{eq:proc-a-facts} give
\begin{equation}\label{hmr-noise-point}
\|S_t\|_r^2\le C_rN\int_0^t\mathsf a(u+v)\big(1+d(t-v)\big)\,dv\le C_rN\,\mathsf a(u+t)\,t(1+dt),\qquad 0\le t\le2T_* .
\end{equation}

\paragraph{Increments on $[L,2L]$.}
Let $L\le s\le t\le2L$ and $z=t-s$, so that $z\le L\le s$.
We split $S_t-S_s$ into an old part, the integral over $[0,s]$ with $\omega_i(v)=h_i(t-v)-h_i(s-v)$, and a fresh part, the integral over $[s,t]$ with $\omega_i(v)=h_i(t-v)$.
Using \eqref{eq:proc-bdg} and \eqref{eq:proc-heat-derivatives}, we find that the squared $L^r$ norm of $S_t-S_s$ is at most a constant times
\[
N\int_0^s\mathsf a(u+v)\log^2\Big(1+\frac z{1+s-v}\Big)\,dv+N\int_s^t\mathsf a(u+v)\big(1+d(t-v)\big)\,dv .
\]
We bound the three integrals separately.
For $v\le s/2$, the logarithm is at most $z/(1+s-v)\le2z/(1+s)$, and by \eqref{eq:proc-a-facts}, $\int_0^{s/2}\mathsf a(u+v)\,dv\le s\,\mathsf a(u+s/2)\le\sqrt2\,s\,\mathsf a(u+s)$; hence the integral over $[0,s/2]$ is at most $C\mathsf a(u+s)z^2/(1+s)\le C\mathsf a(u+s)z$, where we used $z\le s$.
For $s/2\le v\le s$, we use $\mathsf a(u+v)\le\sqrt2\mathsf a(u+s)$ and
\begin{equation}\label{eq:proc-log-kernel}
\int_0^\infty\log^2\Big(1+\frac z{1+w}\Big)\,dw\le4z .
\end{equation}
To prove \eqref{eq:proc-log-kernel}, write the logarithm as $\int_0^z(1+w+x)^{-1}\,dx$; Minkowski's inequality in $L^2(dw)$ bounds its norm by $\int_0^z(1+x)^{-1/2}\,dx\le2\sqrt z$.
For the fresh part, $\mathsf a(u+v)\le \mathsf a(u+s)$ and $\int_s^t(1+d(t-v))\,dv\le z+dz^2$.
Altogether,
\begin{equation}\label{hmr-noise-increment}
\|S_t-S_s\|_r^2\le C_rN\,\mathsf a(u+s)\,(z+dz^2) .
\end{equation}
Next, we divide by $\mathcal H$.
We write
\[
J_t-J_s=\frac{S_t-S_s}{\mathcal H(t)}+J_s\Big(\frac{\mathcal H(s)}{\mathcal H(t)}-1\Big).
\]
Using H\"older's inequality and \eqref{hmr-center-input}, we find $\|(S_t-S_s)/\mathcal H(t)\|_r\le\|C_{\mathrm{init}}\|_{2r}\|S_t-S_s\|_{2r}/(N\bar h(u+t))$.
On the block, $\mathsf a(u+L)/\sqrt2\le \mathsf a(u+t)\le \mathsf a(u+s)\le \mathsf a(u+L)$, and $z+dz^2\le z(1+dL)$.
Together with \eqref{hmr-noise-increment} and \eqref{hmr-heat-input}, this gives
\[
\Big\|\frac{S_t-S_s}{\mathcal H(t)}\Big\|_r\le C_r\Big(\frac{z(1+dL)}{N\mathsf a(u+L)}\Big)^{1/2}=C_r\sigma_L\sqrt{\frac zL} .
\]
In the same way, we find from \eqref{hmr-noise-point} that $\|J_s\|_r\le C_r(s(1+ds)/(N\mathsf a(u+s)))^{1/2}\le C_r\sigma_L$ for $s\in[L,2L]$, which contains the bound on $\|J_L\|_r$.
The bound $|\mathcal H'|\le C\mathcal H/(1+t)$ gives $|\log\mathcal H(t)-\log\mathcal H(s)|\le Cz/L\le C$, and hence $|\mathcal H(s)/\mathcal H(t)-1|\le C'z/L\le C'\sqrt{z/L}$.
This proves \eqref{hmr-block-increments}.
The bound on $\sigma_L^2$ follows from $\mathsf a(u+L)\ge\sqrt d$ and $N\sqrt d=M/d$.

\paragraph{The initial block.}
For $0\le s\le t\le1$ and $z=t-s$, the second bound in \eqref{eq:proc-heat-derivatives} implies that $p_i[h_i(t-v)-h_i(s-v)]^2\le Cz^2$, and the first gives $p_ih_i(t-v)^2\le C$.
For $v\le1$, we have $\mathsf a(u+v)\le \mathsf a(u)\le\sqrt2\mathsf a(u+1)$, and \eqref{eq:proc-bdg} yields $\|S_t-S_s\|_r^2\le C_rN\mathsf a(u+1)(z^2+z)$ and $\|S_t\|_r^2\le C_rN\mathsf a(u+1)$.
Dividing by $\mathcal H(t)\ge C_{\mathrm{init}}^{-1}N\bar h(u+t)\ge c_1C_{\mathrm{init}}^{-1}N\mathsf a(u+1)$, with $c_1>0$ depending only on $K$, as before, and using $|\mathcal H'|\le C\mathcal H$, we have $\|J_t-J_s\|_r\le C_r\sigma_*\sqrt z$.
Also $J_0=0$, since $S_0=0$, and $\sigma_*^2\le(N\sqrt d)^{-1}=d/M$.

\paragraph{H\"older norms.}
We use the dyadic proof of Kolmogorov's continuity criterion, keeping its moment bound; see \cite[Theorem~I.2.1 and its proof, pp.~26--28]{RevuzYor1999}.
Let $\tilde J$ be $J$ on one of the blocks after the linear change of time to $[0,1]$, and let $\sigma$ be the corresponding $\sigma_L$ or $\sigma_*$.
The bounds above give $\|\tilde J(\theta')-\tilde J(\theta)\|_r\le C_r\sigma|\theta'-\theta|^{1/2}$ and $\|\tilde J(0)\|_r\le C_r\sigma$.
For $n\ge0$, let $\Delta_n=\max_{0\le k<2^n}|\tilde J((k+1)2^{-n})-\tilde J(k2^{-n})|$.
Bounding the maximum by the $\ell^r$ sum of its $2^n$ terms, we find $\|\Delta_n\|_r\le C_r\sigma2^{n(1/r-1/2)}$. For $r>4$, it follows that
\[
\Big\|\sum_{n\ge0}2^{n/4}\Delta_n\Big\|_r\le C_r\sigma\sum_{n\ge0}2^{n(1/r-1/4)}\le C_r\sigma .
\]
Let $\theta<\theta'$ be dyadic points in $[0,1]$ with $2^{-n-1}<\theta'-\theta\le2^{-n}$.
Approximating $\theta$ and $\theta'$ by their dyadic expansions, as in the proof of Kolmogorov's continuity criterion, we have $|\tilde J(\theta')-\tilde J(\theta)|\le2\sum_{k\ge n}\Delta_k\le2^{5/4}(\theta'-\theta)^{1/4}\sum_{k\ge0}2^{k/4}\Delta_k$.
By continuity of $\tilde J$, this bound extends to all $\theta,\theta'\in[0,1]$, and the $1/4$-H\"older seminorm of $\tilde J$ is at most $2^{5/4}\sum_k2^{k/4}\Delta_k$.
The supremum of $|\tilde J|$ is at most $|\tilde J(0)|$ plus this seminorm, which proves \eqref{hmr-holder-moment}.
\end{proof}

\begin{lemma}[Small values of the normalized squared norm on a block]\label{hmr-block-smallball}
Let $1\le L\le T_*$, let $\iota_L=\inf_{L\le t\le2L}\mathcal A_t/\mathcal H(t)$, and let $\iota_*=\inf_{0\le t\le1}\mathcal A_t/\mathcal H(t)$.
For every $\gamma>0$ and $r>4$, there exist constants $C_\gamma$, $C_{\gamma,r}$ and a lower bound for $M$ such that for $0<x\le1/2$,
\begin{equation}\label{hmr-block-smallball-bound}
\PP(\iota_L\le x)\le C_\gamma x^\gamma,\qquad
\PP(\iota_L\le x)\le C_{\gamma,r}\,x^{\gamma/2}\sigma_L^{r/2},
\end{equation}
and the same bounds hold for $\iota_*$ with $\sigma_*$ in place of $\sigma_L$.
\end{lemma}

\begin{proof}
Let $\mathsf b_t=\mathcal A_t/\mathcal H(t)=1+J_t$ on the block, after the change of time to $[0,1]$.
For $L\le T_*$, we have $\sigma_L^2\le(C_T\log M+C_T^2\log^2M)/M$ by \eqref{hmr-block-increments}, and for $M$ large every $\sigma_L$ and $\sigma_*$ is at most one.
By \eqref{hmr-holder-moment}, every moment of order greater than $4$ of the $1/4$-H\"older seminorm of $\mathsf b$, which equals that of $J$, is bounded by a constant.
We choose deterministic grid points in $[0,1]$ with spacing at most $x^8$; there are at most $2x^{-8}$ of them.
If the seminorm is at most $x^{-1}$, every point of $[0,1]$ is within $x^{-1}(x^8)^{1/4}=x$ of the value at a grid point.
The event $\{\iota_L\le x\}$ is contained in the union of the event that the seminorm exceeds $x^{-1}$ and the events that $\mathsf b\le2x$ at one of the grid points.
By Markov's inequality, the first event has probability at most $C_{\gamma'}x^{\gamma'}$ for every $\gamma'>4$. We take $\gamma'=\max(\gamma,5)$.
By \eqref{hmr-point-inverse-input} with order $\gamma+9$, each grid event has probability at most $C(2x)^{\gamma+9}$, and the union over the grid contributes at most $2x^{-8}C(2x)^{\gamma+9}\le C'x^{\gamma}$.
This proves the first bound.
For the second, we have $\{\iota_L\le1/2\}\subset\{\sup|J|\ge1/2\}$, since $\mathsf b=1+J$, and \eqref{hmr-holder-moment} and Markov's inequality imply that $\PP(\iota_L\le1/2)\le2^r\E\mathcal K^r\le C_r\sigma_L^r$.
For $x\le1/2$, the probability $\PP(\iota_L\le x)$ is at most the minimum of $C_\gamma x^\gamma$ and $C_r\sigma_L^r$, which is at most their geometric mean.
The initial block is treated in the same way, with $\mathsf b_0=1$.
\end{proof}

\begin{proof}[Proof of \cref{hmr-main}]
We take $M$ large enough that $T_*\ge1$ and that all the preceding lemmas apply with the finitely many moment orders used below.
Cover $[0,T_*]$ by $[0,1]$ and the dyadic blocks $[2^j,2^{j+1}]$, $0\le j\le j_*$, where $2^{j_*}\le T_*<2^{j_*+1}$.
Every block lies in $[0,2T_*]$, and every $L=2^j$ satisfies $1\le L\le T_*$; thus \cref{hmr-block-holder,hmr-block-smallball} apply.
For $r>4$, the noise scales satisfy
\begin{equation}\label{hmr-summable-scales}
\sigma_*^{r/2}+\sum_{j=0}^{j_*}\sigma_{2^j}^{r/2}\le C_r\Big(\frac{1+(dT_*)^2}M\Big)^{r/4}\le C_r\Big(\frac{1+\log^2M}M\Big)^{r/4} .
\end{equation}
Indeed, by \eqref{hmr-block-increments}, $\sigma_{2^j}^{r/2}\le C_r[(d2^j)^{r/4}+(d2^j)^{r/2}]M^{-r/4}$, and the two geometric sums over $j\le j_*$ are bounded by constants times their last terms, which are at most $C_r(dT_*)^{r/4}$ and $C_r(dT_*)^{r/2}$; the initial term is at most $(d/M)^{r/4}$, and $dT_*=C_T\log M$.
In particular, the number of blocks does not enter, and no factor depending on $\log(1/d)$ appears.

Let $\iota=\inf_{0\le t\le T_*}\mathcal A_t/\mathcal H(t)$.
Fix $r'>0$, and apply the second bound of \eqref{hmr-block-smallball-bound} on every block with $\gamma=2r'+2$ and $r=8$.
By \eqref{hmr-summable-scales} and a union bound, for $0<x\le1/2$,
\[
\PP(\iota\le x)\le C\,x^{r'+1}\Big(\frac{1+\log^2M}M\Big)^2 .
\]
Integrating this tail bound, we find
\[
\E\iota^{-r'}\le2^{r'}+\int_2^\infty r'y^{r'-1}\,\PP(\iota\le1/y)\,dy\le2^{r'}+C\Big(\frac{1+\log^2M}M\Big)^2\le C_{r'} ,
\]
which is the first bound in \eqref{hmr-maximal-inverse}.
For the second, we have $\sup_{t\le T_*}N\bar h(u+t)/\mathcal A_t\le C_{\mathrm{init}}\,\iota^{-1}$ by \eqref{hmr-center-input}, and the claim follows from the Cauchy--Schwarz inequality, the first bound at order $2r'$, and \eqref{hmr-positive-input}.

Finally, by \eqref{eq:proc-W}, we have the exact identity
\[
\vartheta\varphi(X_t)=\frac{\mathcal W_t}N\cdot\frac{N\bar h(u+t)}{\mathcal H(t)}\cdot\frac{\mathcal H(t)}{\mathcal A_t}\cdot\frac\vartheta{\bar h(u+t)} .
\]
The last factor is at most one, since $\bar h(u+t)\ge\vartheta$ by \eqref{eq:proc-hot-identities}.
Hence $\sup_{t\le T_*}\vartheta\varphi(X_t)\le\big(\sup_{t\le T_*}\mathcal W_t/N\big)\,C_{\mathrm{init}}\,\iota^{-1}$, and H\"older's inequality with three factors, together with \eqref{hmr-positive-input} and the first bound in \eqref{hmr-maximal-inverse}, proves \eqref{hmr-source-cap}.
The laws and times in this argument are those of the diffusion with initial law $\mu_u$, for every $u\ge0$, including $u=0$, where $\mu_0=\nu_N$.
\end{proof}

\section{A Feynman--Kac bound for a weighted gradient}\label{sec:proc-fk}

Let $A$ be a real symmetric matrix with eigenvalues $\alpha_1\ge\dots\ge\alpha_N$, Lagrange multiplier $z$, and smallest precision $d=z-\alpha_1$ (\cref{def:model-multiplier}).
As in \cref{sec:inequalities}, let $\varphi(x)=x^\T(zI-A)^{-1}x/N$; in eigencoordinates, this is the quadratic form \eqref{eq:proc-F}.
We write $\Gamma(f_1,f_2)=\nabla_{S_N}f_1\cdot\nabla_{S_N}f_2$, $\Gamma(f)=\Gamma(f,f)$, and
\[
\Gamma_{\varphi,2}(f)=\frac12\Big\{L_A\big(\varphi\Gamma(f)\big)-2\varphi\,\Gamma(f,L_Af)\Big\}.
\]
This is a weighted version of the iterated carr\'e du champ; note that $\varphi\Gamma$ is not, in general, the carr\'e du champ of $L_A$.
Let $g=\nabla_{S_N}f$, let $a=\nabla_{S_N}\log\varphi$, and let $\nabla_S^2f$ be the tangential Hessian of $f$, as in \cref{sgl-ambient-bochner}.
By \eqref{sgl-canonical-weighted-identity}, for every smooth $f$ on $S_N$,
\begin{equation}\label{eq:proc-weighted-bochner}
\Gamma_{\varphi,2}(f)=\varphi\Big\{\|\nabla_S^2f\|_{\mathrm{HS}}^2+2\,\nabla_S^2f(a,g)+g^\T\Big[(zI-A)-\frac2NI\Big]g\Big\},
\end{equation}
where $\nabla_S^2f(a,g)=a^\T(\nabla_S^2f)g$.

\begin{lemma}[A Feynman--Kac bound for the weighted gradient]\label{hfk-pointwise-fk}
Let $\bar r=d-2/N$.
For every smooth function $f$ on $S_N$, every $x\in S_N$, and every $t\ge0$,
\begin{equation}\label{hfk-fk-gradient}
\varphi(x)\,\Gamma(P_t^Af)(x)\le e^{-2\bar rt}\,\E_x\Big[\exp\Big(2\int_0^t\Gamma(\log\varphi)(X_s)\,ds\Big)\varphi(X_t)\,\Gamma(f)(X_t)\Big],
\end{equation}
where $X$ is the diffusion generated by $L_A$ started at $x$.
\end{lemma}

The inequality holds whatever the sign of $\bar r$.
In \cref{sec:hot-meso}, the exponential factor in \eqref{hfk-fk-gradient} is controlled by \cref{iw-chemical-occupation}.

\begin{proof}
We begin with a pointwise lower bound for $\Gamma_{\varphi,2}$.
For a symmetric matrix $\mathsf H$ and vectors $b,v$, the Cauchy--Schwarz inequality gives $2|\mathsf H(b,v)|\le2\|\mathsf H\|_{\mathrm{HS}}|b||v|\le\|\mathsf H\|_{\mathrm{HS}}^2+|b|^2|v|^2$.
With $\mathsf H=\nabla_S^2f$, $b=a$, and $v=g$, we have $|b|^2=\Gamma(\log\varphi)$ and $|v|^2=\Gamma(f)$.
The eigenvalues of $zI-A$ are at least $d$, and by \eqref{eq:proc-weighted-bochner}, we obtain
\begin{equation}\label{eq:proc-gamma2-lower}
\Gamma_{\varphi,2}(f)\ge\big(\bar r-\Gamma(\log\varphi)\big)\,\varphi\,\Gamma(f).
\end{equation}

Since $L_A$ is an elliptic operator with smooth coefficients on the compact manifold $S_N$, the function $(t,x)\mapsto P^A_tf(x)$ is smooth on $[0,\infty)\times S_N$ for smooth $f$, and so is $\phi(t,x)=\varphi(x)\Gamma(P^A_tf)(x)$.
Using $\partial_tP^A_tf=L_AP^A_tf$, the definition of $\Gamma_{\varphi,2}$, and \eqref{eq:proc-gamma2-lower}, we find
\[
(\partial_t-L_A)\phi=2\varphi\,\Gamma(P^A_tf,L_AP^A_tf)-L_A\big(\varphi\Gamma(P^A_tf)\big)=-2\Gamma_{\varphi,2}(P^A_tf)\le\mathcal V\phi,
\]
where $\mathcal V=2\Gamma(\log\varphi)-2\bar r$ is smooth and bounded on $S_N$.
Fix $t>0$ and $x\in S_N$, let $X$ be the diffusion generated by $L_A$ started at $x$, and let
\[
\Upsilon_s=\exp\Big(\int_0^s\mathcal V(X_v)\,dv\Big)\,\phi(t-s,X_s),\qquad 0\le s\le t .
\]
By It\^o's formula for \eqref{eq:model-sde} with $cW_N$ replaced by $A$, whose generator is $L_A$ by the calculation in \cref{sec:model-model}, the drift of $\Upsilon$ is
\[
\exp\Big(\int_0^s\mathcal V(X_v)\,dv\Big)\big(\mathcal V\phi-\partial_t\phi+L_A\phi\big)(t-s,X_s)\ge0,
\]
and its martingale part is a stochastic integral with a bounded integrand.
Thus $\Upsilon$ is a submartingale, and $\phi(t,x)=\Upsilon_0\le\E\Upsilon_t$, which is \eqref{hfk-fk-gradient}.
This is the Feynman--Kac argument; see \cite[Proposition~VIII.3.10, pp.~358--359]{RevuzYor1999} for the generator identity underlying it, after a constant shift of the bounded potential.
\end{proof}

%% file: sections/11-scores.tex
\chapter{Score bounds, smoothing, and conditional relative entropy}\label{sec:scores}

In this section, we collect the analytic tools that we use to prove upper bounds on the total variation distance at low temperature, in \Cref{sec:cold-fixed} (fixed $c>1$) and \Cref{sec:cold-meso} (the approach to the critical temperature from below). In both regimes, we compare the time-$t$ law with the product of a law of finitely many eigencoordinates and a Gaussian law of the remaining coordinates. The results below control the two factors and their combination.

In \Cref{sec:score-setting}, we define weak scores along rotations and record three elementary facts: the effect of a cutoff function on a score (\Cref{csh-lem:cut-score}), the total variation cost of a path weight (\Cref{lem:score-domination}), and the smoothness of weighted and killed endpoint measures (\Cref{lem:score-regularity}). \Cref{sec:score-bismut} proves a Bismut-type formula for the score over a final time interval: \Cref{csr-thm:reset} bounds the moments of the derivative along a rotation of the logarithm of the density of a weighted endpoint law, using only the final time interval, and \Cref{csr-cor:cold-scale} specializes it to the time scale $a_2^{-1}$. In \Cref{sec:score-smoothing}, we show that weak convergence of finite-dimensional laws implies convergence in total variation when nearby laws have bounded Fisher information (\Cref{csh-thm:weak-to-tv}). \Cref{sec:score-coordinates} combines these results and proves total variation convergence of finitely many standardized eigencoordinates (\Cref{csh-cor:cold-head}). \Cref{sec:score-entropy} concerns the conditional relative entropy of the remaining coordinates given the first ones. It contains an exact identity for its time derivative (\Cref{prop:score-entropy-identity}), a logarithmic Sobolev inequality for it (\Cref{prop:score-conditional-lsi}), and an entropy dissipation inequality under a cutoff function adapted to the approach to the critical temperature (\Cref{cce-thm:consumer}). Finally, \Cref{ccf-lem:finite-product-closure} in \Cref{sec:score-product} combines the two factors in total variation.

Besides the conventions of \Cref{sec:model}, in particular \Cref{lem:model-tv,lem:model-symmetry}, we use only classical tools: Itô's formula, Lévy's characterization of Brownian motion, Hörmander's hypoellipticity theorem, and the Gaussian logarithmic Sobolev inequality. The special case of Girsanov's theorem that we need is proved in \Cref{sec:score-bismut}. All statements are deterministic in the coefficients of the potential. Probabilities and expectations refer only to the initial point and the driving Brownian motion. \Cref{sec:cold-fixed} uses \Cref{csr-thm:reset}, \Cref{csh-thm:weak-to-tv,csh-lem:convolution-fisher}, the results of \Cref{sec:score-coordinates,sec:score-chart-entropy,sec:score-weighted-logs,sec:score-entropy-identity}, and \Cref{ccf-lem:finite-product-closure}. \Cref{sec:cold-meso} uses \Cref{csh-cor:cold-head}, \Cref{cce-thm:consumer}, and \Cref{ccf-lem:finite-product-closure}; the hypotheses of these statements are verified there.

\section{Setting, weak scores, and weighted endpoint measures}\label{sec:score-setting}

\paragraph{The diffusion.}
Throughout this section, $a_1,\dots,a_N$ are real numbers, coordinates refer to a fixed orthonormal basis of $\R^N$, and
\begin{equation}\label{eq:score-potential}
F(x)=\sum_{k=1}^Na_kx_k^2,\qquad L=\Delta_{S_N}-\nabla_{S_N}F\cdot\nabla_{S_N}.
\end{equation}
For the model at low temperature, the coordinates are the eigencoordinates and the $a_k=c(\lambda_1-\lambda_k)/2$ are the scaled eigenvalue gaps of \eqref{eq:model-raw}. More generally, by \eqref{eq:model-shift}, the generator $L_A$ of \eqref{eq:model-general} is of the form \eqref{eq:score-potential} with $a_k=(\alpha_1-\alpha_k)/2$ in an eigenbasis of $A$. As in \eqref{eq:model-sde}, the diffusion generated by $L$ solves
\begin{equation}\label{mc-eq:sr1}
dX_s=\sqrt2\,\Pi(X_s)\,dB_s+\mathbf b(X_s)\,ds,\qquad
\mathbf b(x)=-\frac{N-1}{N}\,x-\nabla_{S_N}F(x),\qquad
\Pi(x)=I-\frac{xx^\T}{N},
\end{equation}
where $\nabla_{S_N}F(x)=\Pi(x)\nabla F(x)$. We always work on a filtered probability space with a filtration $(\mathcal F_s)_{s\ge0}$, on which $B$ is an $(\mathcal F_s)$-Brownian motion in $\R^N$ and $X$ is $(\mathcal F_s)$-adapted, with $X_0\sim\nu_N$. All process-specific statements in this chapter concern this original uniformly initialized diffusion; the statements about probability measures and weak scores are independent of a diffusion. Solutions of \eqref{mc-eq:sr1} remain on $S_N$, by the computation following \eqref{eq:model-sde}. The coefficients are smooth and may be modified outside a neighborhood of $S_N$ to become globally Lipschitz. This implies pathwise uniqueness, and that, for $u\ge0$, the path $(X_s)_{s\ge u}$ is a measurable function of $X_u$ and of the increments of $B$ after time $u$.

\paragraph{Rotations and reflections.}
For $i\ne j$, let $\Omega_{ij}=e_je_i^\T-e_ie_j^\T$ and $\mathcal R^{ij}_\vartheta=e^{\vartheta\Omega_{ij}}$, the rotation by the angle $\vartheta$ in the $(i,j)$-plane, and let $K_{ij}$ be the vector field
\[
K_{ij}\varphi(x)=\frac{d}{d\vartheta}\varphi(\mathcal R^{ij}_\vartheta x)\Big|_{\vartheta=0}=x_i\partial_j\varphi(x)-x_j\partial_i\varphi(x).
\]
It is tangent to $S_N$, and $K_{ij}x=\Omega_{ij}x$. Since each $\mathcal R^{ij}_\vartheta$ preserves $\nu_N$, differentiating $\int\varphi\circ\mathcal R^{ij}_\vartheta\,d\nu_N=\int\varphi\,d\nu_N$ at $\vartheta=0$, we obtain
\begin{equation}\label{eq:score-divergence-free}
\int_{S_N}K_{ij}\varphi\,d\nu_N=0\qquad\text{for every }\varphi\in C^1(S_N).
\end{equation}
We write $R_1(x)=(-x_1,x_2,\dots,x_N)$ for the reflection of the first coordinate, as in \Cref{lem:model-symmetry}. The equation \eqref{mc-eq:sr1} is invariant under $R_1$, because $F$ is even in $x_1$: if $X$ solves it with Brownian motion $B$, then $R_1X$ solves it with Brownian motion $R_1B$.

\paragraph{Weak scores.}
The following definition makes sense of a logarithmic derivative along a rotation without assuming that a density is differentiable or positive.

\begin{definition}[Weak score]\label{def:score-weak-score}
Let $\rho$ be a probability measure on $S_N$ with $\rho\ll\nu_N$, and let $K=K_{ij}$. A function $s\in L^1(\rho)$ is a \emph{weak $K$-score} of $\rho$ if
\begin{equation}\label{eq:score-weak-score}
\int K\varphi\,d\rho=-\int\varphi\,s\,d\rho\qquad\text{for every }\varphi\in C^\infty(S_N).
\end{equation}
We then write $s=K\log(d\rho/d\nu_N)$.
\end{definition}

A weak $K$-score is unique $\rho$-almost everywhere, because \eqref{eq:score-weak-score} determines the signed measure $s\rho$ on the smooth functions, which are dense in $C(S_N)$. Approximating a function of class $C^1$ uniformly, together with its $K$-derivative, by smooth functions, we see that \eqref{eq:score-weak-score} also holds for $\varphi\in C^1(S_N)$. If $d\rho/d\nu_N=f$ is of class $C^1$ and positive on an open set $U$, then $s=Kf/f$ almost everywhere on $U$. This follows from \eqref{eq:score-weak-score} with $\varphi$ supported in $U$ and \eqref{eq:score-divergence-free} applied to $\varphi f$. In particular, the weak score is the usual score where the latter is defined. We note that \eqref{eq:score-weak-score} is a global identity. A jump of nonzero size across a smooth hypersurface transverse to $K$ contributes a singular part to $Kf$, and therefore prevents a weak $K$-score. For this reason, the cutoff functions below are smooth.

The first lemma computes the score after multiplication by a cutoff function. For $p=1$, its hypothesis is $|K\eta|\le B\eta^{1/2}$.

\begin{lemma}[Multiplying by a cutoff function]\label{csh-lem:cut-score}
Let $\rho$ be a probability measure on $S_N$ with a weak $K$-score $s$, where $K=K_{ij}$, and let $p\ge1$ be an integer with $s\in L^{2p}(\rho)$. Let $\eta\in C^1(S_N)$ take values in $[0,1]$, with $Z_\eta=\int\eta\,d\rho>0$. Suppose that there exists $B\ge0$ such that
\begin{equation}\label{mc-eq:hv3}
|K\eta|\le B\,\eta^{1-1/(2p)}\qquad\rho\text{-almost everywhere}.
\end{equation}
Then the normalized cutoff-weighted law $\widehat\rho=\eta\rho/Z_\eta$, with normalizing mass $Z_\eta$, has the weak $K$-score $\widehat s=s+\ind_{\{\eta>0\}}K\eta/\eta$, and
\begin{equation}\label{mc-eq:hv4}
\E_{\widehat\rho}|\widehat s|^{2p}\le\frac{2^{2p-1}}{Z_\eta}\big(\E_\rho|s|^{2p}+B^{2p}\big).
\end{equation}
\end{lemma}

\begin{proof}
We have $K\eta=0$ $\rho$-almost everywhere on $\{\eta=0\}$, by \eqref{mc-eq:hv3}. Let $\varphi\in C^\infty(S_N)$. Applying the identity \eqref{eq:score-weak-score} to $\eta\varphi\in C^1(S_N)$, we find
\[
\int K\varphi\,d\widehat\rho=\frac1{Z_\eta}\int\big(K(\eta\varphi)-\varphi K\eta\big)\,d\rho
=-\frac1{Z_\eta}\int\varphi\,(\eta s+K\eta)\,d\rho
=-\int\varphi\,\widehat s\,d\widehat\rho .
\]
This proves the formula for the score, once we know that $\widehat s\in L^1(\widehat\rho)$, which follows from the moment bound below. By convexity, $|\widehat s|^{2p}\le2^{2p-1}(|s|^{2p}+\ind_{\{\eta>0\}}|K\eta/\eta|^{2p})$. We have $\E_{\widehat\rho}|s|^{2p}=Z_\eta^{-1}\int\eta|s|^{2p}\,d\rho\le Z_\eta^{-1}\E_\rho|s|^{2p}$, and, by \eqref{mc-eq:hv3},
\[
\E_{\widehat\rho}\Big[\ind_{\{\eta>0\}}\Big|\frac{K\eta}{\eta}\Big|^{2p}\Big]
=\frac1{Z_\eta}\int_{\{\eta>0\}}|K\eta|^{2p}\eta^{1-2p}\,d\rho\le\frac{B^{2p}}{Z_\eta}.
\]
Combining the two bounds, we obtain \eqref{mc-eq:hv4}.
\end{proof}

The second lemma bounds the total variation cost of a path weight. We use it in the following form: if $0\le U\le1$ is a random variable with $\E U>0$ and $Y$ is a random element, then the laws of $Y$ under $\PP$ and under $(U/\E U)\PP$ are within $1-\E U$ in total variation. This is the case $\sigma(A)=\E[U\ind_{\{Y\in A\}}]$ and $\rho=\Law(Y)$ below.

\begin{lemma}[Removing a path weight]\label{lem:score-domination}
Let $\rho$ be a probability measure and $\sigma\le\rho$ a measure on the same space with total mass $Z>0$. Then $\|\rho-\sigma/Z\|_{\TV}\le1-Z$.
\end{lemma}

\begin{proof}
For both probability measures, $\|\rho-\sigma/Z\|_{\TV}$ is the supremum of $\sigma(A)/Z-\rho(A)$ over measurable sets $A$, by the first part of \Cref{lem:model-tv}. Since $\rho(A)\ge\sigma(A)$, we have $\sigma(A)/Z-\rho(A)\le(Z^{-1}-1)\sigma(A)\le1-Z$.
\end{proof}

The third lemma records the forward equation and the smoothness of the endpoint measures that appear later: the path is weighted by a variable known at a time $T$, and possibly killed after $T$ when it leaves an open set.

\begin{lemma}[Weighted and killed endpoint measures]\label{lem:score-regularity}
Let $X$ solve \eqref{mc-eq:sr1} with $X_0\sim\nu_N$, let $T\ge0$, let $\Psi$ be an $\mathcal F_T$-measurable random variable with values in $[0,1]$, and let $D\subset S_N$ be open (possibly $D=S_N$). Let $\tau=\inf\{s\ge T:X_s\notin D\}$, with $\inf\emptyset=\infty$, and for $t\ge T$ define the endpoint subprobability measure
\begin{equation}\label{eq:score-sigma}
\sigma_t(A)=\E\big[\Psi\,\ind_{\{\tau>t\}}\ind_{\{X_t\in A\}}\big].
\end{equation}
\begin{enumerate}
\item For every $\varphi\in C^\infty(S_N)$ with compact support in $D$ and all $T\le s\le t$,
\begin{equation}\label{eq:score-forward}
\sigma_t(\varphi)-\sigma_s(\varphi)=\int_s^t\sigma_r(L\varphi)\,dr .
\end{equation}
\item There exists $u\in C^\infty((T,\infty)\times D)$ such that $\sigma_t(dx)=u(t,x)\,\nu_N(dx)$ for every $t>T$.
\item If $D$ and $\sigma_T$ are invariant under $R_1$, then $\sigma_t$ is invariant under $R_1$ for every $t\ge T$.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first part, note that $X_\tau\notin D$ on $\{\tau<\infty\}$, because $D$ is open and the path is continuous. Let $\chi\in C^\infty(\R\times S_N)$ be such that each $\chi(r,\cdot)$ has its support in a fixed compact subset of $D$. By Itô's formula,
\[
\chi(t\wedge\tau,X_{t\wedge\tau})-\chi(s\wedge\tau,X_{s\wedge\tau})
=\int_{s\wedge\tau}^{t\wedge\tau}(\partial_r+L)\chi(r,X_r)\,dr
+\sqrt2\int_{s\wedge\tau}^{t\wedge\tau}\nabla_{S_N}\chi(r,X_r)\cdot dB_r .
\]
On $\{\tau\le t\}$ we have $\chi(\tau,X_\tau)=0$, and the same holds with $s$ in place of $t$. We multiply by $\Psi$ and take expectations. The stochastic integral has a bounded integrand and starts after time $T$, and its product with the $\mathcal F_T$-measurable variable $\Psi$ has mean zero. Using Fubini's theorem, we obtain
\begin{equation}\label{eq:score-forward-time}
\sigma_t(\chi(t,\cdot))-\sigma_s(\chi(s,\cdot))=\int_s^t\sigma_r\big((\partial_r+L)\chi(r,\cdot)\big)\,dr ,
\end{equation}
and \eqref{eq:score-forward} is the case of a $\chi$ that does not depend on $r$.

For the second part, we take $\chi\in C^\infty_c((T,\infty)\times D)$, $s=T$, and $t$ larger than every time in the support of $\chi$. Then \eqref{eq:score-forward-time} says that the measure $\sigma_r(dx)\,dr$ on $(T,\infty)\times D$ is annihilated, in the sense of distributions, by the formal adjoint of $\partial_r+L$. In local coordinates on $D$, this adjoint is $P=-\partial_r+L^*$, where $L^*$ is the formal adjoint of $L$ with respect to the coordinate Lebesgue measure. Its second-order part is that of $L$, which is $\sum_{k,l}\mathsf a^{kl}\partial_k\partial_l$ with a smooth positive definite matrix $\mathsf a$. Writing $\mathsf a=\mathsf s\mathsf s^\T$ with $\mathsf s=\mathsf a^{1/2}$ smooth, we have $P=\sum_kV_k^2+V_0+c_0$, where $V_k=\sum_l\mathsf s_{lk}\partial_l$, $c_0$ is a smooth function, and $V_0=-\partial_r+V_0'$ with $V_0'$ a first-order operator in the space variables. The fields $V_1,\dots,V_{N-1}$ span all space directions, and $V_0$ has a nonzero time component. This implies that $V_0,\dots,V_{N-1}$ are linearly independent at every point. By Hörmander's theorem \cite[Theorem~1.1]{Hormander1967}, $P$ is hypoelliptic, and the measure $\sigma_r(dx)\,dr$ is a smooth function times $dx\,dr$.
In other words, there exists $u\in C^\infty((T,\infty)\times D)$ such that $\sigma_r(dx)\,dr=u(r,x)\,\nu_N(dx)\,dr$. For $\varphi\in C^\infty_c(D)$, both $r\mapsto\sigma_r(\varphi)$ and $r\mapsto\int\varphi\,u(r,\cdot)\,d\nu_N$ are continuous on $(T,\infty)$, the first by \eqref{eq:score-forward}. They agree for almost every $r$, hence for every $r>T$. We conclude that $\sigma_r=u(r,\cdot)\nu_N$ on $D$. Since $\sigma_r(D^c)=0$ for $r\ge T$, the second part follows.

For the third part, let $\mathsf k_v(x,A)$ be the probability that the solution of \eqref{mc-eq:sr1} started at $x$ stays in $D$ during $[0,v]$ and lies in $A$ at time $v$. By the Markov property at the time $T$, we have $\sigma_t(A)=\int\sigma_T(dx)\,\mathsf k_{t-T}(x,A)$. Since the equation and $D$ are invariant under $R_1$, we have $\mathsf k_v(R_1x,R_1A)=\mathsf k_v(x,A)$. Together with the invariance of $\sigma_T$, this gives $\sigma_t(R_1A)=\sigma_t(A)$.
\end{proof}

\paragraph{Conditioned, weighted, and killed measures.}
We use the following names for the measures that appear here and in \Cref{sec:cold-fixed,sec:cold-meso}. For an event $E$ with $\PP(E)>0$, the law conditioned on $E$ is $\PP(\cdot\mid E)=\PP(\cdot\cap E)/\PP(E)$, with normalizing mass $\PP(E)$. The measure $\sigma_t$ of \eqref{eq:score-sigma} is the endpoint subprobability measure weighted by $\Psi$ and killed on leaving $D$. It is bounded by the law of $X_t$, and its mass $\sigma_t(S_N)\le1$ need not be one. For a cutoff function $\eta:S_N\to[0,1]$ with $\int\eta\,d\sigma_t>0$, the normalized cutoff-weighted law is the probability measure $\eta\sigma_t/\int\eta\,d\sigma_t$, with normalizing mass $\int\eta\,d\sigma_t$. If $D=S_N$ and $\Psi=\ind_E$ for an event $E\in\mathcal F_T$, then $\sigma_t(S_N)=\PP(E)$, and $\sigma_t/\sigma_t(S_N)$ is the law of $X_t$ under $\PP(\cdot\mid E)$.

\section{A Bismut-type formula for the score over a final time interval}\label{sec:score-bismut}\label{pr-sec:scores-smoothing}\label{csr-sec:reset}

Formulas that express the derivative of a diffusion semigroup through a stochastic integral, without differentiating the initial data, go back to Bismut \cite{Bismut1984} and Elworthy and Li \cite[Theorems~2.1 and~3.1 and Corollary~3.2]{ElworthyLi1994}; see also \cite[Section~8.3, Theorems~8.3.3--8.3.4]{Hsu2002}.
\Cref{csr-thm:reset} below is a version of this idea for the logarithmic derivative of an endpoint density along a rotation. Three features are needed in the applications. The derivative is that of the density of an endpoint law weighted by a functional of the path and normalized. The paths are restricted to a rotation-invariant open set on which the change of drift is small. The bound uses only a final time interval of the original uniformly initialized diffusion. It requires no score bound before that interval and no new initialization at its left endpoint; the law there may be the evolved and prefix-weighted law. The proof differentiates a Girsanov density with respect to a rotation of the path during the final interval.

\paragraph{Setting.}
Fix $i\ne j$ and write $K=K_{ij}$, $\Omega=\Omega_{ij}$, $\mathcal R_\vartheta=\mathcal R^{ij}_\vartheta$, and $\Delta=|a_j-a_i|$. Let $D\subset S_N$ be an open set with $\mathcal R_\vartheta D=D$ for every $\vartheta\in\R$, and let $H<\infty$ satisfy
\begin{equation}\label{mc-eq:sr2}
x_i^2+x_j^2\le H\qquad\text{for }x\in D .
\end{equation}
Fix $t>0$ and $\ell\in(0,t]$, let $I=[t-\ell,t]$, and let $\kappa:I\to\R$ be absolutely continuous with $\kappa(t-\ell)=0$, $\kappa(t)=1$, and $\int_I\kappa'(s)^2\,ds<\infty$. For $\varepsilon\in\R$, let $\Theta_\varepsilon$ act on paths $\omega\in C(I;S_N)$ by $(\Theta_\varepsilon\omega)_s=\mathcal R_{\varepsilon\kappa(s)}\omega_s$. Let $\xi$ be an $\mathcal F_{t-\ell}$-measurable random element of a measurable space $E$, and let $\Phi:E\times C(I;S_N)\to[0,1]$ be measurable with
\begin{equation}\label{mc-eq:sr3}
\Phi(e,\omega)=0\ \text{ unless }\omega_s\in D\text{ for all }s\in I,\qquad
\Phi(e,\Theta_\varepsilon\omega)=\Phi(e,\omega)\ \text{ for all }\varepsilon\in\R .
\end{equation}
We call $W=\Phi(\xi,X|_I)$ a path weight for the final interval $I$. For example, $\xi$ may be the path up to time $t-\ell$, together with any other $\mathcal F_{t-\ell}$-measurable variable. We assume $Z=\E W>0$ and define the weighted endpoint law $\rho^W(A)=Z^{-1}\E[W\ind_{\{X_t\in A\}}]$, whose normalizing mass is $Z$.

\begin{theorem}[A Bismut-type formula for the score over a final time interval]\label{csr-thm:reset}
For the uniformly initialized diffusion in this setting, the law $\rho^W$ has a weak $K$-score, and for every integer $p\ge1$,
\begin{equation}\label{mc-eq:sr4}
\E_{\rho^W}\Big|K\log\frac{d\rho^W}{d\nu_N}\Big|^{2p}
\le\frac{C_p}{Z}\Big[H\int_I\big(\kappa'(s)^2+\Delta^2\kappa(s)^2\big)\,ds\Big]^p,
\end{equation}
where $C_p$ depends only on $p$. For the linear ramp $\kappa(s)=(s-t+\ell)/\ell$,
\begin{equation}\label{mc-eq:sr5}
\E_{\rho^W}\Big|K\log\frac{d\rho^W}{d\nu_N}\Big|^{2p}
\le\frac{C_p}{Z}\big[H(\ell^{-1}+\Delta^2\ell)\big]^p .
\end{equation}
\end{theorem}

The proof has four steps. We first show that rotating the path during $I$ changes its law by an explicit Girsanov density. Using the invariance of $W$, we deduce the identity \eqref{mc-eq:sr12}. Differentiating it at $\varepsilon=0$ represents $\int K\varphi\,d\rho^W$ through a stochastic integral $M$. Finally, the moments of $M$ are bounded by its quadratic variation.

\begin{proof}
Let $\tau=\inf\{s\ge t-\ell:X_s\notin D\}$. All integrals below may be restricted to $\{\tau>t\}$, because $W=0$ unless $\tau>t$.

\paragraph{An exponential bound.}
We use the following elementary bound twice. Let $M'$ be a continuous local martingale with $M'_0=0$ and $\langle M'\rangle_t\le V$ for a deterministic constant $V\ge0$. If $V=0$, then $M'_s=0$ almost surely for all $s\le t$, so its exponential moments equal one and all its positive moments and tails vanish. Suppose now that $V>0$. For $\lambda\in\R$, the process $\exp(\lambda M'_s-\lambda^2\langle M'\rangle_s/2)$ is a nonnegative local martingale, hence a supermartingale with expectation at most one. Therefore
\begin{equation}\label{eq:score-subgaussian}
\E e^{\lambda M'_t}\le e^{\lambda^2V/2},\qquad\PP(|M'_t|>r)\le2e^{-r^2/(2V)},\qquad\E|M'_t|^{2p}\le2\,p!\,(2V)^p
\end{equation}
for $\lambda\in\R$, $r>0$, and integers $p\ge1$. The second bound follows from the first by Markov's inequality with $\lambda=\pm r/V$, and the third from the second, since $\E|M'_t|^{2p}=\int_0^\infty2pr^{2p-1}\PP(|M'_t|>r)\,dr$.

\paragraph{Step 1: the change of drift.}
For $\vartheta\in\R$, the function $y\mapsto F(y)-F(\mathcal R_{-\vartheta}y)$ is the quadratic form of a symmetric matrix $Q_\vartheta$ that acts only on the $(i,j)$-plane. In that plane, we write $\diag(a_i,a_j)=\frac{a_i+a_j}2I+\frac{a_i-a_j}2E$ with $E=\diag(1,-1)$. Then $Q_\vartheta=\frac{a_i-a_j}2(E-\mathcal R_\vartheta E\mathcal R_\vartheta^\T)$, and $\mathcal R_\vartheta E\mathcal R_\vartheta^\T$ is the reflection matrix with entries $\cos2\vartheta,\sin2\vartheta,\sin2\vartheta,-\cos2\vartheta$. We have
\begin{equation}\label{eq:score-Q-norms}
\|Q_\vartheta\|=\Delta|\sin\vartheta|,\qquad\|\partial_\vartheta Q_\vartheta\|=\Delta,\qquad\|\partial^2_\vartheta Q_\vartheta\|=2\Delta,
\end{equation}
since $E-\mathcal R_\vartheta E\mathcal R_\vartheta^\T$ has eigenvalues $\pm2|\sin\vartheta|$, and the first two derivatives of the reflection matrix are $2$ and $4$ times symmetric orthogonal matrices. For $s\in I$ and $y\in S_N$, we define the tangent vector field
\begin{equation}\label{mc-eq:sr6}
u_\varepsilon(s,y)=\varepsilon\kappa'(s)\,\Omega y+\nabla_{S_N}\big\{F-F\circ\mathcal R_{-\varepsilon\kappa(s)}\big\}(y).
\end{equation}
We have $|\Omega y|=(y_i^2+y_j^2)^{1/2}$ and $|\nabla(y^\T Q_\vartheta y)|=2|Q_\vartheta y|\le2\|Q_\vartheta\|(y_i^2+y_j^2)^{1/2}$, and the tangent projection does not increase lengths. Using \eqref{mc-eq:sr2} and \eqref{eq:score-Q-norms}, we obtain
\begin{equation}\label{mc-eq:sr7}
|u_\varepsilon(s,y)|\le|\varepsilon|\sqrt H\big(|\kappa'(s)|+2\Delta|\kappa(s)|\big)\qquad(y\in D).
\end{equation}
We set
\begin{equation}\label{mc-eq:sr8}
\Lambda_\varepsilon=\exp\Big\{\frac1{\sqrt2}\int_{t-\ell}^{\tau\wedge t}u_\varepsilon(s,X_s)\cdot dB_s-\frac14\int_{t-\ell}^{\tau\wedge t}|u_\varepsilon(s,X_s)|^2\,ds\Big\}.
\end{equation}
The integrand is bounded by a deterministic function in $L^2(I)$, by \eqref{mc-eq:sr7}. The following special case of Girsanov's theorem (see \cite[Chapter~VIII, Section~1, Theorem~(1.4)]{RevuzYor1999}) is then elementary. We include the argument. Let $v_s=2^{-1/2}\ind_{\{s<\tau\}}u_\varepsilon(s,X_s)$ for $s\in I$ and $v_s=0$ for $s<t-\ell$, and let $\Lambda_s=\exp(\int_0^sv_r\cdot dB_r-\frac12\int_0^s|v_r|^2\,dr)$, so that $\Lambda_\varepsilon=\Lambda_t$. The quadratic variation $\int_0^t|v_r|^2\,dr$ is bounded by a deterministic constant $V_\varepsilon$. For $q>1$ and every stopping time $\sigma\le t$, we have $\Lambda_\sigma^q=\mathcal E_\sigma\exp\{(q^2-q)\int_0^\sigma|v_r|^2\,dr/2\}$, where $\mathcal E$ is the stochastic exponential of $q\int v\cdot dB$, a nonnegative local martingale and hence a supermartingale. Thus $\E\Lambda_\sigma^q\le e^{(q^2-q)V_\varepsilon/2}$, the local martingale $\Lambda$ is of class (D) on $[0,t]$, and it is a martingale. In particular, $\mathbb Q_\varepsilon=\Lambda_\varepsilon\PP$ is a probability measure that agrees with $\PP$ on $\mathcal F_{t-\ell}$. Using Itô's product formula, we see that each component of $\Lambda_s(B_s-\int_0^sv_r\,dr)$ is a local $\PP$-martingale. By Bayes' formula, after localization, $\widehat B_s=B_s-\int_0^sv_r\,dr$ is a continuous local $\mathbb Q_\varepsilon$-martingale with quadratic covariation $sI_N$, and Lévy's characterization \cite[Theorem~IV.3.6]{RevuzYor1999} shows that $\widehat B$ is a $\mathbb Q_\varepsilon$-Brownian motion. For $s\in I$, we have $\widehat B_s=B_s-2^{-1/2}\int_{t-\ell}^{s\wedge\tau}u_\varepsilon(r,X_r)\,dr$.
Because $u_\varepsilon$ is tangent, we have $\Pi(X_s)u_\varepsilon=u_\varepsilon$, and under $\mathbb Q_\varepsilon$ the process $X$ solves $dX_s=\sqrt2\,\Pi(X_s)\,d\widehat B_s+(\mathbf b+u_\varepsilon)(s,X_s)\,ds$ for $s\in[t-\ell,\tau\wedge t]$.

We define $\widehat X_s=\mathcal R_{-\varepsilon\kappa(s)}X_s$ for $s\in I$. The map $s\mapsto\mathcal R_{-\varepsilon\kappa(s)}$ is absolutely continuous and $\Omega$ commutes with every $\mathcal R_\vartheta$, and we find, for $s\le\tau\wedge t$,
\[
d\widehat X_s=-\varepsilon\kappa'(s)\,\Omega\widehat X_s\,ds+\mathcal R_{-\varepsilon\kappa(s)}\big[\sqrt2\,\Pi(X_s)\,d\widehat B_s+(\mathbf b+u_\varepsilon)(s,X_s)\,ds\big].
\]
For an orthogonal matrix $\mathcal R$, we have $\mathcal R^\T\Pi(\mathcal Rx)\mathcal R=\Pi(x)$ and $\mathcal R^\T\nabla_{S_N}\varphi(\mathcal Rx)=\nabla_{S_N}(\varphi\circ\mathcal R)(x)$ for every smooth $\varphi$. With $\mathcal R=\mathcal R_{\varepsilon\kappa(s)}$, we deduce from these identities that $\mathcal R^\T\mathbf b(\mathcal R\widehat x)=-\frac{N-1}N\widehat x-\nabla_{S_N}(F\circ\mathcal R)(\widehat x)$ and $\mathcal R^\T u_\varepsilon(s,\mathcal R\widehat x)=\varepsilon\kappa'(s)\Omega\widehat x+\nabla_{S_N}(F\circ\mathcal R-F)(\widehat x)$. The terms with $\Omega$ and with $F\circ\mathcal R$ cancel, which gives
\[
d\widehat X_s=\sqrt2\,\Pi(\widehat X_s)\,d\check B_s+\mathbf b(\widehat X_s)\,ds,\qquad
\check B_s=\int_{t-\ell}^s\mathcal R_{-\varepsilon\kappa(r)}\,d\widehat B_r ,
\]
for $s\in[t-\ell,\tau\wedge t]$. By Lévy's characterization, $\check B$ is a $\mathbb Q_\varepsilon$-Brownian motion. Moreover, $\widehat X_{t-\ell}=X_{t-\ell}$, and the exit time of $\widehat X$ from $D$ is $\tau$, because $D$ is rotation invariant. Thus, under $\mathbb Q_\varepsilon$, the path $\widehat X$ stopped at its exit time solves \eqref{mc-eq:sr1} with the same $\mathcal F_{t-\ell}$-measurable data $(\xi,X_{t-\ell})$, whose joint law is the same under $\mathbb Q_\varepsilon$ and $\PP$. Pathwise uniqueness implies that the joint law of $\xi$ and the stopped path $\widehat X$ under $\mathbb Q_\varepsilon$ equals the joint law of $\xi$ and the stopped path $X$ under $\PP$.

Let $\varphi$ be bounded and measurable on $S_N$. The function $(e,\omega)\mapsto\Phi(e,\omega)\varphi(\mathcal R_\varepsilon\omega_t)$ vanishes unless $\omega$ stays in $D$, by \eqref{mc-eq:sr3}. In particular, it depends only on $e$ and on the path stopped at its exit time. Using the equality of laws, then the invariance in \eqref{mc-eq:sr3}, and finally $X=\Theta_\varepsilon\widehat X$ and $\kappa(t)=1$, we find
\[
\begin{aligned}
\E\big[\Phi(\xi,X|_I)\varphi(\mathcal R_\varepsilon X_t)\big]
&=\E_{\mathbb Q_\varepsilon}\big[\Phi(\xi,\widehat X|_I)\varphi(\mathcal R_\varepsilon\widehat X_t)\big]\\
&=\E_{\mathbb Q_\varepsilon}\big[\Phi(\xi,\Theta_\varepsilon\widehat X|_I)\varphi(\mathcal R_\varepsilon\widehat X_t)\big]
=\E_{\mathbb Q_\varepsilon}\big[W\varphi(X_t)\big].
\end{aligned}
\]
That is,
\begin{equation}\label{mc-eq:sr12}
\E\big[W\varphi(\mathcal R_\varepsilon X_t)\big]=\E\big[W\Lambda_\varepsilon\,\varphi(X_t)\big]\qquad(\varepsilon\in\R).
\end{equation}
For $\varphi=1$, this shows that $\E[W\Lambda_\varepsilon]=Z$ for every $\varepsilon$.

\paragraph{Step 2: differentiation at $\varepsilon=0$.}
Let
\begin{equation}\label{mc-eq:sr9}
M=\frac1{\sqrt2}\int_{t-\ell}^{\tau\wedge t}\big\{\kappa'(s)\,\Omega X_s+\kappa(s)\nabla_{S_N}(KF)(X_s)\big\}\cdot dB_s .
\end{equation}
The integrand is $\partial_\varepsilon u_\varepsilon(s,X_s)$ at $\varepsilon=0$, because $\partial_\varepsilon[F(y)-F(\mathcal R_{-\varepsilon\kappa}y)]=\kappa\,(KF)(\mathcal R_{-\varepsilon\kappa}y)$. We claim that $(\Lambda_\varepsilon-1)/\varepsilon\to M$ in $L^1(\PP)$ as $\varepsilon\to0$. We write $\Lambda_\varepsilon=\exp(N_\varepsilon-\frac12\langle N_\varepsilon\rangle)$, where $N_\varepsilon$ is the stochastic integral in \eqref{mc-eq:sr8}. By \eqref{mc-eq:sr7}, we have $\langle N_\varepsilon\rangle\le\varepsilon^2V_1$ with the deterministic constant $V_1=\frac H2\int_I(|\kappa'|+2\Delta|\kappa|)^2\,ds$. The second derivative of $u_\varepsilon$ in $\varepsilon$ is bounded by $4\Delta\kappa^2\sqrt H$ on $D$, by \eqref{eq:score-Q-norms}. The integrand of $N_\varepsilon-\varepsilon M$ is therefore bounded by $2\varepsilon^2\Delta\kappa(s)^2\sqrt H$ before $\tau$, and $\E(N_\varepsilon-\varepsilon M)^2=O(\varepsilon^4)$, since $\kappa$ is bounded on $I$. Let $x_\varepsilon=N_\varepsilon-\frac12\langle N_\varepsilon\rangle$. By \eqref{eq:score-subgaussian}, we have $\E e^{\pm2N_\varepsilon}\le e^{2\varepsilon^2V_1}$ and $\E N_\varepsilon^4\le16\varepsilon^4V_1^2$, and therefore $\E x_\varepsilon^4=O(\varepsilon^4)$. Using also $|e^x-1-x|\le\frac12x^2e^{|x|}$ and the Cauchy--Schwarz inequality, we obtain $\E|e^{x_\varepsilon}-1-x_\varepsilon|=O(\varepsilon^2)$. Since $x_\varepsilon-\varepsilon M=(N_\varepsilon-\varepsilon M)-\frac12\langle N_\varepsilon\rangle$, we conclude that $\E|\Lambda_\varepsilon-1-\varepsilon M|=O(\varepsilon^2)$, as claimed.

Now let $\varphi\in C^\infty(S_N)$. The left side of \eqref{mc-eq:sr12} has derivative $\E[W(K\varphi)(X_t)]$ at $\varepsilon=0$, by dominated convergence, and the claim shows that the right side has derivative $\E[WM\varphi(X_t)]$. Equating the two derivatives, we find
\begin{equation}\label{mc-eq:sr13}
\int K\varphi\,d\rho^W=Z^{-1}\E\big[WM\varphi(X_t)\big].
\end{equation}

\paragraph{Step 3: identification of the score.}
Let $\mathbb Q=(W/Z)\PP$. Since $\E[W|M|]\le\E|M|<\infty$, we may define $\mathsf m(x)=\E_{\mathbb Q}[M\mid X_t=x]$. Then \eqref{mc-eq:sr13} reads $\int K\varphi\,d\rho^W=\int\mathsf m\varphi\,d\rho^W$. The law $\rho^W$ is absolutely continuous with respect to $\nu_N$: it is bounded by $Z^{-1}$ times the law of $X_t$, which has a density by the second part of \Cref{lem:score-regularity} applied with $T=0$, $\Psi=1$, and $D=S_N$. We conclude that $-\mathsf m$ is a weak $K$-score of $\rho^W$, provided that it lies in $L^1(\rho^W)$, which we show in the next step.

\paragraph{Step 4: moments.}
For the quadratic potential, we have
\begin{equation}\label{mc-eq:sr10}
KF=2(a_j-a_i)x_ix_j,\qquad|\nabla_{S_N}(KF)|^2\le|\nabla(KF)|^2=4\Delta^2(x_i^2+x_j^2).
\end{equation}
Together with $|\Omega X_s|=(X_{s,i}^2+X_{s,j}^2)^{1/2}$ and \eqref{mc-eq:sr2}, this bounds the integrand in \eqref{mc-eq:sr9} by $\sqrt H(|\kappa'(s)|+2\Delta|\kappa(s)|)$ before $\tau$. The quadratic variation of $M$ therefore satisfies the deterministic bound
\begin{equation}\label{mc-eq:sr11}
\langle M\rangle\le\frac H2\int_I\big(|\kappa'|+2\Delta|\kappa|\big)^2\,ds\le4H\int_I\big(\kappa'(s)^2+\Delta^2\kappa(s)^2\big)\,ds=V_* .
\end{equation}
By \eqref{eq:score-subgaussian}, we have $\E|M|^{2p}\le2\,p!\,(2V_*)^p$.
Applying Jensen's inequality for conditional expectations, we see that
\[
\E_{\rho^W}|\mathsf m|^{2p}\le\E_{\mathbb Q}|M|^{2p}=Z^{-1}\E\big[W|M|^{2p}\big]\le Z^{-1}\E|M|^{2p}\le2\,p!\,Z^{-1}(2V_*)^p ,
\]
which yields \eqref{mc-eq:sr4} with $C_p=2\cdot8^p\,p!$. For the linear ramp, $\int_I\kappa'^2=\ell^{-1}$ and $\int_I\kappa^2=\ell/3$, and \eqref{mc-eq:sr5} follows.
\end{proof}

No derivative of $W$ is taken in the proof. For this reason, the path weight may be any measurable functional satisfying \eqref{mc-eq:sr3}. We now specialize to the low-temperature time scale. Recall that the first coordinate is singled out by $a_1=0$, and that in the applications the parameter $\theta$ below is the top fraction $\theta_N$ of \eqref{eq:model-cold-parameters}.

\begin{corollary}[Scores on the time scale $a_2^{-1}$]\label{csr-cor:cold-scale}
Let $J\ge2$, $C_J\ge1$, $L>0$, $z_0>0$, and $\theta>0$. Suppose that $0=a_1<a=a_2\le a_3\le\cdots\le a_J\le C_Ja$, and set $m=\theta Na$. Let $D\subset S_N$ be an open set that is invariant under all rotations of the coordinates $x_1,\dots,x_J$ and contained in
\begin{equation}\label{mc-eq:sr14}
\Big\{x\in S_N:\sum_{k=1}^Jx_k^2<L\theta N\Big\}.
\end{equation}
Let $t\ge1/a$, and let $W$ be a path weight for the final interval $I=[t-1/a,t]$ and the set $D$, as in \eqref{mc-eq:sr3}, which is invariant under the rotations $\Theta_\varepsilon$ in the $(1,j)$-plane with the linear ramp, for every $2\le j\le J$ and $\varepsilon\in\R$. Suppose that $Z=\E W\ge z_0$. Then, for every $2\le j\le J$ and every integer $p\ge1$,
\begin{equation}\label{mc-eq:sr15}
\E_{\rho^W}\Big|K_{1j}\log\frac{d\rho^W}{d\nu_N}\Big|^{2p}\le C\,m^p,
\end{equation}
where $C$ depends only on $p$, $z_0$, $L$, and $C_J$.
\end{corollary}

\begin{proof}
We use \Cref{csr-thm:reset} with $(i,j)$ replaced by $(1,j)$, $\ell=1/a$, and $H=L\theta N$. The set $D$ is invariant under the rotations of the $(1,j)$-plane, and \eqref{mc-eq:sr2} holds because $x_1^2+x_j^2\le\sum_{k\le J}x_k^2$. With $\Delta=a_j\le C_Ja$, the bound \eqref{mc-eq:sr5} becomes
\[
\E_{\rho^W}\Big|K_{1j}\log\frac{d\rho^W}{d\nu_N}\Big|^{2p}\le\frac{C_p}{z_0}\big[L\theta N(a+C_J^2a)\big]^p=\frac{C_p}{z_0}\big[L(1+C_J^2)m\big]^p .
\]
This is \eqref{mc-eq:sr15}.
\end{proof}

A weight that depends on the path only through its values before $t-1/a$, multiplied by the indicator that the path stays in $D$ from some time $T\le t-1/a$ until $t$, satisfies the hypotheses: the rotations act only on $I$ and preserve $D$.

\section{Weak convergence to total variation convergence by Gaussian smoothing}\label{sec:score-smoothing}\label{csh-sec:pure-smoothing}

In this section $d\ge1$ is a fixed integer and densities are taken with respect to Lebesgue measure on $\R^d$. For a probability density $p$ on $\R^d$ that belongs to $W^{1,1}_{\mathrm{loc}}(\R^d)$, its \emph{Fisher information} is
\[
\mathrm{FI}(p)=\int_{\R^d}\frac{|\nabla p|^2}{p}\,dz,
\]
where the integrand is $0$ where $p=0$ and $\nabla p=0$, and $+\infty$ where $p=0$ and $\nabla p\ne0$. For other densities, $\mathrm{FI}(p)=\infty$. We write $\mathrm{FI}(\mu)=\mathrm{FI}(p)$ for a probability measure $\mu$ with density $p$, and $\mathrm{FI}(\mu)=\infty$ if $\mu$ has no density. If $\mathrm{FI}(p)<\infty$, then by the Cauchy--Schwarz inequality, we have
\begin{equation}\label{eq:score-fisher-l1}
\int_{\R^d}|\nabla p|\,dz\le\Big(\int_{\{p>0\}}\frac{|\nabla p|^2}{p}\,dz\Big)^{1/2}\Big(\int p\,dz\Big)^{1/2}=\mathrm{FI}(p)^{1/2},
\end{equation}
so $p\in W^{1,1}(\R^d)$. The first lemma is the classical Fisher information bound for a Gaussian convolution, related to the convolution inequality of Stam \cite{Stam1959}. Its proof uses the conditional-score and Cauchy--Schwarz argument of Blachman \cite{Blachman1965}. We include it because the input law is arbitrary and may, for instance, have no moments.

\begin{lemma}[Fisher information of a Gaussian convolution]\label{csh-lem:convolution-fisher}
For every probability measure $\lambda$ on $\R^d$, the convolution $\mu=\lambda*\cN(0,I_d)$ has a smooth positive density $p$ with $\mathrm{FI}(p)\le d$.
\end{lemma}

\begin{proof}
Let $\phi_d$ be the standard Gaussian density on $\R^d$. The density of $\mu$ and its gradient are
\[
p(y)=\int\phi_d(y-v)\,\lambda(dv)>0,\qquad\nabla p(y)=-\int(y-v)\phi_d(y-v)\,\lambda(dv).
\]
Every derivative of $\phi_d$ is bounded, and dominated convergence justifies differentiation under the integral. In particular, $p$ is smooth. Applying the Cauchy--Schwarz inequality with respect to the finite measure $\phi_d(y-v)\lambda(dv)$, we find
\[
\frac{|\nabla p(y)|^2}{p(y)}\le\int|y-v|^2\phi_d(y-v)\,\lambda(dv).
\]
We integrate in $y$ and use Tonelli's theorem and $\int|y-v|^2\phi_d(y-v)\,dy=d$ for every $v$. This gives $\mathrm{FI}(p)\le d$.
\end{proof}

For probability measures $\mu,\mu'$ on $\R^d$, let
\begin{equation}\label{mc-eq:hv10}
d_{\mathrm{BL}}(\mu,\mu')=\sup\Big\{\Big|\int\varphi\,d\mu-\int\varphi\,d\mu'\Big|:\|\varphi\|_\infty\le1,\ \Lip(\varphi)\le1\Big\}
\end{equation}
be the bounded Lipschitz distance. The next theorem shows that weak convergence implies convergence in total variation when nearby laws have bounded Fisher information. We smooth with a Gaussian kernel. The Fisher information is required only of approximating laws that are close in total variation. In the applications, these are obtained from the laws of interest by path weights and cutoff functions.

\begin{theorem}[From weak convergence to total variation]\label{csh-thm:weak-to-tv}
Let $\mu_N,\mu,\widehat\mu_N$ be probability measures on $\R^d$. Suppose that $\mathrm{FI}(\mu)\le I_*$, $\mathrm{FI}(\widehat\mu_N)\le C$, and $\|\mu_N-\widehat\mu_N\|_{\TV}\le\delta_N$. Then for every $0<\varepsilon\le1$,
\begin{equation}\label{mc-eq:hv11}
\|\mu_N-\mu\|_{\TV}\le2\delta_N+C_d\,\varepsilon\big(\sqrt C+\sqrt{I_*}\big)+\big(1+C_d/\varepsilon\big)\,d_{\mathrm{BL}}(\mu_N,\mu),
\end{equation}
with $C_d=\sqrt d$. In particular, suppose that $\mu_N\Rightarrow\mu$, that $\mathrm{FI}(\mu)<\infty$, and that for every $\delta>0$ there exist $C_\delta<\infty$ and probability measures $\widehat\mu_N^\delta$ with $\mathrm{FI}(\widehat\mu_N^\delta)\le C_\delta$ for all large $N$ and $\limsup_N\|\mu_N-\widehat\mu_N^\delta\|_{\TV}\le\delta$. Then $\|\mu_N-\mu\|_{\TV}\to0$.
\end{theorem}

\begin{proof}
We begin with two estimates for a density $q$ with $\mathrm{FI}(q)<\infty$. Note that $q\in W^{1,1}(\R^d)$, by \eqref{eq:score-fisher-l1}. For $q\in C^\infty_c(\R^d)$, we see that $\|q(\cdot+h)-q\|_{L^1}\le|h|\,\|\nabla q\|_{L^1}$ by the fundamental theorem of calculus along segments. Smooth compactly supported functions are dense in $W^{1,1}(\R^d)$ \cite[Theorem~9.2, p.~265]{Brezis2011}, and the same inequality holds for our $q$. Together with \eqref{eq:score-fisher-l1}, this shows that
\begin{equation}\label{eq:score-translation}
\|q(\cdot+h)-q\|_{L^1}\le|h|\,\mathrm{FI}(q)^{1/2}\qquad(h\in\R^d).
\end{equation}
Let $\phi_\varepsilon$ be the density of $\cN(0,\varepsilon^2I_d)$. For a Borel function $f:\R^d\to[0,1]$, let $f_\varepsilon=f*\phi_\varepsilon$. Then $0\le f_\varepsilon\le1$, and $\Lip(f_\varepsilon)\le\int|\nabla\phi_\varepsilon|=\varepsilon^{-1}\E|\mathsf g|\le\sqrt d/\varepsilon$, where $\mathsf g$ is a standard Gaussian vector. The density $\phi_\varepsilon$ is even, so that $\int f_\varepsilon q=\int f\,(q*\phi_\varepsilon)$. Using \eqref{eq:score-translation}, we deduce that
\[
\Big|\int(f-f_\varepsilon)\,q\Big|\le\int\phi_\varepsilon(h)\,\|q-q(\cdot-h)\|_{L^1}\,dh\le\mathrm{FI}(q)^{1/2}\int|h|\phi_\varepsilon(h)\,dh\le\sqrt d\,\varepsilon\,\mathrm{FI}(q)^{1/2}.
\]
We now decompose
\[
\mu_N(f)-\mu(f)=(\mu_N-\widehat\mu_N)(f)+\widehat\mu_N(f-f_\varepsilon)+(\widehat\mu_N-\mu_N)(f_\varepsilon)+(\mu_N-\mu)(f_\varepsilon)+\mu(f_\varepsilon-f).
\]
The first and third terms are at most $\delta_N$ in absolute value, by \Cref{lem:model-tv}, because $f$ and $f_\varepsilon$ take values in $[0,1]$. The second and fifth terms are at most $\sqrt d\,\varepsilon\sqrt C$ and $\sqrt d\,\varepsilon\sqrt{I_*}$. The function $f_\varepsilon/(1+\sqrt d/\varepsilon)$ is admissible in \eqref{mc-eq:hv10}, and the fourth term is at most $(1+\sqrt d/\varepsilon)\,d_{\mathrm{BL}}(\mu_N,\mu)$. Taking the supremum over $f$ proves \eqref{mc-eq:hv11}.

For the second statement, we first show that $d_{\mathrm{BL}}(\mu_N,\mu)\to0$. This is classical, but we include the argument. Fix $\kappa_0>0$, let $R$ satisfy $\mu(|z|\le R)\ge1-\kappa_0$, and let $\psi:\R^d\to[0,1]$ be continuous, equal to one on $\{|z|\le R\}$ and to zero outside $\{|z|\le R+1\}$. By weak convergence, $\mu_N(|z|\le R+1)\ge\mu_N(\psi)\ge1-2\kappa_0$ for large $N$. The Arzelà--Ascoli theorem shows that the restrictions to $\{|z|\le R+1\}$ of the functions admissible in \eqref{mc-eq:hv10} have a finite $\kappa_0$-net $\varphi_1,\dots,\varphi_n$ in the uniform norm, which we may take admissible. For an admissible $\varphi$ and $\varphi_k$ within $\kappa_0$ of it on $\{|z|\le R+1\}$, we have
\[
|\mu_N(\varphi)-\mu(\varphi)|\le|\mu_N(\varphi_k)-\mu(\varphi_k)|+2\kappa_0+2\big(\mu_N(|z|>R+1)+\mu(|z|>R+1)\big).
\]
This gives $\limsup_Nd_{\mathrm{BL}}(\mu_N,\mu)\le8\kappa_0$, and $\kappa_0$ is arbitrary. Now we fix $\delta>0$ and use \eqref{mc-eq:hv11} with $\widehat\mu_N=\widehat\mu_N^\delta$. Letting $N\to\infty$ and then $\varepsilon\to0$, we find $\limsup_N\|\mu_N-\mu\|_{\TV}\le2\delta$. Since $\delta$ is arbitrary, this completes the proof.
\end{proof}

In the second statement, the approximating laws $\widehat\mu_N^\delta$ need not converge weakly, and their limit points need not be $\mu$. Weak convergence is required only of $\mu_N$. The order of the limits is: $\delta$ and the approximating laws are fixed, then $N\to\infty$, then $\varepsilon\to0$, then $\delta\to0$.

\section{Fisher information of finitely many coordinates}\label{sec:score-coordinates}\label{csh-sec:head-tv}

We now relate scores along the rotations $K_{1j}$ to derivatives in the coordinates $x_2,\dots,x_N$, viewed as coordinates on the hemisphere $\{x_1>0\}$.

\paragraph{The chart.}
For $x\in S_N$, let $y(x)=(x_2,\dots,x_N)\in\R^{N-1}$. Let $U_N=\{y\in\R^{N-1}:|y|^2<N\}$, and for $y\in U_N$ let $x_1(y)=(N-|y|^2)^{1/2}$ and $x^+(y)=(x_1(y),y)\in S_N$. For a measure $\rho$ on $S_N$, let $\rho^+$ be its image under $x\mapsto y(x)$. If $\rho$ is invariant under $R_1$, then $\rho^+$ determines $\rho$, and by the second part of \Cref{lem:model-symmetry}, for two such probability measures $\rho,\rho'$,
\begin{equation}\label{eq:score-fold-tv}
\|\rho-\rho'\|_{\TV}=\|\rho^+-\rho'^+\|_{\TV}.
\end{equation}
Indeed, $\rho^+$ is the image of the law of $(|x_1|,x_2,\dots,x_N)$ under a bijection. We write $|S_N|$ for the surface area of $S_N$ and $\omega_N=\sqrt N/|S_N|$.

\begin{lemma}[Densities and scores in the chart]\label{lem:score-chart}
Let $\rho=f\nu_N$ be a probability measure on $S_N$ that is invariant under $R_1$.
\begin{enumerate}
\item The measure $\rho^+$ has the Lebesgue density $f^+(y)=2\omega_Nf(x^+(y))/x_1(y)$ on $U_N$, and $\rho^+(\R^{N-1}\setminus U_N)=0$.
\item Suppose that $\rho$ has a weak $K_{1j}$-score $s_j$ for some $2\le j\le N$, and write $s_j^+=s_j\circ x^+$. Then the distributional derivative $\partial_{y_j}f^+$ belongs to $L^1_{\mathrm{loc}}(U_N)$, and
\begin{equation}\label{eq:score-jacobian}
\partial_{y_j}f^+=f^+\Big(\frac{s_j^+}{x_1}+\frac{y_j}{x_1^2}\Big)\qquad\text{almost everywhere on }U_N .
\end{equation}
\item If, in addition, $\rho(\{x_1^2<r_0N\})=0$ for some $r_0\in(0,1]$, then the extension of $f^+$ by zero has a weak derivative in $y_j$ on $\R^{N-1}$ which belongs to $L^1(\R^{N-1})$ and is given by \eqref{eq:score-jacobian} on $U_N$ and by zero outside $U_N$.
\end{enumerate}
\end{lemma}

The term $y_j/x_1^2$ in \eqref{eq:score-jacobian} comes from the surface element $x_1^{-1}dy$ of the chart, and it has a positive sign. In the situation of the second part, the score is odd under $R_1$: since $K_{1j}(\varphi\circ R_1)=-(K_{1j}\varphi)\circ R_1$ and $\rho$ is invariant, the function $-s_j\circ R_1$ also satisfies \eqref{eq:score-weak-score}, so $s_j\circ R_1=-s_j$ $\rho$-almost everywhere by uniqueness. In particular $|s_j|$ is invariant under $R_1$, and $\int|s_j^+|^qf^+\,dy=\E_\rho|s_j|^q$ for every $q\ge1$.

\begin{proof}
The upper hemisphere is the graph of $y\mapsto x_1(y)$ over $U_N$. We have $\nabla x_1=-y/x_1$, so its surface element is $(1+|y|^2/x_1^2)^{1/2}dy=\sqrt N\,x_1^{-1}dy$, and we have $\int_{\{x_1>0\}}\varphi\,d\nu_N=\omega_N\int_{U_N}\varphi(x^+(y))\,x_1(y)^{-1}dy$. The equator has $\nu_N$-measure zero, and by the invariance of $\rho$ we have $\rho^+(A)=2\rho(\{y(x)\in A,\,x_1>0\})$. The first part follows.

For the second part, let $\psi\in C^\infty_c(U_N)$, and let $\varphi(x)=\psi(y(x))$ if $x_1>0$ and $\varphi(x)=0$ otherwise. Since $\psi$ vanishes near $\partial U_N$, the function $\varphi$ vanishes near the equator and is smooth on $S_N$, with $K_{1j}\varphi(x)=x_1(\partial_j\psi)(y(x))$ for $x_1>0$. Inserting $\varphi$ in \eqref{eq:score-weak-score} and using the first part, we find
\[
\int_{U_N}x_1\,\partial_j\psi\,f^+\,dy=-\int_{U_N}\psi\,s_j^+f^+\,dy .
\]
In other words, the distributional derivative of $x_1f^+$ in $y_j$ is $s_j^+f^+$, which lies in $L^1_{\mathrm{loc}}(U_N)$ because $s_j\in L^1(\rho)$ and $x_1^{-1}$ is locally bounded on $U_N$. The function $x_1^{-1}$ is smooth on $U_N$ with $\partial_j(x_1^{-1})=y_j/x_1^3$, and by the product rule we have $\partial_jf^+=\partial_j(x_1f^+\cdot x_1^{-1})=s_j^+f^+/x_1+f^+y_j/x_1^2$.

For the third part, $f^+=0$ almost everywhere on $\{|y|^2>(1-r_0)N\}$. Let $\chi\in C^\infty_c(U_N)$ equal one on $\{|y|^2\le(1-r_0)N\}$. For $\psi\in C^\infty_c(\R^{N-1})$, we have $\int\partial_j\psi\,f^+=\int\partial_j(\psi\chi)f^+-\int\psi\,\partial_j\chi\,f^+$, and the last integral vanishes because $\partial_j\chi=0$ wherever $f^+\ne0$. The claim follows by applying the second part to $\psi\chi$. The derivative lies in $L^1$ because $x_1^2\ge r_0N$ on the support of $f^+$ and $s_j\in L^1(\rho)$.
\end{proof}

We next record the score of a marginal. Let $a_2,\dots,a_N>0$ and let $G$ be the centered Gaussian product law on $\R^{N-1}$ whose coordinates $y_i$ have variance $(2a_i)^{-1}$, $2\le i\le N$. Its density is
\begin{equation}\label{eq:score-gaussian}
\gamma(y)=\prod_{i=2}^N\sqrt{a_i/\pi}\,e^{-a_iy_i^2}.
\end{equation}
Fix $2\le J\le N-1$ and split $y=(z,v)$ with $z=(y_2,\dots,y_J)$ and $v=(y_{J+1},\dots,y_N)$, the remaining coordinates. Then $G=G_{\mathrm z}\otimes G_{\mathrm v}$, the product of the corresponding Gaussian laws on $\R^{J-1}$ and $\R^{N-J}$. For a probability density $w$ with respect to $G$, let $\bar w(z)=\int w(z,v)\,G_{\mathrm v}(dv)$ be the density of its $z$-marginal with respect to $G_{\mathrm z}$, and, for $\bar w(z)>0$, let $\E_w[\,\cdot\mid z]=\bar w(z)^{-1}\int\cdot\ w(z,v)\,G_{\mathrm v}(dv)$ be the conditional expectation given $z$.

\begin{lemma}[Marginal score]\label{lem:score-marginal-score}
Let $\widehat\rho$ be a probability measure on $S_N$, invariant under $R_1$, with $\widehat\rho(\{x_1^2<r_0N\})=0$ for some $r_0\in(0,1]$ and with weak $K_{1j}$-scores $\vartheta_j$ for $2\le j\le J$. Let $w=d\widehat\rho^+/dG$. Then $\bar w\in W^{1,1}_{\mathrm{loc}}(\R^{J-1})$ and, almost everywhere on $\{\bar w>0\}$, for $2\le j\le J$,
\begin{equation}\label{eq:score-marginal}
\partial_{z_j}\log\bar w=\E_w\Big[\frac{\vartheta_j\circ x^+}{x_1}+\frac{z_j}{x_1^2}\,\Big|\,z\Big]+2a_jz_j .
\end{equation}
In particular, with $h=\log\bar w$,
\begin{equation}\label{mc-eq:te14}
z_j\partial_jh=\E_w\Big[\frac{z_j}{x_1}\,\vartheta_j\circ x^++\frac{z_j^2}{x_1^2}\,\Big|\,z\Big]+2a_jz_j^2 .
\end{equation}
\end{lemma}

\begin{proof}
Let $f^+=w\gamma$ be the Lebesgue density of $\widehat\rho^+$, and let $p(z)=\int f^+(z,v)\,dv$. The third part of \Cref{lem:score-chart} implies that $\partial_jf^+$ exists in $L^1(\R^{N-1})$ and is given by \eqref{eq:score-jacobian}. For $\psi\in C^\infty_c(\R^{J-1})$, we use the definition of the weak derivative with the test function $\psi(z)\chi_n(v)$, where $\chi_n\in C_c^\infty(\R^{N-J})$ take values in $[0,1]$ and increase to one, and let $n\to\infty$ by dominated convergence. This shows that $p\in W^{1,1}(\R^{J-1})$ with $\partial_jp(z)=\int\partial_jf^+(z,v)\,dv$, that is, $\partial_jp=p\,\E_w[\vartheta_j\circ x^+/x_1+z_j/x_1^2\mid z]$ on $\{p>0\}$. Here the conditional law of $v$ given $z$ is the same under $f^+(z,v)\,dv/p(z)$ and under $w(z,v)\,G_{\mathrm v}(dv)/\bar w(z)$. Finally $\bar w=p/\gamma_{\mathrm z}$, where $\gamma_{\mathrm z}(z)=\prod_{j=2}^J\sqrt{a_j/\pi}e^{-a_jz_j^2}$ is smooth and positive, and $\partial_j\log\gamma_{\mathrm z}=-2a_jz_j$. We obtain \eqref{eq:score-marginal}, and \eqref{mc-eq:te14} follows on multiplying by $z_j$.
\end{proof}

\paragraph{Standardized coordinates.}
For the rest of this section we assume
\begin{equation}\label{mc-eq:hv1}
0=a_1<a=a_2\le a_3\le\cdots\le a_J\le C_Ja,\qquad\theta>0,\qquad m=\theta Na ,
\end{equation}
for a fixed integer $J\ge2$ and a constant $C_J\ge1$; the coefficients $a_k$ with $k>J$ are arbitrary real numbers. In the applications, $\theta$ is the top fraction $\theta_N$ and $m=m_N$, as in \eqref{eq:model-cold-parameters}. We write
\begin{equation}\label{mc-eq:hv2}
\mathbf z(x)=\big(\sqrt{2a_2}\,x_2,\dots,\sqrt{2a_J}\,x_J\big)\in\R^{J-1}
\end{equation}
for the standardized coordinates. This scaling sends $\bigotimes_{j=2}^J\cN(0,(2a_j)^{-1})$ to $\cN(0,I_{J-1})$.

\begin{lemma}[Fisher information of the standardized coordinates]\label{csh-lem:graph-fisher}
Assume \eqref{mc-eq:hv1} with $m\ge1$, and let $s,K_0,C_0>0$. Let $\widehat\rho$ be a probability measure on $S_N$ that is invariant under $R_1$ and satisfies
\begin{equation}\label{mc-eq:hv5}
\widehat\rho\big(\{x_1^2<s\theta N\}\cup\{|\mathbf z(x)|>K_0\}\big)=0 .
\end{equation}
Suppose that $\widehat\rho$ has weak $K_{1j}$-scores $\vartheta_j$ with
\begin{equation}\label{mc-eq:hv6}
\E_{\widehat\rho}|\vartheta_j|^2\le C_0\,m,\qquad2\le j\le J .
\end{equation}
Then the law of $\mathbf z(x)$ under $\widehat\rho$ has a density $p$ with
\begin{equation}\label{mc-eq:hv7}
\mathrm{FI}(p)\le\frac{(J-1)C_0}{s}+\frac{K_0^2}{2s^2},\qquad\supp p\subset\{|\mathbf z|\le K_0\}.
\end{equation}
\end{lemma}

\begin{proof}
Let $f^+$ be the Lebesgue density of $\widehat\rho^+$, and change variables to $(\mathbf z,v)$ with $\mathbf z_j=\sqrt{2a_j}\,y_j$ for $2\le j\le J$. The joint density of $(\mathbf z,v)$ is $Q(\mathbf z,v)=f^+(y)\prod_{j=2}^J(2a_j)^{-1/2}$. We have $\partial_{\mathbf z_j}=(2a_j)^{-1/2}\partial_{y_j}$ and $y_j=\mathbf z_j/\sqrt{2a_j}$, and by the third part of \Cref{lem:score-chart},
\begin{equation}\label{mc-eq:hv8}
\partial_{\mathbf z_j}\log Q=\frac{\vartheta_j\circ x^+}{\sqrt{2a_j}\,x_1}+\frac{\mathbf z_j}{2a_jx_1^2}
\end{equation}
almost everywhere on $\{Q>0\}$, and $\partial_{\mathbf z_j}Q=0$ almost everywhere on $\{Q=0\}$. On the support of $\widehat\rho$, we have $a_jx_1^2\ge a\,s\theta N=sm$, because $a_j\ge a$. Using $(\alpha+\beta)^2\le2\alpha^2+2\beta^2$, \eqref{mc-eq:hv6}, $|\mathbf z|\le K_0$, and $m\ge1$, we have
\begin{equation}\label{mc-eq:hv9}
\sum_{j=2}^J\int Q\,|\partial_{\mathbf z_j}\log Q|^2\,d\mathbf z\,dv
\le\sum_{j=2}^J\Big(\frac{\E_{\widehat\rho}|\vartheta_j|^2}{sm}+\frac{\E_{\widehat\rho}\mathbf z_j^2}{2s^2m^2}\Big)
\le\frac{(J-1)C_0}{s}+\frac{K_0^2}{2s^2}.
\end{equation}
Let $p(\mathbf z)=\int Q(\mathbf z,v)\,dv$. As in the proof of \Cref{lem:score-marginal-score}, $\partial_jp(\mathbf z)=\int\partial_{\mathbf z_j}Q(\mathbf z,v)\,dv$. By the Cauchy--Schwarz inequality on each fiber, we have $|\partial_jp|^2\le p\int Q\,|\partial_{\mathbf z_j}\log Q|^2\,dv$, and in particular $\partial_jp=0$ where $p=0$. Dividing by $p$, integrating in $\mathbf z$, and summing over $j$, we deduce \eqref{mc-eq:hv7} from \eqref{mc-eq:hv9}.
\end{proof}

We can now upgrade weak convergence of the standardized coordinates to convergence in total variation. A path weight in the sense of \eqref{mc-eq:sr3} is written $W=\Phi(\xi,X|_I)$, and for $2\le j\le J$ we write $\Theta^{(1j)}_\varepsilon$ for the path rotations in the $(1,j)$-plane with the linear ramp on $I$.

\begin{corollary}[Total variation convergence of finitely many coordinates]\label{csh-cor:cold-head}
For each $N$, let $a_1,\dots,a_N$ and $\theta=\theta_N$ satisfy \eqref{mc-eq:hv1}, with $J$ and $C_J$ independent of $N$ and $m=\theta Na\to\infty$. Let $X$ solve \eqref{mc-eq:sr1} with $X_0\sim\nu_N$, let $t_N\ge1/a$ be deterministic, and let $\mu_N$ be the law of $\mathbf z(X_{t_N})$. Suppose that $\mu_N\Rightarrow\mu$, where $\mu$ is a probability measure on $\R^{J-1}$ with $\mathrm{FI}(\mu)<\infty$. Suppose further that for every $\delta\in(0,1)$ there exist $s,L,B>0$, independent of $N$, and for every $N$ a random variable $W_N$ and a function $\eta_N^0$, with the following properties.
\begin{enumerate}
\item $W_N=\Phi_N(\xi_N,X|_{I_N})$ is a path weight for the final interval $I_N=[t_N-1/a,t_N]$ and an open set $D_N$, as in \eqref{mc-eq:sr3}. The set $D_N$ is invariant under all rotations of $x_1,\dots,x_J$ and contained in $\{\sum_{k\le J}x_k^2<L\theta N\}$. For every $2\le j\le J$ and $\varepsilon\in\R$, the function $\Phi_N$ is invariant under $\Theta^{(1j)}_\varepsilon$. The measure $A\mapsto\E[W_N\ind_{\{X_{t_N}\in A\}}]$ is invariant under $R_1$.
\item $\eta_N^0\in C^1(S_N)$ takes values in $[0,1]$, is invariant under $R_1$, vanishes on $\{x_1^2<s\theta N\}$, and satisfies $|K_{1j}\eta_N^0|\le B(\eta_N^0)^{1/2}$ for $2\le j\le J$.
\item $\liminf_{N\to\infty}\E\big[W_N\,\eta_N^0(X_{t_N})\big]\ge1-\delta$.
\end{enumerate}
Then $\|\mu_N-\mu\|_{\TV}\to0$.
\end{corollary}

\begin{proof}
Fix $\delta\in(0,1/6)$ and the corresponding $s,L,B$, $W_N$, and $\eta^0_N$. We construct approximating laws for \Cref{csh-thm:weak-to-tv}.

\paragraph{A cutoff in the standardized coordinates.}
Let $\psi\in C^\infty(\R;[0,1])$ equal one on $(-\infty,1]$ and zero on $[2,\infty)$, and for $K_0>0$ let $\psi_{K_0}(\mathbf z)=\psi(|\mathbf z|/K_0)^2$. Then $|\nabla\psi_{K_0}|\le(2\|\psi'\|_\infty/K_0)\,\psi_{K_0}^{1/2}$. We fix $K_0$ such that $\mu(|\mathbf z|\ge K_0)\le\delta$. The function $1-\psi_{K_0}$ is bounded, continuous, and vanishes on $\{|\mathbf z|\le K_0\}$, and weak convergence implies that $\limsup_N\E[1-\psi_{K_0}(\mathbf z(X_{t_N}))]\le\delta$. Let $\eta_N=\eta_N^0\,\psi_{K_0}\circ\mathbf z$ and $U_N=W_N\eta_N(X_{t_N})$. From the third hypothesis, we conclude that
\begin{equation}\label{eq:score-head-mass}
\liminf_N\E U_N\ge\liminf_N\E\big[W_N\eta_N^0(X_{t_N})\big]-\limsup_N\E\big[1-\psi_{K_0}(\mathbf z(X_{t_N}))\big]\ge1-2\delta .
\end{equation}

\paragraph{Scores of the weighted endpoint law.}
Let $\rho_N=\rho^{W_N}$ be the endpoint law weighted by $W_N$, with normalizing mass $\E W_N$. We have $\E W_N\ge\E U_N\ge1/2$ for large $N$, and \Cref{csr-cor:cold-scale} with $p=1$ and $z_0=1/2$ gives $\E_{\rho_N}|K_{1j}\log(d\rho_N/d\nu_N)|^2\le Cm$ for $2\le j\le J$, with $C$ depending only on $L$ and $C_J$. The law $\rho_N$ is concentrated on $D_N$, where $x_1^2\le L\theta N$. We have $K_{1j}\mathbf z=\sqrt{2a_j}\,x_1e_j$ and $a_j\le C_Ja$, so that $|K_{1j}\mathbf z|\le(2C_JLm)^{1/2}$ on $D_N$. Using the product rule, we find that, $\rho_N$-almost everywhere,
\begin{equation}\label{mc-eq:hv12}
|K_{1j}\eta_N|\le B(\eta_N^0)^{1/2}\psi_{K_0}+\eta_N^0\,\frac{2\|\psi'\|_\infty}{K_0}\,\psi_{K_0}^{1/2}(2C_JLm)^{1/2}\le B'\sqrt m\,\eta_N^{1/2}
\end{equation}
for $m\ge1$, where $B'$ depends on $B$, $K_0$, $C_J$, and $L$. Here we used $\psi_{K_0}\le\psi_{K_0}^{1/2}$ and $\eta_N^0\le(\eta_N^0)^{1/2}$. The normalizer of $\eta_N\rho_N$ is $\int\eta_N\,d\rho_N=\E U_N/\E W_N\ge\E U_N\ge1/2$ for large $N$. \Cref{csh-lem:cut-score} with $p=1$ implies that the normalized cutoff-weighted law $\widehat\rho_N=\eta_N\rho_N/\int\eta_N\,d\rho_N$ has weak $K_{1j}$-scores with second moments at most $C'm$, where $C'$ depends on $\delta$ through $B,K_0,L$. It is invariant under $R_1$, by the first two hypotheses and because $\mathbf z$ does not involve $x_1$, and it satisfies \eqref{mc-eq:hv5} with $s$ and $2K_0$ in place of $K_0$. Using \Cref{csh-lem:graph-fisher}, we find that the law $\widehat\mu_N$ of $\mathbf z$ under $\widehat\rho_N$ satisfies $\mathrm{FI}(\widehat\mu_N)\le C_\delta$ for large $N$, with $C_\delta$ independent of $N$.

\paragraph{Conclusion.}
The law $\widehat\mu_N$ is the law of $\mathbf z(X_{t_N})$ under $(U_N/\E U_N)\PP$. Combining \Cref{lem:score-domination} and \eqref{eq:score-head-mass}, we find $\limsup_N\|\mu_N-\widehat\mu_N\|_{\TV}\le\limsup_N(1-\E U_N)\le2\delta$. The second statement of \Cref{csh-thm:weak-to-tv}, applied with $2\delta$ in place of $\delta$, completes the proof.
\end{proof}

\begin{remark}[Gaussian convolutions as limits]\label{rem:score-convolution-limits}
By \Cref{csh-lem:convolution-fisher}, every limit of the form $\mu=\lambda*\cN(0,I_{J-1})$ satisfies $\mathrm{FI}(\mu)\le J-1$, for an arbitrary probability measure $\lambda$. In the low-temperature sections, $\mu$ is the law of the sum of a standard Gaussian vector and an independent multiple of a standard Cauchy variable in the first coordinate. Its Fisher information is finite although the Cauchy variable has no moments.
\end{remark}

\section{Conditional relative entropy of the remaining coordinates}\label{sec:score-entropy}

In this section, $a_1=0<a_i$ for $2\le i\le N$, so that $F(x)=\sum_{i\ge2}a_ix_i^2$ and the Gaussian product law $G$ of \eqref{eq:score-gaussian} is defined. We fix $2\le J\le N-1$ and use the splitting $y=(z,v)$ of \Cref{sec:score-coordinates}. We study the relative entropy of the remaining coordinates $v$ given $z$, with respect to their Gaussian law $G_{\mathrm v}$. In \Cref{sec:score-chart-entropy}, we write the generator in the chart and prove a logarithmic Sobolev inequality for this conditional relative entropy. \Cref{sec:score-weighted-logs} contains moment bounds for logarithms of densities. \Cref{sec:score-entropy-identity} computes the time derivative of the conditional relative entropy along the diffusion, and \Cref{sec:score-dissipation} bounds it under a cutoff function adapted to the approach to the critical temperature.

\subsection{The generator in the chart and a logarithmic Sobolev inequality}\label{sec:score-chart-entropy}

For $y\in U_N$, let
\[
\mathfrak g(y)=I-\frac{yy^\T}N,\qquad\Gamma(\varphi,\psi)=\nabla\varphi^\T\mathfrak g\nabla\psi,\qquad\Gamma(\varphi)=\Gamma(\varphi,\varphi).
\]
The matrix $\mathfrak g(y)$ is the inverse of the metric $I+yy^\T/x_1^2$ of $S_N$ in the chart, with eigenvalues $1$ and $x_1^2/N$. If $\varphi$ is a function on $S_N$ with $\varphi(x)=\psi(y(x))$ for $x_1>0$, then $|\nabla_{S_N}\varphi|^2(x^+(y))=\Gamma(\psi)(y)$, so $\Gamma$ is the carré du champ of $L$ in the chart. For a smooth vector field $V$ on $U_N$, let $\operatorname{div}_GV=\gamma^{-1}\operatorname{div}(\gamma V)$, and let $L_G\psi=\operatorname{div}_G(\mathfrak g\nabla\psi)$. By the divergence theorem, for $\varphi,\psi\in C^2(U_N)$, one of which has compact support in $U_N$,
\begin{equation}\label{eq:score-chart-ibp}
\int\varphi\,L_G\psi\,dG=-\int\Gamma(\varphi,\psi)\,dG .
\end{equation}

\begin{lemma}[The generator in the chart]\label{lem:score-chart-generator}
For $\psi\in C^2(\R^{N-1})$, let $\varphi=\psi\circ y$ on $S_N$. Then $L\varphi=(L\psi)\circ y$ on $\{x_1>0\}$, where
\begin{equation}\label{mc-eq:te20}
L\psi=\operatorname{div}_G(\mathfrak g\nabla\psi)+\frac yN\cdot\nabla\psi .
\end{equation}
\end{lemma}

\begin{proof}
Using \eqref{mc-eq:sr1}, we see that the generator acts on $\varphi=\psi(x_2,\dots,x_N)$ as $\sum_{k,l\ge2}\Pi(x)_{kl}\partial_k\partial_l\psi+\sum_{k\ge2}\mathbf b_k(x)\partial_k\psi$. For $k,l\ge2$ we have $\Pi(x)_{kl}=\mathfrak g(y)_{kl}$. Using $\nabla F=2(a_kx_k)_k$ and $x\cdot\nabla F=2F$, we find $\nabla_{S_N}F=\nabla F-(2F/N)x$ and $\mathbf b_k=[-\frac{N-1}N-2a_k+\frac{2F}N]y_k$ for $k\ge2$. On the other hand, $L_G\psi=\mathfrak g:\nabla^2\psi+(\operatorname{div}\mathfrak g+\mathfrak g\nabla\log\gamma)\cdot\nabla\psi$. In dimension $N-1$, we have $(\operatorname{div}\mathfrak g)_k=-N^{-1}\sum_l\partial_l(y_ky_l)=-y_k$, and $\mathfrak g\nabla\log\gamma=-2\diag(a)y+(2F/N)y$ because $y\cdot\diag(a)y=F$. Then the drift of $L_G$ is $[-1-2a_k+2F/N]y_k$, which differs from $\mathbf b_k$ by $y_k/N$. This proves \eqref{mc-eq:te20}. In the uses below, a test in $C^\infty_c(D^+)$ is extended by zero to $\R^{N-1}$, so it belongs to this class; invariance under $R_1$ transfers the resulting integral identity to the folded measure.
\end{proof}

The coefficient one in front of $(y/N)\cdot\nabla\psi$ reflects the dimension $N-1$ of the chart. It produces the term $1$ in the factor $1+S$ in \eqref{mc-eq:te21} below.

\paragraph{Conditional relative entropy.}
Let $w$ be a probability density with respect to $G$. With $\bar w$ and $\E_w[\,\cdot\mid z]$ as in \Cref{sec:score-coordinates}, let $h=\log\bar w$ on $\{\bar w>0\}$ and $g=\log w-h$ on $\{w>0\}$. We write $\E_w$ for expectations under the probability measure $wG$, and
\begin{equation}\label{eq:score-H-D}
\mathscr H(w)=\int wg\,dG,\qquad\mathscr D(w)=\int w\,\Gamma(g)\,dG ,
\end{equation}
where $\mathscr D(w)$ is defined when $w\in C^\infty(\R^{N-1})$ has compact support in $U_N$. Then $\mathscr H(w)=\KL(wG\Vert(\bar wG_{\mathrm z})\otimes G_{\mathrm v})\in[0,\infty]$ is the relative entropy of the law $wG$ with respect to the product of its own $z$-marginal and the Gaussian law of the remaining coordinates. Equivalently, it is the average over $z$ of the relative entropy of the conditional law of $v$ given $z$ with respect to $G_{\mathrm v}$. We call it the \emph{conditional relative entropy of the remaining coordinates} with respect to $G_{\mathrm v}$. If $\KL(wG\Vert G)<\infty$, then
\begin{equation}\label{eq:score-chain-rule}
\KL(wG\Vert G)=\KL(\bar wG_{\mathrm z}\Vert G_{\mathrm z})+\mathscr H(w).
\end{equation}
This is the chain rule for relative entropy (see \cite[Theorem~2.5.3 and Section~8.5]{CoverThomas2006}), and we include its short proof. By Jensen's inequality on each fiber, applied to the convex function $x\log x$, we have $\int\bar w\log\bar w\,dG_{\mathrm z}\le\int w\log w\,dG<\infty$; since $x\log x\ge-1/e$, both $w\log w$ and $\bar w\log\bar w$ are integrable. On $\{w>0\}$, we have $\log w=\log\bar w+g$, and Fubini's theorem gives $\int w\log\bar w\,dG=\int\bar w\log\bar w\,dG_{\mathrm z}$. Hence $\int w\log w\,dG=\int\bar w\log\bar w\,dG_{\mathrm z}+\int wg\,dG$, which is \eqref{eq:score-chain-rule}.
The quantity $\mathscr D(w)$ uses the full metric $\mathfrak g$ applied to the gradient of $g$ in all variables. The next lemma separates its part in the $v$ variables.

\begin{lemma}[The metric of the remaining coordinates]\label{lem:score-schur}
Let $y=(z,v)\in U_N$ and $x_1^2=N-|z|^2-|v|^2$.
\begin{enumerate}
\item Let $A_v=I-vv^\T/(N-|z|^2)$. For $\pi=(\pi_z,\pi_v)\in\R^{J-1}\times\R^{N-J}$, let $\pi_z'=\pi_z-z\,(v\cdot\pi_v)/(N-|z|^2)$. Then
\begin{equation}\label{mc-eq:te25}
\pi^\T\mathfrak g\,\pi=\pi_z'^\T\Big(I-\frac{zz^\T}N\Big)\pi_z'+\pi_v^\T A_v\pi_v .
\end{equation}
In particular $\Gamma(\varphi)\ge\nabla_v\varphi^\T A_v\nabla_v\varphi$. Moreover $A_v$ is positive definite and
\[
v^\T A_v^{-1}v=\frac{(N-|z|^2)\,|v|^2}{x_1^2}.
\]
\item Let $b>0$ with $b\le a_i$ for all $i>J$, and suppose that $b\sum_{i>J}v_i^2/a_i\le d\,x_1^2$ for some $d>0$. Then
\begin{equation}\label{mc-eq:te27}
A_v\ge\frac b{1+d}\diag\big(a_i^{-1}\big)_{i>J}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We write $\mathfrak g$ in blocks: $\mathfrak g_{zz}=I-zz^\T/N$, $\mathfrak g_{zv}=-zv^\T/N$, and $\mathfrak g_{vv}=I-vv^\T/N$. By the rank-one inverse formula of Bartlett \cite{Bartlett1951}, usually called the Sherman--Morrison formula \cite{ShermanMorrison1950}, $\mathfrak g_{zz}^{-1}=I+zz^\T/(N-|z|^2)$, and a direct computation shows that $\mathfrak g_{zz}^{-1}\mathfrak g_{zv}\pi_v=-z\,(v\cdot\pi_v)/(N-|z|^2)$ and
\[
\mathfrak g_{vv}-\mathfrak g_{zv}^\T\mathfrak g_{zz}^{-1}\mathfrak g_{zv}=I-\frac{vv^\T}N-\frac{|z|^2\,vv^\T}{N(N-|z|^2)}=A_v .
\]
The identity in \eqref{mc-eq:te25} is the completion of the square $\pi^\T\mathfrak g\pi=(\pi_z+\mathfrak g_{zz}^{-1}\mathfrak g_{zv}\pi_v)^\T\mathfrak g_{zz}(\pi_z+\mathfrak g_{zz}^{-1}\mathfrak g_{zv}\pi_v)+\pi_v^\T A_v\pi_v$, and the first term is nonnegative. Using the Sherman--Morrison formula again, we find $A_v^{-1}=I+vv^\T/x_1^2$ and $v^\T A_v^{-1}v=|v|^2+|v|^4/x_1^2=|v|^2(N-|z|^2)/x_1^2$.

For the second part, let $D_0=\diag(1-b/((1+d)a_i))_{i>J}$, a positive definite diagonal matrix. For a positive definite $D_0$ and $s_0>0$, the matrix $D_0-vv^\T/s_0$ is positive semidefinite if and only if $v^\T D_0^{-1}v\le s_0$, as one sees by conjugating with $D_0^{-1/2}$. Since $b\le a_i$, we have $1/(1-b/((1+d)a_i))=1+b/((1+d)a_i-b)\le1+b/(da_i)$, and therefore
\[
v^\T D_0^{-1}v\le|v|^2+\frac bd\sum_{i>J}\frac{v_i^2}{a_i}\le|v|^2+x_1^2=N-|z|^2 .
\]
We conclude that $D_0\ge vv^\T/(N-|z|^2)$, which is equivalent to \eqref{mc-eq:te27}.
\end{proof}

The Gaussian logarithmic Sobolev inequality is due to Gross \cite{Gross1975}. We use it in the following form: if $\mathsf G$ is the standard Gaussian measure on $\R^n$ and $\phi\ge0$ is smooth with $0<\int\phi\,d\mathsf G<\infty$, then
\begin{equation}\label{eq:score-gaussian-lsi}
\int\phi\log\frac{\phi}{\int\phi\,d\mathsf G}\,d\mathsf G\le\frac12\int\frac{|\nabla\phi|^2}{\phi}\,d\mathsf G .
\end{equation}
Here $0\log0=0$, and $|\nabla\phi|^2/\phi$ is set to zero on $\{\phi=0\}$, where $\nabla\phi=0$ because $\phi$ is smooth and nonnegative; the energy integral may equal $+\infty$. The identically zero function has entropy and energy zero. See \cite[Theorem~2.7, (9), p.~5]{Gentil2010}.
Applying \eqref{eq:score-gaussian-lsi} to $\phi(\Sigma^{1/2}\cdot)$ with $\Sigma=\diag((2a_i)^{-1})_{i>J}$, we obtain, for smooth $\phi\ge0$ on $\R^{N-J}$ with $\int\phi\,dG_{\mathrm v}=1$,
\begin{equation}\label{eq:score-anisotropic-lsi}
\int\phi\log\phi\,dG_{\mathrm v}\le\sum_{i>J}\frac1{4a_i}\int\frac{(\partial_{v_i}\phi)^2}{\phi}\,dG_{\mathrm v}.
\end{equation}

\begin{proposition}[A logarithmic Sobolev inequality for the conditional relative entropy]\label{prop:score-conditional-lsi}
Let $w\in C^\infty(\R^{N-1})$ be a nonnegative probability density with respect to $G$, with compact support in $U_N$, and let $b,d$ be as in the second part of \Cref{lem:score-schur}. Suppose that $b\sum_{i>J}v_i^2/a_i\le d\,x_1^2$ at every point of $\{w>0\}$. Then
\begin{equation}\label{eq:score-conditional-lsi}
\mathscr H(w)\le\frac{1+d}{4b}\,\mathscr D(w).
\end{equation}
\end{proposition}

\begin{proof}
Fix $z$ with $\bar w(z)>0$ and let $\phi(v)=w(z,v)/\bar w(z)$, a smooth nonnegative function with $\int\phi\,dG_{\mathrm v}=1$. Then $\int\phi\log\phi\,dG_{\mathrm v}=\E_w[g\mid z]$ and, on $\{\phi>0\}$, $(\partial_{v_i}\phi)^2/\phi=\phi\,(\partial_{v_i}g)^2$. Where $\phi=0$, also $\nabla\phi=0$. By \eqref{eq:score-anisotropic-lsi}, \eqref{mc-eq:te27}, and \eqref{mc-eq:te25}, we have
\[
\begin{aligned}
\E_w[g\mid z]&\le\frac14\E_w\big[\nabla_vg^\T\diag(a_i^{-1})\nabla_vg\mid z\big]\\
&\le\frac{1+d}{4b}\E_w\big[\nabla_vg^\T A_v\nabla_vg\mid z\big]\le\frac{1+d}{4b}\E_w\big[\Gamma(g)\mid z\big].
\end{aligned}
\]
Multiplying by $\bar w(z)$ and integrating with respect to $G_{\mathrm z}$ yields \eqref{eq:score-conditional-lsi}.
\end{proof}

Keeping the matrix $A_v$ leads to the constant $(1+d)/(4b)$, close to the Gaussian value $1/(4b)$ when $d$ is small. Replacing $A_v$ by its smallest eigenvalue $x_1^2/(N-|z|^2)$ would lose a factor of order one, which the applications cannot afford.

\subsection{Weighted logarithmic moments}\label{sec:score-weighted-logs}

The entropy identity below contains logarithms of densities multiplied by powers of a cutoff function. The next lemma bounds them using only an $L^p$ bound on the density, with no lower bound on it. We formulate this measure-theoretic statement on an arbitrary product of probability spaces.

\begin{lemma}[Weighted logarithmic moments]\label{cce-lem:weighted-logs}
Let $G=G_{\mathrm z}\otimes G_{\mathrm v}$ be a product probability measure on a product space $E_{\mathrm z}\times E_{\mathrm v}$. Let $f\ge0$ be measurable with $\int f\,dG\le1$ and
\[
\log\int f^p\,dG\le C_pA
\]
for some $p>1$, $C_p>0$, and $A\ge2$. Let $\eta$ be measurable with values in $[0,1]$, let $Z=\int\eta f\,dG\ge z_0>0$, and let $w=\eta f/Z$ and $\bar w(z)=\int w(z,v)\,G_{\mathrm v}(dv)$. On $E=\{0<w<\infty,\ 0<\bar w<\infty\}$ set $g=\log w-\log\bar w$, and set $g=0$ elsewhere. Then for every $r\in[1,\infty)$ and $\alpha_0\in(0,1]$,
\begin{equation}\label{mc-eq:te10}
\sup_{\alpha\in[\alpha_0,1]}\int_E f\eta^\alpha\big(|g|^r+|\log w|^r+|\log\bar w|^r\big)\,dG\le C_rA^r ,
\end{equation}
where $C_r$ depends only on $r,\alpha_0,p,C_p$, and $z_0$. Moreover $0\le\int wg\,dG\le CA$, with $C$ depending only on $p$, $C_p$, and $z_0$.
\end{lemma}

For every $\alpha>0$, the set $E$ has full $f\eta^\alpha G$-measure on $\{w>0\}$. Indeed, the $L^p$ assumption makes $f$ finite almost everywhere, $\int\bar w\,dG_{\mathrm z}=1$ makes $\bar w$ finite almost everywhere, and Tonelli's theorem gives $w=0$ almost everywhere over the fibers where $\bar w=0$. On the latter fibers this also gives $f\eta^\alpha=0$ almost everywhere. Thus the estimates do not depend on how the logarithms are defined on the exceptional set.

\begin{proof}
Throughout, $C$ denotes a constant depending only on $r,\alpha_0,p,C_p,z_0$. Note that $z_0\le Z\le1$. All density identities and fiber inequalities below are understood almost everywhere. In integrals over the product space, expressions involving $\log w$ or $\log\bar w$ are taken to be zero off $E$.

\paragraph{Step 1: moments slightly above one.}
Hölder's inequality shows that $\log\int f^{1+e}\,dG$ is a convex function of $e\in[0,p-1]$. Since it is at most $0$ at $e=0$ and at most $C_pA$ at $e=p-1$, we have $\int f^{1+e}\,dG\le\exp(C_pAe/(p-1))$. We choose $e=(p-1)/A\le(p-1)/2$, so that $\int f^{1+e}\,dG\le e^{C_p}$. Since $w\le f/z_0$, $z_0\le1$, and $1+e\le(p+1)/2$, we find $\int w^{1+e}\,dG\le z_0^{-(1+e)}\int f^{1+e}\,dG\le z_0^{-(p+1)/2}e^{C_p}$, and by Jensen's inequality on each fiber the functions $\bar w$ and $\bar f(z)=\int f(z,v)\,G_{\mathrm v}(dv)$ satisfy
\begin{equation}\label{eq:score-marginal-moments}
\int\bar w^{1+e}\,dG_{\mathrm z}\le z_0^{-(p+1)/2}e^{C_p},\qquad\int\bar f^{1+e}\,dG_{\mathrm z}\le e^{C_p}.
\end{equation}

\paragraph{Step 2: the logarithms of $f$, $\eta$, and $Z$.}
On $\{f\le1\}$, we have $f|\log f|^r\le(r/e_{\mathrm E})^r$, where $e_{\mathrm E}$ is Euler's number. On $\{f>1\}$, by Markov's inequality, we have $\int_{\{\log f>x\}}f\,dG\le e^{-(p-1)x}\int f^p\,dG\le e^{C_pA-(p-1)x}$, and this integral is also at most $1$. Let $x_0=2C_pA/(p-1)$. For $x\ge x_0$, we have $C_pA-(p-1)x\le-(p-1)x/2$, and therefore
\[
\int f(\log f)_+^r\,dG=\int_0^\infty rx^{r-1}\int_{\{\log f>x\}}f\,dG\,dx\le x_0^r+\int_0^\infty rx^{r-1}e^{-(p-1)x/2}\,dx\le CA^r .
\]
Further, $\eta^\alpha|\log\eta|^r\le(r/(\alpha_0e_{\mathrm E}))^r$ for $\alpha\ge\alpha_0$, and $|\log Z|\le\log(1/z_0)$. We have $\log w=\log f+\log\eta-\log Z$ on $\{w>0\}$, and these bounds prove the part of \eqref{mc-eq:te10} that concerns $\log w$.

\paragraph{Step 3: the logarithm of the marginal.}
Let $k_\alpha(z)=\int f\eta^\alpha\,dG_{\mathrm v}$. By Hölder's inequality on the fiber with exponents $1/\alpha$ and $1/(1-\alpha)$,
\[
k_\alpha=\int(f\eta)^\alpha f^{1-\alpha}\,dG_{\mathrm v}\le(Z\bar w)^\alpha\,\bar f^{1-\alpha},
\]
and in particular $k_\alpha=0$ where $\bar w=0$. On $\{0<\bar w\le1\}$, we have $k_\alpha|\log\bar w|^r\le\bar w^\alpha|\log\bar w|^r\bar f^{1-\alpha}\le C\bar f^{1-\alpha}$, and $\int\bar f^{1-\alpha}\,dG_{\mathrm z}\le1$ by Jensen's inequality. On $\{\bar w>1\}$, the inequality $(\log x)^r\le(r/e_{\mathrm E})^rx$ for $x\ge1$, applied to $x=\bar w^e$, gives $(\log\bar w)^r\le(rA/((p-1)e_{\mathrm E}))^r\bar w^e$. Using Hölder's inequality with exponents $(1+e)/(\alpha+e)$ and $(1+e)/(1-\alpha)$ and \eqref{eq:score-marginal-moments}, we find
\[
\begin{aligned}
\int_{\{\bar w>1\}}k_\alpha(\log\bar w)^r\,dG_{\mathrm z}&\le CA^r\int\bar w^{\alpha+e}\bar f^{1-\alpha}\,dG_{\mathrm z}\\
&\le CA^r\Big(\int\bar w^{1+e}dG_{\mathrm z}\Big)^{\frac{\alpha+e}{1+e}}\Big(\int\bar f^{1+e}dG_{\mathrm z}\Big)^{\frac{1-\alpha}{1+e}}\le CA^r ;
\end{aligned}
\]
for $\alpha=1$, the second factor is absent. We have $\int f\eta^\alpha|\log\bar w|^r\,dG=\int k_\alpha|\log\bar w|^r\,dG_{\mathrm z}$, and this proves the part of \eqref{mc-eq:te10} that concerns $\log\bar w$, and the bound for $g=\log w-\log\bar w$ follows.

\paragraph{Step 4: the entropy.}
The integral $\int wg\,dG$ is the relative entropy $\KL(wG\Vert(\bar wG_{\mathrm z})\otimes G_{\mathrm v})\ge0$. The functions $w\log w$ and $w\log\bar w$ are integrable by Steps~2 and~3 with $\alpha=1$. On $\{w>0\}$, we have $\log w=\log\bar w+g$, and Fubini's theorem gives $\int w\log\bar w\,dG=\int\bar w\log\bar w\,dG_{\mathrm z}\ge0$, by Jensen's inequality for the convex function $x\log x$ and $\int\bar w\,dG_{\mathrm z}=1$. Hence $\int wg\,dG\le\int w\log w\,dG=\KL(wG\Vert G)$. By Jensen's inequality under the probability measure $wG$ and $w\le f/z_0$,
\[
\int w\log w\,dG=\frac{\int w\log w^{p-1}\,dG}{p-1}\le\frac{\log\int w^p\,dG}{p-1}\le\frac{C_pA+p\log(1/z_0)}{p-1}\le CA .
\]
This completes the proof.
\end{proof}

\subsection{The time derivative of the conditional relative entropy}\label{sec:score-entropy-identity}

We adapt the classical entropy dissipation calculation for diffusion semigroups \cite[Proposition~5.2.2, (5.2.3), p.~245]{BakryGentilLedoux2014} to the conditional entropy and cutoff-weighted endpoint law; all additional terms are derived below. Let $T\ge0$, let $\Psi$ be an $\mathcal F_T$-measurable random variable with values in $[0,1]$, let $D\subset S_N$ be open (possibly $D=S_N$), and let $\sigma_t$ be the endpoint subprobability measures \eqref{eq:score-sigma} of \Cref{lem:score-regularity}. We assume that $D$ and $\sigma_T$ are invariant under $R_1$, so that every $\sigma_t$ is. Let
\[
D^+=\{y\in U_N:x^+(y)\in D\}.
\]
For $t>T$, the measure $\sigma_t^+$ vanishes outside $D^+$ up to a null set, and, by \Cref{lem:score-regularity} and the first part of \Cref{lem:score-chart}, it has a density $f_t$ with respect to $G$ such that $(t,y)\mapsto f_t(y)$ is smooth on $(T,\infty)\times D^+$. Applying \eqref{eq:score-forward} to $\varphi=\psi\circ y$ for $\psi\in C^\infty_c(D^+)$, and using \Cref{lem:score-chart-generator} and the invariance under $R_1$, we obtain the weak forward equation
\begin{equation}\label{eq:score-forward-chart}
\frac d{dt}\int\psi f_t\,dG=\int f_t\,L\psi\,dG\qquad(t>T,\ \psi\in C^\infty_c(D^+)),
\end{equation}
where $L$ is the operator \eqref{mc-eq:te20}. Let $\zeta\in C^\infty(\R^{N-1})$ take values in $[0,1]$ and have compact support in $D^+$, let $k\ge3$ be an integer, and let $\eta=\zeta^k$. Let $\mathcal T\subset(T,\infty)$ be an open interval on which $Z_t=\int\eta f_t\,dG>0$. For $t\in\mathcal T$, let
\begin{equation}\label{mc-eq:te5}
w_t=\frac{\eta f_t}{Z_t},\qquad\bar w_t(z)=\int w_t(z,v)\,G_{\mathrm v}(dv),\qquad h_t=\log\bar w_t,\qquad g_t=\log w_t-h_t ,
\end{equation}
and let $\mathscr H(t)=\mathscr H(w_t)$, $\mathscr D(t)=\mathscr D(w_t)$, and $S_t=z\cdot\nabla h_t$. The functions $w_t$ are smooth with compact support in $D^+$, so \eqref{eq:score-H-D} applies. We write $\E_w$ for $\E_{w_t}$ and omit the index $t$ when no confusion arises. Recall that $\Gamma(\varphi,\log\eta)=\Gamma(\varphi,\eta)/\eta$ on $\{\eta>0\}$, and that expectations $\E_w$ only see the set $\{w>0\}\subset\{\eta>0\}$.

\begin{proposition}[Time derivative of the conditional relative entropy]\label{prop:score-entropy-identity}
In this setting, $\mathscr H(t)$ and $\mathscr D(t)$ are finite for $t\in\mathcal T$, the function $\mathscr H$ is absolutely continuous on every compact subinterval of $\mathcal T$, and $Z_t'=\int f_tL\eta\,dG$. For almost every $t\in\mathcal T$,
\begin{equation}\label{mc-eq:te21}
\mathscr H'=-\mathscr D+\frac1N\E_w\big[(1+S)\,v\cdot\nabla_vg\big]+2\E_w\Gamma(g,\log\eta)+\frac1Z\int f(g-\mathscr H)\,L\eta\,dG ,
\end{equation}
and
\begin{equation}\label{mc-eq:te22}
\begin{aligned}
\mathscr H'={}&-\mathscr D+\frac1N\E_w\big[(1+S)\,v\cdot\nabla_vg\big]+\E_w\big[(1-g+\mathscr H)\,\Gamma(g,\log\eta)\big]\\
&-\E_w\big[(g-\mathscr H)\,\Gamma(h,\log\eta)\big]+\E_w\big[(g-\mathscr H)\,\Gamma(\log\eta)\big]+\frac1Z\int f(g-\mathscr H)\,\frac yN\cdot\nabla\eta\,dG .
\end{aligned}
\end{equation}
In the last integrals of \eqref{mc-eq:te21} and \eqref{mc-eq:te22}, the integrand is set to zero where $\eta f=0$.
\end{proposition}

After the second integration by parts, \eqref{mc-eq:te22} contains only first derivatives of $\eta$. The explicit drift contribution involving $\nabla F$ has been absorbed into the carré du champ terms; the remaining first-order term is $(y/N)\cdot\nabla\eta$.

\begin{proof}
We first give the formal computation and then justify it. The justification uses that, at fixed $N$, $f$ is smooth on a neighborhood of the support of $\eta$, and no lower bound on $f$.

\paragraph{Formal computation.}
We have $\int w_t\,dG=1$ and $\int\bar w_t\,dG_{\mathrm z}=1$. Differentiating $\mathscr H=\int w\log w\,dG-\int\bar w\log\bar w\,dG_{\mathrm z}$, we find $\mathscr H'=\int\partial_tw\,g\,dG$. By \eqref{eq:score-forward-chart} with $\psi=\eta$, we have $Z'=\int fL\eta\,dG$, and $\partial_tw=\eta\partial_tf/Z-wZ'/Z$. Applying \eqref{eq:score-forward-chart} with $\psi=\eta g$, we find
\[
\mathscr H'=\frac1Z\int f\,L(\eta g)\,dG-\frac{Z'}Z\mathscr H .
\]
We expand $L(\eta g)=\eta Lg+gL\eta+2\Gamma(\eta,g)$, write $L=L_G+(y/N)\cdot\nabla$, and integrate the term $\int f\eta L_Gg\,dG=Z\int wL_Gg\,dG$ by parts with \eqref{eq:score-chart-ibp}. Using $\nabla w=w\nabla(g+h)$ on $\{w>0\}$, we obtain
\begin{equation}\label{eq:score-identity-pre}
\mathscr H'=-\mathscr D-\E_w\Gamma(h,g)+\frac1N\E_w[y\cdot\nabla g]+2\E_w\Gamma(g,\log\eta)+\frac1Z\int f(g-\mathscr H)\,L\eta\,dG .
\end{equation}
Now we use the conditional structure. On each fiber with $\bar w(z)>0$, we have $\int w\nabla_zg\,dG_{\mathrm v}=\int\nabla_zw\,dG_{\mathrm v}-\bar w\nabla_zh=\nabla_z\bar w-\nabla_z\bar w=0$, that is,
\begin{equation}\label{eq:score-conditional-mean-zero}
\E_w[\nabla_zg\mid z]=0 .
\end{equation}
The function $h$ depends only on $z$. In $\Gamma(h,g)=\nabla_zh\cdot\nabla_zg-(z\cdot\nabla_zh)(z\cdot\nabla_zg)/N-(z\cdot\nabla_zh)(v\cdot\nabla_vg)/N$, the first two terms are functions of $z$ multiplied by components of $\nabla_zg$. Then \eqref{eq:score-conditional-mean-zero} implies that $\E_w\Gamma(h,g)=-N^{-1}\E_w[S\,v\cdot\nabla_vg]$. In the same way, $\E_w[y\cdot\nabla g]=\E_w[v\cdot\nabla_vg]$. Inserting these two identities into \eqref{eq:score-identity-pre} gives \eqref{mc-eq:te21}.

For \eqref{mc-eq:te22}, we write $L\eta=L_G\eta+(y/N)\cdot\nabla\eta$ in the last term of \eqref{mc-eq:te21}, and we integrate the part with $L_G$ by parts once more:
\[
\frac1Z\int f(g-\mathscr H)L_G\eta\,dG=-\frac1Z\int\big[(g-\mathscr H)\Gamma(f,\eta)+f\,\Gamma(g,\eta)\big]\,dG .
\]
On $\{w>0\}$, we have $\log f=g+h-\log\eta+\log Z$ and $\Gamma(f,\eta)=f[\Gamma(g,\eta)+\Gamma(h,\eta)-\Gamma(\eta)/\eta]$. Using $f\Gamma(\cdot,\eta)/Z=w\Gamma(\cdot,\log\eta)$ and $f\Gamma(\eta)/(Z\eta)=w\Gamma(\log\eta)$, we see that the right side equals
\[
\begin{aligned}
&-\E_w\big[(g-\mathscr H)\Gamma(g,\log\eta)\big]-\E_w\big[(g-\mathscr H)\Gamma(h,\log\eta)\big]\\
&\qquad+\E_w\big[(g-\mathscr H)\Gamma(\log\eta)\big]-\E_w\Gamma(g,\log\eta).
\end{aligned}
\]
Together with the term $2\E_w\Gamma(g,\log\eta)$ of \eqref{mc-eq:te21}, the terms containing $\Gamma(g,\log\eta)$ combine to $\E_w[(1-g+\mathscr H)\Gamma(g,\log\eta)]$, and \eqref{mc-eq:te22} follows.

\paragraph{Justification.}
Fix a compact interval $[\alpha,\beta]\subset\mathcal T$. Below, ``finite'' and ``bounded'' refer to bounds that may depend on $N$, $\alpha$, and $\beta$, and that are uniform in $t\in[\alpha,\beta]$. Let $\mathcal K$ be a compact neighborhood of $\supp\zeta$ in $D^+$. On $[\alpha,\beta]\times\mathcal K$, the function $f$ and all its derivatives are bounded, $Z_t$ is bounded below by a positive constant, and $w_t$ and $\bar w_t$ are smooth with bounded derivatives. The function $f\ge0$ is of class $C^2$, and Taylor's formula along $-\nabla f$ shows that $|\nabla f|^2\le C_{\mathcal K}f$ on $\supp\zeta$. Indeed, if $\rho_0$ is the distance from $\supp\zeta$ to the complement of $\mathcal K$ and $M_2$ bounds $\nabla^2f$ on $\mathcal K$, then $0\le f-r|\nabla f|+M_2r^2/2$ for $0\le r\le\rho_0$, and the choices $r=|\nabla f|/M_2$ or $r=\rho_0$ yield $|\nabla f|^2\le2M_2f$ or $|\nabla f|\le2f/\rho_0$. The following quantities are then finite:
\begin{enumerate}[label=(\alph*)]
\item $\int w\Gamma(\log w)\,dG\le2\int w\,\Gamma(\log\eta)\,dG+2\int w\,\Gamma(\log f)\,dG$, where $w\Gamma(\log\eta)=k^2Z^{-1}f\zeta^{k-2}\Gamma(\zeta)$ and $w\Gamma(\log f)\le Z^{-1}\eta|\nabla f|^2/f$ are bounded;
\item $\int\bar w|\nabla h|^2\,dG_{\mathrm z}\le\int w|\nabla_z\log w|^2\,dG$, by the Cauchy--Schwarz inequality on each fiber; hence $\mathscr D\le2\int w\Gamma(\log w)\,dG+2\int\bar w|\nabla h|^2\,dG_{\mathrm z}$ is finite;
\item $\int f\zeta^{k-2}(|\log w|^2+|\log\bar w|^2)\,dG$ on $\{w>0\}$, by \Cref{cce-lem:weighted-logs} applied to $f\ind_{\mathcal K}$, $\eta$, and $\alpha=(k-2)/k\ge1/3$; and $\mathscr H\le\int w(|\log w|+|\log\bar w|)\,dG$.
\end{enumerate}
Let $0<e\le1$ and $g_e=\log(w+e)-\log(\bar w+e)$, a smooth function. Let $\mathscr H_e=\int\Phi_e(w)\,dG-\int\Phi_e(\bar w)\,dG_{\mathrm z}$ with $\Phi_e(x)=(x+e)\log(x+e)-x$, so that $\Phi_e'(x)=\log(x+e)$. Then $\mathscr H_e$ is continuously differentiable on $[\alpha,\beta]$ with $\mathscr H_e'=\int\partial_tw\,g_e\,dG$, and $\eta g_e\in C^\infty_c(D^+)$. The formal computation up to \eqref{eq:score-identity-pre}, with $g_e$ in place of $g$ inside the integrals and before any use of $\nabla w=w\nabla(g+h)$, involves only smooth functions and is valid. We obtain $\mathscr H_e(\beta)-\mathscr H_e(\alpha)=\int_\alpha^\beta R_e(t)\,dt$, where
\[
\begin{aligned}
R_e={}&-\int\Gamma(w,g_e)\,dG+\int w\,\frac yN\cdot\nabla g_e\,dG\\
&+\frac1Z\int fg_e\,L\eta\,dG+\frac2Z\int f\,\Gamma(\eta,g_e)\,dG-\frac{Z'}Z\int wg_e\,dG .
\end{aligned}
\]
Now let $e\to0$. We have $\nabla g_e=\nabla w/(w+e)-\nabla\bar w/(\bar w+e)$, and $\nabla w=0$ where $w=0$, $\nabla\bar w=0$ where $\bar w=0$. The terms of $R_e$ converge pointwise to the corresponding terms with $g$, and they are dominated as follows.
\begin{itemize}
\item By item (a), $\Gamma(w)/(w+e)\le\Gamma(w)/w$ is integrable.
\item By items (a) and (b), the functions $|\Gamma(w,\bar w)|/(\bar w+e)\le(\Gamma(w)/w)^{1/2}w^{1/2}|\nabla\bar w|/\bar w$ and $w|\nabla g_e|\le|\nabla w|+w|\nabla\bar w|/\bar w$ are integrable, and so is $|f\Gamma(\eta,g_e)|\le Zw\,\Gamma(\log\eta)^{1/2}(\Gamma(\log w)^{1/2}+|\nabla h|)$.
\item Since $|\log(x+e)|\le|\log x|+\log2$ for $x>0$ and $|L\eta|\le C\zeta^{k-2}$, the remaining terms are dominated using item (c).
\end{itemize} Here we used that $f=0$ wherever $\eta>0$ and $w=0$, and that $L\eta=0$ where $\zeta=0$ because $k\ge3$. By dominated convergence, $\mathscr H_e(t)\to\mathscr H(t)$ and $R_e(t)\to R(t)$, the right side of \eqref{eq:score-identity-pre}, with $|R_e(t)|$ bounded uniformly in $e$ and $t$. We conclude that $\mathscr H(\beta)-\mathscr H(\alpha)=\int_\alpha^\beta R(t)\,dt$. In particular, $\mathscr H$ is absolutely continuous and \eqref{eq:score-identity-pre} holds almost everywhere. The identity \eqref{eq:score-conditional-mean-zero} holds because $w\nabla_zg$ is integrable by items (a) and (b). For the second integration by parts, we apply \eqref{eq:score-chart-ibp} to the smooth function $f(g_e-\mathscr H)$ and to $\eta$, and pass to the limit in the same way; here $|g_e\,\Gamma(f,\eta)|\le C|g_e|\,f^{1/2}\zeta^{k-1}$ by $|\nabla f|^2\le C_{\mathcal K}f$, which is dominated by item (c) and the Cauchy--Schwarz inequality. This proves the proposition.
\end{proof}

\subsection{Entropy dissipation uniformly in the top fraction}\label{sec:score-dissipation}\label{cce-sec:tail}

We now bound the right side of \eqref{mc-eq:te22} for a specific cutoff function. It is adapted to the approach to the critical temperature from below, where the top fraction $\theta$ tends to zero and all estimates must be uniform in $\theta$. The point is that every error term is expressed through the dimensionless quantity $m=\theta Na_2$ and through a bound $p_*$ on the mass of a region outside which the cutoff function equals one.

\paragraph{Setting.}
We assume that $0=a_1<a=a_2\le a_3\le\cdots\le a_N$, and let
\begin{equation}\label{eq:score-cold-setting}
\theta=1-\frac1N\sum_{i=2}^N\frac1{2a_i},\qquad m=\theta Na,\qquad b=a_{J+1},
\end{equation}
where $J\ge2$ is fixed with $a_J\le C_Ja$. For the scaled eigenvalue gaps of the model, $\theta$ is the top fraction $\theta_N$ of \eqref{eq:model-cold-parameters}. We assume $\theta>0$, $m\ge2$, and $N\theta^3\le C_0m^3$. In the chart, we write
\begin{equation}\label{mc-eq:te2}
|x_{\le J}|^2=\sum_{k=1}^Jx_k^2=N-|v|^2,\qquad u=\frac{x_1^2}{\theta N},\qquad\bar u=\frac{|x_{\le J}|^2}{\theta N},\qquad\xi=\frac{b\sum_{i>J}v_i^2/a_i}{|x_{\le J}|^2}.
\end{equation}
Set $\xi=0$ where $|x_{\le J}|=0$. The quantities $\bar u$ and $\xi$ are invariant under all rotations of $(x_1,\dots,x_J)$. Fix $0<s<L_0<L_1<L$ and functions $\chi_1,\chi_2,\chi_3\in C^\infty(\R;[0,1])$ such that $\chi_1=0$ on $(-\infty,s/2]$ and $\chi_1=1$ on $[s,\infty)$, $\chi_2=1$ on $(-\infty,L_0]$ and $\chi_2=0$ on $[L_1,\infty)$, and $\chi_3=1$ on $(-\infty,1/2]$ and $\chi_3=0$ on $[1,\infty)$. Fix an integer $k\ge16$ and $0<\delta\le1$, and let
\begin{equation}\label{mc-eq:te3}
\eta=\zeta^k,\qquad\zeta=\chi_1(u)\,\chi_2(\bar u)\,\chi_3(\xi/\delta).
\end{equation}
Since $\zeta=0$ on $\{u<s/2\}$, an open set containing $\{|x_{\le J}|=0\}$ and a neighborhood of $\partial U_N$, the function $\zeta$ is smooth. Let
\begin{equation}\label{mc-eq:te4}
\mathcal C=\{u<s\}\cup\{\bar u>L_0\}\cup\{\xi>\delta/2\}.
\end{equation}
Then $\eta=1$ outside $\mathcal C$, and all derivatives of $\zeta$ and $\eta$ vanish outside $\mathcal C$. Thus $\mathcal C$ is a region outside which the cutoff function equals one, and it contains the set $\{\eta=0\}$.
We regard $\eta$ and $\mathcal C$ also as a function and a set on $S_N$, through $x\mapsto y(x)$.

\paragraph{Endpoint measures with weighting and killing.}
Let $X$ solve \eqref{mc-eq:sr1} with $X_0\sim\nu_N$, and let $\rho_t=\nu_NP_t$ be its time-$t$ law. Let $\pi\propto e^{-F}\nu_N$. Fix a deterministic time $T\ge0$, an $\mathcal F_T$-measurable random variable $\Psi$ with values in $[0,1]$ such that the measure $A\mapsto\E[\Psi\ind_{\{X_T\in A\}}]$ is invariant under $R_1$, and the open set
\[
D=\{x\in S_N:|x_{\le J}|^2<L\theta N\}.
\]
Let $\sigma_t$, $t\ge T$, be the endpoint subprobability measures \eqref{eq:score-sigma}: the path is weighted by $\Psi$ and killed when it leaves $D$ after time $T$. Then $\sigma_t\le\rho_t$ as measures. With $\zeta$ as in \eqref{mc-eq:te3}, which has compact support in $D^+$, let $f_t$, $Z_t$, $w_t$, $\bar w_t$, $h_t$, $g_t$, $\mathscr H(t)$, $\mathscr D(t)$, and $S_t$ be as in \Cref{sec:score-entropy-identity}.

\paragraph{Hypotheses.}
Let $t_0\ge T+1/a$ and $t_1\ge t_0$. We assume that there exist constants $p>1$, $C_p$, $C_\pi$, $z_0>0$, $C_4$, and a number $p_*\ge0$ such that for every $t\in[t_0,t_1]$:
\begin{equation}\label{mc-eq:te1}
\log\int\Big(\frac{d\rho_t}{d\pi}\Big)^pd\pi\le C_pN\theta^3 ;
\end{equation}
\begin{equation}\label{eq:score-graph-hyp}
\frac{d\pi^+}{dG}\le C_\pi\quad\text{on }\{y\in U_N:x_1(y)^2\ge s\theta N/4\};
\end{equation}
\begin{equation}\label{mc-eq:te6}
Z_t\ge z_0,\qquad\sigma_t(\mathcal C)\le p_* ;
\end{equation}
\begin{equation}\label{mc-eq:te7}
\Big(\int x_j^4\,d\sigma_t\Big)^{1/2}\le C_4\big\{\theta Ne^{-4a_j(t-T)}+a_j^{-1}\big\}\qquad(2\le j\le J).
\end{equation}
Here \eqref{eq:score-graph-hyp} does not depend on $t$. The roles of the parameters are summarized in \Cref{tab:score-parameters}.

\begin{table}[ht]
\centering
\caption{Parameters in \Cref{cce-thm:consumer}. The constants in the conclusion depend only on the fixed parameters in the first three rows.}
\label{tab:score-parameters}
\begin{tabular}{@{}p{0.36\textwidth}p{0.56\textwidth}@{}}
\toprule
Parameter & Role\\
\midrule
$J$, $C_J$, $C_0$ & number of retained coordinates; ratio bound $a_J\le C_Ja$; bound $N\theta^3\le C_0m^3$\\
$s,L_0,L_1,L$, $\chi_1,\chi_2,\chi_3$, $k$, $\varepsilon$ & cutoff function \eqref{mc-eq:te3}, killing set $D$, and the fraction $\varepsilon$ of dissipation spent on errors\\
$p,C_p,C_\pi,z_0,C_4$ & constants in the hypotheses \eqref{mc-eq:te1}--\eqref{mc-eq:te7}\\
\midrule
$N$, $\theta$, $a_2,\dots,a_N$ & free, subject to the setting; $m=\theta Na_2\ge2$\\
$\delta\in(0,1]$, $p_*\ge0$ & width of the cone condition $\xi\le\delta$; bound on $\sigma_t(\mathcal C)$\\
$T\le t_0-1/a$, $t_1\ge t_0$ & time of the weight $\Psi$ and of the start of killing; time interval\\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Entropy dissipation for the remaining coordinates]\label{cce-thm:consumer}
In this setting, the function $\mathscr H$ is absolutely continuous on $[t_0,t_1]$. For every $\varepsilon\in(0,1/4)$, for almost every $t\in[t_0,t_1]$,
\begin{equation}\label{mc-eq:te8}
\mathscr H'\le-(1-2\varepsilon)\mathscr D+\frac{Ca}m\big\{1+m^2e^{-8a(t-T)}\big\}+Cam^5\delta^{-2}p_*^{1/2},
\end{equation}
and for every $t\in[t_0,t_1]$,
\begin{equation}\label{mc-eq:te9}
\mathscr H\le\frac{1+2L_1\delta/s}{4b}\,\mathscr D,\qquad0\le\mathscr H\le Cm^3 .
\end{equation}
The constants $C$ depend only on the fixed parameters of \Cref{tab:score-parameters}; in particular, they do not depend on $N$, $\theta$, $\delta$, $p_*$, $T$, $t_0$, or $t_1$.
\end{theorem}

\begin{remark}\label{rem:score-consumer}
\Cref{cce-thm:consumer} concerns the endpoint subprobability measures $\sigma_t$. The mass removed by the weight $\Psi$ and by killing does not enter \eqref{mc-eq:te8}; it is accounted for separately, in total variation, with \Cref{lem:score-domination} and \Cref{ccf-lem:finite-product-closure}. The hypothesis \eqref{mc-eq:te7} enters only through the bound \eqref{mc-eq:te15} on $\|S\|_{L^2(w)}$. Its proof below shows that an additional term $\theta Np_*^{1/2}$ on the right side of \eqref{mc-eq:te7} changes \eqref{mc-eq:te8} only by a constant factor, provided $mp_*^{1/2}\le C_*$ for a fixed constant $C_*$; the constant $C$ in \eqref{mc-eq:te8} may then also depend on $C_*$.
\end{remark}

The proof bounds each term of \eqref{mc-eq:te22}. Step~1 bounds weighted logarithms of $f_t$ by $m^3$, using \eqref{mc-eq:te1} and \eqref{eq:score-graph-hyp}. Step~2 bounds the scores of the normalized cutoff-weighted law $\eta\sigma_t/Z_t$ along the rotations $K_{1j}$, using \Cref{csr-cor:cold-scale}. Step~3 converts them into bounds for $S=z\cdot\nabla h$, using \Cref{lem:score-marginal-score} and \eqref{mc-eq:te7}. Step~4 computes the derivatives of the cutoff function. Steps~5 and~6 bound the term with $1+S$ and the terms supported in $\mathcal C$, and Step~7 concludes with \Cref{prop:score-conditional-lsi}.

\begin{proof}
Throughout the proof, $C$ denotes a constant depending only on the fixed parameters of \Cref{tab:score-parameters}. We may assume $p_*\le1$, since $\sigma_t(\mathcal C)\le\sigma_t(S_N)\le1$. Note that $\theta<1$, that $1/(\theta N)=a/m$, and that on $\supp\zeta$ we have
\begin{equation}\label{eq:score-support}
x_1^2\ge s\theta N/2,\qquad|x_{\le J}|^2\le L_1\theta N,\qquad|z|^2\le L_1\theta N,\qquad\xi\le\delta .
\end{equation}

\paragraph{Step 0: the entropy identity.}
The set $D$ is open and invariant under $R_1$, and $\zeta$ has compact support in $D^+$ by \eqref{eq:score-support}, because $L_1<L$. By \eqref{mc-eq:te6} and continuity, $Z_t>0$ on an open interval $\mathcal T\supset[t_0,t_1]$, and $t_0>T$. \Cref{prop:score-entropy-identity} shows that $\mathscr H$ is absolutely continuous on $[t_0,t_1]$ and that \eqref{mc-eq:te22} holds for almost every $t\in[t_0,t_1]$. We fix $t\in[t_0,t_1]$. Steps~1--4 below hold for every such $t$. In Steps~5--7, we also assume that \eqref{mc-eq:te22} holds at $t$.

\paragraph{Step 1: weighted logarithms.}
Let $\bar f=f\ind_{\{x_1^2\ge s\theta N/4\}}$, which agrees with $f$ on $\supp\eta$. Let $r_t=d\sigma_t/d\pi\le d\rho_t/d\pi$. Since $\sigma_t$ and $\pi$ are invariant under $R_1$, the density of $\sigma_t^+$ with respect to $\pi^+$ is $r_t\circ x^+$, and $\int(r_t\circ x^+)^p\,d\pi^+=\int r_t^p\,d\pi$. By \eqref{eq:score-graph-hyp} and \eqref{mc-eq:te1},
\begin{equation}\label{mc-eq:te11}
\int\bar f^p\,dG=\int_{\{x_1^2\ge s\theta N/4\}}(r_t\circ x^+)^p\Big(\frac{d\pi^+}{dG}\Big)^{p-1}d\pi^+\le C_\pi^{p-1}\int\Big(\frac{d\rho_t}{d\pi}\Big)^pd\pi\le e^{Cm^3},
\end{equation}
where we used $N\theta^3\le C_0m^3$ and $m\ge2$. Also $\int\bar f\,dG\le\sigma_t(S_N)\le1$ and $\int\eta\bar f\,dG=Z_t\ge z_0$. We may therefore use \Cref{cce-lem:weighted-logs} with $A=Cm^3$, and we obtain, for every $r\in[1,\infty)$ and $\alpha_0\in(0,1]$,
\begin{equation}\label{eq:score-weighted-logs-applied}
\sup_{\alpha\in[\alpha_0,1]}\int f\eta^\alpha|g|^r\,dG\le Cm^{3r},\qquad0\le\mathscr H\le Cm^3 ,
\end{equation}
where $C$ also depends on $r$ and $\alpha_0$. This proves the second inequality in \eqref{mc-eq:te9}. We write $A_*=Cm^3$ for the constant in the second bound.

\paragraph{Step 2: scores after weighting by the cutoff.}
Let $2\le j\le J$. The normalized measure $\sigma_t/\sigma_t(S_N)$ is the endpoint law weighted by $W=\Psi\ind_{\{\tau>t\}}$, where $\tau$ is the exit time from $D$ after $T$. This is a path weight for the final interval $[t-1/a,t]$ and the set $D$ in the sense of \eqref{mc-eq:sr3}: $\Psi$ and the event that the path stays in $D$ during $[T,t-1/a]$ are $\mathcal F_{t-1/a}$-measurable, and the event that the path stays in $D$ during $[t-1/a,t]$ is invariant under the rotations $\Theta^{(1j)}_\varepsilon$, because $D$ is invariant under all rotations of $(x_1,\dots,x_J)$. Its mass is $\sigma_t(S_N)\ge Z_t\ge z_0$, and \Cref{csr-cor:cold-scale} implies that
\begin{equation}\label{mc-eq:te12}
\E_{\sigma_t/\sigma_t(S_N)}\Big|K_{1j}\log\frac{d\sigma_t}{d\nu_N}\Big|^{4}\le Cm^{2};
\end{equation}
here the normalization by $\sigma_t(S_N)$ does not change the score. The quantities $\bar u$ and $\xi$ are invariant under the rotations generated by $K_{1j}$, and $K_{1j}u=-2x_1x_j/(\theta N)$. On $\supp\zeta$, we have $|K_{1j}u|\le(x_1^2+x_j^2)/(\theta N)\le\bar u\le L_1$, and therefore
\begin{equation}\label{mc-eq:te13}
|K_{1j}\eta|=k\zeta^{k-1}|\chi_1'(u)|\,|K_{1j}u|\,\chi_2\chi_3\le C\eta^{1-1/k}\le C\eta^{3/4},
\end{equation}
since $k\ge16$. Let $\widehat\sigma_t=\eta\sigma_t/Z_t$ be the normalized cutoff-weighted law, with normalizing mass $Z_t=\int\eta\,d\sigma_t$; it is a probability measure with $\widehat\sigma_t^+=w_tG$. \Cref{csh-lem:cut-score} with $p=2$ implies that its weak $K_{1j}$-score $\vartheta_j$ satisfies $\E_{\widehat\sigma_t}|\vartheta_j|^{4}\le Cm^{2}$.

\paragraph{Step 3: the marginal score.}
The measure $\widehat\sigma_t$ is invariant under $R_1$ and satisfies $\widehat\sigma_t(\{x_1^2<s\theta N/2\})=0$. By \Cref{lem:score-marginal-score}, we have \eqref{mc-eq:te14} with $w=w_t$, and $S=\sum_{j=2}^Jz_j\partial_jh$ is the sum of the three terms
\[
T_{1,j}=\E_w\Big[\frac{z_j}{x_1}\vartheta_j\circ x^+\,\Big|\,z\Big],\qquad T_{2,j}=\E_w\Big[\frac{z_j^2}{x_1^2}\,\Big|\,z\Big],\qquad T_{3,j}=2a_jz_j^2 .
\]
For the first term, by Jensen's inequality, \eqref{eq:score-support}, and the Cauchy--Schwarz inequality,
\[
\E_wT_{1,j}^2\le\frac2{s\theta N}\E_w\big[z_j^2\vartheta_j^2\big]\le\frac2{s\theta N}\big(\E_wz_j^4\big)^{1/2}\big(\E_w|\vartheta_j\circ x^+|^4\big)^{1/2}.
\]
We have $\E_wz_j^4=Z_t^{-1}\int\eta x_j^4\,d\sigma_t\le z_0^{-1}\int x_j^4\,d\sigma_t$ by \eqref{mc-eq:te7}, so $(\E_wz_j^4)^{1/2}\le C\{\theta Ne^{-4a_j(t-T)}+a_j^{-1}\}$. With $\E_w|\vartheta_j\circ x^+|^4=\E_{\widehat\sigma_t}\vartheta_j^4\le Cm^2$, by the remark after \Cref{lem:score-chart}, and $a_j\ge a$, we find $\E_wT_{1,j}^2\le C\{me^{-4a(t-T)}+m/(\theta Na_j)\}\le C\{1+me^{-4a(t-T)}\}$. The second term satisfies $0\le T_{2,j}\le|z|^2/x_1^2\le2L_1/s$ by \eqref{eq:score-support}. For the third term, $\E_wT_{3,j}^2=4a_j^2\E_wz_j^4\le C\{\theta Na_je^{-4a(t-T)}+1\}^2$, and $\theta Na_j\le C_Jm$. Summing over $j\le J$, we have
\begin{equation}\label{mc-eq:te15}
\|S\|_{L^2(w)}\le C\big\{1+me^{-4a(t-T)}\big\},\qquad\|S\|_{L^4(w)}\le Cm .
\end{equation}
For the second bound, we have $|T_{1,j}|^4\le\E_w[(z_j/x_1)^4\vartheta_j^4\mid z]$ with $(z_j/x_1)^4\le(2L_1/s)^2$, which gives $\E_wT_{1,j}^4\le Cm^2$. Further, $T_{2,j}$ is bounded, and $0\le T_{3,j}\le2a_jL_1\theta N\le Cm$ by \eqref{eq:score-support}. This bound uses no moment of $x_j$.

\paragraph{Step 4: derivatives of the cutoff function.}
We write $\mathfrak d=y/N$. The following computations involving $\xi$ are on $\{|x_{\le J}|>0\}$, which contains $\supp\zeta$ by \eqref{eq:score-support}. A direct computation from \eqref{mc-eq:te2} shows that
\begin{equation}\label{mc-eq:te16}
\begin{gathered}
\Gamma(u)=\frac{4u(1-\theta u)}{\theta N},\qquad\Gamma(\bar u)=\frac{4\bar u(1-\theta\bar u)}{\theta N},\\
\Gamma(\xi)=\frac{4\big(v^\T D_b^2v+\xi^2|x_{\le J}|^2\big)}{|x_{\le J}|^4}\le\frac{4\xi(1+\xi)}{|x_{\le J}|^2},
\end{gathered}
\end{equation}
where $D_b=\diag(b/a_i)_{i>J}$. For the last one, we use $\nabla_v\xi=2(D_bv+\xi v)/|x_{\le J}|^2$ and $v\cdot\nabla_v\xi=2N\xi/|x_{\le J}|^2$. Subtracting the rank-one part of $\mathfrak g$ leaves the displayed expression, and the inequality follows from $D_b^2\le D_b$, which holds because $b\le a_i$. Also
\begin{equation}\label{mc-eq:te17}
|\mathfrak d\cdot\nabla u|\le\frac2{\theta N},\qquad|\mathfrak d\cdot\nabla\bar u|\le\frac2{\theta N},\qquad\mathfrak d\cdot\nabla\xi=\frac{2\xi}{|x_{\le J}|^2},
\end{equation}
and, for every function $h$ of $z$ alone, with $S=z\cdot\nabla h$,
\begin{equation}\label{mc-eq:te18}
\Gamma(h,u)=-\frac{2uS}N,\qquad\Gamma(h,\bar u)=\frac{2|v|^2S}{\theta N^2},\qquad\Gamma(h,\xi)=-\frac{2\xi S}{|x_{\le J}|^2}.
\end{equation}
On $\supp\zeta$, the derivatives of $\chi_1(u)$, $\chi_2(\bar u)$, and $\chi_3(\xi/\delta)$ are nonzero only where $u\le s$, where $\bar u\le L_1$, and where $\delta/2\le\xi\le\delta$, respectively. In the last case, $\Gamma(\xi)/\delta^2\le8/(\delta|x_{\le J}|^2)\le16/(s\theta N\delta)$ and $|\mathfrak d\cdot\nabla\xi|/\delta\le4/(s\theta N)$ by \eqref{eq:score-support}. All these derivatives vanish outside $\mathcal C$. Since $\eta=\zeta^k$, $\Gamma(\eta)/\eta=k^2\zeta^{k-2}\Gamma(\zeta)$, and $1/(\theta N)=a/m$, we conclude that
\begin{equation}\label{mc-eq:te19}
\frac{\Gamma(\eta)}\eta\le\frac{Ca}{m\delta^2}\eta^{1-2/k}\ind_{\mathcal C},\qquad|\mathfrak d\cdot\nabla\eta|\le\frac{Ca}m\eta^{1-1/k}\ind_{\mathcal C},\qquad|\Gamma(h,\eta)|\le\frac{Ca}m|S|\,\eta^{1-1/k}\ind_{\mathcal C}.
\end{equation}
In the first bound, $\delta^{-1}$ would suffice, but the weaker bound with $\delta^{-2}$ is enough for our purposes.

\paragraph{Step 5: the term with $1+S$.}
By the first part of \Cref{lem:score-schur} and \eqref{eq:score-support}, we have $|v\cdot\nabla_vg|\le(v^\T A_v^{-1}v)^{1/2}\Gamma(g)^{1/2}$ and $v^\T A_v^{-1}v\le N^2/x_1^2\le2N/(s\theta)$. Young's inequality and \eqref{mc-eq:te15} then yield
\begin{equation}\label{mc-eq:te26}
\Big|\frac1N\E_w\big[(1+S)\,v\cdot\nabla_vg\big]\Big|\le\varepsilon\mathscr D+\frac{1}{2\varepsilon s\theta N}\E_w(1+S)^2\le\varepsilon\mathscr D+\frac{Ca}m\big\{1+m^2e^{-8a(t-T)}\big\}.
\end{equation}

\paragraph{Step 6: the terms supported in $\mathcal C$.}
Each of the remaining four terms of \eqref{mc-eq:te22} has the form $\E_w[\cdots]$ or $Z^{-1}\int f\cdots dG$ with an integrand that vanishes outside $\mathcal C$, by \eqref{mc-eq:te19}. We first record two consequences of \eqref{mc-eq:te6} and \eqref{eq:score-weighted-logs-applied}. If $\beta_1\ge0$, then $\int f\eta^{\beta_1}\ind_{\mathcal C}\,dG\le\sigma_t(\mathcal C)\le p_*$. Splitting $\eta^{1-2/k}=\eta^{1/4}\cdot\eta^{3/4-2/k}$ and using the Cauchy--Schwarz inequality, \eqref{eq:score-weighted-logs-applied} with $r=4$ and $\alpha_0=1/2$, and $3/2-4/k\ge0$, we find
\begin{equation}\label{mc-eq:te23}
\int f\eta^{1-2/k}\big(1+g^2\big)\ind_{\mathcal C}\,dG\le p_*+\Big(\int f\eta^{1/2}g^4\,dG\Big)^{1/2}\Big(\int f\eta^{3/2-4/k}\ind_{\mathcal C}\,dG\Big)^{1/2}\le CA_*^2p_*^{1/2},
\end{equation}
and in the same way $\int f\eta^{1-2/k}|g|\ind_{\mathcal C}\,dG\le CA_*p_*^{1/2}$ and $\int f\eta^{1-1/k}|g|\ind_{\mathcal C}\,dG\le CA_*p_*^{1/2}$. Recall also that $\mathscr H\le A_*$.

For the first term, we have $|\E_w[(1-g+\mathscr H)\Gamma(g,\log\eta)]|\le\varepsilon\mathscr D+(4\varepsilon)^{-1}\E_w[(1-g+\mathscr H)^2\Gamma(\log\eta)]$, by the Cauchy--Schwarz and Young inequalities. Since $w\Gamma(\log\eta)=Z^{-1}f\Gamma(\eta)/\eta$, we deduce from \eqref{mc-eq:te19} and \eqref{mc-eq:te23} that
\begin{equation}\label{mc-eq:te24}
\big|\E_w\big[(1-g+\mathscr H)\Gamma(g,\log\eta)\big]\big|\le\varepsilon\mathscr D+\frac{Ca}{m\delta^2}A_*^2p_*^{1/2}.
\end{equation}
For the second term, $w\Gamma(h,\log\eta)=Z^{-1}f\Gamma(h,\eta)$, and \eqref{mc-eq:te19} reduces it to $(Ca/m)\int f\eta^{1-1/k}|S||g-\mathscr H|\ind_{\mathcal C}\,dG$. By Hölder's inequality with exponents $4$, $4$, and $2$, with the weights $\eta^{1/4}$, $\eta^{1/8}$, and $\eta^{5/8-1/k}$, whose product is $\eta^{1-1/k}$,
\[
\begin{aligned}
\int f\eta^{1-\frac1k}|S||g-\mathscr H|\ind_{\mathcal C}\,dG&\le\Big(\int f\eta|S|^4\Big)^{\frac14}\Big(\int f\eta^{\frac12}|g-\mathscr H|^4\Big)^{\frac14}\Big(\int f\eta^{\frac54-\frac2k}\ind_{\mathcal C}\Big)^{\frac12}\\
&\le CmA_*p_*^{1/2},
\end{aligned}
\]
where we used $\int f\eta|S|^4\,dG=Z\|S\|_{L^4(w)}^4\le Cm^4$ by \eqref{mc-eq:te15}. After multiplication by $Ca/m$, the second term is at most $CaA_*p_*^{1/2}$. Similarly, \eqref{mc-eq:te19} and the bounds after \eqref{mc-eq:te23} give the bound $(Ca/(m\delta^2))A_*p_*^{1/2}$ for the third term and the bound $(Ca/m)A_*p_*^{1/2}$ for the last term. Since $A_*=Cm^3$, $m\ge2$, and $\delta\le1$, all four terms are at most $\varepsilon\mathscr D+Cam^5\delta^{-2}p_*^{1/2}$ in total.

\paragraph{Step 7: conclusion.}
Inserting \eqref{mc-eq:te26} and the bounds of Step~6 into \eqref{mc-eq:te22}, we obtain \eqref{mc-eq:te8}. For the first inequality of \eqref{mc-eq:te9}, note that on $\supp\zeta$ we have $\xi\le\delta$ and, by \eqref{eq:score-support}, $|x_{\le J}|^2\le L_1\theta N\le(2L_1/s)x_1^2$. Hence
\[
b\sum_{i>J}\frac{v_i^2}{a_i}=\xi\,|x_{\le J}|^2\le\frac{2L_1\delta}s\,x_1^2\qquad\text{on }\{w>0\},
\]
and \Cref{prop:score-conditional-lsi} with $d=2L_1\delta/s$ implies that $\mathscr H\le(1+2L_1\delta/s)\mathscr D/(4b)$. This completes the proof.
\end{proof}

\section{Combining the coordinates}\label{sec:score-product}

The last lemma combines a conditional relative entropy bound for a normalized weighted law with a total variation bound for the first coordinates of the unweighted law. In the applications, it is applied after the chart of \Cref{sec:score-coordinates}, with \eqref{eq:score-fold-tv}; the stationary law $\pi$ is then compared with $G$ separately.

\begin{lemma}[Combining a conditional relative entropy bound with the first coordinates]\label{ccf-lem:finite-product-closure}
Let $\rho$ be a probability measure on a product space $E_{\mathrm z}\times E_{\mathrm v}$, and let $\sigma\le\rho$ be a measure with mass $Z>0$ and $\widehat\rho=\sigma/Z$. Let $G=G_{\mathrm z}\otimes G_{\mathrm v}$ be a product probability measure, and let $\mu$ be a probability measure on $E_{\mathrm z}$. Write $\rho_{\mathrm z}$ and $\widehat\rho_{\mathrm z}$ for the marginals on $E_{\mathrm z}$. If $\widehat\rho\ll G$, let $H_{\mathrm v}=\KL(\widehat\rho\Vert\widehat\rho_{\mathrm z}\otimes G_{\mathrm v})$. Then
\begin{equation}\label{ccf-eq:finite-product-closure}
\|\rho-\mu\otimes G_{\mathrm v}\|_{\TV}\le2(1-Z)+\sqrt{H_{\mathrm v}/2}+\|\rho_{\mathrm z}-\mu\|_{\TV}.
\end{equation}
For every probability measure $\pi$ on $E_{\mathrm z}\times E_{\mathrm v}$,
\begin{equation}\label{ccf-eq:finite-profile-closure}
\Big|\|\rho-\pi\|_{\TV}-\|\mu-G_{\mathrm z}\|_{\TV}\Big|\le2(1-Z)+\sqrt{H_{\mathrm v}/2}+\|\rho_{\mathrm z}-\mu\|_{\TV}+\|\pi-G\|_{\TV}.
\end{equation}
\end{lemma}

\begin{proof}
By \Cref{lem:score-domination}, $\|\rho-\widehat\rho\|_{\TV}\le1-Z$, and the same bound holds for the marginals $\rho_{\mathrm z}$ and $\widehat\rho_{\mathrm z}$ by the second part of \Cref{lem:model-tv}. Pinsker's inequality (\Cref{lem:model-tv}) gives $\|\widehat\rho-\widehat\rho_{\mathrm z}\otimes G_{\mathrm v}\|_{\TV}\le\sqrt{H_{\mathrm v}/2}$. For probability measures $\alpha,\alpha'$ on $E_{\mathrm z}$, we have $\|\alpha\otimes G_{\mathrm v}-\alpha'\otimes G_{\mathrm v}\|_{\TV}=\|\alpha-\alpha'\|_{\TV}$: the inequality $\ge$ follows by projection, and $\le$ from $(\alpha-\alpha')\otimes G_{\mathrm v}(B)=\int(\alpha-\alpha')(B^v)\,G_{\mathrm v}(dv)$, where $B^v$ is the section of $B$ at $v$. Using the triangle inequality along $\rho$, $\widehat\rho$, $\widehat\rho_{\mathrm z}\otimes G_{\mathrm v}$, $\rho_{\mathrm z}\otimes G_{\mathrm v}$, $\mu\otimes G_{\mathrm v}$, we obtain
\[
\|\rho-\mu\otimes G_{\mathrm v}\|_{\TV}\le(1-Z)+\sqrt{H_{\mathrm v}/2}+(1-Z)+\|\rho_{\mathrm z}-\mu\|_{\TV},
\]
which is \eqref{ccf-eq:finite-product-closure}. For \eqref{ccf-eq:finite-profile-closure}, the reverse triangle inequality gives $|\|\rho-\pi\|_{\TV}-\|\mu\otimes G_{\mathrm v}-G\|_{\TV}|\le\|\rho-\mu\otimes G_{\mathrm v}\|_{\TV}+\|\pi-G\|_{\TV}$, and $\|\mu\otimes G_{\mathrm v}-G_{\mathrm z}\otimes G_{\mathrm v}\|_{\TV}=\|\mu-G_{\mathrm z}\|_{\TV}$.
\end{proof}

If $H_{\mathrm v}=\infty$, there is nothing to prove. The constant $2$ in front of $1-Z$ is not optimal, but suffices for the applications.

%% file: sections/12-density.tex
\chapter{Density bounds relative to time-dependent Bingham laws}\label{sec:density}

In this section, we bound the density of the time-$t$ law with respect to the Gibbs measure in every space $L^p$, at times when the time-$t$ law is still far from equilibrium in total variation.
The general result is \cref{thm:dens-main}.
We prove it for deterministic half-precisions $r_1,\dots,r_N$ that satisfy the hypotheses of \cref{def:dens-hyp} on a time interval $[0,S]$, and it states that, for every fixed $p>1$,
\[
\log\int_{S_N}\Big(\frac{d(\nu_NP^r_t)}{d\pi_r}\Big)^p\,d\pi_r\le C_pN(1+t)^{-3/2},\qquad 0\le t\le S,
\]
where $\pi_r$ and $P^r_t$ are the Gibbs measure and the semigroup with these half-precisions.
In the critical window, the hypotheses hold on $[0,KN^{2/3}]$ for every fixed $K$ and all large $N$, and the right side is bounded at times of order $N^{2/3}$.
We record the consequences in \cref{sec:dens-critical}.
The density of the time-$t$ law has bounded $L^p(\pi_r)$ norm at every fixed positive multiple of $N^{2/3}$ (\cref{cl3-actual-source-density}).
Together with the stationary Poincar\'e inequality, this gives exponential decay of the total variation distance on the scale $N^{2/3}$ (\cref{cg-source-l2-decay}).

We compare $\nu_NP^r_t$ with the Bingham comparison law $\mu_s$ of \cref{sec:heat}, evaluated at the earlier time $s=\gamma t$ for a small constant $\gamma>0$.
The logarithm of the $p$-th moment of the density of $\nu_NP^r_t$ with respect to $\mu_{\gamma t}$ is a multiple of a R\'enyi divergence. We differentiate it in $t$ along the forward equation (\cref{lem:dens-derivative}).
The derivative contains a dissipation term and two error terms.
Using a logarithmic Sobolev inequality for $\mu_{\gamma t}$, we bound the Fisher information in the dissipation term below by a multiple of the divergence itself.
The error terms come from the difference between the potential of the dynamics and that of $\mu_{\gamma t}$, and from the motion of $\mu_{\gamma t}$; both are quadratic functions of the coordinates.
Their coefficients are small, because in each of them a term common to all coordinates cancels exactly (\cref{lem:dens-coefficients}).
We control their exponential moments under $\mu_{\gamma t}$ with the exact formula of \cref{gp-real-tilt} (\cref{lem:dens-tilt}) and close the resulting differential inequality by a scalar argument (\cref{cg-renyi-differential-inequality}).
Finally, we change the reference measure from $\mu_{\gamma t}$ to $\pi_r$, using the same exponential moments.
All statements concern the time-$t$ law of the diffusion started from $\nu_N$.
The comparison laws enter only as reference measures: $\mu_s$ need not coincide with the time-$s$ law, and no such identification is used.

We use the conventions of \cref{sec:model}, the conditioned Gaussian laws of \cref{sec:conditioning} (in particular \cref{lem:cond-radial,gp-real-tilt}), the comparison laws of \cref{sec:heat} and the estimate \cref{cd-heat-profiles}, and \cref{cg-mean-level-density,cg-critical-lsi} of \cref{sec:inequalities}.
In \cref{sec:cold-meso}, we use \cref{thm:dens-main} below the critical temperature to prove \cref{mc-renyi-thm}.
\Cref{cl3-actual-source-density,cg-source-l2-decay} are used for the critical profile in \cref{sec:crit-profile}.

R\'enyi divergences were introduced in \cite[Section~3, (3.3), p.~554]{Renyi1961}; we follow the presentation of van Erven and Harremo\"es \cite{vanErvenHarremoes2014}.
In \cite[Theorem~1.2]{CaoLuLu2019}, Cao, Lu, and Lu proved exponential decay of R\'enyi divergences along Fokker--Planck equations with uniformly convex potentials, $D^2V\succeq\kappa I$ for some $\kappa>0$, for smooth initial data that decay sufficiently fast.
Vempala and Wibisono computed the time derivative of a R\'enyi divergence along the Langevin dynamics, and proved its exponential decay when the stationary measure satisfies a logarithmic Sobolev inequality \cite[Lemmas~5 and~6, Theorem~2]{VempalaWibisono2019}.
In our argument, the reference measure need not be the stationary measure.
It moves, its logarithmic Sobolev constant grows linearly in time, and we must estimate the error terms that its motion produces.
We compute the exponential moments of these error terms exactly through the radial densities of \cref{sec:conditioning}, and this is where the scale $N(1+t)^{-3/2}$ comes from.

\section{Setting and notation}\label{sec:dens-setting}

\paragraph{Half-precisions and the dynamics.}
Throughout this section, $N\ge3$ and $r=(r_1,\dots,r_N)$ is a vector of positive numbers such that
\begin{equation}\label{eq:dens-trace}
\sum_{i=1}^N\frac1{2r_i}=N .
\end{equation}
Let $A_r=-2\diag(r_1,\dots,r_N)$.
Note that, by \eqref{eq:dens-trace}, the Lagrange multiplier of $A_r$ (\cref{def:model-multiplier}) is $z=0$, so that its precisions are $2r_1,\dots,2r_N$ and its half-precisions are $r_1,\dots,r_N$.
We write $F_r(x)=\sum_ir_ix_i^2$ and
\begin{equation}\label{eq:dens-dynamics}
L_r=L_{A_r}=\Delta_{S_N}-\nabla_{S_N}F_r\cdot\nabla_{S_N},\qquad
P^r_t=e^{tL_r},\qquad
\pi_r(dx)=\frac1{Z_r}e^{-F_r(x)}\,\nu_N(dx),
\end{equation}
where $Z_r=\int_{S_N}e^{-F_r}\,d\nu_N$.
Recall from \eqref{eq:model-precision-form} and \eqref{sp-canonical-definition} that the model with rescaled inverse temperature $c$ is the case where $r_i=(z_N(c)-c\lambda_i)/2$ are its half-precisions; then $L_r=L$, $P^r_t=P_t$, $\pi_r=\pi_{N,c}$, and $\nu_NP^r_t$ is the time-$t$ law.
Recall from \cref{prop:cond-bingham} that $\pi_r$ is the conditioned Gaussian law $\mu_q$ with variances $q_i=(2r_i)^{-1}$.
We write $\Gamma(f)=|\nabla_{S_N}f|^2$, and logarithmic Sobolev inequalities are understood as in \eqref{eq:model-fi}.
Recall from \eqref{eq:model-dirichlet} that $-\int fL_rg\,d\pi_r=\int\ip{\nabla_{S_N}f}{\nabla_{S_N}g}\,d\pi_r$ for smooth $f$ and $g$.
We also use this identity for $f\in C^1(S_N)$ and $g\in C^2(S_N)$: approximate them by smooth functions uniformly together with their derivatives through orders one and two, respectively, and pass to the limit on the compact sphere. The same approximation through order one extends every logarithmic Sobolev inequality below from its smooth core to $C^1$ tests, because both the entropy and the energy converge under this approximation.

\paragraph{The comparison law.}
Let $\ind=(1,\dots,1)^\T$, and let
\begin{equation}\label{eq:dens-heat}
H=-4\diag(r_1,\dots,r_N)+\frac2N\ind\ind^\T,\qquad
h(t)=e^{tH}\ind,
\end{equation}
and, for $t\ge0$,
\begin{equation}\label{eq:dens-normalized}
\bar h(t)=\frac1N\sum_{i=1}^Nh_i(t),\qquad
v_i(t)=\frac{h_i(t)}{\bar h(t)} .
\end{equation}
The matrix $H$ is the matrix of the covariance evolution of \cref{sec:heat} for $A_r$, whose precisions are $2r_i$; the vector $h(t)$ is its heat vector, and $v_1(t),\dots,v_N(t)$ are its normalized variances.
They are positive, $\sum_iv_i(t)=N$, and $v_i(0)=1$.
Recall from \cref{def:heat-covariance,prop:cond-bingham} that the Bingham comparison law of $A_r$ at time $t\ge0$ is the conditioned Gaussian law $\mu_t=\mu_{v(t)}$ of \cref{def:cond-finite}, that is,
\begin{equation}\label{eq:dens-comparison}
\mu_t(dx)=\frac{1}{\mathcal Z(t)}\exp\Big(-\sum_{i=1}^N\frac{x_i^2}{2v_i(t)}\Big)\nu_N(dx),
\end{equation}
with $\mathcal Z(t)$ the normalizing constant.
Note that $\mu_0=\nu_N$, since $v_i(0)=1$.
The numbers $v_i(t)$ need not equal the second moments of $\mu_t$ or of the time-$t$ law.
We define
\begin{equation}\label{eq:dens-zeta}
\ell(t)=\frac{\bar h'(t)}{\bar h(t)},\qquad
\zeta_i(t)=r_i-\frac1{2v_i(t)}+\frac{\ell(t)}4 .
\end{equation}
Using $\sum_ix_i^2=N$ on $S_N$, we find that $F_r(x)-\sum_ix_i^2/(2v_i(t))=\sum_i\zeta_i(t)x_i^2-N\ell(t)/4$ there, which yields
\begin{equation}\label{eq:dens-ratio}
\frac{d\mu_t}{d\pi_r}(x)=\frac{\exp\big(\sum_i\zeta_i(t)x_i^2\big)}{\int_{S_N}\exp\big(\sum_i\zeta_i(t)y_i^2\big)\,\pi_r(dy)} .
\end{equation}
The coefficients $\zeta_i(t)$ measure the difference between $\mu_t$ and $\pi_r$.
The common term $\ell(t)/4$ does not change \eqref{eq:dens-ratio}; it is included because it makes all $\zeta_i(t)$ small at once (\cref{lem:dens-coefficients}).

\paragraph{R\'enyi divergences.}
For probability measures $\mu\ll\eta$ and $p>1$, we write
\begin{equation}\label{eq:dens-renyi}
\mathcal R_p(\mu\Vert\eta)=\log\int\Big(\frac{d\mu}{d\eta}\Big)^p\,d\eta\in[0,\infty].
\end{equation}
This is $p-1$ times the R\'enyi divergence of order $p$ of $\mu$ from $\eta$ \cite[Definition~2, (9)]{vanErvenHarremoes2014}.
It is nonnegative by Jensen's inequality.
By Jensen's inequality under $\mu$, we also have
\begin{equation}\label{eq:dens-kl-renyi}
\KL(\mu\Vert\eta)=\frac1{p-1}\int\log\Big(\frac{d\mu}{d\eta}\Big)^{p-1}d\mu
\le\frac1{p-1}\log\int\Big(\frac{d\mu}{d\eta}\Big)^{p-1}d\mu=\frac{\mathcal R_p(\mu\Vert\eta)}{p-1},
\end{equation}
which is the monotonicity of R\'enyi divergences in their order \cite[Theorems~3 and~5]{vanErvenHarremoes2014}.

\paragraph{Gaussian squares.}
For positive $w=(w_1,\dots,w_N)$, let $p_w$ be the continuous density of $T_w=\sum_iw_i(g_i^2-1)$ from \cref{sec:cond-notation} and \cref{lem:cond-three}, where $g_1,\dots,g_N$ are independent standard Gaussian variables.
Thus $p_w(N-\sum_jw_j)$ is the density of $\sum_iw_ig_i^2$ at $N$, and $p_w(0)$ is its density at its mean.
We use two facts.
The first is \cref{gp-real-tilt} with $t=1$ and with $2v_i\omega_i$ in place of the coefficients $w_i$ there, written in the coordinates $x_i=\sqrt{v_i}\,Z_i$: if $\sum_iv_i=N$ and $\omega_1,\dots,\omega_N$ are real numbers with $2v_i\omega_i<1$ for all $i$, then
\begin{equation}\label{eq:dens-tilt-identity}
\int_{S_N}e^{\sum_i\omega_ix_i^2}\,\mu_v(dx)
=\prod_{i=1}^N(1-2v_i\omega_i)^{-1/2}\,\frac{p_{w}(N-\sum_jw_j)}{p_v(0)},\qquad
w_i=\frac{v_i}{1-2v_i\omega_i}.
\end{equation}
The second fact is the following restatement of \cref{cg-mean-level-density}.

\begin{lemma}[Weighted sums of squares]\label{lem:dens-mean-level}
Let $\delta\in(0,1]$, let $w=(w_1,\dots,w_N)$ be positive, and suppose that there exist three distinct indices $i$ with $w_i\ge\delta\max_jw_j$.
There exists $C_\delta\ge1$, depending only on $\delta$, such that
\begin{equation}\label{eq:dens-mean-level}
p_w(0)\ge C_\delta^{-1}\Big(\sum_iw_i^2\Big)^{-1/2},\qquad
\sup_{y\in\R}p_w(y)\le C_\delta\Big(\sum_iw_i^2\Big)^{-1/2}.
\end{equation}
If moreover $\sum_iw_i=N$, then $\int_{S_N}x_i^2\,\mu_w(dx)\le C_\delta w_i$ for every $i$.
\end{lemma}

\begin{proof}
Since $T_w$ is the translate of $Q_w=\sum_iw_ig_i^2$ by $\sum_iw_i$, the lower bound in \eqref{eq:dens-mean-level} is the lower bound of \cref{cg-mean-level-density} for the density of $Q_w$ at its mean, with $b=w$.
For the upper bound, fix an index $k$ and write $Q_w=Q_{w,-k}+w_kg_k^2$, with independent summands.
If $h_{-k}$ is the density of $Q_{w,-k}$ and $f_k$ is the density of $w_kg_k^2$, then the density of $Q_w$ is $h_{-k}*f_k$, which is continuous because $h_{-k}$ is bounded and $f_k$ is integrable.
Hence $\sup p_w=\|h_{-k}*f_k\|_\infty\le\|h_{-k}\|_\infty\|f_k\|_1=\|h_{-k}\|_\infty$, and the bound of \cref{cg-mean-level-density} for the density with one coordinate removed gives the upper bound in \eqref{eq:dens-mean-level}.
For the last claim, \cref{cg-mean-level-density} bounds by $C_\delta w_i$ the conditional expectation of $w_ig_i^2$ given $\sum_jw_jg_j^2=N$, defined there through the joint density at the level $N$.
By the third part of \cref{lem:cond-radial}, applied with $F(y)=y_i^2$, the integral $\int x_i^2\,\mu_w(dx)$ is the same ratio of densities at the level $N$: in both cases the numerator is the value at that level of a continuous density of the measure $B\mapsto\E[w_ig_i^2;\sum_jw_jg_j^2\in B]$, and two continuous densities of the same measure agree.
This proves the last claim.
\end{proof}

\paragraph{Hypotheses.}
The general results of this section are stated under the following hypotheses.

\begin{definition}[{Hypotheses on the time interval $[0,S]$}]\label{def:dens-hyp}
Let $S>0$ and $C_*\ge1$.
We say that $r$ satisfies \textup{(H1)}--\textup{(H4)} on $[0,S]$ with constant $C_*$ if the following hold.
\begin{enumerate}
\item[\textup{(H1)}] $\max_ir_i\le C_*$ and $N(1+S)^{-3/2}\ge C_*^{-1}$.
\item[\textup{(H2)}] For all $t\in[0,S]$ and all $i$,
\[
\frac{1}{C_*\sqrt{1+t}}\le\bar h(t)\le\frac{C_*}{\sqrt{1+t}},\qquad
\frac{\sqrt{1+t}}{C_*(1+r_it)}\le h_i(t)\le\frac{C_*\sqrt{1+t}}{1+r_it}.
\]
\item[\textup{(H3)}] For all $t\in[0,S]$, $\sum_i(1+r_it)^{-2}\le C_*N(1+t)^{-3/2}$.
\item[\textup{(H4)}] There exist three distinct indices $i$ with $r_iS\le C_*$.
\end{enumerate}
We say that $r$ satisfies \textup{(H1)}--\textup{(H5)} on $[0,S]$ with constant $C_*$ if moreover the following holds.
\begin{enumerate}
\item[\textup{(H5)}] For every $t\in[0,S]$, the comparison law $\mu_t$ satisfies a logarithmic Sobolev inequality with constant $C_*(1+t)$:
\[
\Ent_{\mu_t}(f^2)\le C_*(1+t)\int_{S_N}\Gamma(f)\,d\mu_t\qquad\text{for all smooth }f\text{ on }S_N .
\]
\end{enumerate}
\end{definition}

The heat bounds \textup{(H2)} say that $h(t)$ behaves as in the critical window, where they are \cref{cd-heat-profiles}.
The counting bound \textup{(H3)} holds when the half-precisions grow like $(i/N)^{2/3}$, by \cref{lem:dens-count} below.
The hypothesis \textup{(H4)} ensures that three variances $v_i(t)$ are comparable to the largest one, so that \cref{lem:dens-mean-level} applies to $v(t)$.
We verify all five hypotheses in the critical window in \cref{lem:dens-critical-hyp}.

\section{The coefficients of the comparison law}\label{sec:dens-coefficients}

We begin with an elementary counting bound.

\begin{lemma}[Sums over the half-precisions]\label{lem:dens-count}
Let $c_0>0$ and $k_0\ge0$, and suppose that $\#\{i:r_i\le u\}\le k_0+N(u/c_0)^{3/2}$ for every $u>0$.
Then for every $j>3/2$ there exists $C=C(j,c_0)$ such that
\[
\sum_{i=1}^N\frac1{(1+r_is)^j}\le k_0+CN(1+s)^{-3/2}\qquad\text{for all }s\ge0 .
\]
The hypothesis holds with $k_0=0$ if $r_i\ge c_0(i/N)^{2/3}$ for all $i$, and with $k_0=1$ if $r_i\ge c_0((i-1)/N)^{2/3}$ for all $i\ge2$.
\end{lemma}

\begin{proof}
If $r_i\ge c_0(i/N)^{2/3}$ and $r_i\le u$, then $i\le N(u/c_0)^{3/2}$, which gives the hypothesis with $k_0=0$; the case $k_0=1$ is the same, with $i-1$ in place of $i$.
For $s\le1$, the sum is at most $N\le2^{3/2}N(1+s)^{-3/2}$.
Let $s\ge1$.
For each $i$, we have $(1+r_is)^{-j}=\int_{r_i}^\infty js(1+us)^{-j-1}\dd u$.
Summing over $i$ and exchanging the sum and the integral, we obtain
\[
\sum_{i=1}^N\frac1{(1+r_is)^j}=\int_0^\infty\frac{js\,\#\{i:r_i\le u\}}{(1+us)^{j+1}}\,\dd u
\le k_0+\frac{N}{c_0^{3/2}}\int_0^\infty\frac{js\,u^{3/2}}{(1+us)^{j+1}}\,\dd u .
\]
The substitution $y=us$ shows that the last integral is $s^{-3/2}j\int_0^\infty y^{3/2}(1+y)^{-j-1}\dd y$, and the integral in $y$ is finite because $j>3/2$.
Since $s^{-3/2}\le2^{3/2}(1+s)^{-3/2}$ for $s\ge1$, this completes the proof.
\end{proof}

The next lemma is the main deterministic input.
The comparability \eqref{cg-reference-comparability} is a restatement of \textup{(H2)}.
The estimates \eqref{cg-reference-e} and \eqref{cg-reference-derivative} use cancellations.
For $t\ge1$ and $r_it\ge1$, both $r_i$ and $(2v_i(t))^{-1}$ are comparable to $(1+r_it)/(1+t)$, whereas the difference $\zeta_i(t)$, which includes the common term $\ell(t)/4$, is bounded by this scale times $C(1+r_it)^{-2}$.

\begin{lemma}[Coefficients of the comparison law]\label{lem:dens-coefficients}
Let $S>0$ and $C_*\ge1$, and suppose that $\max_ir_i\le C_*$ and that $r$ satisfies \textup{(H2)} on $[0,S]$ with constant $C_*$.
There exists $C=C(C_*)$ such that, for all $t\in[0,S]$ and all $i$,
\begin{align}
C^{-1}\frac{1+t}{1+r_it}\le v_i(t)&\le C\frac{1+t}{1+r_it},\label{cg-reference-comparability}\\
|\zeta_i(t)|&\le\frac{C}{(1+t)(1+r_it)},\label{cg-reference-e}\\
|\zeta_i'(t)|&\le\frac{C}{(1+t)^2(1+r_it)}.\label{cg-reference-derivative}
\end{align}
If $r$ also satisfies \textup{(H3)} on $[0,S]$ with constant $C_*$, then, for all $t\in[0,S]$,
\begin{equation}\label{eq:dens-coefficient-sums}
\sum_iv_i(t)\zeta_i(t)^2\le CN(1+t)^{-5/2},\qquad
\sum_iv_i(t)|\zeta_i'(t)|\le CN(1+t)^{-5/2}.
\end{equation}
\end{lemma}

\begin{proof}
The proof has five steps.
We first record bounds on the derivatives of $\bar h$.
Then we derive an exact equation for $v_i$, which settles the bounded times and the indices with $r_it\le1$.
For $t\ge1$ and $r_it\ge1$, the bound \eqref{cg-reference-e} comes from an exact cancellation in the Duhamel formula for $h_i$, and \eqref{cg-reference-derivative} from a second-order expansion of $h_i$ combined with the exact equation for $v_i$.
Throughout the proof, $C$ denotes a constant depending only on $C_*$, whose value may change from line to line.
The comparability \eqref{cg-reference-comparability} follows from \textup{(H2)}, with $C=C_*^2$, because $v_i=h_i/\bar h$.

\paragraph{Step 1: derivatives of $\bar h$.}
For $y\in\R^N$, we have $(\sum_iy_i)^2\le\sum_i(2r_i)^{-1}\sum_i2r_iy_i^2=2N\sum_ir_iy_i^2$, by the Cauchy--Schwarz inequality and \eqref{eq:dens-trace}.
We obtain
\[
-4C_*|y|^2\le-4\sum_ir_iy_i^2\le y^\T Hy=-4\sum_ir_iy_i^2+\frac2N\Big(\sum_iy_i\Big)^2\le0 .
\]
Using the spectral theorem, we write $\bar h(t)=N^{-1}\ip{\ind}{e^{tH}\ind}=\int e^{-\lambda t}\,\mathsf m(d\lambda)$, where $\mathsf m$ is a positive measure supported in $[0,4C_*]$; namely, $\mathsf m$ puts mass $N^{-1}\ip{\ind}{u}^2$ at $\lambda$ for each unit eigenvector $u$ of $-H$ with eigenvalue $\lambda$.
Differentiating under the integral, we find $(-1)^j\bar h^{(j)}(t)=\int\lambda^je^{-\lambda t}\,\mathsf m(d\lambda)\ge0$; in particular, $\bar h$ is nonincreasing.
For $t\ge1$, the inequality $x^je^{-x/2}\le(2j)^j$ gives $\lambda^je^{-\lambda t}\le(2j)^jt^{-j}e^{-\lambda t/2}$, so that $|\bar h^{(j)}(t)|\le(2j)^jt^{-j}\bar h(t/2)$.
For $t\le1$, we have $|\bar h^{(j)}(t)|\le(4C_*)^j\bar h(t)$.
Also, \textup{(H2)} implies that $\bar h(u)\le C\bar h(t)$ whenever $t/4\le u\le t\le S$.
Combining these bounds, we find, for $j=1,2,3$,
\begin{equation}\label{eq:dens-V-derivatives}
|\bar h^{(j)}(u)|\le C(1+t)^{-j}\,\bar h(t),\qquad t/2\le u\le t\le S .
\end{equation}
In particular, $|\ell(t)|\le C(1+t)^{-1}$, and $\ell'=\bar h''/\bar h-\ell^2$ satisfies $|\ell'(t)|\le C(1+t)^{-2}$.

\paragraph{Step 2: an exact equation.}
Differentiating \eqref{eq:dens-heat}, we see that the coordinates of $h$ solve
\begin{equation}\label{eq:dens-heat-ode}
h_i'(t)=-4r_ih_i(t)+2\bar h(t),\qquad h_i(0)=1,
\end{equation}
and variation of constants gives
\begin{equation}\label{eq:dens-duhamel}
h_i(t)=e^{-4r_it}+2\int_0^te^{-4r_i(t-u)}\bar h(u)\dd u .
\end{equation}
We divide \eqref{eq:dens-heat-ode} by $h_i$, subtract $\ell$, and use $2\bar h/h_i=2/v_i$.
This gives $(\log v_i)'=h_i'/h_i-\ell=-4r_i+2/v_i-\ell=-4\zeta_i$, that is,
\begin{equation}\label{cg-q-riccati}
v_i'(t)=-4\zeta_i(t)v_i(t),\qquad 4\zeta_i(t)=\ell(t)-\frac{h_i'(t)}{h_i(t)} .
\end{equation}
Differentiating \eqref{eq:dens-zeta} and using \eqref{cg-q-riccati}, we find
\begin{equation}\label{eq:dens-zeta-prime}
\zeta_i'=\frac{v_i'}{2v_i^2}+\frac{\ell'}4=-\frac{2\zeta_i}{v_i}+\frac{\ell'}4 .
\end{equation}

\paragraph{Step 3: bounded times and small $r_it$.}
Let $t\le1$.
Then $v_i(t)\ge C^{-1}$ by \eqref{cg-reference-comparability}, so that $|\zeta_i(t)|\le r_i+(2v_i)^{-1}+|\ell|/4\le C$ and, by \eqref{eq:dens-zeta-prime}, $|\zeta_i'(t)|\le C$.
These are the claimed bounds, because $(1+t)(1+r_it)\le2(1+C_*)$.
Now let $t\ge1$ and $r_it\le1$.
Then $v_i(t)\ge C^{-1}t$, so that $(2v_i)^{-1}\le C/t$, and also $r_i\le1/t$ and $|\ell|\le C/t$.
It follows that $|\zeta_i|\le C/t$, and \eqref{eq:dens-zeta-prime} implies that $|\zeta_i'|\le2|\zeta_i|/v_i+|\ell'|/4\le C/t^2$.
As $1+r_it\le2$ and $1+t\le2t$, these are again the claimed bounds.

In the remaining two steps, we fix $i$ and $t\in[1,S]$ with $\xi=r_it\ge1$.
Recall from \textup{(H2)} that $h_i(t)\ge C^{-1}\sqrt{1+t}/(1+\xi)\ge C^{-1}\sqrt t/\xi$, and that $\bar h(u)\le Ct^{-1/2}$ for $u\in[t/2,t]$.

\paragraph{Step 4: the first cancellation.}
We split \eqref{eq:dens-duhamel} at $u=t/2$ and write $h_i=I_1+I_2$, where
\[
I_1(t)=e^{-4r_it}+2\int_0^{t/2}e^{-4r_i(t-u)}\bar h(u)\dd u,\qquad
I_2(t)=2\int_0^{t/2}e^{-4r_i\tau}\bar h(t-\tau)\dd\tau .
\]
Each integral has a moving endpoint, and each endpoint contributes $e^{-2\xi}\bar h(t/2)$ to the derivative.
Using $\bar h'(t-\tau)=\ell(t-\tau)\bar h(t-\tau)$ and subtracting $\ell(t)h_i(t)=\ell(t)I_1(t)+\ell(t)I_2(t)$, we obtain the exact identity
\begin{multline}\label{eq:dens-first-cancellation}
h_i'(t)-\ell(t)h_i(t)=-\big(4r_i+\ell(t)\big)I_1(t)+2e^{-2\xi}\bar h(t/2)\\
+2\int_0^{t/2}e^{-4r_i\tau}\bar h(t-\tau)\big(\ell(t-\tau)-\ell(t)\big)\dd\tau .
\end{multline}
The term $\ell(t)h_i(t)$, common to all coordinates, has been removed exactly; only the variation of $\ell$ over $[t/2,t]$ remains.
We bound the three terms on the right side.
For $u\le t/2$, we have $e^{-4r_i(t-u)}\le e^{-2\xi}$, and $\int_0^{t/2}\bar h(u)\dd u\le2C_*\sqrt{1+t}$ by \textup{(H2)}.
This gives $I_1(t)\le e^{-4\xi}+4C_*e^{-2\xi}\sqrt{1+t}\le Ce^{-2\xi}\sqrt t$.
Using $4r_i=4\xi/t$ and $|\ell(t)|\le C/t\le C\xi/t$, we see that the first term on the right side of \eqref{eq:dens-first-cancellation} is at most $C\xi e^{-2\xi}t^{-1/2}$ in absolute value.
The second term is at most $Ce^{-2\xi}t^{-1/2}$, since $\bar h(t/2)\le Ct^{-1/2}$.
For the third term, the bound on $\ell'$ in Step~1 gives $|\ell(t-\tau)-\ell(t)|\le C\tau t^{-2}$ for $0\le\tau\le t/2$, and $\bar h(t-\tau)\le Ct^{-1/2}$.
Using $\int_0^\infty\tau e^{-4r_i\tau}\dd\tau=(4r_i)^{-2}$, we find that the third term is at most $Ct^{-5/2}r_i^{-2}=Ct^{-1/2}\xi^{-2}$.
By \eqref{cg-q-riccati}, we have $4|\zeta_i(t)|=|h_i'(t)-\ell(t)h_i(t)|/h_i(t)$.
Dividing the three bounds by $h_i(t)\ge C^{-1}\sqrt t/\xi$, we conclude that
\[
|\zeta_i(t)|\le\frac Ct\Big(\xi^2e^{-2\xi}+\xi e^{-2\xi}+\xi^{-1}\Big)\le\frac{C}{t\xi},
\]
where we used that $\xi^3e^{-2\xi}$ is bounded.
Since $(1+t)(1+\xi)\le4t\xi$, \eqref{cg-reference-e} follows.

\paragraph{Step 5: the second cancellation.}
To bound $\zeta_i'$, we cannot differentiate the error terms of Step~4.
Instead, we expand $h_i$ to second order and use an exact equation.
For $u\in[t/2,t]$, let
\[
\varphi(u)=\frac1{2r_i}\Big(\bar h(u)-\frac{\bar h'(u)}{4r_i}+\frac{\bar h''(u)}{16r_i^2}\Big),\qquad
\eta(u)=h_i(u)-\varphi(u).
\]
Using \eqref{eq:dens-heat-ode}, we find that the terms with $\bar h$, $\bar h'$ and $\bar h''$ cancel in $\eta'+4r_i\eta$, so that $\eta'(u)+4r_i\eta(u)=-\bar h'''(u)/(32r_i^3)$.
Variation of constants on $[t/2,t]$ gives
\[
\eta(t)=e^{-2\xi}\eta(t/2)-\frac1{32r_i^3}\int_{t/2}^te^{-4r_i(t-u)}\bar h'''(u)\dd u .
\]
We have $h_i(t/2)\le C\sqrt t/\xi$ and $\bar h(t)/r_i\ge C^{-1}t^{-1/2}r_i^{-1}=C^{-1}\sqrt t/\xi$, by \textup{(H2)}.
By \eqref{eq:dens-V-derivatives} and $4r_it\ge4$, we have $|\varphi(t/2)|\le C\bar h(t)/r_i$.
Combining the last two bounds, we have $|\eta(t/2)|\le C\bar h(t)/r_i$.
Also $|\bar h'''(u)|\le Ct^{-3}\bar h(t)$ for $u\in[t/2,t]$, by \eqref{eq:dens-V-derivatives}.
Inserting these bounds into the formula for $\eta(t)$ and using $e^{-2\xi}\le C\xi^{-3}$, we find
\[
|\eta(t)|\le\frac{C\bar h(t)}{r_i}e^{-2\xi}+\frac{C\bar h(t)}{r_i^4t^3}\le\frac{C\bar h(t)}{r_i^4t^3} .
\]
Let $\Theta=2r_iv_i=2r_ih_i/\bar h$ and $d=\bar h''/\bar h$.
The definitions of $\varphi$ and $\eta$ give
\begin{equation}\label{eq:dens-theta-expansion}
\Theta=1-\frac{\ell}{4r_i}+\frac{d}{16r_i^2}+\epsilon,\qquad
\epsilon=\frac{2r_i\eta}{\bar h},\qquad|\epsilon|\le\frac{C}{\xi^3},
\end{equation}
all evaluated at time $t$.
Since $|\ell|\le C/t$ and $|d|\le C/t^2$, we have $|\Theta-1|\le C/\xi$; also $C^{-1}\le\Theta\le C$, by \eqref{cg-reference-comparability}.
On the other hand, by \eqref{cg-q-riccati}, $\Theta$ satisfies the exact equation $\Theta'=-4\zeta_i\Theta=4r_i-(4r_i+\ell)\Theta$.
Inserting \eqref{eq:dens-theta-expansion} into its right side, without differentiating $\epsilon$, and using $\ell'=d-\ell^2$, we find
\[
\Theta'=-\frac{\ell'}{4r_i}-\frac{\ell d}{16r_i^2}-(4r_i+\ell)\epsilon .
\]
The last two terms are at most $C/(r_i^2t^3)$ in absolute value, since $|\ell d|\le Ct^{-3}$ and $(4r_i+|\ell|)|\epsilon|\le Cr_i\xi^{-3}$.
Differentiating $(2v_i)^{-1}=r_i/\Theta$, we have $((2v_i)^{-1})'=-r_i\Theta'/\Theta^2$, and therefore
\[
\zeta_i'=\frac{\ell'}4-\Big(\frac1{2v_i}\Big)'=\frac{\ell'}4\Big(1-\frac1{\Theta^2}\Big)+\epsilon_2,\qquad|\epsilon_2|\le\frac{C}{r_it^3},
\]
where $\epsilon_2=-r_i\Theta^{-2}\big(\ell d/(16r_i^2)+(4r_i+\ell)\epsilon\big)$.
Using $|1-\Theta^{-2}|\le C|\Theta-1|\le C/\xi$ and $|\ell'|\le Ct^{-2}$, we conclude that $|\zeta_i'(t)|\le C/(t^2\xi)$.
Since $(1+t)^2(1+\xi)\le8t^2\xi$, \eqref{cg-reference-derivative} follows.

Finally, assume \textup{(H3)}.
By \eqref{cg-reference-comparability}, \eqref{cg-reference-e}, and \eqref{cg-reference-derivative}, we have
\[
\sum_iv_i\zeta_i^2\le\frac C{1+t}\sum_i\frac1{(1+r_it)^3},\qquad
\sum_iv_i|\zeta_i'|\le\frac C{1+t}\sum_i\frac1{(1+r_it)^2},
\]
and \textup{(H3)} bounds both sums by $CN(1+t)^{-3/2}$.
This proves \eqref{eq:dens-coefficient-sums}.
\end{proof}

The identities in Steps~2, 4 and~5 are exact consequences of \eqref{eq:dens-heat-ode}; they can be checked by expanding both sides in terms of $h_i$, $\bar h$ and the derivatives of $\bar h$.

\section{Exponential moments of quadratic functions}\label{sec:dens-tilts}

The next lemma controls exponential moments under the comparison law of quadratic functions whose coefficients have the size of the bounds in \cref{lem:dens-coefficients}.
The constant $\Lambda$ need not be small, and the coefficients may have either sign.

\begin{lemma}[Exponential moments under the comparison law]\label{lem:dens-tilt}
Let $S>0$ and $C_*\ge1$, and suppose that $r$ satisfies \textup{(H1)}--\textup{(H4)} on $[0,S]$ with constant $C_*$.
Let $\Lambda\ge0$ and $s\in[0,S]$, and let $\omega_1,\dots,\omega_N$ be real numbers with
\begin{equation}\label{eq:dens-tilt-envelope}
|\omega_i|\le\frac{\Lambda}{(1+s)(1+r_is)}\qquad\text{for all }i .
\end{equation}
There exists $C=C(\Lambda,C_*)$ such that
\begin{equation}\label{eq:dens-tilt-bound}
\log\int_{S_N}\exp\Big(\sum_i\omega_ix_i^2\Big)\,\mu_s(dx)\le CN(1+s)^{-3/2} .
\end{equation}
\end{lemma}

\begin{proof}
Throughout the proof, $C$ denotes a constant depending only on $\Lambda$ and $C_*$.
We write $v_i=v_i(s)$ and $T=1+s$.
Recall from \eqref{cg-reference-comparability} that $C^{-1}T/(1+r_is)\le v_i\le CT/(1+r_is)$.
Thus $v_i\le CT$ for all $i$, and $v_i\ge C^{-1}T$ for the three indices of \textup{(H4)}, since $r_is\le r_iS\le C_*$ for them.
Combining the coefficient bound \eqref{eq:dens-tilt-envelope} with \textup{(H3)}, we obtain
\begin{equation}\label{cl3-coarea-count-inputs}
\sum_iv_i|\omega_i|\le C\sum_i\frac1{(1+r_is)^2}\le CNT^{-3/2},\qquad
\frac1{T^2}\sum_iv_i^2\le C\sum_i\frac1{(1+r_is)^2}\le CNT^{-3/2} .
\end{equation}

We first shift all coefficients by the same amount.
On $S_N$, we have $\sum_i\omega_ix_i^2=\Lambda N/T+\sum_i(\omega_i-\Lambda/T)x_i^2$.
Let $u_i=2v_i(\Lambda/T-\omega_i)$.
The coefficient bound \eqref{eq:dens-tilt-envelope} implies that $0\le u_i\le4\Lambda v_i/T\le C$.
Applying \eqref{eq:dens-tilt-identity} with the coefficients $\omega_i-\Lambda/T$, for which $1-2v_i(\omega_i-\Lambda/T)=1+u_i>0$, we have
\begin{equation}\label{cl3-coarea-normalizer-identity}
\log\int e^{\sum_i\omega_ix_i^2}\,d\mu_s=\frac{\Lambda N}T-\frac12\sum_i\log(1+u_i)+\log\frac{p_w(N-\sum_jw_j)}{p_v(0)},\qquad
w_i=\frac{v_i}{1+u_i} .
\end{equation}
The shift ensures that all the variances $w_i$ are positive, whatever the signs of the $\omega_i$.

We bound the last term in \eqref{cl3-coarea-normalizer-identity}.
Since $0\le u_i\le C$, we have $(1+C)^{-1}v_i\le w_i\le v_i$.
Then $w_i\ge C^{-1}\max_jw_j$ for the three indices of \textup{(H4)}, and $\sum_iw_i^2\ge(1+C)^{-2}\sum_iv_i^2$; the same three indices satisfy $v_i\ge C^{-1}\max_jv_j$.
Then \cref{lem:dens-mean-level}, applied to $v$ for the lower bound at its mean $N$ and to $w$ for the upper bound on its density, implies that
\begin{equation}\label{cl3-coarea-density-ratio}
\frac{p_w(N-\sum_jw_j)}{p_v(0)}\le\frac{C(\sum_iw_i^2)^{-1/2}}{C^{-1}(\sum_iv_i^2)^{-1/2}}\le C .
\end{equation}
No lower bound for the density of $\sum_iw_ig_i^2$ away from its mean is needed.

We now bound the first two terms in \eqref{cl3-coarea-normalizer-identity}.
Using $\log(1+u)\ge u-u^2/2$ for $u\ge0$, and $\sum_iu_i=2\Lambda N/T-2\sum_iv_i\omega_i$ (which follows from $\sum_iv_i=N$), we find
\[
\frac{\Lambda N}T-\frac12\sum_i\log(1+u_i)\le\frac{\Lambda N}T-\frac12\sum_iu_i+\frac14\sum_iu_i^2
=\sum_iv_i\omega_i+\frac14\sum_iu_i^2 .
\]
The terms $\Lambda N/T$ cancel exactly.
Using \eqref{cl3-coarea-count-inputs} and $u_i^2\le16\Lambda^2v_i^2/T^2$, we see that the right side is at most $CNT^{-3/2}$.
Finally, the logarithm of \eqref{cl3-coarea-density-ratio} is at most $C\le CC_*N(1+s)^{-3/2}$, because $N(1+s)^{-3/2}\ge N(1+S)^{-3/2}\ge C_*^{-1}$ by \textup{(H1)}.
This proves \eqref{eq:dens-tilt-bound}.
\end{proof}

\section{A differential inequality for R\'enyi divergences}\label{sec:dens-renyi}

The following scalar lemma closes the differential inequality for the R\'enyi divergence.
It is stated for general probability measures $\mu_t$ on $S_N$; in our application, $\mu_t$ will be the comparison law at time $\gamma t$.

\begin{lemma}[A differential inequality for R\'enyi divergences]\label{cg-renyi-differential-inequality}
Fix $p>1$, $C_1>0$, $C_2,C_3\ge0$, an integer $N\ge3$, and $\gamma$ with $0<\gamma\le\min\{1,(4pC_1)^{-1}\}$.
Let $t_1>0$.
For $t\in[0,t_1]$, let $\mu_t$ be a probability measure on $S_N$, let $f_t$ be a strictly positive function of class $C^2$ on $S_N$ with $\int f_t\,d\mu_t=1$, and let $U_t\ge0$ be measurable.
Let
\[
\mathcal R(t)=\log\int f_t^p\,d\mu_t,\qquad
\psi_t=f_t^pe^{-\mathcal R(t)},\qquad
J(t)=\int\psi_t\,\Gamma(\log\psi_t)\,d\mu_t .
\]
Assume that $J(t)$ and $\Ent_{\mu_t}(\psi_t)$ are finite, that $\mathcal R$ is continuously differentiable on $[0,t_1]$ with $\mathcal R(0)=0$, and that for every $t\in[0,t_1]$,
\begin{gather}
\Ent_{\mu_t}(\psi_t)\le\frac{C_1(1+\gamma t)}4J(t),\label{eq:dens-cert-lsi}\\
\log\int\exp\big(pC_1(1+\gamma t)U_t\big)\,d\mu_t\le C_2N(1+\gamma t)^{-3/2},\label{eq:dens-cert-mgf}\\
\mathcal R'(t)\le-\frac{p-1}{2p}J(t)+(p-1)\int U_t\,\psi_t\,d\mu_t+(p-1)C_3N(1+\gamma t)^{-5/2}.\label{eq:dens-cert-derivative}
\end{gather}
Let $a=(pC_1\gamma)^{-1}$ and $Q=(p-1)[C_2/(pC_1)+C_3]$.
Then $a\ge4$, and for every $t\in[0,t_1]$,
\[
\mathcal R(t)\le\frac{Q}{\gamma(a-3/2)}N(1+\gamma t)^{-3/2}\le2(p-1)(C_2+pC_1C_3)N(1+\gamma t)^{-3/2} .
\]
\end{lemma}

\begin{proof}
Fix $t$, and write $\mu=\mu_t$, $\psi=\psi_t$, and $\lambda=pC_1(1+\gamma t)$.
We first bound the forcing term.
By Jensen's inequality under the probability measure $\psi\mu$, applied to $\min(U_t,M)$ and followed by the limit $M\to\infty$, we have
\[
\log\int e^{\lambda U_t}\,d\mu\ge\log\int e^{\lambda U_t-\log\psi}\,\psi\,d\mu\ge\lambda\int U_t\,\psi\,d\mu-\Ent_\mu(\psi) .
\]
This is the classical duality between relative entropy and exponential moments.
Combined with \eqref{eq:dens-cert-lsi} and \eqref{eq:dens-cert-mgf}, this gives
\[
\int U_t\,\psi\,d\mu\le\frac{\Ent_\mu(\psi)}{\lambda}+\frac{C_2N(1+\gamma t)^{-3/2}}{\lambda}
\le\frac{J(t)}{4p}+\frac{C_2}{pC_1}N(1+\gamma t)^{-5/2} .
\]
Inserting this into \eqref{eq:dens-cert-derivative}, we obtain
\begin{equation}\label{cl3-renyi-closed-information}
\mathcal R'(t)\le-\frac{p-1}{4p}J(t)+QN(1+\gamma t)^{-5/2} .
\end{equation}

Next, we bound $J(t)$ below by $\mathcal R(t)$.
Since $f_t=e^{\mathcal R(t)/p}\psi^{1/p}$ and $\int f_t\,d\mu=1$, we have
\[
e^{-\mathcal R(t)/p}=\int\psi^{1/p}\,d\mu=\int\exp\Big(-\frac{p-1}p\log\psi\Big)\,\psi\,d\mu
\ge\exp\Big(-\frac{p-1}p\Ent_\mu(\psi)\Big),
\]
where the inequality is Jensen's inequality under $\psi\mu$.
Taking logarithms, we find $\Ent_\mu(\psi)\ge\mathcal R(t)/(p-1)$.
Together with \eqref{eq:dens-cert-lsi}, we find that $J(t)\ge4\mathcal R(t)/((p-1)C_1(1+\gamma t))$, and \eqref{cl3-renyi-closed-information} becomes
\begin{equation}\label{cl3-renyi-closed-scalar}
\mathcal R'(t)\le-\frac{\mathcal R(t)}{pC_1(1+\gamma t)}+QN(1+\gamma t)^{-5/2}=-\frac{a\gamma\,\mathcal R(t)}{1+\gamma t}+QN(1+\gamma t)^{-5/2} .
\end{equation}

Finally, we integrate.
Since $\gamma\le(4pC_1)^{-1}$, we have $a\ge4$.
Then \eqref{cl3-renyi-closed-scalar} implies that the derivative of $(1+\gamma t)^a\mathcal R(t)$ is at most $QN(1+\gamma t)^{a-5/2}$.
Integrating from $0$ and using $\mathcal R(0)=0$, we have
\[
(1+\gamma t)^a\mathcal R(t)\le QN\int_0^t(1+\gamma u)^{a-5/2}\dd u=\frac{QN}{\gamma(a-3/2)}\Big((1+\gamma t)^{a-3/2}-1\Big),
\]
which gives the first bound.
For the second, note that $\gamma a=(pC_1)^{-1}$ and $a-3/2\ge5a/8$, so that $Q/(\gamma(a-3/2))\le8pC_1Q/5\le2(p-1)(C_2+pC_1C_3)$.
\end{proof}

The next lemma computes the derivative of the R\'enyi divergence of the time-$t$ law from a time-dependent Bingham law, and estimates it in the form \eqref{eq:dens-cert-derivative}.
The two real numbers $a$ and $b$ are free; they express that adding a common multiple of $\sum_ix_i^2$ to the potential of the reference measure, or to its time derivative, changes nothing on $S_N$.

\begin{lemma}[R\'enyi divergence from a time-dependent Bingham law]\label{lem:dens-derivative}
Let $r_1,\dots,r_N>0$, let $\gamma>0$ and $t_1>0$, and let $k:[0,\gamma t_1]\to(0,\infty)^N$ be continuously differentiable with $k_i(0)=1/2$ for all $i$.
For $s\in[0,\gamma t_1]$, let $\mu^k_s$ be the probability measure on $S_N$ proportional to $\exp(-\sum_ik_i(s)x_i^2)\,\nu_N(dx)$.
Fix $p>1$, and for $t\in[0,t_1]$ let
\begin{gather*}
f_t=\frac{d(\nu_NP^r_t)}{d\mu^k_{\gamma t}},\qquad
\mathcal R(t)=\log\int f_t^p\,d\mu^k_{\gamma t},\\
\psi_t=f_t^pe^{-\mathcal R(t)},\qquad
J(t)=\int\psi_t\,\Gamma(\log\psi_t)\,d\mu^k_{\gamma t} .
\end{gather*}
Then, for each $t$, $f_t$ is a positive function of class $C^2$ on $S_N$; moreover, $\mathcal R$ is continuously differentiable on $[0,t_1]$, and $\mathcal R(0)=0$.
Moreover, for every $t\in[0,t_1]$ and all real numbers $a$ and $b$,
\begin{equation}\label{cl3-renyi-differential-prefix}
\mathcal R'(t)\le-\frac{p-1}{2p}J(t)+(p-1)\int U_t\,\psi_t\,d\mu^k_{\gamma t}
+(p-1)\gamma\int\sum_i|k_i'(\gamma t)-b|\,x_i^2\,d\mu^k_{\gamma t},
\end{equation}
where
\[
U_t(x)=\sum_i\Big(2p\big(r_i-k_i(\gamma t)+a\big)^2+\gamma\big|k_i'(\gamma t)-b\big|\Big)x_i^2 .
\]
\end{lemma}

\begin{proof}
We begin with the regularity.
Let $g_0=d\nu_N/d\pi_r=Z_re^{F_r}$, a smooth positive function on $S_N$, and let $g_t=P^r_tg_0$.
By the symmetry \eqref{eq:model-dirichlet} of $L_r$ in $L^2(\pi_r)$, we have $(\nu_NP^r_t)(\phi)=\pi_r(g_0P^r_t\phi)=\pi_r(\phi\,g_t)$ for bounded measurable $\phi$, so that $g_t=d(\nu_NP^r_t)/d\pi_r$.
Since $L_r$ is an elliptic operator with smooth coefficients on the compact manifold $S_N$ and $g_0$ is smooth, the function $g_t$ is of class $C^2$ in space and $C^1$ in time on $[0,\infty)\times S_N$, with the time derivative at zero understood from the right, and solves $\partial_tg_t=L_rg_t$; this is standard parabolic regularity, and it also follows by expanding $g_0$ in eigenfunctions of the self-adjoint operator $L_r$ on $L^2(\pi_r)$, whose coefficients decay faster than any power of the eigenvalues, together with elliptic regularity.
Also $g_t\ge\min g_0>0$, since $P^r_t$ is a Markov semigroup.
Let $W_s(x)=\sum_ik_i(s)x_i^2$.
The density of $\mu^k_s$ with respect to $\pi_r$ is $\theta_s=e^{F_r-W_s}/\pi_r(e^{F_r-W_s})$, which is continuously differentiable in $s$, smooth in $x$, and positive.
Then $f_t=g_t/\theta_{\gamma t}$ is continuously differentiable in $t$, twice continuously differentiable in $x$, and positive, and
\[
\mathcal R(t)=\log\int g_t^p\,\theta_{\gamma t}^{1-p}\,d\pi_r .
\]
The integrand and its first time derivative are continuous on $[0,t_1]\times S_N$, so compactness permits differentiation under the integral, and $\mathcal R$ is continuously differentiable.
At $t=0$, we have $\nu_NP^r_0=\nu_N=\mu^k_0$, since $W_0=N/2$ on $S_N$; hence $f_0=1$ and $\mathcal R(0)=0$.

We now compute the derivative.
Fix $t$, and write $\mu=\mu^k_{\gamma t}$, $\theta=\theta_{\gamma t}$, $W=W_{\gamma t}$, $f=f_t$, $\psi=\psi_t$, and $\nabla=\nabla_{S_N}$.
The derivative of $\int g_t^p\theta_{\gamma t}^{1-p}d\pi_r$ is the sum of
\[
p\int f^{p-1}L_rg_t\,d\pi_r\qquad\text{and}\qquad(1-p)\int f^p\,\partial_t\log\theta_{\gamma t}\,d\mu .
\]
For the first term, we use \eqref{eq:model-dirichlet}, $g_t=f\theta$, and $\nabla\theta=\theta\nabla(F_r-W)$:
\[
p\int f^{p-1}L_rg_t\,d\pi_r=-p(p-1)\int f^{p-2}\ip{\nabla f}{\nabla f+f\nabla(F_r-W)}\,d\mu .
\]
For the second term, $\log\theta_s=F_r-W_s-\log\pi_r(e^{F_r-W_s})$ gives $\partial_s\log\theta_s=-\partial_sW_s+\int\partial_sW_s\,d\mu^k_s$, and $\partial_t\log\theta_{\gamma t}=\gamma(\partial_s\log\theta_s)|_{s=\gamma t}$.
Let $W'(x)=\sum_ik_i'(\gamma t)x_i^2$.
Dividing by $e^{\mathcal R(t)}=\int f^pd\mu$, and using $f^{p-2}|\nabla f|^2=f^p|\nabla\log f|^2$ and $\nabla\log\psi=p\nabla\log f$, we obtain the exact identity
\begin{multline}\label{eq:dens-derivative-identity}
\mathcal R'(t)=-\frac{p-1}pJ(t)-(p-1)\int\psi\,\ip{\nabla\log\psi}{\nabla(F_r-W)}\,d\mu\\
+(p-1)\gamma\Big(\int\psi\,W'\,d\mu-\int W'\,d\mu\Big) .
\end{multline}
Using Young's inequality in the form $|\ip{\nabla\log\psi}{\nabla(F_r-W)}|\le(2p)^{-1}|\nabla\log\psi|^2+(p/2)|\nabla(F_r-W)|^2$, we find that the second term on the right side of \eqref{eq:dens-derivative-identity} is at most
\[
\frac{p-1}{2p}J(t)+\frac{p(p-1)}2\int\psi\,\Gamma(F_r-W)\,d\mu .
\]
On $S_N$, we have $F_r-W=\sum_i(r_i-k_i(\gamma t)+a)x_i^2-aN$, and the constant $aN$ has zero gradient.
The tangential gradient of a function on $\R^N$ is the projection of its Euclidean gradient, so that $\Gamma(F_r-W)\le4\sum_i(r_i-k_i(\gamma t)+a)^2x_i^2$.
Similarly, $W'=\sum_i(k_i'(\gamma t)-b)x_i^2+bN$ on $S_N$, and the constant $bN$ cancels in the difference of the two integrals in \eqref{eq:dens-derivative-identity}.
We conclude that
\[
\int\psi\,W'\,d\mu-\int W'\,d\mu\le\int\psi\sum_i|k_i'(\gamma t)-b|\,x_i^2\,d\mu+\int\sum_i|k_i'(\gamma t)-b|\,x_i^2\,d\mu .
\]
Inserting the last three bounds into \eqref{eq:dens-derivative-identity}, we obtain \eqref{cl3-renyi-differential-prefix}.
\end{proof}

\section{Density bounds on the time interval \texorpdfstring{$[0,S]$}{[0,S]}}\label{sec:dens-main}

We now combine the previous lemmas.

\begin{theorem}[{Density bounds on the time interval $[0,S]$}]\label{thm:dens-main}
Let $S>0$ and $C_*\ge1$, and suppose that $r$ satisfies \textup{(H1)}--\textup{(H5)} on $[0,S]$ with constant $C_*$.
Fix $p>1$, and let $\gamma=\min\{1,(4pC_*)^{-1}\}$.
There exists $C=C(p,C_*)$ such that, for every $t\in[0,S]$,
\begin{gather}
\log\int_{S_N}\Big(\frac{d(\nu_NP^r_t)}{d\mu_{\gamma t}}\Big)^p\,d\mu_{\gamma t}\le CN(1+t)^{-3/2},\label{eq:dens-main-reference}\\
\log\int_{S_N}\Big(\frac{d(\nu_NP^r_t)}{d\pi_r}\Big)^p\,d\pi_r\le CN(1+t)^{-3/2}.\label{eq:dens-main-gibbs}
\end{gather}
Further, the function $t\mapsto\int(d(\nu_NP^r_t)/d\pi_r)^p\,d\pi_r$ is nonincreasing on $[0,\infty)$, and for every $t\ge0$,
\begin{equation}\label{eq:dens-main-entropy}
\KL(\nu_NP^r_t\Vert\pi_r)\le\frac1{p-1}\log\int_{S_N}\Big(\frac{d(\nu_NP^r_t)}{d\pi_r}\Big)^p\,d\pi_r .
\end{equation}
\end{theorem}

\begin{proof}
We first prove \eqref{eq:dens-main-reference}.
We use \cref{lem:dens-derivative} for the comparison laws and verify the three hypotheses of \cref{cg-renyi-differential-inequality}: the differential inequality \eqref{eq:dens-cert-derivative} with a reference term of order $N(1+\gamma t)^{-5/2}$, the exponential moment bound \eqref{eq:dens-cert-mgf}, and the logarithmic Sobolev inequality \eqref{eq:dens-cert-lsi}.
Then we change the reference measure from $\mu_{\gamma t}$ to $\pi_r$, and finally we treat later times.
The parameters are chosen in the following order: $p$ and $C_*$ are given, then $\gamma=\min\{1,(4pC_*)^{-1}\}$, then the constants of \cref{lem:dens-coefficients,lem:dens-tilt,lem:dens-mean-level}, which depend only on $C_*$ and on a constant $\Lambda=\Lambda(p,C_*)$ specified below.
In this proof, $C$ denotes a constant depending only on $p$ and $C_*$, and none of the constants depends on $N$, $S$ or $t$.
The proof is deterministic.

\paragraph{Step 1: the derivative.}
For $s\in[0,S]$, let $k_i(s)=(2v_i(s))^{-1}$ be the half-precisions of the comparison law $\mu_s$.
The map $s\mapsto k(s)$ is smooth, with values in $(0,\infty)^N$, and $k_i(0)=1/2$.
The measure $\mu^k_s$ of \cref{lem:dens-derivative} is then $\mu_s$.
Note that $\gamma t\le S$ for $t\le S$, since $\gamma\le1$.
We apply \cref{lem:dens-derivative} with $t_1=S$, $a=\ell(\gamma t)/4$, and $b=\ell'(\gamma t)/4$.
Then $r_i-k_i(\gamma t)+a=\zeta_i(\gamma t)$ and $k_i'(\gamma t)-b=-\zeta_i'(\gamma t)$, by \eqref{eq:dens-zeta}.
With $f_t$, $\mathcal R(t)$, $\psi_t$, and $J(t)$ as in \cref{lem:dens-derivative}, the inequality \eqref{cl3-renyi-differential-prefix} reads
\[
\mathcal R'(t)\le-\frac{p-1}{2p}J(t)+(p-1)\int U_t\,\psi_t\,d\mu_{\gamma t}+(p-1)\gamma\sum_i|\zeta_i'(\gamma t)|\int x_i^2\,d\mu_{\gamma t},
\]
where $U_t(x)=\sum_i\big(2p\zeta_i(\gamma t)^2+\gamma|\zeta_i'(\gamma t)|\big)x_i^2$.

\paragraph{Step 2: the reference term.}
Let $s=\gamma t$.
Using \eqref{cg-reference-comparability} and \textup{(H4)}, we find three distinct indices $i$ with $v_i(s)\ge\delta\max_jv_j(s)$, where $\delta\in(0,1]$ depends only on $C_*$.
Since $\sum_iv_i(s)=N$, we have $\int x_i^2\,d\mu_s\le Cv_i(s)$ for every $i$ by \cref{lem:dens-mean-level}.
By \eqref{eq:dens-coefficient-sums} and $\gamma\le1$, we have
\begin{equation}\label{cl3-renyi-reference-forcing}
\gamma\sum_i|\zeta_i'(s)|\int x_i^2\,d\mu_s\le C\sum_iv_i(s)|\zeta_i'(s)|\le C_3N(1+\gamma t)^{-5/2},
\end{equation}
for a constant $C_3=C_3(C_*)$.
Thus \eqref{eq:dens-cert-derivative} holds with this $C_3$.

\paragraph{Step 3: exponential moments of the forcing.}
Next, \eqref{cg-reference-e}, \eqref{cg-reference-derivative}, and $\gamma\le1$ imply that the coefficients of the quadratic function $pC_*(1+s)U_t$ are at most
\[
pC_*(1+s)\Big(\frac{2pC_\zeta^2}{(1+s)^2(1+r_is)^2}+\frac{C_\zeta}{(1+s)^2(1+r_is)}\Big)\le\frac{\Lambda}{(1+s)(1+r_is)},
\]
where $C_\zeta=C_\zeta(C_*)$ is the constant of \cref{lem:dens-coefficients} and $\Lambda=pC_*C_\zeta(2pC_\zeta+1)$.
By \cref{lem:dens-tilt}, there exists $C_2=C_2(p,C_*)$ such that
\[
\log\int\exp\big(pC_*(1+\gamma t)U_t\big)\,d\mu_{\gamma t}\le C_2N(1+\gamma t)^{-3/2} .
\]
This is \eqref{eq:dens-cert-mgf} with $C_1=C_*$.

\paragraph{Step 4: the logarithmic Sobolev inequality.}
The function $\psi_t$ is positive and of class $C^2$, and $\Gamma(\sqrt{\psi_t})=\psi_t\Gamma(\log\psi_t)/4$.
Applying the $C^1$ extension of \textup{(H5)} at time $\gamma t$ with $f=\sqrt{\psi_t}$, we have $\Ent_{\mu_{\gamma t}}(\psi_t)\le C_*(1+\gamma t)J(t)/4$, which is \eqref{eq:dens-cert-lsi} with $C_1=C_*$.
All the integrals involved are finite, because their integrands are continuous on the compact manifold $S_N$.

\paragraph{Step 5: conclusion for the comparison law.}
We conclude from Steps~1--4 that \cref{cg-renyi-differential-inequality} applies with $\mu_t$ there equal to $\mu_{\gamma t}$, $C_1=C_*$, and the constants $C_2,C_3$ above.
Recall that $\mathcal R(0)=0$ by \cref{lem:dens-derivative}.
We conclude that $\mathcal R(t)\le CN(1+\gamma t)^{-3/2}$.
Since $\gamma\le1$, we have $1+\gamma t\ge\gamma(1+t)$, and \eqref{eq:dens-main-reference} follows with a constant $C\gamma^{-3/2}$.

\paragraph{Step 6: change of reference measure.}
Let $\gamma_2=\min\{1,(8pC_*)^{-1}\}$, which is the value of $\gamma$ for the exponent $2p$, and let $s=\gamma_2t$.
We have $d\mu_s/d\pi_r=e^Q/\pi_r(e^Q)$ with $Q(x)=\sum_i\zeta_i(s)x_i^2$, by \eqref{eq:dens-ratio}.
Also $d\pi_r/d\mu_s=e^{-Q}/\mu_s(e^{-Q})$, which gives $\pi_r(e^Q)=1/\mu_s(e^{-Q})$, and hence
\begin{equation}\label{cl3-renyi-transfer-normalizer}
\theta:=\frac{d\mu_s}{d\pi_r}=\Big(\int e^{-Q}\,d\mu_s\Big)e^{Q} .
\end{equation}
Let $f=d(\nu_NP^r_t)/d\mu_s$, so that $d(\nu_NP^r_t)/d\pi_r=f\theta$.
By the Cauchy--Schwarz inequality under $\mu_s$,
\[
\int(f\theta)^p\,d\pi_r=\int f^p\theta^{p-1}\,d\mu_s
\le\Big(\int f^{2p}\,d\mu_s\Big)^{1/2}\Big(\int\theta^{2(p-1)}\,d\mu_s\Big)^{1/2} .
\]
Using \eqref{eq:dens-main-reference} with the exponent $2p$, we see that the logarithm of the first integral on the right side is at most $CN(1+t)^{-3/2}$.
For the second integral, we have
\[
\int\theta^{2(p-1)}\,d\mu_s=\Big(\int e^{-Q}\,d\mu_s\Big)^{2(p-1)}\int e^{2(p-1)Q}\,d\mu_s .
\]
By \eqref{cg-reference-e}, the coefficients of $-Q$ and $2(p-1)Q$ satisfy \eqref{eq:dens-tilt-envelope} with $\Lambda=\max\{1,2(p-1)\}C_\zeta$.
Then \cref{lem:dens-tilt} implies that the logarithm of the second integral is at most $CN(1+\gamma_2t)^{-3/2}\le C\gamma_2^{-3/2}N(1+t)^{-3/2}$.
This proves \eqref{eq:dens-main-gibbs}.

\paragraph{Step 7: later times and relative entropy.}
Let $g_t=d(\nu_NP^r_t)/d\pi_r$.
As in the proof of \cref{lem:dens-derivative}, the reversibility of $\pi_r$ gives $g_{t+u}=P^r_ug_t$ for $t,u\ge0$.
Since $P^r_u$ is a Markov operator, we have $(P^r_ug_t)^p\le P^r_u(g_t^p)$ by Jensen's inequality, and the invariance of $\pi_r$ gives
\[
\int g_{t+u}^p\,d\pi_r\le\int P^r_u(g_t^p)\,d\pi_r=\int g_t^p\,d\pi_r .
\]
Thus $t\mapsto\int g_t^p\,d\pi_r$ is nonincreasing.
Finally, \eqref{eq:dens-main-entropy} is \eqref{eq:dens-kl-renyi}.
\end{proof}

\begin{remark}[The comparison law at the earlier time $\gamma t$]\label{rem:dens-gamma}
The comparison law is run at the slower speed $\gamma$ for the following reason.
In \eqref{cl3-renyi-closed-scalar}, the dissipation rate $(pC_*(1+\gamma t))^{-1}$ comes from the logarithmic Sobolev constant of $\mu_{\gamma t}$, while the forcing decays like $(1+\gamma t)^{-5/2}$.
In the variable $\tau=\gamma t$, the divergence therefore relaxes at rate $a/(1+\tau)$ with $a=(pC_*\gamma)^{-1}$, and integrating the forcing produces the decay $(1+\tau)^{-3/2}$ only when $a>3/2$.
Taking $\gamma$ small makes $a$ large, at the cost of comparing the time-$t$ law with the comparison law at the earlier time $\gamma t$.
\end{remark}

In \cref{sec:cold-meso}, \cref{thm:dens-main} is applied below the critical temperature, on a time interval of length of order $\theta_N^{-2}$. There the counting bound \textup{(H3)} follows from \cref{lem:dens-count} with $k_0=1$, the extra term being absorbed by the second part of \textup{(H1)}.

\section{The critical window}\label{sec:dens-critical}\label{cl3-density-section}

We now specialize \cref{thm:dens-main} to the critical window.
Recall from \cref{def:spec-critical-conditions} that a nondecreasing sequence $r_1\le\dots\le r_N$ satisfies the critical spectral conditions with constants $(c_0,C_0,\delta)$ if \eqref{cg-weyl-hypotheses} holds: $\sum_i(2r_i)^{-1}=N$, $c_0(i/N)^{2/3}\le r_i\le C_0(i/N)^{2/3}$ for all $i$, and $r_2-r_1\ge\delta N^{-2/3}$.
Some of the results below use only the first two of these conditions, without the ordering and the lower bound on $r_2-r_1$; we then say that $r$ satisfies the first two conditions in \eqref{cg-weyl-hypotheses} with constants $(c_0,C_0)$.
The ordering and the lower bound on $r_2-r_1$ enter only through \cref{cg-critical-lsi}.
For the model with $c_N=1+\sigma N^{-1/3}$, by \cref{cg-canonical-weyl}, the half-precisions satisfy the critical spectral conditions at every fixed confidence (in the sense of \cref{sec:model-quantifiers}), simultaneously for all $\sigma$ in a fixed compact interval, with constants depending only on the confidence and on the interval.
All results below are deterministic.
In their statements, a constant or a threshold $N_0$ for the dimension depends only on $(c_0,C_0,\delta)$ and on the parameters written as its subscripts or arguments; it does not depend on $N$, on the time, or on $\sigma$.
The results therefore apply on the events of \cref{cg-canonical-weyl}, uniformly in $\sigma$ in a compact interval.
\Cref{tab:dens-parameters} lists the parameters in the order in which they are fixed.

\begin{table}[ht]
\centering
\caption{Parameters in the critical window, in the order in which they are fixed.}\label{tab:dens-parameters}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{4.9cm}>{\raggedright\arraybackslash}p{5.6cm}@{}}
\toprule
Parameter & Role & Depends on\\
\midrule
$c_0,C_0,\delta$ & constants in \eqref{cg-weyl-hypotheses} & for the GOE: the confidence and the range of $\sigma$ (\cref{cg-canonical-weyl})\\
$K$ & time range $t\le KN^{2/3}$ & fixed\\
$p$ & order of the moment & fixed\\
$C_{*,K}$ & constant in \textup{(H1)}--\textup{(H5)} & $c_0,C_0,\delta,K$\\
$\gamma_{p,K}$ & speed of the comparison law & $p,C_{*,K}$\\
$C_{p,K}$ & constant in the conclusions & $p,K,c_0,C_0,\delta$\\
$N_0(K)$ & threshold for the dimension & $c_0,C_0,\delta,K$; the bounds hold uniformly in $N\ge N_0(K)$\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[The hypotheses in the critical window]\label{lem:dens-critical-hyp}
Let $K>0$ and $S=KN^{2/3}$.
\begin{enumerate}
\item If $r$ satisfies the first two conditions in \eqref{cg-weyl-hypotheses} with constants $(c_0,C_0)$, then $r$ satisfies \textup{(H1)}--\textup{(H4)} on $[0,S]$ with a constant $C_*$ depending only on $c_0$, $C_0$, and $K$.
\item If $r$ satisfies the critical spectral conditions with constants $(c_0,C_0,\delta)$, then there exists $N_0(K)$ such that for $N\ge N_0(K)$, $r$ satisfies \textup{(H1)}--\textup{(H5)} on $[0,S]$ with a constant $C_{*,K}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For \textup{(H1)}, we have $r_i\le C_0$, and $N(1+S)^{-3/2}\ge N((1+K)N^{2/3})^{-3/2}=(1+K)^{-3/2}$.
The heat bounds \textup{(H2)} are \cref{cd-heat-profiles}, whose constants depend only on $c_0$, $C_0$, and $K$.
The counting bound \textup{(H3)} is \cref{lem:dens-count} with $k_0=0$ and $j=2$.
For \textup{(H4)}, the indices $i=1,2,3$ satisfy $r_iS\le C_0(3/N)^{2/3}KN^{2/3}=3^{2/3}C_0K$.
This proves the first part.
For the second part, \textup{(H5)} is the bound $C_{\mathrm{LS}}(\mu_t)\le C_K(1+t)$ for $0\le t\le KN^{2/3}$ in the second part of \cref{cg-critical-lsi}, which holds for $N\ge N_0(K)$; both $N_0(K)$ and $C_K$ depend only on $c_0$, $C_0$, $\delta$, and $K$.
\end{proof}

The next corollary restates \cref{lem:dens-coefficients,lem:dens-tilt} in the critical window.

\begin{corollary}[The comparison law in the critical window]\label{cg-reference-cancellations}\label{cl3-shifted-coarea-mgf}
Suppose that $r$ satisfies the first two conditions in \eqref{cg-weyl-hypotheses} with constants $(c_0,C_0)$, and fix $K>0$ and $\Lambda\ge0$.
Then \eqref{cg-reference-comparability}, \eqref{cg-reference-e}, \eqref{cg-reference-derivative}, and \eqref{eq:dens-coefficient-sums} hold for $0\le t\le KN^{2/3}$, with a constant depending only on $c_0$, $C_0$, and $K$.
Further, for $0\le s\le KN^{2/3}$ and all real $\omega_1,\dots,\omega_N$ with $|\omega_i|\le\Lambda(1+s)^{-1}(1+r_is)^{-1}$,
\begin{equation}\label{cl3-shifted-coarea-mgf-bound}
\log\int_{S_N}\exp\Big(\sum_i\omega_ix_i^2\Big)\,\mu_s(dx)\le C_{\Lambda,K}N(1+s)^{-3/2},
\end{equation}
where $C_{\Lambda,K}$ depends only on $\Lambda$, $K$, $c_0$, and $C_0$.
\end{corollary}

\begin{proof}
By the first part of \cref{lem:dens-critical-hyp}, $r$ satisfies \textup{(H1)}--\textup{(H4)} on $[0,KN^{2/3}]$, with a constant depending only on $c_0$, $C_0$, and $K$.
The corollary therefore follows from \cref{lem:dens-coefficients,lem:dens-tilt}.
\end{proof}

\begin{proposition}[R\'enyi bounds relative to the comparison law]\label{cl3-actual-source-renyi}
Suppose that $r$ satisfies the critical spectral conditions with constants $(c_0,C_0,\delta)$, and fix $p>1$ and $0<K<\infty$.
There exist $N_0(K)$, $\gamma_{p,K}\in(0,1]$, and $C_{p,K}$ such that, with $\gamma=\gamma_{p,K}$, for $N\ge N_0(K)$ and $0\le t\le KN^{2/3}$,
\begin{equation}\label{cl3-reference-renyi-bound}
\log\int_{S_N}\Big(\frac{d(\nu_NP^r_t)}{d\mu_{\gamma t}}\Big)^p\,d\mu_{\gamma t}\le C_{p,K}N(1+t)^{-3/2} .
\end{equation}
\end{proposition}

\begin{proof}
By the second part of \cref{lem:dens-critical-hyp}, for $N\ge N_0(K)$, $r$ satisfies \textup{(H1)}--\textup{(H5)} on $[0,KN^{2/3}]$ with the constant $C_{*,K}$.
The bound \eqref{cl3-reference-renyi-bound} is then \eqref{eq:dens-main-reference}, with $\gamma_{p,K}=\min\{1,(4pC_{*,K})^{-1}\}$.
\end{proof}

\begin{theorem}[Density moments in the critical window]\label{cl3-actual-source-density}
Suppose that $r$ satisfies the critical spectral conditions with constants $(c_0,C_0,\delta)$, and fix $p>1$ and $0<K<\infty$.
There exist $N_0(K)$ and $C_{p,K}$ such that for $N\ge N_0(K)$,
\begin{equation}\label{cl3-stationary-renyi-profile}
\log\int_{S_N}\Big(\frac{d(\nu_NP^r_t)}{d\pi_r}\Big)^p\,d\pi_r\le C_{p,K}N(1+t)^{-3/2},\qquad0\le t\le KN^{2/3} .
\end{equation}
In particular, for every fixed $s_0>0$, there exists $C_{p,s_0}$ such that for $N\ge N_0(s_0)$,
\[
\sup_{t\ge s_0N^{2/3}}\Big\|\frac{d(\nu_NP^r_t)}{d\pi_r}\Big\|_{L^p(\pi_r)}\le C_{p,s_0}.
\]
\end{theorem}

\begin{proof}
The bound \eqref{cl3-stationary-renyi-profile} follows from the second part of \cref{lem:dens-critical-hyp} and \eqref{eq:dens-main-gibbs}.
For the second claim, we apply \eqref{cl3-stationary-renyi-profile} with $K=s_0$ at $t=s_0N^{2/3}$.
Since $N(1+s_0N^{2/3})^{-3/2}\le s_0^{-3/2}$, the logarithm of the $p$-th moment at this time is at most $C_{p,K}s_0^{-3/2}$ with $K=s_0$, and we may take $C_{p,s_0}=\exp(C_{p,K}s_0^{-3/2}/p)$.
The $p$-th moment is nonincreasing in $t$ by \cref{thm:dens-main}, and this gives the bound for all $t\ge s_0N^{2/3}$.
\end{proof}

The applications in \cref{sec:crit-profile} use \cref{cl3-actual-source-density} with $p=2$ and $p=4$; by the triangle inequality, it also bounds $\|d(\nu_NP^r_t)/d\pi_r-1\|_{L^p(\pi_r)}$ by $C_{p,s_0}+1$ for $t\ge s_0N^{2/3}$.

\begin{proposition}[Exponential relaxation in the critical window]\label{cg-source-l2-decay}
Fix $0<c_0\le C_0$ and $\delta>0$.
For every $a>0$, there exist $C_a,\kappa>0$ and $N_0$ such that, for every $N\ge N_0$ and every $r$ satisfying the critical spectral conditions with constants $(c_0,C_0,\delta)$,
\begin{equation}\label{cg-l2-upper}
\big\|\nu_NP^r_{sN^{2/3}}-\pi_r\big\|_{\TV}
\le C_a e^{-\kappa(s-a)},\qquad s\ge a.
\end{equation}
The constants and the threshold depend only on $c_0,C_0,\delta$, and $a$.
\end{proposition}

\begin{proof}
Write $b=N^{2/3}$ and $g_t=d(\nu_NP^r_t)/d\pi_r$.
By \cref{cl3-actual-source-density} with $p=4$, there exist $M_a>0$ and a dimension threshold such that $\|g_{ab/2}\|_{L^4(\pi_r)}\le M_a$.
Since $\pi_r$ is a probability measure, this also bounds $\|g_{ab/2}\|_{L^2(\pi_r)}$.
By \cref{cg-critical-lsi}, after increasing the threshold, $\pi_r$ has Poincar\'e constant at most $K_{\mathrm P}b$, where $K_{\mathrm P}>0$ depends only on $c_0,C_0,\delta$.

The density satisfies $g_{t+u}=P^r_ug_t$ and $\int g_t\,d\pi_r=1$.
At positive times it has the regularity used in the proof of \cref{lem:dens-derivative}.
Thus \eqref{eq:model-dirichlet} and the Poincar\'e inequality give
\[
\frac{d}{dt}\|g_t-1\|_{L^2(\pi_r)}^2
=-2\int\Gamma(g_t)\,d\pi_r
\le-\frac{2}{K_{\mathrm P}b}\|g_t-1\|_{L^2(\pi_r)}^2.
\]
Integrating from $ab/2$ to $sb$, where $s\ge a$, yields
\[
\|g_{sb}-1\|_{L^2(\pi_r)}
\le e^{-(s-a/2)/K_{\mathrm P}}\|g_{ab/2}-1\|_{L^2(\pi_r)}
\le (M_a+1)e^{-(s-a/2)/K_{\mathrm P}}.
\]
Finally, \cref{lem:model-tv} and the Cauchy--Schwarz inequality imply
\[
\big\|\nu_NP^r_{sb}-\pi_r\big\|_{\TV}
=\frac12\|g_{sb}-1\|_{L^1(\pi_r)}
\le\frac{M_a+1}{2}e^{-(s-a)/K_{\mathrm P}}.
\]
This proves \eqref{cg-l2-upper} with $C_a=(M_a+1)/2$ and $\kappa=K_{\mathrm P}^{-1}$.
\end{proof}

%% file: main.bbl
\begin{thebibliography}{156}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Aldous(1983)]{Aldous1983}
David Aldous.
\newblock Random walks on finite groups and rapidly mixing {Markov} chains.
\newblock In \emph{Séminaire de Probabilités XVII}, volume 986 of
  \emph{Lecture Notes in Mathematics}, pages 243--297. Springer, Berlin, 1983.
\newblock \doi{10.1007/BFb0068322}.

\bibitem[Aldous and Diaconis(1986)]{AldousDiaconis1986}
David Aldous and Persi Diaconis.
\newblock Shuffling cards and stopping times.
\newblock \emph{The American Mathematical Monthly}, 93\penalty0 (5):\penalty0
  333--348, 1986.
\newblock \doi{10.2307/2323590}.

\bibitem[Anari et~al.(2020)Anari, Liu, and
  Oveis~Gharan]{AnariLiuOveisGharan2020}
Nima Anari, Kuikui Liu, and Shayan Oveis~Gharan.
\newblock Spectral independence in high-dimensional expanders and applications
  to the hardcore model.
\newblock In \emph{2020 IEEE 61st Annual Symposium on Foundations of Computer
  Science}, pages 1319--1330. IEEE, 2020.
\newblock \doi{10.1109/FOCS46700.2020.00125}.

\bibitem[Anderson et~al.(2010)Anderson, Guionnet, and
  Zeitouni]{AndersonGuionnetZeitouni2010}
Greg~W. Anderson, Alice Guionnet, and Ofer Zeitouni.
\newblock \emph{An Introduction to Random Matrices}, volume 118 of
  \emph{Cambridge Studies in Advanced Mathematics}.
\newblock Cambridge University Press, 2010.
\newblock \doi{10.1017/CBO9780511801334}.
\newblock URL
  \url{https://assets.cambridge.org/97805211/94525/excerpt/9780521194525_excerpt.pdf}.

\bibitem[Aru and Korzhenkova(2024)]{AruKorzhenkova2024}
Juhan Aru and Aleksandra Korzhenkova.
\newblock The spherical model and the large-n limit of the spin o(n) model via
  the {Gaussian} free field, 2024.
\newblock URL \url{https://arxiv.org/abs/2405.04501v2}.
\newblock Version 2, revised 3 September 2025.

\bibitem[Baik and Lee(2016)]{BaikLee2016}
Jinho Baik and Ji~Oon Lee.
\newblock Fluctuations of the free energy of the spherical
  {Sherrington}-{Kirkpatrick} model.
\newblock \emph{Journal of Statistical Physics}, 165\penalty0 (2):\penalty0
  185--224, 2016.
\newblock \doi{10.1007/s10955-016-1610-0}.
\newblock Locators refer to arXiv:1505.07349v5.

\bibitem[Baik and Lee(2017)]{BaikLee2017}
Jinho Baik and Ji~Oon Lee.
\newblock Fluctuations of the free energy of the spherical
  {Sherrington}-{Kirkpatrick} model with ferromagnetic interaction.
\newblock \emph{Annales Henri Poincare}, 18\penalty0 (6):\penalty0 1867--1917,
  2017.
\newblock \doi{10.1007/s00023-017-0562-5}.

\bibitem[Baik and Lee(2020)]{BaikLee2020}
Jinho Baik and Ji~Oon Lee.
\newblock Free energy of bipartite spherical {Sherrington}-{Kirkpatrick} model.
\newblock \emph{Annales de l'Institut Henri Poincare, Probabilites et
  Statistiques}, 56\penalty0 (4):\penalty0 2897--2934, 2020.
\newblock \doi{10.1214/20-AIHP1062}.

\bibitem[Baik et~al.(2018)Baik, Lee, and Wu]{BaikLeeWu2018}
Jinho Baik, Ji~Oon Lee, and Hao Wu.
\newblock Ferromagnetic to paramagnetic transition in spherical spin glass.
\newblock \emph{Journal of Statistical Physics}, 173\penalty0 (5):\penalty0
  1484--1522, 2018.
\newblock \doi{10.1007/s10955-018-2150-6}.

\bibitem[Baik et~al.(2021)Baik, Collins-Woodfin, Le~Doussal, and
  Wu]{BaikCollinsWoodfinLeDoussalWu2021}
Jinho Baik, Elizabeth Collins-Woodfin, Pierre Le~Doussal, and Hao Wu.
\newblock Spherical spin glass model with external field.
\newblock \emph{Journal of Statistical Physics}, 183\penalty0 (2):\penalty0 31,
  2021.
\newblock \doi{10.1007/s10955-021-02757-7}.

\bibitem[Bakry and {\'E}mery(1985)]{BakryEmery1985}
D.~Bakry and Michel {\'E}mery.
\newblock Diffusions hypercontractives.
\newblock In \emph{S{\'e}minaire de Probabilit{\'e}s XIX, 1983/84}, volume 1123
  of \emph{Lecture Notes in Mathematics}, pages 177--206. Springer, 1985.
\newblock \doi{10.1007/BFb0075847}.

\bibitem[Bakry et~al.(2014)Bakry, Gentil, and Ledoux]{BakryGentilLedoux2014}
Dominique Bakry, Ivan Gentil, and Michel Ledoux.
\newblock \emph{Analysis and Geometry of {Markov} Diffusion Operators}, volume
  348 of \emph{Grundlehren der mathematischen Wissenschaften}.
\newblock Springer, Cham, 2014.
\newblock \doi{10.1007/978-3-319-00227-9}.

\bibitem[Barbier et~al.(2021)Barbier, de~Freitas~Pimenta, Cugliandolo, and
  Stariolo]{BarbierDeFreitasPimentaCugliandoloStariolo2021}
Damien Barbier, Pedro~H. de~Freitas~Pimenta, Leticia~F. Cugliandolo, and
  Daniel~A. Stariolo.
\newblock Finite size effects and loss of self-averageness in the relaxational
  dynamics of the spherical {Sherrington-Kirkpatrick} model.
\newblock \emph{Journal of Statistical Mechanics: Theory and Experiment},
  2021\penalty0 (7):\penalty0 073301, 2021.
\newblock \doi{10.1088/1742-5468/ac0900}.
\newblock Statement locators refer to v2.

\bibitem[Barrera and Jara(2016)]{BarreraJara2016}
Gerardo Barrera and Milton Jara.
\newblock Abrupt convergence for stochastic small perturbations of one
  dimensional dynamical systems.
\newblock \emph{Journal of Statistical Physics}, 163\penalty0 (1):\penalty0
  113--138, 2016.
\newblock \doi{10.1007/s10955-016-1468-1}.

\bibitem[Barrera and Jara(2020)]{BarreraJara2020}
Gerardo Barrera and Milton Jara.
\newblock Thermalisation for small random perturbations of dynamical systems.
\newblock \emph{The Annals of Applied Probability}, 30\penalty0 (3):\penalty0
  1164--1208, 2020.
\newblock \doi{10.1214/19-AAP1526}.

\bibitem[Barrera et~al.(2021{\natexlab{a}})Barrera, Högele, and
  Pardo]{BarreraHogelePardo2021a}
Gerardo Barrera, Michael~A. Högele, and Juan~Carlos Pardo.
\newblock Cutoff thermalization for {Ornstein--Uhlenbeck} systems with small
  {Lévy} noise in the {Wasserstein} distance.
\newblock \emph{Journal of Statistical Physics}, 184:\penalty0 27,
  2021{\natexlab{a}}.
\newblock \doi{10.1007/s10955-021-02815-0}.
\newblock Article 27, 54 pages.

\bibitem[Barrera et~al.(2021{\natexlab{b}})Barrera, Högele, and
  Pardo]{BarreraHogelePardo2021b}
Gerardo Barrera, Michael~A. Högele, and Juan~Carlos Pardo.
\newblock The cutoff phenomenon in total variation for nonlinear {Langevin}
  systems with small layered stable noise.
\newblock \emph{Electronic Journal of Probability}, 26\penalty0 (119):\penalty0
  1--76, 2021{\natexlab{b}}.
\newblock \doi{10.1214/21-EJP685}.

\bibitem[Barthe and Roberto(2003)]{BartheRoberto2003}
F.~Barthe and C.~Roberto.
\newblock {Sobolev} inequalities for probability measures on the real line.
\newblock \emph{Studia Mathematica}, 159\penalty0 (3):\penalty0 481--497, 2003.
\newblock \doi{10.4064/sm159-3-9}.

\bibitem[Bartlett(1951)]{Bartlett1951}
M.~S. Bartlett.
\newblock An inverse matrix adjustment arising in discriminant analysis.
\newblock \emph{The Annals of Mathematical Statistics}, 22\penalty0
  (1):\penalty0 107--111, 1951.
\newblock \doi{10.1214/aoms/1177729698}.

\bibitem[Bauerschmidt and Bodineau(2019)]{BauerschmidtBodineau2019}
Roland Bauerschmidt and Thierry Bodineau.
\newblock A very simple proof of the {LSI} for high temperature spin systems.
\newblock \emph{Journal of Functional Analysis}, 276\penalty0 (8):\penalty0
  2582--2588, 2019.
\newblock \doi{10.1016/j.jfa.2019.01.007}.

\bibitem[Bayer and Diaconis(1992)]{BayerDiaconis1992}
Dave Bayer and Persi Diaconis.
\newblock Trailing the dovetail shuffle to its lair.
\newblock \emph{The Annals of Applied Probability}, 2\penalty0 (2):\penalty0
  294--313, 1992.
\newblock \doi{10.1214/aoap/1177005705}.

\bibitem[Belius and Kistler(2019)]{BeliusKistler2019}
David Belius and Nicola Kistler.
\newblock The {TAP}--{Plefka} variational principle for the spherical {SK}
  model.
\newblock \emph{Communications in Mathematical Physics}, 367:\penalty0
  991--1017, 2019.
\newblock \doi{10.1007/s00220-019-03304-y}.

\bibitem[Ben~Arous et~al.(2006)Ben~Arous, Dembo, and
  Guionnet]{BenArousDemboGuionnet2006}
G{\'e}rard Ben~Arous, Amir Dembo, and Alice Guionnet.
\newblock {Cugliandolo--Kurchan} equations for dynamics of spin-glasses.
\newblock \emph{Probability Theory and Related Fields}, 136\penalty0
  (4):\penalty0 619--660, 2006.
\newblock \doi{10.1007/s00440-005-0491-y}.
\newblock Statement locators refer to v1.

\bibitem[Ben~Arous and Jagannath(2018)]{BenArousJagannath2018}
Gérard Ben~Arous and Aukosh Jagannath.
\newblock Spectral gap estimates in mean field spin glasses.
\newblock \emph{Communications in Mathematical Physics}, 361\penalty0
  (1):\penalty0 1--52, 2018.
\newblock \doi{10.1007/s00220-018-3152-6}.

\bibitem[Ben~Arous and Jagannath(2024)]{BenArousJagannath2024}
Gérard Ben~Arous and Aukosh Jagannath.
\newblock Shattering versus metastability in spin glasses.
\newblock \emph{Communications on Pure and Applied Mathematics}, 77\penalty0
  (1):\penalty0 139--176, 2024.
\newblock \doi{10.1002/cpa.22133}.
\newblock Locators refer to arXiv:2104.08299v1.

\bibitem[Ben~Arous et~al.(2001)Ben~Arous, Dembo, and
  Guionnet]{BenArousDemboGuionnet2001}
Gérard Ben~Arous, Amir Dembo, and Alice Guionnet.
\newblock Aging of spherical spin glasses.
\newblock \emph{Probability Theory and Related Fields}, 120\penalty0
  (1):\penalty0 1--67, 2001.
\newblock \doi{10.1007/PL00008774}.

\bibitem[Ben~Arous et~al.(2020)Ben~Arous, Gheissari, and
  Jagannath]{BenArousGheissariJagannath2020a}
Gérard Ben~Arous, Reza Gheissari, and Aukosh Jagannath.
\newblock Bounding flows for spherical spin glass dynamics.
\newblock \emph{Communications in Mathematical Physics}, 373:\penalty0
  1011--1048, 2020.
\newblock \doi{10.1007/s00220-019-03649-4}.

\bibitem[Berlin and Kac(1952)]{BerlinKac1952}
T.~H. Berlin and M.~Kac.
\newblock The spherical model of a ferromagnet.
\newblock \emph{Physical Review}, 86\penalty0 (6):\penalty0 821--835, 1952.
\newblock \doi{10.1103/PhysRev.86.821}.

\bibitem[Bernstein(1912)]{Bernstein1912}
S.~Bernstein.
\newblock D{\'e}monstration du th{\'e}or{\`e}me de weierstrass fond{\'e}e sur
  le calcul des probabilit{\'e}s.
\newblock \emph{Communications de la Soci{\'e}t{\'e} math{\'e}matique de
  Kharkow, 2e s{\'e}rie}, 13\penalty0 (1):\penalty0 1--2, 1912.
\newblock URL \url{https://www.mathnet.ru/eng/khmo107}.

\bibitem[Billingsley(1999)]{Billingsley1999}
Patrick Billingsley.
\newblock \emph{Convergence of Probability Measures}.
\newblock Wiley Series in Probability and Statistics. John Wiley and Sons, New
  York, 2 edition, 1999.
\newblock \doi{10.1002/9780470316962}.

\bibitem[Bingham(1974)]{Bingham1974}
Christopher Bingham.
\newblock An antipodally symmetric distribution on the sphere.
\newblock \emph{The Annals of Statistics}, 2\penalty0 (6):\penalty0 1201--1225,
  1974.
\newblock \doi{10.1214/aos/1176342874}.

\bibitem[Bismut(1984)]{Bismut1984}
Jean-Michel Bismut.
\newblock \emph{Large Deviations and the Malliavin Calculus}, volume~45 of
  \emph{Progress in Mathematics}.
\newblock Birkh{\"a}user, Boston, 1984.

\bibitem[Blachman(1965)]{Blachman1965}
N.~M. Blachman.
\newblock The convolution inequality for entropy powers.
\newblock \emph{IEEE Transactions on Information Theory}, 11\penalty0
  (2):\penalty0 267--271, 1965.
\newblock \doi{10.1109/TIT.1965.1053768}.

\bibitem[Bogachev(2007)]{Bogachev2007}
Vladimir~I. Bogachev.
\newblock \emph{Measure Theory}, volume 1--2.
\newblock Springer, Berlin, Heidelberg, 2007.
\newblock \doi{10.1007/978-3-540-34514-5}.

\bibitem[Boursier et~al.(2023)Boursier, Chafaï, and
  Labbé]{BoursierChafaiLabbe2023}
Jeanne Boursier, Djalil Chafaï, and Cyril Labbé.
\newblock Universal cutoff for {Dyson Ornstein Uhlenbeck} process.
\newblock \emph{Probability Theory and Related Fields}, 185\penalty0
  (1--2):\penalty0 449--512, 2023.
\newblock \doi{10.1007/s00440-022-01158-5}.
\newblock Locators refer to arXiv:2107.14452v3.

\bibitem[Brascamp and Lieb(1976)]{BrascampLieb1976}
Herm~Jan Brascamp and Elliott~H. Lieb.
\newblock On extensions of the {Brunn--Minkowski} and {Pr\'ekopa--Leindler}
  theorems, including inequalities for log concave functions, and with an
  application to the diffusion equation.
\newblock \emph{Journal of Functional Analysis}, 22\penalty0 (4):\penalty0
  366--389, 1976.
\newblock \doi{10.1016/0022-1236(76)90004-5}.

\bibitem[Brezis(2011)]{Brezis2011}
Haim Brezis.
\newblock \emph{Functional Analysis, {Sobolev} Spaces and Partial Differential
  Equations}.
\newblock Universitext. Springer, New York, 2011.
\newblock \doi{10.1007/978-0-387-70914-7}.

\bibitem[Caltagirone et~al.(2013)Caltagirone, Parisi, and
  Rizzo]{CaltagironeParisiRizzo2013}
Francesco Caltagirone, Giorgio Parisi, and Tommaso Rizzo.
\newblock Critical off-equilibrium dynamics in glassy systems.
\newblock \emph{Physical Review E}, 87\penalty0 (3):\penalty0 032134, 2013.
\newblock \doi{10.1103/PhysRevE.87.032134}.

\bibitem[Cao et~al.(2019)Cao, Lu, and Lu]{CaoLuLu2019}
Yu~Cao, Jianfeng Lu, and Yulong Lu.
\newblock Exponential decay of {R}{\'e}nyi divergence under {F}okker--{P}lanck
  equations.
\newblock \emph{Journal of Statistical Physics}, 176\penalty0 (5):\penalty0
  1172--1184, 2019.
\newblock \doi{10.1007/s10955-019-02339-8}.
\newblock Statement locators refer to v2.

\bibitem[Chafaï and Fathi(2025)]{ChafaiFathi2025}
Djalil Chafaï and Max Fathi.
\newblock On cutoff via rigidity for high dimensional curved diffusions.
\newblock \emph{Comptes Rendus. Mathématique}, 363:\penalty0 1103--1121, 2025.
\newblock \doi{10.5802/crmath.776}.
\newblock Locators refer to the postpublication arXiv version 2412.15969v4.

\bibitem[Chen and Saloff-Coste(2008)]{ChenSaloffCoste2008}
Guan-Yu Chen and Laurent Saloff-Coste.
\newblock The cutoff phenomenon for ergodic {Markov} processes.
\newblock \emph{Electronic Journal of Probability}, 13\penalty0 (3):\penalty0
  26--78, 2008.
\newblock \doi{10.1214/EJP.v13-474}.

\bibitem[Chen et~al.(2011)Chen, Goldstein, and Shao]{ChenGoldsteinShao2011}
Louis H.~Y. Chen, Larry Goldstein, and Qi-Man Shao.
\newblock \emph{Normal Approximation by {S}tein's Method}.
\newblock Probability and Its Applications. Springer, Berlin, Heidelberg, 2011.
\newblock \doi{10.1007/978-3-642-15007-4}.

\bibitem[Chen(2013)]{Chen2013}
Wei-Kuo Chen.
\newblock The aizenman-sims-starr scheme and {Parisi} formula for mixed p-spin
  spherical models.
\newblock \emph{Electronic Journal of Probability}, 18\penalty0 (94):\penalty0
  1--14, 2013.
\newblock \doi{10.1214/EJP.v18-2580}.

\bibitem[Ciuchi and de~Pasquale(1988)]{CiuchiDePasquale1988}
S.~Ciuchi and F.~de~Pasquale.
\newblock Nonlinear relaxation and ergodicity breakdown in random anisotropy
  spin glasses.
\newblock \emph{Nuclear Physics B}, 300:\penalty0 31--60, 1988.
\newblock \doi{10.1016/0550-3213(88)90585-8}.

\bibitem[Collins-Woodfin(2021)]{CollinsWoodfin2021}
Elizabeth Collins-Woodfin.
\newblock Overlaps of a spherical spin glass model with microscopic external
  field.
\newblock \emph{Electronic Journal of Probability}, 26\penalty0 (146):\penalty0
  1--22, 2021.
\newblock \doi{10.1214/21-EJP722}.

\bibitem[Cover and Thomas(2006)]{CoverThomas2006}
Thomas~M. Cover and Joy~A. Thomas.
\newblock \emph{Elements of Information Theory}.
\newblock John Wiley and Sons, 2 edition, 2006.
\newblock \doi{10.1002/047174882X}.

\bibitem[Crisanti and Sommers(1992)]{CrisantiSommers1992}
A.~Crisanti and H.-J. Sommers.
\newblock The spherical p-spin interaction spin glass model: the statics.
\newblock \emph{Zeitschrift fuer Physik B Condensed Matter}, 87\penalty0
  (3):\penalty0 341--354, 1992.
\newblock \doi{10.1007/BF01309287}.

\bibitem[Crisanti et~al.(2019)Crisanti, Sarracino, and
  Zannetti]{CrisantiSarracinoZannetti2019}
A.~Crisanti, A.~Sarracino, and M.~Zannetti.
\newblock Condensation versus ordering: From the spherical models to
  {Bose-Einstein} condensation in the canonical and grand canonical ensemble.
\newblock \emph{Physical Review Research}, 1\penalty0 (2):\penalty0 023022,
  2019.
\newblock \doi{10.1103/PhysRevResearch.1.023022}.

\bibitem[Cuff et~al.(2012)Cuff, Ding, Louidor, Lubetzky, Peres, and
  Sly]{CuffDingLouidorLubetzkyPeresSly2012}
Paul Cuff, Jian Ding, Oren Louidor, Eyal Lubetzky, Yuval Peres, and Allan Sly.
\newblock {Glauber} dynamics for the mean-field {Potts} model.
\newblock \emph{Journal of Statistical Physics}, 149\penalty0 (3):\penalty0
  432--477, 2012.
\newblock \doi{10.1007/s10955-012-0599-2}.

\bibitem[Cugliandolo and Kurchan(1993)]{CugliandoloKurchan1993}
L.~F. Cugliandolo and J.~Kurchan.
\newblock Analytical solution of the off-equilibrium dynamics of a long-range
  spin-glass model.
\newblock \emph{Physical Review Letters}, 71\penalty0 (1):\penalty0 173--176,
  1993.
\newblock \doi{10.1103/PhysRevLett.71.173}.

\bibitem[Cugliandolo and Dean(1995)]{CugliandoloDean1995}
Leticia~F. Cugliandolo and David~S. Dean.
\newblock Full dynamical solution for a spherical spin-glass model.
\newblock \emph{Journal of Physics A: Mathematical and General}, 28\penalty0
  (15):\penalty0 4213--4234, 1995.
\newblock \doi{10.1088/0305-4470/28/15/003}.
\newblock Locators and preprint page numbers refer to arXiv:cond-mat/9502075v1.

\bibitem[Cugliandolo et~al.(1997)Cugliandolo, Kurchan, and
  Peliti]{CugliandoloKurchanPeliti1997}
Leticia~F. Cugliandolo, Jorge Kurchan, and Luca Peliti.
\newblock Energy flow, partial equilibration, and effective temperatures in
  systems with slow dynamics.
\newblock \emph{Physical Review E}, 55\penalty0 (4):\penalty0 3898--3914, 1997.
\newblock \doi{10.1103/PhysRevE.55.3898}.

\bibitem[Cugliandolo et~al.(2007)Cugliandolo, Dean, and
  Yoshino]{CugliandoloDeanYoshino2007}
Leticia~F. Cugliandolo, David~S. Dean, and Hajime Yoshino.
\newblock Nonlinear susceptibilities of spherical models.
\newblock \emph{Journal of Physics A: Mathematical and Theoretical},
  40\penalty0 (16):\penalty0 4285--4303, 2007.
\newblock \doi{10.1088/1751-8113/40/16/003}.

\bibitem[Cugliandolo et~al.(2018)Cugliandolo, Lozano, Nessi, Picco, and
  Tartaglia]{CugliandoloLozanoNessiPiccoTartaglia2018}
Leticia~F. Cugliandolo, Gustavo~S. Lozano, Nicol{\'a}s Nessi, Marco Picco, and
  Alessandro Tartaglia.
\newblock Quenched dynamics of classical isolated systems: the spherical spin
  model with two-body random interactions or the {Neumann} integrable model.
\newblock \emph{Journal of Statistical Mechanics: Theory and Experiment},
  2018\penalty0 (6):\penalty0 063206, 2018.
\newblock \doi{10.1088/1742-5468/aac2fe}.

\bibitem[Dembo et~al.(2007)Dembo, Guionnet, and Mazza]{DemboGuionnetMazza2007}
Amir Dembo, Alice Guionnet, and Christian Mazza.
\newblock Limiting dynamics for spherical models of spin glasses at high
  temperature.
\newblock \emph{Journal of Statistical Physics}, 128\penalty0 (4):\penalty0
  847--881, 2007.
\newblock \doi{10.1007/s10955-006-9239-z}.
\newblock Locators refer to arXiv:math/0609546v1.

\bibitem[Diaconis(1996)]{Diaconis1996}
Persi Diaconis.
\newblock The cutoff phenomenon in finite {Markov} chains.
\newblock \emph{Proceedings of the National Academy of Sciences of the USA},
  93\penalty0 (4):\penalty0 1659--1664, 1996.
\newblock \doi{10.1073/pnas.93.4.1659}.

\bibitem[Diaconis and Freedman(1987)]{DiaconisFreedman1987}
Persi Diaconis and David Freedman.
\newblock A dozen de finetti-style results in search of a theory.
\newblock \emph{Annales de l'Institut Henri Poincar{\'e}, Probabilit{\'e}s et
  Statistiques}, 23\penalty0 (S2):\penalty0 397--423, 1987.
\newblock URL \url{https://www.numdam.org/item/AIHPB_1987__23_S2_397_0/}.

\bibitem[Diaconis and Shahshahani(1981)]{DiaconisShahshahani1981}
Persi Diaconis and Mehrdad Shahshahani.
\newblock Generating a random permutation with random transpositions.
\newblock \emph{Zeitschrift für Wahrscheinlichkeitstheorie und verwandte
  Gebiete}, 57\penalty0 (2):\penalty0 159--179, 1981.
\newblock \doi{10.1007/BF00535487}.

\bibitem[Diaconis et~al.(1990)Diaconis, Graham, and
  Morrison]{DiaconisGrahamMorrison1990}
Persi Diaconis, R.~L. Graham, and J.~A. Morrison.
\newblock Asymptotic analysis of a random walk on a hypercube with many
  dimensions.
\newblock \emph{Random Structures \& Algorithms}, 1\penalty0 (1):\penalty0
  51--72, 1990.
\newblock \doi{10.1002/rsa.3240010105}.

\bibitem[Ding et~al.(2009{\natexlab{a}})Ding, Lubetzky, and
  Peres]{DingLubetzkyPeres2009a}
Jian Ding, Eyal Lubetzky, and Yuval Peres.
\newblock The mixing time evolution of {Glauber} dynamics for the mean-field
  {Ising} model.
\newblock \emph{Communications in Mathematical Physics}, 289\penalty0
  (2):\penalty0 725--764, 2009{\natexlab{a}}.
\newblock \doi{10.1007/s00220-009-0781-9}.

\bibitem[Ding et~al.(2009{\natexlab{b}})Ding, Lubetzky, and
  Peres]{DingLubetzkyPeres2009b}
Jian Ding, Eyal Lubetzky, and Yuval Peres.
\newblock Censored {Glauber} dynamics for the mean field {Ising} model.
\newblock \emph{Journal of Statistical Physics}, 137\penalty0 (3):\penalty0
  407--458, 2009{\natexlab{b}}.
\newblock \doi{10.1007/s10955-009-9859-1}.

\bibitem[Du and Huang(2026)]{DuHuang2026}
Hang Du and Brice Huang.
\newblock Overlap distribution of the critical {Sherrington}-{Kirkpatrick}
  model, 2026.
\newblock URL \url{https://arxiv.org/abs/2608.08752v1}.
\newblock Version 1; preprint.

\bibitem[Dumitriu and Edelman(2002)]{DumitriuEdelman2002}
Ioana Dumitriu and Alan Edelman.
\newblock Matrix models for beta ensembles.
\newblock \emph{Journal of Mathematical Physics}, 43\penalty0 (11):\penalty0
  5830--5847, 2002.
\newblock \doi{10.1063/1.1507823}.

\bibitem[Edelman and Sutton(2007)]{EdelmanSutton2007}
Alan Edelman and Brian~D. Sutton.
\newblock From random matrices to stochastic operators.
\newblock \emph{Journal of Statistical Physics}, 127\penalty0 (6):\penalty0
  1121--1165, 2007.
\newblock \doi{10.1007/s10955-006-9226-4}.

\bibitem[El~Alaoui et~al.(2022)El~Alaoui, Montanari, and
  Sellke]{ElAlaouiMontanariSellke2022}
Ahmed El~Alaoui, Andrea Montanari, and Mark Sellke.
\newblock Sampling from the {Sherrington--Kirkpatrick} {Gibbs} measure via
  algorithmic stochastic localization.
\newblock In \emph{2022 IEEE 63rd Annual Symposium on Foundations of Computer
  Science}, pages 323--334. IEEE, 2022.
\newblock \doi{10.1109/FOCS54457.2022.00038}.

\bibitem[Eldan et~al.(2022)Eldan, Koehler, and
  Zeitouni]{EldanKoehlerZeitouni2022}
Ronen Eldan, Frederic Koehler, and Ofer Zeitouni.
\newblock A spectral condition for spectral gap: fast mixing in
  high-temperature {Ising} models.
\newblock \emph{Probability Theory and Related Fields}, 182\penalty0
  (3--4):\penalty0 1035--1051, 2022.
\newblock \doi{10.1007/s00440-021-01085-x}.

\bibitem[Elworthy and Li(1994)]{ElworthyLi1994}
K.~D. Elworthy and Xue-Mei Li.
\newblock Formulae for the derivatives of heat semigroups.
\newblock \emph{Journal of Functional Analysis}, 125\penalty0 (1):\penalty0
  252--286, 1994.
\newblock \doi{10.1006/jfan.1994.1124}.
\newblock Author-posted version of the 1994 article; locators refer to
  arXiv:1911.10971v1.

\bibitem[Engel and Nagel(2000)]{EngelNagel2000}
Klaus-Jochen Engel and Rainer Nagel.
\newblock \emph{One-Parameter Semigroups for Linear Evolution Equations},
  volume 194 of \emph{Graduate Texts in Mathematics}.
\newblock Springer, New York, 2000.
\newblock \doi{10.1007/b97696}.

\bibitem[Erd{\H o}s et~al.(2012)Erd{\H o}s, Yau, and Yin]{ErdosYauYin2012}
L{\'a}szl{\'o} Erd{\H o}s, Horng-Tzer Yau, and Jun Yin.
\newblock Rigidity of eigenvalues of generalized {Wigner} matrices.
\newblock \emph{Advances in Mathematics}, 229\penalty0 (3):\penalty0
  1435--1515, 2012.
\newblock \doi{10.1016/j.aim.2011.12.010}.
\newblock Locators refer to arXiv version 7.

\bibitem[Farina and Rinaldi(2000)]{FarinaRinaldi2000}
Lorenzo Farina and Sergio Rinaldi.
\newblock \emph{Positive Linear Systems: Theory and Applications}.
\newblock John Wiley and Sons, 2000.
\newblock \doi{10.1002/9781118033029}.

\bibitem[Feller(1971)]{Feller1971}
William Feller.
\newblock \emph{An Introduction to Probability Theory and Its Applications},
  volume~2.
\newblock John Wiley and Sons, New York, 2 edition, 1971.

\bibitem[Forrester and Rains(2001)]{ForresterRains2001}
Peter~J. Forrester and Eric~M. Rains.
\newblock Interrelationships between orthogonal, unitary and symplectic matrix
  ensembles.
\newblock In Pavel Bleher and Alexander Its, editors, \emph{Random Matrix
  Models and Their Applications}, volume~40 of \emph{Mathematical Sciences
  Research Institute Publications}, pages 171--208. Cambridge University Press,
  2001.

\bibitem[Fyodorov et~al.(2015)Fyodorov, Perret, and
  Schehr]{FyodorovPerretSchehr2015}
Yan~V. Fyodorov, Anthony Perret, and Gr{\'e}gory Schehr.
\newblock Large time zero temperature dynamics of the spherical {$p=2$}-spin
  glass model of finite size.
\newblock \emph{Journal of Statistical Mechanics: Theory and Experiment},
  2015\penalty0 (11):\penalty0 P11017, 2015.
\newblock \doi{10.1088/1742-5468/2015/11/P11017}.

\bibitem[Ge et~al.(2021)Ge, Lee, Lu, and Risteski]{GeLeeLuRisteski2021}
Rong Ge, Holden Lee, Jianfeng Lu, and Andrej Risteski.
\newblock Efficient sampling from the {Bingham} distribution.
\newblock In Vitaly Feldman, Katrina Ligett, and Sivan Sabato, editors,
  \emph{Proceedings of the 32nd International Conference on Algorithmic
  Learning Theory}, volume 132 of \emph{Proceedings of Machine Learning
  Research}, pages 673--685. PMLR, 2021.
\newblock URL \url{https://proceedings.mlr.press/v132/ge21a.html}.

\bibitem[Genovese and Tantari(2015)]{GenoveseTantari2015}
Giuseppe Genovese and Daniele Tantari.
\newblock Legendre duality of spherical and {Gaussian} spin glasses.
\newblock \emph{Mathematical Physics, Analysis and Geometry}, 18:\penalty0 10,
  2015.
\newblock \doi{10.1007/s11040-015-9181-x}.

\bibitem[Gentil(2010)]{Gentil2010}
Ivan Gentil.
\newblock Logarithmic {Sobolev} inequality for diffusion semigroups, 2010.
\newblock Lecture notes; locators refer to v1.

\bibitem[Gheissari and Jagannath(2019)]{GheissariJagannath2019}
Reza Gheissari and Aukosh Jagannath.
\newblock On the spectral gap of spherical spin glass dynamics.
\newblock \emph{Annales de l'Institut Henri Poincaré, Probabilités et
  Statistiques}, 55\penalty0 (2):\penalty0 756--776, 2019.
\newblock \doi{10.1214/18-AIHP897}.

\bibitem[Gheissari et~al.(2026)Gheissari, Grant, and Yu]{GheissariGrantYu2026}
Reza Gheissari, Curtis Grant, and Tianmin Yu.
\newblock Mixing times of {Langevin} dynamics for spiked matrix models, 2026.
\newblock URL \url{https://arxiv.org/abs/2604.20008v2}.
\newblock Version 2, 20 May 2026.

\bibitem[Gross(1975)]{Gross1975}
Leonard Gross.
\newblock Logarithmic {Sobolev} inequalities.
\newblock \emph{American Journal of Mathematics}, 97\penalty0 (4):\penalty0
  1061--1083, 1975.
\newblock \doi{10.2307/2373688}.

\bibitem[Gustavsson(2005)]{Gustavsson2005}
Jonas Gustavsson.
\newblock {Gaussian} fluctuations of eigenvalues in the {GUE}.
\newblock \emph{Annales de l'Institut Henri Poincare, Probabilites et
  Statistiques}, 41\penalty0 (2):\penalty0 151--178, 2005.
\newblock \doi{10.1016/j.anihpb.2004.04.002}.

\bibitem[Hausdorff(1921{\natexlab{a}})]{Hausdorff1921a}
Felix Hausdorff.
\newblock Summationsmethoden und momentfolgen. i.
\newblock \emph{Mathematische Zeitschrift}, 9\penalty0 (1--2):\penalty0
  74--109, 1921{\natexlab{a}}.
\newblock \doi{10.1007/BF01378337}.

\bibitem[Hausdorff(1921{\natexlab{b}})]{Hausdorff1921b}
Felix Hausdorff.
\newblock Summationsmethoden und momentfolgen. ii.
\newblock \emph{Mathematische Zeitschrift}, 9\penalty0 (3--4):\penalty0
  280--299, 1921{\natexlab{b}}.
\newblock \doi{10.1007/BF01279032}.

\bibitem[Hermon(2015)]{Hermon2015}
Jonathan Hermon.
\newblock A technical report on hitting times, mixing and cutoff, 2015.
\newblock URL \url{https://arxiv.org/abs/1501.01869v6}.
\newblock Version 6, 18 January 2018.

\bibitem[Holley and Stroock(1987)]{HolleyStroock1987}
Richard Holley and Daniel Stroock.
\newblock Logarithmic {Sobolev} inequalities and stochastic {Ising} models.
\newblock \emph{Journal of Statistical Physics}, 46\penalty0 (5-6):\penalty0
  1159--1194, 1987.
\newblock \doi{10.1007/BF01011161}.

\bibitem[H{\"o}rmander(1967)]{Hormander1967}
Lars H{\"o}rmander.
\newblock Hypoelliptic second order differential equations.
\newblock \emph{Acta Mathematica}, 119:\penalty0 147--171, 1967.
\newblock \doi{10.1007/BF02392081}.

\bibitem[Hsu et~al.(2012)Hsu, Kakade, and Zhang]{HsuKakadeZhang2012}
Daniel Hsu, Sham~M. Kakade, and Tong Zhang.
\newblock A tail inequality for quadratic forms of subgaussian random vectors.
\newblock \emph{Electronic Communications in Probability}, 17\penalty0
  (52):\penalty0 1--6, 2012.
\newblock \doi{10.1214/ECP.v17-2079}.
\newblock URL \url{https://arxiv.org/abs/1110.2842v1}.
\newblock Statement locators refer to arXiv version 1.

\bibitem[Hsu(2002)]{Hsu2002}
Elton~P. Hsu.
\newblock \emph{Stochastic Analysis on Manifolds}, volume~38 of \emph{Graduate
  Studies in Mathematics}.
\newblock American Mathematical Society, Providence, RI, 2002.
\newblock \doi{10.1090/gsm/038}.

\bibitem[Huang et~al.(2024)Huang, Montanari, and Pham]{HuangMontanariPham2024}
Brice Huang, Andrea Montanari, and Huy~Tuan Pham.
\newblock Sampling from spherical spin glasses in total variation via
  algorithmic stochastic localization, 2024.
\newblock URL \url{https://arxiv.org/abs/2404.15651v1}.
\newblock Version 1, 24 April 2024.

\bibitem[Huang et~al.(2025)Huang, Mohanty, Rajaraman, and
  Wu]{HuangMohantyRajaramanWu2025}
Brice Huang, Sidhanth Mohanty, Amit Rajaraman, and David~X. Wu.
\newblock Weak {Poincaré} inequalities, simulated annealing, and sampling from
  spherical spin glasses.
\newblock In \emph{Proceedings of the 57th Annual ACM Symposium on Theory of
  Computing}, pages 915--923. ACM, 2025.
\newblock \doi{10.1145/3717823.3718236}.
\newblock Locators refer to arXiv:2411.09075v2.

\bibitem[Jain and Mizgerd(2026)]{JainMizgerd2026}
Vishesh Jain and Clayton Mizgerd.
\newblock Total variation cutoff for {Kac}'s walk on the sphere, 2026.
\newblock URL \url{https://arxiv.org/abs/2607.13401v1}.
\newblock Version 1, 15 July 2026.

\bibitem[Johnstone et~al.(2024)Johnstone, Klochkov, Onatski, and
  Pavlyshyn]{JohnstoneKlochkovOnatskiPavlyshyn2024}
Iain~M. Johnstone, Yegor Klochkov, Alexei Onatski, and Damian Pavlyshyn.
\newblock Spin glass to paramagnetic transition and triple point in spherical
  {SK} model.
\newblock \emph{Journal of Statistical Physics}, 191:\penalty0 99, 2024.
\newblock \doi{10.1007/s10955-024-03296-7}.
\newblock Locators refer to arXiv:2104.07629v4.

\bibitem[Kac and Thompson(1977)]{KacThompson1977}
Mark Kac and Colin~J. Thompson.
\newblock Correlation functions in the spherical and mean spherical models.
\newblock \emph{Journal of Mathematical Physics}, 18\penalty0 (8):\penalty0
  1650--1653, 1977.
\newblock \doi{10.1063/1.523452}.

\bibitem[Kantorovich(1948)]{Kantorovich1948}
L.~V. Kantorovich.
\newblock Functional analysis and applied mathematics.
\newblock \emph{Uspekhi Matematicheskikh Nauk}, 3\penalty0 (6(28)):\penalty0
  89--185, 1948.
\newblock URL
  \url{https://www.mathnet.ru/php/archive.phtml?jrnid=rm&option_lang=eng&paperid=8775&wshow=paper}.

\bibitem[Kato(1995)]{Kato1995}
Tosio Kato.
\newblock \emph{Perturbation Theory for Linear Operators}.
\newblock Classics in Mathematics. Springer, Berlin, Heidelberg, 2 edition,
  1995.
\newblock \doi{10.1007/978-3-642-66282-9}.
\newblock Reprint of the 1980 edition.

\bibitem[Khas'minskii(1959)]{Khasminskii1959}
R.~Z. Khas'minskii.
\newblock On positive solutions of the equation {$\mathfrak{A}u+Vu=0$}.
\newblock \emph{Teoriya Veroyatnostei i ee Primeneniya}, 4\penalty0
  (3):\penalty0 332--341, 1959.
\newblock \doi{10.1137/1104030}.
\newblock English translation: Theory of Probability and its Applications 4
  (1959), no. 3, pp.~309--318.

\bibitem[Kolesnikov and Milman(2017)]{KolesnikovMilman2017}
Alexander~V. Kolesnikov and Emanuel Milman.
\newblock {Brascamp--Lieb}-type inequalities on weighted {Riemannian} manifolds
  with boundary.
\newblock \emph{The Journal of Geometric Analysis}, 27\penalty0 (2):\penalty0
  1680--1702, 2017.
\newblock \doi{10.1007/s12220-016-9736-5}.
\newblock Locators refer to arXiv:1310.2526v7.

\bibitem[Kosterlitz et~al.(1976)Kosterlitz, Thouless, and
  Jones]{KosterlitzThoulessJones1976}
J.~M. Kosterlitz, D.~J. Thouless, and Raymund~C. Jones.
\newblock Spherical model of a spin-glass.
\newblock \emph{Physical Review Letters}, 36\penalty0 (20):\penalty0
  1217--1220, 1976.
\newblock \doi{10.1103/PhysRevLett.36.1217}.

\bibitem[Kume and Wood(2005)]{KumeWood2005}
A.~Kume and Andrew T.~A. Wood.
\newblock Saddlepoint approximations for the {Bingham} and {Fisher}--{Bingham}
  normalising constants.
\newblock \emph{Biometrika}, 92\penalty0 (2):\penalty0 465--476, 2005.
\newblock \doi{10.1093/biomet/92.2.465}.

\bibitem[Lachaud(2005)]{Lachaud2005}
Béatrice Lachaud.
\newblock Cut-off and hitting times of a sample of {Ornstein--Uhlenbeck}
  processes and its average.
\newblock \emph{Journal of Applied Probability}, 42\penalty0 (4):\penalty0
  1069--1080, 2005.
\newblock \doi{10.1239/jap/1134587817}.

\bibitem[Lacoin(2016)]{Lacoin2016}
Hubert Lacoin.
\newblock The cutoff profile for the simple exclusion process on the circle.
\newblock \emph{The Annals of Probability}, 44\penalty0 (5):\penalty0
  3399--3430, 2016.
\newblock \doi{10.1214/15-AOP1053}.

\bibitem[Landon(2022)]{Landon2022}
Benjamin Landon.
\newblock Free energy fluctuations of the two-spin spherical {SK} model at
  critical temperature.
\newblock \emph{Journal of Mathematical Physics}, 63\penalty0 (3):\penalty0
  033301, 2022.
\newblock \doi{10.1063/5.0054298}.
\newblock Locators refer to arXiv version 1.

\bibitem[Landon and Sosoe(2022)]{LandonSosoe2022}
Benjamin Landon and Philippe Sosoe.
\newblock Fluctuations of the overlap at low temperature in the 2-spin
  spherical {SK} model.
\newblock \emph{Annales de l'Institut Henri Poincare, Probabilites et
  Statistiques}, 58\penalty0 (3):\penalty0 1426--1459, 2022.
\newblock \doi{10.1214/21-AIHP1205}.
\newblock Locators refer to arXiv version 1.

\bibitem[Landon and Sosoe(2025)]{LandonSosoe2025}
Benjamin Landon and Philippe Sosoe.
\newblock Fluctuations of the 2-spin {SSK} model with magnetic field.
\newblock \emph{The Annals of Applied Probability}, 35\penalty0 (5):\penalty0
  3543--3619, 2025.
\newblock \doi{10.1214/25-AAP2203}.

\bibitem[Le~Cam(1960)]{LeCam1960}
Lucien Le~Cam.
\newblock Locally asymptotically normal families of distributions.
\newblock \emph{University of California Publications in Statistics},
  3\penalty0 (2):\penalty0 37--98, 1960.

\bibitem[Levin and Peres(2017)]{LevinPeres2017}
David~A. Levin and Yuval Peres.
\newblock \emph{{Markov} Chains and Mixing Times}.
\newblock American Mathematical Society, Providence, RI, 2 edition, 2017.
\newblock ISBN 9781470429621.
\newblock \doi{10.1090/mbk/107}.
\newblock URL \url{https://pages.uoregon.edu/dlevin/MARKOV/mcmt2e.pdf}.
\newblock With contributions by Elizabeth L. Wilmer.

\bibitem[Levin et~al.(2010)Levin, Luczak, and Peres]{LevinLuczakPeres2010}
David~A. Levin, Malwina~J. Luczak, and Yuval Peres.
\newblock {Glauber} dynamics for the mean-field {Ising} model: cut-off,
  critical power law, and metastability.
\newblock \emph{Probability Theory and Related Fields}, 146\penalty0
  (1--2):\penalty0 223--265, 2010.
\newblock \doi{10.1007/s00440-008-0189-z}.

\bibitem[Lewis and Wannier(1952)]{LewisWannier1952}
H.~W. Lewis and G.~H. Wannier.
\newblock Spherical model of a ferromagnet.
\newblock \emph{Physical Review}, 88\penalty0 (3):\penalty0 682--683, 1952.
\newblock \doi{10.1103/PhysRev.88.682.2}.

\bibitem[Lubetzky and Sly(2016)]{LubetzkySly2016}
Eyal Lubetzky and Allan Sly.
\newblock Information percolation and cutoff for the stochastic {Ising} model.
\newblock \emph{Journal of the American Mathematical Society}, 29\penalty0
  (3):\penalty0 729--774, 2016.
\newblock \doi{10.1090/jams/841}.

\bibitem[Lukkarinen(2020)]{Lukkarinen2020}
Jani Lukkarinen.
\newblock Multi-state condensation in {Berlin}--{Kac} spherical models.
\newblock \emph{Communications in Mathematical Physics}, 373\penalty0
  (1):\penalty0 389--433, 2020.
\newblock \doi{10.1007/s00220-019-03659-2}.

\bibitem[Marsaglia(1965)]{Marsaglia1965}
George Marsaglia.
\newblock Ratios of normal variables and ratios of sums of uniform variables.
\newblock \emph{Journal of the American Statistical Association}, 60\penalty0
  (309):\penalty0 193--204, 1965.
\newblock \doi{10.1080/01621459.1965.10480783}.

\bibitem[Metzler(1945)]{Metzler1945}
Lloyd~A. Metzler.
\newblock Stability of multiple markets: The hicks conditions.
\newblock \emph{Econometrica}, 13\penalty0 (4):\penalty0 277--292, 1945.
\newblock \doi{10.2307/1906922}.

\bibitem[Moslehian(2013)]{Moslehian2013}
Mohammad~Sal Moslehian.
\newblock Operator {Kantorovich} type inequality.
\newblock \emph{RIMS K{\^o}ky{\^u}roku}, 1839:\penalty0 119--131, 2013.
\newblock URL
  \url{https://www.kurims.kyoto-u.ac.jp/~kyodo/kokyuroku/contents/pdf/1839-16.pdf}.

\bibitem[Méliot(2014)]{Meliot2014}
Pierre-Loïc Méliot.
\newblock The cut-off phenomenon for {Brownian} motions on compact symmetric
  spaces.
\newblock \emph{Potential Analysis}, 40\penalty0 (4):\penalty0 427--509, 2014.
\newblock \doi{10.1007/s11118-013-9356-7}.

\bibitem[Nestoridi and Olesker-Taylor(2022)]{NestoridiOleskerTaylor2022}
Evita Nestoridi and Sam Olesker-Taylor.
\newblock Limit profiles for reversible {Markov} chains.
\newblock \emph{Probability Theory and Related Fields}, 182\penalty0
  (1--2):\penalty0 157--188, 2022.
\newblock \doi{10.1007/s00440-021-01061-5}.

\bibitem[Nguyen and Sosoe(2019)]{NguyenSosoe2019}
Vu~Lan Nguyen and Philippe Sosoe.
\newblock Central limit theorem near the critical temperature for the overlap
  in the 2-spin spherical {SK} model.
\newblock \emph{Journal of Mathematical Physics}, 60\penalty0 (10):\penalty0
  103302, 2019.
\newblock \doi{10.1063/1.5065525}.
\newblock Locators refer to arXiv:1809.03675v1.

\bibitem[Nourdin and Peccati(2012)]{NourdinPeccati2012}
Ivan Nourdin and Giovanni Peccati.
\newblock \emph{Normal Approximations with Malliavin Calculus: From {Stein}'s
  Method to Universality}, volume 192 of \emph{Cambridge Tracts in
  Mathematics}.
\newblock Cambridge University Press, 2012.
\newblock \doi{10.1017/CBO9781139084659}.

\bibitem[Olver et~al.(2010)Olver, Lozier, Boisvert, and
  Clark]{OlverLozierBoisvertClark2010}
Frank W.~J. Olver, Daniel~W. Lozier, Ronald~F. Boisvert, and Charles~W. Clark,
  editors.
\newblock \emph{NIST Handbook of Mathematical Functions}.
\newblock Cambridge University Press, 2010.
\newblock ISBN 978-0-521-19225-5.

\bibitem[Panchenko and Talagrand(2007)]{PanchenkoTalagrand2007}
Dmitry Panchenko and Michel Talagrand.
\newblock On the overlap in the multiple spherical {SK} models.
\newblock \emph{The Annals of Probability}, 35\penalty0 (6):\penalty0
  2321--2355, 2007.
\newblock \doi{10.1214/009117907000000015}.

\bibitem[Pedrotti and Salez(2026)]{PedrottiSalez2026}
Francesco Pedrotti and Justin Salez.
\newblock The local product condition implies cutoff, 2026.
\newblock URL \url{https://arxiv.org/abs/2607.05345v2}.
\newblock Version 2, 13 July 2026.

\bibitem[Pillai and Smith(2017)]{PillaiSmith2017}
Natesh~S. Pillai and Aaron Smith.
\newblock {Kac}'s walk on $n$-sphere mixes in $n\log n$ steps.
\newblock \emph{The Annals of Applied Probability}, 27\penalty0 (1):\penalty0
  631--650, 2017.
\newblock \doi{10.1214/16-AAP1214}.

\bibitem[Ram{\'i}rez et~al.(2011)Ram{\'i}rez, Rider, and
  Vir{\'a}g]{RamirezRiderVirag2011}
Jos{\'e}~A. Ram{\'i}rez, Brian Rider, and B{\'a}lint Vir{\'a}g.
\newblock Beta ensembles, stochastic {Airy} spectrum, and a diffusion.
\newblock \emph{Journal of the American Mathematical Society}, 24\penalty0
  (4):\penalty0 919--944, 2011.
\newblock \doi{10.1090/S0894-0347-2011-00703-0}.
\newblock Locators refer to arXiv version 4.

\bibitem[R{\'e}nyi(1961)]{Renyi1961}
Alfr{\'e}d R{\'e}nyi.
\newblock On measures of entropy and information.
\newblock In \emph{Proceedings of the Fourth Berkeley Symposium on Mathematical
  Statistics and Probability}, volume~1, pages 547--561, Berkeley, 1961.
  University of California Press.

\bibitem[Revuz and Yor(1999)]{RevuzYor1999}
Daniel Revuz and Marc Yor.
\newblock \emph{Continuous Martingales and {Brownian} Motion}, volume 293 of
  \emph{Grundlehren der mathematischen Wissenschaften}.
\newblock Springer, Berlin, 3 edition, 1999.
\newblock \doi{10.1007/978-3-662-06400-9}.

\bibitem[Rodgers and Moore(1989)]{RodgersMoore1989}
G.~J. Rodgers and M.~A. Moore.
\newblock Distribution of barrier heights in infinite-range spin glass models.
\newblock \emph{Journal of Physics A: Mathematical and General}, 22\penalty0
  (8):\penalty0 1085--1100, 1989.
\newblock \doi{10.1088/0305-4470/22/8/022}.

\bibitem[Rothaus(1985)]{Rothaus1985}
O.~S. Rothaus.
\newblock Analytic inequalities, isoperimetric inequalities and logarithmic
  {Sobolev} inequalities.
\newblock \emph{Journal of Functional Analysis}, 64\penalty0 (2):\penalty0
  296--313, 1985.
\newblock \doi{10.1016/0022-1236(85)90079-5}.

\bibitem[Salez(2024)]{Salez2024}
Justin Salez.
\newblock Cutoff for non-negatively curved {Markov} chains.
\newblock \emph{Journal of the European Mathematical Society}, 26\penalty0
  (11):\penalty0 4375--4392, 2024.
\newblock \doi{10.4171/JEMS/1348}.

\bibitem[Salez(2026)]{Salez2026}
Justin Salez.
\newblock Cutoff for non-negatively curved diffusions.
\newblock \emph{Inventiones mathematicae}, 246\penalty0 (1):\penalty0 1--11,
  2026.
\newblock \doi{10.1007/s00222-026-01431-7}.

\bibitem[Saloff-Coste(1994)]{SaloffCoste1994}
Laurent Saloff-Coste.
\newblock Precise estimates on the rate at which certain diffusions tend to
  equilibrium.
\newblock \emph{Mathematische Zeitschrift}, 217:\penalty0 641--677, 1994.
\newblock \doi{10.1007/BF02571965}.

\bibitem[Scheff{\'e}(1947)]{Scheffe1947}
Henry Scheff{\'e}.
\newblock A useful convergence theorem for probability distributions.
\newblock \emph{The Annals of Mathematical Statistics}, 18\penalty0
  (3):\penalty0 434--438, 1947.
\newblock \doi{10.1214/aoms/1177730390}.

\bibitem[Setti(1998)]{Setti1998}
Alberto~G. Setti.
\newblock Eigenvalue estimates for the weighted {Laplacian} on a {Riemannian}
  manifold.
\newblock \emph{Rendiconti del Seminario Matematico della Universit{\`a} di
  Padova}, 100:\penalty0 27--55, 1998.
\newblock URL \url{https://www.numdam.org/item/RSMUP_1998__100__27_0/}.

\bibitem[Sherman and Morrison(1950)]{ShermanMorrison1950}
Jack Sherman and Winifred~J. Morrison.
\newblock Adjustment of an inverse matrix corresponding to a change in one
  element of a given matrix.
\newblock \emph{The Annals of Mathematical Statistics}, 21\penalty0
  (1):\penalty0 124--127, 1950.
\newblock \doi{10.1214/aoms/1177729893}.

\bibitem[Sherrington and Kirkpatrick(1975)]{SherringtonKirkpatrick1975}
David Sherrington and Scott Kirkpatrick.
\newblock Solvable model of a spin-glass.
\newblock \emph{Physical Review Letters}, 35\penalty0 (26):\penalty0
  1792--1796, 1975.
\newblock \doi{10.1103/PhysRevLett.35.1792}.

\bibitem[Shukla and Singh(1981)]{ShuklaSingh1981}
Prabodh Shukla and Surjit Singh.
\newblock Spin glass dynamics in the spherical model.
\newblock \emph{Journal of Physics C: Solid State Physics}, 14\penalty0
  (4):\penalty0 L81--L84, 1981.
\newblock \doi{10.1088/0022-3719/14/4/004}.

\bibitem[Simon(2014)]{Simon2014}
Leon Simon.
\newblock Introduction to geometric measure theory, 2014.
\newblock URL \url{https://web.stanford.edu/class/math285/ts-gmt.pdf}.
\newblock Author lecture notes.

\bibitem[Sokal(2010)]{Sokal2010}
Alan~D. Sokal.
\newblock Real-variables characterization of generalized {Stieltjes} functions.
\newblock \emph{Expositiones Mathematicae}, 28\penalty0 (2):\penalty0 179--185,
  2010.
\newblock \doi{10.1016/j.exmath.2009.06.004}.
\newblock URL \url{https://arxiv.org/abs/0902.0065v2}.
\newblock Equation locators refer to arXiv version 2.

\bibitem[Soshnikov(1999)]{Soshnikov1999}
Alexander Soshnikov.
\newblock Universality at the edge of the spectrum in {Wigner} random matrices.
\newblock \emph{Communications in Mathematical Physics}, 207\penalty0
  (3):\penalty0 697--733, 1999.
\newblock \doi{10.1007/s002200050743}.

\bibitem[Soshnikov(2000)]{Soshnikov2000}
Alexander~B. Soshnikov.
\newblock {Gaussian} fluctuation for the number of particles in {Airy}, bessel,
  sine, and other determinantal random point fields.
\newblock \emph{Journal of Statistical Physics}, 100\penalty0 (3-4):\penalty0
  491--522, 2000.
\newblock \doi{10.1023/A:1018672622921}.

\bibitem[Stam(1959)]{Stam1959}
A.~J. Stam.
\newblock Some inequalities satisfied by the quantities of information of
  {Fisher} and shannon.
\newblock \emph{Information and Control}, 2\penalty0 (2):\penalty0 101--112,
  1959.
\newblock \doi{10.1016/S0019-9958(59)90348-1}.

\bibitem[Stam(1982)]{Stam1982}
A.~J. Stam.
\newblock Limit theorems for uniform distributions on spheres in
  high-dimensional {E}uclidean spaces.
\newblock \emph{Journal of Applied Probability}, 19\penalty0 (1):\penalty0
  221--228, 1982.
\newblock \doi{10.2307/3213932}.

\bibitem[Stanley(1968)]{Stanley1968}
H.~E. Stanley.
\newblock Spherical model as the limit of infinite spin dimensionality.
\newblock \emph{Physical Review}, 176\penalty0 (2):\penalty0 718--722, 1968.
\newblock \doi{10.1103/PhysRev.176.718}.

\bibitem[Stein(1972)]{Stein1972}
Charles Stein.
\newblock A bound for the error in the normal approximation to the distribution
  of a sum of dependent random variables.
\newblock In \emph{Proceedings of the Sixth Berkeley Symposium on Mathematical
  Statistics and Probability}, volume~2, pages 583--602, Berkeley, 1972.
  University of California Press.

\bibitem[Subag(2024)]{Subag2024}
Eliran Subag.
\newblock Free energy landscapes in spherical spin glasses.
\newblock \emph{Duke Mathematical Journal}, 173\penalty0 (7):\penalty0
  1291--1357, 2024.
\newblock \doi{10.1215/00127094-2023-0033}.

\bibitem[Talagrand(2006)]{Talagrand2006}
Michel Talagrand.
\newblock Free energy of the spherical mean field model.
\newblock \emph{Probability Theory and Related Fields}, 134:\penalty0 339--382,
  2006.
\newblock \doi{10.1007/s00440-005-0433-8}.

\bibitem[Teyssier(2020)]{Teyssier2020}
Lucas Teyssier.
\newblock Limit profile for random transpositions.
\newblock \emph{The Annals of Probability}, 48\penalty0 (5):\penalty0
  2323--2343, 2020.
\newblock \doi{10.1214/20-AOP1424}.

\bibitem[Tracy and Widom(1996)]{TracyWidom1996}
Craig~A. Tracy and Harold Widom.
\newblock On orthogonal and symplectic matrix ensembles.
\newblock \emph{Communications in Mathematical Physics}, 177\penalty0
  (3):\penalty0 727--754, 1996.
\newblock \doi{10.1007/BF02099545}.

\bibitem[van~der Vaart(1998)]{vanDerVaart1998}
A.~W. van~der Vaart.
\newblock \emph{Asymptotic Statistics}, volume~3 of \emph{Cambridge Series in
  Statistical and Probabilistic Mathematics}.
\newblock Cambridge University Press, 1998.
\newblock \doi{10.1017/CBO9780511802256}.

\bibitem[van Erven and Harremo{\"e}s(2014)]{vanErvenHarremoes2014}
Tim van Erven and Peter Harremo{\"e}s.
\newblock R{\'e}nyi divergence and kullback--leibler divergence.
\newblock \emph{IEEE Transactions on Information Theory}, 60\penalty0
  (7):\penalty0 3797--3820, 2014.
\newblock \doi{10.1109/TIT.2014.2320500}.
\newblock Statement locators refer to v2.

\bibitem[Vempala and Wibisono(2019)]{VempalaWibisono2019}
Santosh~S. Vempala and Andre Wibisono.
\newblock Rapid convergence of the unadjusted {L}angevin algorithm:
  isoperimetry suffices, 2019.
\newblock Version 4, 2 March 2022; statement locators refer to v4.

\bibitem[Voigt(1912)]{Voigt1912}
Woldemar Voigt.
\newblock {\"U}ber das gesetz der intensit{\"a}tsverteilung innerhalb der
  linien eines gasspektrums.
\newblock \emph{Sitzungsberichte der mathematisch-physikalischen Klasse der K.
  B. Akademie der Wissenschaften zu M{\"u}nchen}, pages 603--620, 1912.
\newblock URL \url{https://publikationen.badw.de/de/003395768}.

\bibitem[Wang and Tang(2024)]{WangTang2024}
Ding Wang and Lei-Han Tang.
\newblock Exact finite-size scaling of the maximum likelihood spectra in the
  quenched and annealed {Sherrington-Kirkpatrick} spin glass.
\newblock \emph{SciPost Physics}, 17\penalty0 (4):\penalty0 106, 2024.
\newblock \doi{10.21468/SciPostPhys.17.4.106}.
\newblock Locators refer to arXiv:2405.14215v2.

\bibitem[Widder(1941)]{Widder1941}
David~Vernon Widder.
\newblock \emph{The {Laplace} Transform}, volume~6 of \emph{Princeton
  Mathematical Series}.
\newblock Princeton University Press, Princeton, 1941.

\bibitem[Wigner(1955)]{Wigner1955}
Eugene~P. Wigner.
\newblock Characteristic vectors of bordered matrices with infinite dimensions.
\newblock \emph{Annals of Mathematics}, 62\penalty0 (3):\penalty0 548--564,
  1955.
\newblock \doi{10.2307/1970079}.

\bibitem[Wigner(1958)]{Wigner1958}
Eugene~P. Wigner.
\newblock On the distribution of the roots of certain symmetric matrices.
\newblock \emph{Annals of Mathematics}, 67\penalty0 (2):\penalty0 325--327,
  1958.
\newblock \doi{10.2307/1970008}.

\bibitem[Williams(1991)]{Williams1991}
David Williams.
\newblock \emph{Probability with Martingales}.
\newblock Cambridge Mathematical Textbooks. Cambridge University Press,
  Cambridge, 1991.
\newblock \doi{10.1017/CBO9780511813658}.

\bibitem[Yu(2024)]{Yu2024}
Tingzhou Yu.
\newblock Analyzing dynamics and average case complexity in the spherical
  {Sherrington--Kirkpatrick} model: a focus on extreme eigenvectors, 2024.
\newblock URL \url{https://arxiv.org/abs/2401.03668v1}.
\newblock Version 1, 8 January 2024.

\bibitem[Zippold et~al.(2000)Zippold, K{\"u}hn, and
  Horner]{ZippoldKuhnHorner2000}
W.~Zippold, R.~K{\"u}hn, and H.~Horner.
\newblock Non-equilibrium dynamics of simple spherical spin models.
\newblock \emph{The European Physical Journal B}, 13\penalty0 (3):\penalty0
  531--537, 2000.
\newblock \doi{10.1007/s100510050065}.
\newblock Locators refer to arXiv:cond-mat/9904329v1.

\end{thebibliography}
